\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage[margin=1.08in]{geometry}
\usepackage{enumitem}
\usepackage[
  colorlinks=true,
  bookmarksdepth=2,
  linkcolor=magenta,
  citecolor=cyan,
  urlcolor=magenta,
  pdftitle={The ordinary forward comparison in geometric relative Satake},
  pdfauthor={}
]{hyperref}

\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]            
\newtheorem{proposition}[theorem]{Proposition}    
\newtheorem{lemma}[theorem]{Lemma}                
\newtheorem{corollary}[theorem]{Corollary}        

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}      
\newtheorem{notation}[theorem]{Notation}          
\newtheorem{construction}[theorem]{Construction}  
\newtheorem{setup}[theorem]{Set-up}               

\theoremstyle{remark}

\title{The ordinary forward comparison in geometric relative Satake}
\author{Haoshuo Fu}
\date{December 2026}

\providecommand{\cO}{\mathcal O} 
\providecommand{\cK}{\mathcal K} 
\providecommand{\cC}{\mathcal C} 
\providecommand{\cH}{\mathcal H} 
\providecommand{\pLie}{\mathfrak p} 
\providecommand{\momalg}{\mathsf B} 
\providecommand{\arcobj}{\delta_X} 
\providecommand{\Perf}{\operatorname{Perf}} 
\providecommand{\Ind}{\operatorname{Ind}} 
\providecommand{\sh}{\mathrm{sh}} 
\providecommand{\Sym}{\operatorname{Sym}} 
\providecommand{\val}{\operatorname{val}_t} 
\providecommand{\Gm}{\mathbb G_m} 
\providecommand{\SL}{\mathrm{SL}} 
\begin{document}
\maketitle

\begin{abstract}
For a smooth affine spherical variety with connected open Borel stabilizer
and a specified eigenvolume, we identify the normalized vacuum algebra
with the functions on the ordinary forward partner of its cotangent
bundle. For an ordinary distinguished member of a split neutral
hyperspherical pair, this identification gives a pointed equivalence
from bounded finite-precision sheaves to equivariant perfect modules
and extends to Ind-completions. The equivalence preserves the full
derived Hecke action and identifies the absolute first-order
loop-rotation class with half the Poisson bivector. We obtain the
geometric comparison at an individually prescribed eligible odd prime
by comparing the chosen polarization on that fiber. The proof combines
the integral classification of spherical bundles with generation by arc
translates and a calculation of the rotating spatial moment. The main
result of this paper was obtained using the Pharos system.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:01-introduction}

Let $G$ be a connected reductive group and $X$ a smooth affine spherical
$G$-variety. Modifying a $G$-bundle on a formal disk changes the lattice
in which a section with values in $X$ is integral. On the space of
Laurent loops in $X$ this operation gives an action of the derived
spherical Hecke category. Relative Langlands duality predicts a spectral
description of that action from the Hamiltonian geometry of the
cotangent bundle $T^*X$. The forward prescription of
Ben-Zvi, Sakellaridis and Venkatesh uses the open orbit, its colors and
the invariant prime divisors of the embedding. It produces a candidate
partner before one computes the endomorphisms of any sheaf
\cite[\S4 and Conj.~7.5.1]{bzsv}.

For the group acting on itself from the left and right, the comparison
is closely related to the derived Satake equivalence of Bezrukavnikov
and Finkelberg. The linear generators of the spectral algebra in that
equivalence have cohomological degree two. Loop rotation deforms this
commutative algebra \cite{bf-satake}. Relative equivalences are known
for the mirabolic and adjacent general linear periods
\cite{bfgt-mirabolic,travkin-yang-gaiotto}, for adjacent orthogonal
groups with the rotation deformation \cite{bft-orthosymplectic}, and
for quaternionic and linear periods
\cite{chen-macerato-nadler-obrien,chen-devalapurkar-macerato-nadler}.
The regular Satake sheaf, the Coulomb branch construction and the
Whittaker descriptions of Ginzburg give ways to calculate the algebra
of the distinguished arc object
\cite{bfn-ring,bfn-coulomb,ginzburg-purity}. For a general spherical
bundle two questions remain after such a calculation. One must identify
the resulting algebra over the entire Lie moment on the specified
integral dual group, and recover every bounded finite-precision object
from the arc and its translates.

\subsection*{The comparison}
Over $\mathbb C$ let $B_G$ be a Borel subgroup and let
$P=\check G_{\mathbb C}$ be the pinned dual group. The right action
on $X$ is $r_g(x)=g^{-1}x$. We specify a nowhere-vanishing top form
$\alpha$ and an algebraic character $\eta$ such that
$r_g^*\alpha=\eta(g)\alpha$. For the spherical Hecke action we use
translation with the balanced shift $\langle\operatorname{val}\eta(g)\rangle$,
where $\operatorname{val}(t)=1$. With complex Betti coefficients,
write $\cC_b(X)$ for the small
idempotent-complete stable category generated by $G[[t]]$-equivariant
bounded constructible complexes of finite precision, extended by zero
from stages of bounded pole order in $X((t))$. Its distinguished object
$\arcobj$ is the extension by zero of the dualizing complex on
$\bigl[X[[t]]/G[[t]]\bigr]$, with the dimension theory fixed by $\alpha$.

Let $M_X$ be the neutral Whittaker induction of the adapted subgroup,
the commuting Arthur homomorphism and the prescribed symplectic
coefficient on $P$. We write $\mu:M_X\to\operatorname{Lie}(P)^*$
for its spatial moment, $\omega_{M_X}$ for its symplectic form, and
$\mathbb C[M_X]^{\sh}$ for its ring of functions with the neutral
grading placed in cohomological degree and with compensating parity.
For coefficients $E$ and a $P$-equivariant graded algebra $A$,
$\Perf_P(A)$ denotes the category of equivariant perfect right
modules. For $x\in\operatorname{Lie}(P)$ and $a\in\mathbb C[M_X]$,
our moment convention is $\{\langle\mu,x\rangle,a\}=d\rho(x)a$,
where $\rho$ acts on functions. Loop rotation sends $t$ to $zt$.
We orient its degree-two Chern class $u=c_1(z\mapsto z)$ so that a
modification of cocharacter $\lambda$ sends the input Cartan parameter
$v$ to $v+u\lambda$.

\begin{theorem}\label{thm:introduction-complex}
Suppose $T^*X$ is the ordinary distinguished member of a split neutral
hyperspherical pair over $\mathbb C$, where $X$ is smooth, irreducible,
affine and spherical under the connected reductive group $G$.
Assume its open Borel stabilizer is connected, equip $X$ with the
specified inverse-right eigenvolume, and take the specified spectral
partner to be $M_X$ on $P$. There is an equivalence
\[
  \cC_b(X)\simeq\Perf_P(\mathbb C[M_X]^{\sh})
\]
whose colimit-preserving extension is an equivalence on
Ind-completions. It sends $\arcobj$
to the free module and intertwines the entire normalized derived
spherical Hecke action through $\mu^*$. Under this same equivalence
the absolute first-order class of loop rotation corresponds to the
Hochschild class of $\tfrac12\omega_{M_X}^{-1}$ in the right-module
convention.
\end{theorem}

Theorem~\ref{thm:introduction-complex} is Theorem~\ref{thm:complex},
proved in Section~\ref{sec:12-comparison}. The connectedness
assumption concerns the stabilizer of a point of the open $B_G$-orbit.
The eigenvolume fixes the shift on every component of a modification.
The comparison also identifies the actions of morphisms between Hecke
kernels. For example, the degree-two spatial generator $x$ acts by
the function $\langle\mu,x\rangle$.

For the positive-characteristic assertion, fix a complex split neutral
hyperspherical pair with ordinary distinguished member $T^*X_0$,
where $X_0=G_0\times^{H_0}V$ is smooth affine and $H_0$ is closed,
connected and reductive. Fix its inverse-right eigenvolume and
prescribed forward partner $M_{X_0}$. Take an odd prime $p\nmid N_G$,
where $N_G$ is the integer of \cite[(3.41)]{bzsv}.
Over $k=\overline{\mathbb F}_p$ take geometric \'{e}tale coefficients
$E=\overline{\mathbb Q}_\ell$ with $\ell\ne p$. Fix an isomorphism
$E\simeq\mathbb C$ and write $(N,\omega_N)$ for the transport to $E$
of $M_{X_0}$ with its symplectic form, spatial moment and neutral
grading. Its spatial group is the based dual $P=\check G_E$.

\begin{theorem}\label{thm:introduction-prime}
Take any distinguished split form of the doubled datum and any actual
ordinary distinguished polarization $X=G\times^H W$ of it over $k$
in the sense of \cite[Defs.~3.9.3, 3.9.9 and \S5.3.6]{bzsv}.
Assume $X$ has its own nowhere-vanishing inverse-right eigenvolume.
Use the coefficient identification above
and compatible based Satake and geometric half-Tate choices. Then
\[
  \cC_b(X)\simeq\Perf_P(E[N]^{\sh})
\]
with the induced equivalence on Ind-completions. The equivalence sends
the dualizing basic arc to the free module, intertwines the entire
normalized derived Hecke action through the spatial moment, and carries
the absolute first-order rotation class to the Hochschild class of
$\tfrac12\omega_N^{-1}$ in the right-module convention. These
equivalences are geometric, with Frobenius forgotten.
\end{theorem}

Theorem~\ref{thm:introduction-prime} is Theorem~\ref{thm:prime},
proved in Section~\ref{sec:13-primes}. It concerns an individual
geometric fiber. The split form is a form of
the doubled Hamiltonian datum. Choosing its Lagrangian half and a
volume on that half are additional hypotheses at the prescribed prime.

Consider the dilation action of $\mathbb G_m$ on $\mathbb A^1$, with
coordinate volume. The dual is $T^*\mathbb A^1$. Its two coordinate
functions $x,\xi$ have torus characters $-1,1$ and compensated
degree one. The moment generator goes to $x\xi$. For normalized
translates labelled by integers $n,m$, one obtains a one-dimensional
Hom in each degree $|n-m|+2j$, $j\ge0$. Indeed the monomials of a
given character have a unique least-degree element, and multiplication
by $x\xi$ raises its degree by two \cite[Ex.~7.6.1]{bzsv}.

\subsection*{The proof}
The color orders can have equal restrictions on the original weight
lattice. We distinguish them on a homogeneous torus cover, construct
the alternating form with its multiplicities there and restrict it
to the adapted group. The classification of smooth affine spherical
varieties reduces the comparison of the vacuum algebra with this
prescription to homogeneous spaces, spherical modules and mixed
bundles. The reductions retain the central characters on the original
group. In a two-column attachment, for instance, the rank drop of a
Gram pairing supplies a stable prime of the original variety. Its
order contributes a cotangent plane to the coefficient. On the dual
induction the spatial scalar moment includes the contraction of the
two coordinates of that plane. The derived middle reduction is
ordinary here because the incoming matrix variable splits off before
the moment equations are imposed.

Generation uses projective modification spaces on finite output
charts. A common quotient of the lattices at the middle modification
identifies the product on cohomology, including its diagonal class
when the intersection has excess. Equivariant summands of arc
translates then recover the simple objects on the bounded supports.
The resulting pointed equivalence carries the Lie moments because the
linear arrows between the free Satake kernels survive reconstruction.
Crossing such an arrow past a representation in rotating convolution
fixes the sign of the infinitesimal action. Composition of the lifted
free right modules determines the absolute first-order class.

Section~\ref{sec:02-notation} gives the conventions for loops, moments
and both categories. Sections~\ref{sec:03-colors}
and~\ref{sec:04-bundles} treat the coefficient and the integral bundle
presentation. For a bundle $X=G\times^H W$, Section~\ref{sec:05-homogeneous}
treats $W=0$ and Section~\ref{sec:06-linear} treats $H=G$. The list in
Section~\ref{sec:07-mixed} indexes the proper mixed cases by their two
subgroups and the fiber representation. The two transfer
calculations in Sections~\ref{sec:08-enlargement}
and~\ref{sec:09-columns} complete the marking assembled in
Section~\ref{sec:10-marking}. Section~\ref{sec:11-generation} proves
generation, Section~\ref{sec:12-comparison} reconstructs the category
and its deformation, and Section~\ref{sec:13-primes} treats the
prescribed geometric fiber. Sections~\ref{sec:14-references} and~\ref{sec:15-primitive-inputs}
collect the general results and the family-specific inputs from the literature.

\section*{Acknowledgements}
The main result was obtained using Pharos, an automated mathematical
reasoning system built on Rethlas~\cite{Ju+26}. We thank Bin Dong,
Guoxiong Gao, Jiedong Jiang, Shurui Liu, Zeming Sun and Bin Wu for
developing and refining Pharos. We thank Jihao Liu, Bohan Fang,
Jingjun Han, Guchuan Li, Ruochuan Liu, Yujie Luo, Zhenfu Wang and
Yijun Yuan for their feedback and suggestions on the system.
Appendix~\ref{app:ai} records the role of generative AI and the
provenance of the proof.

\section{The ordinary polarization and its two categories}\label{sec:02-notation}

\begin{setup}\label{setup:ordinary}
Let $G$ be a connected reductive group over $\mathbb C$ and fix a Borel
subgroup $B_G$ and a maximal torus in $B_G$. Let $X$ be a smooth
irreducible affine $G$-variety. We call $X$ spherical if $B_G$ has an
open orbit, and we take the stabilizer of a point of that orbit in $B_G$.
The ordinary polarization has Hamiltonian space $T^*X$ with its
cotangent symplectic form. To define the normalized action, we give
$X$ the right action $r_g(x)=g^{-1}x$ and specify a nowhere vanishing
algebraic top form $\alpha$ and a character $\eta$ satisfying
$r_g^*\alpha=\eta(g)\alpha$.
\end{setup}

\begin{notation}\label{not:loops}
For a base field $F$ put $\cO=F[[t]]$ and $\cK=F((t))$. We use $LX$
and $L^+X$ for the functors $R\mapsto X(R((t)))$ and
$R\mapsto X(R[[t]])$ on $F$-algebras. The arc group $J=L^+G$ acts
on $LX$. In the complex case the sheaves have Betti coefficients
$E=\mathbb C$. Over $F=\overline{\mathbb F}_p$ we use geometric
\'{e}tale sheaves with coefficients $E=\overline{\mathbb Q}_\ell$ for
$\ell\ne p$. We fix the pinning for derived Satake and, where
applicable, the geometric Tate orientation and half-Tate line.
\end{notation}

\begin{definition}\label{def:bounded}
Choose a closed equivariant embedding of $X$ into a finite-dimensional
representation $U$. For $h\geq 0$ the reduced stage of loops of pole
order at most $h$ is $(LX\cap t^{-h}L^+U)_{\mathrm{red}}$.
On a local presentation $T\times\mathbb A^I$ of such a stage, a
finite-precision constructible complex is obtained by extraordinary
pullback of a bounded constructible complex on a finite-type
presentation, which may include finitely many coordinates of the affine
factor. We use cartesian equivariant descent on charts. Let $\cC_b(X)$
be the idempotent-complete stable category generated by the extensions
by zero of these $J$-equivariant complexes from the bounded stages.
Write $\cC(X)=\Ind\cC_b(X)$. For the arc inclusion
$i\colon[L^+X/J]\hookrightarrow[LX/J]$, the distinguished object is
$\arcobj=i_*\omega_{[L^+X/J]}$, using the volume dimension theory.
\end{definition}

\begin{notation}\label{not:hecke}
Write $P=\check G_E$ for the pinned dual with the character and
cocharacter lattices exchanged, and $\pLie=\operatorname{Lie}(P)$.
Put $\momalg=\Sym_E(\pLie[-2])$, with its linear generators in
cohomological degree two. The spherical category $\cH_G$ acts by
convolution. The normalization on translation by $g\in G(\cK)$ is
$r_g^*\langle\val\eta(g)\rangle$, with $\val(t)=1$.
Here $\langle n\rangle$ includes the degree shift $[n]$, its
compensating parity, and the twist $(n/2)$ when Tate lines are kept
\cite[\S7.4]{bzsv}. For a finite-dimensional representation $V$ of $P$
write $T_V$ for its Satake kernel. The regular vacuum algebra $A_X$ is
the cohomology of the internal endomorphism object of $\arcobj$ for the
normalized Hecke action in the derived Satake description. In particular
it carries the map from $\momalg$ induced by the unit.
\end{notation}

\begin{notation}\label{not:forward}
For the open homogeneous orbit, let $D\subset P$ be the adapted
subgroup on its integral lattice, with the commuting Arthur
homomorphism $\SL_2\to P$. The coefficient $S_X$ is the module of
\cite[\S\S4.3--4.4]{bzsv}. Its color part is computed on a separating
homogeneous central torus cover and restricted to $D$. For each
$G$-stable prime divisor of $X$ one adds the irreducible module with
the prescribed lowest valuation weight and its dual. When $S_X$ is
equipped with its invariant symplectic form, write $M_X$ for the
neutral Whittaker induction of these data on $P$. Its spatial moment is
$\mu\colon M_X\to\pLie^*$. For its neutral grading we put functions of
weight $j$ in cohomological degree $j$ with zero differential and
compensating parity, and write $E[M_X]^{\sh}$ for this algebra.
The right-module convention is fixed by
$\{\mu_x,f\}=d\rho(x)f$ for $\mu_x=\langle\mu,x\rangle$, where
$\rho$ is the action on functions.
\end{notation}

\begin{notation}\label{not:slice}
Let $\mathfrak d=\operatorname{Lie}(D)$, let $e$ be the raising element
of the Arthur triple, and write $f\in\pLie^*$ for its lowering
covector. We use $\pLie^{*,e}$ for the kernel of the action of $e$ on
$\pLie^*$. Let $\mu_{S_X}$ be the quadratic moment of the coefficient,
with value zero at the origin. In the associated bundle convention with
the spatial frame $g$ on the left, the slice model of \cite[(3.17)--(3.20)]{bzsv}
reads
\[
 M_X=P\times^D
 \bigl\{(s,\xi)\in S_X\times(f+\pLie^{*,e})
             \mid \xi|_{\mathfrak d}=\mu_{S_X}(s)\bigr\},
 \qquad \mu([g,s,\xi])=\operatorname{Ad}_g^*\xi .
\]
Here $\operatorname{Ad}^*$ denotes the coadjoint action. The form on
$M_X$ is the Hamiltonian reduction form. On the coefficient the neutral
dilation has weight one. In the moving frame the component of
$\xi-f$ of highest Arthur weight $j$ has dilation weight $j+2$.
\end{notation}

\section{Colors and the alternating form}\label{sec:03-colors}

We work over $\mathbb C$ with the adapted group and coefficient of
Notation~\ref{not:forward}. We determine which color orders give highest
weights on the homogeneous cover and how the corresponding irreducible
modules pair after restriction to $D$.

\begin{definition}\label{def:colors-even-sphere}
Let $Y$ be a spherical homogeneous space with open Borel orbit $Y^\circ$.
A \emph{color} is a Borel-stable prime divisor of $Y$. A simple root
$\beta$ \emph{moves} a color $C$ if $C P_\beta$ strictly contains $C$,
where $P_\beta$ is the associated minimal parabolic. A color is of
\emph{even-sphere type} if it meets $Y^\circ P_0$ for a standard parabolic
$P_0$ such that $(Y^\circ P_0)/R(P_0)$, with its $P_0/R(P_0)$-action,
is one of the homogeneous spaces
\[
  \mathrm{SO}_{2n}\backslash\mathrm{SO}_{2n+1}\quad(n\geq 1),
  \qquad \SL_3\backslash G_2 .
\]
Here $R(P_0)$ denotes the radical. The case $n=1$ is \emph{type~T},
with rank-one space $\Gm\backslash\mathrm{PGL}_2$. We call the other
cases \emph{higher even spheres} \cite[Def.~4.3.4 and Rem.~4.3.6]{bzsv}.
\end{definition}

Write $\mathcal D(Y)$ for the colors of $Y$, the codimension-one
components of $Y\setminus Y^\circ$, and $\Lambda_Y$ for its lattice
of rational Borel eigencharacters. For $\chi\in\Lambda_Y$, the
open Borel orbit determines a nonzero rational eigenfunction $f_\chi$
up to scalar. Thus $b_C(\chi)=\operatorname{ord}_C(f_\chi)$ defines
$b_C\in\Lambda_Y^*=\operatorname{Hom}(\Lambda_Y,\mathbb Z)$. Knop
computes the two orders at a type~T root and determines which other
roots can move either color \cite[Prop.~2.3 and Lem.~2.5]{knop-localization}.

\begin{proposition}[Knop]\label{prop:color-movers}
Let $\Lambda$ be the lattice of rational Borel eigencharacters of a
spherical homogeneous space in characteristic zero. Suppose that a
simple root $\alpha$ moves two colors $C_1,C_2$. Writing $b_C$ for
order along $C$, we have
\[
 b_{C_1}+b_{C_2}=\alpha^\vee|_\Lambda,
 \qquad b_{C_1}(\alpha)=b_{C_2}(\alpha)=1 .
\]
If another simple root moves one of these colors, it also moves two colors.
\end{proposition}

In the rank-one list, precisely the type~T roots move two colors.
Thus a second mover of a type~T color contributes another such pair
\cite[\S4.3.3]{bzsv}. To distinguish the orders of the colors in these
pairs we use a homogeneous central torus cover. By this we mean an
equivariant torsor for the kernel torus of a central extension of the
acting group, with homogeneous total space. The following construction
gives the cover used in the coefficient prescription \cite[Lem.~4.4.1]{bzsv}.

\begin{lemma}\label{lem:colors-cover}
Let $O$ be a quasi-affine spherical homogeneous space for a connected
complex reductive group $G$, with connected stabilizer on the open
$B_G$-orbit. There is a homogeneous central torus cover $Y\to O$, with
acting group $G'$, such that $Y$ admits a $G'$-eigenvolume and the
orders $(b_C)_{C\in\mathcal D(Y)}$ freely span a direct summand of
$\Lambda_Y^*$.
\end{lemma}

\begin{proof}
We construct the covering torus from the characters of the stabilizer.
We then exhibit a Borel eigenfunction with divisor $C$ for each color
$C$ of the cover.

\smallskip\noindent\emph{The homogeneous torsor.}
Choose a point of the open $B_G$-orbit, write $H$ for its $G$-stabilizer
and identify $O=H\backslash G$ with its right action. The connected
group $H\cap B_G$ lies in $H^\circ$ and fixes every lift of the point to
$H^\circ\backslash G$. Consequently these lifts lie in distinct
$B_G$-orbits, each of dimension $\dim O$. Each such orbit is open in the
irreducible space $H^\circ\backslash G$, so there is only one lift and
$H$ is connected.

Take a central torus extension $\pi\colon\widetilde G\to G$ with simply
connected derived group. To construct one, let $G_{\mathrm{sc}}$ be the
simply connected cover of $G_{\mathrm{der}}$ and embed the finite
diagonalizable kernel $F_0$ of $G_{\mathrm{sc}}\times Z(G)^\circ\to G$ into a torus $Z$ by
$\iota$. Quotient $G_{\mathrm{sc}}\times Z(G)^\circ\times Z$ by
$\{(k,\iota(k)^{-1})\mid k\in F_0\}$. The kernel over $G$ is $Z$
and $G_{\mathrm{sc}}$ embeds as the derived group. The preimage
$\widetilde H=\pi^{-1}(H)$ is connected since $H$ and $Z$ are
connected. With $R_u(\widetilde H)$ its unipotent radical, set
\[
 A=(\widetilde H/R_u(\widetilde H))_{\mathrm{ab}},
 \qquad q\colon\widetilde H\longrightarrow A,\qquad K=\ker q .
\]
The Levi decomposition identifies $K$ as an extension of the connected
semisimple derived group of a Levi by $R_u(\widetilde H)$. Hence $K$
is connected and has no characters, and every character of
$\widetilde H$ factors through the torus $A$.

Set
\[
 Y=K\backslash\widetilde G,\qquad
 G'=(\widetilde G\times A)/\{(z,q(z))\mid z\in Z\}.
\]
The central quotient $G'$ is connected reductive. The class of $(g_0,a)$
acts on $Kg$ by $Kg\mapsto Kh^{-1}g g_0$ for
any $h\in q^{-1}(a)$. Normality of $K$ makes the formula independent
of $h$, and the displayed central subgroup acts trivially. The kernel
of $G'\to G$ is $A$ via $a\mapsto[(1,a)]$, acting by translations on
the $\widetilde H/K$-fibers of $Y\to O$. This gives the required
$A$-torsor. Its total space is smooth and quasi-affine, since the
torsor map is affine over the quasi-affine space $O$. The inverse
image $B'$ of $B_G$ is a Borel and is transitive above the open
$B_G$-orbit because $A$ is transitive on each fiber.
At $K\in Y$ the stabilizer $K$ acts on the top cotangent line by a
character, hence trivially. Translation extends a generator to a
nowhere vanishing $\widetilde G$-invariant top form. The commuting
$A$-action preserves the line of these forms, giving a $G'$-eigenvolume.

\smallskip\noindent\emph{An eigenfunction for each color.}
We first check factoriality of $\mathbb C[\widetilde G]$. Choose a
maximal torus $\widetilde T\subset\widetilde B=\pi^{-1}(B_G)$ and
write $U^-,U^+$ for the opposite and positive unipotent radicals.
The big cell $U^-\widetilde T U^+$ is factorial. Its boundary divisors
are the Bruhat divisors indexed by the simple roots. Since
$\widetilde G_{\mathrm{der}}$ is simply connected, each fundamental
weight extends from its maximal torus to $\widetilde T$. In the
irreducible module of this highest weight take the matrix coefficient
of the highest vector against the covector projecting to the highest
line, normalized to be $1$ at the identity. It is a unit on the big
cell and a semi-invariant for opposite left and positive right Borels.
On the simple root $\SL_2$ for its index it is the upper left matrix
entry, with a simple zero at the reflection representative. On each
other simple root $\SL_2$ it is constant $1$. Its divisor is therefore
the single indexed Bruhat divisor with coefficient one. Every divisor
is principal on the big cell, and its difference from the divisor of
such a rational equation is a sum of these principal boundary divisors.

Colors on $Y$ are the reduced pullbacks of colors on $O$. Indeed a
split torus torsor is Zariski locally a product, so these pullbacks
are prime and each $B'$-stable prime divisor descends by its
$A$-invariance. The pullback of a color $C$ of $O$ to $\widetilde G$
is also a reduced prime divisor, since $\widetilde G\to O$ is smooth
with geometrically integral fibers. Choose its reduced equation $F_C$.
Left $\widetilde H$ and right $\widetilde B$ preserve its divisor, so
each translate of $F_C$ is a unit times $F_C$. A unit on $\widetilde G$
is constant on translates of root subgroups and hence descends to the
torus $\widetilde G/\widetilde G_{\mathrm{der}}$, where it is a scalar
times a character. The translates of $F_C$ span a finite-dimensional
space, and the products $\chi F_C$ for distinct characters $\chi$
are linearly independent.
The orbit of the line $\mathbb C F_C$ is therefore finite. Connectedness
of $\widetilde H\times\widetilde B$ makes it a single line. Its left
character factors through $A$, so $F_C$ descends to a regular
$B'$-eigenfunction on $Y$. Pullback along the smooth surjection
$\widetilde G\to Y$ shows that its divisor is the lift of $C$ with
order one. The characters of these functions map to the standard basis
under
\[
 \Lambda_Y\longrightarrow\mathbb Z^{\mathcal D(Y)},\qquad
 \chi\longmapsto (b_C(\chi))_{C\in\mathcal D(Y)} .
\]
This surjection splits over $\mathbb Z$. Its dual gives the asserted
direct summand.
\end{proof}

For a homogeneous cover $Y$, let $D_Y$ be its adapted group, $W_Y$ its
Weyl group and $\Delta_Y$ its simple roots. We order the finite set of
dominant $W_Y$-translates of even-sphere orders by integral dominance,
so $\lambda'\leq\lambda$ means
$\lambda-\lambda'\in\sum_{\delta\in\Delta_Y}\mathbb Z_{\geq 0}\delta$.
When the even-sphere orders freely span a direct summand, the color
module $S_Y$ is the direct sum of the irreducibles whose highest weights
are the distinct maximal elements of this set, each taken once.
The prescription chooses a cover realizing every pairwise
incomparability that occurs on some cover
\cite[Def.~4.3.7 and the paragraph preceding Def.~4.4.3]{bzsv}.

\begin{theorem}\label{thm:coefficient}
Let $X$ be a smooth irreducible affine spherical variety for a connected
complex reductive group $G$, and suppose its open Borel stabilizer is
connected. For the ordinary cotangent polarization the prescribed
module $S_X$ admits a $D$-invariant nondegenerate alternating form.
Any two such forms are isometric by a $D$-equivariant linear map.

On a homogeneous central torus cover on which the orders of all colors
freely span a direct summand of the dual eigencharacter lattice, every
dominant translate of an even-sphere color order is maximal in the
integral dominance order. Each of these color orders has multiplicity
one in the color module on this cover.
\end{theorem}

The multiplicity counts a weight space on the cover. Restriction to
$D$ retains every summand, including any that become isomorphic.

\begin{proof}
The open $G$-orbit $O$ is quasi-affine, so Lemma~\ref{lem:colors-cover}
supplies a cover as in the theorem. We work on any cover $Y$ with this
direct summand property, and write $B'$ for the Borel of its acting
group above $B_G$. We use the rank-one relations to distinguish
the Weyl orbits modulo the integral root lattice, compute the symmetry
sign of their irreducibles, and then restrict the resulting form.

\smallskip\noindent\emph{The rank-one relations on the cover.}
At $y\in Y^\circ$, the stabilizer $B'_y$ maps isomorphically onto the
stabilizer below, since a unique kernel translation corrects any lift
of an element fixing the point below. In particular $B'_y$ is connected.
The open Borel orbit identifies $\Lambda_Y$ with the character
annihilator of the image of $B'_y$ in $B'/[B',B']$. That image is a
subtorus, so $\Lambda_Y$ is saturated in $X^*(B')$. The normalized spherical roots,
which are ambient root-lattice elements in the rational span of
$\Lambda_Y$, belong to $\Lambda_Y$. In the integral adapted datum the
maximal torus of $D_Y$ has cocharacter lattice $\Lambda_Y$ and
character lattice $\Lambda_Y^*$. Its map to the ambient dual torus
is dual to the inclusion of $\Lambda_Y$, hence is an embedding
\cite[\S4.2, Rem.~4.2.1]{bzsv}. The normalized spherical roots are
the simple coroots of $D_Y$. When such a root $\gamma$ is an ambient
root, its corresponding simple root is
$\delta_\gamma=\gamma^\vee|_{\Lambda_Y}$. We write
$Q_Y=\mathbb Z\Delta_Y\subset\Lambda_Y^*$ for its root lattice.

The correspondence of colors under a central torus cover preserves
their movers and their even-sphere localizations. Indeed the open
Borel orbit and its parabolic saturations lift to their full inverse
images. For a standard parabolic the radical of its inverse image
maps onto its radical, since the unipotent radicals map isomorphically
and the connected centers of the Levi groups map onto one another.
The kernel torus lies in the upper radical. Taking the radical
quotient therefore gives the same homogeneous space on both sides.

At a type~T simple root $\beta$, the normalized spherical root is
$\beta$ itself. For its two color orders $b,c$, Proposition~\ref{prop:color-movers}
and the reflection formula give
\[
  b+c=\delta_\beta,\qquad c=-s_{\delta_\beta}b .
\]
At a higher even sphere there is one color $C$, with
$2b_C=\delta_\gamma$ in $\Lambda_Y^*$. In type $B_n$ the root
$\gamma$ is the sum of all $n$ simple roots of the localization. In
type $G_2$ it is twice the short simple root plus the long simple
root. Their supports distinguish them from all type~T roots
\cite[(4.10), Rem.~4.3.6 and (4.11)]{bzsv}. If two higher
localizations give the same $\gamma$, their orders coincide, and
freeness of the color orders identifies their colors.

\smallskip\noindent\emph{Trees and odd cycles.}
Form a graph with vertices the colors moved by type~T roots. For each
such root $\beta$, join its two colors by an edge labelled
$\delta_\beta$. The edge labels are distinct simple roots, so they
are linearly independent. In each connected component they lie in
the span of its vertex orders, by the edge-sum formula. The component
therefore has at most as many edges as vertices. It is a tree or has
one cycle. There are no loops, since each edge joins distinct colors.
On an even cycle the alternating sum of the edge labels would vanish
by cancellation at the vertices. This also excludes parallel edges.
Thus every cycle has odd length at least three.

\smallskip\noindent\emph{Central cocharacters separate the trees.}
Fix a tree component $\mathcal T$. Assign the values $+1,-1$ on its
two parts and zero on every color outside the tree. The split
inclusion of the color orders dualizes to a surjection onto
$\mathbb Z^{\mathcal D(Y)}$, so these are the orders of some
$m_{\mathcal T}\in\Lambda_Y$. All prime components of the divisor of
$f_{m_{\mathcal T}}$ are colors, since $B'$ is connected and preserves
the divisor. At a type~T root $\beta$, the edge sum
$b+c=\delta_\beta$ gives
$\langle\beta^\vee,m_{\mathcal T}\rangle=0$, since the two values
are opposite or both zero. At any other simple root $\beta$, every
color in the divisor of $f_{m_{\mathcal T}}$ is $P_\beta$-stable by
Proposition~\ref{prop:color-movers}. The function is thus a regular
unit on $Y^\circ P_\beta$, which misses those divisors. Pull it back
by the orbit map from the root $\SL_2$ through $y$. The pullback is
constant on translates of both root subgroups, which generate
$\SL_2$. Evaluating it on $\beta^\vee$ gives
$\langle\beta^\vee,m_{\mathcal T}\rangle=0$ here as well.
Consequently $m_{\mathcal T}$ is a central cocharacter in the ambient
dual group and hence in $D_Y$. Evaluation on it is constant modulo $Q_Y$.

Along a path of length $j$ the edge reflections carry the initial
order to $(-1)^j$ times the final order. Each part of $\mathcal T$
therefore belongs to one Weyl orbit, and these two orbits are
negatives of each other. Their values $+1,-1$ on $m_{\mathcal T}$
give distinct classes modulo $Q_Y$. The orders on other components
have value zero. Every higher order also has value zero, since its
double is a root.

\smallskip\noindent\emph{Root classes of odd cycles and higher spheres.}
Let $b_0$ be the order at a vertex of an odd cycle. Traversing the
cycle carries $b_0$ to $-b_0$ by a Weyl element, so the orders of
all vertices in the component lie in one self-dual Weyl orbit.
If $\delta_1,\ldots,\delta_r$ are the edge
labels in order starting at this vertex, the edge sums give
\begin{equation}\label{eq:colors-cycle}
  2b_0=\sum_{j=1}^r(-1)^{j-1}\delta_j .
\end{equation}
For an integral weight, each simple reflection changes it by an
integral multiple of its root. Hence the class of $2b_0$ in $Q_Y/2Q_Y$
is the same for every order in the orbit, and has support exactly
the cycle labels in the simple-root basis. Different odd components
have disjoint nonempty supports. For a higher sphere, the equation
$2b_C=\delta_\gamma$ gives singleton support, and
$s_{\delta_\gamma}b_C=-b_C$. The singleton distinguishes this
self-dual orbit from every odd cycle and from every other higher
label. Weights that agree modulo $Q_Y$ have doubles that agree
modulo $2Q_Y$, so these supports distinguish the integral root
classes themselves.

\smallskip\noindent\emph{Maximal weights and multiplicity one.}
The trees account for pairs of mutually dual orbits. The odd
components and the distinct higher roots each account for a single
self-dual orbit. These exhaust the even-sphere orders, and distinct
dominant representatives lie in different $Q_Y$-cosets. They are
therefore incomparable in integral dominance. Moreover, if two
distinct colors give the same representative, they are joined by
an even walk in the type~T graph. In an odd component a detour to the
cycle, once around it and back, changes the parity of a walk. The movers
and the negative-reflection relation persist on every central torus cover,
so an even walk forces equal dominant translates on every such
cover. Thus $Y$ realizes every incomparability required by the
prescription. Each dominant representative contributes one irreducible
to $S_Y$. Every participating color order is Weyl-conjugate to its
highest weight and has a one-dimensional weight space, obtained by
transporting the highest weight line. All weights of any other
summand lie in a different $Q_Y$-coset.

\smallskip\noindent\emph{The sign on the self-dual summands.}
Let $2\rho_Y^\vee$ be the sum of the positive coroots of $D_Y$.
For a self-dual irreducible of highest weight $\lambda$, the sign
of its invariant bilinear form is
$(-1)^{\langle\lambda,2\rho_Y^\vee\rangle}$. To see this, take the
pinned lifts $n_\delta$ of the simple reflections. They satisfy
the braid relations and $n_\delta^2=\delta^\vee(-1)$. A reduced
word for the longest Weyl element and its reverse give the same
representative $N$, since that element is its own inverse.
Multiplying the word by its reverse pairs off the lifts from the
middle out. Their successive squares are conjugated by the preceding
prefixes, giving the coroots for the inversions of the reduced word,
each positive coroot once. Hence $N^2=(2\rho_Y^\vee)(-1)$, which is
central since each simple root pairs to $2$ with $2\rho_Y^\vee$.
An invariant nondegenerate bilinear form $\mathcal B$ pairs a highest
vector $u$ nontrivially with $Nu$, which spans the opposite weight
line by self-duality. Invariance gives
\[
  \mathcal B(u,Nu)=\mathcal B(Nu,N^2u)
  =(-1)^{\langle\lambda,2\rho_Y^\vee\rangle}\mathcal B(Nu,u).
\]
Schur's lemma identifies this scalar with the symmetry sign of
$\mathcal B$. It is constant on each $Q_Y$-coset.

At an odd-cycle vertex, pairing \eqref{eq:colors-cycle} with
$\rho_Y^\vee$ gives $\langle b_0,2\rho_Y^\vee\rangle=1$, since each
simple root contributes $1$ and the signs alternate over odd length.
At a higher sphere $\langle b_C,2\rho_Y^\vee\rangle
=\langle\delta_\gamma,\rho_Y^\vee\rangle=1$. Each of these
self-dual summands therefore carries an alternating form.
The two summands at a tree have the form $V\oplus V^*$ and carry
the perfect alternating pairing
\[
  ((v,\varphi),(v',\varphi'))\longmapsto \varphi'(v)-\varphi(v') .
\]
Taking their orthogonal sum with the forms on the odd-cycle and
higher-sphere summands gives a $D_Y$-invariant symplectic form on $S_Y$.

\smallskip\noindent\emph{Restriction and isometry.}
The coefficient prescription embeds $D$ in $D_Y$ with quotient the
dual of the covering torus. For each $G$-stable prime divisor
$\Gamma\subset X$, let $V_\Gamma$ be the irreducible $D$-module of
lowest weight the order along $\Gamma$. Then
\[
  S_X=\left.S_Y\right|_D\ \oplus\
       \bigoplus_{\Gamma}(V_\Gamma\oplus V_\Gamma^*)
\]
by Notation~\ref{not:forward} \cite[Def.~4.4.3, (4.15)]{bzsv}.
Restriction preserves the form on the entire color module. The
evaluation pairing on each divisor summand completes it to a
nondegenerate alternating form on $S_X$.

For uniqueness, decompose $S_X$ into irreducible $D$-modules with
their multiplicity spaces. For a pair of nonisomorphic dual
irreducibles, an invariant alternating form is determined on the two
isotypic summands by a perfect pairing of the multiplicity spaces.
These pairings are equivalent under change of bases. On a self-dual
irreducible fix its invariant bilinear form, unique up to scalar.
Schur's lemma expresses the alternating form on its isotypic summand
as this fixed form tensored with a nondegenerate form of the opposite
symmetry on the multiplicity space. Over $\mathbb C$, nondegenerate
symmetric forms of a fixed dimension are isometric, as are
nondegenerate alternating forms. The basis changes on all multiplicity
spaces give the required $D$-equivariant isometry.
\end{proof}

\section{The bundle and its integral group}\label{sec:04-bundles}

We retain the right action and the volume character of
Set-up~\ref{setup:ordinary}. The Lie algebra classification
describes the semisimple factors of a bundle. To recover the action of
$G$, we must also determine how the centers of these factors act on the
closed orbit and on its normal space. We call a nowhere vanishing
algebraic top form a \emph{genuine eigenvolume} if it transforms by an
algebraic character of the acting group.

A dense $B_G$-orbit gives $\mathbb C[X]^G=\mathbb C$, the hypothesis of
the bundle presentation in \cite[Thm.~2.1 and Cor.~2.2]{kvs}.

\begin{theorem}[Knop--Van Steirteghem]\label{thm:bundle-presentation}
Let $X$ be a smooth affine spherical variety under a connected complex
reductive group $G$. There is a reductive subgroup $H\subset G$ and a
finite-dimensional $H$-module $W$ such that $X\simeq G\times^H W$
equivariantly. Both $G/H$ and the $H$-module $W$ are spherical.
\end{theorem}

We write $[g,w]=[gh^{-1},hw]$ for $h\in H$. The zero section is a
closed $G$-orbit, with stabilizer $H$ at $[1,0]$ and normal space $W$
there. The Lie algebra classification uses the following terminology
of \cite[Def.~2.7]{kvs}.

\begin{definition}\label{def:bundles-spherical-triple}
Let $\mathfrak h_0\subset\mathfrak g_0$ be complex semisimple Lie
algebras and let $V_0$ be a finite-dimensional $\mathfrak h_0$-module.
Choose Cartan subalgebras $\mathfrak s$ of the centralizer of
$\mathfrak h_0$ in $\mathfrak g_0$ and $\mathfrak a$ of its centralizer
in $\mathfrak{gl}(V_0)$. Put
$\overline{\mathfrak h}_0=\mathfrak h_0\oplus\mathfrak s$, letting
$\mathfrak s$ act on $V_0$ through any homomorphism to $\mathfrak a$.
The triple $(\mathfrak g_0,\mathfrak h_0,V_0)$ is \emph{spherical}
if there are a Borel subalgebra $\mathfrak b_0\subset\mathfrak g_0$
and a vector $v\in V_0$ such that
\[
 \mathfrak b_0+\overline{\mathfrak h}_0=\mathfrak g_0,\qquad
 \bigl((\mathfrak b_0\cap\overline{\mathfrak h}_0)+\mathfrak a\bigr)v=V_0.
\]
A direct sum of triples takes direct sums of the two Lie algebras and of
the modules, each stabilizer algebra acting on its own module. The
\emph{trivial} triples have the form $(\mathfrak k,\mathfrak k,0)$ for
a semisimple Lie algebra $\mathfrak k$, or $(0,0,V_0)$.
A \emph{primitive} spherical triple is an indecomposable nontrivial one.
\end{definition}

The passage from a bundle to a triple is \cite[Thm.~2.9]{kvs}, and the
classification of primitive triples is \cite[Thm.~4.1]{kvs}.

\begin{theorem}[Knop--Van Steirteghem]\label{thm:primitive-list}
If $G\times^H W$ is smooth affine spherical, the derived Lie algebras
of $G$ and $H$, with the representation $W$ restricted to the latter,
form a spherical triple in the sense of \cite[Def.~2.7]{kvs}.
Every primitive spherical triple with nonzero module occurs in Tables~1
and~2 of \cite{kvs} or is obtained from an entry by successive
applications of the rules in Table~3. For a primitive triple with
zero module the pair occurs in Tables~4 and~5.
\end{theorem}

The two rules specify which further triples the tables represent
\cite[\S\S4.1--4.2, Table~3]{kvs}. An identity pair
$(\mathfrak{sl}_2,\mathfrak{sl}_2)$ may be replaced by
$(\mathfrak{sp}_{2m+2},\mathfrak{sp}_{2m}\oplus\mathfrak{sl}_2)$ for
$m\geq1$, with the new $\mathfrak{sp}_{2m}$ acting trivially on the
fiber. For an identity pair $(\mathfrak{sp}_4,\mathfrak{sp}_4)$ whose
fiber constituents are trivial or defining as $\mathfrak{sp}_4$-modules,
the replacement is $(\mathfrak{so}_7,\mathfrak{so}_6)$. On each
irreducible fiber summand carrying the defining four-dimensional
representation one chooses either half-spin extension to $\mathfrak{so}_6$.

For the trivial triples of Definition~\ref{def:bundles-spherical-triple},
each simple factor of $(\mathfrak k,\mathfrak k,0)$ acts on a point.
For each derived-trivial fiber line we take $\mathbb A^1$ with its own
scalar action of $\Gm$. For the connected center $C=Z(G)^\circ$
we use the torus $(C\times C)/\operatorname{diag}C\simeq C$, on which
$(c_1,c_2)$ acts by multiplication by $c_1c_2^{-1}$.

\begin{proposition}\label{prop:integral-references}
Suppose $X$ satisfies Set-up~\ref{setup:ordinary}, is spherical, and
has connected open Borel stabilizer. In a bundle presentation
$G\times^H W$ the group $H$ is connected and
$\eta|_H=(\det W)^{-1}$.

For each primitive derived triple, take the simply connected
semisimple ambient group $G_s$, its embedded connected semisimple
stabilizer $K$, a maximal torus $S$ of $Z_{G_s}(K)$, and
$q\colon L=KS\longrightarrow L/K$. Index the $K$-irreducible fiber
summands by $j$, counting repetitions, and take an extension $\tau_j$
to $L$ for each. With a separate scalar $t_j$ on each summand, the
reference group and its stabilizer are the images of
\[
 G_s\times(L/K)\times\prod_j\Gm,\qquad
 \{(l,q(l),(t_j)_j)\},
\]
in the quotient by the finite central group
\[
 \bigl\{(z,q(z),(\tau_j(z)^{-1})_j)\mid z\in Z(G_s)\cap L\bigr\}.
\]
The stabilizer acts on the fiber by $\bigoplus_j t_j\tau_j(l)$.
The reference bundles that occur have connected open Borel stabilizers
and genuine eigenvolumes.

From the product of these bundles and the elementary point, line and
torus factors one obtains $(G,X)$ by a finite central quotient acting
freely on the closed orbit, passage back through a finite central
isogeny with ineffective kernel, a principal central torus quotient,
and restriction of a commuting torus action. The intermediate bundles
have connected open Borel stabilizers. The volumes may be chosen
compatibly with finite pullback and relative logarithmic volume.
\end{proposition}

\begin{proof}
We determine $H$ and its volume character at the zero section. We then
extend the fiber actions across a torus and lift the enlarged bundle to
a product on a finite cover. The actions on the closed orbit and its
fiber determine the two finite kernels.

\smallskip\noindent\emph{The closed stabilizer and its determinant.}
Use a presentation from Theorem~\ref{thm:bundle-presentation}. The map
\[
 G\times^{H^\circ}W\longrightarrow G\times^H W
\]
is the pullback of the finite \'etale $H/H^\circ$-torsor
$G/H^\circ\to G/H$ along the bundle projection. Its source is
irreducible, being an image of $G\times W$. For $x$ on the open
$B_G$-orbit, the connected group $(B_G)_x$ fixes every lift of $x$ in
the finite fiber. Each lift thus has stabilizer $(B_G)_x$ and an orbit
of full dimension, open in the source. Irreducibility gives a single
such orbit, and its map to the orbit of $x$ is an isomorphism since the
stabilizers coincide. The fiber has one point, so $H=H^\circ$.

Write $\mathfrak g=\operatorname{Lie}(G)$ and
$\mathfrak h=\operatorname{Lie}(H)$. At $[1,0]$ the differential of
$r_h$, for $h\in H$, acts on $\mathfrak g/\mathfrak h$ by
$\operatorname{Ad}(h^{-1})$ and on $W$ by $h^{-1}$. The adjoint
determinants of the connected reductive groups $G$ and $H$ are one,
as their roots occur in opposite pairs. Thus the first summand has
determinant one. Evaluating $r_h^*\alpha=\eta(h)\alpha$ at $[1,0]$
gives $\eta(h)=\det(h|_W)^{-1}$.

\smallskip\noindent\emph{The common torus for the fiber representations.}
Put $H_{\mathrm{der}}=[H,H]$ and decompose $W=\bigoplus_j W_j$ into
irreducible $H$-modules. Each remains irreducible on $H_{\mathrm{der}}$,
since $H=H_{\mathrm{der}}Z(H)^\circ$ and $Z(H)^\circ$ acts by scalars.
To decompose the triple of Theorem~\ref{thm:primitive-list}, join each
simple ideal of $\operatorname{Lie}(H_{\mathrm{der}})$ to the simple
ideals of $[\mathfrak g,\mathfrak g]$ to which its projection is nonzero and
to the summands $W_j$ on which it acts nontrivially. The connected
components give the indecomposable triples, since the embeddings and
module actions split over these components. In particular all simple
ideals acting on one tensor product $W_j$ belong to one component.
An isolated fiber vertex is a line.

Group the summands $W_j$ by isomorphism type as $H_{\mathrm{der}}$-modules.
Intertwiners vanish between distinct types and are scalar between
identified copies of the same irreducible. Thus a type of multiplicity
$m$ contributes a factor $\mathrm{GL}_m$ acting on its multiplicity
space. The independent scalars on its $m$ copies form the diagonal
maximal torus in this factor. Taking the product over the types gives
a maximal torus of $\operatorname{Aut}_{H_{\mathrm{der}}}(W)$ with
one scalar for every $W_j$.

Index the primitive components and the simple point components by $i$.
The simply connected cover of $[G,G]$ and multiplication by $C$ give
the finite central isogeny
\[
 \nu\colon \widehat G=\Bigl(\prod_i G_{s,i}\Bigr)\times C\longrightarrow G.
\]
The group $\widehat H=(\nu^{-1}H)^\circ$ maps onto $H$ by connectedness
and equality of Lie algebras under $d\nu$. Let $K_i$ be the projection
of $[\widehat H,\widehat H]$ to $G_{s,i}$. Then
$[\widehat H,\widehat H]=\prod_i K_i$, since the component decomposition
identifies the Lie algebras of these two connected subgroups of $\widehat G$.
Pulling back the action on $W_j$ through $\nu$ gives a representation of
the embedded $K_i$ on each summand belonging to $i$.

Choose $S_i$ to contain the projection of $Z(\widehat H)^\circ$ to
$G_{s,i}$. That projection centralizes $K_i$, and conjugacy of maximal
tori in the centralizer identifies any other choice with this one.
Put $L_i=K_iS_i$, $Q_i=L_i/K_i$, and write $q_i\colon L_i\to Q_i$.
Then $\widehat L=(\prod_i L_i)\times C$ contains $\widehat H$. Its image
$N=\nu(\widehat L)$ contains $H$ and satisfies $[N,N]=H_{\mathrm{der}}$.
For the quotient $q_N\colon N\to Q=N/H_{\mathrm{der}}$, put
$R=H/H_{\mathrm{der}}\subset Q$. Both $Q$ and $R$ are tori, and
$H=q_N^{-1}(R)$, so $N/H=Q/R$.

Each $W_j$ extends to an $N$-module. On
$H_{\mathrm{der}}\cap Z(N)^\circ$ its $H_{\mathrm{der}}$-action is
scalar. This character extends to $Z(N)^\circ$ by the character exact
sequence for a closed diagonalizable subgroup of a torus. The two
actions agree on the intersection and so give an action of
$N=H_{\mathrm{der}}Z(N)^\circ$. On $H$, the original action differs
from this one by a character of $R$. Indeed the two operators at
$h\in H$ implement the same conjugation on $H_{\mathrm{der}}$, so their
ratio is scalar by irreducibility. The scalar varies multiplicatively
with $h$ and is one on $H_{\mathrm{der}}$. Extend this character from
$R$ to $Q$ and twist the $N$-action by its pullback. We obtain
$\sigma_j\colon N\to\mathrm{GL}(W_j)$ with the prescribed restriction
to $H$. The same argument for $K_i\subset L_i$ supplies the extensions
$\tau_j$ in the statement. Two such extensions differ by a character
$\psi_j$ of $Q_i$. Replacing $\tau_j$ by $(\psi_j\circ q_i)\tau_j$
amounts to the coordinate change $t_j\mapsto t_j\psi_j(a_i)^{-1}$
at $a_i\in Q_i$ in the acting group.

\smallskip\noindent\emph{The two torus operations.}
Let $T_W=\prod_j\Gm$ act by the scalars $\mathbf t=(t_j)_j$ on the
chosen summands, and put $\sigma=\bigoplus_j\sigma_j$. Enlarge the
group on $X$ to $G_+=G\times(Q/R)\times T_W$ by letting
\[
 (nH,\mathbf t)\cdot[g,w]=[gn^{-1},\mathbf t\,\sigma(n)w]
 \qquad(n\in N,\ \mathbf t\in T_W).
\]
Since $H$ is normal in $N$ and $\sigma$ extends the $H$-action on $W$,
the formula is independent of the representatives. It commutes with $G$.
At $[1,0]$ the stabilizer is
$H_+=\{(n,nH,\mathbf t)\mid n\in N,\ \mathbf t\in T_W\}$, acting on the fiber by
$\mathbf t\,\sigma(n)$. Since $G_+=G H_+$ and $G\cap H_+=H$, this presents $X$
as $G_+\times^{H_+}W$.

The added torus preserves the unique open $B_G$-orbit. At $x$ on this
orbit the stabilizer in $B_+=B_G\times(Q/R)\times T_W$ surjects onto
the added torus, since every translate of $x$ can be brought back to $x$
by an element of $B_G$. The kernel is the connected group $(B_G)_x$.
The identity component of $(B_+)_x$ maps onto the torus, as its image
is a closed subgroup of finite index, and contains the kernel. Thus
$(B_+)_x$ is connected. For each element $a_+$ of the added torus,
$(r_{a_+}^*\alpha)/\alpha$ is a $G$-invariant
unit, hence constant on $X$. Evaluating at one point shows that the
scalar varies algebraically. The action law makes it a character, so
$\alpha$ is an eigenvolume for $G_+$.

Now put
\[
 G_Q=G\times Q\times T_W,\qquad
 H_Q=\{(n,q_N(n),\mathbf t)\mid n\in N,\ \mathbf t\in T_W\},\qquad
 Y=G_Q\times^{H_Q}W,
\]
using $\mathbf t\,\sigma(n)$ on $W$. The map $G_Q\to G_+$ has central kernel $R$
and identifies $H_Q$ with $H_+$. Hence $G_Q/H_Q\to G_+/H_+$ is an
$R$-torsor, and its pullback along the bundle projection $X\to G_+/H_+$
is $\pi\colon Y\to X$ since the fiber representations agree. After a choice
of coordinates on $R$, the coordinate torsors are frame bundles of line
bundles. Thus $\pi$ is locally a product with $R$ and is smooth and affine.
Put $B_Q=B_G\times Q\times T_W$. The inverse image of the open
$B_+$-orbit is one $B_Q$-orbit since $R$ is transitive on each fiber.
For $y$ over $x$ the map
$(B_Q)_y\to(B_+)_x$ is an isomorphism, since any lift of a stabilizing
element is corrected uniquely by translation in $R$.
The vertical tangent bundle is trivialized by $\operatorname{Lie}(R)$,
equivariantly by centrality. A nonzero element of
$\det(\operatorname{Lie}(R)^*)$ gives the invariant logarithmic
volume on the fibers. Tensoring it with $\pi^*\alpha$ under
$\omega_Y\simeq\pi^*\omega_X\otimes\omega_{Y/X}$ gives a
$G_Q$-eigenvolume $\alpha_Y$ on $Y$.

\smallskip\noindent\emph{A finite cover by a product.}
Let $\widehat q\colon\widehat L\to\widehat Q=(\prod_i Q_i)\times C$
be the quotient by $\prod_i K_i$. Since $\nu|_{\widehat L}$ has finite
kernel and takes $\prod_i K_i$ onto $H_{\mathrm{der}}$, it descends to
an isogeny $\bar\nu\colon\widehat Q\to Q$. Put
\[
 \widehat G_Q=\widehat G\times\widehat Q\times T_W,\qquad
 \widehat H_Q=\{(u,\widehat q(u),\mathbf t)\mid u\in\widehat L,\ \mathbf t\in T_W\}.
\]
On a summand belonging to $i$, write $\widehat\tau_j$ for $\tau_j$
pulled back along $\widehat L\to L_i$, and use $\widehat\tau_j=1$ for
a derived-trivial line. Form
$\widehat Y=\widehat G_Q\times^{\widehat H_Q}W$ with fiber action
$\bigoplus_j t_j\widehat\tau_j(u)$. The group, the graph subgroup and
the fiber action now split by components. Thus $\widehat Y$ is the
product of the primitive bundles before their central quotients, the
point and scalar line factors, and $(C\times C)/\operatorname{diag}C$.

On $W_j$ the representations $\sigma_j\circ\nu|_{\widehat L}$ and
$\widehat\tau_j$ agree on $\prod_i K_i$, which acts irreducibly.
Their ratio is scalar by the same conjugation argument as above.
It factors through a character $\chi_j$ of $\widehat Q$, so that
$\sigma_j(\nu(u))=\chi_j(\widehat q(u))\widehat\tau_j(u)$.
Consequently the isogeny
\[
 \lambda\colon\widehat G_Q\longrightarrow G_Q,\qquad
 (d,a,(t_j)_j)\longmapsto
 \bigl(\nu(d),\bar\nu(a),(t_j\chi_j(a)^{-1})_j\bigr)
\]
maps $\widehat H_Q$ onto $H_Q$ and pulls its fiber representation back
to the one on $\widehat Y$. It is the product of the two central
isogenies and the identity on $T_W$, composed with a scalar-coordinate
automorphism on the source.

Write $\Gamma=\ker\lambda$ and $\Gamma_0=\Gamma\cap\widehat H_Q$.
Since $\lambda^{-1}(H_Q)=\Gamma\widehat H_Q$, the map of closed
orbits is a finite \'etale torsor for $\Gamma/\Gamma_0$. The map
$\widehat Y\to Y$ is its pullback along the vector bundle projection.
In particular $\Gamma_0$ acts trivially on $\widehat Y$. Since
$\lambda$ is a central isogeny, $\widehat B_Q=\lambda^{-1}(B_Q)$ is a
Borel subgroup. At a lift $\hat y$ of an open-orbit point $y$ we have
\[
 1\longrightarrow\Gamma_0\longrightarrow(\widehat B_Q)_{\hat y}
 \longrightarrow(B_Q)_y\longrightarrow1 .
\]
Indeed a lift of an element fixing $y$ can be corrected by an element
of $\Gamma$, which acts transitively on the fiber. The same transitivity
gives a single open orbit upstairs. The identity component of
$(\widehat B_Q)_{\hat y}$ maps onto the connected group $(B_Q)_y$,
since its image is closed and of finite index. Thus every component of
the upstairs stabilizer contains an element of $\Gamma_0$.

\smallskip\noindent\emph{The ineffective center and the four maps.}
In one semisimple component a central element fixing $[1,0]$ has the
form $(z,q_i(z),(t_j)_j)$ with $z\in Z(G_{s,i})\cap L_i$. On $W_j$ the
operator $\tau_j(z)$ is scalar, since it commutes with $K_i$. To fix
the entire fiber one must have $t_j=\tau_j(z)^{-1}$ for every $j$ on
the component. Conversely an element of the center fixing this fiber
pointwise fixes every translate, hence the entire bundle. This gives
precisely the finite central subgroup in the proposition, denoted
$\Delta_i$ on component $i$. For a point $\Delta_i=Z(G_{s,i})$,
so its reference group is $G_{s,i}/Z(G_{s,i})$.
The scalar line action is faithful, and the kernel on the torus factor
is $\operatorname{diag}C$.

Let $\Delta_C$ be the projection of $\Gamma_0$ to $C\times C$.
This is a finite subgroup of $\operatorname{diag}C$. Put
$\Delta=(\prod_i\Delta_i)\times\Delta_C$ with identity on the line
factors. Each projection of $\Gamma_0$ fixes its factor pointwise,
so $\Gamma_0\subset\Delta$. In turn $\Delta\subset\widehat H_Q$
and $\Delta$ fixes $\widehat Y$ pointwise, giving
$\Gamma\cap\Delta=\Gamma_0$. Passing from $\widehat G_Q$ to
$\widehat G_Q/\Delta$ on this space makes its open Borel stabilizer
connected, since $\Gamma_0$ meets every component. This quotient
group is a product, and its open orbit and its stabilizer are products
of the corresponding orbits and stabilizers of the factors. Thus each
occurring reference has connected open Borel stabilizer.

With $G_c=\widehat G_Q/(\Gamma\Delta)$ the maps of groups and spaces are
\[
 (\widehat G_Q/\Delta,\widehat Y)\longrightarrow(G_c,Y)
 \longleftarrow(G_Q,Y)\longrightarrow(G_+,X)\longleftarrow(G,X).
\]
The first kernel is $\Gamma/\Gamma_0$ and acts freely already on the
closed orbit. The second passage pulls the action on $Y$ back along
$G_Q=\widehat G_Q/\Gamma\to G_c$, whose kernel $\Delta/\Gamma_0$
fixes $Y$ pointwise. In particular the open Borel stabilizer for $G_c$
is the image of the connected one for $G_Q$. The third map is the
principal $R$-torsor $Y\to X$. The last passage restricts the action
on $X$ to the first factor of $G_+$. All these bundles are smooth and
affine, since $X$ is smooth affine, $Y\to X$ is a smooth affine torus
torsor and $\widehat Y\to Y$ is finite \'etale. Each factor of
$\widehat Y$ is itself smooth as a homogeneous vector bundle and affine
as a closed slice obtained by fixing points in the other factors.

The character of $\alpha_Y$ factors through $G_c$ since the kernel
$\Delta/\Gamma_0$ acts trivially. Pull $\alpha_Y$ back along
$\widehat Y\to Y$. Its character descends to $\widehat G_Q/\Delta$.
To obtain a form on one factor, fix a point and a nonzero top tangent
vector in each of the other factors. Along the resulting slice, evaluate
the pulled-back form on those vectors. This gives a nowhere vanishing
top form on the chosen factor with the restricted character. The
exterior product of these forms therefore has the same character as
the pullback. Their ratio is constant on the dense open Borel orbit,
so rescaling one factor identifies the two forms. This realizes finite
pullback from $\alpha_Y$ and relative logarithmic volume over the given
$\alpha$ on $X$.
\end{proof}

To deduce an isomorphism $A_X\simeq E[M_X]^{\sh}$ from comparisons
on the reference bundles, one needs multiplicativity and a transfer
theorem for each of the four passages. These are additional inputs
about the vacuum and the Hamiltonian space. Each must respect the
grading, the compensating parity and the map from $\momalg$ given on
functions by the spatial moment.

\section{Homogeneous spaces and their character graphs}\label{sec:05-homogeneous}

We retain the conventions of Section~\ref{sec:02-notation}. A character of
the isotropy group gives an extra spatial coordinate if we let its quotient
torus act on the homogeneous space. We prove that the ordinary vacuum agrees with the prescribed
induction over the full spatial moment, including this coordinate. Even a rank-one character can distinguish two identifications
of the underlying Hamiltonian space.

\begin{definition}\label{def:marking}
A \emph{marking} of the ordinary vacuum is a unital $P$-equivariant
isomorphism $A_X\simeq E[M_X]^{\sh}$ of compensated graded algebras
over $\momalg$, where the structural map on the right is $\mu^*$.
\end{definition}

The grading will also be used to recognize the fiber of a Hamiltonian
induction. For this purpose we need the minimizing valuation to respect
the group acting on the fiber.

\begin{lemma}\label{lem:homogeneous-equivariant-minimizer}
Let $S$ be a positive-dimensional affine complex conical symplectic
singularity with vertex $o$ and a contracting grading torus dilating
its symplectic form. Let $J$ be a connected reductive group of
graded automorphisms preserving the line of this form. A Reeb torus
realizing a normalized-volume minimizing valuation at $o$ can be chosen
to commute with both $J$ and the grading torus.
\end{lemma}

\begin{proof}
Let $\sigma_S$ be the symplectic form. The group of graded automorphisms
preserving $\mathbb C\sigma_S$ is linear algebraic. Indeed the sum of
the weight spaces up to the largest degree of a finite homogeneous
generating set is a faithful finite-dimensional representation.
A graded change of coordinates preserves the algebra if it respects
the defining relations. It preserves the form line if the brackets
of all pairs of generators transform by one common scalar.
These conditions are closed in the graded linear group. The grading is central in this group. In its identity
component choose a maximal reductive subgroup $M$ containing $J$ and
the grading. Such a subgroup exists by the Levi decomposition in
characteristic zero, since the product of these commuting reductive
groups is reductive. A maximal torus of $M$ containing the grading
is maximal in the full graded group preserving the form line, since
the unipotent radical contains no torus.

This torus has a contracting cocharacter. The singularity is symplectic
and hence klt. Apply Proposition~\ref{prop:input-mixed-minimizing-torus}
to this good torus and pull back the torus containing it and a
minimizing Reeb vector by the symplectic identification in that
proposition. The extended torus preserves the form line and commutes
with the grading. Maximality therefore puts the Reeb vector in $M$.
Normalize its weight valuation to a fixed positive log discrepancy.
Every element of $M$ preserves the vertex, log discrepancy and
normalized volume. The uniqueness clause of the same proposition then
makes this valuation $M$-invariant. Its centrality clause applied to
the resulting log Fano cone puts the closure of the Reeb flow in $Z(M)$.
\cite[Thms.~2.1, 6.2 and Lem.~7.1]{xu-zhuang-forms}
\end{proof}

\subsection{The regular centralizer and the divisors of the slice}

Let $i\colon H\hookrightarrow G$ be an inclusion of connected complex
reductive groups. Write $Q=\check H$, and for a reductive group $L$
write $\mathfrak c_L$ for its coadjoint quotient, $\kappa_L$ for its
pinned Kostant section and $\mathcal J_L$ for the centralizer of this
section. Compatible maximal tori give
\[
 V=X_*(T_H)\otimes\mathbb C,\qquad
 B_H=V/W_H=\mathfrak c_Q,\qquad j\colon B_H\longrightarrow\mathfrak c_P.
\]
Here and below coadjoint coordinates on a dual torus are cocharacters
of the original torus with complex coefficients. On the ordered regular
semisimple locus the homomorphism
$\nu\colon j^*\mathcal J_P\longrightarrow\mathcal J_Q$
is dual to the inclusion of the two original tori.

For the invariant volume, the actual vacuum is the ring of regular
functions on $(P\times B_H)\times_{B_H}\mathcal J_Q$ invariant under
\begin{equation}\label{eq:homogeneous-transfer}
 (g,b,h)\longmapsto(gv,b,\nu(v)^{-1}h),\qquad
 v\in\mathcal J_P(j(b)).
\end{equation}
Here $P\times B_H$ is the framed Kostant section. The linear spatial
functions on this ring are the entries of
$\operatorname{Ad}_g^*\kappa_P(j(b))$. Indeed the two arc endpoints for
$G/H$ give the correspondence $[\mathrm{Gr}_H/L^+H]\to
[\mathrm{Gr}_G/L^+G]$. Pulling the regular Satake sheaf through this
map computes the endomorphisms of the basic arc. Kostant restriction of
the regular sheaf gives the framed section with the action
\eqref{eq:homogeneous-transfer}. This is
Theorem~\ref{thm:input-homogeneous-whittaker} for a closed connected
reductive subgroup in characteristic zero.
Proposition~\ref{prop:input-hom-transfer-finite-generation} gives a
finitely generated integrally closed domain of global functions for
this transfer, since $i:H\to G$ is a homomorphism of connected
complex reductive groups.
Proposition~\ref{prop:input-hom-whittaker-moment} identifies the
residual action of the symmetric algebra on this multiplicative
presentation. On group factors we use the same
pinned opposition on the regular representation and its Lie operators
when interchanging endpoints.
\cite[Thm.~2.1.2(ii), (2.1.4), (3.1.5), Cor.~3.1.6 and Prop.~5.4.1]{ginzburg-purity}

We shall compare this description with the slice in
Notation~\ref{not:slice}. Put $Y=M_X$, let $F$ denote its fiber over
$1D\in P/D$, and write $\xi\colon F\to\pLie^*$ for the moment in
this frame. Choosing a $D$-equivariant splitting of restriction to
$\mathfrak d^*$ makes $F$ a vector space, by subtracting the lift
of the quadratic moment. Put $\Sigma=\mu^{-1}(\kappa_P(\mathfrak c_P))$.
For a regular covector the set of conjugators to its pinned representative
is a torsor under its regular centralizer. Thus an equivariant
identification of $\Sigma$ with $\mathcal J_Q$ over $B_H$, with action
through $\nu$, identifies both models on regular spatial frames. If
the nonregular preimage in $Y$ has codimension at least two, normality
identifies their rings on the whole spatial Lie dual. One may also
check the identification over the generic points of the base divisors.
We detail this version since a generic torus alone loses integral
information.

\begin{lemma}\label{lem:homogeneous-divisors}
Let $H\subset G$ be connected reductive, with $G/H$ spherical and
connected open Borel stabilizer. Suppose its neutral induction $Y$ has
coisotropic generic orbit, connected generic stabilizer and regular
semisimple generic moment. Identify $Y/\!/P$ with $B_H$ over
$\mathfrak c_P$ for square dilation. Suppose that
\begin{enumerate}[label=(\roman*)]
\item the nonregular moment preimage has codimension at least two,
\item on the ordered complement of the roots of $H$, the map
$F\to B_H$ has surjective differential at spatially regular points
over every generic divisor,
\item at the generic point of each root divisor, on the partial Cartan
$V/\langle s_\alpha\rangle$, the geometric fiber of $\Sigma$ is
reduced and has as many components as the regular centralizer of $Q$
there.
\end{enumerate}
Then the ordinary vacuum of $G/H$ admits a marking.
\end{lemma}

Condition (iii) specifies a group-scheme fiber. Its component count can
be two even for a connected isotropy group.

\begin{proof}
We compare the tori over the ordered Cartan, extend their coordinates at
a reflection wall, and then recover the grading.

\emph{The ordered torus.}
Consider the normalized invariant moment map from $Y$ to $B_H$.
Here $j$ is finite onto its image, by finiteness of the Weyl quotient
on the ambient Cartan. The coisotropic quotient is the normalization
in the relative algebraic closure in $\mathbb C(Y)$, so its geometric
generic fiber is irreducible in characteristic zero.
Proposition~\ref{prop:input-hom-coisotropic-quotient} applies since
$Y$ is smooth affine and irreducible, the neutral moment is positively
homogeneous, and the zero fiber coordinates give the nilpotent $f$.

By generic smoothness this map from a smooth variety is smooth over
a dense open of $B_H$. After ordering the geometric generic Cartan
value every moment in that fiber is conjugate to the same regular
semisimple covector. The fiber is consequently
$P\times^{T_P}\Sigma_{\rm gen}$, with $\Sigma_{\rm gen}$ the fiber
at the pinned covector. The projection to $P/T_P$ is locally a
product on the smooth torus torsor. Thus the pinned fiber is smooth,
and it is irreducible since $T_P$ is connected and cannot permute
its components. At \emph{every} point of this fiber the $\dim V$
ordered base differentials are independent, by smoothness. Their
Hamiltonian fields are infinitesimal spatial torus translations,
by the moment identity. They have rank $\dim V$ and are tangent
to the pinned fiber. The generic coisotropic orbit gives this same
number for its dimension. Every torus orbit there is therefore open.
Irreducibility gives a single orbit. Its stabilizer is the connected
generic stabilizer in the hypothesis, with Lie algebra the annihilator
of $V$. The acting quotient torus is
$T_Q=\operatorname{Hom}(X_*(T_H),\Gm)$ on the actual lattice.
Indeed $X_*(T_H)$ is saturated in $X_*(T_G)$. On the ordered locus
where $H$ is regular the torus action extends across coincidences of
ambient eigenvalues. Indeed, on the spatial regular semisimple locus the
Hamiltonian fields of linear functions of the ordered $b\in V$
are the infinitesimal actions of integral cocharacters of $T_Q$.
They extend regularly on the ordered smooth symplectic slice,
since these linear functions do. For a regular function take its
finite weight expansion on the smaller open. Choose a cocharacter
separating its weights. Each weight component is a polynomial
in the corresponding derivation applied to the original function,
by Lagrange interpolation, so it too extends. This integrates the
fields to the same algebraic $T_Q$-action on the larger open.
Cameral evaluation there gives the map
$j^*\mathcal J_P\to T_Q$. Its action agrees with the spatial
one by density, since the centralizer is smooth over the base.

Choose a rational origin of the generic split torus torsor. Write its
Laurent characters $z^\lambda$ for $\lambda\in X_*(T_H)$. In dual bases
$z_i,b_i$ of torus and base coordinates the symplectic form on the
ordered generic fiber family is
$\sum_i d\log z_i\wedge db_i$ plus a rational basic two-form. This
follows by contraction with the torus vector fields. Its top power is
the cotangent volume. The pinned slice is smooth symplectic by
transversality of the Kostant section to regular orbits. The slice reaches base divisors because the reductive quotient is
surjective and (i) leaves
regular points on every divisorial component. Equidimensionality of
the normalized invariant moment and smoothness in codimension one
hold here. In fact the body contracts, the moment and form have
weight two, and coisotropy identifies the normalized invariant moment
space with the quotient by $P$. For the smoothness assertion one can
first lift the frame to the simply connected derived group and split
off free cotangent tori. In the remaining group lift the projected
central torus by $D/(\ker[D\to Z(P)^0])^0$, using the central
projection on the product cover. Its map on fundamental groups from
the lifted connected stabilizer is onto, so the vector bundle over
the homogeneous base is simply connected. The finite frame covers
are étale and have the same body quotient. These are the hypotheses
of Losev's results for smooth affine conical Hamiltonian varieties.
\cite[Thm.~1.1, Prop.~2.32 and Prop.~5.7]{losev-fibers}

We spell out the divisorial calculation. In a divisorial valuation over
a base uniformizer $t$ the order of the cotangent volume is at least
$\operatorname{ord}(t)-1$, by expanding the logarithmic differentials.
Thus $t$ has order one on a vertical divisor away from reflection
ramification. At a root first take the partial Cartan. Reducedness in
(iii) gives this same assertion downstairs. Adjoining $t$ with
$t^2$ the downstairs parameter gives a single DVR at each generic
component. For an order vector $m$ replace $z$ by $t^{-m}z$, so its
characters are units there. The difference between the symplectic
form and the resulting cotangent form is basic and regular at the
base divisor because the morphism is smooth at the generic component, so
base differentials extend to a basis there. At any other component
the residue then says $d\langle m'-m,b\rangle=0$ along the divisor.
Away from roots the unit characters at a normalized component have
algebraically independent residues, by the top-volume identity.
Consequently the valuation of a Laurent sum is the minimum of its
term orders. If two orders differ, their difference is normal to
a hyperplane, and the local algebra, after splitting off Laurent
coordinates, is $xy=t^w$, with $w$ the width between the extreme
orders in the primitive normal direction. Smoothness forces $w=1$,
and the fiber has a critical point. Hypothesis (ii) excludes it.
Over a root the reflection fixes each ramified valuation and its
residue field. Differences of orders are therefore invariant under
reflection and normal to its wall, hence zero. In both cases there
is a single order vector to remove.

\emph{The integral root model.}
Multiply the rational torus origin by the product of the defining
equations of the base primes to the powers given by these vectors.
There are only finitely many, by taking a lattice basis. Weyl transforms
of the corrected origin now differ by torus-valued units with zero
orders everywhere on $V$, hence by constants. For a simple reflection
its constant is $c/s_\alpha(c)$ at the residue of a component. This
prescribes $c^{\alpha^\vee}$ up to a finite root of unity. The simple
coroots are independent, so these choices extend simultaneously to a
complex torus point by taking roots. At a simply connected primal
rank-one factor choose the residue on its unique component. Dividing
by the resulting constant gives a Weyl-equivariant origin with the
identity sign on that component.

Concretely take the rank-one Levi $L_\alpha=Z_H((\ker\alpha)^0)$,
$L'=L_\alpha/[L_\alpha,L_\alpha]$ and
$L_1=L_\alpha/Z(L_\alpha)^0$. On the finite cover of the dual torus
dual to $L_\alpha\to L'\times L_1$, let $a$ be the character of the
primitive rank-one cocharacter. With $\delta=t^2$ the two invariant
functions
\[
 x=(a+a^{-1})/2,\qquad y=(a-a^{-1})/(2t),\qquad x^2-\delta y^2=1
\]
are integral at each lifted component, since $a$ has residue $\pm1$.
Take the finite lifts over a strict henselization. A lift and its
reflected inverse have the same residue since the coroot character
is fixed there, and differ by a constant in the finite kernel.
The central torus coordinates are units. For $L_1=\SL_2$ the dual
rank-one centralizer uses the positive component at $\delta=0$
(the torus coordinate is the square of the simply connected dual
coordinate). For $L_1=\mathrm{PGL}_2$ use both signs, identified
by the evaluations on $a$ of the group dual to
$X_*(T_{L'\times L_1})/X_*(T_H)$. These descriptions follow also
by writing a commuting matrix $xI+y\left(\begin{smallmatrix}0&1\\
\delta&0\end{smallmatrix}\right)$ of determinant one and performing
the central isogeny. The local comparison is birational. Its differential satisfies
$d\log a\wedge dt=dy\wedge d\delta/(2x)$ along the special fiber.
Both top forms are units, so the Jacobian is a unit. A birational
étale separated morphism to this smooth model is an open immersion.
By (iii) it meets every required component. Hence its functions agree
at every height-one point. A divisor centered in codimension $c>1$ on
the base cannot contribute another order, since in a divisorial
valuation ring the
pullback of a wedge of $c$ parameters vanishing on its center has
order at least $c-1$ in the cotangent volume (at most one normal
logarithmic differential survives). Equivalently use the flat
invariant quotient on the regular frames. Normality now gives the
centralizer-equivariant comparison of functions globally, and (i)
extends it through the nonregular spatial locus. The descended moment
is the conjugate of the pinned covector.

\emph{The grading.}
In these coordinates dilation on the base is square scaling.
The ratio of two dilation actions over that scaling commutes with
the spatial action and is translation on the generic torus. Its
coordinates have order zero on the ordered base because dilation preserves
the finite set of normalized orders at each homogeneous wall.
Units on the complement are constants times powers of the wall
forms, so the ratio is a constant torus cocharacter, Weyl-fixed.
It is a character of $H$, acting on the actual algebra by degree on
components of $\mathrm{Gr}_H$. To see that this character acts
trivially, compare the least degree at a joint label $(U,k)$ with that
at $(U^*,-k)$. These least degrees agree
on the actual algebra, with $U$ a spatial type and $k$ its
cocharacter charge. Inverting an $H$-modification interchanges
the two endpoints, dualizes the Satake label and preserves its
dimension shift. These minima exist by the finite Schubert support
of each Satake test. The same symmetry holds for the neutral
grading. To see it, filter by powers of the ideal of $P/D$. At its
identity frame the normal directions are $S_X$ in degree one and
the highest lines in $\mathfrak d^\perp$ in degrees $j+2$.
A torus commuting with both actions and preserving the moment
preserves the unique closed $P\times\Gm$ orbit $P/D$. After a finite
power its action on that orbit lifts to a centralizing torus of the
normalizer of $D$. It commutes with Arthur because it fixes $f$ and the
diagonal, hence the triple. Compensate by this lift at the identity.
The kernel of the normal moment differential is the symplectic
quotient of the perpendicular to the orbit by its radical. It is
self-dual. Here one may take the weight-zero part of the form for the
torus, since the difference is horizontal for $P$, so at a coisotropic
point every linear interpolation has the same nonzero top power.
The other normal directions are self-dual degree by degree, by the
invariant Lie pairing and self-duality of each Arthur string. Taking
symmetric powers and $D$-invariants against $U$ gives the claimed
symmetry, since the frame contributes the symmetric weight string
of each Arthur representation in $U$. Only finitely many normal
powers contribute in a given degree and spatial type, by positivity
in the fiber. A translation by charge would change the two minima
by $k$ and $-k$, forcing $k=0$ for every occupied label. The
identification respects the compensated parity with the same
Satake endpoint convention.
\end{proof}

\subsection{Passage to primitive graphs}

For a reductive $K$ put $C_K=K/[K,K]$ when $K$ is connected, and
write $q_K$ for the quotient. The flags of $G\times C_K$ are the
flags of $G$. A point of the open flag orbit has stabilizer
$\operatorname{graph}(q_K|_{K\cap {}^gB_G})$ under the graph group.
In particular taking the full graph preserves the connectedness test,
including the finite part of the stabilizer.

We use three operations on the homogeneous centralizer formula.
Products give products of frames, transfer maps and regular
centralizers. For a central torus torsor between homogeneous spaces,
the isotropy groups map isomorphically to each other. Restriction to
the lower spatial group identifies the vacuum algebras. Indeed a lift
of the basic homogeneous modification has a unique torus correction
at its endpoint modulo positive loops. On the Kostant model the
corresponding central frame and its translation cancel. On the
prescribed side the adapted groups upstairs and downstairs have the
same derived roots and differ by the dual torus. To see the coefficient
on its actual lattice, take a common separating cover. Each lifted
color is an irreducible inverse image of multiplicity one. Its movers
and its localization in the adjoint Levi agree since the extra torus
acts on the fiber by translations. Restricting its weight, with its
multiplicity, gives the downstairs coefficient. The neutral body
equations eliminate just the extra central covector. In particular
the larger space, restricted to $P$, retains the extra torus
Hamiltonians as functions.

For removal of a commuting torus $T$ acting on the same homogeneous
space, take charge zero for $\check T$ and set its Lie coordinates
equal to zero. Indeed the $T$-component of a composite modification is
the sum of those of its two factors. The zero component uses the
Grassmannian of the kernel, and removing $T$-equivariance sets its
Chern parameters equal to zero. On each orbit this is the quotient of
$H^*(BL)$ for the connected reductive part $L$ of its arc stabilizer
by the parameters of the torus quotient, a free polynomial
extension after an isogeny. The orbit filtration is even after its
fixed shift, so specialization gives the same operation on the
algebra. Equivalently one can pad the smaller group by a translation
torus and take the kernel of the isotropy character tuple. In the
induction the operation is the zero Hamiltonian reduction by $\check
T$. In the frame its action is free, the moving covector is set to
zero on its Lie algebra, and one divides out its frame. The
Cartan lattice is the projected eigenlattice. On the same separating
cover the parabolic stabilizers have the same images in each adjoint
localization because a lift of an extra torus translation differs there by
the normalizer of the smaller image, and adds only connected
central translations on the homogeneous fiber. In particular a
semisimple-even-sphere localization, whose connected equivariant
automorphism torus is trivial, is unchanged. The two-color
localizations are detected directly by their movers. This gives the
same coefficient with all multiplicities.

\emph{Finite central isogenies.}
Let $G_1\to G_0$ be a finite central isogeny taking $H_1$ onto
$H_0$, with connected open stabilizer on both forms. Put
$P_j=\check G_j$, $Q_j=\check H_j$ and let $p\colon P_0\to P_1$ be
the dual isogeny. For compatible tori write $L_j=X_*(T_{G_j})$
and $N_j=X_*(T_{H_j})$. Then $N_1=L_1\cap N_0$, since
$T_{H_1}$ is the identity component over $T_{H_0}$. In particular
restriction gives a surjection
\[
 K_p=\operatorname{Hom}(L_0/L_1,\Gm)\longrightarrow
 \Delta_H=\operatorname{Hom}(N_0/N_1,\Gm).
\]
On the reduced Grassmannians the isogeny identifies the union of
components whose charges lift. Equivariant cohomology of their
finite stabilizer gerbes agrees over $\mathbb C$ by averaging.
The Satake tests on $L_1$ pull back to the same Schubert closures,
their shifts agree and convolution adds charges. Consequently the
vacuum on form 1 is the invariant subalgebra on form 0. The effective
group is $\Delta_H$. The kernel acts trivially since every occupied
spatial label is congruent modulo coroots to a gauge charge.
On a generic ordered fiber $\Delta_H$ translates the dual gauge
torus faithfully.

Let $D_j$ be the adapted groups. The flags and their preserving
parabolics agree. On the primal finite homogeneous cover the deck
translations lie in the Borel, so the inverse image of a color is
a single color of order one. Invariant valuations extend to the
finite function-field cover, and the connected acting group fixes
each extension. Thus the rational cone and its primitive root-lattice
wall normals agree. The associated root groups and the principal
triple in the passive Levi project under $p$, giving $p(D_0)=D_1$.
A common separating torus torsor identifies the color weights, with
their multiplicities, by restriction. Theorem~\ref{thm:coefficient}
identifies the alternating forms. Thus $dp$ identifies the two
affine-space fibers in Notation~\ref{not:slice}, including their
quadratic moments.

There is an integral component count in this comparison. The images
in $L_0/L_1$ of $N_0$ and of the cocharacters of the open Borel
stabilizer torus are equal. Indeed lifting a unit-circle loop gives
its endpoint in the central kernel of $G_1\to G_0$. For the isotropy
torus the possible endpoints are precisely that kernel in $H_1$.
The two open stabilizers map onto one another with that same kernel,
and their unipotent radicals map isomorphically. Since they are
connected, their maximal tori give every such endpoint as well.
The adapted torus annihilates the projected open stabilizer.
It follows that $K_p\cap D_0$ is the kernel of
$K_p\to\Delta_H$, and $p^{-1}D_1=K_pD_0$ has $|\Delta_H|$
components. The prescribed map on inductions is the pullback of
$P_0/D_0\to P_1/D_1$ and is a free $\Delta_H$ quotient. Taking
invariants therefore gives the marking on form 1 from form 0.

For the converse suppose form 1 has been marked. Let $Z_j$ be the
actual vacuum spectra and $U_j$ their opens on regular spatial
covectors. The open $U_j$ is the smooth contracted product
\eqref{eq:homogeneous-transfer}, and its functions are the whole
vacuum ring. Indeed the regular conjugating frames form a torsor
over the regular spatial covectors with a chosen gauge base value.
Contracting with the affine group $\mathcal J_{Q_j}$ is affine over
this base. On affine principal charts in the regular locus the
construction is already affine, so it gives exactly the indicated
open of the affinization. The rings are normal domains since they
are the regular functions of these smooth integral opens.
The upper ring is integral over the lower by the finite-group
orbit polynomials, and their fraction fields have degree $|\Delta_H|$
by the generic action. Hence $Z_0$ is the normalization of the
finite-type $Z_1$ in this extension and is finite over it.
A boundary divisor $E'$ of $U_j$ in $Z_j$ would give a section of
$\mathcal O_{Z_j}(E')$ outside $\mathcal O(Z_j)$, by affineness.
Such a section is regular on $U_j$, a contradiction. Both boundaries
therefore have codimension at least two.

On $U_0$ the effective action is free. In the regular frame relation
a central change $g\mapsto gk$ can be undone only by its unique
central element $k$ in the spatial centralizer. Its simultaneous
effect on the gauge coordinate is translation by the image of $k$
in $\Delta_H\subset Q_0$. This also holds at nonsemisimple regular
values, since central elements are constant sections of the
centralizer and their images agree on the dense ordered Cartan.
Thus the finite quotient is unramified in codimension one.
The marked target $Z_1$ is smooth. Local dimensions agree by
finiteness and equality of residue transcendence degrees. Purity
of the branch locus, Proposition~\ref{prop:input-mixed-branch-purity},
therefore makes this finite map with normal source and regular target
everywhere étale.
\cite[Tag~0BMB]{stacks}

Over the identity coset of $P_1/D_1$ the marked fiber is affine
space. A finite étale cover of complex affine space splits into
degree-one sheets, by simple connectedness of its analytification.
The $|\Delta_H|$ sheets form a transitive $p^{-1}D_1$-set,
since a union of sheet orbits induces an open and closed subbundle
and $Z_0$ is connected. The identity component $D_0$ fixes every
sheet. The component count above makes it the exact stabilizer of
one sheet. Descent along the $P_0$-frame torsor therefore identifies
$Z_0$ with $P_0\times^{D_0}F_1$, where $F_1$ is the degree-one
sheet identified with the prescribed fiber. This is an isomorphism
over $Z_1$ and hence over the entire Lie moment. The two lifts of
dilation agree at parameter one and have open and closed equalizer
on $\Gm\times Z_0$, by étaleness and separatedness. They coincide
there, giving the compensated grading also in this direction.

These operations suffice for the census. The isotropy $H$ of the
given affine space is reductive. It is connected by
Proposition~\ref{prop:integral-references}. Pass to
$G_0=G_{\rm ad}\times T$, $T=G/G_{\rm der}$, and let $L$ be the
projection of the image $H_0$ to $G_{\rm ad}$. Take the spherical
closure of $L$, the kernel of the normalizer action on its colors,
and denote its identity component by $K$. The normalizer quotient
embeds into a torus by its scalar action on the distinct simple
summands of $\mathbb C[G_{\rm ad}/L]$. Thus $K/L$ is a torus and $K$
is reductive. Translations by $K/L$ preserve the open orbit on
$G_{\rm ad}/L$. Its image orbit has the entire fiber as preimage.
The new flag stabilizer is therefore an extension of a torus by the
old connected stabilizer. The spherical closure is wonderful and
splits into indecomposable factors on disjoint sets of ambient simple
roots. One may equivalently start from the maximal centralizer torus
in Proposition~\ref{prop:integral-references}. Indeed, for a semisimple
isotropy $K_s$ and a maximal torus $S$ of its centralizer, the
connected normalizer of the adjoint image of $K_sS$ is that image.
Indeed after subtracting an inner derivation a normalizing Lie
element centralizes $K_s$ and $S$, hence belongs to $\operatorname{Lie}S$.
The wonderful normalizer and its spherical system for these
reductive subgroups are given by Bravi and Pezzini. \cite[Prop.~2.3 and \S3]{bravi2015}

For use with a nonsimple ambient group, the connected component of
each indecomposable closure satisfies the strict irreducibility
hypothesis. Colors descend along the torus $K/L$ and the finite
color-preserving quotient. Conversely an element of $N(K)$ fixing
the colors normalizes the latter quotient (use the diagonalizable
group $N(K)/K$) and fixes its colors, so belongs to the closure.
It follows that $N(K)^0=K$ on these factors. A local product across
ambient simple ideals would split the connected projected subgroups
in the adjoint product and split their normalizers and colors. This
would split the chosen closure. On passing to a simply connected
semisimple cover, the connected lift is reductive and spherical by
dimension of the open flag orbit and has the same Lie normalizer.
These are precisely Avdeev's hypotheses for a strictly irreducible
affine spherical homogeneous space in a nonsimple simply connected
semisimple group. His symmetric case is the simple diagonal, and his
eight nonsymmetric entries include the one-plane endpoint.
\cite[\S1.4 and Table~1]{avdeev2010}

Here is how to recover the original group from the full graphs of these
factors. Put $K'=K\times T\subset G_0$. Then
$[H_0,H_0]=[K',K']$ since $K/L$ and $T$ are tori. Write
$S'=K'/H_0$ and $v\colon C_{K'}\to S'$ for the induced quotient.
Multiply the product of marked graphs, including the identity graph
of $T$, by the translation period of $S'$. The map
\[
 (g,c,s)\longmapsto(g,v(c)s)
\]
has central torus kernel and takes $(k,q_{K'}(k),1)$ isomorphically
onto $(k,vq_{K'}(k))$. It gives the central torsor just considered.
The lower space is $G_0/H_0$ with an extra commuting $S'$-action.
Remove that action and transfer through the original central isogeny.
Every step uses a single marking with the separate central
coordinates, so this construction imposes a subtorus relation even
when it involves several different factors.

We record the sign convention for a Levi graph. On $A_{G/K}^P=
H^*(BK)$ the linear function of a character $\chi$ is its first
Chern class. On the ordered torus in
\eqref{eq:homogeneous-transfer} its Hamiltonian acts on charge
$\lambda$ with weight $\langle\chi,\lambda\rangle$ because the two
trivializations of the character line at the endpoints differ by
$t^{\langle\chi,\lambda\rangle}$. For a one-dimensional
abelianization the external moment of the independent graph is a
primitive linear function here, up to sign. Indeed its degree is two,
therefore it is linear on the central Lie coordinate. On the generic
ordered torus the action is translation and has integral differential.
Its joint central
kernel with the spatial center is the annihilator of
\[
 \operatorname{im}\bigl(\pi_1(K)\longrightarrow
                 \pi_1(G)\oplus X_*(C_K)\bigr).
\]
For the actual algebra this follows by the component decomposition
of $\mathrm{Gr}_K$, since each component occurs at the dominant translate
of any of its charges. For the induction an element in the spatial
center must belong to the adapted torus to fix the base, and must
annihilate the coefficient weights to fix the fiber. To compute
this kernel, the open Borel orbit has fundamental group
$\operatorname{Hom}(\Xi,\mathbb Z)$, where $\Xi$ is its eigenlattice, by contractibility of the
unipotent directions. Filling the smooth
points of the colors kills their meridians, the homomorphisms
given by their orders on eigenfunctions. The omitted strata have
complex codimension at least two and do not affect this computation.
Thus the quotient is the fundamental group of the homogeneous space.
A central torus point already annihilates orders given by ambient
coroots. At a split root it must also annihilate each of the two
separated weights. At a higher even-sphere localization the same
test uses the individual spin weight. These are exactly the
remaining color orders, with restrictions as in
Theorem~\ref{thm:coefficient}. The homotopy sequence of the
homogeneous quotient identifies this quotient of meridians with
the cokernel on fundamental groups in the display. In particular
the pure external action is faithful, since $K\to C_K$ has
connected kernel and surjects on fundamental groups.
To determine the sign, let $M$ denote a maximal torus of
the open flag stabilizer, and let $\pi$ be the ambient Weyl
quotient. The graph of $dq_K$ on $\operatorname{Lie}M$ annihilates
the adapted torus, since the graph eigencharacters vanish on the
open stabilizer. It annihilates the adapted root spaces as well.
In the Hamiltonian induction before fixing the Slodowy transversal
one may take zero in the coefficient and in the Arthur weight-one
space. For every such toral pair $(v,dq_K(v))$ the covector
$(f+v,dq_K(v))$ has the required restrictions to the adapted Lie
algebra and to the positive Arthur unipotent. Contracting the
nilpotent part by the Arthur cocharacter puts
$(\pi(v),dq_K(v))$ in the joint invariant image. On an unframed
marking this image is given by the transported linear graph
coordinate on the ordered Cartan of $K$, up to an ambient Weyl
translate. The linear space $\operatorname{Lie}M$ is irreducible,
so a single Weyl element suffices for all its points. Finally a
Hamiltonian for a base function on the ordered torus acts by
translation by its differential. This is unchanged by a basic
two-form, as follows by contraction in the cotangent formula in
Lemma~\ref{lem:homogeneous-divisors}. Matching the signed linear
functions matches the external actions on the generic frame and
hence everywhere.
For equal blocks an exchange of the two blocks,
and for a self-opposite omitted node the longest Weyl element
followed by Levi opposition, conjugate the Levi to itself and reverse
this central character. Such a conjugation acts on $G/K$ and carries
the ordered identification with it. For unequal linear blocks of
sizes $p<q$ the sign is forced. The open flag torus in the two blocks
has repeated coordinates $x_1,\ldots,x_p$ and $q-p$ single
coordinates $y_j$, with $2\sum x_i+\sum y_j=0$. The graph records the
sum on the smaller block there. A permutation giving its negative
would have to choose $m_i$ copies of $x_i$ and $n_j$ copies of $y_j$
with $m_i+1=2c$ and $n_j=c$ for all $i,j$. For $c=0$ this is
impossible and for $c=1$ it chooses $q$ places. In odd orthogonal
Siegel rank the coordinates of this torus occur in opposite pairs
with one singleton. Reversing its determinant sum would change the
singleton sign while changing an even number of signs on the pairs,
contrary to the even orthogonal Weyl condition. We give the exceptional
Levi coordinates explicitly below.

\subsection{The polarized entries and the spherical roots}

The following entries determine the semisimple data in the exceptional
and symplectic block comparisons. We determine the central characters
and the actions on the Kostant frames for each embedding below.

\begin{proposition}[Polarized entries of Tang--Wan--Zhang
{\cite[Rem.~5.1 and Tables~8--12, 15--17]{tang2026}}]
\label{prop:homogeneous-table-polarized}
Consider a split homogeneous input $(G,H,1,0)$ in the following list.
Write $T(M)=M\oplus M^*$, and let $\mathrm{std}$ denote the defining
representation of the indicated symplectic group or of $\mathrm{SL}_2$.
The forward entries marked $\mathrm P$ give the following outputs of the
polarized algorithm. The group symbols specify root types up to finite
isogeny and central $\mathrm{GL}_1$ factors, and the type $D$ entries
allow diagram automorphisms. Partitions describe Arthur on the defining
representation. A Levi type denotes the principal Arthur homomorphism
in that Levi.
\[
\begin{array}{c|c|c|c}
 H\subset G & \widehat H'\subset\widehat G & \widehat\iota' & \rho_{\widehat H'}\\ \hline
 \mathrm{Spin}_7\times\mathrm{GL}_1\subset\mathrm{SO}_{10}
 & \mathrm{SL}_2\times\mathrm{SO}_6\subset\mathrm{SO}_{10}
 & (2^2,1^6)& T(\mathrm{HSpin}_6)\\
 D_5\subset E_6 & \mathrm{Sp}_4\subset E_6 & A_3 & 0\\
 E_6\subset E_7 & \mathrm{Sp}_6\subset E_7 & D_4 & T(\mathrm{std})\\
 F_4\subset E_6 & \mathrm{SL}_3\subset E_6 & D_4 & 0\\
 \mathrm{Spin}_9\subset F_4 & \mathrm{SL}_2\subset F_4 & C_3 & 0\\
 \mathrm{SL}_3\subset G_2 & \mathrm{SL}_2\subset G_2 & A_1 & \mathrm{std}\\
 G_2\subset\mathrm{SO}_7 & \mathrm{SL}_2\subset\mathrm{Sp}_6 & (3^2)&0\\
 \mathrm{Spin}_7\subset\mathrm{SO}_9
 & \mathrm{SL}_2\times\mathrm{SL}_2\subset\mathrm{Sp}_8 &(3^2,1^2)&0
\end{array}
\]
In the first row the spin eight and the orthogonal plane give the input
embedding. On the output vector ten the doublets have multiplicity two
and the singletons form the six. The half-spin is a four-dimensional
module on $\mathrm{Spin}_6=\mathrm{SL}_4$.

For the block inclusion
$\mathrm{Sp}_{2a}\times\mathrm{Sp}_{2a+2d}\subset\mathrm{Sp}_{4a+2d}$
with $a\ge1$ and $d\ge0$, the output subgroup is
$\mathrm{Sp}(W)\subset\mathrm{SO}_{4a+2d+1}$, $\dim W=2a$.
The orthogonal vector module restricts to the product of this subgroup
and Arthur as
\[
 (W\otimes\mathbb C^2)\oplus\operatorname{Sym}^{2d}\mathbb C^2 .
\]
The coefficient is $W$ for $d=0$ and zero for $d>0$.
\end{proposition}

\begin{proposition}[Exceptional Hermitian pairs
{\cite[\S6.2, Tables~4--5]{bravi2023},
 \cite[Prop.~2.4 and \S3, cases 18, 22--23]{bravi2015}}]
\label{prop:homogeneous-table-exceptional-levis}
Use Bourbaki numbering and let $G$ be simply connected over $\mathbb C$.
Let $K$ be the connected end Levi of derived type $D_5$ in $E_6$,
or the connected Levi at node $7$ of $E_7$.
Define
\[
\begin{aligned}
 r&=\alpha_1+\alpha_3+\alpha_4+\alpha_5+\alpha_6,&
 s&=2\alpha_2+\alpha_3+2\alpha_4+\alpha_5,\\
 u&=2\alpha_1+\alpha_2+2\alpha_3+2\alpha_4+\alpha_5,&
 v&=\alpha_2+\alpha_3+2(\alpha_4+\alpha_5+\alpha_6).
\end{aligned}
\]
For $E_6/K$ the spherical weight monoid has generators
$\omega_1+\omega_6,\omega_2$ and the simple spherical roots are $r,s$.
For $E_6/K^{\mathrm{der}}$ the generators are $\omega_1,\omega_2,\omega_6$
and the roots are again $r,s$. For $E_7/K$ the generators are
$\omega_1,\omega_6,2\omega_7$ and the roots are $u,v,\alpha_7$.
The restricted systems for the two Levi quotients are $BC_2,C_3$,
respectively, and their spherical systems have root types $B_2,B_3$.
In $E_7$ the normalizer has index two over $K$ and the roots for its
quotient are $u,v,2\alpha_7$.
\end{proposition}

\begin{proposition}[Spin inclusions and the fixed $F_4$
{\cite[\S\S3, 5.1--5.2, Tables~1, 3]{bravi2023}}]
\label{prop:homogeneous-table-spin-and-fixed}
Let $G$ be simply connected over $\mathbb C$, with Bourbaki numbering.
For the following connected inclusions the spherical weight monoid is
freely generated by the middle column. The last column gives the simple
roots in the normalization of Bravi--Gandini.
\[
\begin{array}{c|c|l}
 H\subset G & \text{generators} & \text{roots}\\ \hline
 G_2\subset\mathrm{Spin}_7 & \omega_3 & \alpha_1+2\alpha_2+3\alpha_3\\
 \mathrm{Spin}_7\subset\mathrm{Spin}_9 & \omega_1,\omega_4 &
 \alpha_1+\alpha_2+\alpha_3+\alpha_4,\quad \alpha_2+2\alpha_3+3\alpha_4\\
 F_4\subset E_6 & \omega_1,\omega_6 &
 2\omega_1-\omega_6,\quad 2\omega_6-\omega_1
\end{array}
\]
Here the vector nine restricts to the spin eight and a trivial line,
and $F_4$ is the fixed group of the diagram involution.
\end{proposition}

\begin{proposition}[Exceptional rank-one roots
{\cite[App.~A.3.6--7]{sakellaridis-venkatesh}}]
\label{prop:homogeneous-table-rank-one}
For $\mathrm{Spin}_9\backslash F_4$ and $\mathrm{SL}_3\backslash G_2$
the normalized spherical root $\gamma$ has type $\mathrm T$.
In Bourbaki numbering the pairs consisting of $\gamma$ and the set of
simple nodes of the dual Levi $L(X)$ are respectively
\[
 (\alpha_1+2\alpha_2+3\alpha_3+2\alpha_4,\{1,2,3\}),\qquad
 (2\alpha_1+\alpha_2,\{2\}).
\]
The normalized root and Levi are invariant under finite equivariant
quotients. In either case the rank-one homomorphism into the dual
group commutes with $2\rho_{L(X)}$ and has weight proportional to
$\gamma$.
\end{proposition}

\subsection{The plane and the eight-dimensional spin representation}

\begin{lemma}\label{lem:homogeneous-plane-spin}
In the adjoint group $\mathrm{PSO}_{10}$ let $K$ be the connected
image of $\mathrm{SO}_2\times\mathrm{Spin}_7$ on an orthogonal plane
and the eight-dimensional spin representation. The invariant-volume
period of $K$ admits a marking. If $t$ is a primitive character of
the covering plane torus $\mathrm{SO}_2$, the graph of the descended
primitive character $t^2$ also admits a marking.
\end{lemma}

The oriented Pfaffian detects the plane coordinate on the spatial base.

\begin{proof}
We determine the moving frame, check its two root divisors and recover
the graph character.

\emph{The integral frame.} A general isotropic two-plane is the graph
of an anti-isometry from the orthogonal plane onto a nondegenerate
two-plane in the eight. The first line in the flag makes its
$\mathrm{SO}_2$-fixer a sign. Dividing by the common sign leaves the
pointwise fixer of the two-frame in $\mathrm{Spin}_7$. Fixing the
first unit spinor leaves the octonion automorphism group $G_2$.
The second spinor singles out two complementary idempotents, with
off-diagonal spaces $\mathbb C^3$ and $(\mathbb C^3)^*$. Their
pointwise stabilizer is $\SL_3$ acting on these two spaces.
On the half-spin four-space for the remaining orthogonal six the action is
$3\oplus1$. A flag line $(w,1)$ in a hyperplane $(l,c)$ with
$l(w)=-c\ne0$ fixes $w,l$ and leaves $\SL(\ker l)$. The middle plane
picks a line there. The resulting Borel of $\SL_2$ is connected,
and $22-2=20$ is the dimension of the ambient flag variety.

The polarized data for this embedding have Arthur partition
$(2^2,1^6)$ and a cotangent half-spin of the six. They are the first polarized entry of
Proposition~\ref{prop:homogeneous-table-polarized}, applied to the
split vector-group input with trivial Arthur and zero coefficient.
The central sign acts trivially on the unframed primal quotient.
The two half-spin choices are dual, so their cotangent sums are
isometric by exchanging the two factors and negating one.
Take planes $A,R$ with area forms, a volume four-space $L$, and
$V_6=\bigwedge^2 L$ with its symmetric wedge pairing. Write the vector
ten as $(A\otimes R)\perp V_6$, with Arthur acting on $R$. In
$P=\mathrm{Spin}_{10}$ the full connected adapted subgroup is
$\SL(A)\times\SL(L)$. Indeed the kernel in
$\mathrm{Spin}_4\times\mathrm{Spin}_6$ is the diagonal spin sign,
and the first spin sign is $(-1,-1)$ in $\SL(A)\times\SL(R)$.
It misses $\SL(A)\times1$. The coefficient is $T^*L$.

\emph{The oriented invariant map.} Write $u\in L$, $l\in L^*$,
$a=l(u)/2$, and let $T$ be the action of $ul-l(u)I/4$ on
$V_6$. In the half-vector-trace pairing this is the cotangent moment, since the trace in $\bigwedge^2 L$ is twice the trace pairing on
$\mathfrak{sl}(L)$. Let $D_0\colon A\to V_6$ and define $C_0$ by
$\epsilon(x,C_0w)=(D_0x,w)$, with $\epsilon$ the area form of $A$.
In an Arthur basis the moving covector and its invariants are
\[
 \xi=\begin{pmatrix}0&bI&C_0\\ I&0&0\\0&D_0&T\end{pmatrix},
 \qquad Y_0=C_0D_0,\quad \delta=-\det Y_0,\quad C_0TD_0=kI.
\]
The diagonal blocks follow from restriction to the two Lie factors.
The free blocks are the highest cross terms and the highest
Arthur scalar. The last identity follows from skewness on a plane.
On $l(u)\ne0$, $T$ has eigenspaces $u\wedge\ker l$ and
$\bigwedge^2\ker l$ with eigenvalues $a,-a$. Hence $T^2=a^2I$
everywhere. Elimination in the three rows gives
\[
 p(\zeta)=(\zeta^2-b)(\zeta^2-a^2)-k,\qquad
 \det(\zeta-\xi)=(\zeta^2-a^2)\bigl(p(\zeta)^2-\delta \zeta^2\bigr).
\]
The oriented Pfaffian is $\pm a(ba^2-k)$, with a single sign fixed
by the orientation.

The four coordinates $a,b,k,\delta$ generate the whole invariant
ring. At $a\ne0$ normalize $u,l$ to leave $\SL_3$ on
$V_6=3\oplus3^*$. The two columns of $D_0$ have four pairings, the
entries of a matrix $N$. Put the vectors at the first two basis
vectors and use $[N,0]$ for the covectors. This polynomial section
meets the unique orbit for each invertible $N$. The remaining
$\SL(A)$ acts by congruence, so its invariants are the skew scalar
and the determinant of the symmetric part, respectively proportional
to $k/a$ and $\delta$. For $\delta=c^2\ne0$, diagonalize $Y_0$.
The two resulting isotropic bivectors have nonzero mutual wedge and
give volumes on complementary planes $L_1,L_2\subset L$. Then
\[
 2a=l_1(u_1)+l_2(u_2),\qquad
 2k=c\bigl(l_2(u_2)-l_1(u_1)\bigr)
\]
in a compatible area basis. In particular $a=0$ realizes arbitrary
$b,k$ and arbitrary nonzero $\delta$. No denominator $a$ in a
minimal polynomial expression for an invariant can survive.

In primal Cartan coordinates let $s$ be the plane coordinate and
$\lambda_1,\ldots,\lambda_4$ the four spin half-weights
$(\pm x_1\pm x_2\pm x_3)/2$ with even minus parity. They sum to zero.
The Weyl group permutes them and changes all their signs together.
Writing $e_j$ for their elementary symmetric functions, the required
base is $\mathbb C[s,e_2,e_4,e_3^2]$. Its vector polynomial and
oriented product agree under
\[
 s=\pm a,\qquad e_2=-(b+a^2),\qquad e_4=ba^2-k,\qquad e_3^2=\delta.
\]
The Pfaffian fixes the relative sign, and the substitutions are
polynomially invertible. At a general point the two nonzero
contractions on $L_1,L_2$ leave one connected torus in the
stabilizer. The orbit has dimension $44$ in a variety of dimension
$48$. Its perpendicular is the orbit of the spatial Cartan modulo
this torus. Thus it is coisotropic.

\emph{The short and long root divisors.} On the chart $c\ne0$
the differential to $c,b,l_1(u_1),l_2(u_2)$ is onto unless some
$u_i=l_i=0$. There the entire $\SL(L_i)$ centralizes $\xi$,
which excludes regularity. The loci $u_i=0$ or $l_i=0$ separately
already have codimension two. Away from these loci, for $a\ne0$
the projection of $D_0$ to each $T$-eigenspace is injective, as one sees by contracting
the two plane volumes with $l$ or projecting them modulo $u$, respectively.
In the first case the contractions are independent in $\ker l$, in
the second the two images in $L/\mathbb C u$ are distinct planes.
At $\zeta=\pm a$ this leaves a one-dimensional eigenspace. At
$\zeta\ne0,\pm a$ it is the kernel of $p(\zeta)I-\zeta Y_0$, of dimension at
most one. A zero-primary space when present has dimension two
and contributes the regular centralizer of $\mathfrak{so}_2$.
The same reasoning applies at $a=0,k\ne0$. The intersection $a=k=0$
has codimension two. Thus regularity holds in codimension one on
this chart. The geometric fiber at a general long-root wall is
irreducible after fixing $c$ and choosing the two volume planes
and their contraction levels. A contraction level on a plane is irreducible even at zero.

The short-root divisor is $\delta=0$, since $e_3$ is proportional
to $x_1x_2x_3$. At its geometric generic point $ak\ne0$.
The symmetric part of $N$ varies on the irreducible rank-at-most-one
binary quadratic cone and its skew part is fixed and nonzero.
Every such $N$ is invertible. Consequently the body fiber is
irreducible, by the vector--covector section above. Its general
$Y_0$ is nonzero nilpotent. The roots $\pm a$ are generically simple
and $p(\zeta)I-\zeta Y_0$ has kernel of dimension one at every other
eigenvalue. Thus this divisor too contains a dense open of regular
points. Flatness and generic reducedness follow from the invariant
moment theorem used in Lemma~\ref{lem:homogeneous-divisors}, since
$P$ is simply connected and the inducing group connected. Passing
from a body point to a pinned point introduces a torsor of regular
centralizers. Its component group on the wall is dual to the
saturation quotient of the root lattice of its semisimple
centralizer, since the centralizer of its regular unipotent
is its center
times a connected unipotent group. For a long root there is one
disjoint-pair vector root, for a short root two, both supported off
the plane coordinate. These span saturated lattices in the
$\mathrm{Spin}_{10}$ weight lattice, since a vector there with
first coordinate zero is integral. Thus each pinned fiber has one
component. The primal derived group $\mathrm{Spin}_7$ has primitive
coroots, giving one component also in $\mathcal J_Q$ (a half-coroot
in an adjoint rank-one quotient has a nontrivial isogeny sign).
Lemma~\ref{lem:homogeneous-divisors} applies.

\emph{The character on the true group.} We have
$K=(\mathrm{SO}_2\times\mathrm{Spin}_7)/\langle(-1,-1)\rangle$,
so $q_K=t^2$. A primitive loop lifts to a path ending in $-I$ in
$\mathrm{SO}_{10}$. Its class in $\pi_1(\mathrm{PSO}_{10})$ has order
four because twice the all-half coweight has odd integral sum and four times
has even sum. Since the kernel of $q_K$ is simply connected,
the image under $q_K$ of loops trivial in the ambient group is
$4\mathbb Z$. The two external actions on the unframed comparison
therefore agree on $\mu_4$, where both are represented by the same
spatial central action. The actions are faithful and inversion acts
nontrivially on $\mu_4$. This fixes the sign of the primitive
external moment and proves the graph assertion.
\end{proof}

\subsection{The two exceptional Levi graphs}

\begin{lemma}\label{lem:homogeneous-exceptional-levis}
Let $K$ be the end Levi of type $D_5$ in adjoint $E_6$, or the Levi
of type $E_6$ in adjoint $E_7$. The invariant-volume period and the
graph of $K\to C_K$ admit markings. The degrees of their unframed
invariant Cartan maps are $27$ and $56$, respectively.
\end{lemma}

The two comparisons use the same symplectic pencil. The two vectors
in that pencil enter the spatial moment in different degrees.

\begin{proof}
We compute the full invariant quotient, identify its map to the
spatial base, and compare its divisors and primitive character.

\emph{The independently prescribed pencil.} Number the horizontal
chain $1,3,4,5,6$ (followed by $7$), with $2$ on $4$. For the
connected Levi the eigenmonoid generators are respectively
$\omega_1+\omega_6,\omega_2$ and $\omega_1,\omega_6,2\omega_7$.
The first span is saturated even in the weight lattice. In the second
span $\omega_7$ has order two modulo roots. Both eigenlattices are
therefore saturated in the adjoint character lattice. In $E_6$ the two spherical roots in
the table are $(\omega_1+\omega_6)-\omega_2$ and
$2\omega_2-(\omega_1+\omega_6)$. In $E_7$ the three are
$2\omega_1-\omega_6$, $2\omega_6-2\omega_7-\omega_1$ and
$2\omega_7-\omega_6$. Each change of basis from the monoid
generators is unimodular. These are the simple coroot directions
of the adapted group.
With these lattices they give $D=\mathrm{Sp}(U)$ with $\dim U=2n$,
$n=2,3$. The passive diagrams are $A_3$ on $3,4,5$ and $D_4$ on
$2,3,4,5$. In the first there is no even-sphere color. In the second
the two colors moved by $7$ are the pullbacks of the Schubert divisors
of the two opposite flags. Interchanging the flags exchanges them.
Each valuation is half the restricted coroot and has dominant
translate the standard weight. The separated coefficient is $T^*U$.
Here Proposition~\ref{prop:homogeneous-table-exceptional-levis}
gives the monoids on the simply connected covers for the connected
Levis. At node $7$ this uses the spherical root $\alpha_7$ of the
connected subgroup. Its double occurs on passage to the normalizer.
Proposition~\ref{prop:homogeneous-table-polarized} gives the underlying
semisimple coefficient for these split inputs with trivial initial
Arthur and zero coefficient.

Write $V_j=\Sym^j\mathbb C^2$ for an Arthur string and
$U_0=\bigwedge^2_0 U$. The decompositions of the spatial Lie algebra
under $D$ and Arthur are
\[
\begin{aligned}
 E_6:\ & (\mathfrak{sp}(U)\oplus\mathbb C)V_0
          \oplus V_2\oplus V_6\oplus U_0 V_4\oplus (U\oplus U)V_3,\\
 E_7:\ & \mathfrak{sp}(U)V_0\oplus V_2\oplus V_{10}\oplus U_0 V_6 .
\end{aligned}
\]
Juxtaposition here denotes tensor product. For the first calculation
restrict the horizontal $A_5$ to $\mathbb C^6=V_3\oplus\mathbb C^2$.
Expanding its traceless endomorphisms, the commuting $A_1$ and
$\bigwedge^3\mathbb C^6\otimes\mathbb C^2$ gives the displayed
multiplicities. The scalar cocharacter $c_0$ of weights $1,-2$
on the four and two slots, up to inversion, gives opposite charges
$-3,+3$ on the two $U$'s. For the second calculation the three roots
orthogonal to the passive $D_4$, up to sign, are
$e_5-e_6,e_5+e_6,e_7-e_8$ in the $E_8$ coordinates perpendicular
to $e_7+e_8$. Each triality eight tensored with a different pair
of their doublets occurs once in addition to the four adjoints.
Each eight restricts to $V_6\oplus1$. The three doublets together
are $U$. Their simultaneous central sign is nontrivial in spatial
$E_7$, since $e_5+(e_7-e_8)/2$ is outside the $E_8$ lattice. In
$E_6$ the displayed standard multiplicities already detect the
center of $\mathrm{Sp}_4$.

Consequently the body consists of a traceless symplectic-self-adjoint
operator $Z$ on $U$, two vectors $u,v$ and independent scalars.
The grades of $Z,u,v$ are $6,5,5$ with scalar grades $2,4,8$ in
$E_6$, and $8,1,1$ with scalar grades $4,12$ in $E_7$. The
$\mathfrak{sp}(U)$ block is respectively zero and the cotangent
moment. Write $\omega$ for the alternating form on $U$.

\emph{The invariant quotient.} Put
\[
 p(t)=\frac{\operatorname{Pf}(\omega(t-Z))}
                 {\operatorname{Pf}(\omega)},\qquad
 m_j=\omega(u,Z^jv)\quad(0\le j<n).
\]
The monic $p$ has vanishing trace coefficient and $p^2=\det(t-Z)$.
Over its distinct roots the primary spaces are symplectic planes,
and a self-adjoint endomorphism on a symplectic plane is scalar.
It follows by density that $p(Z)=0$ everywhere. This relation
determines $m_j$ for $j\ge n$ by recurrence. To construct a section
over every monic $p$ of this form, put $R=\mathbb C[t]/p$ and let
$\tau$ take the coefficient of $t^{n-1}$. Its pairing $\tau(xy)$
is perfect since its matrix in opposite polynomial bases is triangular
with unit diagonal. Choose $w\in R$ by $\tau(t^jw)=m_j$, and take
\[
 U=R\oplus R,\qquad \omega(x,y)=\tau(x_1y_2-x_2y_1),\qquad
 Z=t,\qquad u=(1,0),\qquad v=(0,w).
\]
Using the $\tau$-dual basis in the second summand makes this a
polynomial section in a fixed symplectic space. For
$h=\det(m_{i+j})_{0\le i,j<n}\ne0$ the $Z^iu,Z^jv$ form a basis
with known Gram matrix and known operator. Thus these parameters
specify one free orbit, and restriction to the section proves that
the scalars, the coefficients of $p$ and the $m_j$ freely generate
the entire invariant ring.

The free orbit gives a submersive generic spatial moment, and
$\dim F-\dim D=\operatorname{rk} P$. The generic orbit in $Y$ is
therefore coisotropic. For this smooth conical Hamiltonian variety
Losev's normalized Cartan description used above identifies its
quotient over $\mathfrak c_P$ with the full spatial Cartan modulo
a subgroup $\Pi$ of the spatial Weyl group. Half the degrees of
the generators just computed are
\[
 (1,2,4,5,6,8),\qquad (1,2,5,6,8,9,12).
\]
The leading pole of the Weyl average of $1/\det(1-tw)$ gives
$|\Pi|=1920,51840$, respectively. A fixed linear form puts $\Pi$
in the stabilizer of a nonzero real Cartan point, hence in a proper
parabolic Weyl subgroup. In $E_6$ only the two conjugate $D_5$
deletions have order at least $1920$ (the others have orders
$720,240,72$). In $E_7$ only the $E_6$ deletion reaches $51840$,
the next largest having order $23040$. Equality identifies the actual
Levi Weyl quotient over $\mathfrak c_P$, of index $27$ or $56$.

\emph{The divisors.} On $h\ne0$ the section and its single orbit
give full differential rank. On the distinct-root chart, write
$u_i,v_i$ for the plane components at $\lambda_i$. Then
$m_j=\sum_i\lambda_i^j\omega(u_i,v_i)$. Vandermonde inversion
gives full rank unless $u_i=v_i=0$ for some $i$. The whole
$\SL_2$ of that plane then centralizes the moment. The two exceptional
equations $h=0$ and $\operatorname{disc}p=0$ have no common divisor,
since $w=1$ makes the Hankel form perfect for every $p$. Thus a
spatially regular critical point has image in codimension at least
two. The invariant quotient is flat by equidimensionality and
smoothness of source and base. At a general point of every divisor
the stabilizer has dimension at most one. Indeed, on $h\ne0$ it is trivial.
On the distinct-root chart collinearity in a single pair leaves a
one-dimensional unipotent, and two collinear pairs or one zero pair
impose at least two independent conditions. On such a divisor the
rank of the moment differential restricted to its tangent hyperplane
is at least $\dim P-2$. The nonregular Lie locus has codimension
three, since for semisimple centralizer of derived rank $j\ge1$ the
semisimple parameter has dimension $\operatorname{rk}P-j$, and a
nonregular orbit has dimension at most $\dim P-\operatorname{rk}P-2$.
There are finitely many nilpotent types. No divisor therefore maps
into the nonregular Lie locus.

At a generic Levi root the ambient centralizing root lattice is
generated by that primitive root and is saturated (pair its coroot
with an adjacent simple root). The centralizer transporting the
regular frame is connected. The wall has one prime in the body because any irreducible factor of the pullback of its equation is invariant
under the connected semisimple $D$, so a factorization would already
factor the irreducible equation in the invariant ring. To pass to the
geometric generic fiber, the regular part of the ordered wall embeds
in the two-sign model in Lemma~\ref{lem:homogeneous-divisors}.
Its labels $+1,-1$, when distinct, are rational over the generic
wall after ordering the transverse roots. On returning to the
unordered wall its normalizer can exchange a root with its negative,
which inverts a sign, or conjugate its central torus. Both fix each
sign. Spatial frame translation cannot interchange the signs, since
the relevant root lies in the ambient centralizing root lattice.
Thus two reached signs would give two distinct body primes.
The single prime is generically reduced by the simply connected
conical invariant moment theorem. The connected derived Levi has
primitive coroots on the actual lattice. The required count is one,
as in the preceding proof. This proves the unframed comparison.

\emph{The primitive graph coordinates.}
To fix the sheet in this Cartan identification order the complementary
Lagrangians $\mathbb C[Z]u,\mathbb C[Z]v$ on $h\ne0$. Let
$\gamma$ act on them by $t,t^{-1}$. In $E_7$ it centralizes the
moment and has simple evaluations zero except for $2$ at $7$.
In $E_6$ orient $c_0$ to have value $3$ at the chosen end $i$.
Then $3\gamma+c_0$ in additive cocharacter notation fixes the
two moving vectors of $c_0$-charges $-3,+3$. Its only nonzero
simple evaluation is $6$ at $i$. Conjugating the ordered
Lagrangians to the standard pair therefore puts the body
in the based omitted-node Levi. The residual change of frame
centralizes this cocharacter. The resulting rational map to the Levi
Cartan quotient extends on the whole body by its normality and
finiteness of the Levi quotient over $\mathfrak c_P$. Its graded
coordinate injection is an isomorphism by the degrees above.

At the $E_6$ end the primitive adjoint Levi character is $3\omega_i$.
On the simply connected graph the two extremal minuscule lines have
left weights $\omega_{i^*},\omega_i$ and charges $+1,-1$.
A weight $A\omega_i+B\omega_2+C\omega_{i^*}$ has charge $C-A$.
Descent requires $3\mid C-A$ and gives external charge $(C-A)/3$.
Since $6\omega_i^\vee=3\gamma+c_0$ and the little moment is zero,
the external covector is $\langle\xi,c_0\rangle/2$. At the $E_7$
node the primitive character is $2\omega_7$. The ratio of the two
extremal-line evaluations has orders $+1,-1$ on the distinct
Schubert colors and charge two on the simply connected form. It
descends to a primitive external character on the adjoint graph.
The two standard summands thus carry opposite primitive charges.
The external moment is $\omega(v,u)$, the evaluation on
$\gamma=2\omega_7^\vee$. These are evaluations of the
ordered primal characters on the same Cartan as in
\eqref{eq:homogeneous-transfer}. Their Hamiltonian translations
agree on the generic torus, hence on the full model by density. This
gives both graph markings, including on the discriminant.
\end{proof}

\subsection{The families with trivial Arthur homomorphism}

The connectedness of flag stabilizers will enter both the rank-one
spherical-function formula and the passage to a centralizer.

\begin{lemma}\label{lem:homogeneous-fixed-flags}
Let $H\subset G$ be connected complex reductive groups. Suppose $H$
has an open orbit with connected stabilizer on the flag variety of
$G$. For every torus $S\subset H$, the group $Z_H(S)$ has finitely
many orbits on the flag variety of $Z_G(S)$, all with connected
stabilizers.
\end{lemma}

\begin{proof}
We propagate connectedness across the minimal parabolic projections,
then take $S$-invariants in the tangent spaces to the resulting orbits.

\emph{Stabilizers of full flags.}
Let $Y$ be an open
$H$-stable union of finitely many orbits with connected stabilizers.
For a simple root $\alpha$, write $\pi_\alpha$ for the projection to
partial flags for the minimal parabolic of $\alpha$. At
$y\in\pi_\alpha(Y)$ the fiber
is a projective line. Its intersection with $Y$ is open and consists
of finitely many $H_y$-orbits, since each $H$-orbit meets the fiber
in at most one $H_y$-orbit. Thus $H_y$ has an open orbit on the
line. Both that orbit and its point stabilizer are connected, so
$H_y$ is connected. It fixes each point of the finite complement.
Consequently the open set $\pi_\alpha^{-1}\pi_\alpha(Y)$ also has
finitely many $H$-orbits with connected stabilizers. Start with the
given open orbit and apply these projections along a reduced expression
of the longest Weyl element. The product of the corresponding minimal
parabolics is $G$ by the Bruhat decomposition. Hence the resulting
open set is the entire flag variety.

\emph{Stabilizers of fixed flags.}
On each of these $H$-orbits let $z$ be an $S$-fixed flag. Taking
$S$-invariants in the tangent surjection from $\operatorname{Lie}H$
onto $T_z(Hz)$ shows that $T_z(Z_H(S)z)=T_z((Hz)^S)$.
Thus every $Z_H(S)$-orbit in $(Hz)^S$ is open, and there are
finitely many since the fixed locus is of finite type. The group
$H_z$ is connected, solvable and contains $S$. Choose a maximal
torus of $H_z$ containing $S$. Its product with the $S$-fixed
subgroup of the unipotent radical is $Z_{H_z}(S)$, the new
stabilizer. It is connected since exponential identifies the fixed
unipotent subgroup with its invariant Lie subspace. For any Borel
$B$ containing $S$, the flags of $Z_G(S)$ embed in the $S$-fixed
flags by $g(B\cap Z_G(S))\mapsto gB$. Their image is $Z_H(S)$-stable,
which proves the assertion.
\end{proof}

Suppose the parabolic preserving the open orbit is a Borel. This
condition is unchanged by the graph torsor. We give the recognition
in this case, including how the vacuum multiplication is recovered.
For a cocharacter $v$ put
\[
 d_L(v)=\sum_{\alpha\in\Phi_L^+}|\alpha(v)|,\qquad
 \delta_H(v)=d_G(iv)-2d_H(v),\qquad \theta(v)=(iv)^{G,+}.
\]
Here $i$ is the torus inclusion and the superscript means the dominant
representative. The unipotent radical of an adapted Borel acts freely
at an open point. The transversality criterion
of Benoist and Kobayashi for a reductive subalgebra of a complex
semisimple Lie algebra gives
$\rho_{\mathfrak h}\le\rho_{\mathfrak g/\mathfrak h}$ in this
situation. Project first to the semisimple ambient Lie algebra. Both central kernels have only zero weights, and a nilpotent
element in the projected intersection with a maximal unipotent
lifts by taking the nilpotent Jordan part. On a real cocharacter
each opposite pair of roots contributes its absolute value.
The criterion gives exactly $2d_H(v)\le d_G(iv)$.
\cite[Thm.~1.6 and Prop.~2.10]{benoist-kobayashi-iv}

\emph{The base and its cotangent directions.}
Filter the homogeneous Satake correspondence by $H$-Schubert orbits.
For a dominant test $\lambda$ the orbit of dominant $v$ contributes
\[
 z^{\delta_H(v)}K_{\lambda,\theta(v)}(z^2)
             \operatorname{Hilb}\bigl(H^*(BZ_H(v)),z\bigr).
\]
The orbit dimension is $d_H(v)$, the top stalk shift for its ambient
label is $d_G(iv)$, and the lower stalks are given by the
Lusztig--Kato polynomial $K$ for the ambient reductive root datum.
\cite[Thms.~2.5, 2.7]{bf-stalks}
Each summand has a single parity for
this test, so there are no differentials. In degrees zero and one
one therefore counts the integral $v$ with $\theta(v)=\lambda$ and
$\delta_H(v)=0,1$, respectively. To prove transitivity on the
degree-zero spectrum we split the maps to the basic arc that occur
in the multiplication. Put $p_V=T_V\star\arcobj$. The Schubert
formula is nonnegative in degree for every representation. Satake
rigidity gives
\[
 \operatorname{Hom}(p_V,p_V[j])=
 \operatorname{Hom}(p_{V^\vee\otimes V},\arcobj[j])=0
 \quad(j<0).
\]
We place the basic arc in perverse degree zero using the invariant
volume. For irreducible $V$ the convolution incidence is a twisted
product over the irreducible Schubert closure with smooth irreducible
fiber $L^+X$ and is therefore irreducible. In an input frame the coefficient is
the Schubert intersection complex times the shifted constant line of
the arc fiber. On an output chart the condition that the modified arc
is integral imposes finitely many equations in Laurent coefficients.
Keeping those coefficients gives a closed incidence in the Schubert
closure times the finite chart, projective over that chart. Proper base
change computes $p_V$ there. The input and output dimension sections
differ by a locally constant integer. Indeed a change of input frame
by a positive loop preserves the volume dimension section, and a
smooth refinement on the output shifts its source and target offsets
by the same relative dimension. The difference is constant on the
irreducible incidence. The middle extension in the input frames
therefore gives intersection complexes with one perverse center
$c_V$ on all the projective models, including the Satake shift.

The Schubert closure has an $L^+G$-linearized ample line bundle.
Indeed a faithful closed matrix representation maps its lattices,
between fixed power bounds, to a finite Grassmannian. Equality of two
image lattices tests membership of their relative frame in $L^+G$, so
the projective map is quasi-finite and hence finite onto its image.
The pullback of the Pl\"ucker line is ample and the action on the
bounded lattice quotient linearizes it. On the incidence this line
is relatively ample. Its first Chern class induces a single
equivariant morphism $h:p_V\to p_V[2]$. For every $a\geq 0$ the map
\[
 h^a:{}^pH^{c_V-a}(p_V)\longrightarrow{}^pH^{c_V+a}(p_V)
\]
is an isomorphism by relative hard Lefschetz on the finite charts,
which detect isomorphisms. The bounded $t$-structure clause of
Theorem~\ref{thm:input-chart-decomposition}, applied to $p_V[c_V]$
and $h$, now splits $p_V$ into its shifted perverse cohomology in the
equivariant category. If the two pieces at $c_V\pm a$ were nonzero
for $a>0$, projection to the piece at $c_V+a$, followed by the inverse
Lefschetz isomorphism and inclusion of its partner in $p_V[-2a]$,
would contradict the negative self-Hom vanishing.
\cite[Thm.~2.1.2 and Cor.~2.2.1]{dc-semisimples}
\cite[\S2.2, (10)--(11)]{dcm-lefschetz}

It remains to split maps in the equivariant perverse heart. Let
$\mathcal E$ be a perverse coefficient of $p_V$. Its pullback with the
perverse dimension shift on each finite chart is semisimple by the
projective decomposition theorem. Adding finitely many affine
coordinates to such a chart preserves the length, since smooth
perverse pullback preserves middle extensions and the affine fibers
leave the fundamental group of the open stratum unchanged. Every
strict subquotient is detected on a chart, so the sum of the lengths
on a finite chart cover bounds the equivariant length.
\cite[Thm.~6.2.5]{beilinson1982}

The geometric generic point of each maximal support
component belongs to a spherical loop orbit open in its closure.
That orbit is dense in the component by invariance. Remove the
boundaries of these dense orbits, and write $\iota$ for the inclusion
of the resulting closed complement in the support. The orbit and
boundary inclusions are of finite presentation by
Theorems~\ref{thm:input-spherical-orbits}
and~\ref{thm:input-placid-orbit-closures}. On each open orbit an
equivariant local system is a representation of the component group
of its stabilizer. At finite precision the action factors through the
components of an algebraic jet image, a finite group, so these local
systems are semisimple over $\mathbb C$.
\cite[Thm.~2.3.5 and Prop.~2.3.7]{sakellaridis-wang}
\cite[Thms.~35--36 and Rem.~37]{chen-yi}

The largest boundary subobject and quotient are the outer terms of
the canonical equivariant composite
\[
 {}^pH^0(\iota_*\iota^!\mathcal E)\ \longrightarrow\
 \mathcal E\ \longrightarrow\ {}^pH^0(\iota_*\iota^*\mathcal E).
\]
On the finite charts, smooth perverse pullback and closed base change
identify this composite with the identity on the boundary summands.
A simple summand meeting the open has zero boundary subobject and
quotient. The composite is therefore an isomorphism equivariantly.
Its inverse gives a retraction onto the boundary subobject. The
complement is the intermediate extension of the semisimple open
restriction. The boundary retract is again semisimple on the charts
and has smaller length. Induction proves equivariant semisimplicity.
For a degree-zero type the two endpoint formulas give nonzero maps
from $p_V$ to the simple basic arc and back. Since only the shift
$[-c_V]$ occurs, vanishing of negative Ext in the heart gives both
$c_V\geq0$ and $c_V\leq0$. Every nonzero equivariant map from $p_V$
to the basic arc is consequently a split epimorphism there.

A nonzero $P$-stable ideal in degree zero contains a simple
submodule $V$. Its inclusion corresponds to a nonzero map
$f:p_V\to\arcobj$. Choose the equivariant section
$s:\arcobj\to p_V$ just proved to exist. By rigidity $s$ supplies
a map $V^\vee\to A_X^0$. Multiplying the two coefficient maps
after coevaluation gives $f\circ s=1_{\arcobj}$, since internal
endomorphisms multiply by composition. Thus the ideal contains
the unit. The ring $A_X^0$ is a domain and, by nonnegativity,
the quotient of the finitely generated $A_X$ by its positive
degrees. In its affine spectrum a proper orbit closure, or the
nonempty complement of an open orbit, would have a nonzero proper
invariant ideal. The spectrum is therefore homogeneous.

\emph{The constant Schubert coefficient.}
We identify the weight monoid of this homogeneous base on the actual
lattice. Choose split forms of the two groups over
$\overline{\mathbb Q}$. Theorem~\ref{thm:input-conjugacy-descent}
gives a conjugate inclusion over that field, since both groups are
connected reductive and the extension has characteristic zero.
Choose the adapted tori, colors and an open point $x_0$ there.
These finite-type data spread after a finite number-field extension
and removal of finitely many places.
\cite[Thm.~6.3 and Rem.~6.4]{brion-rigidity}

At such a place write $q$ for the residue cardinality,
$F_{\mathfrak l}$ for the local field, $\cO_{\mathfrak l}$ for its
integer ring and $\varpi$ for a uniformizer. Let
$K_G=G(\cO_{\mathfrak l})$ and $K_H=H(\cO_{\mathfrak l})$ be the
two hyperspecials.
Give each hyperspecial volume one. For the inverse normalized Satake
test $f_{\lambda,q}$ of the character of $V_\lambda$, its coefficient
at the basic orbit in $H\backslash G$ is
\[
 \begin{aligned}
 b_{0,q}
 &=\int_{H(F_{\mathfrak l})} f_{\lambda,q}(h)\,dh\\
 &=\sum_{v\ {\rm dominant}}
 q^{-\delta_H(v)/2}K_{\lambda,\theta(v)}(q^{-1})
 \frac{\sum_{w\in W_H}q^{-\ell(w)}}
      {\sum_{w\in W_{Z_H(v)}}q^{-\ell(w)}} .
 \end{aligned}
\]
After conjugating $H$, take the adapted point $x_0$ to be the identity
coset. Then $x_0g\in x_0K_G$ means $g\in H(F_{\mathfrak l})K_G$, and
$H(F_{\mathfrak l})\cap K_G=K_H$. Proposition~\ref{prop:input-mixed-inverse-satake}
gives the test value on the ambient double coset. The volume of
$K_H\varpi^vK_H$ is $q^{d_H(v)}$ times the displayed flag factor.
Reduction to the parabolic of $v$ counts its Bruhat cells and the
deeper root subgroups provide the remaining power of $q$.
\cite[Thm.~1.9.1]{casselman-cely-hales}
With the invariant volume in the basic-vector pairing one multiplies
$b_{0,q}$ by $q^{\dim H}/|H(\mathbb F_q)|$. To see the normalization,
the basic orbit has quotient measure, and a smooth integral gauge
model with differential volume has mass
$|H(\mathbb F_q)|/q^{\dim H}$ on its hyperspecial. Equivalently,
writing $u=q^{-1}$ and $P_W(u)=\sum_{w\in W}u^{\ell(w)}$, this
mass is $(1-u)^{\operatorname{rk} H}P_{W_H}(u)$ by the Bruhat
decomposition. Its reciprocal times the flag factor is
\[
 \frac{1}{(1-u)^{\operatorname{rk}H}P_{W_{Z_H(v)}}(u)}
 =\operatorname{Hilb}\bigl(H^*(BZ_H(v)),q^{-1/2}\bigr).
\]
Thus the basic pairing agrees term by term with the Schubert sum
at $z=q^{-1/2}$, with the same integral charges and the same
half-density shift. The extra mass tends to one.
Only finitely many charges occur at fixed $\lambda$. The flag factor
tends to one and $K_{\lambda,\theta}(0)$ is one exactly when
$\theta=\lambda$ and zero otherwise. Since $\delta_H\ge0$, the
limit is the number of integral dominant $v$ with
$\theta(v)=\lambda$ and $\delta_H(v)=0$. These are precisely the
degree-zero terms of the Betti stalk polynomial.

We compute the same limit by evaluating spherical functions. First
use an ambient group with simply connected derived group. Our affine
homogeneous space has a split number-field model with invariant
measure. After omitting finitely many places, the open Borel orbit is
smooth over $\cO_{\mathfrak l}$ with homogeneous special fiber and
integral base point $x_0$. Restriction gives its invariant measure.
At the good unramified completions, of characteristic zero, the
integral rank-one models and the Cartan and Iwahori axioms hold by
the almost-all-places assertion for split global models. In
particular the antidominant torus representatives exhaust the
$K_G$-orbits and $xI\subset xB_G(\cO_{\mathfrak l})$ on these
representatives, for $I$ the inverse image of the residue Borel
in $K_G$. The kernel of the map from the split maximal torus to the
adapted torus is a connected split torus, so the map is surjective
on rational and integral points. Thus the open Borel orbit is a
single rational orbit and each integral Cartan label gives a single
$K_G$-orbit. By Lemma~\ref{lem:homogeneous-fixed-flags} with the
trivial torus, all geometric flag stabilizers in $H$ are connected.
The corresponding Borel stabilizers on $H\backslash G$ thus have
subtori as their images in the Cartan. Their annihilator lattices of
eigencharacters are saturated on every maximal-rank orbit. A type-N
rank-one quotient by the torus normalizer would have twice the root
as an eigencharacter while the root itself is absent. The root is
trivial on the parabolic radical, so an eigenfunction of that weight
would descend to the rank-one quotient. This excludes type N.
\cite[\S1.7 and Axioms~2.2.1, 2.4.1--2.4.2]{sakellaridis-spherical-functions}

We check the support hypothesis on the reductive census.
Proposition~\ref{prop:input-mixed-root-support} leaves only a full
$F_4$ or $G_2$ diagram as a possible nonclassical support. The
$F_4$ row of the root table has a passive node. For a $G_2$ factor
the strictly irreducible nonsymmetric product list has only classical
ambient factors, and in a diagonal the two nodes of a spherical root
belong to different factors. In simple $G_2$ the wonderful reductive
list has the $A_1\times A_1$ row, whose two rays are supported on
individual nodes, and the $A_2$ row with its finite normalizer.
The latter ray has the passive node $2$ by
Proposition~\ref{prop:homogeneous-table-rank-one}. Central changes
of form and passage to the connected subgroup preserve the rational
rays as in the primitive reduction. This checks classical support
also when applying the calculation to a reduced reductive pair.
\cite[Table~1 and Prop.~5.4]{knop-schalke}
\cite[\S3, cases~30, 40--41]{bravi2015}
\cite[\S1.4, Table~1]{avdeev2010}

Let $z_0$ be a generic unramified parameter in the adapted dual
torus and $\Omega_{z_0,q}$ its spherical eigenfunction. Since
$P(X)=B_G$, the Levi is a torus, the modulus $\delta_{(X)}$ of its
Borel is one, and the Hecke eigencharacter is evaluated at $z_0$.
For an integral antidominant valuation $\tau$ put
$x_\tau=x_0\tau(\varpi)$ in the adapted torus slice. Write $W_D$ for
the Weyl group of $D$. Apply Proposition~\ref{prop:input-pointwise-weyl}
at $x_\tau K_G$ and divide by its formula at $x_0 K_G$. This gives
\[
 \Phi_{\tau,q}(z_0):=
 \delta_{P(X)}^{1/2}(x_\tau)
       \frac{\Omega_{z_0,q}(x_\tau)}{\Omega_{z_0,q}(x_0)}
 =\frac{\sum_{w\in W_D} B_{w,q}(z_0)e^\tau(wz_0)}
        {\sum_{w\in W_D} B_{w,q}(z_0)} .
\]
Here $\delta_{P(X)}$ is the parabolic modulus and $B_{1,q}=1$.
For a simple dual root $\beta$ of type G the reflection factor is
\[
 B_{s_\beta,q}=-e^\beta
       \frac{1-q^{-c}e^{-\beta}}{1-q^{-c}e^\beta}.
\]
The exponent $c$ pairs $\rho_{P(X)}=\rho_G$, the half-sum of the
positive roots, with a positive associated coroot, so $c>0$.
In type T, let $\nu$ be the valuation of the
codimension-one orbit on a Brion path for the reflection. Its factor is
\[
 B_{s_\beta,q}=-e^\beta
  \frac{1-q^{-a}e^{-\nu}}{1-\epsilon q^{-b}e^\nu}
  \frac{1-\epsilon q^{-b}e^{s_\beta\nu}}{1-q^{-a}e^{-s_\beta\nu}}.
\]
Here $\epsilon=1$ in the split case and $\epsilon=-1$ in the
nonsplit case. For the normalized spherical root $\gamma$ the
exponents are $a=\langle\nu,\rho_{P(X)}\rangle$ and
$b=\langle\check\rho_G,\gamma\rangle-a$, where $\check\rho_G$
is half the sum of the positive coroots. Both exponents are positive
by the rank-one formula. These are all the factors for the untwisted
homogeneous space under the support and orbit hypotheses just checked.
\cite[Thms.~4.2.2, 6.3.2 and (6.2)--(6.5)]{sakellaridis-spherical-functions}

It follows that $B_{s_\beta,q}\to-e^\beta$ as $q\to\infty$.
Put $\Delta_D=\prod_{\beta>0}(1-e^\beta)$. Since
$-e^\beta(z_0)=\Delta_D(z_0)/\Delta_D(s_\beta z_0)$, multiplication of
the cocycle along a reduced expression gives
$B_{w,q}(z_0)\to\Delta_D(z_0)/\Delta_D(wz_0)$. The Weyl character
formula at weight zero gives $\sum_w1/\Delta_D(wz_0)=1$, so the
limiting denominator is nonzero for generic $z_0$. At lowest
weight $\tau$ the same formula identifies
$\sum_w e^\tau(wz_0)/\Delta_D(wz_0)$, the limit of $\Phi_{\tau,q}$,
with the irreducible $D$-character.

Partitioning the Hecke eigenvalue integral by these same Cartan
orbits expresses $\operatorname{ch}(V_\lambda)|_{T_D}$ as
$\sum_\tau b_{\tau,q}\Phi_{\tau,q}$. The coefficient is the orbit
integral of the same test times $\delta_{P(X)}^{-1/2}(x_\tau)$, and
at zero it is precisely $b_{0,q}$ above. The indexing set is
bounded independently of $q$. Indeed finite generating modules of
regular Borel eigenfunctions on $X$ bound their valuations below
on the finite Schubert support. A nonzero recession ray would give
an invariant valuation nonnegative on the whole coordinate ring,
hence a proper invariant center on the homogeneous affine space.
Enlarge the finite set of labels to include zero and the lowest
weights of all constituents of $V_\lambda|_D$, setting absent orbit
coefficients to zero. Distinct irreducible characters are linearly
independent, so there are generic torus points at which their square
evaluation matrix is invertible. The matrix of the $\Phi_{\tau,q}$
at these points converges to that matrix. Its inverse therefore
converges, and the limiting coefficient vector is the branching
multiplicity vector of $V_\lambda|_D$. In particular
$\lim b_{0,q}=\dim V_\lambda^D$. For any other central form take a split
central torus extension with simply connected derived group. A lift
of $\lambda$ specifies the unique central correction to each lift
of $v$ over it, and all root and stalk factors agree. The identity
therefore holds on the given integral lattice. By the spherical
systems in the census $P/D$ is spherical. Its multiplicities are
zero or one, so the degree-zero homogeneous space is smooth affine
spherical with the same weight monoid. Losev's uniqueness theorem
identifies the two $P$-spaces.
\cite[Thm.~1.3]{losev-uniqueness}

Let $R=A_X^0$, and let $B$ be the Poisson centralizer of $R$ modulo
the maximal ideal of $1D$ in $R$ times that centralizer. The
Hamiltonian fields of functions on $P/D$ commute. They lower degree
by two and thus exponentiate. Their pairings against the linear
spatial moments give the differentials of those functions on $P/D$.
On a smooth coordinate chart these fields translate the independent
cotangent coordinates freely. Taking invariants and evaluating at
$1D$ gives back the Hamiltonian induction of $\operatorname{Spec}B$, since in a frame its equations are $\xi|_{\mathfrak d}=\mu_B$.
This descent may be performed on the frame torsor $P\to P/D$ and
so does not require cotangent coordinates on all of $P/D$.
The dimension left in the fiber is
$b=4(|\Phi_D^+|-|\Phi_H^+|)$, by the dimension of
\eqref{eq:homogeneous-transfer} and the open-orbit dimension formula.
If $b=0$ the induction is $T^*(P/D)$.

\emph{A positive-dimensional residual fiber.}
Let $\Gamma$ be the highest-weight monoid of $R$, $\Lambda=X_*(T_G)$
and $L=\mathbb Z\Gamma$. Subdivide the dominant gauge chamber by the
ambient root walls. On each cone the defect is linear, its zero
set is a face, and $\theta$ is a Weyl translate of the inclusion of
a saturated lattice. The image of the zero faces therefore contains
exactly its integral points as zero labels. This finite union of
rational cones is $\operatorname{cone}(\Gamma)$, since $\Gamma$
is additive and every rational sum of its generators has a multiple
in $\Gamma$. Let $\sigma$ be the sum of a finite set of monoid
generators. It lies in the relative interior. For every integral
$\gamma$ in the span, $k\sigma\pm\gamma$ lies in $\Gamma$ for large
$k$, so $L=\Lambda\cap\operatorname{span}_{\mathbb R}\Gamma$.
Units are allowed in this argument.

Let $v_0$ be the unique dominant zero lift of $\sigma$, and choose
$w_0$ with $j_0v_0=\sigma$, $j_0=w_0i$. The Weyl stabilizer of
$\sigma$ fixes $L$ pointwise, since a simple pairing zero on the
sum vanishes on every dominant summand. For each of $k\sigma\pm\gamma$
take its dominant zero lift. Along a subsequence the Weyl element
$w$ placing this lift is fixed. After dividing by $k$ its limit is
a dominant zero lift of $\sigma$, integral by saturation of $wi$.
It is therefore $v_0$. Hence $ww_0^{-1}$ fixes $\sigma$ and
$L$, and subtraction of $kv_0$ exhibits the lifts of
$\pm\gamma$ under the single embedding $j_0$. The saturated
lattice $L$ defines a common torus $C$ in the primal centralizers
$G_0=Z_G(\sigma)$ and $H_0=Z_H(v_0)$, the latter embedded using
$w_0$. Each root of $G_0$ vanishes on $L$. Thus $C$ is central in
both and we may form the genuine reduced inclusion
$H'=H_0/C\subset G'=G_0/C$, with its quotient cocharacter lattices.

To compute the character before and after this reduction, choose a highest
function $f_\sigma$ on $P/D$ and a point $x$ of its adapted torus
slice, with $f_\sigma(x)=1$. Its nonvanishing locus is the open
Borel orbit. Indeed a color ideal is Borel-stable and contains a
nonzero eigenfunction by triangularization. In the multiplicity-one
highest ring that function is a product of generating functions up
to a scalar. Thus every color occurs in the divisor of $f_\sigma$.
Let $M$ be the dual standard Levi for the simple roots perpendicular
to $L$, let $N_M$ be its positive maximal unipotent and let
$T_0$ have character group $\Lambda/L$ in the spatial Cartan.
On the open orbit the stabilizer in the Borel is $T_0N_M$ and
$K'=T_0[M,M]$ is the connected Levi stabilizer. This follows from
the open parabolic chart, a product of its unipotent radical $U_Y$
and the torus with character lattice $L$. The dual root datum gives
$K'=\check G'$. Write $F_j=A_X^j/\mathfrak m_x A_X^j$ for the
whole fiber in degree $j$. Evaluation at $x$ identifies highest
eigensections of weight $\lambda$ on this orbit with the
$N_M$-highest vectors of restricted weight $\lambda\bmod L$ in $F_j$.
The inverse sends a vector $v_x$ to the section
$bx\mapsto\lambda(b)^{-1}b v_x$. By clearing denominators these are
the direct limit of the global highest spaces of weights
$\lambda+k\sigma$ under multiplication by $f_\sigma$. Each
multiplication is injective. The fiber is finite dimensional in fixed degree. Indeed the Schubert
sum has support in finitely many translates
of $\Gamma$, by the finite subdivision into cones and the degree
bound on positive-defect generators. Its multiplicities are uniformly
bounded, since there are only finitely many Weyl positions and root
partitions of bounded length. Localizing the highest module gives
bounded weight spaces in finitely many $L$-cosets. Clearing common
denominators in bases of these spaces embeds the original highest
module in a finite module over $\mathbb C[\Gamma]$. Noetherianity
then gives finite generation, and taking $P$-spans gives finite
generation of $A_X^j$ over $R$. Thus the direct limit stabilizes.

For fixed $j$ a term of the stalk polynomial uses at most $j/2$
positive roots. A Weyl term placing $\lambda+k\sigma$ can therefore
persist only if it fixes $\sigma$, by dominance after division by
$k$. By the same saturation argument its source charge is $kv_0+\xi$
with $\xi$ dominant for $H_0$. The centralizer is $Z_{H_0}(\xi)$.
In the exponent the roots nonzero on $v_0$ have fixed signs.
Their contribution after subtracting $k\delta_H(v_0)=0$ is a
linear $W_{H_0}$-invariant integral character $\ell$. The two
zero lifts of $k\sigma\pm\gamma$ show $\ell|_C=0$. The remaining
exponent on the class $v$ of $\xi$ is
$\delta'(v)=\delta_0(v)+\ell(v)$ with
$\delta_0=d_{G'}-2d_{H'}$ evaluated under the reduced inclusion.
If it vanished, $k\sigma+(j_0\xi)^{G_0,+}$ would be a zero label,
so subtraction of $k\sigma$ would put $j_0\xi$ in $L$. Thus it
is strictly positive off zero. Equality of labels modulo $L$
amounts to translating the lift by a unique cocharacter of $C$.

In the alternating Weyl formula split the root partitions into
Levi roots and roots of $U_Y$. The latter multiset is stable under
the Levi Weyl group. Thus its partition character
$\operatorname{ch}_z\operatorname{Sym}(\operatorname{Lie}U_Y[-2])$
factors out of the Weyl numerator, leaving the reduced stalk
polynomials. Centralizer cohomology contributes in addition
$(1-z^2)^{-\operatorname{rk} C}$, from the trivial Weyl directions
of $C$. These factors have a geometric interpretation in the fiber
just computed. The moment splitting gives
$F=\operatorname{Sym}(T_x(P/D)[-2])\otimes B$ as $K'$-modules,
and $T_x(P/D)|_{K'}=\operatorname{Lie}U_Y\oplus
\mathbb C^{\operatorname{rk}C}$. Cancelling the full symmetric
factor, whose constant term is one, identifies the remaining,
tilted Schubert series with the character of $B$ restricted to $K'$.
Apply Lemma~\ref{lem:homogeneous-fixed-flags} to the image torus of
$v_0$ with the inclusion $j_0$. The $H_0$-orbits on the flag variety
of $G_0$ are finite in number with connected stabilizers, so one is
open. The central torus $C$ fixes every flag. Dividing the flag
stabilizers by $C$ and using the correspondence of double cosets
gives an open Borel orbit with connected stabilizer on $H'\backslash
G'$. The reduced pair is affine since $H'$ is reductive, and it has
an invariant volume since both adjoint determinants in
$\det(\mathfrak g'/\mathfrak h')$ are trivial.

We check the parabolic of $H'\backslash G'$ before computing its
degree-zero part. For each nonzero integral charge $v$, Weyl
invariance allows us to apply positivity to both $v$ and $-v$. Their
linear terms cancel, giving
\[
 2\delta_0(v)=\delta'(v)+\delta'(-v)\geq2.
\]
The defect is homogeneous and linear on each cone cut out by the
restricted roots. Rational scaling and continuity give
$\delta_0\geq0$ on the real cocharacter space. Equivalently
$\rho_{\mathfrak h'}\leq\rho_{\mathfrak g'/\mathfrak h'}$ there.
Project $G'$ to its semisimple adjoint quotient. The image of $H'$ is
reductive, every real cocharacter of its maximal torus lifts, and
all omitted central directions have weight zero. The same inequality
holds for these projected Lie algebras. The converse in
Proposition~\ref{prop:input-mixed-temperedness} gives a maximal
unipotent Lie algebra transverse to the image of $\mathfrak h'$.
Its maximal unipotent subgroup lifts isomorphically to $G'$, so the
lifted Lie algebra is transverse to $\mathfrak h'$ as well. The
locus of zero infinitesimal stabilizer for this group on
$H'\backslash G'$ is nonempty and open. Its stabilizers are trivial,
since a complex unipotent group has no nontrivial finite subgroup.
\cite[Thm.~1.6 and Prop.~2.10]{benoist-kobayashi-iv}

Choose a Borel containing this maximal unipotent. On its open orbit
write the parabolic chart as the product of the unipotent radical of
the adapted parabolic and its torus slice. At a point of the slice
the radical acts freely and the derived Levi fixes the point. Thus
the stabilizer in the maximal unipotent is the maximal unipotent of
the Levi. Its conjugates are the stabilizers throughout the open
Borel orbit, which meets the free locus. The Levi is therefore a
torus and $P(H'\backslash G')=B_{G'}$. The degree-zero formula now
applies with trivial Arthur homomorphism. Strict positivity of
$\delta_0$ gives invariant multiplicity one at the zero label and
zero at every other label. By Peter--Weyl the coordinate ring of the
homogeneous space of the ambient dual by its reductive adapted
subgroup is $\mathbb C$. That space is affine and hence is a point,
so its adapted group is the full ambient dual.
Its simple coroots are consequently the ambient simple coroots.
With the open eigenlattice saturated, the rank-one localizations
are split type T. We shall remove $\ell$ after treating this
reduced homogeneous pair.

For the reduced pair all simple roots are of type T. Divide out the
central torus fixing the open point and pass to a separating torus
torsor. On the effective space the unipotent radical acts freely
by the parabolic calculation. The full-rank eigenlattice makes the
torus stabilizer finite, and the connected open stabilizer is
therefore trivial. The effective Borel acts simply transitively.
Let $\nu_i$ denote the integral color orders on this cover, a basis
of a direct summand. Proposition~\ref{prop:input-hom-color-crystal}
applies to this affine homogeneous space. Each dominant translate
$\lambda$ is minuscule. The crystal multiplicity on its Weyl orbit
is one, or two when $2\lambda$ is a coroot. On the separating lattice
the two orders moved by a simple root are independent, each with
pairing one, and their sum is the corresponding coroot by
Proposition~\ref{prop:color-movers}. No such coroot is twice a
separated order. If twice a dominant color weight were any coroot,
Weyl conjugation to a simple coroot would make that coroot divisible
by two on this lattice, contradicting the direct-summand basis and
the sum of its two distinct orders. On restriction to a lattice where
the two weights agree, their two factors are both retained, giving
the exceptional doubled multiplicity.
\cite[Thm.~7.1.9(i),(iii) and Cors.~7.1.12, 7.3.4]{sakellaridis-wang}

We check the positive virtual colors for the graded density. Put
$C_+=\sum_i\mathbb R_{\ge0}\nu_i$. The positive weights of the
basic-function crystal lie in the valuation monoid in $C_+$. Their
negatives supply the opposite weights, and opposition of the regular
weight monoid follows from reductivity of the stabilizer and
$\dim V^H=\dim(V^*)^H$. Thus the minuscule orbit weights lie in
$C_+\cup(-C_+)$ and are nonzero. For a split simple root let
$\nu_i,\nu_j$ be its two colors. The reflection subtracts an integral
multiple of $\nu_i+\nu_j$, sending $\nu_i$ to $-\nu_j$. A positive
weight crossing to the negative cone consequently has zero coordinates
off $i,j$. Minuscule pairing bounds the sum of its two nonnegative
integral coordinates by one. The two designated orders are exactly
the ones crossing. This verifies Statement~7.1.5 for the complete
multiset. All virtual colors have positive sign and exponent $1/2$
in the split type-T formulas. The two colors, their movers and the
open point can all be split in the integral model at the chosen
good places. The effective simply transitive Borel orbit gives a
single rational open orbit, the supports are $A_1$, and a central
torus extension makes the derived group simply connected.
\cite[\S7.1, Thms.~7.2.1, 9.0.1]{sakellaridis-spherical-functions}

Now use Proposition~\ref{prop:input-hom-unramified-density} for the
basic function. Changing from the Iwahori-orbit mass in that formula
to the hyperspecial pairing computed above gives the compact dual
torus integral with Weyl numerator
$\prod_{\beta\in\Phi}(1-e^\beta)/|W|$ and the factors
$(1-ze^\nu)^{-1}$ for the full multiset, $z=q^{-1/2}$.
Indeed the positive and opposite factors come from the two copies of
the spherical density, while the Lie terms for the Borel Levi consist
only of the central directions of the ineffective torus. Its integral
mass is $(1-q^{-1})^k$ in rank $k$, contributing $(1-z^2)^{-k}$
to the pairing. The basic normalization is the reciprocal gauge
mass computed above. Equivalently the same central factor in the
Schubert expression comes from the $k$ extra degree-two generators
of stabilizer cohomology. Weyl integration now gives the multiplicity
of the test in the symmetric algebra on the separated weights in
degree one. Both series are rational at $z=0$ and agree at the
unbounded good residue cardinalities by evaluation of the same
inverse Satake test. Removing the indicated central factor gives
the identity on the effective form, and restriction along the
separating torsor gives the prescribed weights with their multiplicities.
\cite[\S9.3.5, (9.9)--(9.10)]{bzsv}

\emph{Rational singularities of the homogeneous vacuum.}
Write $Z_H,Z_T$ for the affinizations in
\eqref{eq:homogeneous-transfer} for the gauge groups $H$ and $T_H$,
and $U_H,U_T$ for their regular spatial frame opens. This time the
comparison includes ramified Cartan values. Apply
Proposition~\ref{prop:input-hom-transfer-finite-generation} to the
closed inclusion $H\hookrightarrow G$ and to its restriction
$T_H\hookrightarrow G$. Both are homomorphisms of connected complex
reductive groups, also when the torus image lies in a root wall.
The two rings of global functions on the respective contracted
products are finitely generated integrally closed domains. Thus
$Z_H$ and $Z_T$ are normal affine varieties of finite type.
The boundary of each frame open has codimension at least two by the
divisorial-sheaf argument for $U_j$ above.
\cite[Thm.~2.1.2(ii), (2.1.4) and Cor.~3.1.6]{ginzburg-purity}

Start with $Z_T$. Its torus torsor on regular covectors lies over the
regular part of $\pLie^*\times_{\mathfrak c_P}V$. The ordered
Grothendieck resolution over $V$ is an affine bundle modeled on the
cotangent bundle of the flag variety over the flag variety times $V$.
Consequently its canonical bundle is trivial. It is an isomorphism
over regular covectors, including the nonsemisimple ones, by the
ordered regular-section description. The base is a complete
intersection with trivial canonical bundle, normal since the
nonregular set has codimension at least two in every adjoint fiber
and the adjoint quotient is flat. The trivializations of the two
canonical bundles differ over the regular base by an invertible
function which extends therefrom with its inverse by normality.
Consequently the resolution is crepant and the base is klt.
Extending each character line of the torus torsor as a divisorial
sheaf identifies its algebra of functions with the multisection
algebra of this klt affine base. The relative Cox algebra for a
finitely generated group of Weil divisors on a variety of klt type
is of finite type and of klt type. A kernel in the character
presentation contributes Laurent variables. In particular $Z_T$
has rational singularities.
\cite[Lem.~3.5.3]{riche-kostant}
\cite[Thm.~1.4 and Lem.~2.15]{braun-moraga-cox}

On the regular frame for either group the Whittaker form is everywhere
symplectic. To see this, restrict the product form of the principal
Whittaker space and the gauge regular centralizer to their equal-base
locus. The defining $\operatorname{rk}P$ equations are independent,
since the principal Whittaker space is smooth over $\mathfrak c_P$.
They Poisson-commute. Their Hamiltonian fields span the kernel of
the restricted form and are the vertical fields of the free
antidiagonal centralizer action. Thus the descended form is closed
and nondegenerate, including over root walls. Equivalently its two
pullbacks to the smooth torsor relation agree by density from the
ordered chart. On the smooth locus of the affinization a regular
two-form extends through the codimension-two complement. Its
derivative remains zero and its top power has no vanishing divisor.
For $Z_T$ this top power also trivializes the reflexive canonical
sheaf. Rationality makes it Cohen--Macaulay, hence Gorenstein.
Namikawa's rational Gorenstein criterion now gives symplectic
singularities for the extended Whittaker form on $Z_T$.
\cite[Thms.~4 and 6]{namikawa-extension}

Let $q\colon V\to B_H$ be the finite Weyl quotient.
Proposition~\ref{prop:input-linear-cameral-extension} describes an
element of $\mathcal J_Q$ by its equivariant torus-valued function
on the cameral cover. On $V$, evaluation on the graph of the given
ordered point gives a regular map $q^*\mathcal J_Q\to V\times T_Q$,
also on nonreduced cameral fibers. Restriction of the cameral function
and projection of its value to the dual torus compose under
$T_H\subset H\subset G$. Thus evaluation intertwines the two
spatial centralizer actions and is $W_H$-equivariant.
It induces $U_H\times_{B_H}V\to U_T$ on contracted products.
For every affine open $\operatorname{Spec}C\subset U_H$, averaging
gives
$(C\otimes_{\mathcal O(B_H)}\mathcal O(V))^{W_H}=C$ because
the Reynolds projector splits $\mathcal O(V)$ into
$\mathcal O(B_H)$ and its kernel, also after tensoring.
Consequently invariant regular functions pull back to regular
functions on $U_H$. We obtain a morphism $Z_H\to Z_T/W_H$ on
affinizations. It is an isomorphism over the gauge-regular
semisimple base, where evaluation identifies the ordered tori,
hence is birational and generically étale.
\cite[Prop.~5.4.1 and (5.4.3)]{ginzburg-purity}

On the ordered chart a commuting pair with common diagonalization
has cotangent primitive $\langle v,z_0^{-1}dz_0\rangle$ on
$V\times T_Q$. The terms from differentiating the conjugator cancel,
as the group entry centralizes the covector. This primitive is
invariant under the simultaneous Weyl action and the Whittaker
factor is unchanged. Density gives invariance of the reduced form
on the whole smooth locus of $Z_T$. The finite symplectic quotient
therefore has symplectic singularities by
Proposition~\ref{prop:input-mixed-finite-quotient}. The same
cotangent identity on the ordered chart matches the Whittaker
brackets of pullbacks. Both sides are regular functions on normal
affine varieties, so the morphism is Poisson everywhere. Its source
has the nondegenerate Whittaker form on its whole smooth locus
by the preceding equal-base calculation. All the hypotheses of
Proposition~\ref{prop:input-hom-poisson-pullback} now hold.
In particular the underlying variety $Z_H$ has rational singularities.
\cite[Lem.~2.1 and proof of Thm.~1.1]{bellamy-coulomb}

\emph{The rotation form on the residual.}
Let $\pi_{\rm rot}$ be the degree-minus-two rotation bivector of the
vacuum. We compute its top power using the spatial Hamiltonians.
Put $g=\operatorname{rk}P$, $r=\operatorname{rk}H$ and
$N=\dim Z_H=\dim P-g+2r$. At a generic point the centralizer transfer
surjects onto the gauge torus. Its differential is dual to that of
$j$, which has full rank by generic separability of its finite map
to its image. The generic spatial orbit consequently has dimension
$\dim P-g+r$. Its tangent lies in the symplectic leaf of the rotation
bracket by the spatial Hamiltonian identity. On that tangent the
pairing of two infinitesimal actions is evaluation of their bracket
on the moment. The radical thus has dimension $g-(g-r)=r$, the
dimension of the spatial centralizer modulo the point stabilizer.
The leaf dimension is at least $\dim P-g+2r=N$. Thus $\pi_{\rm rot}$ is generically nondegenerate.

For a reductive group $L'=P,Q$, homogeneous adjoint invariants of
ordinary degrees $m_i$ give a frame of $\operatorname{Lie}\mathcal J_{L'}$
by their gradients at the Kostant section. Indeed the invariant
differentials are independent there and annihilate the orbit.
The gradients transform with powers $2(m_i-1)$ under square scaling
and compensating principal conjugation. Wedging the base differentials
and the relative invariant volume dual to the frame gives a volume of
weight $2r$ on $\mathcal J_Q$, since
$\sum_i(2m_i-2(m_i-1))=2r$. Multiply by the bi-invariant volume of
$P$ and contract with the vertical gradient fields of
$\mathcal J_P$ on the frame torsor. This is a nowhere vanishing
basic volume, by the relative determinant sequence and commutativity
of the vertical group. Its weight is
$2r+2\sum_{i\,{\rm for}\,P}(m_i-1)=N$. The sum equals the number
of positive roots by the simple ramification of the Weyl Jacobian
on each reflection hyperplane. The resulting spatially invariant
volume extends without poles or zeros over $(Z_H)_{\rm sm}$.
Pairing it with $\pi_{\rm rot}^{\wedge N/2}$ gives a nonzero
degree-zero $P$-invariant regular function. That space is just
$\mathbb C$, by the Schubert test $\lambda=0$ in degree zero.
Hence the rotation form is nondegenerate on the entire smooth vacuum.

Locally for the étale topology over $P/D$ the moment splitting
identifies the vacuum, as a variety, with the product of a smooth
base chart, the cotangent directions and $\operatorname{Spec}B$.
Rational singularities descend to $\operatorname{Spec}B$ by flat
base change for a product resolution. At a smooth point the actual
Poisson matrix pairs the base coordinates invertibly with the tangent
momenta. The base--base and base--residual blocks vanish. Expansion along
these rows and columns gives the determinant of the residual bracket
times a unit. The residual inverse two-form is thus closed,
nondegenerate and of weight two. Its top power trivializes the
reflexive canonical sheaf, and rationality gives the Gorenstein
property. Namikawa's criterion for a rational Gorenstein complex
variety with a symplectic form on its smooth locus now extends this
actual residual form to a resolution. The positive grading and the
degree-zero fiber $\mathbb C$ make the residual a conical symplectic
singularity.
\cite[Thms.~4 and 6]{namikawa-extension}

\emph{The minimizing valuation of the residual.}
The identity component of the
character group $\operatorname{Hom}(\pi_1(H),\Gm)$ acts on a
modification by evaluating at its component. Let $L_0$ be the
identity component of the kernel of this torus acting on $P/D=\operatorname{Spec} A_X^0$.
It commutes with the stabilizer $D$, preserves the residual
rotation form and the grading, and acts by the component charges.
For $b>0$ apply Lemma~\ref{lem:homogeneous-equivariant-minimizer}
to $\operatorname{Spec}B$ with the connected reductive image of
$D\times L_0$. This puts the minimizing Reeb vector in a torus
centralizing both symmetry groups and the grading. Normalize its
form weight to two. Subtract the grading vector to obtain a
degree-zero symplectic vector field centralizing $D$. Contracting
with the form and then with the Euler vector, divided by its
form weight two, gives a $D$-invariant quadratic Hamiltonian
by Cartan's formula.
In the actual algebra the invariant quadratic Hamiltonians come
from the $H$-character Chern classes acting trivially on the
base. Indeed a $P$-invariant degree-two class is in the
zero-ambient-label Schubert term, hence in $H^2(BH)$. Invariants
lift along the homogeneous fiber by descent, and membership in
the Poisson centralizer is exactly trivial action on the base.
A Chern class acts on a component by its valuation on the
modification, as follows by rotating a transition $t^v$. On each
finite degree the charge multiplicities are symmetric. In fact
opposition interchanges the tests $V,V^*$ and the charges $k,-k$
in the Schubert formula. Frobenius reciprocity transfers these
equalities to the fiber, tested against restrictions of ambient
characters. To obtain equality of fiber dimensions it suffices
to integrate against powers of
$(1+\operatorname{Re}\operatorname{tr}(U)/\dim U)/2$ for a
faithful unitary ambient representation $U$. On the compact
form of $D$ the normalized powers concentrate at the identity.
The cotangent factor has zero charge, so cancelling its symmetric
powers successively gives equality of the dimensions in $B$ at
opposite charges in each degree. Write the minimizing vector as grading plus
$\zeta_0\in\operatorname{Lie}(L_0)_{\mathbb R}$ using these
quadratic Hamiltonians. The canonical generator has grading weight
$b$ and $L_0$-weight zero, giving discrepancy $b$ for both tilts.
On $B_{j,\alpha}$ the two weights are $j\pm\alpha(\zeta_0)$.
The proved symmetry in $\alpha$ gives positivity for the opposite
tilt and equal valuation-ideal colengths at every cutoff. Uniqueness
at fixed discrepancy identifies the two valuations. Testing a nonzero
element in each occurring $B_{j,\alpha}$ gives $\alpha(\zeta_0)=0$.
Thus the grading realizes the minimum. The series $(1-z)^{-b}$
gives volume one, so the minimum is $b^b$. Equality in
Proposition~\ref{prop:input-linear-volume-rigidity}, for this
$b$-dimensional klt vertex with zero boundary, implies smoothness.
Graded lifting of a basis of its cotangent space gives polynomial
coordinates. The Hilbert series forces each to have degree one.
Their bracket is the constant nondegenerate form.
Apply this argument first to the reduced all-type-T pair, for
which the series is known independently. Each of its degree-one
component charges $v$ has $\delta_0(v)=1$. The two positive integers
$1\pm\ell(v)$ force $\ell(v)=0$. Degree one generates that
algebra, and every integral charge occurs in it at its own top
Schubert test. Since $\ell$ factors through the component
lattice it therefore vanishes identically. The translated formula
now gives the same series for the original residual, to which
the argument applies in turn. Equivariant congruence on isotypic
multiplicity spaces identifies its pairing with the invariant
form of Theorem~\ref{thm:coefficient} once their modules agree.
The quadratic moment then recovers the full induction, since
two degree-two moments for the same linear action differ by a
constant of degree two and hence coincide.
\cite[Thms.~2.1, 6.2 and Lemmas~7.1--7.3]{xu-zhuang-forms}
\cite[Thm.~A.4]{liu-xu-cubics}

\emph{The weights, including their charges.}
For the balanced Levi in $\mathrm{PGL}_{2p}$ and for
$\mathrm{GL}_p$ in $\mathrm{SO}_{2p+1}$ the primitive characters
are respectively $\det(a)/\det(b)$ and $\det(a)$. At the defining
test the two lifts have one exceptional entry in either block, or
one entry of either sign in the orthogonal case. They have
$d_G=2p-1$, $d_H=p-1$, and opposite unit charges. In the first
case these give two copies of the standard of $\mathrm{Sp}_{2p}$.
In the second the two alternating strings of little coroots
give blocks of ranks $\lceil p/2\rceil,\lfloor p/2\rfloor$.
Both copies belong to the first block. Here is a regular
frame computation of this point which also distinguishes the
equal-rank endpoint up to a single block swap. Write $m=p$,
$a=\lceil m/2\rceil$ and $b_0=\lfloor m/2\rfloor$. A point of
the cotangent induction with both vectors on the positive block
is a symplectic involution $s$ with $2a$-dimensional positive
space, two vectors $u,v$ there, and a Lie matrix
\[
 x=N+u\omega(v,-)+v\omega(u,-),\qquad sNs=-N .
\]
If $x$ is regular it is cyclic. Then
$I=\mathbb C[N]u=\mathbb C[x]u$ is isotropic by the parity of
the powers of $N$. On $I^\perp/I$, $N$ is both cyclic and
self-adjoint for the alternating form $\omega(s-,-)$, so this
quotient vanishes. Indeed all pairings between powers of a
cyclic generator for a self-adjoint operator would be zero.
Thus $I$ is a Lagrangian with a distinguished cyclic vector.
Conversely write $M=x|_I$, $p_I(t)=\det(t-M)$,
$p_I^\vee(t)=(-1)^m p_I(-t)$, and
$q=(p_I+p_I^\vee)/2$. The coefficients of
$\operatorname{adj}(t-M)u$ form a triangular basis of $I$.
Pairing $\ell$ with this basis determines the unique $\ell$ for which
$C=M-u\ell$ has characteristic polynomial $q$. The rule
$s_I C^j u=(-1)^j C^j u$ gives dimensions $a,b_0$ in $I$.
To lift it across $I\oplus I^*$ one solves for the odd symmetric
shear $T\in I_+\odot I_-$ and the positive part $w$ of $v$.
The even upper block reads $CT+TC^{\mathsf t}+u\odot w$ equal
to a prescribed even symmetric tensor, where $\odot$ is the
symmetrized tensor product. This map is onto since moving powers
of $C$ from one side to the other reduces every even tensor
to $u\odot C^{2j}u$. The ranks agree since
$ab_0+a=(a(a+1)+b_0(b_0+1))/2$. Hence the lift is unique.

In a pinned cyclic frame $I$ is the ideal $(p_I^\vee)$ of the
algebra modulo $p_I p_I^\vee$. Its generators are parameterized
by the units modulo $p_I$. The ambient norm-one unit acts by its
remainder modulo $p_I$, precisely the true $\mathrm{GL}_m$
centralizer transfer. At a simple zero root the image in that
factor is $\mu_2$ and at a nonzero opposite pair the two residues
are reciprocal. Monic division determines the ideal even when the
two polynomials share a factor. To prove that the nonregular locus has
codimension at least two, observe that an irreducible divisorial equation in the vector body
would be invariant under the semisimple product and vanish at the
origin. In a principal symplectic chain give the upper $m$ places
alternating signs starting with plus and give their partners equal
signs. All arrows are off-diagonal except the middle one, realized
by $u$ and a scalar multiple $v$ of $u$ on the first upper line.
This regular configuration contracts to zero under the principal
cocharacter in the block group, contradicting the divisor
equation. The unframed comparison follows. The two defining
degree-one tests above then assign the two opposite charges to
the two copies of its standard.
On the color side the pure external eigenfunction has orders
$k,-k$ on the two split colors and zero at the others, by the
coroot sum formula. Pull it to the simply connected semisimple
group. The ratio of prime equations of these colors is a rational
eigenfunction there, since its coordinate ring is factorial with
constant units. Its $|k|$th power is the pure eigenfunction up to
a scalar and inversion. Its left Borel weight is zero, so its right
character kills the central kernel and descends. Primitivity of
the original character forces $|k|=1$. This proves the agreement
of the charges on both sides.
\cite[Prop.~2.3]{knop-localization}

For the small linked linear blocks put $n=p+2$ for the linear
dimension and let $L$ denote the active plane at the other endpoint.
At $n=3$ the one-entry lifts for the first and second exterior
powers of the defining $F$ have spectator entry $-1/2,+1/2$
relative to the plane midpoint. At $n=4$ the first and third
tests have relative spectator sum $+1,-1$, and the middle test
has sum zero. For the primitive determinant on the adjoint
quotient the resulting modules are, respectively,
$(F\otimes L)_{-1}\oplus(F^*\otimes L)_{+1}$ and
$F_{+1}\oplus F^*_{-1}\oplus(\bigwedge^2F\otimes L)_0$.
At $n=5$ only $(\bigwedge^2\mathbb C^4)\otimes L$ remains.
Indeed, in the order of the linear coordinates the four active
indices are $1,2,4,5$. The color representatives have zero third
entry and zero external entry. Their signs on the four indices
are two of each sign, with plane coordinate $\pm1/2$.
The connected center acts trivially on this irreducible
symplectic fiber, though it acts on the base. The coordinates
are obtained by evaluating the prime orders on the extended
fundamental-weight generators
\[
 (\pi_{n-2},2\chi),\quad(\pi_{n-1}+\phi_1,\chi),\quad
 (\pi_1+\pi_{n-1},0),\quad(\pi_1+\phi_1,-\chi),\quad
 (\pi_2,-2\chi).
\]
Here $\pi_j,\phi_j$ denote the respective fundamental weights and
$\chi$ the simply connected stabilizer generator. Omit the third
when $n=3$. Write $a,b,c,d,h$ for the values in this order.
The value on $\chi$ is $(a-h)/4$ for $n=4$ and
$(a+b-d-h)/6$ for $n=3$ by adding the corresponding displayed
weights. The primitive determinant on the adjoint graph fixes
the stated charges. For the symplectic links the type-T
weights at the small endpoints are the sign vectors of the spin
or fixed-parity half-spin times the four-spin, or the three plane
signs at a triple endpoint. Their dimensions are $32$ and $8$.
These computations use the extended fundamental weights with their
central labels. All the weights used in the density calculation
are minuscule. Indeed, signed spin coordinates are $\pm1/2$, and a
standard or two-subset weight has differences of coordinates
$0,\pm1$. The other Borel-parabolic rows have zero residual
unless they are all split, in which case the same all-type-T
calculation applies directly to the full graph.
\cite[Tables~1--2 and Thms.~3--5]{avdeev2010}

This argument includes a finite open flag stabilizer whenever it is
connected, for the unipotent stabilizer is then trivial. It applies
to the orthogonal branching pairs and their identity endpoints
(cases 46 and 50 of Bravi--Pezzini), to
$\mathrm{GL}_p\subset\mathrm{SO}_{2p+1}$ (the flag dimension is
$p^2$), and to the exceptional cases 21, 25, 27, 29 and 30.
There the subgroup dimensions $36,63,120,24,6$ equal the flag
dimensions of $E_6,E_7,E_8,F_4,G_2$. In case 31 every vertex is
moved, with successive spherical roots $\alpha_i+\alpha_{i+1}$,
so its open parabolic is also a Borel. The simple diagonal has
opposite flags, with common torus. In
\eqref{eq:homogeneous-transfer} the two centralizers act by their
product, after opposition at the second endpoint. The two frames
give the cotangent bundle of one dual factor, with its left and
right moments. More generally for the graph of a central isogeny
$J_1\to J_2$ the two integral highest labels are $\lambda$ and
its pushforward, by the Peter--Weyl decomposition. The framed
cotangent group is $\check J_1$, with second action through
$\check J_2\to\check J_1$ and pinned opposition. This retains
finite central relations between diagonal factors. For a point transfer
is the identity and gives the principal Whittaker model. For a
torus the same formulas have no root divisors.
\cite[\S3]{bravi2015}

\subsection{Classical blocks and orthogonal spheres}

\emph{Linear groups.}
For blocks of sizes $p\le q$, pair $p$ lines in the first block
with $p$ lines in the second in an open flag. The eigencharacters
are the differences on the pairs, the residual flag is in the
$q-p$ singleton coordinates, and the folded root groups generate
the actual $\mathrm{Sp}_{2p}$ on the paired coordinates of the
dual defining representation. A principal triple acts on the
remaining $q-p$ coordinates. A split middle root occurs precisely
when $p=q$, giving the two separated standard representations.
For $\mathrm{GL}_p\times\mathrm{GL}_q\subset\mathrm{GL}_{p+q}$
use the regular algebra theorem for linear periods, which concerns
the split two-block linear symmetric space with ordinary basic
object and characteristic-zero coefficients, and identifies its
regular algebra, including the map from the spatial symmetric
algebra, with the induction from this symplectic group and
principal string. For passage to $\mathrm{PGL}_{p+q}$ the scalar
$zI$ acts in the homogeneous frame and its central moment is trace.
Taking the zero trace fiber and removing this scalar frame commutes
with regular functions, as one sees locally by taking an $(p+q)$th root of
the determinant for a finite étale trivialization and then taking
the diagonal central invariants. Equivalently apply the
component and torus operations above. This comparison may be made directly over the
Betti coefficient field because the algebraic isomorphisms of the two
Whittaker models in the linear-period theorem apply to the
centralizer expression \eqref{eq:homogeneous-transfer} over
$\mathbb C$. The primitive graph character downstairs is
$(\det a)^{q/(p,q)}(\det b)^{-p/(p,q)}$. Its sign was determined
on the ordered open flag above.
Proposition~\ref{prop:input-hom-linear-period} gives this comparison
of ordinary regular algebras for the complex general-linear pair with
invariant volume, before passing to its central quotient.
\cite[Prop.~3.5.1 and Thms.~3.6.1, 4.1.1(2)]{chen-devalapurkar-macerato-nadler}

For $\mathrm{Sp}_{2a}\subset\mathrm{GL}_{2a}$ an open flag has
nondegenerate even stages, hence gives $a$ ordered planes each
with a line. Its fixer is the product of their triangular
$\mathrm{SL}_2$'s. In the quaternionic Satake calculation for
this split complex symmetric space, with the ordinary constant
basic object, the spectrum is
$\mathrm{GL}_{2a}\times^{\mathrm{GL}_a}\mathfrak {gl}_a$,
with moment in the frame
$\left(\begin{smallmatrix}0&I\\ C&0\end{smallmatrix}\right)$
up to interchanging the two halves. Its characteristic polynomial
is $\det(t^2-C)$, and a cyclic basis of $C$ interlaces the even
and odd powers in a cyclic basis of this moment. In the interlaced basis the adapted
diagonal $\mathrm{GL}_a$ acts by the same frame change on the
two halves. The comparison uses the full matrix $C$, including
the cyclic companions with repeated roots. These are the diagonal
$\mathrm{GL}_a$, $a$ Arthur doublets and zero coefficient
obtained from the ordered planes. The quaternionic comparison
identifies the regular sheaf and the linear spatial generators in
these frames. First divide by the common $\mu_2$, then remove the
freely translating scalar torus to reach the adjoint pair.
Proposition~\ref{prop:input-hom-quaternionic} gives the stated matrix
moment and basic algebra on the complex general-linear pair with
invariant volume.
\cite[Thm.~1.3, Lem.~3.2 and Thm.~5.7]{chen-macerato-nadler-obrien}
\cite[Thms.~11.1, 13.4(1)]{chen-nadler-real}

\emph{Eligibility of the orthogonal blocks.}
For the orthogonal splitting $E_p\perp E_q$, $p\le q$, a generic
isotropic $p$-stage is the graph of an anti-isometry from $E_p$
to a nondegenerate $E'_p\subset E_q$. Its preceding flag gives
$p$ ordered nonisotropic orthogonal lines. Its subsequent stages
are an orthogonal flag in $(E'_p)^\perp$. The group fixing the flag
in the connected block group is
$\{\pm1\}^{p-1}\times B_{\mathrm{SO}_{q-p}}$. The first factor
acts by the same ordered determinant-one signs on the two
$p$-spaces. The scalar $-I$ removes a component in the adjoint
image precisely when both dimensions are even. Thus the order
of the adjoint component group is $2^{p-1-\epsilon}$, with
$\epsilon=1$ for two even blocks and zero otherwise. The only
eligible cases are the line and the oriented two-plane with even
complement, including their low-rank identifications. In
$\mathrm{SL}_m/\mathrm{SO}_m$ a flag with internally nondegenerate
stages gives $m$ ordered orthogonal lines and their determinant-one
signs. These survive the scalar quotient for $m\ge3$. For the
Siegel Levi of $\mathrm{Sp}_{2m}$ a transverse Lagrangian is the
graph of a nondegenerate symmetric form. A flag on it gives the
$m$ independent signs in its orthogonal group. After quotient
by simultaneous sign the stabilizer is disconnected for $m\ge2$.
The rank-one case is the split plane already considered.

\emph{Orthogonal line.}
At $n=1$ the period $\mathrm{SO}_3/\mathrm{SO}_2$ is $\mathrm{PGL}_2/T$.
In this split-torus case the cocharacter $v\in\mathbb Z$ has
$\delta_H(v)=|v|$, and the degree-one lifts $v=1,-1$ both give
the standard of $\mathrm{SL}_2$. On the graph their external
weights are $1,-1$, respectively. Thus the two split colors give
the standard and its cotangent partner with opposite primitive charges.
For $\mathrm{SO}_{2n}\subset\mathrm{SO}_{2n+1}$ with $n\ge2$ the coefficient
is one symplectic plane $U$ of the little $\mathrm{SL}(U)$.
The complement $W$ in the dual vector representation is the
principal string of dimension $2n-2$. Write $C$ for its slice
matrix, $v$ for its highest vector, $Q(t)=\det(t-C)$,
and $u,x\in U$ for the cross vector and the coefficient vector.
The active diagonal block is a constant times $x\langle x,-\rangle$.
The powers of $C$ on $v$ form a triangular basis and
$Q(t)\langle v,(t-C)^{-1}v\rangle$ is a nonzero constant.
Taking the determinant by the plane Schur complement gives
\[
 F(t)=t^2Q(t)+(-1)^n \varpi^2,\qquad \varpi=\langle u,x\rangle,
\]
with the pinned orientation. For $\langle u_0,x_0\rangle=1$ take
$u=u_0$, $x=\varpi x_0$. The vector $x_0$, its image $v$, and its
successive images up to the last, with nonzero $u_0$ component,
give a cyclic basis at every parameter. Set
$R_0=\mathcal O(B_H)[t]/(F)$, $R_1=R_0[\varpi/t]$ in $R_0[1/\varpi]$.
The relations giving the basis $1,t,\ldots,t^{2n-2},\varpi/t$ of $R_1$ are
$t(\varpi/t)=\varpi$, $(\varpi/t)^2=(-1)^{n+1}Q$. Coefficient of $t^{2n-2}$
in $\bar a b$, with $\bar t=-t$, gives a perfect symmetric
form, by its unit anti-diagonal on the powers and a unit norm
for $\varpi/t$. Multiplication by $t$ has oriented Pfaffian $\varpi$ and
is regular even at $\varpi=0$, since if $Q$ has a zero of order $2l$, the
zero-primary Jordan lengths are $2l+1,1$. Its normalized
Pfaffian cofactor is multiplication by $\varpi/t$, by the complementary
minor formula on $\varpi\ne0$ and polynomial continuation. Thus every
commuting oriented isometry commutes with the whole order. It is
multiplication by a norm-one unit, with the determinant-one sign
fixed by continuation. On a pinned slice a moving embedding of $W$
and its marked plane vector $x'$ give this unit explicitly as
$x'/\varpi$. Indeed $T x'=\varpi\,v'$ for the embedded highest vector
$v'$. Modulo $\varpi$ the annihilator of $t$ in
$R_0/(\varpi)$ is generated by $tQ$, so $x'/\varpi$ extends in $R_1$ by
$tQ=\pm \varpi(\varpi/t)$. Conversely multiplication by a unit of $R_1$
takes the reference embedded $W$, $u_0$, and $\varpi x_0$ into
$R_0$, because $W,u_0\subset tR_0$ in cyclic coordinates and
$tR_1,\varpi R_1\subset R_0$. Their Gram and moment identities extend
from $\varpi\ne0$ by smooth density. The two maps are inverse.
The action is the map of norm-one units $R_0\to R_1$.
Its kernel consists of $1+c\,tQ(t)$ with $\varpi c=0$, as follows by
comparing the displayed bases. Thus the comparison retains the
Pfaffian divisor. Off $\varpi=0$ every pair is conjugate to the
reference pair, and that reference is cyclic also at $\varpi=0$.
Since the determinant divisor of the two vectors is irreducible,
the nonregular locus has codimension at least two.

For a nonisotropic projective line in even dimension the open
fixer is the residual orthogonal Borel after dividing by the scalar
sign to fix a representative of the line. The annihilator of its torus
in the adjoint lattice is $\mathbb Z(2e_1)$. In the vector
representation of $\mathrm{Spin}_{2r}$ this gives the true
$\mathrm{Spin}_3$ on a three-space $U$, with an odd Arthur string
$W$ of dimension $2r-3$. The coefficient is zero. In the body
one has $u\in U$ and the matrix
\[
 (w,y)\longmapsto (Cw+(u,y)v,-(v,w)u),
 \qquad C=f+\sum c_j e_W^{\,2j-1}
\]
where $e_W,f$ are the raising and lowering operators on $W$.
Its characteristic polynomial is $t^2$ times the even polynomial
on $I=W+\mathbb C u$, whose last coefficient is a nonzero
multiple of $(u,u)$. For $u\ne0$ the top-vector triangular
basis shows $\dim I=2r-2$, $I=\operatorname{im}\xi$, and
$\xi|_I$ is cyclic. The form
$\omega(\xi x,\xi y)=(\xi x,y)$ is nondegenerate on $I$.
A symplectic centralizer element of $\xi|_I$ extends to an
orthogonal isometry by extending on $W$, sending $u$ to its
prescribed image, and choosing a dual isotropic vector if $u$ is isotropic.
A reflection fixing $I$ corrects its determinant. The defining
identity for $\omega$ shows that the extension commutes with
$\xi$, and it lifts to the spin group. The kernel is exactly
$Z_{\mathrm{Spin}_3}(u)$, including the covering sign. The
regular pinned fiber thus has the components of the cyclic
symplectic centralizer on $I$. There is one at a nonzero
collision and there are two at a zero eigenvalue, where a regular nilpotent $N_0$
on the remaining plane contributes $\{\pm(1+sN_0)\}$. The nonzero level
vectors, including the punctured isotropic cone, are smooth
orbits, and $u=0$ has codimension three. This verifies
Lemma~\ref{lem:homogeneous-divisors}, also in $D_4$.

\emph{Oriented two-plane.}
In $\mathrm{PSO}_{2r}$, $r\ge5$, use the active vector five-space
of traceless symplectic-self-adjoint operators $X$ on a symplectic
four-space $(U,\omega)$, with $X^2=qI$. Its orthogonal complement
is the principal $(2r-5)$-string. The little $\mathrm{Sp}(U)$
acts on $u,v\in U$ with external weights $+1,-1$ for the primal
character $t^2$ of the oriented plane. The active block is the
commutator action of
$(u\omega(v,-)+v\omega(u,-))/2$. The cross block is $X$ times
the highest tail vector. Put $a=\omega(v,u)$, $b=\omega(v,Xu)$
and let the tail polynomial be $tL(t^2)$. Using its cyclic
highest vector as above, expansion in $s=t^2$ gives the total
polynomial and oriented Pfaffian
\[
 (s-a^2/4)P_o(s),\qquad \mathrm{const}\cdot ab,\qquad
 P_o(s)=s(s-a^2/4)L(s)+c(sq-b^2/4),\quad c\ne0 .
\]
Thus the outer Pfaffian is a fixed multiple of $b$. The four
columns $u,v,Xu,Xv$ have Gram Pfaffian $\pm(a^2q-b^2)$ and
give a complete symplectic frame off its zero set. At its generic
zero take $a\ne0$ and split off $\langle u,v\rangle$. The two
components of $Xu,Xv$ in the perpendicular form a two-by-two
matrix of rank one. Each column is generically nonzero. The
perpendicular $\mathrm{SL}_2$ moves their common line and the
external torus changes their ratio by its square, so the graph
still has one orbit in the fiber. The determinant has nonzero
differential there. Vanishing of either column costs two
equations, as does $a=b=0$. In these frames the centralizer of
the period acts with the values $z^2,z^{-2}$ on the two active
vector eigenlines, and trivially on their perpendicular. The
factor with eigenvalue $a/2$ collides with an outer eigenvalue
exactly at this determinant wall. There the two restrictions of
a regular unit agree at the common eigenvalue. Multiplication
by the external $z^2$ supplies the missing value, with both
lifts in the spin frame. This proves surjectivity of the joint
transfer on the simple wall. The stabilizers agree as closed
smooth subgroups by equality on the dense torus. Over the
remaining codimension-two locus use the smooth coordinates of
the columns and the principal tail, and normality. This proves
the graph marking with moment $a$. In $D_4$ triality carries
both the vector-leaf Levi and the character $t^2$ to the
spin-leaf Siegel Levi and its determinant.

\emph{Even orthogonal Siegel Levi.}
For $\mathrm{GL}_m\subset\mathrm{SO}_{2m}$ a regular frame of
the transfer consists of $(T,I,\eta)$ with $I$ a $T$-stable
maximal isotropic in the specified component and $\eta$ cyclic
for $T|_I$. Indeed, in a Witt frame the upper off-diagonal
matrix is alternating, and the Siegel unipotent radical translates
it by $TC+CT^{\mathsf t}$ for alternating $C$. On ordered
eigenlines this is multiplication by $y_i+y_j$ on its $ij$-entry.
The cyclic basis on $I$ gives the companion for $\check H$.
Hence this frame description identifies the rings also at
$y_i+y_j=0$, because in a spatial covariant its $j$th derivative in
the corresponding root direction is divisible by
$(y_i+y_j)^j$, by expanding the unipotent action. Differences
$y_i-y_j$ are already handled by the cyclic Levi companion.

Put $m=2r$ or $2r+1$. The active vector space consists of
two copies of a symplectic $2r$-space $U$, in Arthur weights
$1,-1$, with a hyperbolic plane of weight zero added for odd
$m$. In even rank the two Pfaffian colors supply $u,v\in U$,
and the body is
$\left(\begin{smallmatrix}D_0&K\\1&D_0\end{smallmatrix}\right)$
up to the fixed normalization of the trace, where
$D_0=u\omega(v,-)+v\omega(u,-)$ and $K$ is symplectic-self-adjoint.
In odd rank the middle block is $\mathrm{diag}(z,-z)$ on
$d_+,d_-$ and its cross map to $U$ has columns $u,w$.
In either case $L=\mathbb C[K]u$ is isotropic by self-adjointness.
Where $\dim L=r$, take $I=L_+\oplus L_-$, with $\eta=u_+$ in
even rank. In odd rank insert $\mathbb C d_+$ and take $\eta=d_+$.
Successive powers give a cyclic basis, by their leading terms
$K^ju$ in the alternating halves. For $\dim L=l<r$ the
isotropic Grassmannian has dimension
$l(2r-l)-l(l-1)/2$. The conditions $KL\subset L$, $u\in L$
impose $l(2r-2l)+l(l-1)/2+2r-l$ independent linear equations
for a fixed $L$. The complement thus has codimension at least
$2(r-l)$. The map to the triple chart has the same dimension
and is an isomorphism on its generic orbit. To check the
divisors in the opposite direction, fix $L$ and prescribe
$K|_L$ as a companion matrix and prescribe the pairings of $v$
(or $w$) with the powers of $u$. Put $h(s)=\det(s-K|_L)$,
$k(s)=\lambda(\operatorname{adj}(s-K|_L)u)$ for this pairing
$\lambda$, and $c=\lambda(u)$. Eliminating the two $L$-coordinates
gives, in even and odd rank respectively,
\[
 \det(t-T|_I)=h(t^2)-(2t-c)k(t^2),\qquad
 \det(t-T|_I)=(t-z)h(t^2)-k(t^2).
\]
The odd and even parts recover $h,k$ and, in odd rank, $z$.
The coefficients of $\operatorname{adj}(s-K|_L)u$ form a
triangular basis. This gives a section for every monic polynomial.
The map of smooth charts is an open immersion. Indeed it is
birational. The two symplectic forms have identical contractions
with orbit vectors on the generic coisotropic orbit, so their
difference annihilates that orbit. Composed with the inverse of
one form it has square zero, hence their top powers agree.
The map is consequently étale. The triple space over its monic
polynomial is smooth with irreducible fibers because its cover by the
Siegel unipotent-frame torsor has fibers $P$ times the vector
space of alternating upper blocks. A prime divisor missing the
open image would therefore either meet the generic orbit or be
the unique divisor over a base prime. The section excludes the
second possibility. Normality identifies the rings. The
moment is $T$ in this identification. The integral graph follows
from the Levi character comparison, using the primitive
determinant on the actual quotient.

\emph{Symplectic blocks.}
For a symplectic splitting of ranks $a,b=a+d$, take the first
$2a$-stage to be the graph of an anti-isometry onto a summand in
the larger space. Its internal flag gives $a$ triangular
$\mathrm{SL}_2$'s, and its perpendicular gives a Borel of
$\mathrm{Sp}_{2d}$. The passive Levi is
$\mathrm{GL}_2^a\times\mathrm{Sp}_{2d}$ since each intervening line
can vary freely in its plane, and the pair sums on the torus
exclude every further passive root. Thus the dual orthogonal
representation has an odd string $V$ of dimension $2d+1$ and
the doublets $W\otimes\mathbb C^2$, $\dim W=2a$. The little
group is the faithful $\mathrm{Sp}(W)$. There is one standard
coefficient for $d=0$ and none for $d>0$. These coefficient
multiplicities and the full string of dimension $2d+1$ are the
two-block entry of Proposition~\ref{prop:homogeneous-table-polarized},
applied with trivial initial Arthur and zero coefficient.

Here the following intermediate frame gives a direct comparison
independent of any general result on modules. First use an odd
string $V$ and a hyperbolic $W\oplus W^*$ with the frame group
$\mathrm{GL}(W)$. With a normalized top vector $\zeta$ its body is
\[
 T=\begin{pmatrix}C&-\zeta p^*\\p\zeta^*&N\end{pmatrix},\quad
 C=f+\sum c_i e_V^{\,2i-1},\qquad
 N=\begin{pmatrix}0&B\\B'&0\end{pmatrix}.
\]
The stars denote the orthogonal transposes, $B,B'$ are alternating,
and $p\in W\oplus W^*$. Let $s_0$ have eigenvalues $1,-1$ on
these halves and zero on $V$. With $z$ the framed $\zeta$,
$s$ the framed $s_0$ and $y=sp$, one has
\[
 sT+Ts=yz^*+zy^*,\qquad
 V'=\langle z,Tz,\ldots,T^{2d}z\rangle .
\]
The moments $(z,T^jz)$ vanish for $j<2d$ and equal one for $j=2d$.
These triangular Gram equations recover the entire framed core.

Write $q_0=D_1(t^2)$ for the monic square root of $\det(t-N)$.
Indeed with $B$ nondegenerate the product $BB'$ is self-adjoint
for the alternating form on $W$ and has symplectic eigenplanes
generically. On separate planes the eigenvalues can be prescribed
independently, and the monic square-root coefficients extend
polynomially by recursive comparison. Put $L_C=\det(t-C)$ and
$A_p=(p,(t-N)^{-1}p)$. In the core the triangular moments of
$\zeta$ give $(\zeta,(t-C)^{-1}\zeta)=1/L_C$, since the numerator after
multiplying by $L_C$ is constant with leading coefficient one.
Schur complementation in the two blocks now gives
\[
 p_T=\det(t-T)=q_0^2(L_C+A_p)=q_0q_1,\qquad
 q_1=q_0(L_C+A_p)=tD_2(t^2).
\]
For generic $N,p$, the cyclic space $\mathbb C[N]p$ takes one
eigenline in each double eigenspace and is nondegenerate, since
its projections to opposite eigenvalues pair nontrivially.
Its orthogonal complement in the hyperbolic space is
$\mathbb C[N]y$, since $s_0$ anticommutes with $N$, $s_0$ is an
anti-isometry and every $s_0 N^j$ is skew. On this complement
$T=N$ and the characteristic polynomial is $q_0$. The complementary
$T$-space containing $z$ has polynomial $q_1$. Inverting the same
Schur complement and taking the two diagonal matrix elements gives
\[
 (z,(t-T)^{-1}z)=q_0^2/p_T,\qquad
 (y,(t-T)^{-1}y)=-A_p=L_C-p_T/q_0^2 .
\]
The second identity also follows by applying $s_0$ on the cyclic
$N$-space of $p$. The two factors are generically coprime, since
the nonzero pairings of opposite eigenprojections give nonzero
simple residues of $A_p$.

Now pin $T$ to the cyclic orthogonal companion, with cyclic vector
$w$ of normalized top pairing. Its polynomial algebra
$R=\mathbb C[t]/(p_T)$ in each fiber has the pairing
$(a(T)w,b(T)w)=[t^{\deg p_T-1}]\operatorname{rem}_{p_T}(\bar a b)$,
$\bar t=-t$. The pinned slice is reduced and irreducible. Indeed over
the regular body the scheme of conjugators to the companion is smooth
over a smooth irreducible open, with geometric generic fiber the
spatial torus. Every component dominates that open by smoothness,
so there is just one, and descent by the connected spatial frames
gives the assertion. Thus $q_1(T)z=0$ and $q_0(T)y=0$, proved on
the distinct-root locus, hold throughout. Monic division gives unique
remainders $h_1\bmod q_1$, $h_2\bmod q_0$ with
$z=q_0 h_1 w$ and $y=q_1 h_2 w$ in cyclic coordinates.

For a vector represented by $a$ the numerator of its scalar resolvent
is $\operatorname{rem}_{p_T}(\bar a a)$, by pairing with the kernel
$(p_T(t)-p_T(s))/(t-s)$. The two resolvents just computed give
$q_0^2,-q_1^2$ modulo $p_T$. For the latter use
$p_T L_C-q_1^2\equiv -q_1^2$. Since $q_0$ is even and $q_1$ odd,
cancellation on the coprime locus yields
$\bar h_1h_1=1\bmod q_1$ and $\bar h_2h_2=1\bmod q_0$.
Each coefficient of these monic remainders is a regular function
on the reduced pinned slice, so both identities hold on its collision
divisors as well. The value $h_1(0)$ is a constant sign by
irreducibility. Choose the cyclic orientation making it one.
Conversely the two vectors with these remainders
recover $s$ by its displayed equation and $sz=0$. In the cyclic
basis, an anticommuting difference is multiplication composed
with $t\mapsto-t$ and is self-adjoint, so its skew part is zero.
For existence identify endomorphisms with $R\otimes R$ using
the form, where $R$ is the cyclic polynomial algebra of $T$.
The linear operator $s\mapsto sT+Ts$ becomes, up to sign,
multiplication by $t_1-t_2$. Its prescribed right hand side
vanishes modulo that difference because $zy=0$ in $R$. Take
a preimage and then its skew part. The norm remainders imply $s^2=1$ on $(V')^\perp$ and
$s=0$ on $V'$, since these polynomial identities hold on the distinct
root locus and hence on the smooth norm-unit groups. Its
eigenspaces reconstruct $W,W^*$ with their orientation. This
proves the comparison with one even and one odd factor, including
the action of ambient units by reduction. To exclude a nonregular divisor, observe that a divisor in the affine body would be cut out by
a $\mathrm{GL}(W)$-semi-invariant of weight $\det^j$. On a
principal nilpotent chain take the middle $2d+1$ places as $V'$,
and put alternate remaining places in $W,W^*$, with paired
places in opposite halves. Contracting this regular configuration
to the origin gives a strict sign constraint on $j$ for a
divisor through the origin. Interchanging the halves gives the
opposite constraint. A weight-zero equation has its value at the
origin also at either configuration. This excludes that divisor.

For the pure two-block period \eqref{eq:homogeneous-transfer}
requires \emph{two odd} unit groups, each of value one at zero.
Write $D_e=D_1(t^2)$, $\Delta=D_e(0)$, and let $h$ be the
remainder representing the even unit. Put $z_0=h(0)$,
$Q_0=(h\bar h-1)/D_e$. Its lift to a unit modulo $tD_e$ is
$h+cD_e$, where
\[
 c=(1-z_0)/\Delta=-Q_0(0)/(1+z_0).
\]
These two formulas agree wherever both are defined. At
$\Delta=0$ they retain exactly the positive component. In the
body $\Delta=\pm\operatorname{Pf}(B)\operatorname{Pf}(B')$ because
the monic square root of $\det(t-N)$ is $D_e$, by decomposing a
generic symplectic-self-adjoint $BB'$ into its two-dimensional
eigenblocks. The two alternating Pfaffian divisors are irreducible,
and exchanging the halves exchanges them. We may therefore fix
$B$ nondegenerate. Its stabilizer is $\mathrm{Sp}(W)$. In this
frame $B$ is the lowering arrow of the doublets and $B'$ is their
self-adjoint raising coefficient. Write $l,h$ for the low and high doublet vectors and
$p_l,p_h$ for the two cross vectors. Conjugate the matrix by
$\exp(\zeta\wedge(p_l\otimes h)/(2d+1))$ and multiply its
frame by the inverse. For $d>0$ the lower cross becomes
\[
 \frac{2d\,\zeta\wedge(p_l\otimes l)
           -f\zeta\wedge(p_l\otimes h)}{2d+1}.
\]
It is highest for the sum triple since $e_V f\zeta=2d\zeta$.
The double bracket vanishes by isotropy of $\zeta$ and $h$.
This and $\zeta\wedge(p_h\otimes h)$ give the two highest cross
directions, from strings of highest weights $2d-1,2d+1$.
For $d=0$ the lower term disappears, and $(\zeta,\zeta)=1$, so the second bracket supplies a rank-one multiple of
$p_l\omega(p_l,-)$ in the $\mathfrak{sp}(W)$ diagonal. A fixed
scalar on $p_l$ matches the quadratic moment of the standard.
The other diagonal correction is absorbed in the freely varying
self-adjoint raising block. These formulas recover $p_l,p_h$
and the raising block, giving the inverse frame change. This
is the prescribed slice with the same conjugated spatial matrix.
The odd-unit lifting above thus
proves the marking across the Pfaffian for every pair of ranks.
The connected flag fixer permits the finite passage to the
adjoint form.

\subsection{Links through a symplectic plane or four-space}

The shared plane carries its whole $\mathfrak {sl}_2$-moment.
For a block with $2r$-dimensional symplectic complement, $r\ge1$,
the independent dual vector space of the enlarged endpoint is
\[
 (A\otimes B)\perp N,\qquad \dim A=\dim B=2,\quad
 N=\operatorname{Sym}^{2r-2}\mathbb C^2 .
\]
Indeed the open isotropic two-stage is a graph onto a symplectic
plane in the complement. Its second minor adds a single pair sum
to the old weight lattice. In the spherical root system the two
simple directions on these paired coordinates are represented
by the two factors of $\mathrm{Spin}_4$. The old plane factor is
$\mathrm{SL}(B)$, the new one $\mathrm{SL}(A)$. The residual flag
gives the principal triple on $N$. One can check the embedded
weights directly on the two columns of the plane frame. Filtering
by their total degree replaces their pairing $1$ by pairing $0$.
On the rank-two open the latter is an isotropic two-frame, whose
stabilizer fixes the frame pointwise. Thus the new summands have
the old plane highest weight on the difference of the two entries
and an independent multiple of their sum. Rank at most one has
codimension at least two in this quadric. Comparing leading
weights of products gives the old valuation cone and one extra
rank-one inequality, and the two associated root groups give the
stated actual $\mathrm{Spin}_4$. Lifted colors from the old
endpoint keep their orders there.

Let $Y_B$ be the traceless two-by-two moment already present, and
write $b=-\det Y_B$. The new endpoint matrix has active block
$1\otimes Y_B$, cross term $X\wedge\zeta$ with
$X\in A\otimes B$ and highest $\zeta\in N$, and tail
$C=f+\sum c_j e_N^{2j-1}$. If $\det(t-C)=tL(t^2)$, the endpoint
polynomial is
\[
 t(t^2-b)P_o(t^2),\qquad
 P_o(s)=(s-b)L(s)+k\det X,\qquad k\ne0 .
\]
Indeed the active resolvent is $(t+1\otimes Y_B)/(t^2-b)$,
the square-pairing of $X$ is its determinant up to scalar, and
the top-vector resolvent of $C$ has constant numerator.
This computation also works for $\dim N=1$.

We give the integral matching of this matrix, since iterating an
identification away from the discriminant would lose the common
plane. Pin the plane to
$K_b=\left(\begin{smallmatrix}0&1\\ b&0\end{smallmatrix}\right)$
and write $J_b=\{p+qK_b\mid p^2-bq^2=1\}$. A section is
$X=a_+\otimes b_-+\delta a_-\otimes b_+$ with
$\delta=\pm\det X$ in symplectic bases. Where $X$ is invertible
it determines the $A$-frame. On its determinant wall the rank-one
tensor, outside zero, determines an $A$-line and a $B$-line.
Off the two eigenlines of $K_b$ the latter is a single
$J_b$-orbit at a generic $b\ne0$. The section is in that orbit.
The rank-zero condition and the excluded line condition on the
wall each have codimension at least two in the full body. The
determinant has nonzero differential on the rank-one locus.
At the origin of the section the successive arrows pass through
the bottom two tensor lines, the entire tail, and the top two
tensor lines. Thus its matrix is principal. The added parameters
have positive principal degrees, so conjugating in decreasing
principal weight eliminates $[\mathfrak p,e_{\rm prin}]$ and
gives the pinned Kostant representative over the whole section.

On the genuine centralizers the endpoint restricts the odd
norm-one unit to its outer and plane factors, with value one at
zero before the spin lift. The old factors multiply their plane
values in the common $J_b$ with the sign of the plane action.
Off a collision these are independent by polynomial remainders.
At a single collision $P_o(b)=0$ the two values on the common
root must agree. A free plane value from the other endpoint
supplies the missing value. The kernel consists of the same
elements as the section stabilizer on the dense torus and both
extend smoothly across the simple wall because the equal-value condition
is smooth, and the scalar lift is the finite étale spin isogeny.
Keep the simultaneous sign in the common plane before taking
the indicated central quotient. At intersections of two such
walls, or of one with $b=0$, the complement removed in the
smooth body and in the true centralizer over the base has
codimension at least two. This identifies the rings everywhere.

More explicitly, for two bare endpoints the two moment matrices
are $Y_B,-Y_B$ in opposite frames. Enlarging one or both
replaces the indicated matrix by the matrix above. For three
endpoints the inducing coefficient is the cube of the three
standard planes, since the three independent prime orders on pairwise
sums of fundamental weights have the half-sign coordinates of
this tensor. Regard the cube as a pair of matrices $(u,v)$.
On the common pinned section take $(I,K_b)$. Its three moments
are $K_b,-K_b,K_b$, and the stabilizer in $J_b^3$ is
$s_1s_2^{-1}s_3=1$. This equation holds over $b=0$ with both
signs, by multiplying $p+qK_b$ in the quadratic algebra.
When the three moments are nonzero, one can take an invertible
combination of $u,v$, normalize it, and use the cyclic basis of
the other traceless matrix. This gives the stated orbit.
The failure of one moment to be nonzero has codimension three. For the third moment, the two columns span an isotropic
subspace in the determinant four-space, whose maximal isotropic
planes have two one-dimensional rulings. A frame therein has
dimension four. Permuting the tensor factors handles the other
two moments. This proves the two- and three-plane results,
including bare arms. Applied to the split torus in a bare
$\mathrm{PGL}_2$, the same replacement also proves the
$\mathrm{Sp}_{2r}\times\mathrm{SO}_2$ plane-torus graph in
the adjoint symplectic group. Its primitive character is $t^2$,
and the old $B\oplus B^*$ carries the two opposite unit charges.
In type $B_2=C_2$ this is the Levi fixing a line and a dual pair
of isotropic two-spaces in the five. The other Levi has weights
$\det,\det^{-1},\operatorname{End}_0(\mathbb C^2)$ and was
excluded by the flag signs.

There is a scheme version of the replacement for a marked old
endpoint with moment $Y_B$. Pull its regular frame down to the
plane Kostant section. By \eqref{eq:homogeneous-transfer} this
removes the plane frame and keeps the positive action of
$J_b$ on the old gauge centralizer. On the new side use the
preceding one-arm section with the opposite $J_b$-action.
Their product over $b$ modulo that action identifies the two
copies of the plane value. On centralizers this follows from
\[
 (u,h)\longmapsto (u_{\rm out},\,u_{\rm plane}h).
\]
the kernel is the antidiagonal plane group, with its common
covering sign. This is an identity of smooth group sheaves,
including at the double root of the quadratic algebra. Taking
the equalizer of the commuting translations identifies the
regular functions. The passage from a plane section to the
regular spatial open is its smooth conjugating-frame torsor.
On either side the omitted nonregular subset has codimension
two. For an old marked smooth affine model this also follows
directly from equality of its functions with the regular-open
functions, since an omitted prime divisor would strictly enlarge
them, by taking sections of its divisorial sheaf on the affine
model. In the resulting associated bundle the equation is the
matrix equality with $Y_B$. The new $X,c_j$ are free. In
particular the construction specializes at $Y_B=0$ with its
scheme structure.

\emph{A linear block at one end.}
The subgroup on the bare block in
$\mathrm{PGL}_{p+2}\times\mathrm{PGL}_2$ consists of
$([a\oplus b],[b])$. For $p\le3$ its charged weights were
computed above. For $p\ge4$ work first with the common-scalar
quotient of $\mathrm{GL}_{p+2}\times\mathrm{GL}_2$.
The active four-space $U$ and the plane $B$ give inducing
group $S(\mathrm{GL}(U)\times\mathrm{GL}(B))$ and coefficient
$\bigwedge^2 U\otimes B$. The other $p-2$ places are a principal
string. Pin the external matrix to
$\left(\begin{smallmatrix}s&1\\c&s\end{smallmatrix}\right)$.
In terms of the wedge pairing the two bivectors $\eta,\zeta$
satisfy
\[
 (\eta,\eta)=-2,\qquad(\eta,\zeta)=0,\qquad
 (\zeta,\zeta)=2c .
\]
Consequently $\eta$ is a symplectic frame up to $\mathrm{Sp}_4$.
The primitive bivector $\zeta$ gives exactly the traceless
symplectic-self-adjoint part of the active four-by-four matrix.
The scalar part is $s$. This identifies the partial section
with the two-block linear period for sizes $2,p$. Its additional
centralizer is the units of the quadratic algebra of the shared
block, acting by reduction of the same polynomial as on the
two-block frame. This action holds throughout the quadratic
discriminant by polynomial evaluation. Nonregularity of the
external matrix requires all three traceless Gram entries to
vanish. Two vectors then span a totally isotropic subspace in
the nondegenerate wedge six-space, a locus of codimension three.
The linear-period comparison and normality give the joint
marking. The ambient character
$(\det g)^{2/(p,2)}(\det h)^{-(p+2)/(p,2)}$ on the common-scalar
quotient restricts to
$(\det a)^{2/(p,2)}(\det b)^{-p/(p,2)}$. It supplies the finite
isogeny to the adjoint product with the primitive character
graph. Enlargement keeps this generator since the new kernel is
a connected perfect symplectic group. This covers the one-plane
endpoint as well.

\emph{Two links through a middle four-space.}
Let $E_0$ be a symplectic four-space, $Z=B_1\otimes B_2$ the
symmetric product of the two endpoint planes, and $F\colon E_0\to Z$.
The bare module is this matrix space. The four prime weights are
the second middle fundamental weight, each endpoint first weight
plus the first middle weight, and the sum of the endpoint first
weights with the second middle weight. Evaluating their order
functionals gives precisely the weights of $E_0\otimes Z$.
The three moments, with the adjoint taken for the two forms, are
\[
 T_E=F^\dagger F/2,\qquad
 -FF^\dagger=Y_1\otimes 1+1\otimes Y_2 .
\]
Insert the preceding plane frames independently at the two
endpoints. Their squared polynomials are $(u-b_i)P_i(u)$,
where $b_i=-\det Y_i$. The middle polynomial is
$t^4-ct^2+a^2$, with $c=(b_1+b_2)/2$ and $a=(b_1-b_2)/4$,
by the four half-sum eigenvalues. Over the entire base take
\[
 S=\mathbb C[b_1,b_2][x,y]/(x^2-b_1,y^2-b_2),\quad
 s=(x+y)/2,\quad v=(x-y)/2.
\]
Then $sv=a$, $s^2+v^2=c$. In cyclic middle coordinates
$F_*(p(t))=2p(-s)$, with forms given by the top coefficients
$[t^3]\bar p q$ and $[xy]\bar p q$. Use the middle basis $1,t,t^2,t^3-ct$.
The four columns of $F_*$ are
\[
 2,\quad -(x+y),\quad c+xy,\quad a(x-y).
\]
Multiplication gives $F_*^\dagger F_*=2t$ and
$-F_*F_*^\dagger=x+y$. Conversely take any four columns satisfying
the pinned Gram equations for $t^4-ct^2+d$. Subtract $c/2$ times
the first from the third. The first three adjusted columns then have
the constant Gram matrix of $2,-(x+y),xy$. The first and third
pair to $2$, the second has norm $-2$, and all other entries vanish.
They span a nondegenerate direct summand over any complex test ring.
With the ambient orientation their ordered exterior product determines
the normal, normalized as $x-y$ of norm $2$ for the reference triple.
Thus the triple and its normal determine a unique oriented isometry
$o$ from the reference frame, polynomially over the test ring.
The last Gram equations put the fourth column on this normal line.
Half its pairing with $o(x-y)$ recovers its coefficient $a$, and its
norm equation is $a^2=d$. This gives the inverse to $(a,o)\mapsto
oF_*$ even for nilpotent $a$ at $d=0$. In this orientation
$b_1=c+2a$ and $b_2=c-2a$. Consequently on the entire scheme
section the positive middle action of $h(t)\bar h(t)=1$ translates
the endpoint frame by $h(s)$, since precomposition with $h^{-1}$
evaluates $h(-s)^{-1}=h(s)$.
At $a=0$ we have $s^3=cs$. More generally the scheme kernel is
$1+\lambda(t^3-ct)$, $a\lambda=0$. At $b_1=b_2=0$ the two
signs are still distinct and the $t^3$ additive direction
is the kernel. Splitting the middle action into the two plane
frames has the simultaneous-sign ambiguity, which is exactly
the central frame quotient. The incidence uses the ten
quadrics $F^\dagger F=2T_E$ even at zero. Thus neither the
multiple-root transfer nor the middle moment is lost by adding
the endpoint tails.

\emph{A common four-space and one symplectic complement.}
Write $p$ for the rank of the complement, so the large primal
group has rank $p+2$. At $p=1$ the entire little group is
$\mathrm{Spin}_7\times\mathrm{Spin}_5$ on the adjoint input,
and all five prime orders belong to the orbit of the tensor
of the eight-spin with the four-spin. At $p=2$ the little
group in the first $\mathrm{Spin}_9$ is $\mathrm{Spin}_8$,
and the eight is one fixed half-spin. For a direct lattice
test the prime generators at large rank are
\[
 \omega_1+\phi_1,\quad\omega_2+\phi_2,\quad
 \omega_3+\phi_1,\quad\omega_4,\quad\omega_2,\quad
 \omega_1+\omega_3+\phi_2 ,
\]
where $\omega$ and $\phi$ refer to the large and middle
symplectic factors, and $\omega_4$ is omitted at $p=1$.
On the five contributing coordinate functionals the large
signs at $p=2$ are $+--+,-+-+,-++-,++--,+-+-$ in units
of $1/2$. For $p=1$ drop the last sign. The two middle signs
vary independently. The degree-one test and the residual
dimension $32$ give exactly these representations by the
trivial-Arthur calculation. The root $\alpha_3+\alpha_4$
at $p=2$ accounts for the second fork of $D_4$, so the other
eight-dimensional representation would give the wrong lattice.

For $p\ge3$ let $Z$ be that half-spin of $\mathrm{Spin}_8$,
$U_8$ its vector eight, and $F\colon E_0\to Z$. The complementary
orthogonal string is $\operatorname{Sym}^{2p-4}\mathbb C^2$.
The trace forms of $Z,U_8$ agree on the Lie algebra by summing
the eight squared Cartan weights. In the body the middle moment
is still $F^\dagger F/2$ and the large moment has active block
the triality transport of $-FF^\dagger$, a cross vector
$v_8\in U_8$ times the highest tail line, and the principal
tail with its odd-power coefficients. Pin the middle moment
to its symplectic companion. In its cyclic basis the Gram
equations fix three columns to an ordered triple $l,v_0,l'$
with $(l,l')=2$, $(v_0,v_0)=-2$ and all other entries zero.
The fourth adjusted column $w$ is perpendicular to it and
$(w,w)=2d$. The other independent companion parameter is $c$.
These are equalities of the Gram matrices, so this normalization
is valid on the entire partial section. The stabilizer upstairs
is $\mathrm{Spin}_5=\mathrm{Sp}_4$ in $\mathrm{Spin}(Z)$,
since it contains the covering kernel. In this frame
\[
 -FF^\dagger=l'\wedge v_0+(c/2)l\wedge v_0+l\wedge w .
\]
The first and second terms give the lowering and raising
directions for the three-space. On the other eight its
$3+5$ splitting acts as a doublet times the four-spin because its
weights are the eight half-sums of the three free torus
entries. Therefore the last term is the highest doublet
endomorphism times a traceless self-adjoint endomorphism of
the four-spin. Together with $c$ and $v_8$ these are exactly
the body coordinates of the unframed two-block symplectic
calculation, for ranks $2,p$. This identifies the partial
section over the \emph{large Lie moment}. The common block is
also identified over the base. If the middle eigenvalues are
$\pm s_1,\pm s_2$, its polynomial in the squared large
coordinate is
\[
 (u-c)^2-4d,\qquad c=s_1^2+s_2^2,\qquad d=s_1^2s_2^2 .
\]
It divides the large polynomial since in each active two-dimensional
eigenspace a vector kills the one crossing functional, and
monic division extends the identity over the base. The other
generic factor has degree $p>2$ and is irreducible even over
the regular centralizer function field, since its ordered roots
are permuted transitively and the torus fiber is geometrically
integral. This singles out the common quadratic. Its two vector coordinates
on the shared orthogonal five are $s_1+s_2,s_1-s_2$. Thus the four
spin weights are $\pm s_1,\pm s_2$. With the based orderings this
gives the projection to the shared block on the external invariant
moment of the large pinned frame.

We compute the middle centralizer action on this frame. Write
$P_1,P_2$ for the large and middle spatial factors. On the cyclic
middle section a norm-one unit $h$ acts by $F\mapsto Fh^{-1}$.
Apply a compensating lift in $\mathrm{Spin}_8$ carrying the old triple
to the resulting triple and multiply the large frame by that lift.
The lifts differ by the stabilizing $\mathrm{Spin}_5$, hence give
the same associated-bundle point. The equality
$(Fh^{-1})(Fh^{-1})^\dagger=FF^\dagger$ preserves the large moment.

Order the distinct generic eigenvalues in the two factors. Let
$L_i\colon\mathfrak t_Q^*\to\mathfrak t_{P_i}^*$ be the linear maps
on the ordered gauge Cartan, with $Q$ the dual of the original
isotropy. Here $L_1$ is injective, and the common quadratic just
identified gives $L_2$. The large torus acts transitively on the
generic doubly pinned fiber by the two-block comparison. The connected
middle torus fixes its gauge base value, since the possible values
over the large invariants form a finite set. Commutation with the
large translations thus makes the middle action translation by a
homomorphism $\psi\colon T_{P_2}\to T_Q$. For $y\in\mathfrak t_{P_2}$
choose $x\in\mathfrak t_{P_1}$ with $L_1^*x=L_2^*y$. At the
regular values these vectors are the gradients of local functions on
the two invariant quotients, by étaleness of the ordered Cartans.
The pullbacks of the functions have the same differential on the
joint section and both differentials vanish on spatial orbit
tangents. These spaces span the full tangent, since conjugating the
two regular frames is a smooth cover. Hamilton's identity for the
two moments of the prescribed induction gives
$d\psi(y)=L_1^*x=L_2^*y$, with the same sign for both spatial
actions. This determines the integral torus homomorphism in
characteristic zero.

In fact on the primal gauge torus the projection takes only the
shared $\mathrm{Sp}_4$ block, modulo the common sign. On the dual
torus its formula is therefore
\[
  h\longmapsto[1,h]\quad\text{in}\quad
  Q=(\mathrm{Spin}_{2p+1}\times\mathrm{Spin}_5)/
          \langle(\epsilon,-I_{E_0})\rangle ,
\]
where $\epsilon$ is the nontrivial spin kernel element in the
outer factor and $\mathrm{Spin}_5=\mathrm{Sp}(E_0)$. In particular
$[1,-I_{E_0}]=[\epsilon,1]\ne1$. Thus the middle action agrees
with the based transfer on the generic frame, including its central
sign. The norm-one centralizer on the middle cyclic section is smooth
over the invariant base. Its base change to the pinned gauge family
is smooth over that family. Equality of the two action morphisms
extends to the discriminant by density and separatedness.
The nonregularity of $F^\dagger F$ in the middle has
codimension at least two. Indeed, on full-rank column frames the Gram
map is submersive, and rank at most three for an eight-by-four
matrix has codimension five. The resulting marked algebra
therefore retains the middle moment on every fiber. For example
its zero Gram fiber consists set-theoretically of the two
maximal-isotropic rulings and their smaller-rank limits.
The defining ideal remains the Gram ideal in the incidence.
The connected flag condition here is that the simultaneous
negative sign is removed. Indeed the two paired-plane flags
inside the shared four-space and its external Lagrangian flag
give three distinct ordered lines in one plane. Fixing them
forces precisely that sign, with a connected Borel on the
complement. The same three-line test gives the central quotient
for the triple-plane links.

\subsection{The exceptional embeddings with perfect isotropy}

\emph{The Cayley plane and the six-dimensional quadric.}
For $\mathrm{Spin}_9\subset F_4$ the highest short root is
primitive in the eigenlattice because the $26$ restricts to the
sixteen-spin, the nine-vector and a trivial line. The passive
Levi is $B_3$ and the dual long-root $\mathrm{SL}_2$ commutes
with its dual $C_3$. The mixed summand in the dual Lie algebra
is the plane times the primitive exterior cube of the symplectic
six. The principal weights on the six are $\pm1,\pm3,\pm5$.
In its primitive cube they give one string each of highest
weights $9,3$. There is no even-sphere coefficient. For
$\mathrm{SL}_3\subset G_2$ the homogeneous space is the
trace-one norm-zero octonion orbit. The coefficient of a lowest
nonzero weight in its seven-dimensional representation has one
simple zero on the open-chart boundary (the norm equation on
that hyperplane is $a(1-a)=x_2y_2+x_3y_3$ with a free
coordinate). It gives the primitive eigencharacter and the
even-sphere plane coefficient. In the dual algebra the mixed
summand is the long-root plane times the short-root string of
highest weight three. Proposition~\ref{prop:homogeneous-table-rank-one} fixes the
normalized roots and passive Levi nodes. The ordinary even-sphere
rule gives the indicated coefficient at the simple zero.
The polarized rows of Proposition~\ref{prop:homogeneous-table-polarized}
give the same semisimple modules on these split zero-coefficient inputs.
\cite[\S4.3.3]{bzsv}

In both cases the body has two columns $v,u$ of the little
long-root $\mathrm{SL}_2$, and the independent scalars of the
principal tail. Their degree pairs are $(11,5)$ and $(5,1)$,
respectively. Put $d=\det(v,u)$. For $d\ne0$ the unique frame
$v=e_+,u=d e_-$ identifies each fiber with a spatial group
frame. Its matrix is regular even at $d=0$, since the top mixed
root in the $v$-direction and the lowering simple roots of the
passive Levi form a simple system, and their coefficients are
units. Principal-weight elimination therefore gives a polynomial
conjugator to the pinned section. The invariant ring is the
polynomial algebra in $d$ and the tail coefficients.

Here one must determine which sheet of the spatial quotient this
algebra defines. The frame orbit for $d\ne0$ has trivial
stabilizer and codimension the rank. The tangent of its centralizer
is its symplectic perpendicular. The quotient is finite over the
ambient quotient by normalized moment finiteness for a smooth
affine coisotropic neutral induction meeting the nilcone.
For $F_4$ the half-degrees of its generators are $2,4,6,8$,
and the ambient degrees are $2,6,8,12$. Their products give
degree three. Away from $d=0$ the moment is submersive, since
the Lie stabilizer there is zero. Its Jacobian on the quotient
has degree eight, hence is a nonzero scalar times $d$.
Contracting the $v$-direction on that divisor leaves the full
principal $C_3$ slice in the perpendicular of the long root.
Thus the cover has simple ramification on its long mirror and
is unramified on short mirrors. Squared meridians around mirrors
are trivial on sheets. They normally generate the kernel of
the braid group map to the Weyl group by filling disks in the
ordered Cartan. The short reflections generate $W(D_4)$, and
the quotient $S_3$ permutes the three long-root octets. The
stabilizer of a sheet is therefore the specified $W(C_4)$,
of index three, up to simultaneous ordering. For $G_2$ the
two half-degrees are $2,3$ against $2,6$. The invariant cubic
on the three eigenvalues summing to zero changes sign on
interchanging sheets, and its square is a nonzero multiple
of $d^2$ after the quadratic generator is fixed (on $d=0$ the
ambient value lies on the long mirror). These are exactly
$W(A_2)\subset W(G_2)$ and the two possible orderings of its
cubic. Normalization identifies these covers over the whole
spatial quotient.
\cite[Prop.~3.5.3]{bzsv}

It remains to compare extension on $d=0$. In the chart $v=e_+$,
$u=y e_++d e_-$ the unipotent restoring the normalized frame
is $\exp(yN/d)$, $Ne_-=e_+$. Thus a spatial covariant $l$ in
that frame extends precisely when $N^j l\in d^j V_l$ for each
$j$, where $V_l$ is its representation lattice over the local
ring. The complement $v=0$ has codimension two. In the actual
centralizer model the test amounts to integrality of the
projections to the ordered torus weights, since distinct torus
characters are independent Laurent monomials. At a generic
unramified mirror restriction of the cameral functions is an
isomorphism because the ordered covers there have the same inertia
in the two Weyl groups, and the regular-centralizer components
are the identity components for both adjoint groups.

At the ramified divisor work over its completed DVR with
algebraically closed residue field. The semisimple part has
one rank-one Levi. Remove the Lie directions outside it
successively using invertibility of the adjoint of the
special value on that complement. The conjugator starts
$1+dA+O(d^2)$ with $(\operatorname{ad}N)^2 A=0$ since the
root is long. This change also preserves the exponential
integrality test, since in the faithful $26$ or seven all long-root
strings have at most two weights, so $N^2=0$ and
$NAN=-[N,[N,A]]/2=0$. The possible pole in conjugation by
$1+yN/d$ consequently vanishes, for the inverse as well.
In the resulting rank-one block the upper entry is a unit,
the diagonal lies in $(d)$, and the eigenvalues are $\pm d$
times a unit by simple ramification. Consequently its primitive
eigenvectors are $x+dh_+y',x+dh_-y'$ with $h_+-h_-$ a unit.
On $\operatorname{Sym}^m$ their products have coefficient matrix
$\mathrm{diag}(1,d,\ldots,d^m)$ times an invertible matrix,
by taking the symmetric power. Thus integrality of all
projections is exactly divisibility of the coefficient of
$x^{m-j}(y')^j$ by $d^j$. Applying $N^j$ and taking the
$x^m$ coefficient gives the same condition. Restricting each
spatial representation to the central torus times this
$\mathrm{SL}_2$ proves the comparison for all covariants.
Flatness of the determinant family and smoothness of the true
centralizer over its base leave only these divisorial tests.
This proves the two markings.

\emph{The spin inclusions in odd orthogonal groups.}
For $G_2\subset\mathrm{SO}_7$ and
$\mathrm{Spin}_7\subset\mathrm{SO}_9$ the eigenlattices are
generated respectively by $e_1+e_2+e_3$, and by
$e_1,e_2+e_3+e_4$, by intersecting the spin weight monoids on the
simply connected covers with the vector lattice. The three
equal coordinates give passive $A_2$. On the spatial standard
symplectic space the Arthur strings are therefore
$U\otimes\operatorname{Sym}^2\mathbb C^2$ and, in the second
case, an additional trivial plane $L$. The full little groups
are $\mathrm{SL}(U)$ and $\mathrm{SL}(U)\times\mathrm{SL}(L)$,
as follows from the rank-one reflections on these independent
multiplicities. There are no split colors or higher even-sphere
localizations, since the only candidate in the second case on the
first coordinate would require the full $B_4$ localization to
have stabilizer $\mathrm{SO}_8$. The invariant-volume body has
variables $b,Y\in\mathbb C\oplus\mathfrak{sl}(U)$, and in the
second case $Z\colon L\to U$. In the three-string eigenvector
equation eliminate the two rows
$u_2=t u_3$, $u_1=(t^2-2b)u_3$. The remaining equations are
\[
 ((t^3-4bt)I-4Y)u_3=Zl,\qquad tl=-Z^\dagger u_3
\]
with the $L$ terms absent in the first case. Writing
$h=-16\det Y$, $z=\det Z$, one obtains
\[
 (t^3-4bt)^2-h,\qquad (t^4-4bt^2+z)^2-ht^2 .
\]
In the first case the three gauge eigenvalues on a long
$\mathrm{SL}_3$ sum to zero and the Weyl group permits their
permutations and simultaneous negation. In the second case
take the four even-parity half-sums of the three spin
coordinates. They too sum to zero, and the signed permutations
of the three coordinates give all permutations of the four half-sums and their
simultaneous negation. Hence $-4b,h$ and, when present, $z$
are precisely the elementary gauge invariants $s_2,s_3^2,s_4$.
The invariant ring in frame coordinates is polynomial in them, as one sees for invertible $Z$ by normalizing it to $\operatorname{diag}(1,z)$
and using conjugation of $Y$. This section extends to all $z$.
On the simply connected input covers the monoids and roots are
those of Proposition~\ref{prop:homogeneous-table-spin-and-fixed}.
Descent to the special orthogonal groups retains $2\omega_3$,
respectively $\omega_1,2\omega_4$, since the spin fundamental weight
has nontrivial central sign. The split zero-coefficient entries of
Proposition~\ref{prop:homogeneous-table-polarized} give the two
semisimple Arthur multiplicities in these vector coordinates.

A regular symplectic matrix is cyclic. At nonzero $t$ the
remaining two-by-two pencil has kernel dimension at most one
when $Y\ne0$. At $t=0$, $Z$ of rank one gives a one-dimensional
kernel precisely if its image line is not a $Y$-eigenline.
Thus the bad sets have codimension at least two. Indeed $Y=0$ has
codimension three, $Z=0$ four, and rank one with invariant
image line costs two equations. The determinant differentials
are independent on the remaining locus. The generic body
stabilizer is a single torus and the orbit codimension equals
the dimension of the spatial Cartan modulo this torus, giving
coisotropy. At each generic gauge root the regular body in its
fiber is one orbit, by conjugating $Y$ and normalizing $Z$.
$z=0$ is not a gauge root in the second case since each
half-sum involves three entries. Nonzero opposite eigenvalue
clusters of a cyclic symplectic operator have connected
centralizer, the units on one Jordan string determining the
other. At the short $G_2$ wall the zero-primary plane adds
the two signs of a regular $\mathrm{SL}_2$ nilpotent. The
scalar $-1$ of the little $\mathrm{SL}(U)$ identifies them.
These reduced pinned fibers are therefore connected, as required
for the adjoint dual of either simply connected gauge group.
Lemma~\ref{lem:homogeneous-divisors} gives the markings.

\emph{The fixed subgroups $F_4\subset E_6$ and $G_2\subset D_4$.}
In the first case the weight monoid on the simply connected
form has generators $\omega_1,\omega_6$ and restricted simple
directions $2\omega_1-\omega_6,2\omega_6-\omega_1$. The two
end weights have opposite central characters of order three, so
$a\omega_1+b\omega_6$ descends precisely when $3\mid a-b$.
Intersecting with the root lattice leaves the saturated torus orthogonal to
the passive $D_4$, with little $\mathrm{SL}_3$ in the simply
connected spatial group. The principal $D_4$-strings in the
annihilator have highest terms a traceless $3$-by-$3$ matrix
$Z$ of weight eight and two scalars $b,d$ of weights four and
twelve. This can be read by restricting the adjoint representation. Indeed
$\mathfrak d_4$ has principal exponents $1,3,3,5$, and each
of its three outer eights restricts to a seven-string and a
singleton. The two weight-eight invariant lines of the Cartan
and the six off-diagonal lines form $\mathfrak{sl}_3$. The
little Lie algebra itself is removed by the moment condition.
The monoid and directions here are those of
Proposition~\ref{prop:homogeneous-table-spin-and-fixed} on the simply
connected input. Proposition~\ref{prop:homogeneous-table-polarized}
identifies the principal passive triple and the zero coefficient.

Put a cyclic $Z$ in its traceless companion with polynomial
$t^3+z_2t+z_3$. The three frame columns can be normalized in
$\mathrm{SL}_3$ by an étale cube root. The stabilizer is the
norm-one group of this cubic algebra, smooth since the
differential of the determinant on scalars is multiplication
by three. At the companion the two subdiagonal entries of
$Z$, together with the four passive lowering arrows, form a
principal Whittaker fiber. Their principal diagonal is the
Arthur diagonal plus $\operatorname{diag}(8,0,-8)$ on the
three. In particular the spatial body is regular. The
noncyclic locus in $\mathfrak{sl}_3$ has codimension three because for the largest stratum the repeated semisimple eigenvalue
leaves a $\mathrm{GL}_2$ centralizer and one eigenvalue
parameter. Noncyclic $Z$ has a noncommutative centralizer in
the little group, and so gives a nonregular body. The four
invariant parameters have neutral degrees $4,12,16,24$.
The spatial invariants of degrees $5,9$ vanish by this grading.
The finite map to the remaining four coordinates has degree
one by comparing the four degrees. Finiteness follows from
the normalized moment theorem as above (the generic frame
stabilizer is the rank-two Cartan of the little group, and the
generic orbit has codimension four). For the primal pinned
involution the action on invariants of degree $j$ is $(-1)^j$
since it acts as $-w_0$ on the Cartan. Its fixed Weyl group
is generated by the simple orbit products, by successively
removing a $\theta$-orbit of descents. Thus the fixed Cartan
quotient of $F_4$ maps finitely and generically injectively to
the same normal four-space. This identifies the genuine base.

For triality the little group is the product of three
$\mathrm{SL}_2$'s in $\mathrm{Spin}_8$ on adjoint input.
In vector coordinates write the eight as
$(A\otimes C)\perp(U\otimes B)$ for four area planes. Arthur
acts on $B$. Its annihilator has one scalar $b$ and
$X\colon A\otimes C\to U$ acting in the highest cross line. The
coefficient is zero. With $\Delta$ the discriminant of the
two-by-two determinant pencil, normalized so the quadratic
algebra is $L_\Delta=\mathbb C[z]/(z^2-\Delta)$, its
characteristic polynomial and oriented Pfaffian are
\[
 t^8-2bt^6+b^2t^4-4\Delta t^2,\qquad 0 .
\]
Indeed the mixed block and its transpose pair through one
highest $B$-vector, and eliminating the lower $B$-row gives
the Gram determinant of the two matrices of $X$. Off the
three loci of flattening rank at most one, a member of each
of the first two pencils has nonzero determinant, since a pencil
consisting of singular matrices has a common image or kernel.
Normalize their binary determinants to one, smoothly since the
radial derivative is two. In these area bases $X$ is the
multiplication of $L_\Delta$ in the basis of the unit and a
traceless generator whose square is the pencil discriminant.
The stabilizer is two independent norm-one units, the third
acting by their product. At $\Delta=0$ it is
$\mu_2^2\times\mathbb G_a^2$. All three excluded flattening
loci have codimension three. In the normalized tensor frame
the two nonzero multiplication arrows and the Arthur lowering
arrow put the moment in the regular Whittaker orbit. Equivalently
its zero-parameter vector Jordan type is $(7,1)$ and its
higher terms lie in the opposite principal Borel. The fixed
$G_2$ torus on the vector eight has eigenvalues
$0,0,\pm x_1,\pm x_2,\pm x_3$, $\sum x_i=0$. Its quotient
is polynomial in $s_2,s_3^2$, giving exactly the displayed
closed subbase.

For both foldings the transfer on all regular centralizers is
smooth and onto. Its differential is cotangent pullback under
the closed subbase because the gradients of invariant functions at a
pinned regular covector give its full centralizer Lie algebra,
and the two identifications agree on the ordered Cartan.
The target regular centralizers are connected, since in the
adjoint group the center of every Levi is connected and the
centralizer of a principal nilpotent in its unipotent radical
is connected. On a generic ordered frame the kernel is the
annihilator of the fixed Cartan. For $E_6$ diagonalize $Z$
in the little group. Its Cartan centralizes the whole passive
$\mathfrak d_4$, and is its full connected torus annihilator
by the weight lattice above. For triality the multiplication
tensor has two diagonal norm-one parameters. On vector
eigenlines they give the two relations complementary
to $(0,x_1,x_2,x_3)$ with $\sum x_i=0$. In norm coordinates
$\alpha,\beta$ on the two eigenidempotents, three slots carry
$\alpha\beta$ and the fourth carries $\alpha/\beta$, with
inverse weights on their partners. The latter slot has spatial
eigenvalue zero, and the body on the three slots has trace zero.
The connected little torus with these characters inside the
spin torus is therefore the full connected annihilator. These stabilizers and the
transfer kernels are flat closed subgroups over the whole base.
Each is therefore the schematic closure of its generic fiber.
This proves equality even at the triply repeated cubic root
in $E_6$, where the kernel is $\mu_3\times\mathbb G_a^2$.
Normality and the computed codimension of the excluded matrices
give the full marked algebras in both cases.

\begin{theorem}\label{thm:homogeneous}
Let $X=G/H$ be a smooth affine spherical homogeneous space over
$\mathbb C$ with connected open Borel stabilizer and a specified
inverse-right eigenvolume. Its ordinary vacuum admits a marking.
This includes each occurring character graph obtained by embedding
$H$ in $G\times H/[H,H]$ by the quotient character torus.
\end{theorem}

\begin{proof}
We assemble the calculations on the integral groups and then restore
the specified volume. For a simple adjoint factor the block and
sphere calculations cover the classical symmetric subgroups and
the two Levi embeddings in rank two. The perfect exceptional
embeddings are the two rank-one spaces, the two odd orthogonal
spin inclusions and the two foldings just treated. In cases 20,
24 and 26 of the exceptional wonderful list the subgroup is
connected on the simply connected presentation and contains the
ambient center. Its wonderful lattice has a basis element
$2\alpha$ for an ambient simple root. Thus $\alpha$ is a character
in the adjoint lattice, outside the eigenlattice although its
double belongs to it. This contradicts saturation for a connected
open Borel stabilizer. The remaining exceptional simple-ambient
graphs with a character are exactly the oriented-plane spin
embedding of Lemma~\ref{lem:homogeneous-plane-spin} and the two
end Levis of Lemma~\ref{lem:homogeneous-exceptional-levis}.
The finite-fixer and empty-passive-diagram rows were handled on
their full graphs in the trivial-Arthur calculation.
\cite[Prop.~2.3 and \S3, cases~1--41]{bravi2015}

For nonsimple adjoint factors the strictly irreducible list
consists of the diagonal, successive linear and orthogonal
branching, two or three symplectic blocks with common plane,
the linear block with a plane, and the two links with common
four-space. In successive linear branching the connected
subgroup has dimension $p^2$, the sum of the two flag
dimensions, so its graph also falls under the finite-fixer
calculation. The one-plane endpoint of the linear/symplectic
family is included. Omitting the normalizing block torus, as
in Avdeev's case~4, yields a terminal torus restriction of
that family. Thus every factor in the primitive graph
reduction has been marked, including all external characters.
The product, free central torsor, commuting torus restriction
and finite central transfer in the reduction give a single
unital algebra identification over every spatial Lie generator
of the original group, with the grading of
Definition~\ref{def:marking}.
\cite[\S1.4, Table~1]{avdeev2010}

Finally $\det(\mathfrak g/\mathfrak h)$ is trivial on the
connected reductive $H$, so there is an invariant volume. The
ratio of the given eigenvolume to it is an invertible
eigenfunction. Evaluation at the identity coset shows that its
character of $G$ is trivial on $H$. Every occupied Satake
label has component in the image of $\pi_1(H)$ because the two
homogeneous reductions of the modification identify it on the
punctured disk with an $H$-modification. Its pairing with this
character is zero. Hence the compensated degrees on all occupied
labels agree for the two volumes, including under products and
the moment map. Applying the same argument to the connected
graph subgroup in $G\times H/[H,H]$ gives the assertion for
its specified eigenvolume as well.
\end{proof}

\section{Spherical modules}\label{sec:06-linear}

We use the Satake pinning of Section~\ref{sec:02-notation} and the moment of Notation~\ref{not:slice}.
For a module there are two ways to compute the vacuum. The intersections
of two arc lattices give a pair of Whittaker charts. The open Borel orbit
and the prime divisors give a Slodowy slice with a coefficient. We identify
the charts on this second space, keeping the frame in the original dual
group. In particular, we will need both frame coordinates of a tensor with
two symplectic columns.

\subsection{The arc calculation}

Let $T_G$ be the chosen maximal torus of $G$, and let $\check T$ be its dual. Write $\mathfrak c=\pLie^*//P$, choose a principal Kostant section
$\kappa$, and give $P\times\mathfrak c$ the moment
$(g,b)\mapsto\operatorname{Ad}_g^*\kappa(b)$. A weight $\chi$ of the
given representation of $G$ is a cocharacter of the dual torus. On the
ordered Cartan we write
\[
       \epsilon_W(b)=\prod_{\chi\ne0}\chi\bigl(\langle b,\chi\rangle\bigr),
       \qquad b\in\operatorname{Lie}(\check T)^* ,
\]
counting weights with multiplicity. This section acts on a principal
frame on the right. Where all nonzero weights are units, the product
and its inverse are regular Weyl-equivariant torus maps. If a root
$\alpha$ of $P$ satisfies $s_\alpha b=b$, the weights $\chi,s_\alpha\chi$
have the same value on $b$ and occur with the same multiplicity. Their
exponents after applying $\alpha$ are
$\langle\alpha,\chi\rangle$ and $-\langle\alpha,\chi\rangle$.
A fixed weight has exponent zero. Thus $\alpha(\epsilon_W(b))=1$ on
each reflection fixed locus. The cameral description of the regular
centralizer due to Donagi--Gaitsgory and Ng\^o, recalled in
\cite[\S5.4, p.~29]{ginzburg-purity}, gives regular centralizer
sections $\epsilon_W$ and $\epsilon_W^{-1}$ on this whole open set.

\begin{lemma}\label{lem:linear-charts}
Let $W$ be a complex spherical $G$-module with connected open Borel
stabilizer and coordinate eigenvolume. Suppose no two nonzero weights of
$W$ are negative rational multiples. Suppose also that the neutral
induction $M_W$ has two $P$-equivariant open charts
$P\times\mathfrak c$ over the full moment of the principal section,
whose union contains every point of codimension one. If their frame
coordinates differ by right multiplication by $\epsilon_W$, then the
vacuum admits a marking.
\end{lemma}

The chart criterion uses characteristic polynomials to choose frames.
Inside a frame it identifies the Hamiltonian for every element of $\pLie$.

\begin{proof}
We identify the product on the arc calculation, apply the Whittaker
description, and recover the integer grading.

\emph{The two lattices and the product.}
Put $\mathcal L=W(\cO)$. On a bounded Schubert test parametrizing $g$,
choose $t^a\mathcal L$ contained in $\mathcal L$ and $g\mathcal L$
throughout the test. Write $d_0,d_g$ for their dimensions modulo this
cutoff. The first Hom from the translated arc to the arc uses the
intersection of these lattices. Indeed proper base change to
$\mathcal L/t^a\mathcal L$, followed by extraordinary adjunction, gives
the dualizing complex of the intersection with shift $[-2d_0]$.
The moving-lattice convention uses $[-2d_g]$. Their difference is
$2(d_g-d_0)=-2\val\det_W(g)$. The shift of the translated object is
$\langle-\val\det_W(g)\rangle$. Its occurrence in the first variable
adds $\val\det_W(g)$ to the shift on the Hom. Thus the normalized
coefficient in this convention is the moving one shifted by
$\langle-\val\det_W(g)\rangle$, with the corresponding parity.
One can compare the regular algebra in the opposite endpoint convention
by inverting the modification. This exchanges the fixed and moving
lattices, sends the dominant label to its dual, and transports the
residual action and the polynomial operators together. Equivalently,
in the regular representation an operator on the free module is evaluated
at the identity in its right translation coordinate. This gives the
polynomial acting on the original tester.

For multiplication take three lattices $\mathcal L,g\mathcal L,gh\mathcal L$
in the same window. The two correspondences are pulled back to the
diagonal of the middle vector space, with support, and the middle frame
is forgotten by proper trace. These are respectively composition in the
first Hom and the two operations defining the Coulomb-branch product.
The jet dimension subtracted at the middle vertex is the dimension added
by its dualizing complex. The determinant shifts add. At the constant
modification the correspondence is the identity. This identifies the
unital regular algebra and its action by morphisms of Satake kernels.
For the finite-window Hom see \cite[Prop.~8.3.1]{bzsv}.
The supported restriction and its ring-object multiplication are
constructed in \cite[\S\S2(i)--(ii), 3(i)--(iii), (3.2)--(3.7)]{bfn-coulomb}
and \cite[Prop.~2.1 and (2.2)--(2.3)]{bfn-ring}.

\emph{The ungraded algebra.}
The cotangent representation $W\oplus W^*$ satisfies anomaly
cancellation. The weight assumption is the gluability test of
\cite[(2.2), Def.~2.6 and Rem.~2.7]{gannon2025}.
Ginzburg identifies its regular Satake spectrum, over $\pLie^*$ with
the $P$-action, with the affinization of two principal Whittaker charts
glued by this section
\cite[(3.2.1)--(3.2.3), Thm.~3.2.4(3) and \S6.4]{ginzburg-purity}.
Consequently its functions form the intersection of the two chart rings
in their common function field. The prescribed induction is smooth
affine by \cite[Lem.~3.4.9]{bzsv}. Normality gives the same intersection
on $M_W$. The maps in this calculation take $x\in\pLie$ to evaluation
on $\operatorname{Ad}_g^*\kappa(b)$.

\emph{The integer grading.}
Both dilations commute with $P$ and multiply the moment by $a^2$ for
$a\in\Gm$. Above a regular ordered Cartan point with the weights
inverted the Whittaker chart has fiber a torsor under its actual
stabilizer $\check T\subset P$. The composite of one dilation with
the inverse of the other preserves this fiber and commutes with
$\check T$, so it acts by translation. Over the Cartan function field
$\mathbb L$, a character of this translation is a unit of
$\mathbb L[a,a^{-1}]$ equal to one at $a=1$. It is therefore $a^k$.
Weyl descent makes the resulting cocharacter Weyl invariant, hence
central. The $P$-saturation of this fiber is dense, so the two dilations
differ everywhere by that central cocharacter.

For a character $\lambda$ of $P$ the Satake test is a point. Write
$n_\chi=\langle\chi,\lambda\rangle$ in the original lattices. The
intersection has codimension $\sum_\chi(n_\chi)_+$ in the fixed lattice,
and the normalized shift subtracts $\sum_\chi n_\chi$ from twice this
codimension in the minimum degree. The resulting $\sum_\chi|n_\chi|$
is the same for the two opposite characters. On the prescribed side a
one-dimensional $P$-type is determined by its value at the identity
frame. Its character kills Arthur. Split the restriction to
$\mathfrak d^*$ equivariantly. The linear body consists of $S_W$ and
the highest Arthur spaces in $\mathfrak d^\perp$. The first is
self-dual by Theorem~\ref{thm:coefficient}. The latter have self-dual
$D$-multiplicity spaces since $\pLie^*$ and $\mathfrak d^*$ are
self-dual and so is every $\SL_2$-string. Each body degree is positive,
so the polynomial body is self-dual degree by degree. Opposite
characters again have equal minimum degrees. A central change of
grading shifts them by opposite integers. These integers vanish for
every character, which detects the connected center up to isogeny.
The integer gradings agree. Equivariance preserves the parity element
$(2\rho_G+\eta)(-1)$, where $\rho_G$ is the half-sum of positive roots. This gives the compensated grading.
\end{proof}

The grading argument also applies when an isomorphism over the full
moment is obtained by composing two already marked algebras. It uses
only the generic torus fiber of the actual algebra and the graded
character spaces of the prescribed induction.

We use the following conventions for the calculations. In a string
of length $k$ we take $f e_i=e_{i+1}$ and
$e e_i=(i-1)(k-i+1)e_{i-1}$, with zero at the ends. An odd orthogonal
string has $(e_i,e_j)=(-1)^{i-1}\delta_{i+j,k+1}$. Its skew slice
is $S=f+\sum b_i e^{2i-1}$. The coefficients of $\det(T-S)$ determine
the $b_i$ polynomially. Indeed the term in $b_i$ in $\operatorname{tr}S^{2i}$
is $2i\,\operatorname{tr}(f^{2i-1}e^{2i-1})b_i$, with nonzero
coefficient, and homogeneity leaves only earlier parameters in the other
terms. The unit subdiagonal gives
$(e_1,(T-S)^{-1}e_1)=1/\det(T-S)$. For a general linear string the same
trace recursion includes all powers $e^j$, starting at $j=0$.
We use ordinary trace on general linear matrices and half the vector
trace on orthogonal or symplectic matrices, specifying scalar covectors
by the differential of the indicated character.

For the independent data we use the basic weights and simple little
reflections of \cite[Thm.~5.2, pp.~312--316]{knop1998}.
Take highest weights of coordinate functions, with inverse scalar action.
In the polynomial ring, an irreducible factor of a Borel eigenfunction
is an eigenfunction, and each weight has one eigenline. Thus the
indecomposable basic weights give reduced prime equations. Their
valuations are the dual basis of the eigenlattice. A prime is stable
when its weight is a group character. On the open group orbit the
remaining color orders are a subset of this dual basis. In particular
they already span a direct summand, and Theorem~\ref{thm:coefficient}
counts one representation for each distinct maximal translate. The opposite simple root subgroup
moves it precisely when the corresponding simple coroot pairs positively
with its weight. The preserving simples annihilate the whole monoid
\cite[Def.~1.5 and Prop.~2.20(1)]{pezzini2019}.
These tests also compute all central characters. Indeed clearing a
rational eigenfunction's denominators by an eigenvector in its
denominator ideal identifies the rational eigenlattice with the group
generated by the basic weights. Its embedding in $X^*(T_G)$ is the
cocharacter embedding of the adapted torus. For even spheres and the
principal in the preserving Levi we use
\cite[\S\S4.2--4.4, in particular Defs.~4.3.4 and 4.4.3]{bzsv}.

\subsection{The two-column kernel}

\begin{lemma}\label{lem:linear-two-columns}
Let $r\ge2$, let $L$ be a plane, and let
$\mathrm{Sp}_{2r}\times\mathrm{GL}(L)$ act on $\mathbb C^{2r}\otimes L$
by the tensor action. Identify the dual with
$\mathrm{SO}(V)\times\mathrm{GL}(L)$ in based coordinates. Choose area
planes $U,L$, put $H=U\otimes L$ with its product form and
$V=H\perp V_0$ with $\dim V_0=2r-3$. Then the adapted group and its
embedding are
\[
 D=\{(a,j):\det a\det j=1\},\qquad
 (a,j)\longmapsto((a\otimes j)\oplus 1,j).
\]
Arthur acts principally on $V_0$ and trivially on $H$.
The coefficient is $T^*U$. If $B,C$ are the two moving-frame moments,
write $\det(T-B)=T p(T^2)$ and $Q_\pm(T)=\det(T\pm C)$. On two
principal charts of the neutral induction the change of frame is
\[
 \left(Q_+(\kappa)Q_-(\kappa)^{-1},\ p(K^2)\right)
\]
with $\kappa,K$ the respective principal matrices. The charts cover in
codimension one and give a marking for the inverse-right coordinate volume.
\end{lemma}

The second matrix is the incoming plane operator after transport by
based opposition. The Gram divisor contributes a full cotangent plane,
including at $r=2$.

\begin{proof}
We determine the inducing data from the three prime equations, recover a
body from the two characteristic polynomials, and construct both principal
frames by cyclic vectors.

\emph{The Gram valuation.}
Let $x_1,\ldots,x_r$ and $y_1,y_2$ be the standard weight coordinates.
The basic weights of an entry, a two-row minor and the symplectic Gram
are
\[
 x_1-y_2,\qquad x_1+x_2-y_1-y_2,\qquad -y_1-y_2 .
\]
The little reflections are the simultaneous exchange of the two active
slots and the external slots, and reflection in $x_1+x_2$. On diagonal
characters $\alpha_1,\alpha_2$ of $a$ we have
$x_1=\alpha_1+y_1,\ x_2=\alpha_1+y_2$ on $D$.
This realizes the entire lattice generated by the three weights.
The first reflection gives the diagonal $\SL(L)$, the second the factor
$\SL(U)$ of $\mathrm{SO}(H)$. The preserving nodes start at $3$.
The first wall has disconnected support. The support of the second is
$C_r$. For $r=2$ the simple $x_1-x_2$ in its support is orthogonal to
the wall and pairs nontrivially with the entry weight. A higher
even-sphere localization of type $B_2$ would put this simple in the
preserving Levi \cite[Rem.~4.3.6]{bzsv}. Thus neither wall contributes
a color module in any of these ranks. The Gram is linear and primitive
in the second column. At independent isotropic columns the entry and
minor can both be units. The Gram orders $(0,0,1)$ give the character
$\alpha_2$, hence $T^*U$. The three weights span a saturated lattice
in the product group, so the open Borel stabilizer is connected.

\emph{Polynomial sections.}
Write $(v,u)\in U\oplus U^*$, $s=uv$, $\tau=\operatorname{tr} C$,
$d=\det C$, and put $Y=(vu)_0,\ Z=-C_0$, where the subscript removes
the scalar part. The slice and its moment restriction give
\[
 \tau=-s,\qquad A=Y\otimes I+I\otimes Z,\qquad
 B=\begin{pmatrix} A& z(e_1,-)\\-e_1(z,-)&S\end{pmatrix},\qquad z\in H .
\]
In fact pairing the active block and $C$ with $(a',j')$ of total trace
zero gives $\operatorname{tr}(Ya')+\operatorname{tr}((Z+C)j')=ua'v$.
The tail contains precisely the odd powers described above. At $r=2$
the Arthur triple is zero, so the active skew block and the four crossing
entries exhaust $\mathfrak{so}_5$, with zero on the complementary line.
Put
$a_0(\zeta)=(\zeta-y_1^2)(\zeta-y_2^2)$ using the roots of $Q_-$ and
$\det(T-S)=Tq(T^2)$. On $\mathbb Cv\otimes L$ and $\ker u\otimes L$
the restrictions of $A$ are $-C$ and $\tau I-C$. Schur complementation
and skew adjunction therefore give
\[
 p(\zeta)=a_0(\zeta)q(\zeta)+\beta \zeta+\delta,\qquad
 \beta=(z,z),\qquad \delta=(z,A^2z)-(\tau^2-2d)\beta .
\]
This identity extends from $s\ne0$ by polynomiality. Monic division
recovers $q,\beta,\delta$. For $r=2$ one has $q=1$ and $S=0$.

Put $\lambda=(z,v\otimes-)$ and $m=(u\otimes I)z$. On the open where
$\lambda,\lambda C$ form a basis, take these as rows of the change $j$.
In the transformed tensor take $v$ and its second column as the basis
of $U$. Their determinant before this second change is $\det j$, so
the joint change belongs to $D$. With unit-area bases $v_1,v_2$ and
$l_1,l_2$ the resulting section is
\[
 C=\begin{pmatrix}0&1\\-d&\tau\end{pmatrix},\quad v=v_1,\quad
 u=(s,c),\quad z=bv_1\otimes l_1+v_2\otimes l_2,\quad
 2b=\beta,\quad 2(d-\tau^2)b-2c=\delta .
\]
The last two equations follow by substituting in the two contractions.
They give a unique section over the entire coefficient base.
The other open requires $m,Cm$ to be a basis. In area coordinates the
change $(v,u,C,z)\mapsto(u^t,-v^t,-C^t,(J_2\otimes J_2)z)$, where
$J_2=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
takes its condition to the row condition. It conjugates $B$ by
$(J_2\otimes J_2)\oplus I$ and negates $\tau$, giving the second
polynomial section.

\emph{The full plane and orthogonal frames.}
In the row section let $n$ satisfy $\lambda n=0,\ \lambda Cn=1$.
Then $n=(0,1)^t$ and $m=(sb,c)^t$. Reducing the displayed division
identity modulo $Q_-(T)$ gives $p(C^2)n=-2m$. Thus the plane bases
$[n,Cn]$ and $[-2m,C(-2m)]$, transported by the external spatial
frame, have ratio $p(K^2)$ for the common column companion $K$.
They intertwine the individual plane moments.

In the row chart take the isotropic plane $\mathbb Cv\otimes L$ and
$Q=Q_+$. In the column chart take $\ker(u)\otimes L$ and $Q=Q_-$.
The row $(z,-)$ is cocyclic for $A$ on each respective plane. On the
second plane this follows from
$(Cm,l)_L=(m,(\tau I-C)l)_L$. Choose $w$ in that plane by
$(z,w)=0,\ (z,Aw)=1$. Then $Bw=Aw$ and $B^2w=A^2w-e_1$, so
$Q(B)w=-e_1$. The normalization of this vector can be read from its
resolvent. On the isotropic plane
$(z,(T-A)^{-1}w)=1/Q(T)$, and skewness gives the opposite contraction
$-1/Q(-T)$. The rank-one inverse formula for the active block gives
\[
 (w,(T-B)^{-1}w)=
 \frac{\det(T-A)}{Q(T)Q(-T)\det(T-B)}
 =\frac{1}{\det(T-B)} .
\]
It follows that $w,Bw,\ldots,B^{2r}w$ have an invertible Gram matrix
with first nonzero antidiagonal in degree $2r$. In particular the five
moments at $r=2$ are $0,0,0,0,1$, also at a multiple root of $p$.
The same resolvent on
the full principal string, together with Cayley--Hamilton, gives the
same Gram matrix there. The isometry from that string to these
vectors, followed by the spatial frame, is regular on the entire chart.
The two equations $Q(B)w=-e_1$ give the stated ratio. At opposite
eigenvalues its factors are reciprocal and at zero it is one. Choosing
the common orientation makes both frames special orthogonal. Removing
the two constructed frame matrices on a normalized section recovers the
original frames. This proves that each chart is $P\times\mathfrak c$,
also above repeated eigenvalues.

For an invertible tensor $z$ the independent variables $v,u$ give an
arbitrary row and column. For nonscalar $C_0$ their noncyclic loci are
proper, independently. The scalar locus has codimension three. On the
irreducible divisor of rank-one $z$ a general tensor line is cocyclic
for $C_0$, and both contractions are nonzero generically. This accounts
for every divisor. Finally the physical weights are $y_j\pm x_i$. Their
Euler section on an orthogonal eigenline $x_i$ is
$\prod_j(y_j+x_i)/(y_j-x_i)$, and on a plane eigenline $y_j$ it is
$\prod_i(y_j^2-x_i^2)$. This is exactly the computed ratio.
Lemma~\ref{lem:linear-charts} applies, with volume $(\det_{\mathrm{GL}(L)})^{-2r}$.
\end{proof}

\subsection{Changes of the acting torus}

\begin{lemma}\label{lem:linear-central}
For a complex spherical module with coordinate eigenvolume and connected
open Borel stabilizer, a marking for the effective action with independent
summand scalars induces a marking for the original action. If a finite central isogeny intertwines two such actions and there is
a scalar acting with positive weights on every summand, a marking
transfers in either direction.
\end{lemma}

A finite cover changes the components tested by Satake. Restricting
a scalar action instead sets its dual central moment equal to zero.

\begin{proof}
We compare the two lattices under an isogeny and then set the moment of
a commuting torus equal to zero. These operations recover the original
action after splitting off its ineffective semisimple factors.

\emph{Isogenies.}
Let $G_1\to G_0$ have finite central kernel acting trivially on $W$, and
let $p:P_0\to P_1$ be dual with kernel $I$. The affine Grassmannian of
$G_1$ consists of the components of that of $G_0$ with coweight in
$X_*(T_{G_1})$. On these components the arc intersections and the
composition correspondences agree. The finite gerbe of disc frames
has only constant cohomology over $\mathbb C$, by averaging. Thus
$A_1=A_0^I$, with the same Lie maps and normalized shifts. This
component calculation is also \cite[\S3(vii)(c)]{bfn-coulomb}.
The two actions have the same rational eigenfunctions. Pullback
identifies their eigenlattices, so $p$ maps their adapted tori
isomorphically. Each adjoint parabolic localization has the same
stabilizer image since the kernel already fixes every point. The
normalized walls, the principal in the preserving Levi, all prime
orders and their lifts on a separating cover therefore agree. It
follows from the slice equations that $M_0\to M_1$ is the pullback
of the $I$-torsor $P_0/D_0\to P_1/D_1$. Invariants give transfer
from the effective action to its cover.

Here is the converse when the weights have a common positive scalar.
The two arc spectra have the two principal chart rings with the same
ordered weight factors under $p$. On each chart their comparison is
$p\times1$. To see these charts as opens, let $\theta$ be the
character of $P$ corresponding to a central coweight positive on the
matter. The first frame character $\theta(g)$ extends to the second
chart with the factor $\theta(\epsilon_W)$, a product of the nonzero
weight equations with positive exponents. By the reflection calculation
above, the transition is regular and invertible away from these
equations, including at the root discriminant. Any function on the
first chart therefore has possible poles on the second only along
these weight divisors. A sufficiently high power of $\theta(g)$ clears
all of them, so normality gives a function on both charts. Inverting
$\theta(g)$ recovers the first chart ring. The opposite chart uses the inverse
character in the second frame. The intersection description implies
that their complement in the normal affine spectrum has codimension
at least two. For if a height-one prime were omitted, the inverse
fractional ideal of that prime would have a section with a simple
pole there and no poles at the other height-one primes, contrary to
the intersection. The finite map of spectra is thus unramified in
codimension one. Finiteness also follows by normalizing in the finite
chart field extension, or by taking invariants of the finite group $I$
in the finitely generated Coulomb algebra. If $M_1$ is marked, it is
smooth, so purity of the branch locus makes this map finite
\'etale \cite[Tag~0BMB]{stacks}. Above the identity coset of $P_1/D_1$
the slice is an affine space, by equivariant linear splitting of the
restriction to $\mathfrak d^*$. Its finite \'etale covers over
$\mathbb C$ are disjoint copies. The connected group $D_0$ fixes
each copy and $I$ permutes them simply transitively. Associated-bundle
descent now identifies the cover with $M_0$, equivariantly over the
moment. The dilation lifts uniquely after its value at $1$ is fixed,
since the ambiguity is finite. For the explicit charts one can
equivalently lift each normalized frame over the affine coefficient
base. Every such finite central torsor splits there, and the difference
from the genuine integral Euler on the overlap is a constant in $I$.

\emph{Restriction of a torus action.}
Suppose $G\subset G^+$ has torus quotient $S$, the actions are on the
same $W$, and the smaller action is spherical. The Borels have the
same open orbit. Its rational eigenlines acquire unique characters
of the commuting center, so restriction identifies the eigenlattices.
The filtration of $\mathbb C[W]$ for an invariant valuation is a sum
of irreducible summands, each preserved by that center. The cones
and the preserving parabolics thus agree. Both actions preserve the
same prime divisors and have the same movers. In an adjoint parabolic
localization the smaller stabilizer image is normal in the larger,
with torus quotient. For the even-sphere pairs the connected
stabilizer is semisimple in the higher-rank cases and the rank-one
two-color condition is unchanged. Conversely an enlargement of a
higher even-sphere stabilizer with torus quotient has the same
identity component, since the normalizer of the sphere stabilizer
has finite quotient by it. This can be read on the orthogonal
vector line or, in the exceptional localization, on the fixed
line of the seven-dimensional module
\cite[Def.~4.3.4 and Rem.~4.3.6]{bzsv}. The same argument works
after prime separation. Thus the upper adapted group projects
isomorphically to the lower one, including the coefficient and
Arthur. In the upper slice the zero moment of $\check S$ sets the
central body covector to zero. Dividing the frames by $\check S$ gives
the lower prescribed slice.

On the arc side the neutral components are exactly those on which
$\check S$ acts trivially. Their reduced Grassmannians coincide for
the two groups, and restriction of disc equivariance sets
$H^{>0}(BS)$ equal to zero. More explicitly, on a single neutral
Satake test the change-of-equivariance spectral sequence has second
page $H^*(BS)\otimes M_\lambda$, where $M_\lambda$ is the lower test
multiplicity and $BS$ is simply connected. Filter the bounded
incidence by Schubert orbits. At $t^\nu$ the perverse Schubert tester
$\mathrm{IC}_\lambda$ has stalks only in degrees
$-\langle 2\rho_G,\nu\rangle-2i$ with $i\geq0$, by extension of
scalars in the Lusztig--Kato stalk formula
\cite[\S\S2.4--2.6, Thms.~2.5, 2.7]{bf-stalks}.
Disc-group equivariance gives these degrees along the orbit.
The positions in the component of $\lambda$ differ by elements of the
coroot lattice, and $2\rho_G$ pairs to two with each simple coroot.
Hence the parity
is the same on every stratum. The intersection over each orbit is a
vector bundle with even Thom and dualizing shifts. The disc stabilizer
has connected Levi quotient and pro-unipotent radical, hence even
equivariant cohomology. The determinant shift is constant
on the component. Thus $M_\lambda$ has one parity. Since $H^*(BS)$
is even, every differential on the change-of-equivariance sequence vanishes.
Lifting a homogeneous basis of $M_\lambda$ through the edge map shows
freeness over $H^*(BS)$, as the finite test is bounded below.
The Chern classes here are the central spatial coordinates. The
restriction is defined on whole strings of modifications, hence is
multiplicative and intertwines every surviving Lie coordinate. Thus
\[
 A_W(G)=\left(A_W(G^+)/(\mu_{\operatorname{Lie}\check S})\right)^{\check S}.
\]
The normalized shift on a neutral component is the restriction of the
upper shift.

\emph{The ineffective factors.}
Write $\widehat G$ for the product of $G$ with one scalar per
irreducible summand, and $\varphi:\widehat G\to H$ for its effective
action. Each scalar preserves the open Borel orbit, so the augmented
Borel stabilizer projects onto the scalar torus with connected kernel.
Its image is the full open stabilizer in the effective Borel and is
therefore connected.
Put $K=[(\ker\varphi)^\circ,(\ker\varphi)^\circ]$ and
$Z_0=(\ker\varphi\cap Z(\widehat G)^\circ)^\circ$. The Lie algebra of
the kernel is the sum of its semisimple ideals and its central torus
algebra, hence equals $\operatorname{Lie}K\oplus\operatorname{Lie}Z_0$.
Conjugation on $K$ gives $\widehat G\to K_{\rm ad}$, since $\widehat G$
is connected. Characters of $\widehat G$ span the rational character
space of its connected center. Choose $\dim Z_0$ of them whose
restrictions give an isogeny $Z_0\to S_0$ onto a torus. Together the
three maps give a central isogeny
\[
       \widehat G\longrightarrow H\times K_{\rm ad}\times S_0 .
\]
Indeed their differential has zero kernel and the two dimensions
agree. The finite kernel is central by connectedness.
Only $H$ acts on $W$ in this product. The arc intersections, diagonal
restrictions and traces factor, as do the slice equations. The point
marking of Theorem~\ref{thm:homogeneous} supplies the principal Arthur
factor for $K_{\rm ad}$, and the torus supplies $T^*\check S_0$.
The finite comparison now gives the marking on $\widehat G$ with its
actual central identifications. Restriction from $\widehat G$ to $G$
as above gives the marking for the original action.
\end{proof}

For later use take the two-column space in its physical form
$\operatorname{Hom}(L,\mathbb C^{2r})$ under
$\mathrm{GSp}_{2r}\times\mathrm{GL}(L)$. Write $\theta(k)=k^{-t}$ in
dual bases, up to the constant conjugation of based opposition.
On the primal side the isogeny
$(g,j,c)\mapsto(cg,c\theta(j))$ adds a trivially acting scalar to
the tensor presentation. On duals it is
\[
 (\gamma,k)\longmapsto
 \bigl(\rho(\gamma),\theta(k),N(\gamma)\det k\bigr),
\]
where $\rho,N$ are the vector projection and the spin multiplier.
This follows on cocharacters by pulling a weight with scalar exponents
$l,m_1,m_2$ back to exponent $l+m_1+m_2$ on $c$.
In the active $\mathrm{GSpin}_4$ write $(a,j)$ with
$\det a\det j=1$ and $N=\det a$, so the equal-determinant spin pair
is $(a,j^{-t})$. Put $\pi(a,j)=Nj$. The connected lift of the
adapted group in Lemma~\ref{lem:linear-two-columns} is the graph
of $\theta\pi$. Indeed the old pair is $(N^{-1}a,Nj)$ and
$\det(Nj)=N$. Its $U$-representation pulls back to
$U\otimes(\det U)^{-1}=U^*$, whose cotangent is identified with
$T^*U$ by exchanging the two entries with one sign. Lemma~\ref{lem:linear-central}
therefore gives the two-ended kernel, with volume
$\mathrm{sim}^{-2r}(\det_{\mathrm{GL}(L)})^{2r}$, on this very group.
In particular its body satisfies
\[
 (d(\theta\pi))^*\alpha+\xi|_{\operatorname{Lie}(\mathrm{GSpin}_4)}
       =\mu_{T^*U}(v,u).
\]
Here $\alpha$ is the incoming matrix and $\xi$ the outgoing Slodowy
covector. The spatial frames conjugate the two covectors separately. Restriction
from $\pLie^{*,e}$ onto the active Lie dual splits by complete
reducibility for the active group and Arthur. Consequently the
incoming \emph{spatial} matrix is a free coordinate, even above
nilpotent matrices.

\subsection{Arrows and alternating matrices}

\emph{One arrow.}
For $\operatorname{Hom}(\mathbb C^m,\mathbb C^n)$ use left action
$A\mapsto lAk^{-1}$. A rank-$i$ flag minor has one fundamental weight
on each end. The little reflections permute the two lists together.
The active block has size $b=\min(m,n)$, and the unused block has a
principal string of length $|m-n|$. No wall is a simple two-color wall.
The full determinant is a stable prime exactly when $m=n$, in which
case its order is the last coordinate weight on the active group.
The inverse-right volume is $(\det k)^n(\det l)^{-m}$.
Thus the little group is the graph $k\mapsto k^{-t}$ in the two
active blocks and its coefficient is zero for unequal sizes and
$T^*\mathbb C^b$ for equal sizes.

The geometric calculation of this arrow is the stable triangle of
\cite[Thm.~1.1, (14)--(22), Prop.~4.1 and Lem.~4.2]{dias-gluing}. Its coordinates
are an arrow $A$, endpoint matrices $B_1,B_2$, a target column $v$
and a source row $u$, with
\[
 B_2 A-A B_1+vu=0 .
\]
No proper $B_2$-stable space contains $\operatorname{im}A+\mathbb Cv$,
and no nonzero $B_1$-stable space lies in $\ker A\cap\ker u$.
In source-opposite coordinates its moments are $B_1^t,B_2$.
The column and row charts in the cited result have ratio at the source
and target companions $K_1,K_2$, for characteristic polynomials $p_1,p_2$,
given by $(-1)^n p_2(K_1)^{-1},p_1(K_2)$. These are the Euler factors for $y_j-x_i$. Here and below a constant scalar in a frame can be absorbed
in that chart. To identify the full slice use the triangle normal forms
of \cite[Prop.~3.2, Cor.~3.3 and Rem.~3.4]{nakajima-takayama}. For
$n>m$ the large spatial matrix is $\operatorname{Ad}_g B$, where
\[
 B=\begin{pmatrix}A_0&b e_d^*\\ e_1c&S\end{pmatrix},\qquad
 d=n-m,\qquad S=f+\sum_{j=0}^{d-1}a_j e^j .
\]
The source matrix is $A_0^t$. To change the companion tail of the
normal form to $S$, equate characteristic coefficients and use the
basis $e_1,Se_1,\ldots,S^{d-1}e_1$. This unitriangular basis fixes
$e_1$ and its last dual coordinate. Both crossings and $A_0$ are
therefore preserved. At $n=m$ the arrow in the normal form is invertible.
After choosing its frame one matrix differs from the other by $vu$,
which is exactly the cotangent moment at the diagonal graph.
Transposition interchanges the two unequal endpoints and their
pinning. This also includes vectors and covectors.

\emph{A matrix and one vector.}
After removing an inactive common scalar, write the matrix dimensions
as $p,n$, with the extra vector or row at the $n$-vertex. Put
$a=\min(p,n)$ and $b=\min(p+1,n)$. The little group has active
blocks $\mathrm{GL}_a\times\mathrm{GL}_b$. Its module is
$T^*\operatorname{Hom}(\mathbb C^a,\mathbb C^b)$, with
$T^*\mathbb C^a$ added at $p=n$ and $T^*\mathbb C^b$ at $p+1=n$.
The prime orders distinguish the two boundary ranks. The bow
presentation realizes the resulting slice by two frames, whose
complement is controlled by the fibers of the characteristic polynomials.
For both arrows incoming, let $(h,g,c)$ act by
$(A,x)\mapsto(gAh^{-1},gc^{-1}x)$. Use the integral product coordinates
$h/c,(g/c)^{-t},c$ on the group. In these coordinates the two active
groups occupy the first $a,b$ lines at their respective vertices,
and the last coordinate is inactive. The inverse-right volume before
this change is $(\det h)^n(\det g)^{-(p+1)}c^n$.
In the contragredient middle coordinates the prime minors are $M_i$, the
leading $i$-minor of the matrix, and $D_i$, the leading $i$-minor
formed from the vector and the first $i-1$ columns. Pivot elimination
on their common nonvanishing locus gives a single Borel orbit.
In the integral coordinate basis $u_i=[M_i]-[D_i]$,
$v_i=[D_i]-[M_{i-1}]$ of their weights, $[M_0]=0$, the corresponding
orders are
\[
 u_i^*-\mathbf1_{i<b}v_{i+1}^*,\qquad
 v_i^*-\mathbf1_{i\le a}u_i^* .
\]
The middle simple at $i$ joins $M_i,D_i$ and the source simple at
$i$ joins $M_i,D_{i+1}$ whenever both are moved. This yields the two
opposite tensor weights and the indicated extra prime when the last
minor is a determinant.

\emph{Colors and stable primes for a row.}
The action is $(A,y)\mapsto(gAh^{-1},cyg^{-1})$, with
inverse-right volume $(\det h)^n(\det g)^{1-p}c^{-n}$. Use the same
product coordinates. Put $k=\min(p,n-1)$ and $I=(1,\ldots,k,n)$.
In addition to $M_1,\ldots,M_a$, take $Y=y_n$ and
\[
 N_i=\det\bigl((A_1,\ldots,A_{i-1},yA)_{\text{first }i\text{ columns}}\bigr),
 \qquad 1\leq i\leq k ,
\]
where $A_j$ is row $j$ of $A$. Each $N_i$ is primitive linear in
the entries of $y$, since the coefficients of $y_i,y_{i+1}$ are
distinct irreducible minors. These equations and the leading minors
are reduced primes. On their common open set, including $Y\ne0$,
reduce $A$ to the rectangular identity. Then $N_i=y_i$, and the
remaining diagonal and triangular operations normalize the row to
ones in positions $I$ and zeros elsewhere. The active lines are
$1,\ldots,a$ at the source and $I$ at the middle.

Write $u_i,v_j$ for the diagonal characters of $h/c,(g/c)^{-t}$,
and put $U_i=\sum_{\ell\leq i}u_\ell$, $V_i=\sum_{\ell\leq i}v_\ell$,
with empty sums zero. The weights of $N_i,M_i,Y$ are respectively
$U_i+V_{i-1},U_i+V_i,-v_n$. In the basis $d_i,e_j$ dual to the
active $u_i,v_j$ the order of $N_i$ is $d_i-e_i$, and that of $M_i$
for $i<a$ is $e_i-d_{i+1}$. For $p,n\geq2$ the source simple at
$i<a$ moves $N_i,M_i$. These orders and their translates under the
two active symmetric groups give the tensor and its dual.
The middle simple at $i<k$ moves $M_i,N_{i+1}$. Thus the successive
pairs form a chain. The same pairs lift on a separating torus cover,
since the torsor has geometrically integral fibers over a color and
is equivariant for its moving minimal parabolic. For orders
$\sigma,\sigma'$ joined by a simple root $\alpha$,
Proposition~\ref{prop:color-movers} gives $\sigma'=-s_\alpha\sigma$
also on this cover. Hence the lifts at even distance in the chain
remain Weyl conjugate.

If $p<n$, the remaining orders are $e_p$ for $M_p$ and $-e_n$ for $Y$.
Their respective movers are the middle simples at $p$ and $n-1$.
Exactly when $n=p+1$ this is the same simple root. Its two colors
give the defining representation on the active middle block and
its dual, and hence the extra $T^*\mathbb C^n$. For $n>p+1$ each
of the two simples moves only one color. If $p=1<n$, the scalar
$N_1=yA$ is a group eigenfunction and defines a stable prime of
order $d_1-e_1$. Its cotangent pair supplies the tensor and its
dual, including at $n=2$ where the two middle colors also occur.
If $p\geq n$, the orders of $M_n,Y$ are $d_n,d_n-e_n$.
For $n\geq2$ the last middle simple pairs $Y$ with $M_{n-1}$,
giving tensor weights. The prime $M_n$ is stable exactly at $p=n$
and then gives the extra $T^*\mathbb C^n$ on the source.
For $n=1$ the row entry itself is stable and gives the tensor
pair of lines. In both orientations the unused lines carry principal
Arthur. Write $\iota_a,\iota_I$ for the inclusions on the active
source and middle lines just computed for the row. Dualizing the
product coordinates puts its two active frames $(k_a,k_b)$ in the
original dual at
\[
   \bigl(\iota_a(k_a),\,\iota_I(k_b^{-t}),\,\det(k_b)/\det(k_a)\bigr).
\]

\emph{The algebraic change of middle space.}
For the geometric model with a middle row adjoin to the above triangle
a pair of square maps $S_1,T_1$ of size $n$. Set $B_2=T_1S_1$ and
divide by the internal $\mathrm{GL}_n$. The outer matrices are
$B_1^t,B_3$ with $B_3=S_1T_1$. For $p<n$ move the square pair past
the triangle by \cite[Prop.~7.1, (7.2)]{nakajima-takayama}.
We describe the two maps on frames to identify the rings of regular
functions. Write $L=\mathbb C^p$, $V=\mathbb C^n$ for the outer
spaces. In the presentation with the two-way piece first, its maps
are $C':L\to M$ and $D':M\to L$, where $\dim M=p+1$.
Here $B_1=-D'C'$, $B'_2=-C'D'$, and the triangle $(A',v',u')$ satisfies
$B_3A'-A'B'_2+v'u'=0$. Form
\[
 M\xrightarrow{\gamma} L\oplus V\oplus\mathbb C
  \xrightarrow{\delta} V,\qquad \gamma(m)=(D'm,A'm,u'm),
\]
where $\delta(x,z,t)=A'C'x+B_3z+tv'$. The triangle equation gives
$\delta\gamma=0$. The kernel of $\gamma$
lies in $\ker A'\cap\ker u'$ and is killed by $B'_2$, hence is zero
by source stability. Let $\pi$ be the projection onto its cokernel of
dimension $n$. The restrictions of $\pi$ to $L,V,\mathbb C$ give
$A,T_1,v$, respectively. The descent of $\delta$ gives $S_1$, and
$u=u'C'$. In particular $S_1T_1=B_3$ and $S_1A=A'C'$.

Conversely, in the original presentation $\pi=(A,T_1,v)$ is surjective.
Its image contains $\operatorname{im}A+\mathbb Cv$ and is stable
under $B_2=T_1S_1$, so target stability gives the assertion.
Take $M=\ker\pi$. Its three projections are $D',A',u'$, and set
$v'=S_1v$. The map $x\mapsto(-B_1x,S_1Ax,ux)$ takes values in
$\ker\pi$ by the original triangle equation, giving $C'$. These constructions
recover each other by the kernel and cokernel sequence and preserve
stability by the cited proposition. Since $\gamma$ and $\pi$ have
constant rank, $\operatorname{coker}\gamma$ and $\ker\pi$ are algebraic
vector bundles, trivialized on the opens of invertible maximal minors. Trivializations differ by
internal frame changes. Thus the inverse morphisms descend to the
two quotients over both endpoint operators.

For $p\ge n$ keep the original presentation. In the chosen
presentation the two-way piece joins the active blocks of sizes $a,b$,
with its two rectangular maps furnishing the tensor cotangent pair.
The triangle normal form places a principal on the unused lines.
An equal-size triangle supplies the additional cotangent pair, on
the source at $p=n$ and on the middle block at $p+1=n$. This
identifies the neutral incidence equations.

\emph{The two outer frames.}
Let $F_v,F_u$ be the target frames
of the single triangle on its cyclic-column and cocyclic-row charts.
They satisfy $B_2F_v=F_vK_2$, $B_2F_u=F_uK_2$. On the first chart
take $T_1$ invertible and use the outer frame $G_v=T_1^{-1}F_v$.
On the second take $S_1$ invertible and use $G_u=-S_1F_u$.
Choosing $T_1=1$ or $S_1=1$ fixes the internal frame and leaves a
full single-triangle chart in each case. Both outer frames put $B_3$
in the companion form $K_2$. The one-arrow calculation gives
$F_u^{-1}F_v=p_1(K_2)$, so on the overlap
\[
 G_u^{-1}G_v=-F_u^{-1}(T_1S_1)^{-1}F_v
             =(-K_2)^{-1}p_1(K_2).
\]
The source ratio is still $(-1)^n p_2(K_1)^{-1}$. The extra factor
$(-K_2)^{-1}$ gives the Euler factor of the row weights $-y_j$.

\emph{Coverage in codimension one.}
Fix the pair of characteristic polynomials and decompose the three spaces into
primary summands for $B_1,B_2,B_3$. Their dimensions at $\lambda$
are $i_\lambda,j_\lambda,j_\lambda$, since $T_1S_1$ and $S_1T_1$
have the same characteristic polynomial. The square maps intertwine
the primary operators. For the triangle the off-diagonal blocks satisfy
\[
 B_{2,\lambda}A_{\lambda\nu}-A_{\lambda\nu} B_{1,\nu}
           =-v_\lambda u_\nu ,\qquad \lambda\ne\nu .
\]
The Sylvester operator on the left is invertible. On a
$B_{1,\nu}$-stable subspace in $\ker u_\nu\cap\ker A_{\nu\nu}$
the right side vanishes, so all other $A_{\lambda\nu}$ vanish there.
Source stability forces this subspace to be zero. On a
$B_{2,\lambda}$-stable quotient killing $\operatorname{im}A_{\lambda\lambda}$
and $v_\lambda$, the same equation kills the images of all the
other blocks. Target stability forces this quotient to be zero.
Thus each diagonal triangle is stable. Subtracting $\lambda$ times
the identity from both its operators preserves the equation and
stability and makes them nilpotent.

Fix the three primary orbits $O_{1,\lambda},O_{2,\lambda},O_{3,\lambda}$.
For this paragraph abbreviate them to $O_1,O_2,O_3$ and their block
sizes to $i,j,j$. The triangle bound is
$\tfrac12(\dim O_1+\dim O_2+i^2+j^2+i+j)$ by
\cite[Erratum E.3, (E.1)]{nakajima-takayama}.
For $\lambda=0$, (E.2) there bounds the square piece by
$j^2+\tfrac12(\dim O_2+\dim O_3)$. For $\lambda\ne0$ both square
maps are invertible. Choosing the middle product in $O_2$ and an
isomorphism on this block determines the other map and the outer
product. The latter is conjugate to the former, so the dimension is
$\dim O_2+j^2$, giving the same bound. Matching over the homogeneous
orbit $O_2$ subtracts $\dim O_2$ by equivariance.

Restoring all three primary decompositions adds
$p^2-\sum i_\lambda^2+2(n^2-\sum j_\lambda^2)$ parameters.
The off-diagonal blocks were uniquely determined. Quotienting by the
free internal frame group subtracts $n^2$. For the full outer
orbits $O_{B_1},O_{B_3}$ this gives
\[
 \dim(\text{fiber})\leq
 \tfrac12(\dim O_{B_1}+\dim O_{B_3}+p^2+n^2+p+n)
 \leq p^2+n^2 .
\]
Here $\dim O_{B_1}=p^2-\sum i_\lambda^2+\sum\dim O_{1,\lambda}$,
and likewise for $B_3$. In size $r$ an orbit has dimension at most
$r^2-r$, and there are only finitely many orbit types in the fiber.
The chart dimension is $p^2+n^2+p+n$, so a base locus of codimension
two has preimage of codimension at least two.

Off the resultant the spectra of $B_1,B_2$ are disjoint. Projecting
$A$ modulo the cyclic span of $v$, or restricting it to the largest
$B_1$-stable subspace in $\ker u$, gives a zero intertwiner by the
Sylvester equation. Stability gives cyclicity of $v$ and cocyclicity
of $u$. When also $\det B_2\ne0$, both square maps are invertible.
At a generic simple common root the only new
equation in eigenbases is $(y_j-x_i)A_{ji}=-v_j u_i$.
If both charts fail then $v_j=u_i=0$ and stability forces $A_{ji}\ne0$,
so the equation eliminates $y_j-x_i$ and $v_j,u_i$ are independent
local coordinates. At a generic zero
of $\det B_2$ the only new scalar equation is $s_jt_j=y_j$ on the
zero eigenline. It eliminates $y_j$, and failure of both charts
requires $s_j=t_j=0$, again of codimension two.

For use with the opposite orientation, observe how the ungraded
intersection changes when one summand $Z$ is replaced by $Z^*$.
Provided the weight hyperplanes of $Z$ and of the remaining summands
are distinct, multiply the generic frame by $\epsilon_Z$ (or its
inverse, according to the choice of first chart). At a generic weight
divisor of $Z$ this interchanges the two chart rings, since
$\epsilon_{Z^*}=\epsilon_Z^{-1}$ up to a central constant. At a
weight divisor of another summand it is a regular invertible change
of frame. At a root discriminant away from the weights of $Z$, the
reflection calculation for $\epsilon_Z$ at the start of the section
gives the same regular change and its inverse. Elsewhere both charts
coincide. Height-one localization on $P\times\mathfrak c$ therefore
gives equality of the intersections.
The weight equations for a matrix and its extra row have distinct
supports. Thus both orientations have the asserted full-moment
marking. The grading argument in Lemma~\ref{lem:linear-charts} applies
also to this change. A middle vertex of dimension one separates the
two outer actions after dividing their matrices by the middle scalar, giving the product of the two one-arrow computations.

\emph{A single exterior square.}
For $\bigwedge^2\mathbb C^n$, $n=2m+\delta$, $\delta=0,1$, the
fundamental eigenfunctions are the even Pfaffians. Their little
reflections exchange successive pairs of coordinates. Thus $D=\mathrm{GL}_m$
acts in two identical blocks, Arthur acts on their multiplicity plane,
and both fix the remaining $\delta$-space. The walls fold pairs of
roots. In even dimension the full Pfaffian gives $T^*\mathbb C^m$. In odd dimension the first rank drop has codimension three. In the
two cases the full body, after a triangular change of frame, is
\[
 B_{\rm ev}=\begin{pmatrix}0&J_0\\ I&vu\end{pmatrix},
 \qquad
 B_{\rm od}=\begin{pmatrix}0&J_0&v\\I&0&0\\0&u&z\end{pmatrix}.
\]
Indeed the even slice before the change has equal diagonal blocks
$A=vu/2$ and upper block $J_0+A^2$. Use conjugation by
$\left(\begin{smallmatrix} I&A\\0&I\end{smallmatrix}\right)$.
In the odd case $v,u$ are the two crossings. Put
$q(\zeta)=\det(\zeta-J_0)$, $c(\zeta)=u\operatorname{adj}(\zeta-J_0)v$. Taking
$p(T)=\det(T-B)$ gives respectively
\[
 p(T)=q(T^2)-Tc(T^2),\qquad p(T)=(T-z)q(T^2)-c(T^2).
\]
The even and odd parts recover all the displayed polynomials.
A cyclic $v$ gives the companion basis of $J_0$ and the coefficients
of $c/q$ at infinity give the entries of $u$. A cocyclic $u$ gives
the transpose construction. On the whole spatial space use the
Krylov column and row from $(v,0),(0,u)$ in even dimension and the
last coordinate column and row in odd dimension. Consecutive powers
alternately introduce the two copies of $J_0^i v$, with lower terms
in earlier columns. In odd dimension start with the last line.
The row proof is the transpose. For a companion $K$ and a cyclic
column, the row normalized by $0,\ldots,0,1$ has resolvent numerator
one. Hence the ratio of these full frames is the scalar resolvent
numerator evaluated at $K$. Block inversion gives this numerator as
$c(T^2)$ or $q(T^2)$, in both cases
\[
 R(T)=(-1)^n\frac{p(-T)-p(T)}{2T}.
\]
At the root $x_i$ its value is $\prod_{j\ne i}(x_i+x_j)$, the
exterior-square Euler. A noncyclic $m$-matrix has codimension at
least three, since choosing a two-dimensional eigenspace and its eigenvalue
gives dimension at most $2(m-2)+1+m(m-2)$. For a cyclic matrix the
two failures are independent in $u,v$. This proves the chart criterion.

\emph{An exterior square and a vector.}
We give the calculation with a separate scalar $s$ on the vector,
using the representation $\bigwedge^2 V\oplus (V\otimes s)$ of
$\mathrm{GL}(V)\times\Gm$. A common opposition on both factors
permits positive prefix weights for reading the coordinate monoid.
They are $\omega_i+\mathbf1_{i\ {\rm odd}}\varepsilon$.
Pairwise exchanges of indices $i,i+2$ are the little reflections.
Negating all the weights changes neither their integral span nor
the reflection subgroups, and exchanges the two members of a
cotangent pair. Reversing the order of the basis if necessary gives
the graph of
$\det_{\rm odd}/\det_{\rm even}$ on the two parity blocks, with
covector pairing taken in the original spatial coordinates. The
last prefix is the only stable prime, from the full Pfaffian or the
bordered Pfaffian. It gives a cotangent pair on the parity block
containing the last index. No simple little root moves two colors
in this presentation. Thus Arthur is trivial. On that last block
of dimension $m=\lceil n/2\rceil$ write the pair as $v,u$, and let
$L_0,R_0$ be the off-diagonal maps. If the external Lie coordinate
is $z$, set $h=z$ for even $n$ and $h=-z$ for odd $n$. The full slice
equation gives the moving matrix
\[
 B=\begin{pmatrix}hI+vu&L_0\\R_0&-hI\end{pmatrix}.
\]
Set $J_0=L_0R_0$, $x=T^2-h^2$, and use $q,c$ as for the bare square.
Schur complementation gives
\[
              p(T)=(T+h)^{n-2m}\{q(x)-(T+h)c(x)\}.
\]
At odd $n$ one has $q(x)=xq_1(x)$. Even and odd parts recover
$q,c$ in both cases. In the first chart take the ordered lists
$J_0^iv$ and $R_0J_0^iv$ in the two blocks, stopping at their
respective dimensions. In the other take the rows $uJ_0^i$ and
$uJ_0^iL_0$. In the first bases $R_0$ sends one list to the other.
For equal dimensions it is the identity and $L_0$ is the companion.
For unequal dimensions the first $m-1$ columns of $L_0$ are the
shifts to the next basis vector. The last column of $R_0$ is fixed
by the companion relation and $q(0)=0$. The expansion of $c/q$
recovers the remaining row. This proves polynomial reconstruction
on both charts.

In the full Krylov frames from $(v,0),(u,0)$ the resolvent
numerator is $(T+h)^{n-2m+1}c(x)$. The block basis conditions are
precisely the cyclicity of these full lists, by their successive
leading entries. Evaluating the numerator at a root $x_i$ of $p$
gives, up to a fixed sign,
$(x_i+z)\prod_{j\ne i}(x_i+x_j)$. The external frame ratio for even
$n$ is $\det R_0\det L_0$, proportional to $p(-z)$. For odd $n$
it is the quotient of the two Hankel determinants with entries
$uJ_0^{i+j}v$ and $uJ_0^{i+j+1}v$, of sizes $m,m-1$. Diagonalize
$J_0$ with simple eigenvalues $0,\lambda_1,\ldots,\lambda_{m-1}$.
Cancellation of the two Vandermonde squares gives
$(-1)^{m-1}c(0)$, again proportional to $p(-z)$. On the original torus the weights are $x_i+x_j$ for $i<j$ and
$x_i+z$ for the vector. The two ratios just found therefore give
the spatial and scalar entries of their Euler.

For equal blocks the generic points of $\det R_0=0$ and $\det L_0=0$
belong to the opposite charts, by choosing the other map invertible
and the product regular with a simple zero eigenvalue. Else the
noncyclic-matrix estimate above and the independent choices of $v,u$
apply. For unequal blocks the two off-diagonal maps have maximal rank
off codimension two. Fixing an injective $L_0$, the product
$R_0 L_0$ is an arbitrary $(m-1)$-square matrix. Away from its
determinant divisor a cyclic product gives independent open
conditions on $v,u$. At its generic singular point choose $R_0L_0$
with a simple zero and the free remaining column of $R_0$ transverse
to its image. Then $L_0R_0$ has a single size-two Jordan block at
zero. Its right and left cyclic vectors give the two
displayed block bases. This proves coverage in codimension one.

For a covector in place of the vector use the preceding change of
polarization on this summand, transporting its scalar with it.
To check the prescribed data, the even generators are still
$\omega_{2i}$, the odd ones up to the penultimate odd generator
carry the opposite scalar, and the last odd generator is
$-e_n-\varepsilon$ in these coordinates
\cite[Thm.~5.2, p.~315]{knop1998}. The scalar on the little
torus now has values $-1,+1,-1,+1,\ldots$ on the first $n-1$
coordinate lines and $+1$ on the last. In even size exchange the
two blocks, so the full Pfaffian order selects the odd block.
In odd size the last two lines lie in the same positive block and
the last simple moves two colors. Their orders are opposite
coordinate weights up to that block's Weyl group, giving its standard
and dual. Thus a permutation of the coordinate lines carries the
embedded groups with their scalar characters and their cotangent
modules to the ones just computed. The two summands have distinct
weight hyperplanes with the separate scalar, as required.

\subsection{Symplectic tensors and linked planes}

\emph{One or two vectors.}
For one symplectic vector use the product cover
$\mathrm{Sp}_{2r}\times\Gm$. The only prime weight is $x_1-\varepsilon$.
The adapted torus acts by $(\lambda,\lambda^{-1})$ on a hyperbolic pair
$p_+,p_-$ in the orthogonal space and by $\lambda^{-1}$ on the scalar
frame $h$. The other $2r-1$ lines constitute the principal string.
The nonzero orbit is a line torsor over the isotropic line variety,
so the coefficient is zero. The active block is
$\operatorname{diag}(y,-y)$ and the crossing vector is
$b p_++c p_-$. The same Schur complement as in
Lemma~\ref{lem:linear-two-columns} gives
\[
             p(\zeta)=(\zeta-y^2)q(\zeta)+2bc .
\]
On $c\ne0$ and $b\ne0$ respectively take the vectors $-g p_+/c$,
$g p_-/b$ and scalar frames $2hc,h/b$. Their first $2r$ iterates
span the orthogonal space together with the initial vector. In each case the first
crossing gives $e_1$, the string gives $e_2,\ldots,e_{2r-1}$
successively, and its last crossing gives the opposite hyperbolic
line. The anti-diagonal pairing is constant in these normalized
vectors. From $(B-y)p_+/c=(B+y)p_-/b$ the frame ratio is
$(y+\kappa)/(y-\kappa)$, and its scalar is $p(y^2)$. Monic division
recovers the tail on each entire chart. Their omitted locus has $b=c=0$.

For two separately scaled vectors write $\eta_1,\eta_2$ for the
two multipliers. The effective dual is
$\{(\gamma,\eta_1,\eta_2):N(\gamma)=\eta_1\eta_2\}$, since the
sum of the symplectic and scalar exponents on the product cover is even. The entry in each vector, their two-row minor and their Gram
have weights $x_1-\varepsilon_i$, $x_1+x_2-\varepsilon_1-\varepsilon_2$,
$-\varepsilon_1-\varepsilon_2$. The active space is $U\otimes F_0$
for two planes, with $\det a=\eta_1\eta_2=(\det j)^{-1}$ on their
two frames. The stable Gram gives $T^*U$. The first simple moves both
entry primes, whose valuations give $T^*(F_0\otimes\eta_1)$.
The remaining nodes give the string of length $2r-3$, including length
one. Indeed the half-sum $(x_1+x_2+\eta_1+\eta_2)/2$ in additive
coordinates is the first diagonal entry of $a$. This recovers the
double cover on the active four-space.

Write $(v,u;w,l)$ for the two cotangent pairs, put $s=uv$, $d=lw$,
$y_1=(s+d)/2$, $y_2=(s-d)/2$. The active matrix is
$(vu)_0\otimes I+I\otimes(wl)_0$. Let $u_0,l_0$ be the columns
representing the covectors under the two area forms. Pair the crossing
vector with $v\otimes w,v\otimes l_0,u_0\otimes w,u_0\otimes l_0$
to get $L_1,L_2,K_2,K_1$. Their characters are
$\eta_1,\eta_2,\eta_2^{-1},\eta_1^{-1}$. The hyperbolic pairings
in the resolvent give $p(y_i^2)=2L_i K_i$.
Normalize $L_1=L_2=1$ and use first $w$ and the row $(z,v\otimes-)$,
then $v$ and the second column of $z$, to fix unit-area bases. In them
\[
 v=e_1,\quad u=(s,c),\quad w=f_1,\quad l=(d,1),\qquad
 z=b\,e_1\otimes f_1+e_2\otimes f_2 .
\]
Monic division by $\prod_i(\zeta-y_i^2)$ gives the quotient $q$ and
the leading remainder coefficient $2b$. The constant is fixed by
$c=p(y_2^2)/2$, even when $sd=0$. Interchanging the two columns with
their area-dual covectors gives the second chart. Applying the
isotropic-plane resolvent of Lemma~\ref{lem:linear-two-columns}
to $v\otimes F_0$ and $u_0\otimes F_0$ gives the orthogonal ratio
$\prod_i(y_i+\kappa)/(y_i-\kappa)$. On the scalar frames the ratios
are $2L_iK_i=p(y_i^2)$, so together these are the Euler of
$\varepsilon_i\pm x_j$ on the double cover. The four contractions
are independent linear coordinates of $z$ when $sd\ne0$.
At the generic point of $s=0$ or $d=0$ they are all nonzero.
This proves the required coverage.

\emph{Three symplectic columns.}
Let $L$ have dimension three, let $r\ge3$, and write $h$ for its
linear frame. The effective dual satisfies $N(\gamma)=\det h$.
Take a four-space $U$, put $F_0=\det L\otimes L^*$, and give
$H=(\det L)^{-1}\otimes\bigwedge^2 U$ the wedge form. The six basic
weights, in coordinates $x_i,y_j$ of the symplectic and linear factors,
are
\[
\begin{gathered}
 x_1-y_3,\quad x_1+x_2-y_2-y_3,\quad
 x_1+x_2+x_3-\textstyle\sum_jy_j,\quad -y_2-y_3,\\
 x_1-\textstyle\sum_jy_j,\qquad x_1+x_2-y_1-y_2-2y_3 .
\end{gathered}
\]
Their lattice is the even total-sum lattice on the active slots.
The paired colors for the four active simple roots occur at positions
$(1,5),(2,6),(2,4),(1,6)$. The remaining wall is $x_2+x_3$. At $r=3$ its orthogonal simple $x_2-x_3$ moves the second prime.
Thus there is no extra even-sphere contribution at the endpoint.
The paired valuations and their Weyl translates give the weights
of $\operatorname{Hom}(F_0,U)$ and their negatives. For example, the
valuation dual to the fourth weight is
$(-x_1-x_2+x_3+y_1-y_2-y_3)/2$ on the active lattice.
The resulting group is $\{(a,h):\det a=(\det h)^2\}$, acting by
the twisted wedge on $H$ and principally on the complement by Arthur.
The coefficient is $T^*\operatorname{Hom}(F_0,U)$.

Write $V:F_0\to U$, $W':U\to F_0$ for the two maps,
$s=\operatorname{tr}(W'V)$ and
\[
 C=(W'V)^t-sI/2,\qquad A=d{\textstyle\bigwedge^2}(VW'-sI/4),
 \qquad \tau=\operatorname{tr}C .
\]
These formulas follow by restricting half the orthogonal trace to
$\mathfrak{sl}_4$ and pairing the two determinant directions.
The exterior squares of $V,W'$, with the above determinant twists,
give $i:L\to H$, $j:H\to L$. In area coordinates one has
$Ai=-iC,\ jA=-Cj,\ ji=\operatorname{adj}(C-\tau I)$.
Put $\lambda=(z,i(-))$ and $m=jz$ for the crossing vector $z$.
If $y_\alpha$ are the eigenvalues of $C$, the eigenpairs from
$i,j^*$ have mutual pairings
$\prod_{\nu\ne\alpha}(y_\alpha+y_\nu)$. Clearing the denominator in
the Schur complement of the string of length $2r-5$ therefore gives
\[
 p(\zeta)=\prod_\alpha(\zeta-y_\alpha^2)q(\zeta)+\beta\zeta^2+c\zeta+d,\qquad
 p(T^2)\equiv2\lambda\operatorname{adj}(T-C)m\pmod{\det(T-C)} ,
\]
where $\beta=(z,z)$. Both identities extend by polynomiality.

On the row chart take the basis dual to $\lambda,\lambda C,\lambda C^2$.
If $\det(T-C)=T^3-\tau T^2+\sigma T-D_0$, the last row of its
upper companion is $(D_0,-\sigma,\tau)$. In these coordinates
$2m=p(C^2)e_3$, since $\lambda\operatorname{adj}(T-C)e_3=1$.
The columns of $V$ and a fourth vector of prescribed volume, allowed
to vary by the first three, give the unique normalized matrices
\[
 V=\binom{I}{0},\qquad
 z=b\,e_2\wedge e_3+e_1\wedge e_4,\qquad
 W'=[C^t-\tau I\mid (l,0,n)^t].
\]
Indeed the row $\lambda$ fixes the $e_4$-component of $z$. Translating
$e_4$ removes its $e_1\wedge e_2,e_1\wedge e_3$ terms and the first
column of $C^t-\tau I$ then removes the middle entry in the last column
of $W'$. The minors give
$m=(b\sigma+n,bD_0+\tau n,b\tau D_0-l)^t$. Thus $2b=\beta$, and the
first and last entries recover $n,l$. The middle equation follows from
$C^4=(\tau^2-\sigma)C^2+(D_0-\tau\sigma)C+\tau D_0 I$.
Since $e_3,C^2e_3$ are independent, the constant and linear terms
are recovered even at opposite or repeated eigenvalues. Transposing
the maps, with a sign on the second, and taking the wedge dual of
$z$ gives the column chart. For the orthogonal frame use the two
isotropic three-planes $\operatorname{im}i,\operatorname{im}j^*$.
On each choose $w$ by $(z,w)=(z,Aw)=0$ and $(z,A^2w)=1$.
If $Q$ is the monic characteristic cubic on that plane, then
$Q(B)w=-e_1$. As in Lemma~\ref{lem:linear-two-columns} the full
scalar resolvent is
\[
 \frac{\det(T-A)}{Q(T)Q(-T)\det(T-B)}=-\frac1{\det(T-B)}.
\]
Taking $w$ on the first chart and its negative on the second makes
the orthogonal ratio the value of $-\det(T+C)/\det(T-C)$ at $\kappa$. The external ratio is $p(K^2)$ by
$2m=p(C^2)e_3$. Their multiplier is $\det p(K^2)$, and their lift
is the Euler of $y_j\pm x_i$. The rank-defect loci of $V,W'$ have
codimension two. With $V$ injective, $W'V$ is free to vary, and its
nonregular locus has codimension three. For invertible $W'V$ the
two isotropic planes are transverse, so the two failed cyclicity
conditions on $z$ have joint codimension two. On $\det(W'V)=0$,
a generic matrix has distinct eigenvalues and both triples of
contractions are nonzero for generic $z$. This proves coverage.

\emph{A symplectic tensor and a vector at its plane.}
For $W=(\mathbb C^{2r}\otimes L)\oplus L$ the effective group is
$\mathrm{GSp}_{2r}\times\mathrm{GL}(L)$, $\dim L=2$.
The Gram and the pair of colors moved at the plane give respectively
$T^*U$ and $T^*(F_0\otimes L)$, where $\det U=N=(\det F_0)^{-1}$
on the active $\mathrm{GSpin}_4$. Write $\varepsilon$ for the symplectic
scalar weight and $Y_1,Y_2$ for the plane weights. The prime weights,
in order, are
\[
 -Y_2,\quad x_1-\varepsilon-Y_2,\quad x_1-\varepsilon-Y_1-Y_2,\quad
 x_1+x_2-2\varepsilon-Y_1-Y_2,\quad -2\varepsilon-Y_1-Y_2 .
\]
The symplectic first simple moves primes two and three, and the
linear simple moves primes one and two. If $J_1$ is the first
diagonal character of $F_0$, the first order is $-J_1-Y_2$.
The two opposite root operations thus give the two dual tensor
weights, while the fifth prime is the stable Gram. The residual string again has length $2r-3$.
Use $v,u$ for the first cotangent pair and $V:L^*\to F_0,W':F_0\to L^*$
for the second. In the signed trace convention put
\[
 C=(W'V)^t,\qquad y=(uv-\operatorname{tr}C)/2,\qquad
 C_F=-VW'-yI .
\]
The entire orthogonal block is that of Lemma~\ref{lem:linear-two-columns}
with auxiliary plane matrix $C_F$. On the row chart $V$ is invertible
and the row for $C_F$ is cocyclic. It fixes the $F_0$ basis, and $V$
fixes the $L^*$ basis, so $C$ determines $W'$. On the column chart
use $W'$ and the cyclic column. These normalizations are polynomial
in the invariant parameters by the two-column division. Where both
maps are invertible the earlier codimension estimate applies. On
either determinant divisor the other map and its cyclicity condition
are generically invertible.

For the two eigenvalues $y_1,y_2$ of $C$, put $t=(y_1-y_2)/2$.
In a unit-area eigenbasis on $F_0$, the row and column entries from
the two-column calculation satisfy
$p((y+y_1)^2)=4t\lambda_1m_1$ and
$p((y+y_2)^2)=-4t\lambda_2m_2$. This follows by taking the residues
of the two hyperbolic planes of eigenvalues $\pm(y+y_i)$.
The change of basis through $W'V$ contributes $y_i$ on the
$i$th eigenline. The three resulting ratios are
\[
 \prod_i\frac{y+y_i+\kappa}{y+y_i-\kappa},\qquad
 \prod_i p((y+y_i)^2),\qquad Kp((yI+K)^2)
\]
on the vector projection, spin multiplier and external plane.
They give the Euler of the tensor weights and the additional plane
weights, with coordinate volume
$\mathrm{sim}^{-2r}(\det_{\mathrm{GL}(L)})^{-(2r+1)}$.

\emph{Two legs with a common plane.}
Give each tensor its own scalar and choose the tensor polarization
at both ends. Write $L$ for the common plane. A symplectic end of
rank $r_i\ge2$ has an active $U_i\otimes F_i$, a string of length
$2r_i-3$, and frames of determinants $\eta_i,\eta_i^{-1}$ on the
two planes. Its spatial multiplier is $N_i$. At a linear end of
dimension $n_i\ge2$ write $K_i$ for the active plane, $F_i=K_i^*$,
and $d_i=n_i-2$ for the complementary string length. Its multiplier
is the spatial determinant. Write $\eta_i=\det K_i$ on the little
group. The middle frame $h$ has determinant equal to the product
of the two spatial multipliers. Indeed each primal sign in a tensor
leg identifies the sign in the middle with the product of its end
sign and its scalar sign. Dualizing these two equations gives the
indicated determinant constraint, with the spin projections at the
symplectic ends. For two linear ends one may also retain the common
inactive scalar, by Lemma~\ref{lem:linear-central}.

For explicit prime weights let $z_0$ denote the middle highest weight.
At a symplectic end of scalar weight $\varepsilon_i$, put
$t_i=x_{i1}-\varepsilon_i$ and $b'_i=x_{i1}+x_{i2}-2\varepsilon_i$.
At a linear end with coordinate weights $Y_{ij}$ put
$t_i=-Y_{i n_i}$ and $b'_i=-Y_{i,n_i-1}-Y_{i n_i}$.
The basic weights are $t_1+z_0,t_2+z_0,t_1+t_2,b'_1,b'_2$ and
$-2\varepsilon_i$ for each symplectic end. In particular the first
plus the second minus the third gives $2z_0$ on the physical lattice.
The first two entry functions and their contraction at the common
plane give the first three prime equations. Each end simple moves its own entry prime
and the contraction. The middle simple moves both entry primes.
Their orders have one Weyl orbit, with the three standard plane
weights and central character given by the three frames. Thus they give
\[
                         F_1\otimes L\otimes F_2 .
\]
Its alternating form is the product of the three areas because
$\det h=\eta_1\eta_2$. The full Gram at a symplectic end gives $T^*U_i$, and
the determinant of a square linear leg gives $T^*K_i$. For a longer
linear leg the maximal minor has a nonzero simple coroot outside
the active plane, so it contributes no stable divisor. At rank two
on a symplectic leg the orthogonal simple moves the entry prime.
The rank-two localization and the length-one string are therefore
exactly those of Lemma~\ref{lem:linear-two-columns}. These checks use
both scalar labels even if the two ends have the same dimension.

Let $t$ be the vector in the displayed tensor, with three traceless
moments $Z_1,Z_0,Z_2$. In area bases these are the contractions of
$t\otimes t/2$ in the other two slots, and
$-\det Z_1=-\det Z_0=-\det Z_2=\Delta$. To see the equality, take
$t=\alpha e_{+++}+\beta e_{---}$ on the open set where the pencil
of two-by-two matrices has two distinct singular members. All three
operators then have eigenvalues $\pm z$, $2z=\alpha\beta$.
We pair $Z_0$ with the traceless part of the middle Lie variable.
Its trace is the sum of the two end differentials $d\log N_i$
or $d\log\det g_i$ in the determinant constraint. The separate
end covectors together with $Z_0$ thus give coordinates on the
whole spatial Lie dual.
At a symplectic end put $y_i=u_iv_i/2$ and $C_i=-Z_i-y_i I$.
The two rows $\lambda_i,\nu_i$ are the contractions of its crossing
vector with $v_i\otimes-$ and $u_{i0}\otimes-$ as above.
At a linear end the active traceless block is $A_i=-Z_i^t$.
For $d_i>0$ the crossing column and row are $b_i,c_i$, and the
full matrix has blocks $(A_i,b_i e_{d_i}^*;e_1c_i,S_i)$.
For $d_i=0$ it is $A_i+b_ic_i$ with the cotangent pair supplying
$b_i,c_i$. Its characteristic polynomial is
\[
 Q_i(T)=(T^2-\Delta)q_i(T)-c_i\operatorname{adj}(T-A_i)b_i ,
\]
where $q_i=1$ for a square leg. Use $\lambda_i=b_i^t$ on $F_i$ and
the area row $\nu_i$ of $c_i^t$. Put $C_i=A_i^t$ here.
The two end normalizations use $\lambda_i,\lambda_i C_i$ or
$\nu_i,\nu_i C_i$. At a symplectic end the polynomial section is the
one in Lemma~\ref{lem:linear-two-columns}. At a linear end monic
division gives $q_i,c_i b_i,c_iA_i b_i$, hence the unique section
in the basis $b_i,A_i b_i$, or in the dual basis of $c_i,c_iA_i$.
In either normalization the upper right entry of $Z_i$ is $-1$,
after identifying a dual plane with its area plane.

It remains to reconstruct the middle tensor and its frame. Write
$t=(t_{ab})_{1\le a,b\le2}$ as four middle vectors. Their six
area pairings are precisely the entries of $Z_1,Z_2$, under
$\bigwedge^2(F_1\otimes F_2)=
(\operatorname{Sym}^2 F_1\otimes\det F_2)\oplus
(\det F_1\otimes\operatorname{Sym}^2 F_2)$.
Their Pl\"ucker equation is $\det Z_1=\det Z_2$. After first fixing
the determinant of the middle basis, $(t_{11},t_{12})=1$ fixes the
remaining $\SL_2$ basis. The pairings with these two vectors recover
the other two, including at $\Delta=0$. For the physical middle
frame on the row chart take the columns $w_r,-Z_0 w_r$ with
$w_r=(\lambda_1\otimes1\otimes\lambda_2)t$. On the column chart use
$w_c/(w_c,Z_0 w_c)$ in place of $w_r$, where
$w_c=(\nu_1\otimes1\otimes\nu_2)t$. On the diagonal tensor above,
\[
 (w_r,Z_0w_r)=-2z\alpha\beta
                 \prod_{i=1}^2\lambda_{i+}\lambda_{i-}.
\]
This is minus the product of the two row-basis determinants, and
the same identity holds for the two column-basis determinants.
It extends to the normalized sections, so the frames are regular
even when the middle eigenvalues coincide. The determinants also
give the required middle determinant after one constant choice of
basis in each principal section.

On the two middle eigenlines a symplectic end contributes
$p_i((y_i\pm z)^2)=-4z\lambda_{i\pm}\nu_{i\mp}$ by the two
hyperbolic pairings. A linear end contributes
$(-1)^{n_i}Q_i(\mp z)$ by substitution in its adjugate formula.
Dividing the two middle frames gives the product of these respective
factors. At a symplectic end the vector ratio is the two-column
ratio for $C_i$ and the multiplier is $\prod_\pm p_i((y_i\pm z)^2)$.
At a linear end the vector ratio is $\kappa_i^2-\Delta I$. Indeed,
if $c_iw=0,c_iA_iw=1$, then $(B_i^2-\Delta I)w$ is the first string
vector for $d_i>0$ and is $b_i$ for $d_i=0$. Iterating fixes the
whole principal frame. These are the Euler projections for all the
actual tensor weights. Lifting the two normalized frames to any
spin covers and fixing the constant central signs gives their
integral Euler, as in Lemma~\ref{lem:linear-central}.

For coverage, $Z_i=0$ means that two vectors in the determinant
four-space span a totally isotropic space. For a plane there are two
one-dimensional families of choices and four coordinates for the
vectors. Pairs spanning a line have dimension at most five as well.
Thus the exceptional cube locus has codimension at least three.
Else $Z_i$ is regular. On a linear leg the choices of row and
column are independent, so simultaneous failure costs two
conditions. On a symplectic leg the same holds for $u_i v_i\ne0$,
since its two contractions then range independently. Along
$u_iv_i=0$ either determinant is generically nonzero, by choosing
the crossing row cyclic for $Z_i$. Failures at different legs
are independent over the middle tensor. This proves coverage for
all three combinations of endpoints. Dualizing a linear end or a
tensor summand transports the chart transition by the polarization
change above. At a symplectic plane the defining group is $\SL_2$, giving the linear
end computation. For a reversed arrow at a plane with general linear
middle frame $g$, the area identification $L^*=L\otimes(\det L)^{-1}$
transports the outer frame $k$ to $(\det g)k^{-t}$. This also transports
the two determinant entries of the moment.

\emph{A symplectic four-space and a larger linear space.}
Write $G_4=\mathrm{GSp}_4$, $K=\mathrm{GL}_4$, $Q=\check G_4$ with
spin space $F_{\mathrm{sp}}$ of dimension four, and $L_n=\mathrm{GL}_n$.
For the action on $\operatorname{Hom}(\mathbb C^4,\mathbb C^n)$
use the homogeneous space $Y=K$ with $(h,k)y=kyh^{-1}$.
Its open Borel stabilizer is connected. Indeed the two-plane of a
general linear flag splits the four-space into two nondegenerate
symplectic planes and specifies a line in each. The Lagrangian
of a symplectic flag is the graph of an anti-isometry of the planes.
Its flag line gives a third projective line after identifying them. A common fixer must be the same scalar on both. The dimension
$7+10-16=1$ gives openness. The full homogeneous marking is
Theorem~\ref{thm:homogeneous}. Multiplying the invariant volume
of $Y$ by $(\det y)^n$ cancels the incoming determinant of the
rectangle. This twist is trivial on the graph stabilizer.

For $n\ge4$, the six prime weights in linear, symplectic and scalar
coordinates are
\[
 (\omega_1,\omega'_1,1),\quad(\omega_2,\omega'_2,2),\quad
 (\omega_2,0,2),\quad(\omega_3,\omega'_1,3),\quad
 (\omega_1+\omega_3,\omega'_2,4),\quad(\omega_4,0,4).
\]
Here $\omega_4=0$ in the semisimple part at $n=4$.
The first five primes are moved in pairs by the three active linear
and the two symplectic simples. In the order of these five primes
the five spherical simple roots have columns of coefficients, or
equivalently the five valuations have Dynkin coordinates,
\[
 (1,0,-1,1,-1),\ (-1,1,-1,0,1),\ (0,1,0,0,-1),\
 (-1,0,1,1,-1),\ (1,-1,1,-1,1).
\]
They lie in one Weyl orbit, with highest weight spin times the
middle fundamental of $A_3$. They all have order zero on the fourth
minor. Since the determinant cocharacter generates the connected
center, this fixes the central twist. For a four-plane $K_0$ the group is $D=\{(s,k)\in Q\times\mathrm{GL}(K_0):N(s)\det k=1\}$
and the coefficient is $F_{\mathrm{sp}}\otimes\bigwedge^2K_0$.
The fourth minor, stable just at $n=4$, then adds $T^*K_0$.
For $n>4$ it is moved by $\alpha_4$ and the preserving nodes are
$\alpha_5,\ldots,\alpha_{n-1}$. These are the prime equations
and diagrams of \cite[Ex.~2.1, Table~2 and diagrams (13), (14)]{gagliardi-smooth}.
On the homogeneous open $Y$ the fourth minor is invertible, so
its coefficient is absent. It is the same $D$ that acts on the core.

To compare the algebras observe that $[y,A]\mapsto Ay$ identifies
$(Y\times\operatorname{Hom}(\mathbb C^4,\mathbb C^n))/K$ with the
whole rectangle, with inverse $x\mapsto[1,x]$. On a flag of discs the quotient stack is the fiber product of the
two section stacks over $BK$. A bounded spectator modification allows
only finitely many middle positions, since on the core its $G_4$-position
determines its $K$-position under the defining representation.
At a common jet level the extra choice is just the middle frame
torsor. Its smooth relative dimension cancels the middle arc
subtraction. Forgetting this frame after restriction to the common
section is the multiplication in the first Hom calculation above.
This verifies the free-action hypothesis of
\cite[\S4.2 and Thm.~4.2]{nakajima-gluing}. The regular-sheaf
formula takes reductive invariants of the derived tensor over the
middle polynomial algebra and preserves multiplication
\cite[Lem.~5.13, Prop.~5.15, Rem.~5.21 and erratum to Prop.~5.20]{bfn-ring}.
Write $\mu_1,\mu_2$ for the untwisted spatial middle matrices on the
core and on the triangle. In the zero-level reduction of the
composition formula the middle group acts on the core through
$k\mapsto k^{-t}$. Its differential sends $X$ to $-X^t$. Thus the
Hamiltonian of the diagonal action at $X$ is
\[
 \operatorname{tr}(\mu_1(-X^t))+\operatorname{tr}(\mu_2X)
       =\operatorname{tr}\bigl((-\mu_1^t+\mu_2)X\bigr).
\]
The matching equation is $\mu_2=\mu_1^t$ on the full matrix algebra,
including its scalar coordinate.

For $n\ge4$ let $A_{\rm tri}$ be the source operator of the
one-arrow triangle. Its incoming spatial moment is $A_{\rm tri}^t$,
and $A_{\rm tri}$ varies freely in $\mathfrak{gl}_4$ in the triangle
normal form. Hence the tensor product has no higher Tor. Write
$\xi,A$ for the core body moments and $h$ for its middle frame.
Then $\mu_1=\operatorname{Ad}_h A$, so $A_{\rm tri}=\operatorname{Ad}_h A$.
Set $h=1$. For $d=n-4>0$ and $m\in F_{\mathrm{sp}}\otimes\bigwedge^2K_0$,
the remaining equation and the outgoing moment in its own frame are
\[
 (\xi,A)|_{\mathfrak d}=\mu(m),\qquad
 B=\begin{pmatrix}A&b e_d^*\\ e_1c&f+\sum_{j=0}^{d-1}a_j e^j\end{pmatrix}.
\]
Restoring an arbitrary middle frame $k$ conjugates $A$ by $k$
and transforms $(b,c)$ to $(kb,ck^{-1})$, so this is a global
elimination of the matching equation. For $d=0$, in the frame of the
invertible triangle arrow the equation is $B_2=A-vu$. Writing
$b=v$, $c=-u$ gives the outgoing block $A+bc$. At spatial frames
$(q,g)$ the two moments are $\operatorname{Ad}_q^*\xi$ and
$\operatorname{Ad}_g B$, using $B=A+bc$ in the square case. Thus the gluing gives
exactly the independent induction, including its two central moments.

One can see directly what happens on the nonregular matching locus
for $n>4$. On the core frame cover the extension of $(\xi,A)$ varies
by a scalar matrix on its four-dimensional component. Its traceless
part is the quadratic moment of $m$. Under
$\mathfrak{sl}_4\simeq\mathfrak{so}(\bigwedge^2 K_0)$ this is
$H_0 J_4 H_0^t$ up to a nonzero scalar, for the six-by-four matrix
$H_0$ of $m$ and the spin alternating matrix $J_4$. Matrices of
rank four map smoothly onto the rank-four locus of the Pfaffian
hypersurface in $\bigwedge^2\mathbb C^6$, by choosing a symplectic
frame of the image. This hypersurface has dimension $14$.
In $\mathfrak{sl}_4$ nonregular matrices form an irreducible locus
of dimension $12$. The incidence variety parametrizes a two-dimensional eigenspace, its
eigenvalue, a complementary block of specified trace and an off-diagonal
block. These choices have dimensions $4,1,3,4$, and the eigenspace is
unique generically.
A general such element has only one repeated eigenvalue and all six
pair sums nonzero. Hence its intersection with the Pfaffian hypersurface
has dimension at most $11$. For $\operatorname{rank}H_0\le3$ the
bivector has kernel of dimension at least four. The exterior square
of that kernel centralizes it, of dimension at least six. The entire
rank-at-most-three locus is therefore nonregular and has codimension
three. Since the active matching coordinate was free and the frame
quotient is smooth, the nonregular locus has precisely codimension
three before and after the matching quotient.

For $n=3$ use the same arrow from the four-dimensional source.
Its length-one complement has zero Arthur operator. In the unit
large frame the triangle normal form gives
\[
 B_1=\begin{pmatrix}A_3&b\\c&a_0\end{pmatrix},\qquad B_2=A_3 .
\]
All four blocks are free, so the incoming moment on
$K\times\mathfrak{gl}_4$ is flat. The physical moments of this
arrow are $B_1^t$ at the source and $A_3$ at the target. Fixing
the large frame to one in the reduction gives
$-\mu_1^t+B_1^t=0$. Thus the outgoing moment $A_3$ is the
upper left three-by-three corner of $\mu_1$. For a target frame change
$l\in\mathrm{GL}_3$, the compensating middle element in the
source-opposite coordinates is
$\operatorname{diag}(l^{-t},1)$ and the core action applies inverse
transpose once more, giving $\operatorname{diag}(l,1)$. Matching and removing the large frame therefore
restricts the core to $Q\times\mathrm{GL}_3$. This subgroup is transitive
on $(Q\times K)/D$ since the equation $N\det=1$ cuts out the kernel
of a surjective character and $N(Q)=\Gm$. Its stabilizer has
$N(s)\det k_3=1$. The fourth complemented scalar covector is
determined by the core moment restriction together with the free
central covector of $Q\times\mathrm{GL}_3$. Explicitly the
annihilator of $\mathfrak d\subset\mathfrak q\oplus\mathfrak{gl}_4$
is generated by $d\log(N\det)$, whose restriction to
$\mathfrak q\oplus\mathfrak{gl}_3$ is still nonzero. Thus
restriction identifies the affine spaces of admissible body
covectors. The coefficient restricts to
$F_{\mathrm{sp}}\otimes(\bigwedge^2\mathbb C^3\oplus\mathbb C^3)
=T^*(F_{\mathrm{sp}}\otimes\mathbb C^3)$ on this stabilizer, using the
determinant equation for the duality. Independently, the first
five prime weights above remain at $n=3$ (with $\omega_3=0$).
Write $f_i=-Y_{4-i}$ for the three ordered dual linear weights,
$x_1,x_2$ for the symplectic weights, and $f_{[j]}=\sum_{i=1}^j f_i$.
In these coordinates the five weights are
$x_1+f_1,\ x_1+x_2+f_{[2]},\ f_{[2]},\
x_1+f_{[3]},\ x_1+x_2+f_1+f_{[3]}$. They generate the full
even-total-sum lattice. The symplectic simples move pairs
$(1,4),(2,5)$ and the linear simples move $(1,5),(2,3)$.
Each of the five orders has entries $\pm1/2$ on both symplectic
coordinates. On the three $f$-coordinates the first two orders
have one $+1/2$ and two $-1/2$ entries, and the last three have
the opposite pattern. For example the first order is
$(1,-1;1,-1,-1)/2$ and the third is $(-1,-1;1,1,-1)/2$.
These are exactly the two orbits of $F_{\mathrm{sp}}\otimes\mathbb C^3$ and
its dual under $N\det=1$, since the spin scalar is half the norm.
There is no preserving node. This identifies the entire restricted
induction. Passage to the effective group in all
these rectangles imposes $N(s)\det g=1$ on the spatial frames
by Lemma~\ref{lem:linear-central}.

\subsection{Orthogonal vectors and spinors}

The orthogonal calculation uses an oriented hyperplane in place of
a cyclic basis. We record the extension across the zero Pfaffian,
where the characteristic polynomial alone does not determine the
last column.

\begin{lemma}\label{lem:linear-oriented-frame}
Let $H$ be an oriented complex orthogonal space of dimension $2m$,
$m\ge2$. Let $\kappa$ be a principal section of type $(2m-1,1)$,
and $w_*$ the first vector of its long string. Suppose $B\in
\mathfrak{so}(H)$ has the same characteristic polynomial and signed
Pfaffian as $\kappa$. If the scalar resolvent of $w$ for $B$ equals
$\alpha$ times that of $w_*$ for $\kappa$, with $\alpha\ne0$, the
map $\kappa^j w_*\mapsto B^j w$ for $0\le j\le 2m-2$ extends uniquely
to a proper similitude. It intertwines $\kappa$ and $B$ and depends
regularly on these data.
\end{lemma}

The signed invariant determines the missing normal direction even
when the moment has a kernel.

\begin{proof}
The long-string vector has scalar resolvent $cT/\det(T-\kappa)$
with $c\ne0$ constant. The first $2m-2$ moments vanish by the unit
subdiagonal, the next is its endpoint pairing, and the odd moments
vanish by skewness. The crossing to the spare line starts only at
the last string vector. These initial coefficients determine the
numerator. The Gram matrix of the $2m-1$ vectors thus has zeros
before its antidiagonal and units on it, and the second Gram matrix
is $\alpha$ times the first. Append to each list its normal defined
by contraction against the oriented volume. Send the first normal
to $\alpha^{1-m}$ times the second. The squared norm of the second
normal scales by $\alpha^{2m-1}$, so the extension has multiplier
$\alpha$ and determinant $\alpha^m$. This also proves uniqueness and
regularity. The only skew entry still in question pairs the last
power with the normal. Its coefficient in the Pfaffian is the
Pfaffian on the first $2m-2$ vectors for the form $(x,\kappa y)$, and
the matrix there has nonzero antidiagonal and zeros before it.
Equality of the signed Pfaffians determines the last entry.
\end{proof}

\emph{The even orthogonal vector.}
For $\mathrm{GSO}_{2r}$, $r\ge3$, the character lattice on the cover
consists of $(m,l)$ with $\sum m_i+l$ even. Thus $P=\mathrm{GSpin}_{2r}$
with vector projection $\rho$ and norm $N$. The linear prime of weight
$x_1-\varepsilon$ and the quadric of weight $-2\varepsilon$ generate
the eigenlattice. The little reflection reverses $x_1$, and the
single stable order is the negative of one diagonal character on a
plane $U$. Its cotangent gives $T^*U$. The wall $2x_1$ has no
two-color simple. The group $\mathrm{GL}(U)$ acts by $(\operatorname{Ad},\det)$
on $\mathfrak{sl}(U)$ and the norm, and lifts to $P$ by the displayed
parity condition. The remaining $k=2r-3$ lines form the principal
string. In fact on a general vector $p_++p_-$, the Borel of the
line parabolic fixes the component along $p_-$ only for the matching
sign. The common scalar sign is killed in $\mathrm{GSO}_{2r}$.
The remaining fixer is a Borel of $\mathrm{SO}_{2r-2}$.

Use half trace on $\mathfrak{sl}(U)$. Put $y=uv/2$ and
$Y=(vu-yI)/2$. The moment block on $\mathfrak{sl}(U)$ is
$\operatorname{ad}Y$, joined to the tail by the crossing $b\in\mathfrak{sl}(U)$.
Let $\beta=\operatorname{tr}(b^2)/2$, $\gamma=ubv$,
$\det(T-B)=p(T^2)$. The adjugate on the three-space is
$T^2+T\operatorname{ad}Y+(\operatorname{ad}Y)^2-y^2$.
Its pairing on $b$ gives $\beta T^2-\gamma^2/4$, since
$(b,Y)=\gamma/4$ and $(Y,Y)=y^2/4$. Hence
\[
 p(\zeta)=\zeta(\zeta-y^2)q(\zeta)+\beta \zeta-\gamma^2/4,\qquad
 \det[v,bv]\det[u;ub]=4p(y^2).
\]
The signed Pfaffian fixes $\gamma$. Dividing $(p(\zeta)-p(0))/\zeta$
by $\zeta-y^2$ recovers $q,\beta$ on the whole base.
In the basis $v,bv$, $u=(2y,\gamma)$ and $b$ is its companion. The
stacked rows $u,ub$ give the other normalization.
For an area $\omega$ write $u=\omega(u_0,-)$, and divide each
of $v\omega(v,-)$ and $u_0u$ by its pairing with $b$ to give
$w_v,w_u$. Then $(B-y)w_v=(B+y)w_u=-e_1$.
Successive powers reach the end of the string and then $-b$, so
the two scalar resolvents equal $-T/p(T^2)$.
Lemma~\ref{lem:linear-oriented-frame} gives the vector frames of
$-w_v,w_u$. Their ratio is $(y+\kappa)/(y-\kappa)$, and the norm
ratio is the displayed determinant product divided by four.
Lifting on each affine section fixes the constant sign as above.
This is the Euler of $y\pm x_i$ on the original dual, for volume
$\mathrm{sim}^{-r}$. Off $b=0$ the two independent choices of
$v,u$ fail cyclicity together in codimension two. The locus $b=0$ itself
has codimension three. At $r=2$ the module is the square of two
planes in the one-arrow calculation. Triality in type $D_4$
transports the central character graph with the vector.

\emph{The spinors in odd dimension.}
For the spinor of $\mathrm{GSpin}_{2r+1}$, $r=3,4$, a cocharacter
$(m,l)$ of $P$ has $m_i\in\mathbb Z+l/2$. Its exponents on the
two slots of the $i$th vector eigenpair of $P=\mathrm{GSp}_{2r}$
are $l/2\pm m_i$ and its multiplier is $l$. The coordinate volumes
are $N^{-4},N^{-8}$. At $r=3$ the basic weights are
$\omega_3-\varepsilon,-2\varepsilon$. At $r=4$ they are
$\omega_4-\varepsilon,x_1-2\varepsilon,-2\varepsilon$.
The stable quadratic order is the negative of a standard diagonal
character on the active little plane in each case. The preserving
nodes are respectively $1,2$ and $2,3$. The only additional
candidate higher sphere is the short root $x_1$ at rank four.
The orthogonal node $4$ moves the spin entry prime, which excludes it.
The other wall on its three-node support is the sum of three vector
coordinates, distinct from the short-root line. Thus the active
coefficient in both cases is a single cotangent plane.

For the eight-spinor take an area plane $U$ and a symmetric three-string
$H$. The little group is $\mathrm{GL}(U)$ acting on $U\otimes H$
with physical multiplier $\det U$. The common diagonal entries on
the three vector slots give exactly the above little lattice.
Put $s=uv=2y$, $a=s/3$, $A=2(vu)_0/3$, and let $Z\in\mathfrak{sl}(U)$.
The half-trace restriction and the highest string vectors give
\[
 B=A\otimes I+I\otimes(f+be)+Z\otimes e^2,\qquad
 q(T)=T^3-\ell T,\qquad \ell=4b .
\]
Eliminating along the two lower identities gives
$D_B(T)=\det(q(T-A)-4Z)$. If
$D_B=T^6-p_1T^4+p_2T^2-p_3$ and $L_0=uZv$, expansion yields
\[
 p_1=3a^2+2\ell,\quad p_2=3a^4+\ell^2-8L_0,\quad
 -p_3=-(a^3-\ell a)^2+\tfrac83 L_0(\ell-a^2)+16\det Z.
\]
These recover $\ell,L_0,\det Z$ successively. In the basis $v,Zv$
the other row is $(s,L_0)$ and $Z$ is its companion. Exchanging
$v,u_0$ gives the other chart, with $s$ negated and $A$ unchanged.
For $w=x\otimes e_1$, $x=v,u_0$, the first nonzero moment is
$(w,B^5w)=4\omega(x,Zx)$ because two lowerings precede and follow the
unique return through $4Z$. The six powers thus give a full
similitude frame by their Gram matrix and Cayley--Hamilton.
Use $2v\otimes e_1$ and $(u_0\otimes e_1)/\omega(u_0,Zu_0)$.

At the vector eigenvalue $t=\pm x_i$ the Euler must be the product
over the four spin weights with that sign at $i$. Multiplying the
four factors gives
\[
 R_3(t)=yt^3+2y^2t^2+\tfrac y2(4y^2-p_1)t+
                    \big((4y^2-p_1)^2-4p_2\big)/16.
\]
In the eigenbasis $v,u_0$ the diagonal of $Z$ is $(h,-h)$,
$h=L_0/s$. The coefficient equations give $R_3(t)=y(q(t+a)+4h)$.
The three string levels give
$q(B+a)(u_0\otimes e_1)=4Zu_0\otimes e_1$. Therefore $R_3(B)$
takes the second normalized vector to the first. This faithful
representation gives the full group element, including its multiplier.

For the sixteen-spinor write the vector representation as
$F_0\perp(U\otimes H)$ with two area planes $F_0,U$. The root
factors act on the single slot and on the three equal slots, and
the integral lattice imposes $\det F_0=\det U$. The coefficient
is $T^*F_0$. Let $v,u$ be this pair, $X_0:F_0\to U$ the crossing and $Z\in\mathfrak{sl}(U)$ the raising-by-two coefficient. Put
$s=uv=2y$, $Y=2(vu)_0$. The tail is
$I\otimes(f+be)+Z\otimes e^2$, the crossing from $F_0$ is $X_0$ at
the first level and the return is $-X_0^\dagger$ at the last level.
The dagger is the adjoint for the two area forms. Put
$d=\det X_0$, $M=X_0^\dagger Z X_0$, $L_0=uMv$, $z_0=\det Z$.
Eliminating the string leaves the blocks $(T-Y,X_0^\dagger;-X_0,qI-4Z)$,
so that
\[
 D_B=(T^2-s^2)(q^2+16z_0)+2dTq+8L_0+d^2 .
\]
In alternating signs its four even coefficients $p_j$ are
$2\ell+s^2,\ \ell^2+2s^2\ell+2d,\ s^2\ell^2+2d\ell-16z_0,\
-16s^2z_0+8L_0+d^2$. Thus one recovers $\ell,d,z_0,L_0$ in this order. The bases $v,Mv$ and $X_0v,ZX_0v$ have the
same area. Their normalization gives $X_0=\operatorname{diag}(1,d)$,
$Z$ its plane companion and $u=(s,L_0)$, valid even at $d=0$.
The opposite basis uses $u_0$. The shortest string path through
$Z$ and back has length seven, giving $(x,B^7x)=-4(x,Mx)$
for $x=v,u_0$ after six zero moments and the zero self-pairing.
Take the frames on $-2v$ and $u_0/(u_0,Mu_0)$.

Write $w=t+s$. On a vector eigenline the product of its eight
spin factors is
\[
 R(t)=\big[w^2(q(t)^2+16z_0)+2dwq(t)+d^2\big]/4 .
\]
Indeed $256$ times that product is
$[(w^2-S_1)^2-4S_2]^2-64w^2 S_3$, with $S_j$ the elementary
symmetric functions of the other three squared eigenvalues.
Inserting $S_j=p_j-t^2 S_{j-1}$ and the coefficients above gives
the displayed formula. To evaluate it on the frames put
$C(t)=sd[wq(t)+d]+4L_0w$ and $K(x)=X_0x\otimes e_1$.
The level equations are $Bx=Yx+K(x)$ and
$q(B)K(x)=4K(X_0^{-1}Z X_0x)-dx$. Thus
$C(B)u_0=4(u_0,Mu_0)(B-s)v$. Using
$4(t-s)R(t)=(t+s)D_B(t)-2C(t)$ gives the required vector change.
For the codimension estimate, given a nonscalar plane
matrix the two cyclicity failures impose independent conditions on
the input vectors. The locus $Z=0$ has codimension three. In the
second calculation the divisor $\det X_0=0$ is generically rank one
with its image cyclic for $Z$, so its generic point also lies in
the charts.

\emph{Half-spin in dimension ten.}
Take highest weight $\omega_4=(x_1+x_2+x_3+x_4-x_5)/2$.
Dualizing the graph of its central character gives
\[
 X_*(T_P)=\{(m,l):m-l\omega_4\in Q(D_5)\}.
\]
The vector exponents $l/2\pm m_i$ give a double cover
$P\to\mathrm{GSO}_{10}$. The prime weights on functions are
$\omega_5-\varepsilon,x_1-2\varepsilon$. Neither is stable and
the wall $x_2+x_3+x_4+x_5$ has $D_4$ support, so the coefficient
vanishes. The preserving nodes $2,3,4$ give a four-string $H$.
On the vector space $F_0\perp(U\otimes H)$ take a hyperbolic pair
$p_+,p_-$ in $F_0$ and an area plane $U$. The common entries on the
four equal vector slots give $D=\mathrm{GL}(U)$, fixing $p_+$ and
acting on $p_-$ by $\det U$. Its torus lifts by the lattice above.
Use $p_+$ and the first line of $U$ tensored with $H$ for the
positive orientation. The coordinate volume on the original cover
is $c^{-16}$ for scalar $c$.

The bare block is $Y=\operatorname{diag}(s,-s)$, $s=2y$ with $y$
the multiplier covector. The string block is
$I\otimes(f+be+c_0 e^3)+Z\otimes e^2$. Let $X_0:F_0\to U$ have
columns $v,w$ and use its adjoint for the symmetric and alternating
forms. The crossing is $X_0$ at the first level and $-X_0^\dagger$ at
the last. Set
\[
 q(t)=t^4-\ell t^2+g_0,\quad
 \ell=10b,\quad g_0=9b^2-36c_0,\quad
 d=\omega(v,w),\quad H_0=\omega(Zv,w),\quad z_0=\det Z .
\]
The two raising-by-two paths each contribute $12tZ$ after elimination
of the three unit subdiagonals. The remaining blocks in $t-B$ are
$(t-Y,X_0^\dagger;-X_0,qI-24tZ)$, with $X_0^\dagger X_0=\operatorname{diag}(-d,d)$.
Taking the two-by-two determinant gives
\[
 D_B(t)=(t^2-s^2)(q^2+576t^2z_0)-2sdq-48H_0t^2-d^2,\qquad
 \Pi=sg_0+d .
\]
The square of the signed Pfaffian is $-D_B(0)$, and
at zero crossing its oriented value is $s g_0$. This fixes the sign of $\Pi$.
The four free even coefficients and $\Pi$ recover first
$\ell,g_0$, then $d=\Pi-sg_0$, then $z_0,H_0$ by the coefficients
of $t^4,t^2$, with respective linear terms $576z_0,-48H_0$.
The basis $v,Zv$ normalizes $Z$ to its companion and gives
$w=(-H_0,d)^t$. The opposite basis $w,Zw$ gives the same companion
and $v=(-H_0,-d)^t$. Its frame uses the automorphism
$a\mapsto a/\det a$ of the little plane.

For either bare line $p_\pm$ the first nonzero moment, at exponent
eight, is $-24\delta_v$ or $-24\delta_w$, where
$\delta_x=\omega(x,Zx)$. A path must reach one of the two
raising-by-two entries, descend to the last level and return. Each
contributes $-12\delta_x$. Paths with no such change preserve
the original isotropic line on return. The scalar resolvent is
therefore $-24\delta_x t/D_B(t)$. Lemma~\ref{lem:linear-oriented-frame}
gives the two proper frames on $-12p_+$ and $p_-/\delta_w$.
To compare them set
\[
 R(t)=\frac{(t+s)^2(q^2+576t^2z_0)+2d(t+s)q+d^2}{4t^2},
 \qquad C(t)=d[(t+s)q+d]+24H_0t(t+s).
\]
For $K(x)=x\otimes e_1$ the level equations give
$q(B)K(x)=24B K(Zx)-X_0^\dagger x$. Since $K(v)=(B-s)p_+$ and
$K(w)=(B+s)p_-$, they give
$C(B)p_-=-24\delta_w B(B-s)p_+$.
The determinant identity
$4t^2(t-s)R(t)=(t+s)D_B(t)+2tC(t)$ proves
$R(B)p_-=-12\delta_w p_+$ generically.

It is important here which eight spin weights enter a vector slot.
For $t=x_i$ they have positive sign at $i$ and negative product
of the other four signs. Put $w_0=t+s$, $D_0=-\Pi/t$ and let
$S_j$ denote the elementary symmetric functions of the other four
squared coordinates. Pairing opposite sign sums, the product on
this slot times $256$ is
\[
 \begin{aligned}
 &[(w_0^2-S_1)^2-4S_2]^2-64S_3 w_0^2\\
 &\hspace{12mm}+16D_0[-3w_0^4+2S_1w_0^2+S_1^2-4S_2+4D_0].
 \end{aligned}
\]
Indeed change one sign among the four remaining coordinates to give
oriented product $D_0$ and multiply $w_0^2-(a+b+c+d')^2$
for the four even sign choices up to total sign. Inserting
$S_j=p_j-t^2S_{j-1}$ from the alternating coefficients of $D_B$ gives
$(w_0^2-S_1)^2-4S_2=8[s w_0(t^2-\ell)-g_0]$ and
$-3w_0^4+2S_1w_0^2+S_1^2-4S_2
=-8[t w_0(t^2+st+s^2-\ell)+g_0]$.
With $\Pi=sg_0+d$ the displayed product is $256R(t)$.
On the opposite slot the same expression uses $t=-x_i$.
Thus $R(B)$ is a proper similitude, with multiplier the product
of all sixteen weights. The oriented extension identifies the whole
frame ratio and the lift on each affine section fixes its constant
kernel sign. For $Z\ne0$ failure on both charts is independent in
$v,w$, while $Z=0$ has codimension three. Diagram transport gives
the dual half-spin with its own central character.

\emph{Two different triality modules.}
Choose the two half-spin representations of $\mathrm{Spin}_8$ and
write $c_A,c_C$ for their separate scalars. The effective lattice
is $m-l_A\omega_4-l_C\omega_3\in Q(D_4)$, so $P$ double covers
\[
 \{(g,h_A,h_C): g\in\mathrm{GSO}_8,\ \mathrm{sim}(g)=h_Ah_C\}.
\]
The basic weights are $\omega_4-\varepsilon_A,\omega_3-\varepsilon_C,
x_1-\varepsilon_A-\varepsilon_C,-2\varepsilon_A,-2\varepsilon_C$.
There are three $A_3$-supported walls $x_1-x_4,x_1+x_4,x_2+x_3$,
and one preserving node $2$. For area planes $A,C,U,H$, the vector
representation is $(A\otimes C)\perp(U\otimes H)$. The two-doublet
Arthur acts on $H$, and the little frames satisfy
$\det U=\det A\det C$, $h_A=\det A,h_C=\det C$. Indeed the
adapted lattice is the part of the above lattice with $m_2=m_3$,
and the three walls give the three plane groups. The two quadratic
orders are the negatives of one diagonal character each on $A,C$.
Hence the coefficient is $T^*A\oplus T^*C$ and the original volume
is $c_A^{-8}c_C^{-8}$.

Take cotangent variables $(v,u;w,l)$, $s=uv,\ r=lw$, bare matrix
$Y=(vu)_0\otimes I+I\otimes(wl)_0$, string matrix $I\otimes(f+be)$
and crossing $X_0:A\otimes C\to U$ with return $-X_0^\dagger$.
The full scalar covectors are $s/2,r/2$. Let
$k_A(x)=\det X_0(x,-)$ and $k_C(x')=\det X_0(-,x')$.
On $k_A(v)k_C(w)\ne0$ identify both planes with $U$ by contraction
with $w,v$ respectively. The map $X_0$ then defines a product on
$U$ with unit $e_0=X_0(v,w)$. Choose $z$ by
$(e_0,z)=k_A(v)k_C(w)$ and by trace zero for multiplication by
$z$. This is a unique regular choice, since multiplication by the
unit has trace two. In the induced bases all determinant constraints
hold, and $X_0$ is multiplication in $\mathbb C[z]/(z^2-\Delta)$.
Here $v=w=1$, $u=(s,L_0)$, $l=(r,K_0)$. The second chart interchanges
$v,u_0$ and $w,l_0$ via the area forms, preserving $Y$ and negating
$s,r$. If $a=(s+r)/2$ and $h=(r-s)/2$, then for
$D_B=t^8-p_1t^6+p_2t^4-p_3t^2+\Pi^2$ one obtains
\[
 \begin{split}
 p_1&=2b+a^2+h^2,\qquad
 p_2=b^2+2b(a^2+h^2)+a^2h^2+2(L_0+K_0),\\
 \Pi&=bah+K_0-L_0 .
 \end{split}
\]
Indeed $X_0^\dagger X_0=N_0\otimes I+I\otimes N_0$ for multiplication
$N_0$ by $z$. Eliminate the string with $Q(t)=t^2-b$ to get
$\det(t-Y)\det(QI+X_0(t-Y)^{-1}X_0^\dagger)$. At zero its square
root has the sign of the bare oriented product times $-b$ when
the crossing vanishes. The normalized degrees of $s,r,b,L_0,K_0,
\Delta$ are $2,2,4,8,8,12$, from rescaling the three bases.
At $s=r=b=L_0=K_0=0$ this determinant is $t^8-4\Delta t^2$.
Thus $p_3$ has linear coefficient four in $\Delta$, with the
other terms already known. Both normalizations are polynomial
over the whole oriented quotient.

For $p=v\otimes w$ the first nonzero moment is at six, and equals
$2k_A(v)k_C(w)$. Two full string excursions are needed, after
which the pairing is $(p,(X_0^\dagger X_0)^2p)$. This calculation
also works for either area-dual input. Hence the seven powers of
$p$ and those of $(u_0\otimes l_0)/(k_A(u_0)k_C(l_0))$ give the
two oriented frames by Lemma~\ref{lem:linear-oriented-frame}.
Their separate scalar factors, before restoring the spatial frame,
are $(k_A(v),k_C(w))$ and $(1/k_A(u_0),1/k_C(l_0))$.
The pencils for which $k_A$ or $k_C$ vanishes identically share
an image line or a kernel line, since two independent rank-one matrices
with both factors independent have invertible sum. These loci lie
in a two-by-four flattening of rank at most one, of codimension
three. Else failure in $v,w$ and failure in $u_0,l_0$ are independent.

To compare the frames take the four even spin factors at a vector
slot $t=\pm x_i$. Their product $R_A(t)$ satisfies
\[
 16R_A(t)=(s+t)^4-2S_1(s+t)^2+S_1^2-4S_2+8(s+t)\Pi/t ,
 \quad S_1=p_1-t^2,\quad S_2=p_2-p_1t^2+t^4 .
\]
For $R_C(t)$ use $r$ and the opposite Pfaffian sign. In the
normalized product basis let $p=e_{11}$, and put
\[
 C_A(t)=L_0+\frac{s[(t+h)(t-a)(t^2-b)+K_0-L_0]}{2t}.
\]
Eliminating the two string levels gives
$Q(B)(B-a)p=-e_{12}-e_{21}$ and
$(B+h)e_{12}-(B-h)e_{21}=(K_0-L_0)p$.
Thus $u_0\otimes w=C_A(B)p$. Substitution of $p_1,p_2,\Pi$
gives $R_A(t)=-C_A(-t)$. On a simple eigenline the ratio of
the scalar resolvent residues is $C_A(t)C_A(-t)=k_A(u_0)$ in this
basis. Restoring the determinants yields
\[
 R_A(B)(u_0\otimes w)=-k_A(u_0)(v\otimes w),\qquad
 R_A(t)R_A(-t)=k_A(v)k_A(u_0).
\]
Exchanging $A,C$ reverses the orientation of the bare four-space,
hence the sign of $\Pi$, and gives the analogous identities for
$R_C$. Exchanging the first cotangent pair alone preserves $B,r$.
Applying the two identities successively proves that the projected
frame ratio is $R_A(\kappa)R_C(\kappa)$ with its two separate
spin-weight products on $h_A,h_C$. Lifting the affine sections
as before gives the genuine Euler in $P$. Diagram transport
carries the two ordered scalar labels to either other triality pair.

\subsection{The minuscule module in type \texorpdfstring{$E_6$}{E6}}

Take the representation of highest weight $\omega_6$ with independent
scalar $c$, using the numbering $1,3,4,5,6$ along the chain and
$2$ adjacent to $4$. The effective dual has cocharacters
$(m,l)$ with $m-l\omega_6\in Q(E_6)$, and character $h$ of exponent
$l$. The coordinate volume is $c^{-27}$. The three prime weights
are $\omega_1-\varepsilon,\omega_6-2\varepsilon,-3\varepsilon$.
The preserving nodes give a $D_4$ Levi with principal Arthur. On the
little torus use the three coordinate cocharacters
\[
 \lambda_1=(\omega_6,1),\quad
 \lambda_2=(\omega_1-\omega_6,1),\quad
 \lambda_3=(-\omega_1,1).
\]
The prime weights are respectively $-\lambda_3$,
$-\lambda_2-\lambda_3$, $-\lambda_1-\lambda_2-\lambda_3$
in this basis. Their scalar-free wall reflections interchange adjacent
coordinates. The walls are sums of two orthogonal roots and the
ambient system is simply laced, so neither contributes a color
module. The cubic stable order is the negative of the first diagonal
character, giving $T^*U$ on the little three-space $U$.

\emph{The principal charts.}
Grade the ambient roots by their coefficients at $1,6$. Each of
the six nonzero grades is an eight-dimensional triality module of
$D_4$. Indeed the roots $\alpha_1,\alpha_6,
\alpha_1+\alpha_3+\alpha_4+\alpha_5+\alpha_6$ restrict to the
negatives of its three outer fundamental weights. Their eight-element
orbits and the negatives exhaust the $48$ roots outside $D_4$.
Each eight restricts to $V_6\oplus V_0$ under Arthur, where $V_j$
is the irreducible module of highest weight $j$. Indeed the principal
diagonal in the vector is $(6,4,2,0)$ and triality preserves it.
The zero grade has a two-dimensional center and
$\bigwedge^2(V_6\oplus V_0)=V_{10}\oplus2V_6\oplus V_2$.
The six invariant lines outside this grade have the six weights
of $\mathfrak{sl}(U)$ off its Cartan. Together with the above
cocharacters this identifies the little group as $\mathrm{GL}(U)$,
with $h|_D=\det$. The full decomposition is
\[
 \mathfrak e_6=\mathfrak{sl}(U)\otimes(V_0\oplus V_6)
                          \oplus V_2\oplus V_{10}.
\]
A little coroot has squared length four, so the restriction of the
ambient pairing is twice the trace. For highest vectors $w_j\in V_j$
the body and scalar moment are consequently
\[
 B=f_H+(vu)_0/2+Z\otimes w_6+bw_2+dw_{10},\qquad y=uv/3 ,
\]
where $f_H$ lowers the Levi principal and $Z\in\mathfrak{sl}(U)$.

Use the column basis $A_v=[v,Zv,Z^2v]$ or the inverse of the
stacked row matrix $C_u=[u;uZ;uZ^2]$. In the first normalization
$Z$ is a cubic companion, $v=e_1$ and $u=(uv,uZv,uZ^2v)$.
The two characteristic coefficients of $Z$ and $b,d$ complete
seven freely varying coordinates. Their degrees, in the order of
these three contractions, the two coefficients and $b,d$, are
$2,10,18,16,24,4,12$. The transposed data give the other section.
If $Z$ is noncyclic it differs from a rank-at-most-one matrix by
a scalar because it has an eigenspace of dimension at least two. This
locus has dimension at most five in $\mathfrak{sl}_3$. Else the
two noncyclicity conditions are proper and independent in $v,u$.

Let $h_H$ be the Levi principal diagonal and put
$h_*=h_H+\operatorname{diag}(8,0,-8)$ in the first basis.
All root values are even. Its zero multiplicity in the displayed
branching is six, and the $-2$ space consists of the four negative
Levi simple lines and $E_{21},E_{32}$ in the top of $V_6$.
Thus $h_*$ is regular and these are the six negative simple lines
in its chamber. The constant part of the normalized $B$ is
$f_*=f_H+(E_{21}+E_{32})\otimes w_6$, nonzero on each such line.
All variable entries have nonnegative height. On the other chart
use $h_H-\operatorname{diag}(8,0,-8)$ and the transposed companion.
In either chamber an element of $f_*+\mathfrak b_*$ has a unique
positive unipotent conjugator to the principal slice. At each
nonnegative height the summand $[f_*,-]$ from the next height
splits off the highest vectors, and conjugation by its exponential
removes it without changing the lower heights. This gives polynomial
conjugators on the whole seven-variable base. Conjugate the two
constant pins to one by derived-group elements.

The principal heights $2,8,10,14,16,22$ follow from the positive even
weight multiplicities at $2$ through $22$, which are
$6,5,5,5,4,3,3,2,1,1,1$. Adding two to the six heights and the
central coordinate of degree two gives precisely the seven source
degrees. The map of normalized bodies to the spatial adjoint quotient
is dominant. On either open the spatial action is free, so the
moment differential, dual to the infinitesimal action, is surjective.
In increasing degree, a homogeneous map between these two polynomial
bases is linear on each block modulo earlier coordinates. Dominance
forces each such block to be invertible. Hence these are full
principal charts over all values. Their frames are $g\,i_D(A_v)$
and $g\,i_D(C_u^{-1})$ times the respective polynomial conjugators,
where $i_D$ is the indicated integral little embedding.

\emph{The weight and its order on each divisor.}
In the first normalized chart let $\delta=\det C_u$. Intrinsically
this is $\det C_u\det A_v$, of degree $54$. For the subdiagonal nilpotent $Z$ it vanishes at $u=0$ and is
nonzero at $u=e_3^t$.
If $\delta=0$, the $Z$-invariant kernel of $C_u$ contains an
eigenline $k\subset\ker u$. Take the cocharacter $\nu$ scaling
that line and fixing a complement, a little conjugate of $\lambda_1$.
Both $vu$ and $Z$ preserve $k$, so $B$ is in the nonnegative
parabolic of $\nu$. Its joint moment evaluated on $d\nu$ is
$u(\operatorname{pr}_k v)=0$, including the scalar coordinate.
The pairing with $d\nu$ factors through the Levi, where $d\nu$
is central. Taking a torus representative for its Levi adjoint
invariants therefore shows that the spatial invariant belongs to
the image of a physical hyperplane $y+\omega(\xi)=0$,
$\omega\in W(E_6)\omega_6$. These $27$ distinct forms make one
orbit. Their product is irreducible in the Weyl-invariant ring,
since any invariant factor would correspond to a union of orbits.
It too has degree $54$. Thus $\delta$ is precisely their product
up to a nonzero constant, with a simple zero on each ordered
hyperplane.

At the generic point of such a hyperplane the spatial element is
regular semisimple, and the Smith factors of $C_u$ over its discrete
valuation ring are $1,1,\pi$ up to units. The frame formula shows
that the integral double-coset position of the transition is that
of $\lambda_1(\pi)$, since the normalized conjugators extend there.
Over the strictly local unramified extension the ordered Cartan
diagonalization is a split torus torsor and hence trivial. In
any highest weight representation, integral frame changes preserve
elementary divisors. The largest elementary valuation pairs the
highest weight with the dominant representative of the torus
valuation. These pairings determine its Weyl orbit, which is
therefore that of $\lambda_1$. The hyperplane stabilizer $W(D_5)$
fixes just the line $\mathbb Q\omega$ on the derived Cartan.
The valuation has central exponent one and derived part of the
same length as $\omega$. The negative sign is excluded because
the Weyl group fixes weight classes modulo roots and $[\omega_6]$
has order three. Hence the valuation on this hyperplane is the
physical cocharacter $(\omega,1)$.

Away from $\delta=0$ the transition and its inverse are regular.
At an ordered root discriminant every weight evaluation on the
torus-valued transition is integral, being an eigenvalue of the
regular matrix in a faithful representation. Applying the same argument to the inverse
gives a unit. Thus the quotient of the transition by the integral Euler
has zero valuation everywhere on the ordered affine Cartan. Its
character values are constant units. The constant is Weyl fixed
and central, since the lattice with $l=0$ is the coroot lattice
and each simple coroot is primitive. Absorbing it into one chart
gives the required Euler. Diagram opposition transports the result
to the dual $27$.

\subsection{Passage to all spherical modules}

\begin{theorem}\label{thm:linear}
Let $W$ be a spherical module for a connected complex reductive group
$G$ with connected open Borel stabilizer. Its ordinary vacuum for the
coordinate eigenvolume of inverse-right character $(\det W)^{-1}$
admits a marking on $\check G$. This holds for the effective reference
with independent dilation of the irreducible summands and for every
occurring integral central form.
\end{theorem}

In particular the marking retains the Hamiltonians for the dilations
of the summands, including any relations among them in $G$.

\begin{proof}
We check the connectedness exclusions in the module list and then
assemble the markings. By Theorem~\ref{thm:primitive-list}, for a
primitive module the list is \cite[Thm.~4.1 and Table~1]{kvs}, since here the ambient and stabilizer Lie algebras are equal. For a
spherical action the eigenlattice is the character group of the
quotient of the Borel torus by the image of the open stabilizer.
Its saturation is equivalent to connectedness of that stabilizer,
because the remaining kernel is a subgroup of a unipotent group in
characteristic zero and is therefore connected. For the odd orthogonal vector
the effective derived group has trivial center and the linear
and quadratic weights are $x_1-\varepsilon,-2\varepsilon$.
They leave $\varepsilon$ outside the lattice but contain its double.
This also excludes the five of $\mathrm{Sp}_4$, whose derived image
is $\mathrm{SO}_5$, and the seven of $G_2$, with its highest short
weight in place of $x_1$. For $\operatorname{Sym}^2\mathbb C^n$,
$n\ge2$, the effective group is $\mathrm{GL}_n/\mu_2$.
Symmetric elimination puts a general form in the diagonal open
orbit, whose triangular fixer consists of all independent diagonal
signs modulo the common sign. Its order is $2^{n-1}$.
A smaller scalar form with connected open fixer cannot acquire a
disconnected open fixer on adjoining the independent scalars. Indeed
the two Borels have the same open orbit and the enlarged stabilizer
is an extension by the connected scalar quotient, as in
Proposition~\ref{prop:integral-references}.

For a point, Theorem~\ref{thm:homogeneous} gives the principal
marking. For a scalar line the two torus charts have coordinates
$z,u^{\pm1}$ and $z,v^{\pm1}$ with $uv=z$. Their intersection
ring is $\mathbb C[u,v]$, with the actual scalar moment $uv$,
which is the cotangent pair for the coordinate prime.
For the remaining entries the arrow and alternating-matrix
calculations give the linear families, including their square
endpoints. Lemma~\ref{lem:linear-two-columns} and the symplectic
calculations give the one-, two- and three-column cases and the
linked legs. The homogeneous four-space calculation supplies the
other rectangular widths. The oriented frame, spinor and minuscule
calculations cover the remaining orthogonal and exceptional entries.
All the independent dilation weights have a common positive scalar.
The geometric identifications give the prescribed induction with
each framed Lie coordinate, and Lemma~\ref{lem:linear-charts} identifies
the unit, product and compensated grading in the chart calculations.

On a product the finite lattice intersections, their traces and
diagonal restrictions are external products. The slice, coefficient,
Arthur and volume split in the same way. A trivially acting factor
has the point marking. Proposition~\ref{prop:integral-references}
recovers every occurring group from the independently scaled pieces
by the integral central operations. Lemma~\ref{lem:linear-central}
carries the marking through those operations, with the pullback
of $(\det W)^{-1}$ at each stage. This gives the marking of
Definition~\ref{def:marking} on the original dual.
\end{proof}

\section{The mixed primitive triples}\label{sec:07-mixed}

We use the integral references of Proposition~\ref{prop:integral-references}
and the marking of Definition~\ref{def:marking}. A proper inclusion of
derived groups can occur even when the fiber is a defining representation.
Its open orbit determines the Arthur homomorphism, whereas its affine
completion can contribute a further summand to \(S_X\). We compute the
mixed references and reduce the remaining comparisons to two operations
on a plane.

\subsection{The sixteen mixed triples by group and fiber}

In the following two displays the groups stand for their derived groups.
At every entry we take the maximal centralizer torus, an independent
scalar for each irreducible summand, and the quotient by the kernel in
Proposition~\ref{prop:integral-references}. We use \(A_j=\SL_j\) and
\(C_a=\mathrm{Sp}_{2a}\) in the displays, with \(A_1=C_0=1\).
A defining space has the dimension indicated by its group.
At a gauge plane \(B\) the following notation specifies the exterior
factor and its contribution to the fiber.
\[
\begin{array}{c|c|c}
 &\text{exterior group}&\text{new fiber}\\ \hline
 g&\SL(B)\text{ with the diagonal gauge plane}&0\\
 v&1&B\\
 \ell_j&\SL_j&\operatorname{Hom}(B,\mathbb C^j),\quad j\ge2\\
 s_r&\mathrm{Sp}_{2r}&\operatorname{Hom}(B,\mathbb C^{2r}),\quad r\ge2\\
 f_b&\mathrm{Sp}(\mathbb C^{2b}\perp B)
       &0,\quad \mathrm{Sp}_{2b}\text{ an additional gauge factor}
\end{array}
\]
Here \(f_0=g\), a symplectic tensor of dimension two is \(\ell_2\), and
we put \(L\in\{v,\ell_j,s_r\}\). A dual defining space amounts to
transporting the corresponding group action, scalar and volume.
In Tables~2 and~3 of Knop--Van Steirteghem the circles mark identity
factors where a substitution is allowed. We number the diagrams of
their Table~2 across each band and then down the page
\cite[Thm.~4.1, Tables~2--3, \S\S7--9]{kvs}.

\begin{center}
\small
\begin{tabular}{r@{\quad}p{.41\linewidth}@{\quad}p{.41\linewidth}}
\hline
 & Gauge inclusion or interior block & Fiber and exterior factors\\
\hline
1 & \(A_u\times A_v\subset A_{u+v}\), \(u\ge2,\ v\ge3\) & vector on the \(v\)-block\\
2 & \(A_p\times\SL(B)\subset A_{p+2}\), \(p\ge1\)
  & one \(L\) on \(B\)\\
3 & \(A_m\subset A_{m+1}\), \(m\ge3\)
  & \(\operatorname{Hom}(\mathbb C^n,\mathbb C^m)\), exterior \(A_n\),
     \(n\ge1\)\\
4 & \(A_n\subset A_{n+1}\), \(n\ge4\) & exterior square\\
5 & \(A_n\subset A_n\times A_n\) diagonally, \(n\ge2\) & vector\\
6 & \(C_n\subset A_{2n}\), \(n\ge2\) & vector\\
7 & \(A_n\subset\mathrm{SO}_{2n}\), \(n\ge4\) & vector on a maximal isotropic\\
8 & \(\mathrm{Spin}_n\subset\mathrm{Spin}_{n+1}\), \(n=7,8,10\)
  & spin eight, half-spin eight, half-spin sixteen, respectively\\
9 & \(\mathrm{Spin}_8\subset\mathrm{Spin}_{10}\)
  & half-spin eight, oriented perpendicular plane\\
10 & \(A_3\subset G_2\) on the long roots & vector or dual\\
11 & \(C_a\times C_b\subset C_{a+b}\), \(a,b\ge1\) & vector on \(C_a\)\\
12 & \(C_a\times\SL(B)\subset C_{a+1}\), \(a\ge2\)
   & vector on \(C_a\) and \(f_b\) on \(B\), \(b\ge0\)\\
13 & one common gauge plane \(B\)
   & \(f_b,f_c,L\) on \(B\), \(b,c\ge0\)\\
14 & \(\SL(B_1)\times\SL(B_2)\subset C_2\)
   & \(f_b\) on \(B_1\), \(L\) on \(B_2\), \(b\ge0\)\\
15 & \(C_a\times\SL(B)\subset C_{a+1}\), \(a\ge2\)
   & vector on \(C_a\) and \(L\) on \(B\)\\
16 & \(\SL(B_1)\times\SL(B_2)\subset C_2\)
   & an independent \(L\) on each plane\\
\hline
\end{tabular}
\end{center}

The calculation in the first row also applies at the vector end of row~2.
The two inference rules in Table~3 have the following content
\cite[Lemmas~7.1--7.2]{kvs}.
\begin{center}
\small
\begin{tabular}{p{.31\linewidth}p{.58\linewidth}}
\hline
Identity factor & Replacement, including its action on the old fiber\\
\hline
\(\SL(B)\), acting nontrivially &
\(\mathrm{Sp}(U)\times\SL(B)\subset\mathrm{Sp}(U\perp B)\).
The new \(\mathrm{Sp}(U)\) acts trivially, \(\dim U=2s\ge2\).\\
\(\mathrm{Sp}_4=\mathrm{Spin}_5\), with defining fours and trivials &
\(\mathrm{Spin}_6\subset\mathrm{Spin}_7\).
Each defining four extends as either half-spin of
\(\mathrm{Spin}_6=\SL_4\).\\
\hline
\end{tabular}
\end{center}
The second rule changes the group acting on an existing four. Attaching
\(\operatorname{Hom}(B,\mathbb C^{2r})\) to a free frame introduces a new
summand. Both operations occur in the proof.

Two table calculations specify the polarized data used below.

\begin{proposition}[Polarized entries of Tang--Wan--Zhang
 {\cite[Remark~5.1 and Tables~15--16]{tang2026}}]
\label{prop:input-mixed-polarized-entries}
Write the quadruples in the order $(G,H,\iota,\rho_H)$ and read
from the left column $\Delta$ to the proposed dual column
$\widehat\Delta$. Write $T(U)=U\oplus U^\vee$, with $U$ the
chosen polarization. A partition describes the Arthur action on the
defining representation, exponents give multiplicities, and $1$ in
the Arthur slot denotes the trivial homomorphism. The following
entries have forward evidence code $P$ (the polarized algorithm).
Their group symbols specify root types up to central isogeny and
additional $\mathrm{GL}_1$ factors, with the outer automorphism
allowed in type $D$.
\begin{enumerate}
\item Table~15, no.~11, has codes $(P,W)$ and entries
\[
 (\mathrm{SO}_{11},\mathrm{SO}_{10},1,T(\mathrm{HSpin}_{10}))
 \quad\longmapsto\quad
 (\mathrm{Sp}_{10},\mathrm{Sp}_2\times\mathrm{Sp}_4,
       (3^2 1^4),T(\mathrm{std}_{\mathrm{Sp}_4})).
\]
Here the input polarization is one half-spin sixteen on the spin
cover. The displayed symbol leaves its chirality open. The output
polarization is the defining four of the second factor.
\item Table~16, no.~7, has codes $(P,P)$ and entries
\[
 (\mathrm{Sp}_{4n},\mathrm{Sp}_{2n}\times\mathrm{Sp}_{2n},
     1,T(\mathrm{std}))
 \quad\longmapsto\quad
 (\mathrm{SO}_{4n+1},\mathrm{GL}_{2n},1,0).
\]
Here $\mathrm{std}$ is the defining module on one of the two
interchangeable blocks. The printed table retains this unsubscripted symbol.
\item Table~16, nos.~9 and~10, both have $n>2m$ and codes $(P,W)$.
With $H=\mathrm{Sp}_{2m}\times\mathrm{Sp}_{2n-2m}$ their entries are
\begin{align*}
 (\mathrm{Sp}_{2n},H,1,T(\mathrm{std}_{\mathrm{Sp}_{2m}}))
 &\longmapsto
 (\mathrm{SO}_{2n+1},\mathrm{GL}_{2m},
                  (2n-4m+1,1^{4m}),0),\\
 (\mathrm{Sp}_{2n},H,1,T(\mathrm{std}_{2n-2m}))
 &\longmapsto
 (\mathrm{SO}_{2n+1},\mathrm{GL}_{2m+1},
                  (2n-4m-1,1^{4m+2}),0).
\end{align*}
The polarization is the defining module on the smaller block in
no.~9 and on the larger block in no.~10.
\end{enumerate}
Both tables are headed by root types of rank greater than two.
The reverse evidence code $W$ invokes the authors' Conjecture~2.3.
\end{proposition}

\begin{proposition}[Two projective lines of vectors in symplectic blocks
 {\cite[Prop.~5.2, \S10, entry B.7.6, and App.~B.7.6]{pezzini2023}}]
\label{prop:input-mixed-two-line-weights}
Let $G=\mathrm{Sp}_{2+2q}$, $H=\mathrm{Sp}_2\times\mathrm{Sp}_{2q}$
and let $P\subset H$ contain $B_H^-$ with omitted roots
$\{\beta_1,\beta'_1\}$. It stabilizes a line in each defining module.
Use the left highest weight for $B_G$ and the right $P$-character,
so a color equation satisfies $f(b^{-1}gp)=\omega(b)f(g)\chi(p)$.
Let $\varpi_1$ denote the fundamental weight of the plane factor
and $\varpi'_1$ the first fundamental weight of the $2q$-block.
For $q>1$ the free generators $(\omega,\chi)$ of the extended weight
monoid are, in the printed order,
\[
 (\omega_1,-\varpi_1),\quad
 (\omega_1,-\varpi'_1),\quad
 (\omega_2,0),\quad
 (\omega_2,-\varpi'_1-\varpi_1),\quad
 (\omega_3,-\varpi'_1).
\]
Their colors are respectively $D_1^+,D_1^-,D_2^+,D_2^-,D_3$.
At $q=1$ the list consists of its first four entries.
\end{proposition}

The test for a trivial Arthur homomorphism uses decay along the
image of each gauge cocharacter in the adjoint group.

\begin{proposition}[Spherical coefficient bound
{\cite[Prop.~3.8 and the estimate after (3.5)]{benoist-kobayashi-iv}}]
\label{prop:input-mixed-tempered-coefficient}
Let $L$ be a connected real algebraic semisimple Lie group with Lie
algebra $\mathfrak l$, let $K$ be a maximal compact subgroup, and let
$\pi$ be a tempered unitary representation of $L$. For every
$K$-fixed vector $v$ and every $g\in L$, its matrix coefficient
satisfies $|\langle\pi(g)v,v\rangle|\leq \|v\|^2\Xi_L(g)$,
where $\Xi_L$ is the normalized Harish-Chandra spherical function.
Let $Y$ belong to a real split Cartan subspace compatible with $K$.
Write $\rho_{\mathfrak l}(Y)$ for half the sum of the absolute values
of the eigenvalues of $\operatorname{ad}Y$ on $\mathfrak l$, counted
with real multiplicities. There are constants $C_Y>0$ and $m\geq0$
such that for all $t\geq0$,
\[
 \Xi_L(\exp(tY))\leq C_Y(1+t)^m
                  \exp\!\bigl(-t\rho_{\mathfrak l}(Y)/2\bigr).
\]
\end{proposition}

\begin{proposition}\label{prop:mixed-reduction}
Consider the integral primitive references of Proposition~\ref{prop:integral-references}
that occur for the ordinary eigenvolume problem. Suppose the following
two operations on occurring references preserve markings.
\begin{enumerate}[label=(\roman*)]
\item At a nontrivial identity $\SL_2$ plane with surjective projective
stabilizer, enlarge the plane to a symplectic block, inflate the old
fiber and extend each old central sign to the whole block. In the
four-dimensional block assume the following description of the
independently prescribed open datum on the integral groups. The
physical projection from the active four-space block to the old dual
$\mathrm{GL}_2$ has determinant equal to the spin multiplier. The
new adapted subgroup is the inverse image of the old subgroup under
this projection together with the spectator identity. Its entire
coefficient is the pullback of the old coefficient. The added Arthur
action is trivial, and for the two-ended group period the incoming
map is the physical projection followed by based opposition.
\item Replace a free $\mathrm{GL}_2$ frame by its two-column tensor with
a symplectic defining space of dimension $2r$, retaining the old fiber,
its scalars and its Arthur action. It suffices to assume the forward
implication on the honest product presentations with extending plane
determinant for $r\geq3$.
\end{enumerate}
Then the vacua of all such primitive references admit markings.
\end{proposition}

The second assumption is needed only on a linear block with one
plane, a symplectic block with one marked vector and one plane, and
the symplectic four with two distinct planes. In the last case the
second attachment must allow the first tensor to remain present.

\subsection{Two ways to compare the vacuum}

We record the comparison on a Cartan used below. Write
\(\Lambda=X_*(T_H)\), \(\mathfrak t=\Lambda\otimes\mathbb C\),
\(\Gamma=W_H\), and \(T_\Lambda=\operatorname{Spec}\mathbb C[\Lambda]\).
Use the map \(\mathfrak t/\Gamma\to\pLie^*//P\) of the inclusion \(H\subset G\).
The \emph{pinned slice} of a Hamiltonian \(P\)-space is its inverse
image of the principal Kostant section. The ordered Cartan is
\(\mathfrak t\) itself. At a root \(\alpha\) we also use the partial
quotient \(\mathfrak t/\langle s_\alpha\rangle\).

\begin{lemma}\label{lem:mixed-cartan}
Let \(X=G\times^H W\) be an ordinary spherical bundle over \(\mathbb C\)
with connected reductive groups, connected open Borel stabilizer and
a genuine inverse-right eigenvolume. Suppose its independent induction
\(M_X\) is smooth affine, has coisotropic general orbit with connected
stabilizer, and its nonregular spatial moment locus has codimension at
least two. Suppose \(X^*(G)\to X^*(H)\) is rationally surjective and
\(M_X//P\) is identified with \(\mathfrak t/\Gamma\)
over \(\pLie^*//P\), with degree two on \(\mathfrak t\). Assume the
pinned-slice projection is smooth and surjective over the complement
of the root and nonzero matter hyperplanes. Assume the following conditions at their
geometric generic points.
\begin{enumerate}[label=(\roman*)]
\item At a nonroot matter hyperplane the perpendicular weights of \(W\)
consist of one primitive weight, and the ordered fiber is reducible.
\item At each root the rank-one quotient of the corresponding Levi by
its connected center is \(\mathrm{PGL}_2\), the half-coroot does not belong
to \(\Lambda\), there is no perpendicular matter, and the fiber on the
partial quotient is reduced and irreducible.
\end{enumerate}
Then the vacuum of \(X\) admits a marking.
\end{lemma}

These are the rank-one forms which occur in the two-block vector
calculation and the four spin calculations. The choice of the map on
invariant quotients in this lemma is common to all the divisors.

\begin{proof}
We identify the regular spatial frames, choose one torus coordinate
system for the codimension-one extensions, and extend their rings.

\emph{The regular frames.}
Write \(\kappa\) for the Kostant section and \(J_P\) for its centralizer.
A modification of two arcs of \(G\times^H W\), after framing the first
\(H\)-reduction, is an \(H\)-modification together with a vector in
\(W(\cO)\cap hW(\cO)\). Changing the first frame induces this
correspondence from \(L^+H\) to \(L^+G\). At jet order \(n\) the change
contributes \(2n(\dim G-\dim H)\) to the dualizing shift, which cancels
the difference of the two source-arc dimensions. Forgetting the middle
arc gives the same convolution after induction.
Let \(C_{H,W}\) be the gauge Coulomb branch and \(R_G\) the regular
Satake sheaf. On an Iwahori cell the bounded triples over a modification
of charge \(\nu\) form, in a frame, the vector bundle with fiber
\((W(\cO)\cap t^\nu W(\cO))/t^nW(\cO)\) for \(n\) sufficiently large.
Its oriented costalk is a Tate line with its dimension shift.
The cell costalks of the resulting branch sheaf are therefore pure.
Each finite summand of \(R_G\) is a Satake intersection complex,
pointwise pure for both stalks and costalks
\cite[Prop.~3.1.3, Cor.~4.3.7 and \S6.4]{ginzburg-purity}.
Graph adjunction identifies the mixed cohomology with the tensors
on which cup product by each ambient class agrees with cup product
by its restriction on the branch factor
\cite[Lemma~6.3.1 and (6.3.2)]{ginzburg-purity}.

Indeed take a Schubert union containing both finite supports after
embedding the smaller Grassmannian. Its equivariant cohomology
has a basis \(a_i\) perfectly dual to Borel--Moore classes \(b_i\).
Affine cell pavings of this union and its complement in a larger
union give free even modules and split injections on homology.
The centralizer coaction on a section \(v\) is \(\sum_i a_iv\otimes b_i\).
Pushforward of the smaller homology replaces \(a_i\) by its pullback
in this formula. Independence of the \(b_i\) after scalar extension
identifies the cup equations with equality of the two coactions.
The equality descends from the gauge Cartan by faithful flatness
over its Weyl quotient. Taking the union over bounds gives the
same equalizer for \(R_G\). On two composable arrows graph adjunction
applies the counit on both factors before composition. This commutes
with convolution pushforward and takes the identity modification
to its unit \cite[Lemma~5.2.6, Prop.~5.4.1 and Cor.~6.3.3]{ginzburg-purity}.
The regular-sheaf factor is the Whittaker \(J_P\)-torsor over regular
spatial covectors. Descent of the affine gauge branch along that
torsor gives the equalizer as the ring of the contracted product.
The remaining regular-sheaf moment on its frame is
\((g,c)\mapsto\operatorname{Ad}_g^*\kappa(c)\), by naturality for
the action of \(\momalg\) on the unit
\cite[(2.1.4)]{ginzburg-purity}, \cite[(5.7), Lemma~5.13]{bfn-ring}.

On the actual ordered root-and-matter complement abelianization
gives the torus \(T_\Lambda\) over the base
\cite[Cor.~5.21]{bfn-coulomb}. Consider the independent slice on
the ordered gauge-regular locus. It is smooth symplectic by
transversality of the Kostant section to the coadjoint orbits.
On the smaller open of ambient regular semisimple values the centralizer
is \(T_P\). This open is dense since the centralizer of a maximal
torus of a reductive spherical subgroup is an ambient maximal torus
\cite[\S2.3, Lemma]{brion-regular-torus}. The moment identity shows
that its action factors through the torus map \(q:T_P\to T_\Lambda\)
dual to \(T_H\subset T_G\). Indeed the contraction for \(n\in
\operatorname{Lie}T_P\) is the differential of the linear base
function defined by \(dq(n)\), and \(\ker q\) is connected.
Coisotropy gives a dense orbit in the geometric generic quotient
fiber, with invariant field the fraction field of the normalized
moment base \cite[\S3.5.2, Prop.~3.5.3]{bzsv}. The generic
\(T_\Lambda\)-stabilizer is finite by independence of the base
differentials and trivial by connectedness of the generic spatial
stabilizer. The relative dimension of the slice is \(\operatorname{rk}H\).

For \(n\in X_*(T_\Lambda)\) the Hamiltonian derivation \(X_n\)
of its linear base function is regular on the whole ordered
gauge-regular slice. Any regular function has finitely many
weight components on the smaller open. Choose \(n\) distinguishing
their weights. The projector onto \(\lambda\) is
\[
 \prod_{\lambda'\ne\lambda}
 \frac{X_n-\langle\lambda',n\rangle}{\langle\lambda-\lambda',n\rangle}.
\]
Thus all the components extend. Their products give an algebraic
\(T_\Lambda\)-action across ambient collisions. Its pullback
through \(J_P\to T_\Lambda\) agrees with the spatial centralizer
action by density and smoothness of \(J_P\).

The ordered slice meets the generic point of every divisor of the
gauge-regular base. Indeed the full affine quotient is surjective,
and over a general point of a divisor a dominating component has
codimension one. The nonregular spatial locus has codimension at
least two, so this component contains a regular covector. Conjugate
it to the Kostant section and pass to the étale ordering. A torus
invariant function is rational from the base by the generic orbit.
A pole at a base divisor would persist at the component just found.
Consequently the invariant algebra is the coordinate ring of the
ordered base. The weight-zero projection commutes with specialization,
so every geometric fiber is nonempty and has only constant invariants.
This proves surjectivity for the pinned slice itself in all the
applications below.

Where the slice projection is smooth, the independent differentials
give independent orbit vectors everywhere. All orbits of a geometric
fiber are open, hence closed, and its invariant functions separate
closed orbits. Thus there is a single orbit. A finite stabilizer
at a point acts trivially on its orbit tangent and on the quotient
tangent, which is the base tangent. Its tangent action is unipotent
of finite order, hence trivial. Averaging local parameters makes
them invariant, so it acts trivially on the completed local ring
and hence generically. Generic freeness excludes such a stabilizer.
The orbit map is therefore fiberwise bijective and étale, which
gives a \(T_\Lambda\)-torsor over the smooth complement.
Its coordinate ring on the base is a localization of a polynomial
ring. The line bundles for a character basis are trivial there,
which gives a section.

\emph{The matter and root extensions.}
Let \(z^\lambda\) be the torus characters in this section. At each
ordered vertical component their orders are a vector
\(m\in\Lambda^*\). In dual coordinates the symplectic form is
\(\sum_i d\log z_i\wedge db_i\) plus a form from the base, since both
forms have the same contractions with the torus. Their top powers
coincide. At a nonroot wall with equation \(t=0\) the order of this
volume along a component of multiplicity \(e\) is at least \(e-1\)
by expanding \(dt\) in a uniformizer. Hence \(e=1\).
Normalize \(z^\lambda\) by \(t^{-m(\lambda)}\) at one component.
The base form then has no pole there since the map is smooth at
the generic point. Taking residues at another component shows that
the difference of its order vector from \(m\) annihilates the
tangent hyperplane. Moreover the normalized torus coordinates on each
component have independent residues, by the same top-form calculation.
The height-one regularity test for a Laurent polynomial is therefore
termwise. For a primitive normal \(\chi\) it gives the ring
\[
 R[\ker\chi][x,y]/(xy-t^w),
 \qquad w=\max l-\min l,\quad m_{\rm component}=m+l\chi ,
\]
over the generic wall DVR \(R\). Smoothness of the symplectic slice gives
\(w\le1\), and reducibility gives \(w=1\). These are the two integral
monopole generators for a single weight \(\chi\)
\cite[Thm.~4.1 and (4.10)]{bfn-coulomb}.

At a root put \(\delta=t^2\). Reducedness implies that adjoining \(t\)
gives a ramified DVR at each generic point, with trivial residue action
of the reflection. Differences of order vectors are again normal to the
wall by the residue calculation and now fixed by reflection. They vanish.
For each wall subtract its common order, or the lower of its two
orders in the signed matter direction, by a product of powers of its
linear equation. This makes one normalization on the whole ordered
complement. A Weyl translate of the section differs by a torus-valued
unit of zero order on every wall, hence by a constant. At a simple root
the residue \(z_0\) satisfies \(z_0=c_\alpha s_\alpha(z_0)\) for this
constant \(c_\alpha\). Thus the required value of the coroot character
of a constant correcting the section is \(z_0^{\alpha^\vee}\), a complex
constant since it lies in a finite fiber of the root cocharacter.
The simple coroots are independent, and a character of their span
extends to \(\Lambda\) by extracting roots in \(\mathbb C^\times\).
This makes the section Weyl equivariant at every wall.

In the product of the central torus and the adjoint rank-one quotient,
write \(a=z^{\alpha^\vee/2}\). The invariant integral generators are
\((a+a^{-1})/2\) and \((a-a^{-1})/(2t)\). Their equation is
\(u^2-\delta v^2=1\). They are integral at every vertical generic
point since the lifted residue of \(a\) is \(1\) or \(-1\).
Descent uses the dual of the finite index inclusion of the Levi lattice
in the product lattice. The absent half-coroot has order two in this
quotient, so the two signs give one component after descent. The map
to this rank-one model is étale along the generic components by the
volume formula \(d\log a\wedge dt=dv\wedge d\delta/(2u)\).
Being birational and étale it identifies the vertical DVRs. This is
also the localized Coulomb-branch model
\cite[Lemmas~5.3, 5.25 and Thm.~5.26]{bfn-coulomb}.

\emph{Extension and grading.}
The invariant-moment factorization for a smooth affine coisotropic
induction is equidimensional, and smooth at the generic points over
divisors. For the latter assertion use the simply connected case of
\cite[Thm.~1.1, Props.~2.32, 5.7]{losev-fibers}. Indeed, pass to the
simply connected derived cover of \(P\), split off the cotangent torus
complementary to the image of \(D\) in the center, and cover that image
by \(D/\ker(D\to Z(P)^0)^0\) in the resulting product presentation.
The map on fundamental groups from the stabilizer now surjects onto
that of the acting group. The homogeneous base of the vector bundle
is simply connected. These finite étale changes leave the algebra
of invariant body functions unchanged. Equidimensionality, and
regularity at generic points of divisors, descend.
Thus every height-one test lies over the open or a generic divisor.
Intersecting the local rings identifies the normal affine slice rings
in the common Weyl-equivariant frame. Their \(J_P\)-actions agree on
the ordered torus and extend by density. Restoring the \(P\)-frame
identifies all entries of the spatial moment on the regular locus.
The codimension hypothesis extends its functions to \(M_X\).

In this normalization the dilations on the ordered torus lift square
dilation of the base. Each character of their translation ratio is
a unit on \(\Gm\) times the hyperplane complement, hence a scalar
times a monomial in the dilation variable and the wall equations.
At dilation one it equals one identically, so all wall exponents
vanish. Weyl invariance puts
this cocharacter in \(X^*(H)\). A positive multiple lifts to
\(X^*(G)\), so after a common power cover the difference of gradings
acts by an ambient central cocharacter. On the actual side
\(\lambda\mapsto-w_0\lambda\) and the corresponding opposition on
the gauge charges preserve the root lengths, the absolute matter
pairings, the Levi cohomology and the spherical weight polynomials
in the Cartan decomposition. Thus each ambient multiplicity and its
dual have the same finite least degree in the eigenvolume-normalized
grading. On the induction each graded piece of the polynomial body
is self-dual under \(D\) because the coefficient is symplectic, and each
multiplicity space of a self-dual Arthur string in the coadjoint
complement is self-dual. The frame contributes opposite weights in
each Arthur string. Hence the least degrees of dual types agree here
too. If the central cocharacter shifts one occupied type by \(k\), it
shifts its dual by \(-k\). Equality of the two least degrees gives
\(k=0\). This proves homogeneity. The paired parity is the action of
\((2\rho_G+\eta)(-1)\), as in Notation~\ref{not:hecke}.
\end{proof}

Two observations simplify the use of the lemma. On the ordered
gauge-regular Cartan the group acting on the pinned slice is a torus.
The Hamiltonian slice at a closed orbit with stabilizer of dimension
\(d\) has \(d\) pairs of opposite weights since the orbit is isotropic and
the remaining symplectic space has dimension \(2d\). Effectiveness and
connected generic stabilizer make the \(d\) weights a basis on the
stabilizer. The transverse moment coordinates are \(x_i y_i\).
Consequently the critical values there are unions of hyperplanes, and
the generic fiber over one such wall has two components. The equations
are linear through the origin by dilation. For the
applications below the full quotient and the codimension estimate
on the nonregular spatial locus supply the divisorial points used
in the invariant-ring argument of Lemma~\ref{lem:mixed-cartan}.
The weight-zero projection then supplies a point with regular spatial
moment in every pinned fiber off the walls. At a noncritical value
the fiber is the single free orbit proved there.
For a divisor with a toral spatial
centralizer this procedure preserves geometric component counts.
At a root the proof of Lemma~\ref{lem:mixed-cartan} places the slice
inside the norm-one model as soon as its generic fiber is reduced and
nonempty. The latter model has only one sign component when
\(\alpha^\vee/2\notin\Lambda\) and \(\alpha\) is primitive. Thus the
component count is then automatic.

We also use the following codimension test. The body in
Notation~\ref{not:slice} is a vector space after subtracting an
equivariant lift of the quadratic moment. If its quotient fiber over
the origin contains a regular moment, the nonregular locus has no
divisor. Indeed each of its divisors has a homogeneous semi-invariant
equation \(p\). A compact form of \(D\) and of the Arthur group gives
conjugation on the Lie algebra. Compose it with the Arthur Weyl
element so that it fixes the triple. On the coefficient use compact
symplectic conjugation. Together these carry the moment constraint
and the nonregular locus to themselves and send \(p\) to a polynomial
of opposite character. Their product is invariant and vanishes at the
origin, hence at the stated regular point. Neither factor vanishes
there. In particular every generic divisorial component meets the
moment-regular locus.

The test for a trivial Arthur homomorphism uses the stabilizer of
the open \(G\)-orbit, which can have a unipotent radical.
For a complex module \(V\), let \(\rho_V(Y)\) be half the sum of
the absolute real parts of the eigenvalues of \(Y\) on the
complexification of its underlying real module, with multiplicities.

\begin{lemma}\label{lem:mixed-adjoint-test}
Let \(G\) be a connected complex reductive group, \(S\subset G\)
an algebraic subgroup and \(R\) a maximal reductive subgroup of \(S\).
Put \(p:G\to\bar G=G/Z(G)\) and \(\bar S=p(S)\), and write
\(\mathfrak g,\mathfrak s,\mathfrak r\) for the Lie algebras of
\(G,S,R\). Then \(p(R)\) is a maximal reductive subgroup of \(\bar S\).
The inequality
\[
     \rho_{\mathfrak g}(Y)\le 2\rho_{\mathfrak g/\mathfrak s}(Y)
     \qquad (Y\in\mathfrak r)
\]
holds if and only if the corresponding inequality holds for
\(\bar G,\bar S,p(R)\). Each maximal unipotent subgroup
\(\bar U\subset\bar G\) lifts to a unique maximal unipotent subgroup
\(U\subset G\), and \(dp\) induces an isomorphism
\[
  \mathfrak s\cap\operatorname{Lie}U
       \xrightarrow{\sim}
  \operatorname{Lie}\bar S\cap\operatorname{Lie}\bar U .
\]
\end{lemma}

\begin{proof}
Write \(N=R_u(S^\circ)\). The Levi decomposition \(S=R N\)
projects to \(\bar S=p(R)p(N)\). The group \(p(N)\) is connected,
normal and unipotent, and \(p(R)\) is reductive. Their intersection
is a normal unipotent subgroup of \(p(R)\), hence finite and
therefore trivial in characteristic zero. Thus \(p(N)\) is the
unipotent radical and \(p(R)\) a Levi subgroup. The maps
\[
 \mathfrak g\longrightarrow\operatorname{Lie}\bar G,\qquad
 \mathfrak g/\mathfrak s\longrightarrow
              \operatorname{Lie}\bar G/\operatorname{Lie}\bar S
\]
are surjective with kernels \(\mathfrak z=\operatorname{Lie}Z(G)\)
and \(\mathfrak z/(\mathfrak z\cap\mathfrak s)\), respectively.
Both kernels have only trivial weights. Additivity of \(\rho\) on
exact sequences therefore identifies both sides of the inequality
at \(Y\) with their values at \(dp(Y)\). These images exhaust
\(\operatorname{Lie}p(R)\).

The inverse image of the Borel normalizing \(\bar U\) is a Borel
of \(G\). Its unipotent radical \(U\) maps isomorphically to
\(\bar U\) by the root subgroup coordinates. Every unipotent lift
lies in this Borel and maps trivially to its torus quotient, so
\(U\) is the unique maximal unipotent lift. In particular \(dp\) is injective on
\(\operatorname{Lie}U\). Given \(\bar u\in\operatorname{Lie}\bar S
\cap\operatorname{Lie}\bar U\), lift it to \(y\in\mathfrak s\).
Its nilpotent Jordan part \(y_{\mathrm n}\) lies in \(\mathfrak s\)
by algebraicity and projects to \(\bar u\) by functoriality of
Jordan decomposition. In
\(dp^{-1}(\operatorname{Lie}\bar U)=\mathfrak z\oplus\operatorname{Lie}U\),
the central component is semisimple and commutes with the nilpotent
component in \(\operatorname{Lie}U\). Thus \(y_{\mathrm n}\) belongs
to \(\operatorname{Lie}U\), proving surjectivity on the intersections.
\end{proof}

\emph{The trivial-Arthur calculation.}
For a gauge cocharacter \(\nu\), let
\[
 d_J(\nu)=\sum_{\alpha>0}|\alpha(\nu)|,\qquad
 e_X(\nu)=d_G(i\nu)-2d_H(\nu)+\sum_{\chi\in{\rm wt}(W)}|\chi(\nu)|,
 \qquad i:H\hookrightarrow G .
\]
Here \(d_J\) uses the roots of \(J\). The exponents in the Cartan
decomposition of \(A_X\) start with \(e_X(\nu)\). Indeed the normalized
intersection of the two vector lattices costs
\(\sum_\chi|\chi(\nu)|\), and the two flag dimensions give the
first two terms. The weight polynomial and the cohomology of the
centralizing Levi add only even degrees.

\emph{The open-orbit test.}
We show that \(e_X\ge0\) on all charges precisely when a maximal
unipotent acts freely at a general point of \(X\).
On the real cocharacter space of \(H\), each complex weight occurs
twice in the underlying real module. Thus
\[
  2e_X=2\bigl(\rho_{\mathfrak g/\mathfrak h}+\rho_W\bigr)
            -\rho_{\mathfrak g}.
\]
Indeed \(\rho_{\mathfrak g}=2d_G\) on the image of this space,
\(\rho_{\mathfrak h}=2d_H\), and \(\rho_W\) is the absolute weight
sum in \(e_X\), including the central characters of \(W\).
Homogeneity and continuity extend the inequality
from integral charges to the real cocharacter space. It tests every
\(Y\in\mathfrak h\), since the eigenvalue real parts are obtained
from the real split part of the semisimple Jordan component of \(Y\).

The open \(G\)-orbit meets the fiber \(W\) in an open \(H\)-orbit.
For \(w\) in that orbit, \(x=[1,w]\) has stabilizer \(S_x=H_w\), with
Lie algebra \(\mathfrak s_x\). The complement of \(Gx\) in \(X\)
has measure zero for smooth densities, so \(L^2(X)=L^2(G/S_x)\)
on half-densities.
The tangent map of \(Hw\) identifies \(\mathfrak h/\mathfrak s_x\)
with \(W\) as \(S_x\)-modules. On a maximal reductive part of
\(S_x\), the inequality \(e_X\ge0\) therefore gives
\(\rho_{\mathfrak g}\le 2\rho_{\mathfrak g/\mathfrak s_x}\).
Put \(p:G\to\bar G=G/Z(G)\). Lemma~\ref{lem:mixed-adjoint-test}
identifies this homogeneous test
with the one for \((\bar G,p(S_x))\). Apply
Proposition~\ref{prop:input-mixed-temperedness} to this complex
semisimple adjoint group with algebraic stabilizer \(p(S_x)\) and
zero module. Its inequality is equivalent both to temperedness of
\(L^2(\bar G/p(S_x))\) and to transversality to some
\(\operatorname{Lie}\bar U\)
\cite[Thms.~1.6, 3.4 and 5.1]{benoist-kobayashi-iv}.
By the lemma the intersections vanish downstairs and upstairs
simultaneously. A vanishing Lie stabilizer makes the group stabilizer
finite, and a unipotent matrix of finite order over \(\mathbb C\)
is the identity. For a fixed maximal
unipotent \(U\), choose \(g\) carrying a transverse maximal unipotent
to \(U\). Then \(U_{gx}=1\). Injectivity of the infinitesimal action
on the tangent space is open. Conversely, freeness at a general
point \(gx\) gives the transverse conjugate \(g^{-1}Ug\) at \(x\).
This is also equivalent to the existence of a solvable limit of
\(\mathfrak s_x\). Under a regular dominant cocharacter the limit
of a transverse conjugate at zero is its associated graded in the
opposite Borel, since it meets the positive weight subspace trivially.
A solvable limit lies in a Borel and is disjoint from the opposite
unipotent Lie algebra, a condition open in the Grassmannian.

For the converse suppose \(U\) acts freely at a general point.
The adjoint criterion above gives temperedness of the unitary
half-density representation \(\pi\) on \(L^2(\bar G/p(S_x))\).
Fix any charge \(\nu\) of \(H\) and put \(a_t=i(\nu(e^t))\) for
\(t\ge0\). Choose a maximal torus \(T\subset G\) containing
\(i\nu(\Gm)\) and a compact real form \(K\) containing the maximal
compact torus of \(T\). Its image \(\bar K=p(K)\) is a compact real
form of \(\bar G\), hence a maximal compact subgroup. Write
\(p(a_t)=\exp(tY_\nu)\). The generator \(Y_\nu\) lies in the real
split Cartan subspace of \(p(T)\) compatible with \(\bar K\).
Take a nonnegative \(K\)-invariant half-density \(v\) on \(X\),
compactly supported and positive near \([1,0]\).
The map \(G/S_x\to\bar G/p(S_x)\) has fiber \(Z(G)/(Z(G)\cap S_x)\).
The square root of the fiber integral of \(|v|^2\) is a
\(\bar K\)-fixed \(L^2\) half-density \(\bar v\). Fiberwise
Cauchy--Schwarz bounds \(\langle a_t v,v\rangle\) by
\(\langle\pi(p(a_t))\bar v,\bar v\rangle\).
Proposition~\ref{prop:input-mixed-tempered-coefficient} applies to
the connected real semisimple group underlying \(\bar G\) and gives
\begin{align*}
 |\langle\pi(p(a_t))\bar v,\bar v\rangle|
 &\le \|\bar v\|^2\Xi_{\bar G}(\exp(tY_\nu))\\
 &\le C_{Y_\nu}\|\bar v\|^2(1+t)^m
      \exp\!\bigl(-t\rho_{\operatorname{Lie}\bar G}(Y_\nu)/2\bigr).
\end{align*}
The kernel of \(dp\) is central, so
\(\rho_{\operatorname{Lie}\bar G}(Y_\nu)=\rho_{\mathfrak g}(\nu)\)
with the ambient weights restricted along \(i\nu\).
Near \([1,0]\) use the chart \((b,w')\mapsto[\exp b,w']\)
for a \(\nu\)-stable complement of \(\mathfrak h\) in \(\mathfrak g\).
On a small coordinate box the interval in a real weight direction
\(c\) meets its translate in relative length \(\min(1,e^{tc})\).
The half-density contributes \(e^{-tc/2}\), giving the factor
\(\exp(-t|c|/2)\) in the overlap.
Positivity of \(v\) there gives the lower bound
\[
   \langle a_t v,v\rangle\ \gg\
   \exp\!\bigl(-t(\rho_{\mathfrak g/\mathfrak h}+\rho_W)(\nu)\bigr).
\]
Taking logarithms, dividing by \(t\) and letting \(t\to\infty\)
gives \((\rho_{\mathfrak g/\mathfrak h}+\rho_W)(\nu)
\ge\rho_{\mathfrak g}(\nu)/2\). Thus \(e_X(\nu)\ge0\) for every
gauge charge, including those outside \(S_x\).
In the open parabolic chart the stabilizer in the maximal unipotent
is the positive unipotent of the preserving Levi. Consequently the
test says precisely that the preserving parabolic is the Borel,
or equivalently that the prescribed principal Arthur homomorphism
in the dual Levi is trivial \cite[\S4.2, (4.5), (4.7)--(4.8)]{bzsv}.

We recall how degree zero and degree one determine an algebra marking
in this case. Put \(\theta(\nu)=(i\nu)^{G,+}\), where the superscript
denotes the dominant representative. The leading term for an ambient
label \(\lambda\) counts the dominant integral lifts
\(\theta(\nu)=\lambda\) of defect zero or one in the respective degrees.

\emph{The two lowest branching multiplicities.}
We compare these counts with restriction to the independently
prescribed \(D\). First take invariant volume and pass to a central
cover with simply connected derived group. We explain the good places
for the quasi-affine open \(G\)-orbit \(O\subset X\). At an adapted
point \(x_0\) the open Borel isotropy is a connected torus
\(S\subset T\), since the open unipotent acts freely. The orbit has
coordinates \(T/S\) and the maximal unipotent. The quotient
\(T\to T/S\) is split on integral lattices. The invariant volume
also descends in these coordinates, since its modulus \(2\rho_G\)
is trivial on \(S\).

We will need connected isotropy on smaller Borel orbits as well.
At a point \(y\) in the open Borel orbit of any \(G\)-orbit, the
spherical local structure chart is the product of a parabolic
unipotent radical and an affine variety for a Levi \(L'\).
In the latter the orbit of \(y\) is closed and the slice
description is \(L'\times^{L'_y}S_y\).
The slice \(S_y\) is irreducible. Indeed it is normal by smooth
base change to the product with \(L'\), and its disjoint
components are permuted transitively by \(L'_y\) since the
chart is irreducible. The component through the fixed point \(y\)
is preserved. The open \(B_y\)-orbit in \(S_y\) is \(B_y/B_b\)
for \(b\) in the open Borel orbit of \(X\), by projection to the
Levi orbit of \(y\).
Irreducibility of the orbit and connectedness of \(B_b\) give
connectedness of \(B_y\). Inside each \(G\)-orbit, descend by Borel
orbit dimension. A smaller orbit \(By\) is raised by some minimal
parabolic \(Q\), since the minimal parabolics generate \(G\).
If \(Bb\) is open in \(Qy\), then \(Q_b/B_b\) is open in \(Q/B\).
Thus \(Q_b\), and hence its conjugate \(Q_y\), is connected by
induction. The dimension increase is one, so \(B_y\) has finite
index in \(Q_y\) and equals it. In particular the eigenlattice
on every maximal-rank Borel orbit is saturated in \(X^*(T)\),
since it annihilates the image of a connected stabilizer in \(T\).
A type-N rank-one quotient would have the doubled root in that
lattice and omit the root. This excludes type N throughout the
rank-one orbit diagram.

The groups, representations and graph characters used here have
number-field models. In split forms the simultaneous homomorphism
\(H\to G\times\mathrm{GL}(W)\) descends up to conjugacy from
\(\mathbb C\) to \(\overline{\mathbb Q}\) by reductivity of \(H\)
\cite[Thm.~6.3, Rem.~6.4]{brion-rigidity}. Its finitely many
coefficients descend to a number field. The graph characters and
the centralizers of cocharacters use integral root data. Enlarge
the field to define an adapted \(x_0\), representatives of the
finitely many Borel orbits, their rank-one quotients and the
individual colors. Over a localization of its integers spread
the split groups, the homogeneous orbit and its orbit maps.
Smoothness of these maps, geometric connectedness of their
stabilizers, and the finite orbit decompositions and their
incidences persist after shrinking. The rank-one pairs thus have
their split models, including both colors in type T. Discard also
the finitely many places ramified over their rational primes.
Each remaining completion is a finite unramified extension of
\(\mathbb Q_p\), and the open Borel orbit there has a single
rational orbit since \(S\) is split. The good global model gives the integral rank-one
axiom, the hyperspecial Cartan parametrization and the Iwahori
inclusion \(xI\subset xB(\mathfrak o)\) for Cartan representatives,
where \(\mathfrak o\) is the integer ring and \(I\) is the inverse
image of the residue Borel
\cite[\S1.7, Axioms~2.2.1, 2.4.1 and 2.4.2]{sakellaridis-spherical-functions}.
Their residue cardinalities are unbounded. We use these auxiliary
places to evaluate the complex branching multiplicities. The supporting
Levis in the classical groups and their Levi subgroups are
classical. The \(G_2\) vector is computed separately below.

At such a place write \(\varpi\) for a uniformizer, \(q\) for the
residue size and \(z=q^{-1/2}\). Let \(T_\lambda\)
be the inverse Satake transform of \(\mathrm{ch}(V_\lambda)\), and
test it on the characteristic half-density of the integral points.
Its matrix coefficient \(a_\lambda(z)\), with hyperspecial Haar
mass one, has the two counts above as constant and linear terms.
Indeed a Cartan coset contributes the intersection volume of the
vector lattices, its flag count and the inverse Satake weight
polynomial, whose constant coefficient is
\(\mathbf1_{\theta(\nu)=\lambda}\)
\cite[Thm.~1.9.1]{casselman-cely-hales}. All residual flag and
classifying-space factors have constant one and only even powers of \(z\).

For a lowest weight \(\tau\) of \(D\) let \(b_{\tau,\lambda}\) be
the integral of \(T_\lambda(g)\) on the set where \(x_0g\) lies in
the compact orbit of \(x_\tau\), times \(\delta_B^{-1/2}(x_\tau)\).
Here \(x_0\) is in the open Borel orbit and \(x_\tau\) is its
translate by a lift of the valuation \(\tau\). Connected Borel
isotropy makes the map to the orbit torus surjective on both
integral cocharacters and units. With \(\mathcal W=W_D\), put
\(\Delta=\prod_{\beta>0}(1-e^\beta)\) and
\(\mathcal J(f)=\sum_{w\in\mathcal W}w(f/\Delta)\). Evaluation of
the Hecke eigenfunction at \(x_0\) gives on the spectral torus
\[
 \mathrm{ch}(V_\lambda)|_{T_D}=\sum_\tau b_{\tau,\lambda}\Phi_{\tau,z},
 \qquad
 \Phi_{\tau,z}=\frac{\sum_w B_{w,z}\,w(e^\tau)}
                        {\sum_w B_{w,z}},\qquad
 B_{w,0}=\frac{\Delta}{w\Delta}.
\]
Here Proposition~\ref{prop:input-pointwise-weyl} gives the
individual spherical function on \(O\), divided by its value at
\(x_0\). As \(P(X)=B\), its Levi modulus \(\delta_{(X)}\) is one.
Its rank-one cocycle at \(z=0\) is \(-e^\beta\) for the
reflection with dual root \(\beta\), giving the displayed
Weyl denominator for all \(w\)
\cite[Thms.~4.2.2, 6.3.2 and (6.1)--(6.5)]{sakellaridis-spherical-functions}.

The support in \(\tau\) is uniformly finite for fixed \(\lambda\).
Indeed choose regular Borel eigenfunctions spanning the rational
eigenlattice (clear an eigenfunction denominator in its Borel-stable
ideal). In their finite-dimensional translation modules both \(g\)
and \(g^{-1}\) have norm at most \(q^M\) on the fixed Hecke bound.
To bound evaluations from below as well, choose big-cell points
giving a basis of evaluation functionals and interpolate them by
rational big-cell curves \(g_j(u)\) through the identity at \(u=0\).
Their evaluation determinant is \(u^k\) times a unit at zero.
Choose \(d\) so conjugation by the bounded modifications takes the
\(d\)-th congruence subgroup into \(I\). After absorbing a right
hyperspecial factor into \(g\) so that \(x_0g=x_\tau\), the points
\(x_0g_j(\varpi^d)g\) lie in \(x_\tau I\), hence in
\(x_\tau B(\mathfrak o)\) by Axiom~2.4.2. Inverting their evaluation matrix gives
\(q^{-M-dk}\le |f(x_\tau)|\le q^M\) for each normalized eigenfunction
\(f\), at all good places. These bounds in spanning directions imply
the assertion. At \(z=0\), \(\Phi_{\tau,0}=\mathcal J(e^\tau)=\chi_\tau\),
the irreducible character of lowest weight \(\tau\). Evaluating
at generic torus points gives a square invertible character matrix.
Thus \(b_{\tau,\lambda}(0)=p_{\tau,\lambda}\), the branching
multiplicity of \(\chi_\tau\), and all coefficients have expansions
to first order.

A stable prime \(E\) of valuation \(\nu_E\) contributes even when
the homogeneous open orbit has no such divisor. Its transverse toric
chart has coordinate of order one and half-volume factor \(z\), since
the volume character times logarithmic volume is regular and nonzero
there. Integral arcs meeting its smooth open stratum transversely
form the compact orbit of \(x_{\nu_E}\) up to a set of measure
\(O(z^4)\). Intersections, higher contact and the remaining strata
have that same bound. The compact open orbit of \(x_0\) has mass
\(1+O(z^2)\). The term with both endpoints over the boundary is
\(O(z^2)\): for any characteristic function \(0\le d'\le
\mathbf1_{X(\mathfrak o)}\), the positive inverse-character kernel
satisfies \(\|T_\lambda d'\|\le \dim(V_\lambda)\|d'\|\).
Indeed the Cartan series for an honest test \(V\) is bounded by
\(|W_G|(1-q^{-1})^{-\mathrm{rk}H}\dim V\), by setting its weight
polynomials at one. Apply this to
\((V_\lambda^*\otimes V_\lambda)^{\otimes n}\) and take \(2n\)-th
roots of the moments of the normal operator \(T_\lambda\).
The one-endpoint terms, including their adjoints, now give
\[
 a_\lambda(z)=b_{0,\lambda}(z)
       +z\sum_E(p_{\nu_E,\lambda}+p_{\nu_E,\lambda^\vee})+O(z^2).
\]
In particular its constant term is \(\dim V_\lambda^D\).

For a split type-T reflection \(s_i\) whose spherical root is
ambient simple, write \(v,v'=-s_i v\) for its two color valuations.
The two positive half-integral exponents have sum one, hence each
is \(1/2\). The rank-one factor
\(B_{s_i,z}/B_{s_i,0}\) is
\(1+z(e^v+e^{v'}-e^{-v}-e^{-v'})+O(z^2)\).
For a nonsimple ambient root \(\gamma\) of split type T, the Brion
path writes \(s_\gamma\) as a conjugate of the middle simple
reflection of type T. Each outer descent in this path has type U.
An empty sequence of outer descents would give the middle simple
root itself, so the first descent from the open orbit has type U.
If \(\alpha\) labels it, the order \(v\) of its codimension-one
orbit is the restriction of \(\alpha^\vee\) to the eigenlattice by
the first part of Proposition~\ref{prop:input-rank-one-rules}
\cite[Props.~2.3 and 5.3]{knop-localization}.
Here \(2\rho_G\) belongs to the eigenlattice by the invariant
volume condition on \(S\). As \(P(X)=B\), the two exponents of
Proposition~\ref{prop:input-pointwise-weyl} are therefore
\[
 a=\langle\alpha^\vee,\rho_G\rangle=1,\qquad
 b=\langle\check\rho_G,\gamma\rangle-1\ge1 ,
\]
where \(\check\rho_G\) is half the sum of positive ambient coroots.
The inequality uses the height of the nonsimple positive root.
In type G the exponent is the height of a positive ambient coroot.
Both kinds of normalized factors are consequently \(1+O(z^2)\)
\cite[\S6.2, (6.3)--(6.4), Props.~6.4.2, 6.5.1 and (6.8)]{sakellaridis-spherical-functions}.
The logarithmic derivatives form a Weyl cocycle, hence equal
\(h-wh\) by averaging. On the divisor-separating cover take for
\(h\) the sum, over the Weyl orbits of moved valuations, of the
indicator \(h_{\mathcal O'}\) of the weights in the positive color
cone in each such orbit, viewed as a Laurent polynomial.
To see this choice, the cone is pointed: multiplying regular Borel
eigenfunctions vanishing on each color gives a functional strictly
positive on its generators. Every adapted simple root belongs to
the cone by the one- and two-color coroot formulas. On a descending
Weyl path a crossing from \(v\) to \(s_i v=-v'\) thus stays on the
negative side thereafter. The total cocycle difference between the
dominant and antidominant endpoints is path independent. A path
through a moved valuation has one crossing, of multiplicity one on
this cover, so every path between those endpoints does as well.
Moreover \(\eta+2\rho_G\) has value one at every moved valuation
and strictly decreases on descending edges \cite[(4.10), (4.18)]{bzsv}.
Hence every descending edge starting at such a valuation already
crosses and every positive simple pairing there is one.

The first derivative of \(\Phi_{\tau,z}\) is
\(\chi_\tau\mathcal J(h)-\mathcal J(he^\tau)\).
Taking the trivial-character coefficient in the eigenfunction
identity gives \(b'_{0,\lambda}(0)\) by pairing the \(p_{\tau,\lambda}\)
with \([1](\mathcal J(he^\tau)-\chi_\tau\mathcal J(h))\).
For completeness, fix one orbit \(\mathcal O'\) and a dominant
weight \(\gamma\) of \(D\). The coefficient paired with
\(\chi_{-\gamma}\) is
\[
 \sum_{w\in\mathcal W}\det(w)
 \bigl(h_{\mathcal O'}(a_w)-h_{\mathcal O'}(w_0w^{-1}a_w)\bigr),
 \qquad a_w=\gamma+\rho-w\rho ,
\]
where \(\rho\) is the half sum for \(D\), \(w_0\) is longest, and
\(h_{\mathcal O'}(a)\) denotes a coefficient. Indeed
\([1]\mathcal J(e^x)=\det(w)\) for \(x=\rho-w\rho\) and vanishes
otherwise. Multiplying \(\mathcal J(h_{\mathcal O'})\) by
\(\prod_{\beta>0}(1-e^{-\beta})\) gives the second sum by the
highest-weight Weyl formula.

We give the cancellation for \(w\ne1\), including weights on
non-minuscule orbits. Put \(A_1=\gamma+\rho,\ A_2=-w\rho\).
Their chambers have a common positive coroot, since they are not
opposite. On every coroot positive at both ends,
\(a_w=A_1+A_2\) pairs at least two. Intersect the corresponding
closed half-spaces. Each end chamber has a panel on the boundary,
since at least one of its simple coroots is positive on the other
end. Connect these panels along the boundary, crossing only
codimension-two faces. Such a path exists by projection along an
interior vector onto a hyperplane, where the boundary is a
piecewise linear graph. At each face the two incident inside
chambers bound the shorter dihedral gallery between the projections
of \(A_1,A_2\). In each end chamber of this gallery \(a_w\) pairs
at least two with the inward simple coroot. In rank one the two
end chambers already agree.

If the indicator changes along the gallery, take its positive side
at an edge \(i\). In the two simple coroot coordinates the two moved
valuations are \(v=(1,q_1),v'=(1,q_2)\), with \(q_1+q_2=-c\) and
\(c\in\{0,1,2,3\}\). If \(q_1\ge0\), \(v\) is locally dominant
and the unique positive weight of its local orbit: every descent
from it crosses. Neither end equals it by the pairing at least two.
If \(q_2\ge0\), the only negative weight is \(-v'\), locally
antidominant, again at neither end. For both \(q_i<0\) and \(c=2\),
the values on the four positive coroots are \(1,-1,0,1\), also
excluding a common coroot of pairing two. For \(c=3\) the two values
are \(-1,-2\), and the local projection of \(a_w\) is a short
\(G_2\)-root \(\beta\): the two possible projections of \(v\) are
\(\alpha_i+\alpha_j\) and \(-\alpha_j\), with \(j\) short. Only
\(\beta^\vee\) pairs at least two with \(\beta\). Both projected
\(A_i\) therefore pair one with it, and \(-s_\beta\) interchanges
them. This dihedral Weyl element fixes the whole weight, including
the orthogonal complement. In every case the indicator takes equal
values at the ends. Following the panels proves termwise cancellation.
For \(w=1\) the difference is one precisely at the dominant translate
of \(\mathcal O'\). Thus the open orbit contributes the dual of
that full irreducible once. Proposition~\ref{prop:color-movers}
and Theorem~\ref{thm:coefficient} identify these dominant translates
as the prescribed maximal weights on the separating cover. Each
stable prime contributes \(\chi_{\nu_E}+\chi_{\nu_E}^\vee\) by the
one-endpoint calculation.

Both identities retain the scalar characters. In the cover with
simply connected derived group the action on \(X\) factors through
\(G\), so the split central kernel belongs to the gauge group.
An ambient label lifts integrally. Fixing its lift determines the
unique kernel translate of each gauge lift in the corresponding
Schubert component, giving the same Cartan terms.
For an eigenvolume \(\eta\) use the group of \((g,k)\in
G\times\mathrm{GL}_2\) with \(\det k=\eta(g)\) acting on
\(X\times\mathbb A^2\), with invariant product volume in the
inverse-right convention. The determinant kernel is transitive
on nonzero plane vectors, and the stabilizer of the open plane
vector supplies the missing determinant. The additional plane has
one type-U color and complement of codimension two. The adapted
group pulls back to \(D\times\operatorname{diag}(1,\Gm)\);
all old orders have zero added coordinate. Lift \(\lambda\) with
plane weight \((m,n)\), where \(m=\max(\langle\eta,\lambda\rangle,0)\)
and \(n=\min(\langle\eta,\lambda\rangle,0)\). Its extra defect is
\(|m|+|n|-(m-n)=0\) and its restriction to the plane torus has a
single weight zero. This recovers exactly the original coefficient
for each integral \(\lambda\). Restricting the separated color
orbits then retains the multiplicities of coinciding weights.

Keeping the characters of the open orbit's
equivariant automorphism torus refines both counts by retaining only the
ambient Weyl elements that fix the characters of \(D\) pointwise. For a
block Levi their action on its torus is just \(W_D\). For
\(\mathrm{GL}_{n-1}\) fixing one slot in \(\mathrm{GL}_n\) it permutes
just the other slots. Thus the count determines the entire integral
fiber character in these cases. For this test write \(E_1\) for
the fiber of \(A_X^1\) at \(1D\) under the degree-zero identification
proved below. Put
\(\Delta_D=\prod_{\alpha\in\Phi_D}(1-e^\alpha)\).
Weyl integration of the restrictions of all ambient characters gives
the average of \(\Delta_D\,\mathrm{ch}(E_1)\) under the ambient
torus-normalizer action. In the character graph each character
of the adapted group supplies a separate torus label. Varying that
label separates cosets acting differently on those characters because
their distinct Laurent monomials remain linearly independent under
iteration, by the Vandermonde determinant. The remaining average
is over the finite group fixing those characters. When it equals
\(W_D\), division by \(\Delta_D\) recovers \(\mathrm{ch}(E_1)\).
This test also passes from a witness to its full scalar graph.
Adding a central action on the same variety projects the adapted
torus isomorphically to the old one. On adding a central translation
torsor, restrict to the intersection with the smaller dual group.
An element of the finite normalizer kernel is the identity on both
that torus and its torus quotient, hence has finite order and is
unipotent on the rational lattice, so is the identity. Derived
Weyl groups agree, and rational extension of the derived-invariant
characters suffices to test which are fixed. Finite isogenies
preserve this calculation. The same equality of normalizers gives
the integral comparison on the full graph using its own charge
lattice. If the fiber is zero, the unrestricted
count already detects this, since each nonzero \(D\)-representation
is detected on restriction of some \(P\)-representation. Its
dimension is preserved by these central changes because the added free
torus pairs change the base and its cotangent space, and the new
stabilizer moments remove the corresponding free covectors, leaving
the transverse dimension unchanged.

\emph{Rotation of the spatial moment.}
We compute the commutator in the Hecke category before applying
the kernels to \(\arcobj\). For rotation \(t\mapsto zt\) orient its
degree-two class \(u\) by the endpoint shift \(b\mapsto b+u\lambda\)
at the cocharacter \(\lambda\), for \(b\) in the equivariant Cartan.
For finite \(P\)-modules \(L,V\), derived
Satake gives
\[
 \operatorname{Ext}_0^j(T_L,T_V)
       =\operatorname{Hom}_P(L,V\otimes\momalg^j).
\]
Here the subscript \(0\) forgets rotation. These groups vanish in
negative and odd degrees. Each simple perverse kernel lifts to
rotation equivariance by intermediate extension of its constant
open local system. On its finite Schubert support the Borel
filtration for rotation has second page
\(\mathbb C[u]\otimes\operatorname{Ext}_0^\bullet\), since the base
\(B\Gm\) is simply connected. Projective-space approximations
compute each finite range. Parity kills every differential.
Consequently degree-zero intertwiners lift uniquely, including
the tensor constraints and the flip \(\tau:\pLie\otimes V\to
V\otimes\pLie\). In degree two the edge map is onto, with kernel
the injective image of \(u\) times degree zero
\cite[Thms.~6.6.1 and 6.7.5]{bzsv}.

Choose a lift \(m:\widetilde T_{\pLie}\to\mathbf1[2]\) of the
pinned linear generator \(\pLie\hookrightarrow\momalg^2\).
Tildes denote the rotation-equivariant lifts. The two orders of
acting by this generator agree on free \(\momalg\)-modules after
forgetting rotation. Hence there is a unique \(P\)-intertwiner
\(D_V:\pLie\otimes V\to V\) such that
\[
  m\star1_V-(1_V\star m)\widetilde T_\tau
                  =u\,\widetilde T_{D_V}.
\]
Changing \(m\) by \(u\) times a degree-zero intertwiner leaves the
difference unchanged. On any object \(d\) with a rotating Hecke
action write \(j_m\) for the coefficient of \(m\star d\). For
a homogeneous arrow \(a_u:\widetilde T_V\star d\to d[j]\) the
product with \(j_m\) on the left is
\(a_u[2]\circ((m\star1_V)\star d)\), by naturality. The other
order uses \(((1_V\star m)\widetilde T_\tau)\star d\).
The adjoint coefficient has even degree and parity. Thus in the
right-module convention, for \(x\in\pLie\) and \(v\in V\),
\[
       [j_m(x),a_u(v)]=u\,a_u(D_V(x\otimes v)).
\]

For the mixed arc take a Schubert bound \(Q\) for \(T_V\) and a
jet order \(n\) beyond all its lattice bounds. The finite incidence
in the first gauge frame consists of the pairs
\[
 (hH(\cO),w),\qquad i(h)G(\cO)\in Q,\qquad
 w\in\bigl(W(\cO)\cap hW(\cO)\bigr)/t^nW(\cO).
\]
Rotating \(t\) preserves this scheme, the jet group acting on it,
the dualizing lines, and the projections which compose two
modifications. The Borel filtration of its equivariant cohomology
over \(B\Gm\) thus has second page
\(\mathbb C[u]\otimes\operatorname{Hom}^\bullet(T_V\star\arcobj,\arcobj)\),
with its edge the actual forgetful map. For a simple label on each
gauge component the fiber is bounded below. The Schubert IC
stalk has parity \(\langle 2\rho_G,\lambda\rangle\) for the test
label \(\lambda\), the vector dimensions contribute even shifts,
and the centralizing Levi has even cohomology. Including the volume
shift gives the single parity
\(\langle2\rho_G+\eta,\lambda\rangle\bmod 2\)
\cite[Prop.~8.3.1]{bzsv}. The components are preserved by rotation. The filtration
therefore degenerates and is finite in each degree. Lifts of a
homogeneous basis form a free \(\mathbb C[u]\)-basis, as seen on
the associated graded degree by degree. Forgetting rotation now
gives the actual coefficient algebra and its products modulo \(u\).
In particular reduction modulo \(u^2\) computes the first-order
product on these same models.

For the point period, acting on the point takes the equivariant
cohomology of the kernel. The two-step convolution and the regular
sheaf multiplication commute with rotation. Thus
Theorem~\ref{thm:input-whittaker-point} identifies the Poisson
specialization of this product with the Whittaker algebra of
\(P\times\mathfrak c\), with \(\mathfrak c=\pLie^*//P\).
Evaluation at the identity frame is restriction to \(\kappa\).
Thus the structural linear generator at \((g,z)\) is
\(\langle\kappa(z),\operatorname{Ad}_{g^{-1}}x\rangle\).
The Chevalley change of pinning transports both \(x\) and the
representation by the same change of variables. The Hamiltonian
of this linear function is \(d\rho(x)\) with the sign of
Notation~\ref{not:forward}
\cite[Thm.~2.1.2(ii), (2.1.4)]{ginzburg-purity},
\cite[\S7.6.3, (8.15), (8.17)]{bzsv}.
Taking \(H=G,\ W=0\) in the arc calculation supplies lifts and
injective multiplication by \(u\) for these point coefficients.
Divide the displayed commutator and specialize. Every
homogeneous equivariant \(a:V\to\mathbb C[P\times\mathfrak c]\)
satisfies \(a(D_V(x\otimes v))=a(d\rho_V(x)v)\). Such maps
separate vectors. Restriction to a closed fiber surjects onto
\(\mathbb C[P]\), where the matrix coefficients
\(v\mapsto(g\mapsto l(g^{-1}v))\), \(l\in V^*\), separate them
at the identity. Reductivity lifts each map equivariantly, and
its restriction to the finite \(V\) has finitely many homogeneous
parts. Thus \(D_V(x\otimes v)=d\rho_V(x)v\), also for central \(x\).

The component shifts of Notation~\ref{not:hecke} add under
composition and have their compensating parity on both sides of
the crossing. The lifted mixed arc therefore satisfies
\([j_m(x),a_u]=u\,d\rho(x)a_u\) on each finite label. These labels
exhaust the regular algebra. Dividing by \(u\) and specializing gives
\[
                  \{\mu_x,a\}_{\rm rot}=d\rho(x)a .
\]
Changing a lift adds a commutator modulo \(u\), which vanishes
in the compensated commutative algebra. This proves the identity
for the pinned spatial moment of the mixed vacuum.

\emph{The homogeneous degree-zero algebra.}
We give the reconstruction, since some applications are to
intermediate references. The degree-zero multiplicities are bounded
by \(|W_G|\). Two independent highest vectors \(u,v\) of the same
weight in the domain \(A_X^0\) would give arbitrarily many independent
monomials \(u^iv^{k-i}\) of one weight. Thus the ring is
multiplicity-free. Its monoid is finitely generated by the integral
points on the finitely many zero faces of the defect fan. The
highest vectors for these generators and their finite-dimensional
\(P\)-spans generate \(A_X^0\), since each highest line is
one-dimensional. Its spectrum is a single orbit. Indeed for an occurring \(V\) both degree-zero
Hom spaces between its Hecke translate of the vacuum and the vacuum
are nonzero. To see that a map back to the vacuum splits, let
\(S=\overline{\mathrm{Gr}}_\lambda\) and bound the poles of all
outputs \(z\). The incidence in \(S\times (LX)_{\le h}\) is
\(\{(gL^+G,z):zg\in L^+X\}\). In a faithful affine embedding,
\(g\) and \(g^{-1}\) have uniform lattice bounds on \(S\).
Thus integrality on the whole output chart is given by finitely
many Laurent coefficients. Their equations on a finite cover of
\(S\), including the overlap equations, descend on every product
chart to a closed \(Z_0\subset S\times T_0\) with \(T_0\) of
finite type. The projection to \(T_0\) is projective and its
pullback computes the translate by proper base change.

In an input frame the coefficient is the Schubert IC times the
oriented line on the smooth arc fiber. It is the middle extension
from the open Schubert cell times that fiber. In an output
presentation the same strict stalk and costalk bounds characterize
the sum of finite-model ICs with this dense line. The two dimension
shifts differ by a locally constant integer on the irreducible
twisted product, hence by one constant \(c_V\), including the
eigenvolume shift for the Schubert component. If \(p_V\) denotes
the Hecke translate, its perverse pieces in degrees \(c_V-j\)
and \(c_V+j\) are thus compared about the same center on all
charts. The determinant of the finite
lattice quotient in a faithful linear representation supplies a
jet-linearized relatively ample Plücker line: the map from \(S\)
to the bounded ordinary Grassmannian is proper and injective on
geometric points, hence finite onto its image. Its first Chern class
therefore realizes relative hard Lefschetz on the detecting charts
\cite[Thm.~2.1.2, Cor.~2.2.1]{dc-semisimples}.
The equivariant class gives the bounded Lefschetz splitting
\cite[\S2.2, (10)--(11)]{dcm-lefschetz}. The perverse pieces
are semisimple equivariantly as well. On each maximal open orbit
the equivariant local systems are semisimple, being representations
of a finite component group. For a closed boundary \(i\) the
composite from the maximal boundary subobject to the maximal
boundary quotient is an isomorphism, as one checks on the
semisimple finite charts. It splits off the boundary summand
equivariantly, and induction on length gives the assertion.
For \(j>0\) isomorphic nonzero pieces in degrees \(c_V-j,c_V+j\)
would give a nonzero endomorphism in degree \(-2j\), by projecting
onto one summand and including the other. Rigidity identifies this
negative extension with a negative-degree test by \(V^\vee\otimes V\),
which vanishes by nonnegative defect. The two Hom spaces force the remaining shift to be zero. A nonzero
map to the simple vacuum therefore splits. Contracting its matrix
coefficients with those of the splitting shows that a \(P\)-stable
ideal containing their nonzero irreducible type contains \(1\).
This proves transitivity. Both this orbit and \(P/D\) are smooth
affine spherical varieties: \(D\) is reductive, and the degree-zero
branching identity gives each the same multiplicity-free coordinate
spectrum. Their weight monoid therefore identifies the base with \(P/D\)
\cite[Thm.~1.3]{losev-uniqueness}.

Let \(Y=P/D\) and \(B_0\) be the fiber at \(1D\) of the Poisson
centralizer of \(A_X^0\). It is connected and positively graded
with linear part \(E_1\). To compute its Hilbert series, put
\(L=\mathbb Z\Gamma_0\) for the lattice generated by the monoid
\(\Gamma_0\) of zero labels. Let \(\sigma\) be the sum of a finite
set of generators and \(\mu\) its unique dominant zero lift.
Conjugate the inclusion so \(i\mu=\sigma\). The lattice \(L\)
is saturated: the closed rational zero cones contain all their
integral points since \(i\) is saturated, and their union is
convex since the monoid is additive. For \(\gamma\in L\), lift
\(k\sigma+\gamma\) at large \(k\). In each recurrent Weyl
position the rescaled lift tends to \(\mu\) by uniqueness, and
the Weyl stabilizer of \(\sigma\) fixes \(L\) pointwise. Hence
\(\gamma\) lifts to the same gauge lattice. This gives a common
central torus \(C_0\) of \(G_\sigma=Z_G(\sigma)\) and
\(H_\mu=Z_H(\mu)\), of rank \(s=\operatorname{rk}L\).

Write \(M\) for the ambient dual Levi centralizing the face,
\(N\) for the unipotent radical of its parabolic, and \(K_0\)
for the dual of \(G'=G_\sigma/C_0\). In the open Borel chart of
\(Y\), the stabilizer is \(T_0 U_M\), where \(U_M\) is a maximal
unipotent of \(M\) and \(X^*(T_0)=X^*(T_P)/L\).
The corresponding Levi stabilizer is \(K_0=T_0[M,M]\).
At a point \(x\) of its torus section let \(F_d\) be the fiber
of \(A_X^d\). A \(K_0\)-highest vector of weight
\(\lambda\bmod L\) extends uniquely to a Borel eigensection
on this orbit by translation. The orbit is the principal open of
the highest function \(f_\sigma\), since the sum is in the relative
interior and meets every noninvertible color inequality.
Clearing powers of \(f_\sigma\) identifies the multiplicity in
\(F_d\) with the eventual multiplicity of \(\lambda+k\sigma\)
in \(A_X^d\). The transition maps are injective. At fixed \(d\)
these spaces are uniformly bounded: positive-defect generators
of each lattice cone occur a bounded number of times, the root
partitions have length at most \(d/2\), and there are finitely
many Weyl positions. Thus the direct limit stabilizes.

In the partition formula for that label each contributing charge
is eventually \(k\mu+\xi\), with \(\xi\) dominant for \(H_\mu\).
Indeed the finite possible partition vectors and Weyl positions
bound the difference, and the leading charge must be the unique
zero lift of \(\sigma\). Only its stabilizing Weyl group enters the
alternation. Expanding each absolute value gives
\(e_X(k\mu+\xi)=e_{\mathrm{red}}(\bar\xi)+\ell(\bar\xi)\).
Here the reduced bundle has groups \(G', H'=H_\mu/C_0\) and
module \(W^\mu\). The terms with nonzero value at \(\mu\) give
the integral linear character \(\ell\). Translating by both signs
of a lift of \(\gamma\in L\) gives zero, so the fixed matter
weights and \(\ell\) descend through \(C_0\). A zero of the
reduced shifted defect would lift to zero labels for all large
\(k\), forcing its dominant image into \(L\), hence \(\bar\xi=0\).

\emph{The fixed flag and its vector.}
On \(\mathcal F=G/B_G\times W\) let \(H\) act diagonally. Its orbits
correspond to the \(B_G\)-orbits on \(X\) by
\((gB_G,w)\mapsto B_G[g^{-1},w]\). Its stabilizers
\(H_w\cap gB_Gg^{-1}\) are conjugate to the Borel stabilizers.
There are finitely many orbits, all with connected solvable
stabilizer by the orbit argument above. Put \(T_1=\mu(\Gm)\).
At a fixed point \(y\) of an \(H\)-orbit \(\mathcal O\), exactness
of torus invariants gives a surjection
\[
 \operatorname{Lie}H_\mu=\mathfrak h^{T_1}\longrightarrow
 (T_y\mathcal O)^{T_1}=T_y(\mathcal O^{T_1}).
\]
Thus \(H_\mu y\) attains the tangent dimension and is open in the
fixed locus. These disjoint open orbits cover a finite-type scheme,
so there are finitely many. Their stabilizers are \(Z_{H_y}(T_1)\).
Choose a maximal torus of \(H_y\) containing \(T_1\). The centralizer
is the product of this torus with the fixed subgroup of the
unipotent radical. Exponentiation identifies that subgroup with
its fixed Lie subspace, proving connectedness.

The component \(G_\sigma/(B_G\cap G_\sigma)\times W^\mu\) consists
of fixed pairs and is \(H_\mu\)-stable. It is irreducible, so one of
its finitely many \(H_\mu\)-orbits is dense. Reversing the orbit
correspondence proves sphericity of
\(G_\sigma\times^{H_\mu} W^\mu\) with connected Borel stabilizers.
The common central \(C_0\) fixes these flags and acts trivially on
\(W^\mu\), so the stabilizers for \(G'\times^{H'}W^\mu\) are their
quotients by \(C_0\). This also covers \(\mu=0\).

Let \(B_{\rm red}(z)\) be the resulting reduced Cartan character
series with this shift. In a fixed partition equality modulo \(L\)
there is exactly one translate of \(\xi\) giving equality in
the original lattice. Thus summation removes \(C_0\) once,
leaving \((1-z^2)^{-s}\) from its classifying space. The positive
root partitions outside \(M\) give
\(\mathrm{ch}_z\Sym(\operatorname{Lie}N)\) with generators in
degree two. This factor is \(W_M\)-invariant, and \(\rho_P-\rho_M\)
is fixed by \(W_M\), so the factor comes out of the Weyl numerator.
We obtain
\[
 \mathrm{ch}_z F=(1-z^2)^{-s}
     \mathrm{ch}_z\Sym(\operatorname{Lie}N)\,B_{\rm red}(z).
\]
On the other hand \(T_xY|_{K_0}=\operatorname{Lie}N\oplus\mathbb C^s\).
To identify its factor in the algebra, take étale base coordinates
\(q_i\) and linear combinations \(p_i\) of ambient moments over
the base with \(\{p_i,q_j\}=\delta_{ij}\). Transitivity supplies
the spanning action fields, and the spatial rotation identity above
identifies them with the moment Hamiltonians. Inverting a full-rank
minor gives the required combinations. The commuting derivations \(\{-,q_j\}\)
lower degree by two. Successively projecting to their kernels
by the finite Taylor sums in \(p_j\) gives the polynomial
decomposition over the Poisson centralizer of the base.
Consequently \(F\) also has character
\(\mathrm{ch}_z\Sym(T_xY)\,\mathrm{ch}_z B_0|_{K_0}\)
with the same degree-two generators. Conjugating stabilizers
transports the centralizer fiber at \(x\) to the fiber at \(1D\).
Cancellation yields \(\mathrm{ch}_z B_0|_{K_0}=B_{\rm red}(z)\).

\emph{The canonical affine closure on the separating cover.}
Put \(C_{\rm ab}=H'/[H',H']\) and let \(q_{\rm ab}:H'\to C_{\rm ab}\)
be the quotient. For the reduced inclusion \(i':H'\hookrightarrow G'\)
form \(G_{\rm gr}=G'\times C_{\rm ab}\), with graph embedding
\(i_{\rm gr}=(i',q_{\rm ab})\). On
\(X_{\rm gr}=G_{\rm gr}\times^{H'}W^\mu\) the inverse determinant
of \(W^\mu\) extends to a volume character through \(C_{\rm ab}\).
The added torus acts by translations on the
fibers over the reduced bundle. The inverse image of its open
Borel orbit is therefore one Borel orbit on the graph. Every element
of a Borel stabilizer downstairs has a unique correcting translation
upstairs, so the Borel stabilizers on the graph are connected.
The added torus contributes no roots and the gauge module is still
\(W^\mu\). Thus \(e_{X_{\rm gr}}=e_{\rm red}\). At each nonzero
charge the strict shifted inequalities for that charge and its
opposite average to \(e_{\rm red}>0\).

For \(w_0\) in the open \(H'\)-orbit of \(W^\mu\), the stabilizer
of \([1,w_0]\) in \(G_{\rm gr}\) is \(S_{\rm gr}=i_{\rm gr}(H'_{w_0})\).
Under the adjoint projection \(p_{\rm gr}:G_{\rm gr}\to
G_{\rm gr}/Z(G_{\rm gr})\simeq G'/Z(G')\) its image is the projection
of \(i'(H'_{w_0})\).
The tangent calculation on this orbit and
Lemma~\ref{lem:mixed-adjoint-test} give the homogeneous \(\rho\)
inequality on the maximal reductive part of \(p_{\rm gr}(S_{\rm gr})\).
Proposition~\ref{prop:input-mixed-temperedness} for this adjoint
pair gives a transverse maximal unipotent Lie algebra. Its lift
is transverse to \(\operatorname{Lie}S_{\rm gr}\) by the lemma.
Thus the maximal unipotent of the graph Borel acts freely at a
general point, hence throughout the open Borel orbit since the
Borel normalizes it. Strict positivity away from zero also leaves
only the constant representation in the degree-zero branching count.
The adapted subgroup is the whole dual
group because its affine homogeneous quotient has only constant functions.
The open Cartan is consequently the full Cartan. Its connected
Borel stabilizer is trivial. Each simple reflection occurs, and
its minimal-parabolic quotient has one-dimensional isotropy of
torus type. Unipotent type would give no spherical reflection,
and connected Borel isotropy excludes the normalizer type.

Write \(\widetilde X\) for a separating torus cover of this graph
and \(O_{\rm sep}\) for its open homogeneous orbit. We describe
the orders on the cover that we use. On the homogeneous color
cover the primitive color orders span a direct summand of the
dual eigenlattice \cite[Lem.~4.4.1 and Def.~4.4.3]{bzsv}.
Extend its character lines from the open orbit by closing their
Cartier divisors on the smooth bundle. To extend a linearization,
take the divisor of its rational isomorphism along the group
times each stable boundary. Its coefficient \(n_E\) there satisfies
\(n_E=2n_E\) by the action cocycle. Take the punctured frames
of those lines and also of the lines \(\mathcal O(E)\) of all
stable prime divisors. This retains the open Borel torsor, the same
simple reflections and the eigenvolume pulled back with invariant
relative torus volume. On \(\widetilde X\) the canonical section
divided by the frame gives an equation \(f_E\) of order one just
on \(E\). For each color take a rational eigenfunction dual to
its order on \(O_{\rm sep}\). Correct its orders at the boundary
by powers of the \(f_E\). Normality makes the result a regular
\(f_C\), of order one on its color and zero on every other prime.
In particular the matrix of orders of these equations is the
identity, integrally.

Let \(Y_{\rm aff}=\operatorname{Spec}\Gamma(O_{\rm sep},\mathcal O)\).
Every divisorial component outside \(O_{\rm sep}\) is group-stable,
so normality gives
\[
       Y_{\rm aff}=\widetilde X[(\textstyle\prod_E f_E)^{-1}].
\]
Write \(G_{\rm sep}\), \(B_{\rm sep}\) and \(T_{\rm sep}\) for
the acting group on the cover, its Borel and its Cartan. Put
\(\Xi=X^*(T_{\rm sep})\). Each \(\lambda\in\Xi\)
defines a unique normalized rational eigenfunction on the free
Borel cell. Extension to \(Y_{\rm aff}\) is equivalent to
\(\langle v_C,\lambda\rangle\ge0\) at every color. The
\(v_C\) are part of an integral basis, so the dual monoid of the
unipotent quotient of \(Y_{\rm aff}\) is exactly
\(\bigoplus_C\mathbb N v_C\). A character annihilating all the
color orders gives a unit, since both signs extend.
The stable orders belong to the
affine bundle and enter its horocycle formula separately.

\emph{The degeneration over a good finite field.}
We check the characteristic-\(p\) hypotheses of
Proposition~\ref{prop:input-mixed-horocycle} for both
\(\widetilde X\) and \(Y_{\rm aff}\) by identifying the intrinsic
highest-weight filtration in each residual fiber and then its
toroidal chart. Use a localization \(R\)
of the integers of a splitting number field as above. Spread the
free Borel cell, the open orbit, the equations of the geometrically
integral boundary primes and both rank-one colors at each root.
For a basis of \(\Xi\), spread the expressions for its rational
eigenfunctions as a unit times a power of a parameter at the
generic point of each divisor. Shrinking once preserves these
orders, normality, and the codimensions of the complements. Thus
on each geometric fiber its regular eigenmonoid is the same
monoid \(\Gamma_{\rm reg}\) as on the generic fiber, by the
height-one extension test on the dense cell.

Let \(A\) denote either coordinate ring in characteristic zero.
Let \(\Delta_{\rm sep}\) be the simple roots of \(G_{\rm sep}\) and
put \(D_\Delta=\Xi\cap\mathbb Q_{\ge0}\Delta_{\rm sep}\).
The valuation cone is its antidominant chamber with central
lineality, since the adapted group is full. Set
\[
 I_\lambda=\{\gamma\text{ dominant}:\lambda-\gamma\in D_\Delta\},
 \qquad
 \mathcal R=\bigoplus_{\lambda\in\Xi}F_\lambda A\,e^\lambda
                         \ \subset\ A[\Xi],
\]
where \(F_\lambda A\) is the largest submodule with weights in
\(\lambda-D_\Delta\). The set \(I_\lambda\) is finite because its
central part is fixed and \(2\rho^\vee\) bounds the dominant semisimple
part. The algebra \(\mathcal R\) is finitely generated. Take the
group spans of the normalized highest lines in diagonal degrees
for generators of \(\Gamma_{\rm reg}\), and \(e^d\) for monoid
generators of \(D_\Delta\). Their products give every highest
line, and complete reducibility gives all of \(\mathcal R\).
Spread this graded algebra and its inclusion in \(A_R[\Xi]\).
After shrinking they have flat geometrically integral fibers, and
the inclusion stays injective on each fiber. The corresponding
morphism has image containing a dense open generically, and we
may spread that open and its surjective inverse image.

Every degree of \(\mathcal R_R\) is a finite torsion-free
\(R\)-module. Indeed its degree zero is \(R\), since generically
only constants have weights in \(-D_\Delta\), and the unit
section of the cell evaluates an integral constant in \(R\).
For homogeneous algebra generators, the exponent vectors of a
given degree have finitely many componentwise minimal elements.
Subtracting a minimal element gives a degree-zero monomial.
This proves finiteness even in the presence of central units.
The same assertion holds for the torus weight spaces, which are
direct summands. Over the Dedekind ring \(R\) these modules are
flat. Their dimensions in every degree and weight are therefore
the generic ones on a single arithmetic open.

Let \(k\) be a remaining algebraically closed residue field. We
identify the degree-\(\lambda\) fiber with the \emph{intrinsic}
\(F_\lambda A_k\). Its image lies there by its torus weights.
For the reverse dimension bound take a finite submodule
\(M\subset F_\lambda A_k\), filtered by the largest submodules
whose weights have height \(\langle2\rho^\vee,-\rangle\le h\).
In each such submodule the weight spaces at height \(h\) are
highest lines, of distinct weights in \(I_\lambda\cap\Gamma_{\rm reg}\),
since they consist of actual unipotent invariants in \(A_k\).
Projection to those lines is equivariant for the opposite Borel.
By induction from this Borel it gives an injection of the height
quotient into the sum of the costandard modules \(\nabla_k(\gamma)\)
of those weights. Indeed the kernel omits the top weight spaces,
so its preimage belongs to the previous filtration step. Hence
\[
 \dim M\ \le\!
  \sum_{\gamma\in I_\lambda\cap\Gamma_{\rm reg}}\dim\nabla_k(\gamma)
       =\dim F_\lambda A .
\]
The equality follows from the integral Weyl characters, by duality
for costandards \cite[\S2.4, Thm.~3.4 and (3.2)]{andersen-kulkarni}.
The reduced degree piece already has this dimension. This proves
equality of the filtrations. It also gives equality in every height
injection for \(F_\lambda A_k\). At fixed central character every
finite set of dominant weights is contained in some \(I_\lambda\),
by adding a sufficiently large multiple of the root sum
\(2\rho_{\rm sep}\) to any one of them.
Thus the intrinsic height-graded pieces are sums of these
costandards with their actual highest lines. This identifies the
induced hull map for the principal degeneration and the whole
multi-filtration required in \cite[\S\S2.2, 8.1, (8.1)]{sakellaridis-wang}.
It also gives flatness over the toric base. For each
\(\gamma\in\Gamma_{\rm reg}\), choose a vector space \(E_\gamma\)
in \(F_\gamma A_k\) lifting its top height quotient
\(\nabla_k(\gamma)\). In any \(F_\lambda A_k\) containing this
space, its image in that height quotient is the summand indexed
by \(\gamma\), by the projections to the highest lines above.
Induction on height therefore gives
\(F_\lambda A_k=\bigoplus_{\gamma\in I_\lambda\cap\Gamma_{\rm reg}}
E_\gamma\) as vector spaces. The Rees algebra is free as a module
over \(k[D_\Delta]\), with summands \(E_\gamma e^\gamma k[D_\Delta]\).

The base \(\operatorname{Spec} R[D_\Delta]\) is split toric.
In characteristic zero the degeneration has the product of the
open Borel cell with this base and toric quotient the product of
the original unipotent quotient with the base
\cite[\S2.2, (2.1)]{sakellaridis-wang}. Spread the product chart
and the fibers at one distinguished point for each of the finitely
many faces, with their normal integral schemes, dense cells and
boundary orders. A regular eigenfunction on each such fiber is
determined on its cell and extends by those same orders. Its
unipotent quotient therefore retains the specified monoid and
normalized eigenlines. The degree torus translates these finitely
many fibers to all the geometric fibers. On the total algebra
the joint eigenlines have indices
\((\gamma,\lambda)\) with \(\gamma\in\Gamma_{\rm reg}\) and
\(\lambda-\gamma\in D_\Delta\), by the filtration just proved.
Their normalized products identify the quotient with the same
toric product. The smooth proper toroidal compactification in
characteristic zero has a chart \(\overline T_{\rm sep}\times N_{\rm sep}\),
where \(N_{\rm sep}\) is the maximal unipotent. The split toric
fan has the valuation cone for support. Spread this chart and
finitely many group translates covering the compactification,
including their orbit intersections. Smoothness, properness, the
open immersions and that finite cover persist after shrinking.
This gives the required toroidal local structure on the same
fibers \cite[Prop.~2.2.4, Thm.~2.2.5]{sakellaridis-wang}.

\emph{The two horocycle transforms.}
Fix a good odd residue field of size \(q_0\). For the canonical
closure \(Y_{\rm aff}\), Proposition~\ref{prop:input-mixed-horocycle}
gives a basis \((v_b)\) of the positive color space indexed by its
finite multiset of weights. Geometric Frobenius acts by
\(\mathrm{Fr}(v_b)=q_0^{-1/2}v_{\varphi(b)}\) for a permutation
\(\varphi\) of the indices, by the common half-Tate twist
\cite[Thm.~1.1.2(v), (1.5)]{sakellaridis-wang}.
Take extensions of degrees \(d\) divisible by the order of
\(\varphi\). With \(q=q_0^d\) and \(z=q^{-1/2}\), the operator
\(\mathrm{Fr}^d\) acts on each \(v_b\) by \(z\), including each
copy of a repeated weight. The trace on the symmetric powers of
a line of weight \(\gamma\) thus contributes \((1-ze^\gamma)^{-1}\).
Put \(\mathfrak o_q=\mathbb F_q[[t]]\) and
\(e=\mathbf1_{\widetilde X(\mathfrak o_q)}\).
The smooth IC function is this characteristic function. With
\(\delta_B\) the Borel modulus and \(|\eta|\) the eigenmeasure
character, let
\[
 p(a)=(|\eta(a)|\delta_B(a))^{1/2}\!
                 \int_{N_{\rm sep}(\mathbb F_q((t)))}e(x_0a n)\,dn .
\]
Normalize integral torus and unipotent points to have mass one.
On the compact dual torus Proposition~\ref{prop:input-mixed-horocycle}
then gives
\[
 \widehat p=
     \frac{\prod_{\alpha>0}(1-z^2e^\alpha)}
          {\prod_{\gamma\in\mathcal B^+}(1-ze^\gamma)} .
\]
Here \(\alpha\) ranges over positive dual roots, and \(\mathcal B^+\)
contains the positive color weights on the separating cover and
the weights of the lowest-weight module of each stable prime.
For a stable prime \(E\) the order of the volume in its toric
parameter is \(\langle\eta+2\rho_{\rm sep},v_E\rangle-1=0\).
Its split lowest-weight module therefore also has twist \(1/2\).
Together these two calculations give degree one for every weight
in the denominator. The series
is absolutely summable on the lattice
\cite[Thms.~1.1.2 and 1.1.4, (1.3)--(1.6)]{sakellaridis-wang},
\cite[Props.~4.4.9, 9.3.3 and \S9.3.9]{bzsv}.

For the matrix coefficient \(h(g)=|\eta(g)|^{1/2}\int e(x)e(xg)\,dx\),
the complement of the open Borel cell has measure zero. On that
cell the measure is
\(c_q(|\eta|\delta_B)(a)\,d^\times a\,dn\), with
\(c_q=1/P_{\rm W}(q^{-1})\) and \(P_{\rm W}(y)=
\sum_{w\in\mathcal W_{\rm sep}}y^{\ell(w)}\) for the Weyl group
\(\mathcal W_{\rm sep}\) of \(G_{\rm sep}\).
Indeed reduction of \(x_0B_{\rm sep}(\mathfrak o_q)\) gives mass
\(q^{\dim(G_{\rm sep}/B_{\rm sep})}
 |B_{\rm sep}(\mathbb F_q)|/|G_{\rm sep}(\mathbb F_q)|\),
which is this constant by the Bruhat cells. For fixed \(a\), integration
first over \(n'\) in \(e(x_0t_0n\,a n')\) gives the horocycle
integral at \(t_0a\), independently of \(n\). The normalized
group Satake transform of \(h\) is consequently
\[
       c_q\int p(t_0)p(t_0a)\,d^\times t_0 ,
\]
whose Fourier transform is \(c_q|\widehat p|^2\). Truncation of
the nonnegative \(h\) to finite unions of compact double cosets
gives increasing Satake transforms converging in lattice
\(\ell^1\) by this formula, hence uniform convergence after Fourier
transform.

To pair with a compact Hecke test, put \(y=q^{-1}\) and
\(d_\pm=\prod_{\alpha>0}(1-e^{\pm\alpha})/(1-ye^{\pm\alpha})\).
Evaluation at the group identity of the inverse Satake transform
of \(\chi_\lambda\) is \(K_{\lambda,0}(y)\). By the Weyl numerator
and the root partition formula this is the constant coefficient of
\(\chi_\lambda d_-\). Weyl averaging gives on invariant functions
the density \(P_{\rm W}(y)d_+d_-/|\mathcal W_{\rm sep}|\). Indeed
in \(\sum_w w(1/d_+)\) the reflection pairs cancel the
simple poles, and the resulting Laurent polynomial is bounded
along every regular cocharacter. Its limit in a chamber is
\(P_{\rm W}(y)\). Apply this identity to the Satake transform of the
test convolved with the adjoint of each truncation, then take
the uniform limit \cite[Thms.~1.6.6 and 1.9.1]{casselman-cely-hales}.
The factor \(c_q\) and every \(1-z^2e^\alpha\) cancel.
The resulting integral is compact-group Weyl integration of the
test character against
\(\prod_{\gamma\in\mathcal B^+\sqcup(-\mathcal B^+)}(1-ze^\gamma)^{-1}\).

\emph{The gauge slice of the separating torsor.}
Write \(\pi_G:G_{\rm sep}\to G_{\rm gr}\) for the central extension
with kernel \(S_{\rm sep}\). This torus acts freely on
\(\widetilde X\to X_{\rm gr}\). Pull the torsor back by
\(w\mapsto[1,w]\) on \(W^\mu\). It has a section \(s\), since a
split torus torsor is a product of punctured lines and
\(\operatorname{Pic}(W^\mu)=0\). For
\(\widehat h\in\pi_G^{-1}(i_{\rm gr}H')\) write
\(\pi_G(\widehat h)=i_{\rm gr}(h)\). The action in this trivialization is
\[
   \widehat h\,s(w)=a(\widehat h,w)\,s(hw),
                  \qquad a(\widehat h,w)\in S_{\rm sep}.
\]
For every character of \(S_{\rm sep}\) the multiplier is a
polynomial unit on \(W^\mu\) at fixed \(\widehat h\), hence is
constant in \(w\). Characters separate the torus points. The
action law therefore makes \(a\) a homomorphism on
\(\pi_G^{-1}(i_{\rm gr}H')\), equal to the identity on \(S_{\rm sep}\).
Correcting a lift \(\widehat h\) by \(a(\widehat h)^{-1}\) identifies
\(\ker a\) with \(H'\) and gives an embedding \(i_{\rm sep}:H'\to
G_{\rm sep}\) over \(i_{\rm gr}\). The map \([g,w]\mapsto g s(w)\)
is an equivariant map of \(S_{\rm sep}\)-torsors over \(X_{\rm gr}\),
hence an isomorphism
\(G_{\rm sep}\times^{H'}W^\mu\simeq\widetilde X\).

Choose compatible maximal tori and positive roots. For a dominant
gauge cocharacter \(\nu\) of \(H'\), set
\(\theta_{\rm sep}(\nu)=(i_{{\rm sep},*}\nu)^{G_{\rm sep},+}\)
and \(\theta_{\rm gr}(\nu)=(i_{{\rm gr},*}\nu)^{G_{\rm gr},+}\).
The two bundles have the same gauge roots and all the same matter
weights. Their ambient roots agree by pullback, and the horizontal
volume on the torsor adds invariant relative torus volume. Their
unshifted defect is consequently \(e_{\rm red}(\nu)\), and both
have the Levi factor \(h_\nu(z)=\sum_j\dim H^j(BZ_{H'}(\nu))z^j\).
For a dominant test label \(\widetilde\lambda\) of \(\check G_{\rm sep}\)
write \(m^{\rm sep}_{\widetilde\lambda}(z)\) for its graded
multiplicity. In the integral on the cover, the two vector lattices
with the half-volume contribute
\(z^{\sum_{\chi\in{\rm wt}(W^\mu)}|\chi(\nu)|}\).
The inverse Satake value is the Lusztig weight polynomial times
\(z^{d_{G_{\rm sep}}(i_{{\rm sep},*}\nu)}\)
\cite[Thm.~1.9.1]{casselman-cely-hales}. Write \(P_{H'}\) and
\(P_\nu\) for the Weyl length polynomials of \(H'\) and \(Z_{H'}(\nu)\).
The gauge flag count is
\(q^{d_{H'}(\nu)}P_{H'}(z^2)/P_\nu(z^2)\).
Counting the smooth bundle over \(G_{\rm sep}/H'\) with our
volume normalization gives integral mass \(q^{\dim H'}/|H'(\mathbb F_q)|\).
Multiplying this mass by the ratio of length polynomials gives
\((1-z^2)^{-\operatorname{rk}H'}/P_\nu(z^2)=h_\nu(z)\), by the
split flag count. Collecting the powers of \(z\) gives the Cartan
series of the vacuum on \(\widetilde X\),
\[
 m^{\rm sep}_{\widetilde\lambda}(z)=
 \sum_{\nu}z^{e_{\rm red}(\nu)}
      K^{\check G_{\rm sep}}_{\widetilde\lambda,\theta_{\rm sep}(\nu)}(z^2)
      \,h_\nu(z).
\]
The sum runs over dominant gauge cocharacters and the polynomial
is zero outside the integral Schubert order. Both the integral and
this series are analytic near \(z=0\). For a fixed test the
Schubert bound leaves finitely many charges and the denominators
have constant term one. Their equality at the residue sizes of
the chosen tower gives equality of every coefficient.
By character orthogonality the signed multiset in the integral
is the torus character of \(A_{\widetilde X}^1\), since it is
invariant under negation. The coefficient of \(z^j\) in the same
product is then the character of \(\Sym^j(A_{\widetilde X}^1)\).

\emph{Restriction of each graded multiplicity.}
The projection \(\pi_{G,*}\) identifies the Weyl groups, the integral
coroot lattices and their positive coroot monoids. Indeed the roots
and simple coroots correspond individually under a central torus
extension. On the full cocharacter lattices the kernel is
\(X_*(S_{\rm sep})\), and
\(\pi_{G,*}\theta_{\rm sep}(\nu)=\theta_{\rm gr}(\nu)\).
Fix a dominant graph label \(\lambda_{\rm gr}\). A charge can
contribute only when \(c=\lambda_{\rm gr}-\theta_{\rm gr}(\nu)\)
is a nonnegative integral sum of simple coroots. Lift this sum,
with its coefficients, to \(\widetilde c\) for \(G_{\rm sep}\).
Then \(\theta_{\rm sep}(\nu)+\widetilde c\) is the unique lift
of \(\lambda_{\rm gr}\) above \(\theta_{\rm sep}(\nu)\) in the
integral Schubert order. It is dominant because its simple root
pairings are those of \(\lambda_{\rm gr}\). In the alternating
formula for \(K\), every Weyl difference and every partition into
positive coroots agree under this lattice isomorphism. Hence the
weight polynomial at this lift is exactly
\(K^{\check G_{\rm gr}}_{\lambda_{\rm gr},\theta_{\rm gr}(\nu)}\).
Together with the common defect and Levi series this gives
\[
 m^{\rm gr}_{\lambda_{\rm gr}}(z)=
 \sum_{\substack{\widetilde\lambda\ {\rm dominant}\\
                  \pi_{G,*}\widetilde\lambda=\lambda_{\rm gr}}}
                  m^{\rm sep}_{\widetilde\lambda}(z),
\]
where the left side is the multiplicity in \(A_{X_{\rm gr}}\).
In every bounded degree these sums are finite. The defect is a
nonnegative rational piecewise-linear homogeneous function,
strictly positive on nonzero integral charges. A nonzero zero
face would contain a nonzero integral ray, so bounding the defect
bounds the charges. For each charge the degree bound also bounds
the length of every root partition.

Under the dual inclusion \(\check G_{\rm gr}\subset\check G_{\rm sep}\)
an irreducible of highest weight \(\widetilde\lambda\) restricts
to the irreducible of highest weight \(\pi_{G,*}\widetilde\lambda\),
since the groups have the same derived subgroup. The displayed
sum is therefore restriction of the graded character from the
torsor to the graph. Restriction commutes with symmetric powers,
so \(\mathrm{ch}\,A_{X_{\rm gr}}^j=
\mathrm{ch}\,\Sym^j(A_{X_{\rm gr}}^1)\) for every \(j\).

\emph{Forgetting the abelianization label.}
The graph has dual group \(K_0\times\check C_{\rm ab}\). In the
convention that tests maps from \(T_V\star\arcobj\) to the arc,
its dominant label at \(\nu\) is
\(\theta_{\rm gr}(\nu)=(\theta'(\nu),q_{{\rm ab},*}\nu)\), with
\(\theta'(\nu)=(i'_*\nu)^{G',+}\). The central weights occurring
in degree one are exactly the \(q_{{\rm ab},*}\nu\) with
\(e_{\rm red}(\nu)=1\). Indeed both the weight polynomial and the
Levi series add only even degrees, and the constant term of the
polynomial is one precisely at the open label. Every dominant
\(\nu\) contributes at its own open label in degree \(e_{\rm red}(\nu)\),
since \(K_{\theta_{\rm gr}(\nu),\theta_{\rm gr}(\nu)}=1\).
The symmetric-power character identity puts \(q_{{\rm ab},*}\nu\)
in the subgroup generated by the degree-one weights. The kernel
of \(T_{H'}\to C_{\rm ab}\) on a maximal gauge torus is a maximal
torus of \([H',H']\). It is connected, so
\(X_*(T_{H'})\to X_*(C_{\rm ab})\) is onto. Taking a dominant
representative preserves the abelianization.
The degree-one weights therefore generate this entire lattice.
For a defect-one \(\nu\), positivity of the shifted defect at
\(\nu\) and \(-\nu\) gives \(-1<\ell(\nu)<1\).
The character \(\ell\) is integral and factors through \(C_{\rm ab}\),
so it vanishes on these generators and hence on all charges.

For a test \((\lambda,\delta)\) on \(K_0\times\check C_{\rm ab}\),
the weight polynomial in the graph calculation is
\[
 K^{\check G_{\rm gr}}_{(\lambda,\delta),\theta_{\rm gr}(\nu)}(z^2)
  =\mathbf1_{\delta=q_{{\rm ab},*}\nu}\,
      K^{K_0}_{\lambda,\theta'(\nu)}(z^2),
\]
because every root has zero central coordinate. Summing over all
\(\delta\) counts the term of each \(\nu\) once, with its original
Levi \(Z_{H'}(\nu)\) and exponent \(e_{\rm red}(\nu)+\ell(\nu)
=e_{\rm red}(\nu)\). This is precisely the series \(B_{\rm red}(z)\)
of the reduced bundle. Thus \(\mathrm{ch}_z B_0|_{K_0}=B_{\rm red}(z)\)
identifies its degree-one term with \(E_1|_{K_0}\) and its
degree-\(j\) term with the character of \(\Sym^j(E_1|_{K_0})\).
Evaluation at the identity gives
\[
 \sum_{j\ge0}\dim B_{0,j}\,z^j=(1-z)^{-\dim E_1}.
\]
\emph{Finite type and the Whittaker form.}
For \(K=H,T_H\), write \(C_K=C_{K,W|_K}\), and let \(U_K\) be its
contracted product with the spatial Whittaker torsor over the regular
moment locus, as in the proof of Lemma~\ref{lem:mixed-cartan}.
Write \(Z_K=\operatorname{Spec}\Gamma(U_K,\mathcal O)\). The cover
\(P\times C_K\to U_K\) is smooth surjective with the regular
centralizer as its group. Thus \(U_K\) is normal and integral, and
its ring of functions is integrally closed. It is affine over the
regular spatial covectors after including the finite map of quotient
bases. Over each principal open of those covectors the affinization
recovers this same affine scheme, by localization of sections.
Consequently \(U_K\) is the open of \(Z_K\) over regular covectors.

Here finite generation concerns \emph{all} functions on \(U_K\).
For \(T=T_H\), put \(S=\mathbb C[\mathfrak t]\) and
\(\Lambda_T=X_*(T)\). Write \(A_{\rm pure}\) for the pure spatial
transfer of \(T\hookrightarrow G\), \(A_{\rm tor}\) for the BFN
algebra of the finite \(T\)-module \(W|_T\), and \(B\) for the mixed
transfer on \(\mathrm{Gr}_T\). Both groups of the pure homomorphism
are connected reductive. Its shriek transfer of \(R_G\) is exactly
the regular-centralizer section ring used above, so
Proposition~\ref{prop:input-hom-transfer-finite-generation} gives
finite generation, also when \(\mathfrak t\) lies in an ambient
root wall \cite[Thm.~2.1.2(ii), (2.1.4)]{ginzburg-purity}.
The pure summands are the sections of the character lines of the
\(T^\vee\)-torsor. In charge \(\lambda\) the torus lattice
intersection gives \((A_{\rm tor})_\lambda=S r_\lambda\). In
convolution the pure character lines multiply, and the two vector
lattices contribute the Euler factor of the toral BFN product
\cite[Thm.~4.1 and (4.2)]{bfn-coulomb}. Consequently
\[
 B_\lambda=(A_{\rm pure})_\lambda\otimes_S S r_\lambda,\qquad
 B=(A_{\rm pure}\otimes_S A_{\rm tor})^{T^\vee},
\]
where the torus takes the difference of the charges. In each
closed sign chamber of the matter weights the Euler factor is
one. The finitely generated lattice monoids of these rational
cones therefore generate \(A_{\rm tor}\) over \(S\), and torus
invariants give finite generation of \(B\). For the closed dominant
chamber \(\Lambda_T^+\) take invariants once more:
\[
  \bigoplus_{\lambda\in\Lambda_T^+}B_\lambda
     =\bigl(B\otimes\mathbb C[\Lambda_T^+]\bigr)^{T^\vee}.
\]
The two charges again have opposite signs. Gordan's lemma applies
to the whole chamber including its central lineality, so this
dominant algebra is finitely generated.

For \(H\), the coefficient on its Grassmannian is the graph
shriek restriction of the exterior product of the branch sheaf
and \(R_G\). The costalk purity established above is preserved
here: on smooth orbits the pullback of a lisse summand has the
shift by twice the relative dimension and the matching Tate twist.
Restriction to the gauge torus gives the same lattice intersections
and the same multiplication, since forgetting the middle arc
commutes with restriction of frames. Thus the coefficient is a
commutative convolution ind-ring with a \(!\)-pure lift, its orbit
costalks geometrically constant of weight \(j\) in degree \(j\),
and its torus restriction is the ring \(B\) just computed.
Proposition~\ref{prop:input-mixed-dominant-generation} now gives
finite generation of its \(H(\cO)\)-cohomology
\cite[Prop.~6.2.1]{ginzburg-purity}. One can also see why
stabilizers along chamber faces preserve finiteness. In the
dominant algebra the spaces \(B_\lambda^{(W_H)_\lambda}\) form
a subalgebra, since the stabilizer of a sum of dominant charges is
the intersection of their stabilizers. Every homogeneous
\(b\in B_\lambda\) satisfies its orbit polynomial for
\((W_H)_\lambda\). Its coefficient in degree \(i\lambda\) is
invariant under \((W_H)_{i\lambda}=(W_H)_\lambda\) for \(i>0\).
Thus the dominant algebra is finite over this subalgebra, which
is finitely generated by the Artin--Tate lemma. One can apply the criterion
on \(Z(G)^\circ\times G_{\rm der}^{\rm sc}\) with the connected
preimage of \(H\), where all ambient Schubert dimensions and
costalks have even parity. Under the finite central isogeny the
restricted component lattice has finite index. Taking finite
character invariants selects common components, and adjoining the
remaining components is an integral extension: the power of a
homogeneous element of order \(n\) in the quotient grading lies
in the common part. On function fields the extension is finite,
as is seen on the ordered generic torus. Finite normalization of
a finitely generated domain then gives finite type downstairs.
This proves that \(Z_H\) and \(Z_T\) are normal affine varieties.

The complement of \(U_K\) in its own affinization has codimension
at least two. Indeed, if it contained a prime divisor \(E\),
the divisorial module \(\mathcal O_{Z_K}(E)\) on the normal affine
variety would have a global section with a simple pole at the
generic point of \(E\), since its stalk there generates the inverse
maximal ideal. This would be a function on \(U_K\) outside its
ring of global functions. Normality also gives codimension at
least two for the singular locus of \(U_K\).

For the torus, list its nonzero
matter weights \(w_1,\ldots,w_m\), with multiplicities. Over the
ordered Cartan take the equations \(u_iv_i=w_i(t)\), \(t\in\mathfrak t\). They give, up
to a vector factor, the zero moment fiber of the connected kernel
of \(\Gm^m\to T_\Lambda\) with columns \(w_i\). On the stratum with
zero coordinates indexed by \(I\), a stabilizer of dimension
\(h>0\) gives \(h=|I|-\operatorname{rk}(w_i:i\in I)<|I|\).
Thus the torus module is faithful and \(1\)-modular. Its zero moment fiber
is a complete intersection with rational singularities, hence canonical
\cite[Remark~1.1 and Lemma~2.2]{herbig-schwarz-seaton-torus}.
Pull these equations back along the spatial adjoint quotient. The
resulting complete intersection is normal, since regular spatial
covectors form a smooth family over the weight equations and have
complement of codimension at least two in each adjoint fiber. The
pullback of the ordered Grothendieck resolution is proper and is an isomorphism over
these covectors \cite[Lemma~3.5.3]{riche-kostant}. Its source is an
affine bundle over the flag variety times the weight equations,
modeled on the cotangent bundle of the flag variety. Hence it is
canonical, and both canonical bundles are trivial. Their
trivializations differ on the regular open by a unit, which extends
across codimension two. This proves crepancy and canonicity downstairs.

The pure Whittaker torus torsor on the regular open now gives
one Weil divisor per basis character by taking the closure of its
line divisor. Its algebra of functions is their multisection
algebra, by the height-one criterion. It has klt-type singularities
\cite[Thm.~1.4 and Lemma~2.15]{braun-moraga-cox}.
Quotient by \(\Gm^m\), with opposite scalings on \(u_i,v_i\) and
inverse translation through the weights on the torsor. In character
\(\lambda\) the invariant monomial uses \(u_i\) or \(v_i\) with
exponent \(|\langle\lambda,w_i\rangle|\) according to its sign.
Its multiplication is exactly torus convolution
\cite[Thm.~4.1 and (4.2)]{bfn-coulomb}. Rational singularities pass
to this reductive quotient \cite[Thm.~1.1(1)]{greb-rational-quotients}.
We construct the comparison morphism before using rationality.
For \(q:\mathfrak t\to\mathfrak t/W_H\), proper pushforward of
torus triples gives \(l:q^*C_H\to C_T\), an isomorphism away
from gauge roots and nonzero matter weights
\cite[Lemmas~5.10, 5.17 and (5.20)]{bfn-coulomb}. Evaluation at
the ordered cameral point gives \(q^*J_{\check H}\to T^\vee\).
Its composite with the spatial centralizer homomorphism is the
map for \(T\to G\), since restriction of cameral functions composes
also over ramification \cite[Prop.~5.4.1 and (5.4.3)]{ginzburg-purity}.
On the open of the zero-section comparison, \(l\) intertwines the
two centralizer actions: pushforward and restriction of the
modification bundle commute with the two cap actions by the
projection formula. The gauge branch is flat over its Cartan
quotient: its spherical Schubert filtration has free
\(H^*(BH)\)-subquotients. In charge \(\nu\) the oriented
matter costalk gives the degree shift of \(H^*(BZ_H(\nu))\),
free over \(H^*(BH)\) by the even flag cells of \(H/Z_H(\nu)\)
up to homotopy. The bounded filtrations split as modules,
and their filtered union is flat \cite[Lemma~5.3]{bfn-coulomb}.
Flat base change and smoothness of the centralizers therefore
make the domain of the equivariance identity flat over \(\mathfrak t\).
Both sides are regular, so the identity holds over
the walls. Contracting \(l\) with the identity of the Whittaker
torsor gives \(U_H\times_{\mathfrak t/W_H}\mathfrak t\to U_T\).
The invariant functions of this finite base change are exactly
those of \(U_H\), by the Reynolds projection onto
\(\mathbb C[\mathfrak t]^{W_H}\) as a module over that ring.
Taking global functions gives a morphism \(Z_H\to Z_T/W_H\),
birational by the ordered open.

For \(K=H\) and \(K=T_H\) the group is connected reductive and
the gauge matter is \(W|_K\oplus(W|_K)^*\), the cotangent of a
finite-dimensional algebraic module. The loop-rotation bracket
on \(C_K\) therefore has a symplectic inverse on its entire smooth
locus by Proposition~\ref{prop:input-mixed-gauge-smooth-locus},
including above root and matter hyperplanes
\cite[Prop.~6.15]{bfn-coulomb}. On
\(\mathrm{Wh}_P\times(C_K)_{\rm sm}\) restrict the product
symplectic form to the equal-moment locus with the sign of
antidiagonal reduction.
Its pullbacks to the smooth torsor relation agree on the dense
zero-section chart, hence everywhere by smoothness of the
relation. The closed form descends to \((U_K)_{\rm sm}\).
The \(\operatorname{rk}P\) equations Poisson-commute and have
independent differentials since \(\mathrm{Wh}_P\to\pLie^*//P\)
is smooth. Their Hamiltonian fields span the kernel of the
restricted form, so the kernel equals the vertical tangent of
this same dimension. The descended form is symplectic. Across
the codimension-two complement in \((Z_K)_{\rm sm}\) it extends
by reflexivity, stays closed by density and stays nondegenerate
since a zero of its top power would give a divisor. Denote this
Whittaker form by \(\omega_K\).

For \(T\), rationality proved above and the symplectic volume
give symplectic singularities \cite[Thm.~6]{namikawa-extension}.
On the ordered zero-section chart the common input is the
cotangent torus with primitive \(\langle t,z^{-1}dz\rangle\)
in additive and multiplicative coordinates. Simultaneous Weyl
action preserves this primitive, and the spatial factor and its
form are the same on both sides \cite[Prop.~5.19 and Cor.~5.21]{bfn-coulomb}.
Thus each Weyl element preserves \(\omega_T\) by density, and
the finite quotient has symplectic singularities
\cite[proof of Thm.~1.1, citing Beauville, Prop.~2.4]{bellamy-coulomb}.
The birational morphism above is Poisson for the two Whittaker
brackets because the bracket identity on the ordered chart
extends to all functions in the normal domains. Since \(\omega_H\) is
nondegenerate throughout the smooth source, the generically
\'etale Poisson pullback theorem applies \cite[Lemma~2.1]{bellamy-coulomb}.
In particular \(Z_H\) has rational singularities.

\emph{Nondegeneracy for rotation.}
On this underlying affine variety let \(\pi\) be the bivector
from rotating the modifications. For every \(u\in\pLie\), the
two brackets give the same vector field from the spatial moment
\(\mu_u\). The Whittaker frame gives left translation. For rotation
the finite-label commutator on the mixed arc proved above gives
the same infinitesimal action, with the oriented rotation class.
Use the convention \(\{\mu_u,-\}=d\rho(u)\) in both formulas.
On the dense ordered chart the tangent \(L\) of a spatial orbit
is coisotropic for \(\omega_H\). Indeed the gauge torus has rank
\(r=\operatorname{rk}H\), the spatial centralizer has rank
\(g=\operatorname{rk}P\), and the map to the input torus has rank
\(r\), by its differential dual to the inclusion of Cartans.
The orbit has stabilizer dimension \(g-r\) and codimension \(r\)
in the frame quotient \(P\times^{J_P} C_H\). The radical of the
orbit form has dimension \(g-(g-r)=r\), by regularity of the
spatial covector and the moment identity. Thus \(L^\perp\subset L\).
Now \(\pi-\omega_H^{-1}\) kills the moment differentials
\(\omega_H^\flat L\). By skew symmetry its image lies in
\(L^\perp\). The endomorphism
\((\pi-\omega_H^{-1})^\sharp\omega_H^\flat\) therefore squares to
zero. In the pencil joining the two bivectors the determinant
ratio is identically one. The top exterior power ratio is a
polynomial with this square and value one at the Whittaker end.
The two top bivectors agree on the chart, hence on the whole smooth
locus. This proves nondegeneracy for the actual rotation bracket.

Locally in an \'etale frame of \(P/D\), the splitting by the
coordinates \(q_i,p_i\) above expresses the variety as a product
of the base, the free momentum coordinates and \(\operatorname{Spec}B_0\).
Rationality descends to the last factor by smooth base change for
a resolution. In the rotation bracket matrix the base--momentum
block is invertible, and the base--base and base--centralizer
blocks vanish. Expansion in the base rows and columns thus gives
nondegeneracy on the whole smooth transverse locus. Its symplectic
volume of the prescribed grading trivializes the reflexive
canonical sheaf. Rationality and the extension theorem now give
symplectic singularities for this weight-two transverse form
\cite[Thms.~4 and 6]{namikawa-extension}.

\emph{The minimizing grading.}
Write \(b=\dim\operatorname{Spec}B_0\) and suppose \(b>0\).
Let \(L_0\) be the identity component of the subgroup of the
modification-component torus fixing \(R=A_X^0\) pointwise.
For the actual bracket put \(C=\{a\in A_X:\{a,R\}=0\}\).
The full unit-label space is
\[
 (A_X^2)^P=H^2(BH)=X^*(H)\otimes_{\mathbb Z}\mathbb C .
\]
Indeed the unit Hecke translate tests the arc against itself.
Scalar contraction of the vector lattice followed by contraction
of the positive jets retracts the arc stack \([W(\cO)/H(\cO)]\)
to \(BH\). Restriction to a maximal torus identifies degree two
with the Weyl-invariant linear forms. For a character \(\chi\)
let \(c_\chi\) be its endpoint Chern class. On a modification of
charge \(\nu\) the two endpoint lines differ by
\(t^{\langle\chi,\nu\rangle}\) times an integral unit. In the
rotating correspondence, insertion on the two sides of an arrow
pulls back these respective lines. Their Chern-class difference
is \(\langle\chi,\nu\rangle\) times the rotation parameter.
Taking the divided commutator gives the infinitesimal charge
action on every summand. In particular \((C^2)^P\) consists of
exactly those \(c_\chi\), with complex linear combinations, that
annihilate all the charges of \(R\). These are \(\operatorname{Lie}L_0\).
Homogeneous descent of \(C\) over \(P/D\) and evaluation at \(1D\)
identify \((C^2)^P=(B_{0,2})^D\), where \(B_{0,2}\) is the
degree-two component of \(B_0\). Thus every invariant quadratic
Hamiltonian on the fiber comes from \(L_0\). Its field fixes
all spatial moments, by \(P\)-invariance of its Hamiltonian.

The image of \(D\times L_0\) is connected reductive, commutes
with the contracting grading and preserves the symplectic form.
Use the symplectic realization of the minimizing torus in the
graded automorphism group preserving the form line: a maximal
torus containing \(L_0\) and the grading in a common maximal
reductive subgroup is good, and the symplectic common-torus
realization preserves that line \cite[Thm.~6.2]{xu-zhuang-forms}.
Lemma~\ref{lem:homogeneous-equivariant-minimizer} gives a minimizing
Reeb torus commuting with the image of \(D\times L_0\) and the grading. After subtracting its form-scaling multiple of the
grading field, a minimizing vector field contracts the symplectic
form to a closed one-form of weight two. Half its contraction
with Euler is a \(D\)-invariant quadratic primitive on the smooth
locus, extending by normality. Its Hamiltonian field belongs to
\(\operatorname{Lie}L_0\) by the unit calculation. The canonical
generator \(\omega^{b/2}\), for the residual form \(\omega\), has
Euler weight \(b\) and \(L_0\)-weight zero. At discrepancy \(b\)
the minimizing vector is therefore Euler plus a component vector
\(v\in X_*(L_0)_{\mathbb R}\).
Every transverse graded piece has equal dimensions at
opposite component charges. Indeed opposition in the Cartan formula
duals the ambient type and negates the charge. Under homogeneous
descent evaluate the resulting equal character integrals at the
identity by approximating the point mass there with powers of
\((1+\operatorname{Re}(\operatorname{tr}U)/\dim U)/2\) for a faithful
unitary \(P\)-representation \(U\). The cotangent coordinates have
zero component charge, so removing their symmetric powers preserves
the equality on the transverse pieces. Euler minus \(v\) thus has
the same positive weights with multiplicities, the same discrepancy
and the same volume as Euler plus \(v\). Uniqueness forces \(v=0\)
on all occupied weights.

The pole order at one in the Hilbert series of the positively graded
finite-type algebra is its dimension. Hence \(\dim E_1=b\) and
the leading Hilbert coefficient gives multiplicity one for
this grading valuation. Its normalized volume is therefore \(b^b\).
The equality criterion for a klt vertex makes it smooth
\cite[Thm.~1.6]{liu-xu-cubics}. Its \(b\) linear functions are
independent modulo the square of its homogeneous maximal ideal.
They freely generate by graded Nakayama and dimension. The
bracket is their nondegenerate constant alternating pairing, since
their differentials span at the smooth vertex. For \(b=0\) the
graded domain is the constants. Restoring the cotangent coordinates
along the smooth orbit gives
\[
 P\times^D\{(\xi,u)\in\pLie^*\times E_1^*:
                    \xi|_{\mathfrak d}=\mu_{E_1^*}(u)\}.
\]
Indeed after pulling back to the \(P\)-frame, the linear functions
paired with base translations are the free covectors in
\(\mathfrak d^\perp\). The remaining linear Hamiltonians restrict
to the quadratic stabilizer moment on the transverse factor. This
description fixes their values also at the origin. Once \(E_1^*\)
has been identified with \(S_X\), Theorem~\ref{thm:coefficient} identifies
the two forms and the displayed induction gives the marking.
For the intermediate graphs below the gauge Cartan meets the
regular semisimple spatial locus. In a classical defining block
one can take distinct torus entries, avoiding inverse pairs except
those imposed by its form. The exceptional and half-spin inclusions
have full semisimple rank in their respective blocks. On this open
the stabilizer is the kernel of \(T_P\to T_\Lambda\), which is
connected since it is dual to the inclusion of a subtorus.
Over an ordered parameter the orbit is
\(P\times^{T_P}T_\Lambda\), so its codimension is \(\operatorname{rk}H\).
The radical of its restricted symplectic form is the tangent to
the \(T_P\)-orbit in the moment fiber and has that same
dimension. The general orbit is therefore coisotropic. In particular
the construction gives these properties also on the intermediate graphs.

\subsection{The linear and exceptional entries}

\emph{The balanced blocks.}
For row~1 use \(\mathrm{GL}_{u+v}\times\Gm\) with gauge
\((a,b)\mapsto(\operatorname{diag}(a,b),\det b)\) and fiber \(b\).
The map from the reference on the simply connected cover is
\((g,f,t)\mapsto(tg,ft^v)\), with kernel
\((\zeta I,\zeta^v,\zeta^{-1})\), \(\zeta^{u+v}=1\).
The inverse-right character is the inverse exterior coordinate.
For row~3 use \(\mathrm{GL}_{m+1}\times\mathrm{GL}_n\), with gauge
\((a,b)\mapsto(\operatorname{diag}(a,1),b)\) and fiber \(T\mapsto aTb^{-1}\).
The map on the cover is \((g,h,f,t)\mapsto(fg,(f/t)h)\). Its kernel
is \((\zeta I,\theta I,\zeta^{-1},\zeta^{-1}\theta)\),
\(\zeta^{m+1}=\theta^n=1\). Its volume character is
\(\det_{m+1}^{-n}\det_n^m\). In both models preserving flags and a
fiber vector amounts to affine linear conditions before imposing
invertibility. The nonempty open invertible locus is connected.

Take lists \(x,y\) of lengths \(u,v\) in row~1 and \(n,m\) in row~3,
and put \(d=\#y-\#x\). The defect in either case is
\[
 \sum_{i,j}|x_i-y_j|-\sum_{i<i'}|x_i-x_{i'}|
             -\sum_{j<j'}|y_j-y_{j'}|+\sum_j|y_j|.
\]
At a positive or negative threshold let \(i,j\) count entries farther
from zero in its direction. Counting separated pairs at that threshold
gives integrand \((i-j)^2+d(i-j)+j\). It is nonnegative for
\(-1\le d\le2\). At \(d=2\) it is \((i-j)(i-j+1)+i\).
In the two middle strips its only zero has \(i=j=0\). At \(d=-1\)
one has \(j=0,i\le1\), and at \(d=2\) one has \(i=0,j\le1\).
Thus the base is a point in the middle, and at the two ends the
only moving factor has zero labels \((a,0,\ldots,0,-b)\), \(a,b\ge0\).
These are the monomials in the two extremal coordinates on normalized
vector-covector pairs. Their stabilizer is the block fixing one slot.
In row~1 at \(d=2\) one can record \(\det a=\det_{u+v}/\det b\) to
read these labels. This integral coordinate change also transports
the volume. The preceding trivial-Arthur calculation applies.

\emph{The two-block vector away from the balanced strip.}
Set \(k=\min(u,v)\), \(\delta=\mathbf1_{v>u}\),
\(\dim K=2k+\delta\), \(\dim T=u+v-\dim K\). An open flag first
uses the \(k\) sums \(a_i+b_i\) of paired basis vectors, then the
unpaired block, then the differences in reverse order. The marked
vector fixes every paired scalar and, if \(v>u\), the last vector of
the unpaired flag. The integral lattice has independent active
coordinates and exterior coordinate \(j\), and every unused coordinate
equals \(-\delta j\). To determine the little Weyl group, write the
primal body with diagonal blocks \(0,zy-sI_v\), crossings \(U,V\),
marked vector \(z\) and covector \(y\). Put \(D_0(w)=\prod(w-x_i)\)
for the nonzero eigenvalues of \(VU\), \(h_i=y_i z_i\) on their
lines, \(H_0(w)=\sum h_iD_0(w)/(w-x_i)\), and \(w=x(x+s)\).
After removing the unused roots the spatial polynomial is
\[
 D_0(w)-xH_0(w)\quad(\delta=0),\qquad
 (x+s-h_0)D_0(w)-wH_0(w)\quad(\delta=1),
\]
where \(h_0\) is the residual contraction. These formulas follow by
expanding the rank-one determinant. In the basis \(1,x\) over
\(\mathbb C[w]\) one recovers \(D_0,H_0\), and \(h_0\) by evaluation
at zero in the second formula. The residual scalars and the general
linear group on the unused space are transitive at fixed nonzero
contractions. Thus the field is the symmetric field of all active
slots, giving the full symmetric little Weyl group by the cotangent
quotient \cite[\S4.2]{bzsv}. The adapted group acts by
\((a,t)\mapsto(a\oplus t^{-\delta}I_T,t)\). The passive Levi supplies
the principal string on \(T\).

\emph{The line parabolic and the determinant frame.}
Outside the balanced strip \(u-v\ge2\) or \(v-u\ge3\), with
\(u\ge1,\ v\ge2\). Project the nonzero marked vector to its line.
The base is the \(\SL_{u+v}\)-space of a decomposition and a
line in its \(v\)-block, with stabilizer the last-line parabolic
of \(\mathrm S(\mathrm{GL}_u\times\mathrm{GL}_v)\).
The fiber in the effective model records a nonzero vector on this
line and a determinant frame. The two central scalars act
transitively on this two-torus fiber. Every Borel-stable prime on
the nonzero-vector locus therefore descends, and smooth pullback
with integral fibers preserves its order and its simple movers.
The zero section has codimension \(v\ge2\).

Use the color labels of Proposition~\ref{prop:mixed-line-parabolic-movers}
for the upper triangular Borel. The shared index of \(C_i,H_i\)
is \(N-i\), where \(N=u+v\), and that of \(H_i,C_{i+1}\) is \(i\).
For \(u>v\) the chain consists of \(C_i,H_i\) for
\(1\le i<k\), followed by \(Z\) at index \(k-1\). For \(v>u\)
the same pairs are followed by \(C_k,B\), sharing \(N-k=v\).
When \(u=1\) the entire chain is \(C_1,B\), two distinct colors
of the same left weight \(\omega_v\). Indeed in this case the four
colors have mover indices \(1,v,v,v-1\). In the first block order
\(A,B\) are isolated, and in the second \(A,Z\) are isolated.
The list exhausts the colors, so the chain accounts for every split
pair \cite[Prop.~5.2, Table~2, App.~B.2.1--B.2.3 and B.2.5]{pezzini2023}.

Here the central coordinate of the first order matters. Write \(L_i,R_i\)
for the \(i\)-th slots from the left and right, and \(J\) for the lift
of exterior weight one with zero active entries. For the first \(i\)
flag columns \(F_i\) and the projection \(P_v\) to the marked block,
use the two determinants
\[
 \frac{\det[F_{N-i},P_vF_i]}{\det F_N},\qquad
 \frac{\det[F_{N-i},P_vF_{i-1},z]}{\det F_N}.
\]
On the paired flag the first is nonzero, and the second is a nonzero
multiple of the \(i\)-th marked coordinate. Their weights are
\(\sum_{j\le i}(L_j-R_j)\) and \(\sum_{j<i}L_j-\sum_{j\le i}R_j\).
At the first coordinate divisor \(C_1\) these equations have order
zero in the first family and \(\mathbf1_{i=1}\) in the second.
Subtracting their weights thus gives order \(-1\) on \(L_1,R_1\)
and zero on the other paired slots. The exterior-frame multiples of
\(\det(P_vF_v)\) and \(\det[P_vF_{v-1},z]\) are both generically
units there: the vector determinant tests the last paired
coordinate for \(u>v\), and the last unpaired one for \(v>u\).
For \(u>v\) the first determinant has weight \(\sum_{i\le k}L_i-J\).
For \(v>u\) the second has that weight and the first has the
additional summand \(R_{k+1}\). Hence the order on \(J\) is
\(-1\), and the extra active slot, when present, has order zero.
The full first order is \(-L_1^\vee-R_1^\vee-J^\vee\).
Adjacent orders obey \(b'=-s_\alpha b\). The active Weyl group
permutes all slots, and the two parities of the chain give this
orbit and its opposite once each. The color rule of
Theorem~\ref{thm:coefficient} therefore gives
\(T^*(t\otimes\bigwedge^2K)\), with respective central weights
\(-1\) and \(1\).

For skew tensors \(V,L\) on \(K\) set \(A=VL\). Write \(f,e\)
for the lowering and raising operators on the tail, with lowering
subdiagonal one. If \(S=f+\sum s_j e^j\), the full neutral moment in
its frame is
\[
 B=\begin{pmatrix}A&b t_h^*\\t_1 d&S\end{pmatrix},\qquad
 z_{\rm ext}=\tfrac12\operatorname{tr}A+\delta\operatorname{tr}S,
 \qquad h=\dim T .
\]
The skew pencil on the image of a maximal-rank \(V\) gives
\(\det(x-A)=x^\delta p(x)^2\). The coefficients of monic \(p\)
are polynomial by the Newton sums \(\operatorname{tr}(A^i)/2\).
Let \(x_i\) be its generic roots, \(c_i\) the crossing contractions
on their symplectic planes and \(c_0\) the contraction on the extra
line. The complementary tail minor \(t_h^*\operatorname{adj}(x-S)t_1\)
equals one. Consequently \(\det(x-B)=p q\), with
\[
 q=x^\delta p\det(x-S)
       -\sum_i c_i x^\delta p/(x-x_i)-\delta c_0p .
\]
Division recovers the tail polynomial and all the contractions.
The traces of the tail powers recover its coefficients triangularly,
since the coefficient of \(s_j\) in \(\operatorname{tr}S^{j+1}\)
is \((j+1)\operatorname{tr}(f^je^j)\ne0\).
The stabilizer on the distinct two-planes is transitive at prescribed
nonzero contractions and is connected at a general point. The generic
orbit is coisotropic since its invariant field is algebraic over the
spatial invariant field. Normalization gives the polynomial base on
\(p,q\), finite over the coefficients of \(pq,z_{\rm ext}\).
The framed polynomial is \(p\) for \(\delta=0\) and \(q\) for
\(\delta=1\), since its root sum is exactly \(z_{\rm ext}\).

At a framed root zero the two factors of its constant coefficient
are, up to units,
\[
 \operatorname{Pf}(V),\ \operatorname{Pf}(L)\quad(\delta=0),\qquad
 V^{\wedge k}\wedge b,\ L^{\wedge k}\wedge d\quad(\delta=1).
\]
For the odd case the projection to the zero line is the tensor of the
two maximal wedges divided by their contraction, proportional to \(p(0)\).
This gives the factorization even on its zero locus by polynomiality.
The characters of the factors are \(\det(a)t^{k+\delta}\) and its
inverse. With \(p\) simple and nonzero, the contraction on a plane
is submersive unless both crossings vanish. The latter would leave
a two-dimensional eigenspace and hence a nonregular \(B\). In odd
dimension the extra line gives exactly the indicated critical value.
The unframed divisor \(p(0)=0\) in odd dimension stays prime because the
maximal-rank bivectors have complement of codimension three, and over
their orbit the equation is the simple Pfaffian of \(L|_{\operatorname{im}V}\).
An ordered matter wall with orientation-preserving stabilizer would
split this prime into two factors. Its stabilizer here fixes the
selected root coordinate. This excludes a second zero wall. At a
generic framed zero both factors can vanish simultaneously with simple
disjoint spatial eigenvalues, so that the wall occurs. Roots within
each block have the index-two lattice
\((i,j)\mapsto(i+j,i-j)\). The descended pinned fiber is reduced with
one sign component. For the codimension test, choose \(A\) with two
nilpotent strings of sizes \(k,k+\delta\). In even dimension take
\(J_k\oplus J_k^t\) on complementary isotropics. In odd dimension use
\(V=\sum a_i\wedge b_i,\ L=\sum b_{i+1}^*\wedge a_i^*\). With \(S=f\),
the two crossings join the first string through the tail to the
second. This gives one regular nilpotent block over zero. The two
determinants of the gauge extend rationally to the ambient group.
Lemma~\ref{lem:mixed-cartan} gives the asserted marking on every
spatial fiber.

\emph{The rectangular fiber.}
In row~3 write \(d=m-n\). For \(d\ge3\), branching through
\(\mathrm{GL}_m\) interlaces the two highest rows. In the unstarred
large row \(\lambda\) and external row \(\beta\) the inequalities are
\[
 \lambda_1\ge\beta_1\ge\lambda_2\ge\cdots\ge\beta_n\ge
 \lambda_{n+1}\ge0=\lambda_{n+2}=\cdots=\lambda_m\ge\lambda_{m+1}.
\]
The actual large function weight is \(-w_0\lambda\). This follows by
pairing equal Schur functors in the matrix polynomials and applying
the integral restriction rule \cite[Thm.~2.1, (2.2)]{molev2006}.
The consecutive gaps freely generate the monoid. They are prime
orders because on the \(\mathrm{GL}_m\)-torsor a prime is principal and a
power of the ambient determinant removes the character of its equation.
Successive gaps sharing a \(\lambda_i-\lambda_{i+1}\) or a
\(\beta_i-\beta_{i+1}\) give the alternating chain of split colors.
The two end gaps have single movers. Put \(\dim K=n+2,\ \dim T=d-1\),
\(\dim E_0=n\). The missing reflection between the two sides of the
zero slots is seen on the primal cotangent body. Its two matrices are
\(\left(\begin{smallmatrix}UV&b\\c&s\end{smallmatrix}\right),-VU\).
If \(p(x)=\det(x-VU)=\prod_i(x-y_i)\), their invariants after removing
the \(d-1\) zero slots are \(p\) and
\[
 x(x-s)p-k_0p-\sum_i x k_i p/(x-y_i).
\]
The \(k_i\) and \(k_0\) pair the row and column on the eigenlines and
the complement. Evaluating at the \(y_i\) and zero recovers them, and
the trace recovers \(s\). Hence the little Weyl group permutes all
\(n+2\) slots and independently the \(n\) exterior slots. The two
color orbits are those of a sum of one weight on each block and its
negative. Thus \(D=\mathrm{GL}(K)\times\mathrm{GL}(E_0)\),
\(S_X=T^*(K\otimes E_0)\), and the Arthur string is \(T\).

We describe the comparison over singular matrices. The old free
\(\mathrm{GL}_m\)-frame is the consecutive homogeneous graph.
Its gauge sends \(x=(x_i)\) to \(((x,0),x)\) on cocharacters.
Subtracting the two root sums leaves \(\sum_i|x_i|\). Thus the
preserving parabolic is a Borel and the Arthur action is trivial.
The only degree-zero lift is zero, so the adapted group is the
whole product. The two degree-one lifts are the dominant
representatives of a positive and a negative coordinate vector.
Their labels are the two simultaneous defining weights and their
duals. For the stabilizer, choose a basis \(v_1,\ldots,v_m\) of the old
space with upper triangular Borel and write \(e\) for the fixed
extra vector. Take the flag whose \(i\)-space, \(1\le i\le m\),
is spanned by \(e+v_m,\ldots,e+v_{m-i+1}\). If an upper
triangular \(k\) preserves it, \(e+kv_{m-i+1}\) has no components
in the later \(v_j\) and has \(e\)-coefficient one. Thus it equals
\(e+v_{m-i+1}\) for each \(i\). The stabilizer is trivial, and the
dimension of the two Borels is \((m+1)^2\), the dimension of the
homogeneous space. The invariant
Haar volume supplies the eigenvolume. Theorem~\ref{thm:homogeneous}
therefore gives the cotangent tensor. If \(p:(\mathbb C^m)^*\to
\mathbb C^{m+1}\) and \(q\) goes back, the action on \(p\) is
\((g,k)p=gpk^t\). Pairing its differential with \(q\) gives the
endpoint moments \(pq,(qp)^t\) in the trace pairings.
Pair it with the pure rectangular matrix of Theorem~\ref{thm:linear}.
For a free matrix of sizes \(n<m\) its two-ended model has a
\(\mathrm{GL}_m\)-frame and body the slice at a \(d\)-string, with
incoming and outgoing maps the framed matrix and its \(n\)-block
up to based opposition. This follows also from the open full-rank
frame, where the stabilizer fixes \(n\) slots, the unused \(d\) slots give
the principal string, and the rank-drop set has codimension \(d+1\).
Eliminating the middle frame in the composition
\cite[\S4.2, Thm.~4.2]{nakajima-gluing} imposes
\[
 qp=\begin{pmatrix} A & b u_d^*\\ u_1 c & S\end{pmatrix},\qquad
 S=f_d+\sum_{j=0}^{d-1}s_j e_d^j .
\]
The surviving maps are \(pq,A^t\). Here \(u_j\) is the ordered string
basis, \(f_du_j=u_{j+1}\), and \(e_du_{j+1}=j(d-j)u_j\).
For this reverse use the equations are regular even over singular
values. Indeed write \(i=(p u_1,\ldots,p u_{d-1})\) and let \(J\)
have rows \(u_2^*q,\ldots,u_d^*q\). Then \(Ji\) is upper unitriangular.
The projector \(1-i(Ji)^{-1}J\) gives the summand \(K'=\ker J\)
of rank \(n+2\) over every test algebra. Set
\(p u_d=v+i h,\ w=u_1^*q|_{K'}\). The active maps restrict to
\(P_0:E_0^*\to K'\) and \(Q_0:K'\to E_0^*\). Only the equation
\(w v+(S_{11},\ldots,S_{1,d-1})h=S_{1d}\) remains. It determines
\(s_{d-1}\) with invertible constant leading coefficient. Conversely
these formulas recover the original \(p,q\) in any frame of \(K'\).
In particular \(A=Q_0P_0\). They give a smooth incidence of the
expected codimension, so its Koszul equations have no higher homology.

The smaller tail in \(pq\) is \(S'=S_{1:d-1,1:d-1}+h u_{d-1}^*\).
Its subdiagonal is one. The rectangular determinant identity gives
\(\det(x-S)=x\det(x-S')-wv\) by setting the active maps to zero.
The coefficients of \(\det(x-S')\) are consequently triangular
coordinates on \(s_0,\ldots,s_{d-2}\). Conjugation by the ratio of
the Krylov bases at \(u_1\) puts \(S'\) into the principal slice
with the same polynomial. These bases are upper unitriangular, so
the conjugation fixes \(u_1\) and \(u_{d-1}^*\). Change the spatial
frame by its inverse. The resulting body and exterior moment are
\[
 \begin{pmatrix}P_0Q_0&v u_{d-1}^*\\u_1 w&f_{d-1}+\sum_j z_j e_{d-1}^j\end{pmatrix},
 \qquad (Q_0P_0)^t .
\]
The degrees of \(P_0,Q_0\) are one, of \(v,w\) are \(d\), and of
\(z_j\) are \(2j+2\). These follow either from the original string
weights \(2i-d\) on \(p u_i\), or from the triangular formulas. This
gives the desired isomorphism on the entire incidence. For \(d=1,2\)
use the balanced calculation. For \(n\ge m\) attach a square or an
increasing rectangle to the same homogeneous frame. For a square the
determinant prime supplies the defining cotangent pair. For \(n>m\)
the outgoing block is the preceding slice with tail \(n-m\) and
upper left block the old physical moment. This restriction is a free
linear coordinate of the slice, so balancing over the old moment is
exact. The old middle character is the reciprocal of the matrix
volume character. The descended character in all three ranges is
\(\det_{m+1}^{-n}\det_n^m\).

\emph{Rows 4 through 7.}
For the exterior square use the dual wedge convention on the
\(\mathrm{GL}_n\subset\mathrm{GL}_{n+1}\) witness. The open flag is
detected by the Pfaffians of the even prefixes of the skew form,
and by bordering the odd prefixes by the remaining covector.
Nonvanishing gives an integral weight basis, since at an even prefix the
form has zero radical, and at an odd prefix its radical line pairs
nontrivially with the covector. Successive flag shears fixing both
are therefore trivial. If \(x_i\) are the gauge exponents, the defect is
\[
 \sum_i|x_i|+\sum_{i<j}(|x_i+x_j|-|x_i-x_j|)
    =\int_0^\infty
       \left(\sum_i\operatorname{sgn}(x_i)\mathbf1_{|x_i|>t}\right)^2dt .
\]
Its zeros have opposite pairs of entries. Their span has rank
\(q=\lfloor n/2\rfloor\), and the traceless endomorphisms have
one invariant. A full-torus subgroup of \(\mathrm{GL}_{n+1}\) has
general linear blocks, since opposite matrix-unit lines close under
bracket. There are thus two blocks, of sizes \(p=n+1-q,q\). The
alternating prefix colors give a defining cotangent pair of the
\(q\)-block for even \(n\) and of the \(p\)-block for odd \(n\).
The Levi character test keeps the chosen block on adding the determinant
and fiber scalars.

For row~5 opposite flags leave their diagonal torus. A vector with
every coordinate nonzero fixes its diagonal entries, so the maximal
unipotent stabilizer is trivial. The defect on the diagonal
\(\mathrm{GL}_n\) witness is \(\sum|x_i|\). The zero monoid is trivial
and the first layer is the defining representation and its dual for
the tensor of the two ambient factors, by branching at
\(\theta(x)=(x^+,x^+)\) in the corresponding based convention.
For row~6 the even steps of a general symplectic flag split off
perpendicular planes. A vector off the chosen line on each plane kills
its determinant-one Borel stabilizer. In the large linear group the
root sum at \((x_i,-x_i)_i\) is
\(2\sum_{i<j}(|x_i-x_j|+|x_i+x_j|)+2\sum_i|x_i|\).
Twice the symplectic root sum has the same pair terms and last term
\(4\sum_i|x_i|\). The vector restores \(2\sum_i|x_i|\), so the
defect is identically zero and the remaining even shifts give
\(E_1=0\). This also forces the independent coefficient to vanish.

For row~7 choose a general maximal isotropic as the graph of a skew
form on the Siegel space. Its flag splits into symplectic planes with
a line in each and, in odd dimension, a radical line. A general vector
has an off-line component in every plane and a nonzero radical
component when present. This gives trivial flag stabilizer. The
defect is the same integral of the square above. Counting its zeros
in \(\bigwedge^2\) and \(\operatorname{Sym}^2_0\) of the orthogonal
vector gives respectively one and zero because a pair \(1,-1\) is allowed,
whereas a single entry \(2\) is excluded. Thus the commuting algebra
in the vector has dimension two. Its invariant skew operator squares
to a nonzero scalar, since the commuting algebra is semisimple of
dimension two and the only symmetric invariant is the metric. The
two eigenspaces are dual irreducible isotropics. The full torus
and the matrix-unit brackets on each irreducible block give the
Siegel \(\mathrm{GL}_n\), with the exterior torus recording its
determinant. This is a Levi for either choice of the isotropic
component. All four calculations use trivial Arthur on the actual
references, since a unipotent fixing flags and vectors lies in the derived
gauge, so the flag tests pass through their central changes.

\emph{The exceptional vector.}
For row~10 the unit trace-zero octonions form the affine quadric
\(G_2/\SL_3\). Write \(\alpha,\beta\) for the short and long simples.
Over its highest-coordinate open the stabilizer is the Borel of the
long root \(\SL_2\), with its torus \(\ker(2\alpha+\beta)\).
It acts on the fiber as \(2+1\). Nonzero bottom plane and line
coordinates, with the independent scalar, make the open Borel action
free. The base color and the two fiber coordinate colors exhaust
the complement. The long simple moves only the plane color. The
other two form the split short-root pair. The full-support root with
empty passive set is \(\alpha+\beta\)
\cite[Def.~5.1, Table~1 and Prop.~5.4]{knop-schalke}.
Indeed the unit norm forbids all invariant valuations from being
positive on the highest quadric coordinate, so the short simple alone
does not give the valuation cone. The split orders on
\((\alpha,\alpha+\beta)\) are \((1,0)\) and \((1,-1)\), and their
values on the pure scalar are opposite units, as seen on the inverse
line coordinate. The zero section has codimension three. This gives
the long \(\SL_3\times\Gm\) in the dual with \(T^*(\mathbf3\otimes z)\),
up to its normalizer, and volume \(z^{-3}\) on the input.

For \(a\ge b\ge c,\ a+b+c=0\), and scalar exponent \(d\), the defect
is \(\sum_{x=a,b,c}|x+d|-2\min(a,-c)\). Its minimum is \(|b|\) at
\(d=-b\). Its zeros are \((j,0,-j,0)\), giving the monoid of the
dual quadric. At the primitive lift the only residual root direction
is \(b\) and the fixed matter weight is \(b+d\). In this integral
basis the first layer is a plane of scalar charge \(-1\), a line of
charge \(1\), and their duals. Each three-dimensional charged part
therefore restricts nontrivially to the surviving \(\SL_2\). It is
a three or its dual for \(\SL_3\), and the two parts pair. Ambient
opposition normalizes the long \(\SL_3\) and exchanges the two choices.
This gives the marked fiber, including its scalar parity.

\subsection{The four spin entries}

Here a spin weight includes the character of the fiber scalar. This
distinguishes a matter hyperplane from an unshifted root hyperplane.
We use standard area forms for adjoints between planes. Conjugating
the matrices below by the moving frame of Notation~\ref{not:slice}
gives their spatial values.

\emph{The unit vector in dimension eight.}
By triality take \(Q_+\times S_-\), with first half-spin norm one
and \(S_-\) the other eight. If \(\chi_\pm\) are their central signs,
the group is \((\mathrm{Spin}_8\times\Gm)/
\{(z,\chi_-(z)^{-1}):\chi_+(z)=1\}\), with volume \(c^{-8}\).
One may first identify the two unit representatives of the first line.
This is the quotient of the open \(q_+\ne0\) in the pure two-eight
module by its first scalar. It preserves open-orbit colors and
leaves precisely the prime \(q_-=0\). Returning to the unit-vector
form, the lattice is generated by
\((\omega_4,0),(\omega_3,-1),(x_1,-1),(0,-2)\), the two spin
linear weights, their vector product and the surviving norm.
For \(m=i\omega_4+j\omega_3+kx_1\) this is
\(l\equiv j+k\bmod2\) on the plane \(m_2=m_3\), exactly the
central-sign condition. Saturation gives connected open stabilizer.
On the line form use area planes \(A,C,U,E\) and the vector eight
\((A\otimes C)\perp(U\otimes E)\) in derived coordinates.
The roots \(x_1\pm x_4,x_2+x_3\) give the active derived factors, and
the passive root \(x_2-x_3\) acts on \(E\).
In the scalar coordinates of the two norms, setting the first
determinant to one leaves
\[
 \{(a,c,j)\in\SL(A)\times\mathrm{GL}(C)\times\mathrm{GL}(U):
                       \det c=\det j\}.
\]
The surviving prime contributes \(T^*C\). The body variables are
\(T:A\otimes C\to U,\ b\in\mathbb C,\ w\in C,\ l\in C^*\).
On the repeated doublet the string is \(f+be\), on the first four
the moment is \(1\otimes(wl)_0\), and the crossing is \(T\) into the
highest string position with its negative adjoint in the opposite
entry. The scalar moment is \(y=l(w)/2\).

Put \(k_C(v)=\det T(-,v)\). On the dense open \(k_C(w)\ne0\) choose
\(a_0\) with \(\det T(a_0,-)=1\). Transport the sources to \(U\) by
\(T(-,w)\) and \(T(a_0,-)\). The resulting two-dimensional unital
algebra is multiplication in \(\mathbb C[z]/(z^2-\Delta)\), by taking a
trace-zero generator with its area fixed by the first vector.
The three changes of basis have determinants \(1,k_C(w),k_C(w)\).
In this section \(w=1,\ l=(r,K)\). If \(p_i\) are the elementary
symmetric polynomials of the four squared spatial coordinates and
\(\Pi\) their signed Pfaffian (the product of the four coordinates),
expanding the block determinant gives
\[
 p_1=2b+r^2/2,\qquad \Pi=br^2/4+K,\qquad
 p_2-2\Pi=p_1^2/4,\qquad
 p_3=4\Delta+p_3|_{\Delta=0}.
\]
In particular these four free parameters can be recovered polynomially.
Evaluation on this section computes the whole invariant ring by
density. The gauge Cartan is \(\sum x_i=0\), modulo \(S_4\) and
simultaneous negation, with \(y=r/2\). Its invariants are \(e_2,e_4,e_3^2,y\),
where \(e_j\) is elementary symmetric in the \(x_i\), since
\(p_1=-2e_2,\ \Pi=e_4,\ p_3=e_3^2-2e_2e_4\).
The generic stabilizer consists of norm-one multiplications on the
quadratic algebra and is a connected torus. The quotient has dimension
four and the generic spatial centralizer dimension five, giving
coisotropy. At the section origin the lowering matrix is regular of
partition \((7,1)\) since multiplication by the unit and by \(z\), with
\(z^2=0\), joins the two doublets through the four-dimensional block.

Write \(l=(l_0,-)_C\). The matter polynomial has the factorization
\[
 \prod_{i=1}^{4}(y^2-x_i^2)=k_C(w)k_C(l_0)
\]
up to a choice of area signs. It can be checked on the same section
by substituting \(y=r/2\) in the spatial characteristic polynomial.
For fixed nonzero \(w\) its factor is a generic two-by-two determinant.
The omitted \(w=0\) has codimension two. Thus the two factors are
distinct primes of reciprocal primitive determinant characters.
No different prime can split by a semi-invariant of character
\((\det c)^j\) with \(j\ne0\). Division by \(k_C(w)^j\) would give
a rational base function whose orders on these two primes are
\(-j,0\). This is impossible because the two primes over the same
reduced base divisor give identical orders on all base functions. A factor of character zero would
already split the base polynomial. There is also no hidden
splitting after ordering. The polynomial section is a smooth
point over the function field of each divisor, since differentiating the
section gives a right inverse to the quotient differential. If the
pullback polynomial is irreducible, its generic fiber is integral,
so Galois acts transitively on the geometric components. The smooth
rational point belongs to a unique component, which it fixes.
Hence that fiber is geometrically integral. To relate this to the
pinned slice, a toric node \(XY=t\) gives two branches labeled by
the endpoints of its integral order interval. Changes of spatial
frame act through a connected regular centralizer on each orbit,
up to its component group. Over the gauge-regular Cartan these
changes preserve the torus characters, and therefore fix each
endpoint. The only possible exchange on passing to the Weyl
quotient is reversal of the primitive normal. That exchange would
give two geometric components of the body over the divisor, ruled
out by the section. Both spin factors
dominate the wall, where the spatial centralizer is a torus.
For \(B_3\) both \(u_i\) and \(u_i\pm u_j\) are primitive on the
even-sum spin coroot lattice. Half of a short coroot has odd sum and
half of a long coroot has nonintegral entries in the pure derived
lattice. Both root lengths therefore give one reduced pinned component.

\emph{The unit vector in dimension nine.}
Use \(\mathrm{GSpin}_9\) with multiplier \(N=c^2\) and volume \(N^{-4}\).
For a unit vector \(n\) the chosen eight is the selected eigenspace of
Clifford multiplication \(\Gamma(n)\) in the sixteen. The vector
quadratic \((b(v),x)=(v,\Gamma(x)v)\) satisfies \(b(v)=\pm q(v)n\).
Projection to \(v\) is consequently an isomorphism on \(q\ne0\)
with the nonisotropic open in the pure spinor. The extra divisor is
the reduced eight-dimensional-fiber norm cone. On the spin linear
coordinate, the highest vector quadratic and the norm its orders
are \(0,1,1\). These are the values of \(-l/2-m_2\) on the eigenlattice
\(m_2=m_3=m_4\), where \(l\) is the covering scalar exponent.
In the dual \(\mathrm{GSp}_8\) the vector is
\(F\perp(U\otimes\operatorname{Sym}^2\mathbb C^2)\) with \(F,U\) planes.
The subgroup is \(\det(a|_F)=\det(j|_U)\), the open colors contribute
zero and the norm valuation gives \(T^*U\) by cotangent exchange.

Take \((w,l)\in T^*U\), with \(w\in U,\ l\in U^*\),
\(T:F\to U,\ Z\in\mathfrak{sl}(U)\) and \(b\in\mathbb C\).
Set \(s=lw,\ A=\frac23(wl-sI/2),\ d=\det T\). The trace index
of the repeated plane is \(3/2\) in half-vector trace. Thus its
constant part is \(A\), and the scalar moment is \(y=s/2\).
Eliminating the bare plane and the two lower string positions gives
the spatial polynomial
\[
 \det\!\left(t\big[(t-A)^3-4b(t-A)-4Z\big]+dI\right).
\]
Here \(TT^\dagger=dI\). In the basis \(w,Zw\) use
\(w=e_1,\ Z=\left(\begin{smallmatrix}0&-z\\1&0\end{smallmatrix}\right)\),
\(l=(s,L),\ T=\operatorname{diag}(1,d)\) with the matching determinant
on \(F\). This polynomial section gives invariant coordinates
\((s,L,z,d,b)\). Its generic stabilizer is trivial and the generic
orbit has codimension five, the rank of the spatial group. The
constant spatial coefficient is \(d^2\). The \(t^6,t^4,t^2\)
coefficients determine successively \(b,L,z\) at fixed \(s,d\)
with nonzero constant leading coefficients, so this is the oriented
\(D_4\) cover of the \(B_4\) base. At the section origin \(T\)
has rank one, \(Ze_1=e_2\), and the kernel of the spatial matrix
is \(\ker T\) on \(F\), so the moment is regular nilpotent.

If \(Zw=\lambda w\), the displayed determinant has a quartic factor
\[
 t(t-s/3)^3-4bt(t-s/3)-4\lambda t+d.
\]
Its root sum is \(s\) and its root product \(d\). Thus for chirality
\(\epsilon\) one must take \(\Pi=x_1x_2x_3x_4=\epsilon d\).
The product of the eight weights
\(y+\tfrac12\sum\sigma_i x_i\), \(\prod\sigma_i=\epsilon\), pulls back
to a nonzero constant times
\(\det(w,Zw)\det(l_0,Zl_0)\), with area-dual \(l_0\).
Indeed the first factor divides by the quartic, the second follows
by cotangent exchange, and their degrees add to sixteen, the degree
of the product. Each is a linear hyperplane in \(Z\) off the zero
of its vector and hence prime. Their primitive opposite characters,
the smooth section, and the regular semisimple generic spatial
value exclude additional walls by the preceding argument.

\emph{The unit vector in dimension eleven.}
The group is \(\mathrm{GSpin}_{11}\), the gauge is \(\mathrm{GSpin}_{10}\),
and the volume is \(N^{-8}\). The flag stabilizer on the base
quadric is a Borel of \(\mathrm{GSpin}_9\). Restriction of either
half-spin gives its spin sixteen with the same scalar. This gives
the connected open stabilizer and eigenrank four. The semisimple
polarized datum is given by Proposition~\ref{prop:input-mixed-polarized-entries}(1).
In \(P=\mathrm{GSp}_{10}\) the vector is
\((A\otimes\operatorname{Sym}^2\mathbb C^2)\perp B'\) with
\(\dim A=2,\ \dim B'=4\). Rank four and the derived factors
\(\mathrm{Sp}(A),\mathrm{Sp}(B')\) give their full common-multiplier
subgroup. The two copies of the defining four carry opposite odd
scalar weights. To determine their absolute value, let \(\Xi\) be
the eigenlattice. The open Borel orbit has fundamental group
\(\operatorname{Hom}(\Xi,\mathbb Z)\), by its torus quotient and
connected stabilizer. Filling in a prime divisor kills its meridian,
which evaluates every eigenfunction by its order there. Paths and
bounding disks can avoid all subsets of complex codimension two.
Thus quotient by the divisor orders gives \(\pi_1(X)\). In the
adapted torus a spatial central element acts trivially precisely
when these orders all evaluate to one. Indeed the separated colors and
stable-prime pairs test their own orders, and the remaining
one-color orders are restrictions of coroots with trivial central
evaluation. On this bundle \(\pi_1(X)=0\), since the multiplier
identifies \(\pi_1(H)\to\pi_1(G)\) with the identity of \(\mathbb Z\).
The scalar lies in the adapted group and acts trivially on the
coadjoint covectors, so its action on the coefficient is faithful. The two
weights are \(1,-1\), giving \(T^*B'\) on the integral group.

Write \(u,v\in B'\) for the coefficient vector and area-dual covector.
The crossing is \(T:B'\to A\), and the free tail entries are \(b e\)
and \(Y e^2\) for \(Y\in\mathfrak{sl}(A)\). Use the six invariants
\[
 z=(u,v),\quad b,\quad cI=TT^\dagger,\quad h=-\det Y,\quad
 \tau=(Tu,Tv),\quad\gamma=(Tu,YTv).
\]
The four vectors \(u,v,T^\dagger e_1,T^\dagger e_2\) have six free
Gram entries. For any nonzero entry choose its paired vectors first
and realize the remaining two in the complementary plane. These
sections extend across Gram rank two as long as the first entry is
nonzero. The origin of the Gram space has codimension six. Thus
the Gram entries generate the symplectic invariants. For the
remaining \(\mathrm{GL}(A)\) take \(Tu,YTu\) as basis.
The free coefficients are precisely \(h,\tau,\gamma\) in addition
to \(z,b,c\). The generic stabilizer is trivial, and
\(\dim M_X=\dim P+6\), so the general orbit is coisotropic.
In ordinary Cartan degrees the six generators have degrees
\(1,2,4,6,5,8\). Their product is \(1920=|W(B_5)|/2\).
Indeed the intrinsic quotient is the normalization in the invariant
field, hence a quotient of the full Cartan by a subgroup of \(W(B_5)\).
Comparison of leading Hilbert coefficients gives its order. Of the
three index-two characters, a polynomial alternating in permutations
of the squares is divisible by their degree-twenty Vandermonde.
The degree-five independent generator therefore gives the even-sign
subgroup \(W(D_5)\).

Put \(r=Tu,\ s=Tv\). For \(\tau\ne0\) use the basis \(r,s\) and write
\(Y=\left(\begin{smallmatrix}k&l\\m&-k\end{smallmatrix}\right)\).
Then \(h=k^2+lm,\ \gamma=-\tau k\), so the quotient differential
drops rank just when \(l=m=0\). At general \(\tau=0,\gamma\ne0\),
write \(s=s_0r+t e_2\). Varying \(t,s_0,l\) varies
\(\tau,\gamma,h\) independently. The raw Gram differential is
surjective for rank at least three, since a skew matrix with its
image in a line is zero. At rank two a nondegenerate spanning
plane leaves its complementary \(\SL_2\) fixing the moment and an
isotropic one has all Gram entries zero. Hence the complete divisorial
critical locus is
\(\gamma^2-h\tau^2=0\). On its generic critical orbit \(r,s\)
are eigenvectors. Give \(r,s\) exponents \(0,1\), and
\(u,v,T^\dagger r,T^\dagger s\) exponents \(0,1,0,1\). Both equal-weight
planes in \(B'\) are isotropic. The resulting multiplier-one-exponent
cocharacter fixes the body, and hence pairs to zero with the moment.
Its ten exponents are five zeros and five ones. On the based Cartan
this cuts out \(y+\tfrac12\sum_{i=1}^5\sigma_i x_i=0\).
The two lifts of the \(D_5\) quotient differ by an odd sign change.
Select the one for the prescribed chirality. Each half-spin orbit has
sixteen weights. The irreducible divisor just computed pulls back
to that orbit, since its two possible orbit images on the \(D_5\) cover
are distinct and a single irreducible divisor dominates one of them.

Regularity in codimension one can also be checked here without a lift
at the vertex. At a general full-Gram-rank point with \(\tau\ne0\)
a fixer is determined by its multiplier. On the rank-three
determinant locus a general \(Y\) forces this multiplier to one,
and the pointwise symplectic fixer of a three-space has dimension
one. On \(\tau=0\) the independent vectors \(r,Yr\) give a trivial
fixer generically. The remaining loci have codimension at least two.
Thus the moment differential has rank at least \(\dim P-1\)
generically on any divisor. On the divisor itself its rank is at
least \(\dim P-2\), whereas the nonregular Lie locus has codimension
three. This supplies the required regularity.

\emph{The oriented perpendicular plane.}
In row~9 write \(t\) for the \(\mathrm{Spin}_2\) coordinate on the
plane, so its vector character is \(t^2\). If \(z\) is the lift of
\(-I_{10}\) given by positive half-turns in all five vector slots, then
\[
 G=(\mathrm{Spin}_{10}\times\Gm^2)/\langle(z,-1,-i)\rangle .
\]
With exterior coordinates \(\xi,c\) the gauge is the image of
\(([k,t],t^2,c)\), acting by \(tcS_8^+(k)\), and the volume is
\(\xi^{-4}c^{-8}\). For a weight \((\lambda,m,n)\) the central
condition is \(\sum\lambda_i+m-n/2\in2\mathbb Z\).
The open projective stabilizer is \(\mathrm{SO}_2\cdot\mathrm{Spin}_7\)
in \(\mathrm{SO}_{10}\), with passive node
\(\alpha_3=e_3-e_4\) \cite[\S3, no.~39]{bravi2015}.
For Dynkin coefficients \(d_i\) of \(\lambda\), the two plane
evaluations have exponents \(p_\pm\) determined by their sum \(d_1\)
and by \(2(p_+-p_-)+d_4-d_5=2m-n\). Indeed the two vector
evaluations have plane characters \(t^{\pm2}\) and the two spin
evaluations \(t^{\pm1}\). The norm valuation is
\((-n-d_4-d_5)/2\), since each spin evaluation has fiber degree one
and the norm has degree two. These expressions are integral on the
true lattice with \(\lambda_3=\lambda_4\), and their monomials with
the plane bivector realize this full sublattice. This gives connected
open stabilizer. On a four-space \(L\) and a plane \(U\) the active
six is \(\bigwedge^2L\), with the remaining four a doublet
\(U\otimes\mathbb C^2\). The split colors give \(T^*L\) of positive
tag \(m/2-n/4\). The norm adds \(T^*U\) of positive tag \(n/2\).

In the coefficient take \(u,v\in L,L^*\) and \(w,l\in U,U^*\).
Put \(a=vu,\ s=lw,\ Y=a/2,\ C=wl-sI/2\) and
\(D_0=d\bigwedge^2(uv-aI/4)\). The full exterior moments are
\(y_\xi=Y,\ y_c=s/2-a/4\). With crossing \(T:U\to\bigwedge^2L\)
and tail coefficient \(b\), the spatial matrix on \(U\oplus U\oplus
\bigwedge^2L\) is
\[
 (p,q,z')\longmapsto(Cp+bq+T^\dagger z',\,p+Cq,\,Tq+D_0z').
\]
Write \(H=T^\dagger T,\ \Delta=-\det H,\ M=lHw,\ kI=T^\dagger D_0T\).
For \(x=t^2,\ K=x-Y^2,\ J=(x+s^2/4-b)K-k=x^2+jx+g_0\),
eliminating the last two entries and using \(D_0^2=Y^2I\) gives
\[
 \det(t-B)=K\{J^2-x(s^2K^2+2MK+\Delta)\},\qquad
 \operatorname{Pf}(B)=Yg_0 .
\]
For the sign take \(T=w=l=0\) and \(u\) on the highest line.
The five signed entries are \(Y,Y,-Y,\sqrt b,-\sqrt b\), up to order.
The quartic in braces in \(x\) and the signed gauge product \(g_0\)
recover \(j,M,\Delta,k\) by coefficient comparison, even at \(Y=0\).

For \(\Delta=d^2\ne0\) the eigenlines of \(H\) map to complementary
decomposable bivectors, giving \(L=L_+\oplus L_-\) in two-planes.
In an area eigenbasis the four remaining pairing equations become
\[
 v_\pm u_\pm=a/2\pm k/d,\qquad l_\pm w_\pm=(s\pm M/d)/2 .
\]
At nonzero levels the first two are transitive plane pairings and the
last two are line products. The two determinant choices on the
generic stabilizer upstairs are identified by the common element
\((iI_L,-I_U,-i,-1)\) of the scalar cover. The stabilizer is a
one-torus and its orbit has codimension six, equal to the dimension
of the generic spatial centralizer minus one. Thus the invariant
field is generated by the six parameters \(a,s,b,k,M,\Delta\), and
normalization gives their polynomial ring. A plane pairing stays
irreducible at zero. Only a line product splits, exactly when
\(M^2=s^2\Delta\). At generic \(\Delta=0\), \(kM\ne0\), so
\(H\) is a nonzero nilpotent and
\((d\bigwedge^2)^{-1}(TT^\dagger)\) has type \((2,2)\).
Indeed its square is zero and the square of its exterior differential
has rank one. In Jordan coordinates the plane equations become
\(\phi(q)=k,\ \phi(p)+\psi(q)=a\), an affine bundle over a nonzero
pairing level, and the line equations are
\(l_1 w_2=M,\ l_1 w_1+l_2 w_2=s\). They give an irreducible fiber.
This rules out an extra wall at \(\Delta=0\).

On \(M^2=s^2\Delta\) the last quadratic in \(K\) is a square.
The eight-vector polynomial therefore factors into opposite quartics
whose signed root sum is \(-s\) and whose root product is \(g_0\).
Conversely those two coefficients of a selected quartet force the
square by coefficient comparison. Thus the ordered wall is precisely
\[
 s+\sum_{i=1}^4\epsilon_i x_i=0,\qquad
 \prod_i\epsilon_i=1,\qquad s=2y_c+Y .
\]
The normalization of the sign and both central variables enter this
test. At the quotient vertex the sum of negative simple root vectors
is realized by the preset lowering at node three, the adjacent three
crossings and a rank-one traceless \(uv\) at node one. This gives
a regular nilpotent. At a generic gauge or extra ambient root just
one spatial root vanishes. Its lattice is saturated since
\((e_i\pm e_j)/2\) has mixed integral and half-integral entries.
Hence passing from regular body components to pinned ones introduces
no extra sign there.

In the last three spin cases every gauge root in \(D_4\) or \(D_5\)
and its coroot pair to one, up to sign, with an adjacent coroot
or root. The root is primitive and its half-coroot is absent. The
rank-one computation of Lemma~\ref{lem:mixed-cartan} therefore gives
one reduced component. In all four cases the exterior characters
span the rational characters of the gauge, and the displayed
matter weights are primitive by evaluation on the pure fiber scalar.
The lemma applies with the based invariant maps just computed.

\subsection{Symplectic blocks and the two vector scalars}

\emph{A vector in one of two blocks.}
For row~11 put \(m=a+b,\ r=\min(2a,2b+1),\ d=m-r\). Start with
the symplectic group and its invariant volume. If \(a\le b\), a general
isotropic \(2a\)-plane is the graph of an anti-isometry to a summand
of the second block. In its projected flag the nondegenerate even
steps split off successive symplectic planes. A general vector on
each plane is off its flag line and fixes its triangular stabilizer
pointwise at the identity. If \(a>b\), take the graph over a
\(2b\)-summand and adjoin a line paired to the marked vector. The
penultimate step is the graph of a covector on that summand. Its
restrictions to the successive planes now play the role of the
vectors. Both flags leave the Borel of \(\mathrm{Sp}_{2d}\) in the
complement. Hence Arthur is trivial exactly at \(a=b,b+1\).
The \(r\) successive line characters give the full active lattice.
We determine its Weyl action on the primal cotangent. In the
two symplectic blocks the off-diagonal entries are a map and its
negative adjoint. In the marked block the diagonal is
\(u\omega(w,-)+w\omega(u,-)\), and in the other block it is zero.
Put \(k=\min(a,b)\) and \(\delta=r-2k\in\{0,1\}\). The square of the
off-diagonal operator on the marked block is symplectically
self-adjoint. Generically its nonzero eigenspaces are \(k\)
symplectic planes, of eigenvalues \(s_i\). If \(a>b\), the
projections of \(u,w\) onto its kernel span one further symplectic
plane. The remaining \(2d\) dimensions contribute zero eigenvalues
to the full matrix. Write \(h_i=\omega(w_i,u_i)\) on the respective
planes and \(h_0\) on the extra plane when present. These and the
\(s_i\) are complete rational orbit parameters up to permutation.
Indeed the crossing identifies each nonzero plane with its partner
up to symplectic frames, and a pair of vectors of prescribed
nonzero symplectic pairing is one orbit on each plane.

Put \(D_0(x)=\prod_i(x-s_i)\). In the resolvent of the unmarked
crossing the diagonal contractions against \(u,u\) and \(w,w\)
vanish. The other two contractions are opposite. The rank-two
determinant formula therefore gives the active spatial polynomial
\((-1)^rp(t)p(-t)\), where
\[
 p(t)=t^\delta D_0(t^2)
       -t^{1+\delta}\sum_i h_i\,\frac{D_0(t^2)}{t^2-s_i}
       -\delta h_0D_0(t^2).
\]
Take \(h_0=0\) if \(\delta=0\). The part of parity \(r\) recovers
\(D_0\), the values at \(t^2=s_i\) give the \(h_i\), and evaluation
at zero gives \(h_0\) in the odd case. Thus the invariant field is
the field of an arbitrary monic \(p\) of degree \(r\), over the field
of its squared roots. Its subgroup of the signed permutations is
conjugate to the ordinary permutations of the \(r\) roots.
The only orthogonal root lines with these transpositions are the
differences between active coordinates. The full active torus and these one-dimensional ambient
root spaces generate \(\mathrm{GL}(W')\) on the paired summands
\(W'\oplus W'^*\), \(\dim W'=r\). In total rank \(m=a+b>2\),
Proposition~\ref{prop:input-mixed-polarized-entries}(2)--(3)
gives zero coefficient and a principal string on their orthogonal
complement \(V\) of dimension \(2d+1\). Its three table entries
correspond to \(a=b,\ a<b,\ a>b\), respectively.

For \(a=b=1\) the flag calculation gives a free open Borel and
\(d=0\). The two planes have dominant cocharacters \(u,v\ge0\)
with the vector on the first plane. The defect is
\[
 4\max(u,v)+2\min(u,v)-4u-4v+2u=2\max(u-v,0).
\]
Every dominant integral ambient label has a unique defect-zero
lift with \(v\ge u\), and there is no defect-one lift. The active
quadratic polynomial in this case is \(t^2-h_1t-s_1\); its two
roots give precisely the transposition already computed.
Thus the subgroup on the full torus in \(\mathrm{SO}_5\) is
\(\mathrm{GL}_2\), the Arthur action is trivial, and the
degree-one branching identity gives zero coefficient. Indeed any
nonzero coefficient would be detected in the restriction of
some ambient representation. This proves the small-rank datum
on the integral group.

We give the moment comparison before putting back the scalar. Write
\(T'=W'\oplus W'^*\). In the orthogonal frame of \(V\perp T'\) choose
a highest vector \(\zeta\) with \((\zeta,f^{2d}\zeta)=1\). Let \(s_0\)
be zero on \(V\) and \(+1,-1\) on the paired summands. The spatial
covector, identified by half the trace, is the conjugate of
\[
 K=\begin{pmatrix} C&-\zeta p^*\\p\zeta^*&N\end{pmatrix},\qquad
 C=f+\sum_{i=1}^d c_i e^{2i-1},\qquad
 p\in T',\quad N^*=-N,\quad Ns_0=-s_0N .
\]
Indeed the centralizer of \(e\) on the odd string consists of its
polynomials, of which the odd powers are skew. The mixed covectors
take values in its highest line. The \(\mathfrak{gl}(W')\)-annihilator
gives exactly the off-diagonal blocks of \(N\). In the transported
frame write \(z,s,y\) for \(\zeta,s_0,s_0p\). Then
\(sK+Ks=yz^*+zy^*\).

On the pinned slice the cyclic coordinate algebra is
\(\mathcal R=\mathbb C[t]/(t D_1(t^2)D_2(t^2))\), where \(D_1,D_2\)
are monic of degrees \(a,b\). Its form extracts the coefficient of
\(t^{2m}\) from the remainder of \(v(-t)w(t)\). Write \(q_0,q_1\)
for the factors \(D_1(t^2),tD_2(t^2)\) in order of increasing
degree. The product of the two alternating off-diagonal blocks of
\(N\) has generically double eigenvalues on the image of either
block, since it is self-adjoint for the nondegenerate alternating
form there. Thus \(\det(t-N)=q_0^2\). The skew determinant lemma,
using \((\zeta,(t-C)^{-1}\zeta)=1/\det(t-C)\), gives
\[
 q_1=q_0\{\det(t-C)+(p,(t-N)^{-1}p)\}.
\]
Both identities extend by monic division. Applying the same
resolvent to \(z,y\) gives \(z=q_0 h_1,\ y=q_1 h_2\), with
\[
 h_1(-t)h_1(t)\equiv(-1)^r\pmod {q_1},\qquad
 h_2(-t)h_2(t)\equiv(-1)^r\pmod {q_0}.
\]
Normalize by constant square roots, using the actual value at zero
on the odd factor. The result is a norm-one unit modulo \(D_1(t^2)\)
and a norm-one unit of value one at zero modulo \(tD_2(t^2)\).

These identities also reconstruct the frame at coincident roots.
In \(\mathcal R\otimes\mathcal R\) the equation for \(s\) is division
by \(t_1-t_2\), possible since \(zy=0\) modulo \(q_0q_1\). Take the
skew part of a solution. The ambiguity anticommutes with multiplication
by \(t\) and so has the form \(g(t)v(-t)\) acting on \(v\). Every such
map is self-adjoint for the coefficient pairing. The skew solution
is unique. The vectors \(z,Kz,\ldots,K^{2d}z\) have unit
anti-triangular Gram matrix and recover the framed odd space by
identifying them with \(\zeta,C\zeta,\ldots,C^{2d}\zeta\).
The orthogonal projection of \(K^{2d+1}z\) recovers \(p\). The
remaining compression gives \(N\). These are regular operations.
The two signs of \(s\) recover the paired isotropics, as one checks
on distinct roots and then by density in the smooth norm groups.

On the arc side the two gauge blocks factor. For the first, compare
\((\mathrm{Sp}_{2a},\mathbb C^{2a})\) and
\((\mathrm{SO}_{2a+1},0)\) on their common signed integral torus.
At \(x_i=\pm x_j\ne0\) both integral Levis have the same
\(\mathrm{GL}_2\) factor with zero fixed matter. At \(t=x_i=0\)
the first has \(\SL_2\) with its plane and the second
\(\mathrm{PGL}_2\) with zero matter. In both cases the rank-one
monopole exponent is one, and in the same torus coordinate \(y_0\)
their ring is generated by
\(t^2,(y_0-y_0^{-1})/t,y_0+y_0^{-1}\).
Localization uses the same zero-section map on both sides, giving
identical subrings of the torus field
\cite[Lemma~5.25, Thm.~5.26, Lemma~6.9 and proof of Prop.~6.15]{bfn-coulomb}.
This identifies the first branch with the bare symplectic dual
centralizer, its cyclic algebra modulo \(D_1(t^2)\). The second
gauge block is bare symplectic, so its dual centralizer is special
orthogonal, accounting for the odd modulus and value one at zero.
The ambient regular centralizer acts on the two units by polynomial
reduction. Neutral scaling on both is \(h(t)\mapsto h(\gamma^{-2}t)\), since
the degrees of \(z,y\) are \(-2d,2d+2\). To check extension, take the
middle \(2d+1\) members of a regular nilpotent chain of length \(2m+1\)
for \(V\). Put its lower \(r\) members alternately in \(W',W'^*\)
and their paired upper members in the opposite spaces. The two
crossing arrows are precisely the prescribed mixed covectors.
The cocharacter with weights \(2j-2m\) on the complementary chain
members numbered \(j\), zero on \(V\), contracts this body to its
origin. This regular point in the zero quotient fiber excludes a
nonregular divisor by the codimension test above. Restoring the
frame therefore compares the entire spatial covector.

On a product cover add a scalar torus with character \(\nu\) on the
first vector. A compensating stabilizer scales this vector by
\(\nu^{-1}\). The successive active flag lines have changes
\(\nu,\nu^{-1}\), with one last \(\nu\) in the odd case. In the
signed coordinates in which \(S_r\) permutes the active lines these
give a single determinant graph \(\check\nu\det^\epsilon\),
\(\epsilon=\pm1\). This determines its sign in a chosen lower frame.
For a scalar charge \(n\) put \(q=\langle\nu,n\rangle\).
In its modification correspondence the source vector lattice is
shifted by \(t^q\). At \(n=0\) both endpoints and their shifts
are those of the lower vacuum. Forgetting scalar equivariance
sets the primitive scalar Chern parameters to zero. Indeed the
positive scalar jets contract to the identity, and the punctured
universal character line gives the two-term Gysin complex with
differential its Chern class. Taking one such complex for each
basis character computes the derived specialization. At fixed
ambient test and charge, filter by the finitely many gauge
Schubert strata in the test support. The terms are the oriented
intersection-lattice costalks tensored with the equivariant
cohomology of the centralizing gauge Levi and with the polynomial
ring in the scalar parameters. The Schubert parity of the test IC and the constant volume
shift on the component of the ambient label put all these terms
in a single parity. Thus the filtration degenerates, and its
free polynomial quotients make each Hom free over the parameters.
The Koszul specialization is consequently ordinary on each label.
The forgetful maps on composable modifications commute with
forgetting the middle endpoint. They commute also with rotation,
which fixes the neutral scalar frame. Taking the divided
commutator on charge zero therefore gives the lower Poisson
bracket. In particular the charge-zero algebra on this level
is the marked scalar-free vacuum with its Lie moment.

The two extreme opposite scalar modifications at zero central
moment have least invariant degree \(2a|q|\). Over zero gauge
modification their lattices differ by \(|q|\) copies of the
standard, so their product is the Euler class
\(c_{2a}(\mathbb C^{2a})^{|q|}\). Let \(I_n\) be the ideal of
products of the \emph{whole} opposite charge modules. Lift a
lower Hamiltonian to a charge-zero class upstairs. Its derivation
preserves each charge and kills the scalar Chern parameters by
the moment identity. It therefore descends on the specialized
modules, and the product rule preserves \(I_n\). On the neutral
products this is the lower Hamiltonian derivation for every
choice of lift. The ideal \(I_n\) is nonzero on the generic torus.
Its zero locus would be a union of symplectic leaves on the
smooth connected lower space, so \(I_n\) is the unit ideal.
Multiplication pairs the
charge lines perfectly on the entire central zero level.

The equivariant class of such a line is \(\det^k\) with a grading
shift. Indeed the body is an affine representation and contracts
equivariantly to the framed origin, whose stabilizer is
\(\mathrm{GL}(W')\). For even \(r\) the opposite Pfaffians have
absolute determinant weight one and degree \(r=2a\). Each skew entry
has degree two and absolute scalar weight two, so their powers attain
the minimum \(2a|k|\). For odd \(r=2b+1\) a generic skew pair has a
remaining line torus. A determinant-\(k\) monomial needs at least
\(|k|\) vector factors on that torus. Each costs \(2d+1\) additional
degrees. The top wedge of \(b\) copies of a skew form with a crossing
vector attains \(r+2d+1=2a\), and the dual wedge attains the opposite
character. Comparison of both minima gives \(|k|=|q|\) and zero
shift. Additivity fixes one sign for every charge. Exchanging the
two isotropics and multiplying the odd space by \((-1)^r\) preserves
the entire transported moment and chooses the required orientation.
The resulting fiber character at the framed origin is
\(n(c)\det(h)^{-\epsilon q}\), where \(c\) is the dual scalar.
Choosing the charge lines on a lattice basis and multiplying their
powers identifies the entire zero torsor on the two sides. We
explain why this suffices away from central moment zero. On that
torsor the torus action is free and the form is the pullback of the
lower symplectic form. The central moment is submersive there by
the independent vertical action vectors and nondegeneracy (on the
actual side use the Hamiltonian torus chart, or the invertible
charge sections as local torus coordinates). The equivariant formal
neighborhood is the torsor times the formal space of central
parameters \(t_i\), by splitting each successive lifting problem
using smoothness, affineness and reductivity. In these coordinates
the two closed forms agree on the zero torsor, and have the same
contractions with the vertical action. Their difference has a
primitive given in each positive normal degree \(j\) by contraction
with \(\sum_i t_i\partial_{t_i}\) divided by \(j\). Interpolating
the forms stays nondegenerate, since the pairing of the vertical
vectors with the parameter normals is fixed. The formal Moser
flow for this primitive fixes the parameters, is equivariant, and
identifies the remaining moment functions because their differentials
then agree and their values agree on the zero torsor. Finally each
fixed ambient type has degrees bounded below, on the actual side
by the finite Cartan sum and on the induction by its finite frame
multiplicity and positive body grading. Every parameter has degree
two. Thus any fixed homogeneous type in the completion already
belongs to the original algebra on both sides. This algebraizes
the marking. On a graph direction \((Z,d\sigma Z)\) the covector
annihilator equation is
\(\xi|_{\mathfrak{gl}(W')}=-(d\sigma)^*t\) over the whole scalar
line. In the effective similitude form the multiplier is \(N=c_0^2\)
on the primal scalar \(c_0\), the volume is \(N^{-a}\), and the
right side is \(-\epsilon(t_{\rm sim}/2)\operatorname{tr}\) in the
primitive scalar moment \(t_{\rm sim}\). On the strip \(d=0\) one
can equally use the flag calculation and the trivial-Arthur
reconstruction above with zero coefficient.

\emph{A shared plane with an exterior frame.}
Let \(J_a\) denote the first vector on
\[
 H=\mathrm{GSp}_{2a}\times_{\rm sim,\det}\mathrm{GL}_2
 \ \longrightarrow\
 G=\mathrm{GSp}_{2a+2}\times_{\rm sim,\det}\mathrm{GL}_2,\qquad
 (h,l)\longmapsto(h\oplus l,l).
\]
Its inverse-right volume is \({\rm sim}^{-a}\). At \(a=1\) a general
Lagrangian is a graph of an anti-isometry. Its flag and the exterior
flag give two distinct lines on the same plane. The two nonzero
components of the first vector fix both eigenvalues of the diagonal
stabilizer. In the two nonnegative plane coordinates \(p,t\) and
the scalar coordinate \(c\), the defect is
\(2\max(p,|c|)+2\max(0,t-p)\). Only zero has defect zero.
The adapted group is the entire dual group. Defect one requires
\(p=t=1/2,\ c=\pm1/2\) on the common sign lattice. Hence the two
types are the four-dimensional spin times the exterior plane,
with opposite tags, and their ambient characters determine the fiber.
At \(a=2\) write the six-space as \(A\perp B\), \(\dim A=4\).
Take a symplectic plane \(C'\subset A\), a line in its orthogonal
plane \(Q'\), and a two-space given by the graph of an anti-isometry
\(C'\to B\). This graph, together with the line in \(Q'\), gives
a Lagrangian. A line in the graph completes its flag. The block
stabilizer is a Borel on \(Q'\) times a Borel on \(C'\) acting also
on \(B\). Its dimension is four, so the orbit has dimension
\(13-4=9\), that of the flag variety. The exterior flag gives a
second line on \(C'\). A general \(A\)-vector has both \(C'\)-line
components nonzero and its \(Q'\)-component off the flag line.
To preserve its projective class the diagonal action on \(C'\)
must be scalar, hence a sign. The Borel on \(Q'\) fixes its second
line with the same eigenvalue and has determinant one, so is that
same sign. The compensating scalar makes this exactly the common
central relation. Thus the effective open stabilizer is connected.

Write \(p\ge q\ge0,t\ge0\) for the first two
signed block magnitudes and the plane magnitude, \(c\) for the scalar
charge. They are all integral or all half-integral. With
\(x_+=\max(x,0)\), substitution in the defect gives
\[
 e_X=2t+2(t-p)_++2(q-t)_++2(|c|-p)_++2(|c|-q)_+ .
\]
For degree one the two lifts have \(p=q=t=1/2,\ c=\pm1/2\)
at the minimal ambient spin label. For degree zero the formula
forces \(q=t=c=0\), leaving \(p\) a nonnegative integer. Thus the
monoid is \(\mathbb N e_1\), with one lift at every weight and
trivial exterior label. Harmonic decomposition of symmetric
powers identifies it with the monoid of the unit quadric in the
orthogonal seven: imposing norm one leaves one copy of the
harmonics of each degree. Its stabilizer is the full inverse
image of \(\mathrm{SO}_6\subset\mathrm{SO}_7\) in the spatial
group, including the exterior factor and center. This inverse
image is connected, since it contains the full torus and is
generated with the long root groups. The homogeneous monoid
comparison identifies it with \(D\).

The spatial group has dimension \(25\) and rank five. The gauge
has rank four, so the ordered regular frame has total dimension
\(25-5+2\cdot4=28\). The base quadric has dimension six.
Removing its twelve cotangent coordinates leaves a fiber of
dimension sixteen in the neutral reconstruction. At either genuine
tag \(c=\pm1/2\) the ambient spin eight times the exterior plane
restricts to the sum of the two half-spin fours times that plane.
The weights of the eight have the two parities of signs in three
places. The count is one at each tag, and the two required
eight-dimensional constituents exhaust the dimension. The
separated first-layer comparison gives the same dimension and
two tests on the prescribed coefficient. Both coefficients are
self-dual, so choosing a four at the positive tag fixes its dual
at the negative tag. Reversing one direction of the six and the
normal to the quadric lifts to the normalizer in the spin cover.
This interchanges both chiralities at once with both tags fixed.
This calculation includes the rank where the projected
three-column determinant defines a divisor. At \(a=1\) the free open
Borel and at \(a=2\) the nonnegative defect give the trivial-Arthur
case, including its full-moment reconstruction.

For \(a\ge3\), put \(m=a+1\). Represent a point by symplectic columns
\(b_1,b_2\) of pairing one and \(v\) perpendicular to both.
Project the three columns to a Lagrangian quotient of dimension \(m\).
The omitted rank-two locus has codimension \(m-2\). At rank three a
symmetric shear translates transitively on lifts with their three
prescribed pairings. Triangular elimination on the three projected
columns gives the five leading minors, with weights
\[
 x_1+d_0,\quad x_1+y_0,\quad x_1+x_2+y_0+d_0,\quad
 x_1+x_2,\quad x_1+x_2+x_3+d_0 .
\]
Here \(y_0\) is the exterior plane weight and \(d_0\) the common
scalar. They are the first entries of \(v,b_1\), the first two
minors of \((b_1,v),(b_1,b_2)\), and the first three-row determinant.
Their nonvanishing gives one open orbit. Their span is the even-total
lattice on these five coordinates, saturated in the actual ambient
weight lattice. This proves connectedness of the generic stabilizer.
The two-color movers \(x_1-x_2,2y_0,x_2-x_3\) join the first four
minors in a chain. For the remaining spherical root, the symplectic
projector onto \(\langle b_1,b_2\rangle\), minus \(I/m\), has
nonzero constant trace of its square. Hence \(2(x_1+x_2)\) is in
the cone of highest-weight differences in products. There must be
a fourth root. The terminal type \(C\) support in the list of
normalized roots gives \(x_j+x_{j+1}\). The eigenlattice forces \(j\le2\),
and nonpositive pairing with \(x_2-x_3\) forces \(j=2\)
\cite[Props.~4.2, 4.10 and Cor.~4.11]{arzhantsev-avdeev},
\cite[Table~1, Lemma~5.5]{knop-schalke}.
The first color has order \((1,-1,-1;-1,1)/2\). Its chain gives
one four times a plane and the dual. The complement of the open
homogeneous orbit has codimension \(2a\), so there is no stable prime.
Writing \(L\) for the corresponding half-spin four, \(E_0\) for the
exterior plane, the integral group is
\((\SL(L)\times\mathrm{GL}(E_0))/\langle(-I,-I)\rangle\). Its
coefficient is \(T^*(L\otimes E_0)\). The large orthogonal space
contains \(\bigwedge^2 L\) and the passive odd string of length
\(2a-3\).

Represent the coefficient by \(R:\mathbb C^2\to L,\ J:L\to\mathbb C^2\).
The exterior moment is \((JR)^t\), the active orthogonal block is
\(d\bigwedge^2(RJ-tI/2)\), and \(2t=\operatorname{tr}(JR)\).
On the exterior traceless Kostant section take
\(JR=\left(\begin{smallmatrix}t&1\\ u&t\end{smallmatrix}\right)\).
With \(r_i,\ell_i\) the columns and rows, put
\[
 v_0=r_2,\quad l=\ell_1,\quad w=r_1-tv_0,\quad
 \alpha=\ell_2-tl,\qquad l(v_0)=1,\quad u=t^2+\alpha(w).
\]
The fixed pair splits \(L=\ker l\oplus\mathbb C v_0\). Its stabilizer
on \((\ker l)\wedge v_0\) acts by \(b/\det b\). This map from
\(\mathrm{GL}_3\) has kernel \(\{\pm I\}\), exactly the common quotient,
and the multiplier there is \(\det^{-1}\). The diagonal parts of the
exterior differential are \(tI,-tI\). Its off-diagonal parts are
the independent skew entries parametrized by \(w,\alpha\).
The crossing with the odd string and all its principal coefficients
are unchanged. This identifies the entire section with the scalar
incidence of row~11 at \((a,1)\), including \(t_{\rm sim}=2t\).
For \(h=pI+q\left(\begin{smallmatrix}0&u\\1&0\end{smallmatrix}\right)\),
\(p^2-uq^2=1\), the moving pair is
\(((p+qt)v_0+qw,(p-qt)l-q\alpha)\). The large covector stays fixed.

The squared external coordinate on the old gauge base is \(\beta^2\).
In the large squared polynomial \((s-\beta^2)\prod_{i=1}^a(s-x_i^2)\)
the second factor is irreducible over the invariant field, by
transitivity on the independent \(x_i^2\). At distinct eigenvalues
the two nonzero eigenvalues of \(RJ\) are \(t\pm\sqrt u\). The
exterior differential consequently has two copies of each
\(\pm\sqrt u\). In each double space a vector is perpendicular to
the crossing, so \(s-u\) divides the large squared polynomial.
This proves \(u=\beta^2\) everywhere. The regular exterior centralizer
fixes the old invariant ring because that ring is finite over the
large spatial invariants and the generic centralizer is connected.
On the simultaneous pinned section we therefore have the same gauge
base and scheme fibers as in row~11. The exterior nonregular locus
has codimension three on \(\operatorname{rank}R=2\) by surjectivity
of \(J\mapsto JR\). The rank-one stratum has codimension three
already and imposes two more conditions. Rank zero has codimension
eight. On the exterior regular open, smooth conjugation descent
gives the old codimension bound for the large moment. Finally at a
generic point the two eigenspaces in \(\operatorname{im}R\) leave
diagonal parameters. The \(\bigwedge^2\operatorname{im}R\) component
of the crossing forces their product one, and the invertible mixed
component determines the action on \(\ker J\). This gives one torus.
The spatial centralizer orbit has dimension \(a+2\), the orbit
codimension, proving coisotropy. The height-one comparison in the
proof of Lemma~\ref{lem:mixed-cartan} now applies on the same
partial Cartan covers, since all the rank-one rings, including those
with perpendicular matter, are precisely the already identified rings
of row~11. Its extension and grading argument gives the marking of
\(J_a\) over both moments.

\emph{Two independently scaled vectors.}
On the cover of row~15 with a vector on each block write \(c,d\) for
their scalars. The common sign is \((-I,-1,-1)\), the primitive
characters are \(cd,c/d\), and the volume is \(c^{-2a}d^{-2}\).
Release the exterior \(\mathrm{GL}_2\) frame of \(J_a\) by a
translation torus. Attach the reversed \(2\)-by-\(1\) matrix
calculation of the linear series above. The old middle determinant
cancels the volume \((\det k)^{-1}h^2\) of this column. The
complementary string has length one, so its hook is the whole
\(\mathfrak{gl}_2\). The large moment survives, and the plane
moment restricts to its \(11\)-entry. This also follows by eliminating the
old frame. The new group and old adapted group generate the old
ambient, and linear functionals on their two Lie algebras glue
uniquely when they agree on the intersection. This holds on the
translated Slodowy spaces because the omitted exterior directions
have Arthur weight zero.

On the independent side take \(a\ge2\) and let \(v_A,v_B\) be
nonzero vectors on the two lowest lines of
Proposition~\ref{prop:input-mixed-two-line-weights}, in the
\(2a\)-block and the plane respectively. The simultaneous nonzero
locus is the product over the projective bundle of the two punctured
tautological lines. Indeed the two vectors recover their lines and
frames, equivariantly in both directions. Evaluating a function
at \([g,v_A,v_B]\) gives at \(gp\) its value at
\([g,pv_A,pv_B]\). Hence right character
\(-u\varpi'_1-v\varpi_1\) gives degrees \((u,v)\). Conversely
a semi-invariant of that character defines a function on the two
line frames by this same equality. It extends over the zero
sections because the affine bundle is smooth and their codimensions
are \(2a\) and two. With \(\omega_j=x_1+\cdots+x_j\), the five
weights in the cited order are
\[
 (x_1;0,1),\ (x_1;1,0),\ (x_1+x_2;0,0),\
 (x_1+x_2;1,1),\ (x_1+x_2+x_3;1,0).
\]
The inverse action on functions gives \(c^{-u}d^{-v}\). The common
element \((-I_{2a+2},-1,-1)\) acts by \((-1)^{j+u+v}\), which is
one in each of the five cases. The scalar characters of the quotient
are exactly the pairs of even total exponent, with basis \(cd,c/d\).
In the dual basis of these five colors,
negate the polynomial degrees to obtain the inverse-right scalar
characters. The first and third orders have positive first-scalar
tag, opposite second tags, and large sign triples \((+,-,+)\) and
\((+,+,-)\). They have the same chirality. On the actual restriction,
if \(s_0\) is the large covering scalar exponent and \(i,j\) the old
plane exponents, the two old plane weights are \(s_0/2+i,s_0/2+j\).
Setting \(j=0\) and using the new physical exponents
\(s_A=s_0+i,\ s_B=-i\) gives \((s_A-s_B)/2,(s_A+s_B)/2\).
Thus both calculations give the two tags
\((1/2,1/2),(1/2,-1/2)\) on \(c,d\) and the same half-spin four \(L\).
With one choice of large frame,
the integral coefficient is \(T^*(L_{+}\oplus L_{-})\), with these
two tagged copies. The moments of \(cd,c/d\) are respectively
\(l_+(v_+), l_-(v_-)\). The general isotropic graph identifies the
two plane actions. Its two flag and vector lines fix the scalar
eigenvalues up to the common sign, which disappears in the quotient.
The complementary flag leaves a connected vector stabilizer. This
verifies the open-stabilizer and volume conditions for the restriction.

\subsection{Operations on a free frame}

We call the other spatial factors the spectator group \(F\). In a
product presentation the old stabilizer is the graph of
\(\rho:H_0\to K=\prod_i\mathrm{GL}(B_i)\) with \(H_0\subset F\).
Thus the old bundle \(Y\) has an actual free \(K\)-frame over
\(F\times^{H_0}W_0\), even if \(W_0\) contains other tensors. We
first compare the two ends of an attachment in this presentation.

Suppose a two-ended attachment with exterior dual group \(P'\)
has trivial exterior Arthur homomorphism and has induction
from a symplectic module \(R'\) for a subgroup
\(C\subset P'\). Suppose the incoming graph map is
\(\theta\pi:C\to\check K\), where \(\theta(k)=k^{-t}\) in the based
coordinates. For the old spectrum \(Z\) write \(\nu_Z\) for its
entire frame moment. The new spectrum and new exterior moment are
\[
 P'\times^C
 \{(z,r',\xi)\in Z\times R'\times\operatorname{Lie}(P')^*:
      \xi|_{\mathfrak c}=\pi^*\nu_Z(z)+\mu_{R'}(r')\},
 \qquad [g,z,r',\xi]\longmapsto\operatorname{Ad}_g^*\xi .
\]
The spectator moment is its old value at \(z\). To see this on arcs,
an arc of the free quotient is a pair of sections with an identified
middle frame. At finite jet order changing that frame is a torsor
under the corresponding jet group of \(K\). Its smooth pullback
shift cancels the difference of arc dimensions. The middle
eigencharacters cancel, and concatenating framed modifications and
forgetting the middle one gives the multiplication and the unit.
The regular-sheaf calculation for this composition is diagonal
Hamiltonian reduction with the middle moment in opposite endpoint
conventions \cite[Prop.~5.15]{bfn-ring},
\cite[Thm.~4.2]{nakajima-gluing}. On the incoming frame its Lie
covector is free because a \(C\)-equivariant splitting of
\(\operatorname{Lie}(P')^*\to\mathfrak c^*\) solves for the required
component of \(\xi\) at every value of the incoming covector.
Thus the moment equations eliminate independent affine coordinates,
and reductive invariants are exact. Removing the middle group frame
gives the displayed plus sign since \(d\theta(X)=-X^t\).
This proves the formula also at the zero and nonregular values.
The new frame, coefficient and covector have degrees \(0,1,2\)
under this exterior hypothesis. For an exterior triple \((e',f')\)
the same elimination takes place with
\(\xi\in f'+(\operatorname{Lie}(P')^*)^{e'}\).
Indeed \(\mathfrak c\) centralizes the triple, so restriction
of its Arthur-trivial covectors onto \(\mathfrak c^*\) is
surjective and splits \(C\)-equivariantly. The remaining component
of \(\xi-f'\) of highest weight \(j\) has degree \(j+2\), by
Notation~\ref{not:slice}. This calculation allows arbitrary
spectator Arthur throughout.
On an independently marked old induction the same elimination pulls
its adapted group back under \(1\times\pi\), adds \(R'\) to its
pulled-back coefficient and retains its entire spectator Arthur
action. These assertions use that \(\pi\) is onto and its kernel
is connected, as it is in both applications below.

For a linear leg \(\ell_j\) use the rectangular calculation of
row~3 with \(m=2\) at the incoming frame. In the increasing direction
the upper left block is the old moment, the unused \(j-2\) slots
give the principal string, and the entire framed matrix in the
translated highest-weight slice just described is the new moment.
This independent prescription follows on the chart of an
injective pair, whose complement has codimension \(j-1\),
and the unused slots are the only passive ones. A square has one
additional prime, the reduced determinant. Its transverse elementary
divisor is \(\operatorname{diag}(t,1)\), giving the defining plane
and its dual, both with their actual exterior characters. In this case
the formula is a product \(Z\times T^*\mathbb C^2\), and the exterior
moment is the sum of the two old and quadratic terms. The same
calculation works for several separately labeled squares. They can
also be removed from a marking. In the spectator-invariant part
of the old vacuum a Cartan charge has zero spectator component,
hence is zero by the embedding \(H_0\subset F\). For a nonzero
external highest weight \(\lambda\) the IC polynomial at zero has
no constant term, since \(w(\lambda+\rho)=\rho\) forces \(\lambda=0\).
The remaining shifts are even and nonnegative. Thus the spectator
invariants in degrees below one consist just of the degree-zero
constants, and there are none in degree one. A full marking of
the completed product transports its entire space of
spectator-invariant linear coordinates. On the independent side this
space contains the linear functions of all the added cotangent pairs.
The calculation on the actual side gives precisely their total
dimension. Hence these are exactly the same subspaces under that
marking. Quotient by their generated ideals. The quadratic terms
vanish, giving a graded unital marking of the old schemes with the
old full moments. This argument permits negative spectator degrees.

\emph{A two-column half-spin.}
The second inference rule changes an exterior four to a half-spin
four \(A\) of \(\mathrm{Spin}_6\) in \(\mathrm{Spin}_7\). Keep the
scalar \(t\) and divide by \((-1,-1)\) on both groups. Denote this
new tensor \(\operatorname{Hom}(B,tA)\) by \(h^\pm\), according to
the chirality of \(A\). An exterior highest weight is \((x_1,x_2,x_3;d)\)
in right coefficient labels, \(x_1\ge x_2\ge x_3\ge0\), with
\(x_i-d/2\in\mathbb Z\). Schur decomposition of the two columns
gives the \(\mathrm{Spin}_6\) signature \((d/2,b/2,\pm b/2)\)
for the plane partition \((b+k,k)\), \(b+2k=d\).
Multiplicity-one interlacing with \(\mathrm{Spin}_7\) gives precisely
\[
 x_1\ge d/2\ge x_2\ge x_3,\qquad
 (\beta_1,\beta_2)=(d/2+x_3,d/2-x_3)
\]
\cite[Thm.~4(a)]{avdeev2010}. When the plane determinant extends
as \(\delta\), its old unit has weight \((-\delta;1,1)\).
Subtracting a multiple normalizes \(\beta_2=0\). The remaining
monoid is the old normalized monoid times the three free gaps
\(x_1-d/2,\ d/2-x_2,\ x_2-x_3\). The first two prime orders
are interchanged across the first exterior simple mirror and have
opposite unit tags. The third meets the next mirror. Inverting the
gaps recovers the old Levi chart with the plane coordinate
\((\beta_1,\beta_2)\). The old movers and stable orders therefore
pull back. On a separating character cover the old unit has zero
order along every old prime, and the difference of the second and
first new generator has values \(1,-1\), up to order, at the new
split primes. This separation retains the two new weights after
descent. The complement of the rank-two frame in the column space
has codimension three. The divisor of dependent symplectic pairing
on the restricted \(\mathrm{Spin}_5\) flag chart is a color, since
the full \(\SL_4\) acts transitively on independent column pairs.
Thus the completion adds no stable divisor. The two new simple
directions on the first two slots generate the full \(\mathrm{Sp}_4\)
block. Indeed the first mirror gives \(e_1-e_2\) in signed weights,
and the norm of the seven-vector is constant, so twice its highest
weight lies in the cone of product differences. The remaining
root in the first two slots is the short end \(e_2\) in primal
coordinates. The other exterior direction projects to the old
plane. All three exterior flag nodes are active.

In the exterior dual \(\mathrm{GSp}_6\) let \(C_i\) be the full
similitude block on a four and a plane. Its projection \(\pi_i\)
to the physical old \(\mathrm{GL}_2\) pulls weights back by
\[
       (a,b)\longmapsto (0,0,a-b;(a+b)/2).
\]
This is the integral map above in dual coordinates. Its kernel is
the connected \(\mathrm{Sp}_4\). The new orders yield one defining
four of this kernel at each scalar tag \(1/2,-1/2\), trivial on the
plane. These are a dual pair \(R_i\). For the standalone two-ended
attachment the old space is the two-ended group period. Its based
incoming map is inverse transpose. A general \(\mathrm{Spin}_7\)
flag on the unit-vector quadric leaves a \(\mathrm{Spin}_5\) Borel.
Either half-spin restricts to its defining four. A nondegenerate
pair and a Lagrangian graph over its span identify its remaining
flag with a line in the old plane. The two old flags have a torus
stabilizer. This verifies connectedness and the Borel parabolic
for the two-ended calculation. The actual first layer in the new
charged sectors has the two fours just described. For example in
charge coordinates \(2c-\langle\delta,\lambda\rangle=\pm1\)
interlacing the four half-spin weights with the two old entries has
one outer defining label, whereas weight zero retains the group
period. Equivalently the separated color count above gives these
first layers. On this full-rank block its two unequal block sizes
leave only its own Weyl group on its torus. The trivial-Arthur
reconstruction therefore marks the standalone kernel with both
physical moments. Its inverse-right middle character is
\((\det k)^4\), canceled by \((\det k)^{-4}\) on the old frame.

For any number of distinct replaced legs take the product of the
\(C_i,\pi_i\) and the direct sum of the \(R_i\) in the free-frame
formula. The new adapted group is \((1\times\prod_i\pi_i)^{-1}D_Y\),
the coefficient is \(S_Y\) pulled back plus \(\bigoplus_i R_i\),
and Arthur remains in the spectator. Both the branching calculation
and the free reduction factor in these variables with the \emph{same}
old spectator. In particular they allow two replacements on a
single connected diagram.

\emph{The rank-two symplectic tensor.}
Here the exterior group is \(\mathrm{GSp}(V)\), \(\dim V=4\). On
the nonzero locus of \(h=(Tb_1,Tb_2)\) a column pair is a symplectic
frame with free column action and unused symplectic plane. Thus this
open is the four-dimensional enlargement in hypothesis~(i) of
Proposition~\ref{prop:mixed-reduction}. On adjoining the multiplier,
let \(p\) be its physical plane projection and let \(Y\) denote the old
free-frame variety. The hypothesis gives
\[
 D_{h\ne0}=(1\times p)^{-1}D_Y,\qquad
 S_{h\ne0}=(1\times p)^*S_Y.
\]
These equalities hold on the signed group because a simultaneous central
relation in the old spectator and old plane is pulled back through
the same \(p\) on every summand. In particular the retained color
weights and stable-prime summands have precisely their old scalar
characters. The additional Arthur action here is trivial.

There is one new stable divisor \(h=0\), since the
pairing is irreducible, smooth on independent orthogonal pairs, and
the dependent pairs have codimension three. These statements descend
in any frame torsor. To compute its order project to the leading
isotropic quotient, with two-by-two matrix \(M\). Absorb the invertible
\(M\) in the old frame. An upper symplectic shear subtracts the
symmetric part of the remaining matrix, leaving the coordinate
\(k=h/\det M\), also at \(k=0\). The Levi block \(R_0\) with
similitude \(m_0\) acts on the old frame by \(R_0\) and on \(k\)
by \(m_0/\det R_0\). Thus every old eigenfunction pulled back from
this chart has order zero along the new prime. The reciprocal
coordinate has order \(-1\). More explicitly if \(x_1,x_2\) are the
symplectic entries and \(\epsilon\) the split scalar exponent on a
function weight, the old plane entries and the new order are
\[
 p_1=(\epsilon+x_1-x_2)/2,\qquad p_2=(\epsilon-x_1+x_2)/2,\qquad
 \operatorname{ord}_{h=0}=-(\epsilon+x_1+x_2)/2 .
\]
Indeed the old lift is \((-p_2,-p_1;p_1+p_2)\), and the reciprocal
coordinate adds \((1,1;0)\). The new order pairs to \(-1\) with
the sum-plane coroot and to zero with the old derived directions.
The prescription by
the \emph{lowest} weight gives a defining plane for the new sum-root
\(\SL_2\) and its dual, namely \(T^*A_0\), \(\dim A_0=2\).
Both survive restriction since the pullback group contains that
\(\SL_2\) \cite[Def.~4.4.3 and Example~4.4.5]{bzsv}.

In the pure two-ended kernel the old group is the graph of based
opposition of the physical plane projection in (i). In its spin
cover the two active planes act on \(A_0\otimes E'\). In
\((\mathrm{Spin}_5\times\Gm)/\langle(-1,-1)\rangle\) the projection
on the corresponding block is \(p([a,b,c])=cb\),
\(\det p=c^2=N\). Equivalently its integral coordinates are
\((a',j)=(ca,c^{-1}b)\) with \(\det a'\det j=1\) and \(p=Nj\).
There is no new Arthur string of length greater
than one. Theorem~\ref{thm:linear} marks this pure tensor, with its
Gram pair and the incoming map \(\theta p\). Its nonzero-Gram chart
has the connected open stabilizer of the two-ended period with the
unused flag stabilizer connected, and the coordinate volume has
middle character \((\det k)^4\). Applying the free-frame formula
therefore gives
\(\xi|_{\mathfrak c}=p^*\nu_Z+\mu_{T^*A_0}\) also over \(h=0\).
For example on the scalar cover the trace equation reads
\(2y=\operatorname{tr}\nu_Z+l(v)\) when \(v\in A_0\) has scalar
weight one and \(y\) is the multiplier coordinate. The chart
\(k=h/\det M\) has the very same character in the presence of any
spectator, so its signed pair is exactly the restriction of the
one in the kernel. This proves the marking implication for \(s_2\)
from (i) even when the old spectator has nontrivial Arthur.

\emph{Other half-spin entries.}
We give the other uses of the second inference rule on a pure
module. For a four times a linear space of width \(j\), start with
the homogeneous free four-frame at \(\mathrm{Spin}_6\subset
\mathrm{Spin}_7\). Its two-ended group in \(\mathrm{GSp}(F_6)
\times\mathrm{GL}_4\), \(\dim F_6=6\), is
\(\ker({\rm sim}\cdot\det)\), with coefficient
\(F_6\otimes\bigwedge^2\mathbb C^4\). To see the coefficient,
interlace a signed \(\mathrm{Spin}_6\) signature with the three
\(\mathrm{Spin}_7\) entries. The first-layer weights on the
determinant graph are the six symplectic weights times the six
pair sums of four defining weights. The exterior-square form is
symmetric with determinant twist, hence the tensor is symplectic
on the stated kernel. Theorem~\ref{thm:homogeneous} applies to the
frame with its genuine volume. For \(j>4\) attach an increasing
rectangle, where the unused \(j-4\) slots give one principal string and
the surviving two moments are the spectator covector and the
conjugate of the full hook matrix above with its old \(4\)-block.
For \(j=2,3,4\) the seven-vector in degree zero and the spin in
degree one activate the first and last spin nodes. The second
exterior minor of the four has signature \((1,0,0)\), interlacing
with \((1,1,0)\), and activates the middle node. The \(i\)-column
minor activates exterior node \(i<j\). These give a Borel parabolic.
In the flag chart the base stabilizer is the \(\mathrm{Sp}_4\) Borel,
and full-rank columns with their flag leave its connected stabilizer
after the common sign quotient. The volume on the product is
\(N^{-2j}(\det_j)^4\), which descends. To check the degree-zero
group, order the four half-spin evaluations \(v_1\ge\cdots\ge v_4\)
and let \(y_1,\ldots,y_j\) be the exterior coordinates. The three
new short roots contribute \(2\max(v_1,-v_4)\), since the six
pair sums of the \(v_i\) are the vector weights. For a threshold
\(r>0\) and a fixed sign let \(k\) count the signed \(v_i\) above
\(r\) minus the signed \(y_i\) above \(r\). Counting pairs on
opposite sides of the threshold gives \(k(k+j-4)\) for the
matrix and its two root sums. Integrate over \(r\) and add both signs.
For \(j=3,4\) these layers are nonnegative at integral \(k\), so a
zero forces all \(v_i=0\), then all \(y_i=0\). Thus \(D=P\) and
the character test above applies. Width two is the two-column
half-spin calculation on its integral graph.

At \(j=1\) the passive middle node gives Arthur partition
\((2,2,1,1)\). The two generators of the eigenlattice are the
seven-vector and the scalar-tagged spin weight. Only the seven-vector
ray occurs in the cone of product differences, by fiber degree and
the constant norm product. The last spin node is active, excluding
the higher even sphere, and the zero section has codimension four.
The independent coefficient is zero. The integral subgroup is
\(\mathrm{GL}(F_0)\) on a symplectic plane \(F_0\), acting by
\(\sigma(\det a)=\operatorname{diag}(\det a,1)\) on the multiplicity
plane of the two Arthur strings. We verify the actual moment at
this width. Reverse the four-frame by attaching one column. In the
\((3,1)\) hook, the \(11\)-moment is zero after removing the
ineffective scalar. Its action on the old frame coordinate
\({\rm sim}\cdot\det\) has weight one, so that coordinate may be
set to one throughout. On \(O=(\bigwedge^2\mathbb C^4)^*\) the
hook has two three-strings with symmetric multiplicity plane
\((P_0,h_0)\). The old tensor is a map with three blocks
\(B_i:P_0\to F_6\). Let \(J_0\) be the alternating form on \(F_6\).
The first Gram equations are \(B_1^tJ_0B_1=0,\ B_1^tJ_0B_2=h_0\),
\(B_1^tJ_0B_3=h_0K,\ B_2^tJ_0B_2=-h_0K\), \(K^*=-K\) for the
\(h_0\)-adjoint. Thus \(u=B_1,\ v=B_2-uK/2\) are isotropic
frames with invertible mutual pairing. In their orthogonal
complement \(F'_0\), write \(B_3=uX+vK+R\). The remaining equations
are \(X^*=X,\ R:P_0\to F'_0\) arbitrary. This is invertible over
any base ring using the fixed Gram matrix. In frame order
\((uP_0,F'_0,vP_0)\), minus twice the spatial symplectic moment is
\[
 \begin{pmatrix}
  3K/2&h_0^{-1}R^tJ_0&2X+K^2/4\\
  0&0&R\\ I&0&3K/2
 \end{pmatrix}.
\]
Indeed this is \(B b^{-1}B^tJ_0\), where \(b\) pairs the first and
third layers by \(h_0\) and is \(-h_0\) on the middle layer. Its
entries recover \(K,X,R\). The frame stabilizer is the indicated
\(\mathrm{GL}(F'_0)\), so the remaining scalar covector is uniquely
determined by its annihilator equation. This recovers precisely the
independent incidence and the full similitude moment. The coordinate
volume is \(N^{-2}\). The calculation works for either half-spin.

For two separately scaled fours take chirality signs
\(\epsilon_1,\epsilon_2\). On the sign quotient the scalar tag
lattice is \(\mathbb Z^2+\mathbb Z(1/2,1/2)\). A generic pair
in the two defining spaces for the flag \(\mathrm{Sp}_4\) Borel
has a nonzero pairing and invertible leading projections. The
stabilizer on the full graph is toral and connected, with the
common sign absorbed. The volume is \(t_1^{-4}t_2^{-4}\).
The zero-defect monoid on the dual \(\mathrm{Sp}_6\) is
\(\mathbb N\omega_2\). The associated second alternating form splits
the six into a four and a plane. Indeed three distinct eigenvalues
would give a third invariant alternating form, whereas the
alternating square contains only one primitive invariant in this
monoid. The seven nonconstant factors of \(\dim V_{k\omega_2}\)
give orbit codimension eight for the subgroup, exactly that of
this \(4+2\) block. To distinguish its two defining modules, the
defect-one lift of \(\omega_1\) occurs at all four half-integral
tags, and those of \(\omega_3\) occur just at
\(\pm(\epsilon_1,\epsilon_2)/2\). Indeed at the former label the
orthogonal lift is \((1,0,0)\), and at the latter the two lifts
are \((1,1,\pm1)\). Substitution of the four signed half-spin
weights gives these counts. The restrictions of \(V_{\omega_1}\)
and \(V_{\omega_3}\) are respectively \(4\oplus2\) and
\(4\oplus(\bigwedge^2_0 4\otimes2)\). The fiber has dimension
twelve, so the four occurs at the first pair of tags and the
plane at \(\pm(\epsilon_1,-\epsilon_2)/2\). This determines all
four integral choices in the trivial-Arthur comparison.

\subsection{Exhaustion on the integral groups}

\begin{proof}[Proof of Proposition~\ref{prop:mixed-reduction}]
We pass from the actual groups to product frame presentations, fill
the remaining entries in Table~2, and then restore the two kinds of
circled factors of Table~3.

\emph{The integral frame presentations.}
Before taking the quotient in Proposition~\ref{prop:integral-references},
the gauge projects as a closed subgroup \(H_0\) of the spectator
\(F\) at any set of free slots in the list. Each designated plane
already embeds in an ambient group retained in \(F\). An element
with all spectator entries one has \(q(l)=1\), so lies in the derived
gauge, where this projection is injective. There are honest maps
\(\rho_i:H_0\to\SL(B_i)\). Include all previously filled fibers in
\(W_0\), and let \(Z_0\) be the finite group of central \(z\in H_0\cap
Z(F)\) acting trivially on \(W_0\), after dividing out the connected
ineffective torus. Then \(\rho_i(z)=\epsilon_i(z)I\), since the
projection contains \(\SL(B_i)\). The full ineffective tuples are
\[
 (z,(\epsilon_i(z)I)_i)\quad\text{and}\quad
 (z,(a_i(\epsilon_i(z)))_i)
\]
on free and filled ends, respectively, where \(a_i\) is the
weight-one scalar on the new exterior module. Indeed triviality on
\(\operatorname{Hom}(B_i,V_i)\) forces exactly that scalar, including
the covering sign of a half-spin. The new exterior factors have
finite derived centralizer at an identity or at
\(\mathrm{Spin}_6\subset\mathrm{Spin}_7\). Thus the old centralizer
torus and the labeled independent new scalars give the full reference.
Changing an extension of a gauge irreducible multiplies it by a
character of \(L/K\) in Proposition~\ref{prop:integral-references},
which its own scalar absorbs.

First divide by the simultaneous kernel of all the \(\epsilon_i\)
in \(Z_0\). For \(T=\prod_i\Gm\) take
\[
 F^*=(F\times T)/\{(z,(\epsilon_i(z)^{-1})_i)\},\qquad
 H^*=(H_0\times T)/\{(z,(\epsilon_i(z)^{-1})_i)\}.
\]
Now \(\rho_i^*([h,t])=t_i\rho_i(h)\) has determinant \(t_i^2\),
a character on \(F^*\). The map from the product of \(F^*\) and
the exterior groups to the effective graph sends
\(([f,t],(l_i))\) to \([f,(a_i(t_i^{-1})l_i)]\), also at free
ends with \(a_i(t)=tI\). It has connected central kernel \(T\)
and full inverse-image gauge. At the free ends the original
\(\SL_2\) graph times separate translation tori maps to this
effective \(\mathrm{GL}_2\) graph by a finite central isogeny,
through \((b_i,u_i)\mapsto u_i b_i\). The reverse comparison
removes these translation factors, whose dual spaces are points
by Theorem~\ref{thm:homogeneous}.

We detail the marking transport in this argument. For an isogeny
\(G_1\to G_0\) and identity-component inverse-image gauge, let
\(L_j,N_j\) be the ambient and gauge cocharacter lattices. Then
\(N_1=L_1\cap N_0\). The components of the Grassmannians in
\(L_1\) pull back isomorphically, with identical vector-lattice
correspondences, volume shifts and convolution. On functions this
takes invariants by \(\operatorname{Hom}(L_0/L_1,\mathbb C^\times)\)
on the dual side. The remaining effective deck group is
\(\operatorname{Hom}(N_0/N_1,\mathbb C^\times)\). On the independent
side the homogeneous bases differ by precisely this cover. The
localized minimal parabolics on their adjoint Levi quotients coincide.
A color or stable prime pulls back with order one because the central
translations lie in the Borel, so its inverse image is the closure
of one orbit over the generic orbit. On the separating torus covers
this gives the same orders and multiplicities, including higher
even spheres, since the full radical quotient and its point
stabilizer have identical adjoint images. The passive root system
is unchanged. It follows that the induction cover is pulled back
from the homogeneous base. For the reverse direction, on the
regular semisimple chart the finite map on vacua is precisely the
étale cover of gauge tori just computed. Over the regular spatial
frame the finite map is the central quotient of gauge Coulomb
branches, equivariantly for the regular centralizers. It is unramified
at every generic divisor there. Indeed the finite deck group acts
symplectically on the smooth part of the normal gauge branch,
so the fixed subspace of each nonidentity stabilizer in a tangent
space has even codimension. An element fixing a divisor would
therefore fix an open subset and act identically. The regular
spatial frame misses no height-one test after affinization, since a pole
allowed at a missing prime of a normal affine variety would give
an extra section of its divisorial sheaf, regular on the entire
frame locus. Its functions already give the full ring. The finite
map is the normalization in the extension of torus fields, since
every element satisfies its orbit polynomial. Purity of the
branch locus now gives étaleness over a smooth marked base
\cite[Tag~0BMB]{stacks}. The projection from the marked induction
to its homogeneous base has affine-space fibers. A finite étale
equivariant cover is therefore pulled back from that base. Its
subgroup and deck action are fixed on the regular torus by the
above lattice map. This transports the grading and Lie coordinates
in both directions. For an ineffective connected central kernel,
characters of the abelianization restrict to a full-rank lattice
on it. They reduce its removal to a finite isogeny and a product
with a trivially acting torus. On that product taking dual torus
invariants at central moment zero removes the point-period factor.
A change between genuine volumes has ratio trivial on the gauge,
and all occupied labels differ from gauge labels by coroots. It
therefore gives zero shift on the occupied labels. These arguments
justify passing to the product with extending determinants, including
after one of several correlated slots has been filled.

The relevant open stabilizers can also be read on these charts.
For a signed block with unused space of dimension \(2s\), split
the enlarged space as \(D_0^*\oplus U'\oplus D_0\), where
\(\dim D_0=2\), \(\dim U'=2s-2\). On the nonzero leading
minor, divide the columns by their \(D_0\)-matrix. The unipotent
radical freely adjusts their \(U'\)-components and then the
symmetric part in \(D_0^*\). The Gram equation fixes the skew
part. On the determinant-one fiber the remaining Levi Borel
maps to the old plane Borel, with kernel the Borel on \(U'\).
On coupled central signs its map is
\((j,\varepsilon I_2,\varepsilon I_{U'})\mapsto(j,\varepsilon I_2)\).
An element mapping to the identity can thus be represented with
both old entries one. The unipotent correction is unique and the
kernel is connected, trivial when \(s=1\).
For a symplectic tensor the nonzero-Gram chart
fixes a nondegenerate pair, leaving the same unused flag. For a
linear tensor a generic image plane is the span of the last two
basis vectors after an upper triangular change of frame. Its
stabilizer restricts to the triangular plane group, with kernel
the triangular group on the first \(j-2\) slots. For a half-spin
the \(\mathrm{Spin}_5\) flag calculation above gives the old plane
stabilizer. All these descriptions retain the old scalar on the
columns. They give the same component groups in either direction
on the effective forms. A full-preimage central torus kernel is
connected. The volumes used in the product comparison descend
because the two middle characters cancel. Thus the neutral
comparisons made during these changes are on occurring graphs.

\emph{The remaining entries of Table 2.}
Theorem~\ref{thm:primitive-list} reduces nonzero fibers to Tables~1
and~2 and their substitutions. The zero fibers, including their
character graphs, have markings by Theorem~\ref{thm:homogeneous}.
Theorem~\ref{thm:linear} treats the unsubstituted pure modules.
The linear, spin, exceptional and symplectic calculations above
treat rows~1 and~3--11 of Table~2. It remains to attach the
specified plane factors in rows~2 and~12--16.

In row~2 the \(g\) graph of
\(\SL_p\times\SL(B)\subset\SL_{p+2}\) is homogeneous, including
\(p=1\). The \(v\) case is the two-block vector calculation.
From \(g\) the rectangular comparison gives \(\ell_j\), the
two-column half-spin calculation gives \(h^\pm\), and operation~(ii)
gives \(s_r\) for \(r\ge3\). The Gram calculation gives \(s_2\).
Row~12 with its unused block removed is \(J_a\). Adjoining the
unused \(2b\)-space is operation~(i). Row~15 has the same \(J_a\)
as its \(g\) case. Its \(v\) case is the two-vector calculation
with the two independently assigned central moments. Attach
\(\ell_j,h^\pm,s_2,s_r\) to this \(g\) by the same comparisons.

In row~13 remove the unused summands of the two flags. They leave
two exterior frames for the \emph{same} gauge plane. Keep one
frame in the spectator and complete the other by a two-by-two
square. With \(v,\ell_j\), or \(s_r\) at the third end this is a
pure two-leg module with distinct scalars. Its marking by
Theorem~\ref{thm:linear} recovers the old graph by square removal.
If the third end is itself a frame, the three-plane graph is
homogeneous. It supplies the old frame for a two-column half-spin
at that end. Restore both unused symplectic blocks by (i).

In rows~14 and~16 the interior is
\(\SL(B_1)\times\SL(B_2)\subset\mathrm{Sp}(B_1\perp B_2)\) on
\emph{different} planes. Remove the unused flag in row~14.
The \((g,g)\) graph is homogeneous, and \((v,g)\) is \(J_1\).
For \((v,v)\), order the two absolute plane charges as \(u\ge v'\ge0\).
The ambient positive-root sum is \(4u+2v'\), and twice the gauge sum is
\(4u+4v'\). Arbitrary scalar shifts give the two vector contributions
at least \(2u+2v'\) by the triangle inequality. Thus \(e_X\ge2u\),
also on fractional charges of the sign quotient. At \(u=v'=0\)
only the zero scalar shifts have defect zero. Hence \(D=P\).
The first layer has \(u=v'=1/2\) and both scalar shifts have absolute
value \(1/2\). It gives the defining four of the dual derived group
at each of the four signed tags, so the ambient test distinguishes
the entire representation.
Connectedness follows on the graph Lagrangian chart, where a flag line
and the two projective vector lines form three distinct lines in a
plane. Their common projective stabilizer is trivial, and the two
vector scalars absorb the common sign. Thus the trivial-Arthur
calculation marks this seed.

Up to exchanging these two planes, the complete uses of (ii), in
addition to the two single-plane instances already identified, are
\[
 (g,g)\longrightarrow(s_r,g),\qquad
 (g,v)\longrightarrow(s_r,v),\qquad
 (s_r,g)\longrightarrow(s_r,s_t),\qquad r,t\ge3 .
\]
In the last implication the first tensor, its scalar and its Arthur
action are already present when the second frame is filled. If
one tensor has rank two, fill the higher rank first and then use
the Gram calculation at the other plane. Two rank-two tensors
use that calculation twice. Any remaining linear or half-spin
attachment can be made after these operations with the filled
planes in the spectator. Finally restore the omitted flag. This
accounts for each of the sixteen entries.

\emph{Iterated substitutions.}
Apply the half-spin changes at their original identity factors
first. Among the mixed entries they can occur at the exterior
four choices in rows~2, 13--16. Each such four has two columns and
has just been treated. Row~3 allows the identity-plane change at
linear width two. In Table~1 an eligible exterior \(\mathrm{Sp}_4\)
acts on a lone four or a four with one linear leg, on two separately
scaled fours, or on the four at an end of a two-leg graph with a
common plane. The isolated widths and both signs of the two separate
fours were computed above. In the last type put a free frame at
each end to be changed, retaining the common plane and any untouched
leg. Temporarily fill each new frame by a separate square. This
is a pure spherical module, even when the other leg is symplectic
of arbitrary rank. Theorem~\ref{thm:linear} followed by simultaneous
square removal marks the joint free graph. The product two-column
half-spin calculation now gives either or both replacements with
their chosen signs.

Every remaining first-rule change is at an original nontrivial
identity plane. Its gauge projects onto the projective plane
group. Inflate all the old summands and extend its sign to the
whole symplectic block, as required by (i). The factor introduced
by either rule is a proper inclusion. Distinct original factors
act on distinct tensor factors even when sharing a summand, so
the preceding order realizes every allowed sequence with its
actual central tuple. The classification and the two hypothesis
instances on each indicated graph now give the required markings.
\end{proof}

\section{Enlarging a signed symplectic plane}\label{sec:08-enlargement}

For the first operation in Proposition~\ref{prop:mixed-reduction},
we transport the marking of Definition~\ref{def:marking} through
a homogeneous space of symplectic frames. Its two spatial moments
record the new block and the plane to which the old fiber is attached.

\begin{construction}\label{constr:enlargement-block}
Let $B$ and $U$ be symplectic spaces of dimensions $2$ and $2s$,
with $s\geq1$, and put $V=U\perp B$. For a connected complex
reductive group $J_0$ and a finite $\Gamma\subset Z(J_0)\times\{\pm1\}$,
put $G_o=(J_0\times\SL(B))/\Gamma$ and
$G_x=(J_0\times\mathrm{Sp}(V))/\Gamma$, using the scalar sign on $V$.
Write $L\subset G_x$ for the block subgroup and $q:L\to G_o$ for its
projection. Put $P_i=\check G_i$, $\pLie_i=\operatorname{Lie}(P_i)$
for $i=o,x$, and $Q=(J_0/\operatorname{pr}_{J_0}\Gamma)^\vee$.
Choose a symplectic plane $A$. On the dual side use the orthogonal space
\[
 V_{\mathrm{orth}}=(A\otimes B)\perp T,\qquad
 T=\Sym^{2s-2}\mathbb C^2 .
\]
The tensor product of the two plane forms is symmetric.
Inside $\mathrm{Spin}(V_{\mathrm{orth}})$ we take
$\mathrm{Spin}(A\otimes B)=\SL(A)\times\SL(B)$. Its element
$(-I_A,-I_B)$ is the global spin sign $\varepsilon$.

The maps from $G_i$ onto the product of $J_0/\operatorname{pr}_{J_0}\Gamma$
and the adjoint active factor give dual presentations
\[
 P_o=(Q\times\SL(B))/\Delta_o,\qquad
 P_x=(Q\times\mathrm{Spin}(V_{\mathrm{orth}}))/\Delta_x .
\]
If $(1,-1)\in\Gamma$, both kernels $\Delta_i$ are trivial.
Otherwise they are generated by $(z,-I_B)$ and $(z,\varepsilon)$,
respectively, for the same $z\in Z(Q)[2]$. Indeed, first quotient
$J_0$ by $\{j:(j,1)\in\Gamma\}$. Lift a cocharacter circle of the
product from the identity in the covering tori. It closes in $G_i$
precisely when the signs of its spectator and active lifts agree.
The spectator sign is trivial for a split product. In the coupled
case it distinguishes the two endpoints of a lift to the spectator
torus. It kills coroots, which lift through their root $\SL_2$'s, so
defines $z$. The active signs are evaluated by $-I_B$ and
$\varepsilon$ on the respective dual weight lattices.
Let $C\subset P_x$ be the image of $Q\times\SL(A)\times\SL(B)$.
Projection $(r,a,b)\mapsto(r,b)$ identifies $\Delta_x$ with
$\Delta_o$ and induces the \emph{dual block projection}
\[
 p:C\longrightarrow P_o,\qquad \ker p=\SL(A).
\]
Write $\mathfrak c=\operatorname{Lie}(C)$. Let $(e,h,f)$ be the
principal triple on $T$, with diagonal cocharacter $\tau$ lifted to
spin, and take it to be zero, with trivial $\tau$, when $s=1$.
We use half the vector trace to identify orthogonal Lie algebras with
their duals, and the defining trace for plane matrices. Write $\theta$
for opposition on $P_o$, acting by $-w_0$ on the based character lattice
for the longest Weyl element $w_0$.
On a general linear group it is inverse transpose up to inner conjugation.
The similitude presentation uses $J_0=\Gm$ and
$\Gamma=\langle(-1,-1)\rangle$, giving $G_o=\mathrm{GL}(B)$ and
$G_x=\mathrm{GSp}(V)$.
\end{construction}

\begin{proposition}\label{prop:enlargement}
Let $B$ be a symplectic plane, $\dim U=2s\geq2$, and
$\Gamma\subset Z(J_0)\times\{\pm 1\}$ finite for a connected
complex reductive group $J_0$. Put
$G_o=(J_0\times\SL(B))/\Gamma$ and
$G_x=(J_0\times\mathrm{Sp}(U\perp B))/\Gamma$, with the sign acting
on the whole indicated space. Let $q$ project the block subgroup of
$G_x$ to $G_o$ by forgetting $\mathrm{Sp}(U)$.
Let $Y=G_o\times^H W$ be ordinary, smooth affine spherical with a
genuine inverse-right eigenvolume and connected open Borel stabilizer.
Suppose the plane acts nontrivially and $H$ projects onto
$\mathrm{PGL}(B)$. Then a marking for $Y$ induces a marking for
$G_x\times^{q^{-1}H}W$. Under the dual block projection the adapted
group is the inverse image of the old one and its coefficient is the
pullback of the entire old coefficient. The Arthur action includes the
new string of length $2s-1$.

In the similitude presentation the active block has coordinates
$[a,b,c]\in(\SL_2\times\SL_2\times\Gm)/
\langle(-1,-1,-1)\rangle$. The plane projection is $cb$, with
$N=c^2=\det(cb)$. The scalar covector $y\,d\log N$ satisfies
$2y=\operatorname{tr}\nu$ for the old plane moment $\nu$.
On the incoming side of the two-ended group period the map is
$[a,b,c]\mapsto(cb)^{-t}$ up to based conjugation.
\end{proposition}

The trace includes the scalar part of the old plane moment. To find
the coefficient on the enlarged block, we first compute the colors
and the invariant divisors directly on the variety of frames.

\begin{lemma}\label{lem:enlargement-frame-data}
Use the groups of Construction~\ref{constr:enlargement-block} and the
ordinary cotangent polarization. Let $Y$ be a smooth irreducible
affine spherical $G_o$-variety with a genuine inverse-right
eigenvolume and connected open Borel stabilizer. Suppose the plane
acts nontrivially. Put
$X=G_x\times^L Y$, where $L$ acts through $q$, and let $D_o$ be
the adapted group of $Y$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item $X$ is smooth affine spherical with connected open Borel stabilizer.
\item The adapted group of $X$ is $p^{-1}D_o$. Its Arthur homomorphism
acts by the old spectator homomorphism and by the principal triple
on $T$. Its coefficient, including the pair from each invariant prime
divisor, is $p^*S_Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
We compute the Borel chart and the integral eigenlattice of $X$.
The products of eigenmodules determine the adapted roots, and the
orders on the chart determine the coefficient.

\smallskip\noindent\emph{The chart of a nonzero minor.}
Fix a symplectic basis of $B$ and write $F_1$ for the space of ordered
columns $(v_1,v_2)$ in $V$ with $\langle v_1,v_2\rangle=1$.
Completion of a frame gives $F_1=\mathrm{Sp}(V)/\mathrm{Sp}(U)$ and
\[
 X=(F_1\times Y)/\SL(B).
\]
The relation is $(u_0,y_0)\sim(u_0b', (b')^{-1}y_0)$ for
$u_0\in F_1$ and $b'\in\SL(B)$.
A relation $(j,\epsilon)\in\Gamma$ changes the columns by $\epsilon$
and uses the same sign on $Y$. The base
$\mathrm{Sp}(V)/(\mathrm{Sp}(U)\times\SL(B))$ is smooth affine since
the stabilizer is reductive. The projection to it becomes a product
with $Y$ on the frame torsor, so smoothness and affineness descend.

Choose a Borel preserving an isotropic two-plane in $V^*$. Let $M$
be the matrix obtained by projecting the two columns to the corresponding
two-dimensional quotient, and put $d=\det M$. Over $d\ne0$ the
unipotent radical of the two-plane parabolic acts simply transitively
on the lifts of $M$. Indeed, normalize the bottom block of the columns
to $I$ by multiplying by $M^{-1}$. The mixed unipotent entries clear
both columns in the middle symplectic space of dimension $2s-2$.
The symmetric upper entries then clear the symmetric part of
the top block, whose alternating part is fixed by the pairing.
These operations are regular for $d$ invertible. After taking the
unipotent quotient we obtain $\mathrm{GL}_2\times^{\SL_2}Y$, trivial
over $d\in\Gm$ by $\operatorname{diag}(d,1)$. The Levi Borel is
transitive on $d$. At $d=1$ its stabilizer maps onto the old Borel by
\[
 \frac{B_{J_0}\times B_{\SL(B)}\times B_{\mathrm{Sp}_{2s-2}}}
      {\{(j,\epsilon I_B,\epsilon I_{2s-2}):(j,\epsilon)\in\Gamma\}}
   \longrightarrow (B_{J_0}\times B_{\SL(B)})/\Gamma .
\]
Here the subscripts specify Borels in the indicated groups. The
kernel is $B_{\mathrm{Sp}_{2s-2}}$, and the unipotent correction to
fix a lift is unique. Thus a point over the old open Borel orbit has
an open orbit with connected stabilizer.

\smallskip\noindent\emph{The lattice and its normalized roots.}
Use the standard torus characters $e_i$ of $\mathrm{Sp}(V)$, with
simple roots $e_i-e_{i+1}$ and $2e_{s+1}$. Write $(\lambda,m)$
for an old regular highest weight on the cover
$J_0\times\SL(B)$, with $m$ the plane highest weight. Filter $E[F_1]$
by column degree. Its associated graded is the coordinate ring of
$\langle v_1,v_2\rangle=0$, since the leading form of the defining
equation is the pairing. This quadric is normal since it is a
hypersurface smooth away from the origin. Its rank-one locus
has dimension $2s+3$ and hence codimension $2s$ in the quadric.
Functions can therefore be computed on the orbit of independent
isotropic columns. Their stabilizer is the parabolic unipotent
radical times $\mathrm{Sp}_{2s-2}$. In a spatial irreducible the
unipotent invariants are the Levi irreducible of the same highest
weight, since a Levi highest vector among the invariants is highest
for the full group. The residual symplectic invariants force all
entries after the first two to vanish. Matrix coefficients therefore
give one spatial type $(k_1,k_2,0,\ldots)$ with column module
$\Sym^{k_1-k_2}B$ in degree $k_1+k_2$, for $k_1\geq k_2\geq0$.
Semisimplicity on filtered pieces and column invariants in
$E[F_1]\otimes E[Y]$ give exactly the types
\[
 (\lambda,k_1,k_2,0,\ldots),\qquad k_1-k_2=m,\qquad
 \lambda(j)\epsilon^{k_1+k_2}=\lambda(j)\epsilon^m=1
       \quad ((j,\epsilon)\in\Gamma).
\]
Rational eigenweights are differences of regular ones, by taking a
Borel eigenvector in the denominator ideal. Thus the new eigenlattice
is the integral inverse image of the old under
$\pi:(\lambda,k_1,k_2)\mapsto(\lambda,k_1-k_2)$ in the two-row
lattice. The kernel is generated by $\gamma=e_1+e_2$, the weight of
$d$. Put $\sigma=e_1-e_2$. The splitting
$\iota(\lambda,m)=(\lambda,m\sigma/2)$ is used over $\mathbb Q$.

For a nonzero projection of a product of two regular irreducibles
onto a third, take the sum of the two input highest weights minus
the output weight. The cone of these differences for $X$ is the sum
of the old cone under $\iota$ and $\mathbb Q_{\geq0}\gamma$.
In fact every output projects to an old product and its column
degree is at most the sum of the input degrees. Every old output
occurs at this top degree. To see this, restrict the graded column
functions to matrices in a fixed isotropic two-plane. The restriction
is onto the polynomial functions on $2\times2$ matrices. At a given
degree and column type only one $(k_1,k_2)$ contributes. The matrix
coefficients of $\det^{k_2}\Sym^{k_1-k_2}$ at the identity give the
identity pairing. Evaluation of the contracted summand is thus onto
the whole old summand. Evaluation respects products, which proves
the top-degree assertion. To obtain a positive multiple of $\gamma$ alone,
project $v_1\wedge v_2$ off the invariant symplectic bivector. Its
components span the fundamental module of highest weight $\gamma$.
In a symplectic basis extending the frame its squared norm is
$s/(s+1)$ times that of $v_1\wedge v_2$, a nonzero constant. This
gives the difference $2\gamma$.

The polar inequalities of this cone are precisely the inequalities
for invariant valuations. Indeed such a valuation is constant on
the nonzero vectors of each irreducible, and the value of every
product component is at least the sum of the two input values.
Conversely assign to a sum of components the least of their assigned
values. Among the components of least value in each factor, maximize
a generic strictly dominant linear functional. Their Cartan product
is nonzero, since the corresponding highest matrix coefficients
multiply in the function field of the group. Its auxiliary weight is
strictly larger than that of every other possible contribution at
that value. This proves multiplicativity
and extends the valuation to the function field. The normalized
spherical roots are the primitive generators of the extremal rays
in the ambient root lattice. The old plane simple root goes to
$\sigma$, a simple root, so $\iota$ preserves primitivity. The new
root is $\gamma$. Node $2$ moves $d=0$ and node $1$ acts on the
chart as the old plane. The old plane has a regular weight with
$m>0$ by nontriviality, so it is active. The remaining nodes
$3,\ldots,s+1$ act through the residual symplectic group and are
precisely the passive nodes in this block.

In the associated-root construction, $\gamma$ gives $\SL(A)$ and
$\sigma$ gives the plane factor $\SL(B)$ in the spin four-plane.
A normalized root meeting the old $A_1$ is its simple root or the
sum of that root with an orthogonal simple root. In the latter case
the old diagonal root subgroup stays diagonal with the $\sigma$
factor. All spectator root maps persist. Adjoining the normalized
roots to the eigenlattice commutes with $\pi^{-1}$ since the full
kernel $\mathbb Z\gamma$ already belongs to the lattice. On these
cocharacters $\pi$ is the map induced by $p$. This gives both the
torus and the root subgroups of $p^{-1}D_o$, which is connected
since $\ker p=\SL(A)$. The principal of the passive Levi on the
orthogonal vector space is the string $T$. The old Arthur is
trivial on the active plane. Its spectator lift and the lift on
$T$ commute and define one homomorphism from $\SL_2$. We use here
the normalization and associated-root homomorphism of Knop and
Schalke \cite[Table~1, Remark~5.2, Proposition~5.4,
Definition~6.3 and Theorem~7.7]{knop-schalke}.

\smallskip\noindent\emph{The colors and the invariant divisors.}
On the open homogeneous orbit the complement of $d\ne0$ is one
reduced prime divisor. Over rank-one $M$ the pairing cuts one
nonzero affine-linear equation in the top rows with the middle rows
arbitrary. At $M=0$ the pairing equation is on the middle rows,
so this locus is empty or has codimension four. The rank-one
determinantal divisor is simple, and the product with the old open
orbit and descent along the column torsor preserve its order. Only
node $2$ moves this divisor, since $d$ is a highest minor of weight
$\gamma=\omega_2$. Neither the second simple root nor twice it is
spherical. Knop's rank-one formula gives type U with order
$\alpha_2^\vee$ \cite[Proposition~2.3]{knop-localization}. Its
values are $1$ on $\gamma$ and $-m/2$ on $\iota(\lambda,m)$.
This also holds for $s=1$, when $\alpha_2^\vee=e_2$ in these
coordinates. On the chart every remaining color has the order of an
old color composed with $\pi$. Indeed old eigenfunctions are
transported at $d=1$ by $\operatorname{diag}(d,1)$, which normalizes
the plane Borel. Multiplying by powers of the unit $d$ and pulling
back by the smooth unipotent torsor preserve their orders.

At the old simple movers the minimal parabolics on this chart
induce the old rank-one action. At a higher even-sphere localization
on spectator roots, quotienting by the parabolic radical removes
the added unipotent radical, residual Borel and determinant torus,
and gives the old adjoint semisimple space. The only other new
support to test is $\gamma$. Every retained order kills $\gamma$,
on which $\gamma^\vee/2$ takes value one.
The order of $d=0$ is nonzero on $\gamma$ and on an old split
weight with $m>0$. Every old associated coroot kills $\gamma$,
and the associated coroot for $\gamma$ kills the old split space.
These two evaluations exclude $d=0$ from the higher even-sphere
colors. We use the tests of Ben-Zvi,
Sakellaridis and Venkatesh \cite[(4.10)--(4.11), Definitions~4.3.4
and~4.3.7]{bzsv}.

For multiplicities apply the same chart on the separating covers of
Ben-Zvi, Sakellaridis and Venkatesh \cite[Lemma~4.4.1]{bzsv}.
We choose them compatibly with $\Gamma$. Replace the spectator by
$[J_0,J_0]^{\mathrm{sc}}\times Z(J_0)^0$. The two
presentations have the same finite kernel with the indicated active
sign. Embed this kernel in an auxiliary torus and divide each
enlarged presentation by its diagonal copy. The resulting covers
have connected torus kernel and simply connected derived group.
To see that the old open-orbit stabilizer is connected, act on
the flag variety. The orbit of its identity component through a
general flag is open. All translates of this orbit coincide by
irreducibility, and the flag stabilizer is connected. The same
holds on these covers. The new stabilizer is
the preimage of the old with perfect kernel $\mathrm{Sp}(U)$.
Consequently their character groups agree. In each covering
stabilizer take the intersection of the kernels of its characters.
The homogeneous spaces for these smaller stabilizers are torsors
under the same torus over the two open orbits. On the covering
group the pullback of a color is prime by connectedness of the
fibers. Its prime equation is a Borel and stabilizer eigenfunction
by factoriality and therefore descends to the torsor. Its orders
on the lifted colors are one on the chosen color and zero on every
other. This is the construction of Sakellaridis and Wang
\cite[\S\S5.3.1--5.3.2, (5.4)--(5.5)]{sakellaridis-wang}.
On the torsors the frame chart leaves the character-torus action on
the old fiber unchanged. In similitude coordinates its parameter
$\det M/\langle v_1,v_2\rangle$ is invariant under changing columns.
A Levi element with plane block $R$ and multiplier $a_{\rm sim}$ acts by
$R$ on the old frame and scales this parameter by $\det(R)/a_{\rm sim}$.
Thus every separated old order pulls back with zero value on
$\gamma$. The old Weyl reflections lift and the new reflection fixes
these orders. In the difference of two such weights, pairing with
$\gamma$ forces the coefficient of the new simple root to be zero.
Integral dominance, coincident dominant translates, and hence all
multiplicities on restriction are preserved. This computes the
color part of Theorem~\ref{thm:coefficient} on its separating cover.

Finally $G_x$ is transitive on $G_x/L$ and $L$ acts on the fiber
through all of $G_o$. The invariant prime divisors of $X$ are
therefore exactly $G_x\times^L\Delta_Y$ for the invariant prime divisors
$\Delta_Y$ of $Y$. The chart meets each densely and gives the integral
valuation $v_{\Delta_Y}\circ\pi$, where $v_{\Delta_Y}$ is order
along $\Delta_Y$. The irreducible with this \emph{lowest}
weight is the pullback of the old one. Adding it and its dual for
each $\Delta_Y$ gives the remaining summands of $p^*S_Y$, with their
central characters \cite[Definition~4.4.3, (4.15)]{bzsv}.
\end{proof}

\begin{lemma}\label{lem:enlargement-two-ends}
Use Construction~\ref{constr:enlargement-block} and let
$\mathcal F=(G_x\times G_o)/\operatorname{graph}(q:L\to G_o)$.
For a character of $J_0/\operatorname{pr}_{J_0}\Gamma$ write $\chi_i$
for its pullback to $G_i$. Give $\mathcal F$ an inverse-right
eigenvolume of character $\chi_x\boxtimes\chi_o^{-1}$.
Embed $C$ in $P_x\times P_o$ by $c'\mapsto(c',\theta(p(c')))$ and
give the associated scheme
\begin{equation}\label{eq:enlargement-kernel}
 \mathcal K_{\mathrm{fr}}=(P_x\times P_o)\times^C
 \bigl\{(\xi,\beta)\in(f+\pLie_x^{*,e})\times\pLie_o^*
       \mid \xi|_{\mathfrak c}+
                    \bigl(d(\theta\circ p)\bigr)^*\beta=0\bigr\}
\end{equation}
its neutral grading. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item The ordinary vacuum of $\mathcal F$ admits a marking by
$E[\mathcal K_{\mathrm{fr}}]^{\sh}$ with outgoing and incoming moments
$[g,k,\xi,\beta]\mapsto(\operatorname{Ad}_g^*\xi,\operatorname{Ad}_k^*\beta)$.
\item As a family over the incoming $\pLie_o^*$, the scheme
$\mathcal K_{\mathrm{fr}}$ is a product.
\end{enumerate}
\end{lemma}

\begin{proof}
The group period determines the incoming graph. The three-plane
period gives coordinates for both covectors, after which we split
the incoming moment.

\smallskip\noindent\emph{The group period.}
For left and right translations on $G_o$, opposite Borels have the
big cell as their orbit through the identity and the diagonal torus
as its stabilizer. The matrix coefficients in $E[G_o]$ have highest
weights $(\lambda,\lambda^*)$ in based coordinates for all dominant integral $\lambda$,
where $\lambda^*=-w_0\lambda$. Their differences give the full
eigenlattice, including the action of opposition on the center.
Products of matrix coefficients span the coefficients of the tensor
product. Thus every difference between the sum of two input weights
and an output weight is a nonnegative sum of $(\alpha,\alpha^*)$ for
simple roots $\alpha$. Each such pair occurs. Indeed, for regular
dominant $\lambda$, a highest vector $v_\lambda$ and a lowering
operator $f_\alpha$, the vector
$f_\alpha v_\lambda\otimes v_\lambda-v_\lambda\otimes f_\alpha v_\lambda$
is highest of weight $2\lambda-\alpha$.
The normalized roots are therefore the pairs $(\alpha,\alpha^*)$.
The associated root subgroups embed diagonally in these pairs, and
the integral torus gives the graph $\{(b,\theta(b)):b\in P_o\}$
\cite[Definitions~6.3 and~7.5, Theorems~7.7 and~7.10]{knop-schalke}.
Every simple root is active, so the Arthur homomorphism is trivial.

The group period has zero coefficient. An even-sphere localization
requires a parabolic with simple adjoint Levi quotient of type
$B_m$ or $G_2$ \cite[\S4.3.3 and Definition~4.3.7]{bzsv}. All its
Levi roots must therefore be in one factor, and the parabolic in the
other factor is a Borel. At the identity the stabilizer is the
diagonal intersection of the two parabolics. Its image in the
active Levi contains the opposite maximal unipotent of that Levi,
since each of its root groups lies in the Borel of the other factor.
The even-sphere stabilizers
$\mathrm{SO}_{2m}\subset\mathrm{SO}_{2m+1}$ and $\SL_3\subset G_2$
have maximal unipotents of dimensions $m(m-1)<m^2$ and $3<6$,
respectively. This excludes all such localizations, including
$m=1$. The same unipotent root groups lift through central covers
and lie in the kernels of stabilizer characters on separating
torsors. Transitivity excludes invariant prime divisors.

\smallskip\noindent\emph{The signed graph.}
Enlarge the left factor of this group period by
Lemma~\ref{lem:enlargement-frame-data}, keeping the right group as a
spectator. Its dual block map is $p\times\operatorname{id}_{P_o}$.
The enlargement is $\mathcal F$, with adapted group
$\operatorname{graph}(\theta p)$, zero coefficient and Arthur on $T$.
When the covering groups have sign kernels, their product meets
this graph in the diagonal pair because projection takes
$(z,\varepsilon)$ to $(z,-I_B)$ and opposition fixes a central
involution. Dividing the two outer frames by $\Delta_x\times\Delta_o$
thus gives the indicated graph in $P_x\times P_o$. The finite groups
act trivially on the Lie covectors.
This calculation uses the finite cover only on the homogeneous frame.

The character $\chi_x\boxtimes\chi_o^{-1}$ is trivial on the primal
graph, so multiplying an invariant volume by the corresponding
invertible eigenfunction gives the stated volume. Its normalization
shift is zero on the frame modifications because their two relative
positions come from $(l,q(l))$ for $l\in L(\cK)$ and the two
character valuations cancel. The same holds on a Schubert closure
since characters kill coroots. The frame is smooth affine and its
open Borel stabilizer is connected by the lemma. Thus
Theorem~\ref{thm:homogeneous} marks its vacuum over the two entire
Lie algebras. The restriction to the Lie algebra of the graph in
Notation~\ref{not:slice} is the sum in \eqref{eq:enlargement-kernel}.

\smallskip\noindent\emph{The three determinant colors.}
To compute the two covectors, first take the projective active
groups, with duals $\mathrm{Spin}(V_{\mathrm{orth}})$ and $\SL(B)$.
Opposition on this plane is the identity up to inner conjugation.
Adjoining a third projective plane group by the same stabilizer
projection gives the enlargement at the first factor of
$(\mathrm{PGL}_2)^3/\operatorname{diag}\mathrm{PGL}_2$.
The diagonal stabilizer is reductive with trivial determinant on the
tangent quotient. Thus the bare period is smooth affine with invariant
volume. Three distinct flag lines have trivial stabilizer in
$\mathrm{PGL}_2$.

On the cover $\SL_2^3/\operatorname{diag}\SL_2$ take the bottom row
$v_i$ of each matrix representative. The upper unipotents vary the
top rows freely, and the diagonal $\SL_2$ acts on all three bottom
rows on the right. Put $d_{ij}=\det(v_i,v_j)$ for $i<j$. On
$d_{12}\ne0$ the three determinants specify the rows up to that
right action, since $v_1,v_2$ are a basis. Their weights
$w_{ij}=\omega_i+\omega_j$, with $\omega_i$ the fundamental
weights, are independent. Thus where all three determinants are
nonzero the torus acts transitively on their values, and the
rational eigenfunctions are Laurent monomials in them up to scalars.
Each equation $d_{ij}=0$ says that two nonzero rows are proportional
and cuts out a reduced prime divisor. These are all three colors.
The finite central quotient to the adjoint period is \'etale, and
its deck group preserves each divisor. Applying the three row signs
shows that a monomial descends exactly when its three exponents
have the same parity. The descending lattice has basis
$\alpha_i=2\omega_i=w_{ij}+w_{ik}-w_{jk}$ for
$\{i,j,k\}=\{1,2,3\}$, using unordered pairs for the subscripts.
The order $b_{ij}$ along $d_{ij}=0$ therefore takes values
$1,1,-1$ on $\alpha_i,\alpha_j,\alpha_k$, respectively.

The torus that fixes the other two flag lines has just those two
fixed points on the $i$-th projective line. Hence the simple root
$\alpha_i$ moves its two incident colors and is a split type~T
spherical root. All three simple roots occur, giving the full
adapted group $\SL(B)\times\SL(B_2)\times\SL(B_3)$, where $B_2,B_3$
are symplectic planes, and trivial Arthur. A separating central
torus torsor is smooth with connected fibers, so the lifted prime
divisors have the same orders on the $\alpha_i$. The radical quotient
of each minimal parabolic removes the added torus, so each simple
root still moves its two incident colors. Write $\widetilde b_{ij}$
for the lifted orders.
By Proposition~\ref{prop:color-movers}, reflection at the
missing vertex $k$ adds
$\alpha_k^\vee|_{\widetilde\Lambda}=\widetilde b_{ik}+\widetilde b_{jk}$,
where $\widetilde\Lambda$ is the covering eigenlattice. Thus all
three orders have the same dominant translate
$\widetilde b_{12}+\widetilde b_{13}+\widetilde b_{23}$ on that
entire lattice. It restricts to $(1,1,1)$. Each extremal color
weight has multiplicity one by Theorem~\ref{thm:coefficient}, and
there is no invariant boundary. The coefficient is consequently
one copy of $B\otimes B_2\otimes B_3$.

\smallskip\noindent\emph{The two plane covectors.}
Lemma~\ref{lem:enlargement-frame-data} pulls this coefficient back
to the enlarged period, with $\SL(A)$ acting trivially.
Theorem~\ref{thm:homogeneous} supplies the homogeneous markings.
In the enlarged three-factor model,
the adapted group contains the full second and third plane groups.
Use these factors to set their spatial frames to the identity.
In this gauge their body covectors are their spatial covectors.

Write a tensor as two matrices $u,v:B_2\to B$ using a symplectic
basis of $B_3$. Put $t_0=\operatorname{tr}(\operatorname{adj}(u)v)$.
Use the symmetric form $(u,v)\mapsto-t_0$ on the matrix factor
times the alternating form on $B_3$. Let the subscript $0$ on a
matrix denote its traceless part. The three
quadratic plane moments in defining trace are
\[
 (v\operatorname{adj}(u))_0,\qquad
 -(\operatorname{adj}(u)v)_0,\qquad
 \begin{pmatrix}-t_0/2&\det u\\-\det v&t_0/2\end{pmatrix}.
\]
Indeed traceless matrices $X_1,X_2$ act by
$(X_1u-uX_2,X_1v-vX_2)$. Contracting with the alternating form
gives the quadratic Hamiltonian
\[
 \operatorname{tr}(X_1v\operatorname{adj}(u))-
 \operatorname{tr}(X_2\operatorname{adj}(u)v).
\]
For $\left(\begin{smallmatrix}a_0&b_0\\c_0&-a_0\end{smallmatrix}\right)$
on the last plane the quadratic Hamiltonian is
$-a_0t_0-b_0\det v+c_0\det u$. Set the third moment equal to the
Kostant matrix $K_\ell=\left(\begin{smallmatrix}0&1\\\ell&0\end{smallmatrix}\right)$.
The equations over any base algebra are
\[
 \det u=1,\qquad v=uZ,\qquad \operatorname{tr}Z=0,\qquad \ell=-\det Z .
\]
Use the internal $\SL(B)$ to set $u=I$, after identifying $B_2$
with $B$. Only $\SL(A)$ remains in the large frame. Choose a highest
vector $v_+$ of $T$. For $x\in A\otimes B$ and tail parameters
$r_1,\ldots,r_{s-1}$ set
\begin{equation}\label{eq:enlargement-body}
 \mathcal L(Z,x,\mathbf r)
  =\operatorname{diag}\left(1_A\otimes Z,\,
               f+\sum_{j=1}^{s-1}r_j e^{2j-1}\right)+x\wedge v_+ .
\end{equation}
Indeed $\mathfrak{so}(V_{\mathrm{orth}})$ splits into the two
diagonal Lie algebras and $(A\otimes B)\otimes T$. In the cross
term $e$ kills precisely $(A\otimes B)\otimes v_+$. On the single
Jordan string $T$ the commuting endomorphisms are polynomials in
$e$, whose skew part consists of the odd powers. On the four-plane
the $\mathfrak{sl}(A)$ moment is zero, and half the vector trace on
$1_A\otimes\mathfrak{sl}(B)$ is the defining trace.

The inverse image of the third Kostant section and its remaining two
physical moments are consequently
\[
 \begin{gathered}
 \Bigl(\mathrm{Spin}(V_{\mathrm{orth}})\times^{\SL(A)}
       \bigl((A\otimes B)\oplus E^{s-1}\bigr)\Bigr)\times\mathfrak{sl}(B),
 \\
 ([g,x,\mathbf r],Z)\longmapsto
       \bigl(\operatorname{Ad}_g^*\mathcal L(Z,x,\mathbf r),-Z\bigr).
 \end{gathered}
\]
In \eqref{eq:enlargement-kernel}, absorbing the incoming $\SL(B)$
frame by the internal plane factor and setting $\beta=-Z$ gives
these same two matrices. In the tensor calculation an external
$b'\in\SL(B_2)$ acts on the matrices on the right by $(b')^{-1}$.
Restoring $u=I$ sends $(g,x,Z)$ to
$(g\,d_B(b')^{-1},(1\otimes b')x,\operatorname{Ad}_{b'}Z)$,
where $d_B$ is the embedding of the plane factor in spin. The inverse
principal cocharacter on $B_3$ shifts the degree-one pair $u,v$
to degrees zero and two, so this change of frame preserves the
grading. The full centralizer of
$K_\ell$ consists of $l_0I+l_1K_\ell$ with $l_0^2-\ell l_1^2=1$.
On $(I,Z)$ the first matrix becomes $l_0I+l_1Z$, of determinant
one since $Z^2=\ell I$. Thus the same gauge calculation includes
the centralizer at $\ell=0$ and the fiber $Z=0$.

In the similitude presentation the map from $Q\times\SL(B)$ to the
physical plane group is $(c,b)\mapsto cb$. The spin sign is
$(-I_A,-I_B)$, so $(a,b,c)$ is identified with $(-a,-b,-c)$ in
$C$. In particular $p([a,b,c])=cb$, the spin multiplier is
$N=c^2$, and the incoming graph map is $(cb)^{-t}$ in the indicated
matrix conventions. With a split unscaled plane the corresponding
map is $\mathrm{SO}(A\otimes B)\to\mathrm{PGL}(B)$.

\smallskip\noindent\emph{Flatness in the spatial frame.}
The subgroup $C$ commutes with the triple and $f|_{\mathfrak c}=0$.
Complete reducibility for $C$ times the triple $\SL_2$ gives an
equivariant projection $\pLie_x\to\mathfrak c$. Its transpose
is a section $j:\mathfrak c^*\to\pLie_x^{*,e}$ with image
fixed by the triple. Put $V_e=\pLie_x^{*,e}\cap\mathfrak c^\perp$.
In the body of \eqref{eq:enlargement-kernel} we can write
\[
 \xi=f-j\bigl((d(\theta\circ p))^*\beta\bigr)+v_e,\qquad v_e\in V_e .
\]
Replacing $\beta$ by $\operatorname{Ad}_k^*\beta$ in the framed
space gives the isomorphism over the incoming moment
\[
 \mathcal K_{\mathrm{fr}}\simeq\pLie_o^*\times
           \bigl((P_x\times P_o)\times^C V_e\bigr).
\]
The first coordinate is $C$-invariant and the inverse recovers
$\beta$ by $\operatorname{Ad}_{k^{-1}}^*$. The second factor is
affine by descent over the affine homogeneous base. Hence the
coordinate ring is free over $E[\pLie_o^*]$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:enlargement}]
We glue the marked frame to the old vacuum over its full moment and
identify the resulting equations with the neutral induction for $X$.

\smallskip\noindent\emph{The ring object on the quotient.}
Write $\eta_o$ for the old volume character and $\eta_x$ for its
extension through the common quotient $J_0/\operatorname{pr}_{J_0}\Gamma$.
It factors through that quotient since $\SL(B)$ has no characters.
The right $G_o$-action on $\mathcal F=G_x/\mathrm{Sp}(U)$ is free,
and $\mathcal F\to G_x/L$ is a $G_o$-torsor. Its product with $Y$
gives the smooth affine quotient
\[
 (\mathcal F\times Y)/G_o=G_x\times^L Y=G_x\times^{q^{-1}H}W=X .
\]
The relative tangent of $G_x/L$ has determinant one, being the quotient
of the two unimodular adjoint representations on $L$. We use the
induced volume on $X$. The frame character
$\eta_x\boxtimes\eta_o^{-1}$ cancels the character of $Y$ on the
middle group.

Let $G'$ be connected complex reductive and $Y'$ a smooth affine
$G'$-variety with inverse-right eigenvolume of character $\eta'$.
Write $\delta'$ for its basic arc of
Definition~\ref{def:bounded}. Its relative Grassmannian is
\[
 \mathcal I=\{[g',y']\in G'(\cK)\times^{G'(\cO)}Y'(\cO)
                           \mid g'y'\in Y'(\cO)\}.
\]
At the modification $g'G'(\cO)$ fix the integral arc $x'=g'y'$.
Right translation gives $r_{g'}x'=y'$. On a closed Schubert bound
supporting the Satake test $T_\lambda$ of dominant label $\lambda$,
integrality of $(g')^{-1}x'$
depends on the jet of $x'$ modulo $t^n$ for $n$ sufficiently large.
Write $I_n$ for this incidence in the product of the smooth jet
scheme $Y'_n=Y'(\cO/t^n)$ and the bound, and $\rho_n,\pi_n$ for
its projections to the fixed jet and the bound, respectively.
Put $d_\lambda=\val\eta'(g')$ on the component of the test.

In the first Hom for the internal endomorphism of
Notation~\ref{not:hecke}, move the proper Schubert pushforward
to the target by extraordinary adjunction. Base change by the
closed arc inclusion then imposes integrality of both arcs, as
in the adjunction argument of Ben-Zvi, Sakellaridis and Venkatesh
\cite[\S8.3.6]{bzsv}.
In ordinary pullback coordinates the constant sheaf on the fixed
smooth jet is $\omega_{Y'_n}\langle-2\dim Y'_n\rangle$.
Normalized right translation shifts the translated object by
$\langle d_\lambda\rangle$ \cite[(7.13)]{bzsv}. This object is the
first Hom argument \cite[(8.1)]{bzsv}, so contravariance gives
the equivariant isomorphism
\[
 \begin{aligned}
 \operatorname{RHom}(T_\lambda\star_{\eta'}\delta',\delta')
   &\simeq \operatorname{RHom}(\pi_n^*T_\lambda,\rho_n^! E_{Y'_n})
                                      \langle-d_\lambda\rangle,\\
 \rho_n^! E_{Y'_n}
   &\simeq \omega_{I_n}\langle-2n\dim Y'\rangle .
 \end{aligned}
\]
By adjunction for $\pi_n$, the fixed-jet test is represented by
$(\pi_n)_*\omega_{I_n}\langle-2n\dim Y'-d_\lambda\rangle$.
Increasing $n$ by one adds $2\dim Y'$ to both the dualizing degree
and the subtracted degree. If the jet is taken at $y'$, the
moving tangent lattice in the $x'$ frame is $d(g')T_{y'}L^+Y'$.
In bases of unit volume its determinant has valuation $-d_\lambda$,
since left multiplication by $g'$ is $r_{(g')^{-1}}$. Modulo a
common deep lattice, the moving dimension minus the fixed dimension
is $d_\lambda$. The moving-jet subtraction thus differs by
$-2d_\lambda$, and its component shift is $\langle d_\lambda\rangle$.
Both presentations give the same complex. The adjunction is natural
in bounded tests and their morphisms.

For two such spaces with a free diagonal middle action and smooth
affine geometric quotient, Nakajima identifies the quotient ring object with
$p_{13*}(p_{12}^!\mathcal A_{12}\otimes^!p_{23}^!\mathcal A_{23})$.
Here $\mathcal A_{ij}$ are the two arc ring objects, the $p_{ij}$ are
the projections of the product of affine Grassmannians, and we take
the third group to be trivial. For Tor-independent moment algebras
the regular-sheaf transform computes the ordinary middle Hamiltonian reduction
\cite[\S\S4.1--4.3, Theorem~4.2]{nakajima-gluing}.
For $\mathcal F$, $Y$ and $X$ we compare the normalized tests on
each string of modifications. Pull back the principal bundle
$\mathcal F\times Y\to X$ by the integral sections on the discs.
This gives the middle torsors, with their generic identifications.
Conversely quotient the matched sections on the two sides by the
middle torsor. These constructions are inverse in families. For
fixed outer Schubert bounds the allowed $L$-cocharacters lie over finitely
many outer Weyl orbits. The torus inclusion in $G_x$ is injective,
so only finitely many $L$-positions occur. Their $q$-images bound
the middle positions. The closed orbit $G_o/H$ is affine, so $H$ is
reductive, and it is connected by Proposition~\ref{prop:integral-references}.
Its torus inclusion in $G_o$ gives the same bound on the old
stabilizer positions at every arrow of the string. At a sufficiently
large jet level $n$ the space of middle trivializations is a
$G_o(\cO/t^n)$-torsor. Its smooth dualizing shift $2n\dim G_o$
cancels the contribution of the middle jet group in the two
arc normalizations. The remaining character shift is that of
$\eta_x$. Inserting an identity modification and forgetting an
intermediate one therefore give the vacuum unit and the same
composition trace on both sides.

\smallskip\noindent\emph{Matching the whole incoming covector.}
Braverman, Finkelberg and Nakajima identify the Hom and regular
$!$-tensor presentations multiplicatively. In the middle factor
this is the derived tensor over $\Sym_E(\pLie_o[-2])$ followed
by rational $P_o$-invariants, with the Chevalley switch on one
factor \cite[Lemma~5.13, Proposition~5.15, Remarks~5.21--5.22
and erratum]{bfn-ring}. In our order the middle group acts
by $\theta(b')$ on the incoming physical frame and by $b'$ on
the old space. If $m$ denotes the old spatial moment and
$\beta_{\rm in}=\operatorname{Ad}_k^*\beta$, the zero level is
\begin{equation}\label{eq:enlargement-level}
 (d\theta)^*\beta_{\rm in}+m=0 .
\end{equation}
For $\theta(b')=(b')^{-t}$ the derivative is negative transpose.
Thus the physical incoming matrix equals the \emph{positive}
transpose $\nu^t$ of the old matrix. This switch fixes the trace
class from the identity modification. On the minuscule modification
$t^{(1,0)}$ for $\mathrm{GL}_2$, reversal followed by translation
by $tI$ gives $t^{(0,1)}$. The Weyl element returning it to
$t^{(1,0)}$ exchanges the two Chern roots of the diagonal stabilizer
torus. Under $\det(B)\otimes B^*\simeq B$ the transposed matrix
becomes $(\operatorname{tr}\nu)I-\nu$, which exchanges those
eigenvalues. On the group period itself,
the graph condition reads $\xi+(d\theta)^*\beta=0$ in the common
frame. Substitution of this level recovers the input covector,
including its scalar part. Lemma~\ref{lem:enlargement-two-ends}
gives flatness over this very polynomial algebra. In the finite
Koszul resolution of its diagonal, taking input cohomology first
therefore leaves homology only in resolution degree zero. This
finite filtration works in every internal grading and the edge
isomorphism preserves multiplication. Rational invariants are exact
for $P_o$ over $E=\mathbb C$. These facts justify imposing
\eqref{eq:enlargement-level} by ordinary equations, including over
singular old moments.

For an affine $P_o$-scheme $Z$ with equivariant moment
$m:Z\to\pLie_o^*$, use the middle action to set $k=1$.
Changing the remaining frame by $c'\in C$ changes the old point by
$p(c')$, since the incoming frame change was $\theta(p(c'))$.
Equation~\eqref{eq:enlargement-level} now gives
$\beta=-(d\theta^{-1})^*m$. Its contribution to
\eqref{eq:enlargement-kernel} is $-(dp)^*m$. The quotient and
outgoing moment are consequently
\begin{equation}\label{eq:enlargement-substitution}
 \mathcal U(Z)=P_x\times^C
   \bigl\{(z_0,\xi)\in Z\times(f+\pLie_x^{*,e})\mid
                    \xi|_{\mathfrak c}=(dp)^*m(z_0)\bigr\},
 \qquad [g,z_0,\xi]\longmapsto\operatorname{Ad}_g^*\xi .
\end{equation}
The gauge and its inverse are algebraic, so this computes the
scheme-theoretic quotient. Applied to the old vacuum spectrum
(with its grading before shearing), it gives the new vacuum
spectrum with the structural map from the full spatial algebra.
In similitude coordinates $c\mapsto cI_B$ under $p$ and
$d\log N=2\,d\log c$. Evaluating the restriction in
\eqref{eq:enlargement-substitution} on $c\,\partial_c$ gives
$2y=\operatorname{tr}\nu$. It includes the common central coordinate
once. The orthogonal component of $\xi$ is
$\mathcal L(\nu_0,x,\mathbf r)$ of \eqref{eq:enlargement-body},
with $\nu_0$ the traceless plane moment. The outgoing moment retains
the cross term $x\wedge v_+$ after conjugation by $g$.

\smallskip\noindent\emph{The neutral induction and its signs.}
By Lemma~\ref{lem:enlargement-frame-data} the independent data are
$p^{-1}D_o$, $p^*S_Y$ and the diagonal of the old and tail Arthur
actions. Use Theorem~\ref{thm:coefficient} to match the invariant
forms on the two realizations of the coefficient. Insert the old
incidence of Notation~\ref{not:slice} into
\eqref{eq:enlargement-substitution} with $Z=M_Y$. Locally for the
faithfully flat topology lift the old $P_o$-frame to $C$ and absorb
it in $g$. Two lifts differ by $\SL(A)$, and the remaining frame
group is $p^{-1}D_o$. The $\mathfrak{sl}(A)$ restriction is zero.
The spectator and traceless plane components of $\xi$ recover the
old moving covector, with its central part determined by the same
restriction. Thus forgetting that old covector is invertible. The
restriction on $\operatorname{Lie}(p^{-1}D_o)$ is precisely the
quadratic moment of $p^*S_Y$. Since the old triple is on the
spectator and the new one is on $T$, the remaining slice is the
slice of their diagonal triple. The cotangent frame one-forms agree
on the absorbed $\mathfrak c$-directions by
$\xi|_{\mathfrak c}=(dp)^*m$, and the coefficient form pulls back.
This identifies $\mathcal U(M_Y)$ with $M_X$ over $\pLie_x^*$
with its reduction form.

For dilation by $\zeta\in\Gm$ the frame acquires the factor
$\tau(\zeta)^{-1}$ on the right in addition to the old compensation.
The cross tensor has highest tail weight
$2s-2$, so $x$ has degree $2s$, and $r_j$ has degree $4j$ by
Notation~\ref{not:slice}. In particular the length-one tail at
$s=1$ contributes a trivial Arthur action. To see the compensated
parity on the integral form, take a cocharacter of $q^{-1}H$ and
let $d_o$ be its projective plane coordinate in primitive
$\mathrm{PGL}_2$ units. The old plane coordinate lies
in $\mathbb Z+d_o/2$ and every added coordinate lies in the same
coset, since the block lift ends in the same scalar on both spaces.
The Schubert cell dimension pairs the dominant cocharacter with
the sum of positive roots. Its parity is Weyl invariant since a
simple reflection changes this sum by twice a root. The volume
correction agrees on both sides. The root sum in type $C_{s+1}$
is $2(s+1,s,\ldots,1)$ and that of the old plane is $2$, so the change in parity is
\[
 d_o\left(\frac{(s+1)(s+2)}2-1\right)
       \equiv d_o\binom{s}{2}\pmod 2 .
\]
The positive vector weights of the tail are $2,4,\ldots,2s-2$.
Their half-sum on a spin weight gives
$\tau(-1)=\varepsilon^{\binom{s}{2}}$, and the spatial sign
$\varepsilon$ evaluates as $(-1)^{d_o}$. This is exactly the
additional frame compensation.

Finally $\varepsilon=(-I_A,-I_B)$ fixes $x$ and all the $r_j$ and
passes through the $C$-frame to the old plane sign on $z_0$.
On the primal side $q$ identifies the two centers by sending a
scalar on all of $V$ to that scalar on $B$. A central tuple fixes
the identity coset of the new closed orbit exactly when its old
tuple belongs to $H$. For such a tuple, let $h_{\rm old}\in H$ be
its image. On each irreducible summand $W_j$ the fiber action is
the action of this single element $h_{\rm old}$ on $W_j$.
Suppose the fiber representation is lifted to a central product
presentation of $H$ with independently acting plane factors
$\SL(B_i)$ indexed by $i\in I_H$. Write $\epsilon_i$ for the plane
signs of a lift of $h_{\rm old}$, and $m_{ij}$ for the highest
weight of the $i$-th factor on $W_j$. Let $t_j$ be the action of the
scaling torus on $W_j$, equal to one if absent, and $\zeta_j$ the
scalar of the remaining spectator. The tuple fixes $W_j$ precisely when
\[
       t_j\zeta_j\prod_{i\in I_H}\epsilon_i^{m_{ij}}=1 .
\]
The action descends to $H$, so the full scalar on the left is
independent of the lift. Two ambient projections of a single diagonal
$\SL_2$ have the same sign. That factor occurs once in the product, and its
negative sign acts by $-1$ on its defining module. Two distinct
plane factors of odd highest weight on $W_j$ contribute their two
signs to its one scalar equation. Extending each sign to its whole
enlarged block preserves this relation under successive
substitutions. Applying \eqref{eq:enlargement-substitution}
to the given old marking now identifies the new vacuum with
$E[M_X]^{\sh}$. The construction respects the unit, the compensated
grading and the outgoing spatial moment, as required in
Definition~\ref{def:marking}.
\end{proof}

\section{The two-column tensor and its Gram divisor}\label{sec:09-columns}

We use the marking of Definition~\ref{def:marking} for a free plane
frame and its two-column replacement. In the following rank-one rules,
$P$ denotes a parabolic and $D$ a color. The rules determine the
contributions of the open orbit to the new coefficient. The Gram
divisor supplies a cotangent plane.

\begin{proposition}[Rank-one color orders and adapted images]\label{prop:input-rank-one-rules}
Let $X$ be a spherical homogeneous space for a connected complex reductive
group $G$, with open Borel orbit $X^\circ$, eigencharacter lattice
$\Lambda$, and color orders $b_D\in\operatorname{Hom}(\Lambda,\mathbb Z)$.
\begin{enumerate}
\item If a simple root $\alpha$ moves no color, then
$\alpha^\vee|_\Lambda=0$. If it moves a color and neither $\alpha$
nor $2\alpha$ is a spherical root in Knop's convention, then it has
type~$b$, moves a unique color $D$, and $b_D=\alpha^\vee|_\Lambda$
\cite[Props.~2.3 and~5.3]{knop-localization}.
\item In the ordinary setting of \cite[\S4.3]{bzsv}, a color is of even
sphere type precisely when it meets $X^\circ P$ for a standard parabolic
$P$ whose quotient by its radical acts on $X^\circ P/R(P)$ as
$\mathrm{SO}_{2n+1}$ on $\mathrm{SO}_{2n}\backslash\mathrm{SO}_{2n+1}$
or $G_2$ on $\mathrm{SL}_3\backslash G_2$. For $n=1$ the two colors
have orders summing to $\alpha^\vee|_\Lambda$ for the type~$T$ simple
root $\alpha$. In each higher case a unique color meets $X^\circ P$,
and its order is half the associated spherical coroot in
$\operatorname{Hom}(\Lambda,\mathbb Q)$. Its spherical root has connected
support of type $B_n$ ($n\ge2$) or $G_2$, respectively
\cite[(4.10)--(4.11), Def.~4.3.4 and Rem.~4.3.6]{bzsv}.
\item Let $\Sigma$ consist of the spherical roots normalized to be
primitive in the root lattice of $G$, and put $\Xi=\Lambda+\mathbb Z\Sigma$.
If the support of $\sigma\in\Sigma$ meets an $A_1$ component with node
$\alpha$, then $\sigma=\alpha$ or $\sigma=\alpha+\beta$ for a simple
root $\beta$ in another component. An adapted homomorphism exists with
torus map induced by $\Xi\hookrightarrow X^*(T)$ for the chosen maximal
torus $T\subset G$. For any $\sigma\in\Sigma$ that is an ambient root,
the corresponding semisimple rank-one subgroup maps onto the root
subgroup of $\check G$ generated by the two root groups for
$\pm\sigma^\vee$. In the case $\sigma=\alpha+\beta$ above,
$\alpha^\vee|_\Xi=\beta^\vee|_\Xi$. The rank-one image is the image of
a diagonal $\mathrm{SL}_2$ under the two commuting root homomorphisms
for $\alpha^\vee$ and $\beta^\vee$, up to torus conjugacy. The adapted
maps on the single-root localizations extend uniquely to the whole datum
\cite[Table~1, Prop.~5.4, Def.~6.3, Lem.~6.4, Def.~7.5 and
Thms.~7.7, 7.10]{knop-schalke}.
\end{enumerate}
\end{proposition}

We use a based plane $E_0$ for the dual of the old general linear
group. We write $\nu$ for its spatial moment, identified with a
matrix by the trace pairing. On the new block we write $y\,d\log N$
for the central component of the covector, where $N$ is the spin
multiplier.

\begin{proposition}\label{prop:columns}
Let $H\subset F_0$ be a closed inclusion of connected complex reductive
groups, $W_0$ an $H$-module, and $\rho\colon H\to K=\mathrm{GL}(B)$
a representation on a plane. Let $W$ be symplectic of dimension
$2r$, $r\ge2$, and $L=\mathrm{GSp}(W)$. Form
\[
 Y=(F_0\times K)\times^{\operatorname{graph}(\rho)}W_0,\qquad
 X=(F_0\times L)\times^{H\times L}
       \bigl(W_0\oplus\operatorname{Hom}(B,W)\bigr),
\]
with $(h,l)$ acting by $T\mapsto lT\rho(h)^{-1}$. Suppose $Y$ is
spherical with connected open Borel stabilizer and $X$ has an
inverse-right eigenvolume of character $\chi\,\mathrm{sim}^{-2r}$.
Then $X$ is spherical with connected open Borel stabilizer. A marking
of $Y$ for $\chi\,\det_K^{-2r}$ induces a marking of $X$.

On the dual block write
$C=\{(a,j)\in\mathrm{GL}(A)\times\mathrm{GL}(E_0):
\det a\,\det j=1\}$ for two planes $A,E_0$, put $N=\det a$ and
$\pi(a,j)=Nj$. The adapted subgroup is the inverse image of the old
one under $1\times\pi$; its coefficient consists of the old pullback
and $T^*A$. The new Arthur string has length $2r-3$, with the
spectator action on the same diagonal $\SL_2$. The prime divisor
of vanishing Gram pairing on $X$ contributes the summand $T^*A$.
For $(v,u)\in T^*A$ the scalar moment satisfies
$2y=\operatorname{tr}\nu+u(v)$ everywhere on the dual induction.
\end{proposition}

The length-one string at $r=2$ has trivial Arthur action. The
cotangent plane still occurs at this rank, including when the old
Arthur action on the spectator is nontrivial.

\begin{proof}
We compute the divisor and the adapted group on a chart of column
pairs. We then mark the two-ended tensor as a spherical module, split
its incoming moment, and identify its reduction with the prescribed
induction.

\smallskip\noindent\emph{A chart through the Gram divisor.}
Put $U=\operatorname{Hom}(B,W)$. The exterior $K$ acts freely on $Y$,
since $H\hookrightarrow F_0$. Its quotient is $F_0\times^H W_0$, and
the associated bundle with fiber $U$ is
$X=(Y\times U)/K$, with $k$ acting on $U$ by $T\mapsto Tk^{-1}$.
On the closed stabilizer, evaluation of the volume at the zero
section gives
\[
 \chi|_H=(\det W_0)^{-1}(\det\rho)^{2r}.
\]
Indeed the reductive homogeneous base has trivial isotropy
determinant, and $\det(l|_W)=\mathrm{sim}(l)^r$. Translating the
fiber volume therefore gives the indicated eigenvolume on $Y$.
The coordinate volume on the tensor for $K\times L$ has character
$\det_K^{2r}\mathrm{sim}^{-2r}$. The two middle characters cancel
on the common frame.

Choose a basis $b_1,b_2$ of $B$ and put
$h_B(T)=\langle Tb_1,Tb_2\rangle$. Its vanishing descends to $X$,
also when $h_B$ represents a section of a line bundle. Split
$W=I^*\oplus W'\oplus I$ with $I$ an isotropic quotient plane.
Choose bases identifying $I$ with $B$ and write $M_T$ for the
projection of $T$ to $I$. Where $\det M_T\ne0$, the normalized
columns $TM_T^{-1}$ have blocks $(D_T,Z_T,1)$. In the unipotent
radical of the parabolic of this quotient, a block $I\to W'$ adds
an arbitrary map to $Z_T$. Its opposite block is fixed by skew
adjunction, and its upper corner has the quadratic half-correction
for the symplectic form. Taking the block $-Z_T$ kills the middle
row. The remaining transformations add arbitrary symmetric maps
$I\to I^*$ to $D_T$. After these are removed, the alternating part
is determined by the pairing
\[
 d_0=h_B(T)/\det M_T .
\]
Thus the radical acts simply transitively on the eliminated
coordinates. Setting them to zero gives a section regular for every
$d_0$. For $z_Y\in Y$, absorbing $M_T$ in the old frame sends the
class of $(z_Y,T)$ to $(M_Tz_Y,d_0)$ and identifies the quotient of this chart
by the radical with $Y\times\mathbb A^1$.

A Levi element with quotient-plane block $R_I$ and similitude $m$
acts by $R_I$ on $Y$ and by $m/\det R_I$ on $d_0$. The map from
its Borel to the old plane Borel times $\Gm$ given by these two
entries is onto. The kernel is a Borel of $\mathrm{Sp}(W')$,
trivial if $r=2$. In that case $R_I$ and $m$ are still independent.
Over $d_0\ne0$ the old open Borel orbit thus gives an open orbit.
Its stabilizer is an extension of the old stabilizer by this
connected kernel, since each lift admits a unique unipotent
correction. This proves the assertion on the open Borel stabilizer.

\smallskip\noindent\emph{The integral eigenvaluation.}
Use the torus of $\mathrm{Sp}(W)\times\Gm$ mapping to $L$ by
$(l,s)\mapsto sl$. Order the quotient-plane basis so that
$R_I=\operatorname{diag}(s/\tau_2,s/\tau_1)$ for symplectic torus
coordinates $\tau_i$. Write $(\lambda;p,q)$ for a rational Borel eigencharacter on
$Y$, with full spectator entry $\lambda$. On functions its lift by
the chart has entries $(\lambda;-q,-p;p+q)$, the last entry being
the exponent of $s$. The function $d_0^{-1}$ has weight
$\gamma=e_1+e_2$, where $e_i$ is the character of $\tau_i$. All
eigencharacters are uniquely an old lift plus $b\gamma$ with
$b\in\mathbb Z$, by the product chart. In coordinates
$(\lambda;x_1,x_2;\epsilon)$ the trailing symplectic entries vanish
and
\begin{equation}\label{eq:columns-lattice}
 p=\frac{\epsilon+x_1-x_2}{2},\qquad
 q=\frac{\epsilon-x_1+x_2}{2},\qquad
 b=\frac{\epsilon+x_1+x_2}{2}.
\end{equation}
This includes the integral constraint
$\epsilon\equiv x_1+x_2\pmod 2$ and the condition that
$(\lambda;p,q)$ belong to the old lattice.

The polynomial $h_B$ in the second column is primitive and linear
over the ring of the first column, since its coefficients are
independent linear forms. Its zero is prime and reduced. This
property descends along the principal $K$-bundle $Y\times U\to X$.
Independent isotropic columns meet $\det M_T\ne0$ for every $r\ge2$.
There $d_0$ is a parameter and every nonzero rational eigenfunction
from $Y$ is a unit at the generic point of $d_0=0$. The order
of the eigencharacter in \eqref{eq:columns-lattice} along the Gram
prime is therefore $-b$. On the complement $X^\times$ of this
prime the nondegenerate planes form a homogeneous base. Its plane
stabilizer in $L$ projects onto $K$ with kernel $\mathrm{Sp}_{2r-2}$,
since a similitude on the plane extends to the perpendicular with
the same multiplier. The fiber of $X^\times$ over a plane is $Y$,
and its old homogeneous open orbit gives the new homogeneous open
orbit fiberwise.
Thus the other stable primes are the closures of the bundles of old
stable primes. The chart gives their old orders on the lifted
weights and order zero on $\gamma$.

\smallskip\noindent\emph{The roots and the spin multiplier.}
We compute the walls from multiplication on $X^\times$. Changing a
column determinant sets $h_B=1$, leaving the column group $\SL(B)$.
Hence, with $\mathcal F_1=\{T:h_B(T)=1\}$,
\[
 \mathbb C[X^\times]
     =(\mathbb C[Y]\otimes\mathbb C[\mathcal F_1])^{\SL(B)} .
\]
Here $X^\times$ is affine, as the bundle with affine fiber $Y$ over
the reductive homogeneous space of nondegenerate planes. A scalar
$s$ on $W$ acts on this presentation by the old scalar $s$ on $Y$,
since the simultaneous change of source frame $sI_B$ restores $h_B=1$.

Filter the frame ring by total column degree. Its associated graded
is the ring of the quadric $h_B=0$, by taking the top terms of the
principal ideal $(h_B-1)$. This quadric is normal, with singular
locus the origin. The complement of its full-rank frames has
codimension $2r-2$. The full-rank orbit has stabilizer in
$\mathrm{Sp}(W)$ equal to the radical of the isotropic two-plane
parabolic extended by $\mathrm{Sp}(W')$. In a spatial irreducible,
the radical-fixed vectors form the irreducible Levi module on the
highest weight line. Taking $\mathrm{Sp}(W')$-invariants retains
precisely the highest weights $(i_1,i_2,0,\ldots,0)$ with
$i_1\ge i_2\ge0$. The matrix coefficients on the orbit, extended
by normality, pair each such type with $\operatorname{Sym}^{i_1-i_2}B$
on $\SL(B)$ in degree $i_1+i_2$. Consequently an old type
$(\lambda;p,q)$ with $p\ge q$ pairs with all and only the types
$i_1-i_2=p-q$, with scalar exponent $p+q$.

For a nonzero projection of a product of two irreducible summands to
a third, call the sum of the input highest weights minus the output
highest weight its tail. Every new tail projects to an old tail.
The degree filtration shows that it equals the lift of that tail
plus a nonnegative multiple of $\gamma$. All the old tails occur
with this multiple zero. Indeed, restrict the graded frame ring to
the $2$ by $2$ matrices in a fixed isotropic plane and evaluate at
its identity frame. Restriction onto the polynomial ring of these
matrices is surjective. In degree $i_1+i_2$ the right type
$\operatorname{Sym}^{i_1-i_2}B$ comes from the unique spatial type
$(i_1,i_2)$, and the matrix coefficients of
$\det^{i_2}\operatorname{Sym}^{i_1-i_2}$ give the full pairing at
the identity. Thus after contraction, evaluation maps this summand
onto its old summand in $\mathbb C[Y]$. It is multiplicative, so an
old nonzero product projection occurs in top degree. There is also
a pure tail $2\gamma$. The primitive part of $Tb_1\wedge Tb_2$
on $\mathcal F_1$ has nonzero constant squared norm. In an adapted
symplectic basis it is the first symplectic bivector minus $1/r$
times the sum of the $r$ basis bivectors, which are orthogonal of
equal nonzero norm.

For a multiplicity-free affine domain the cone of tails is the
negative dual of the invariant valuation cone. Indeed an invariant
valuation is constant on the nonzero elements of each irreducible
summand, and every product projection gives its valuation inequality.
Conversely take the minimum of a functional satisfying these
inequalities on the nonzero summands of each function. Among
summands attaining the minimum in each input, choose the largest
under a generic strictly dominant linear functional. Their Cartan
product is nonzero, as one sees by multiplying their highest matrix
coefficients on the group. It cannot cancel, since every lower
product weight differs by positive roots and summands of higher
valuation cannot contribute to this component. This proves multiplicativity and
gives the valuation on the function field. The preceding calculation
therefore replaces the old plane simple root by
$\sigma=e_1-e_2$ in the old normalized roots, retaining their
spectator entries, and adds the primitive root $\gamma$. The
embedding of the old root lattice takes its plane simple root to
a simple root, so it preserves primitivity.

Put $Q=\check F_0$ and $P_L=\check L=\mathrm{GSpin}(V)$ with
$\dim V=2r+1$. The old $\SL(B)$ acts freely, so some regular
function type on the affine $Y$ has $p-q\ne0$. The old plane coroot
takes this value on its highest weight. Hence the plane simple root
is active by part~1 of Proposition~\ref{prop:input-rank-one-rules},
applied to the open homogeneous orbit of $Y$.
On the new chart node $1$ acts as this old
plane node, and the nodes $3,\ldots,r$ act trivially after the
radical quotient. Node $2$ moves the divisor $\det M_T=0$ on
$X^\times$. Thus the passive nodes are the old spectator nodes and
$3,\ldots,r$ on the symplectic side. In the odd orthogonal vector
space take
\[
 V=(A\otimes E_0)\perp V_{\mathrm t},\qquad
 V_{\mathrm t}=\operatorname{Sym}^{2r-4}\mathbb C^2 ,
\]
with the product of area forms on the first summand. The principal
Arthur on the new passive nodes acts on $V_{\mathrm t}$, fixes
$A\otimes E_0$ and lifts uniquely to $P_L$. The spectator action
is the old Arthur evaluated on the same $\SL_2$.

In the inverse image of $\mathrm{SO}(A\otimes E_0)$ in $P_L$ write
the spin-four coordinates as $[a_0,j_0,c]$, where
$a_0,j_0$ have determinant one and $(-1,-1,-1)$ is divided out.
Then $a=ca_0$, $j=c^{-1}j_0$ give precisely $C$. The vector action
is $a\otimes j$, the multiplier is $N=c^2$, and the physical plane
projection of Proposition~\ref{prop:enlargement} is
$cj_0=Nj=\pi(a,j)$. In particular $\det\pi=N$ and
$\ker\pi=\SL(A)$. The torus exponents on $a$ and on $\pi$ are,
respectively,
\[
 \frac{\epsilon\pm(x_1+x_2)}2,\qquad
 \frac{\epsilon\pm(x_1-x_2)}2 .
\]
The second pair is exactly $(p,q)$. On each open Borel orbit the
eigenlattice is the annihilator of the stabilizer's image in the
Borel torus. That image is connected, so the eigenlattice is
saturated. In particular it contains the normalized roots, which
are integral characters in its rational span. Thus the lattice
$\Xi$ of Proposition~\ref{prop:input-rank-one-rules}, part~3,
is the eigenlattice on each side. For the old adapted subgroup
$D\subset Q\times\check K$, equation~\eqref{eq:columns-lattice}
identifies the new adapted torus with the maximal torus of
$D'=(1\times\pi)^{-1}D$ above the old one.

In the two factors of $\mathrm{Spin}_4$ the cocharacter $\gamma$
has exponents $(1,-1)$ on $a$ and $(0,0)$ on $\pi$. For $\sigma$
the pairs are $(0,0)$ and $(1,-1)$. Thus the rank-one group for
the new ambient root $\gamma$ is $\SL(A)$, and the root groups
for $\pm\sigma^\vee$ lie in $\SL(E_0)$, where $\pi$ is the
identity. Write $\alpha_K$ for the old plane simple root. By
part~3 of Proposition~\ref{prop:input-rank-one-rules}, an old
normalized root meeting this $A_1$ factor is either $\alpha_K$ or
$\alpha_K+\alpha_F$ for a spectator simple root $\alpha_F$. The first
gives the ambient root $\sigma$ after attachment. The second gives
$\sigma+\alpha_F$. In the Levi on these two nodes the semisimple
factors both have type $A_1$. On an old lift $\sigma^\vee$ takes
the value $x_1-x_2=p-q$ of $\alpha_K^\vee$, which agrees with
$\alpha_F^\vee$ by part~3. Both $\sigma^\vee$ and $\alpha_F^\vee$
vanish on $\gamma$. The diagonal rank-one map of
part~3 therefore uses the $\sigma^\vee$ root homomorphism in
$\SL(E_0)$ together with the original $\alpha_F^\vee$ root
homomorphism in $Q$, up to torus conjugacy. Its image under
$1\times\pi$ is the old diagonal. For roots supported on the
spectator the single-root data and embeddings agree throughout.
These rank-one images and the integral torus lie in $D'$, contain
the kernel $\SL(A)$ and project onto the generators of $D$. They
therefore generate $D'$. The uniqueness in part~3 gives this as
the adapted image for compatible pinnings. It is connected since
$D$ and the kernel of $\pi$ are connected.

\smallskip\noindent\emph{Colors and the new cotangent plane.}
On the homogeneous open orbit, the chart $\det M_T\ne0$ retains the
old colors. Its complement there has one divisor, the closure of
the locus on which $M_T$ has rank one. Indeed on $h_B=1$ the top rows
satisfy one nonconstant affine-linear equation over a rank-one
matrix and given middle rows. The rank-one locus is irreducible
and its determinant vanishes simply. The rank-zero locus has
codimension four when nonempty. Only the second simple parabolic
moves the new color, since the others preserve the leading quotient
plane and the second can change it. Its simple root $\alpha_2$
spans none of the spherical-root rays computed above. Hence neither
$\alpha_2$ nor $2\alpha_2$ is a spherical root in Knop's convention.
By Proposition~\ref{prop:input-rank-one-rules}, part~1, this node
has type~\textup{(b)}, and the new color has order $\alpha_2^\vee$ on the
eigenlattice. This is $x_2$ if $r=2$ and $x_2-x_3=x_2$ if
$r>2$. Equivalently its order in \eqref{eq:columns-lattice} is
$b-p$. In particular its value on $\gamma$ is one.

This color has no type~$T$ mover. For the higher even spheres,
part~2 of Proposition~\ref{prop:input-rank-one-rules} requires
its order to equal half the associated spherical coroot. Every
old associated coroot vanishes on $\gamma$. The half-coroot of
$\gamma$ itself takes the value $(x_1+x_2)/2$, which differs from
$x_2$ on a lift with $x_1-x_2=p-q\ne0$. Thus the new color
contributes in none of these cases. Each retained color has order
zero on $\gamma$, since $d_0^{-1}$ is a unit along it in the
homogeneous chart. This also excludes $\gamma$ as a higher
even-sphere root for a retained color.

For retained nodes the minimal parabolics on the chart act through
the old ones, with the same type~$T$ localizations. A higher
even-sphere root must have connected support of type $B_n$ for
$n\ge2$ or of type $G_2$, by part~2. The lifted old roots meeting
the plane have support either at node $1$ alone or at node $1$
and the disconnected node $\alpha_F$, by part~3. For supports wholly
in the spectator, dividing the parabolic by its radical removes the
column unipotents, the remaining plane Borel and the extra torus
coordinate. The resulting adjoint homogeneous space is the old
localization. This identifies all the contributing colors.

To compare multiplicities and central characters, take a central
torus extension of $F_0$ with simply connected derived group. The
old open homogeneous stabilizer is connected. On the ambient flag
variety its identity component has an open orbit. All its translates
coincide by irreducibility, and the stabilizer of a flag there is
connected by hypothesis. The new open stabilizer maps onto the old one with
perfect connected kernel $\mathrm{Sp}_{2r-2}$ by the nondegenerate
plane description. These statements also hold in the auxiliary
extension. The two open stabilizers thus have the same torus
quotient by the intersection of their character kernels. Using this
quotient as an extra torus gives separating covers on both sides.
Indeed on the ambient group with simply connected derived group
each pulled-back color has a prime equation by factoriality and
connectedness of the stabilizer. Its equation is a Borel and
stabilizer semi-invariant, since the units modulo constants are
characters and form a discrete lattice. Each equation is invariant
under the common kernel of the stabilizer characters, so descends
to the cover. For each color $D_i$ let $\vartheta_i$ be the
eigencharacter of this equation. Its orders are
$b_{D_j}(\vartheta_i)=\delta_{ij}$, since the group maps smoothly
onto the cover. Sending the $i$-th standard basis vector to
$\vartheta_i$ splits the map
$\vartheta\mapsto(b_{D_j}(\vartheta))_j$ integrally. Dually the color
orders freely span a direct summand on each of the two covers.

On the covers the same chart carries the common character torus
along with the spectator. Every retained color has its old order
on the old lifts and order zero on $\gamma$. The new $\SL(A)$
reflection fixes these orders. Dominance comparisons among their
Weyl translates use just the old simple roots, since the new simple
root is the only one nonzero on the new coroot. Taking maximal
dominant translates on the covers and restricting therefore pulls
back the old color representations with their multiplicities. The
stable-prime calculation gives the same pullback for the old
boundary terms. For the Gram prime its order $-b$ is the negative
of the first exponent on $a$, the lowest weight of $A^*$. This
module is irreducible already on $\SL(A)$. The stable-divisor rule
of Notation~\ref{not:forward} adds $T^*A^*$, identified by
cotangent exchange with $R=T^*A$. This proves the
asserted coefficient including its scalar character. The invariant
forms may be identified by Theorem~\ref{thm:coefficient}.

\smallskip\noindent\emph{The tensor with its two spatial moments.}
Apply the preceding geometric computation with $F_0=H=K$,
$\rho=\operatorname{id}_K$, and $W_0=0$. The old space
is the group period $(K\times K)/\operatorname{diag}K$.
Its opposite flags have torus stabilizer. Its matrix coefficients
pair each representation with its dual, giving the graph of based
opposition in the two dual frames. The single normalized root uses
the two plane roots diagonally, there are no passive nodes, and
there is no even-sphere color or stable boundary. In matrix bases
write $\theta(k)=k^{-t}$, absorbing the constant conjugation for
the pinning. The new space in this specialization is exactly $U$
under the physical action $(k,l)T=lTk^{-1}$. Its adapted group,
coefficient and Arthur are consequently
\[
 \{(\theta(\pi(c_1)),c_1)\mid c_1\in C\}\ \subset\ \check K\times P_L,
 \qquad R,\qquad (1,\varphi_{\mathrm t}),
\]
where $\varphi_{\mathrm t}$ is the lifted tail action. The chart
proved sphericity and connected open Borel stabilizer for this
module, and its volume is its coordinate volume. Theorem~\ref{thm:linear}
therefore identifies its \emph{actual} regular vacuum with the
neutral induction for this graph on $\check K\times P_L$, for all
$r\ge2$.

Put $\mathfrak k=\operatorname{Lie}(\check K)$,
$\mathfrak c=\operatorname{Lie}(C)$ and
$\mathfrak p_L=\operatorname{Lie}(P_L)$. Let $e_L,f_L$ be the
raising element and lowering covector of $\varphi_{\mathrm t}$.
By Notation~\ref{not:slice} a point of the marked kernel has frames
$(k_0,g)\in\check K\times P_L$, coefficient $(v,u)\in R$, and body
covectors $\zeta\in\mathfrak k^*$,
$\xi\in f_L+(\mathfrak p_L^*)^{e_L}$ with
\begin{equation}\label{eq:columns-kernel}
 (d(\theta\circ\pi))^*\zeta+\xi|_{\mathfrak c}=\mu_R(v,u),
 \qquad \mu_R(v,u)(a',j')=u(a'v).
\end{equation}
The two spatial moments are $\zeta_{\rm in}=\operatorname{Ad}_{k_0}^*\zeta$
and $\operatorname{Ad}_g^*\xi$. Frame change by $c_1$ multiplies
$(k_0,g)$ on the right by $(\theta(\pi(c_1))^{-1},c_1^{-1})$
and acts on the body by the graph.

\smallskip\noindent\emph{Flatness over the incoming matrix.}
The inclusion $\mathfrak c\hookrightarrow\mathfrak p_L$ splits
as a $C\times\SL_2$-module map, with the Arthur $\SL_2$ acting
trivially on $\mathfrak c$. Dualizing the projection gives a
$C$-equivariant section $\iota$ of
$\operatorname{res}\colon(\mathfrak p_L^*)^{e_L}\to\mathfrak c^*$.
Also $f_L|_{\mathfrak c}=0$ by Arthur weight. In
\eqref{eq:columns-kernel} use the free coordinate
\[
 \xi-f_L-\iota\bigl(\mu_R(v,u)-(d(\theta\circ\pi))^*\zeta\bigr)
       \ \in\ \ker(\operatorname{res}).
\]
Now replace the free body coordinate $\zeta$ by $\zeta_{\rm in}$.
The inverse takes $\zeta=\operatorname{Ad}_{k_0^{-1}}^*\zeta_{\rm in}$.
Both changes respect the frame relation. Over $\mathfrak k^*$ the
kernel spectrum, in ordinary function notation for compensated
parity, is therefore the product
\begin{equation}\label{eq:columns-flat}
 \mathfrak k^*\ \times\
 \bigl((\check K\times P_L)\times^C
               (R\times\ker(\operatorname{res}))\bigr).
\end{equation}
The second factor is affine over the affine homogeneous frame
space. In particular the kernel algebra is free over the incoming
polynomial algebra, at every matrix.

\smallskip\noindent\emph{The middle reduction.}
Write $Z=\operatorname{Spec} A_Y$ in the same function convention,
with moments $\mu_Q$ and $\nu$. On a disc, a section of
$(Y\times U)/K$ with its outer torsors is equivalently a middle
$K$-torsor with a pair of sections on it. Pullback of the principal
bundle and descent are inverse, also on a string of modified
discs. On a bounded outer test the two $F_0$-frames bound the
position of the relative $H$-modification. In compatible Cartans
its cocharacter lies in the intersection of the $H$-lattice with
finitely many $F_0$-Weyl orbits. This bounds the middle position
under $\rho$ at every arrow. A simultaneous framing at jet order
$m_0$ is a torsor under $K(\mathbb C[t]/t^{m_0})$. Its smooth
dualizing shift cancels the relative jet dimension, and the volume
characters cancel on the middle modification. The descended ring
object is thus the middle pushforward of the extraordinary tensor
product of the two pulled-back ring objects. The identity
modification and the diagonal and trace on strings give its unit and
product, with the two outer polynomial actions retained.

The regular Satake transform of this middle product is the derived
tensor over $\Sym(\mathfrak k[-2])$ with twisted diagonal
$\check K$-invariants \cite[\S\S4.1--4.3, Thm.~4.2]{nakajima-gluing}
\cite[Lem.~5.13(c), Prop.~5.15(b), Rem.~5.21 and erratum]{bfn-ring}.
In the physical frames the diagonal is $s_0\mapsto(s_0,\theta(s_0))$.
Its moment equation is
\[
 \nu+(d\theta)^*\zeta_{\rm in}=0,\qquad
 \zeta_{\rm in}=\nu^t .
\]
The positive transpose also records the action on degree-two
operators. Indeed reversal of a modification dualizes the Satake
representation and fixes the equivariant classes of the unit. A
graded tensor switch on the free Satake modules is determined by
its action on representations and on the linear polynomial
generators, by applying it to the maps from a free representation
to the unit. After the transpose, the trace is fixed and the only
possible further action on the traceless matrix is a sign, by
equivariance and the invariant quadratic form. On the minuscule
plane, reversal followed by determinant translation takes the
position $(1,0)$ to $(0,1)$. Returning by the permutation matrix
exchanges the two Chern roots of the stabilizer. In the spectral
plane the identification $\det\otimes E_0^*\simeq E_0$ takes the
transposed traceless tautological matrix to its negative. An extra
minus sign would fix this endomorphism and both symmetric
polynomials, hence both Chern roots. This fixes the physical switch
on the full matrix.

Resolve the diagonal of $\mathfrak k^*$ by its finite Koszul
complex. Formula~\eqref{eq:columns-flat} makes all higher
polynomial Tor groups vanish, also after transpose and for any old
moment map. There are finitely many Koszul degrees, so this
calculation passes to cohomology even for old gradings unbounded
below. Rational $\check K$-invariants are exact over $\mathbb C$.
We may now impose the displayed equation as an ordinary scheme
equation. Use the twisted middle action to set $k_0=1$. Then
$\zeta=\nu^t$ and $(d(\theta\circ\pi))^*\zeta=-(d\pi)^*\nu$.
After this choice the residual $c_1\in C$ acts on $Z$ by
$\pi(c_1)$. We obtain the associated bundle
\begin{equation}\label{eq:columns-reduction}
 P_L\times^C
 \left\{(z,v,u,\xi)\in Z\times R\times
       \bigl(f_L+(\mathfrak p_L^*)^{e_L}\bigr)
       \ \middle|\ 
       \xi|_{\mathfrak c}=(d\pi)^*\nu(z)+\mu_R(v,u)\right\}.
\end{equation}
Its two outer moments are $\mu_Q(z)$ and $\operatorname{Ad}_g^*\xi$.
Inserting the incoming frame recovers the level before quotient,
so the formula holds over arbitrary test algebras.

Pair orthogonal matrices by half the vector trace. On
$A\otimes E_0$ the traceless block of $\xi$ is
$(vu)_0\otimes1+1\otimes\nu(z)_0$, with subscript $0$ denoting
traceless part. Indeed restriction of half the vector trace to each
plane factor is the ordinary matrix trace. At
$(I_A,-I_{E_0})\in\mathfrak c$ we have $d\log N=2$ and
$d\pi(I_A,-I_{E_0})=I_{E_0}$. Evaluation gives
\[
 2y=\operatorname{tr}\nu(z)+u(v).
\]
The Gram divisor on $X$ supplies the cotangent summand $R$. The
scalar identity is polynomial on \eqref{eq:columns-reduction} and
holds there also at $u(v)=0$ and at singular values of the old
matrix. The neutral
dilation gives $v,u$ weight one. The cross term pairs the active
four-space with the highest line of $V_{\mathrm t}$, hence has
weight $2r-2$. On the cyclic tail the skew endomorphisms commuting
with $e_L$ are its odd powers $e_L^{2i-1}$, $1\le i\le r-2$.
Their slice parameters have weights $4i$. The frame $g$ is
multiplied on the right by the inverse Arthur diagonal, and $z$
keeps its old dilation.

\smallskip\noindent\emph{Identification with the prescribed induction.}
Use the old marking to replace $Z$ in \eqref{eq:columns-reduction}
by $M_Y$. In its incidence presentation let $s_Y$ be the old
coefficient, $\beta$ the spectator body covector and $b_K$ the
old plane body covector. The latter ranges in $\mathfrak k^*$
since the old plane Arthur is trivial. Their equation is
$(\beta,b_K)|_{\operatorname{Lie}D}=\mu_{S_Y}(s_Y)$. Trivialize
the frames locally and absorb the old plane frame using the
surjection $\pi$. In this gauge $\nu=b_K$, and the remaining
group is exactly $D'$. The two equations combine into
\[
 (\beta,\xi)|_{\operatorname{Lie}D'}
     =\mu_{(1\times\pi)^*S_Y\oplus R}(s_Y,v,u).
\]
Conversely testing this equation on $\ker d\pi$ shows that
$\xi|_{\mathfrak c}-\mu_R(v,u)$ is $(d\pi)^*b_K$ for a unique
$b_K$. This is a linear recovery over any base. Testing on lifts
of $\operatorname{Lie}D$ gives the old equation. The two slices
are in separate ambient factors and together are the slice for
the diagonal Arthur. The spectator and tail Whittaker constraints
commute, so we may reduce in stages. On the section with constant
old plane frame its cotangent Liouville term vanishes. The
remaining frame and coefficient forms descend
to the prescribed reduction form. Thus the integral group and
coefficient computed from the columns give precisely
\eqref{eq:columns-reduction} with $Z=M_Y$. Its unit, both spatial
moments, and its neutral grading with compensated parity give the
required marking.
\end{proof}

\begin{corollary}\label{cor:columns-central}
Let $H_1\subset F_1$ be connected complex reductive groups with
closed inclusion. Fix a positive integer $m$, let $U_0$ be an $H_1$-module, and for
$1\le i\le m$ let $\rho_i\colon H_1\to\SL(B_i)$ be actions on
planes. Let $Z_f\subset H_1\cap Z(F_1)$ be finite, acting
trivially on $U_0$ and on each $B_i$ through a scalar character
$\varepsilon_i\colon Z_f\to\{\pm1\}$. For each
$i$ let $W_i$ be symplectic of dimension $2r_i\ge4$ and put
$L_i=\mathrm{GSp}(W_i)$. Write $\Gamma_o$ and $\Gamma_n$ for the
graphs of $z\mapsto(\varepsilon_i(z)I)_i$ on the $B_i$ and on the
$W_i$, respectively. Form the two bundles
\[
 \begin{aligned}
 G_o&=(F_1\times\textstyle\prod_i\SL(B_i))/\Gamma_o,&
 Y_\Gamma&=G_o\times^{H_o}U_0,\\
 G_n&=(F_1\times\textstyle\prod_i L_i)/\Gamma_n,&
 X_\Gamma&=G_n\times^{H_n}
       \bigl(U_0\oplus\textstyle\bigoplus_i\operatorname{Hom}(B_i,W_i)\bigr),
 \end{aligned}
\]
where $H_o$ is the image of the graph of $(\rho_i)_i$ and $H_n$
is the image of $H_1\times\prod_i L_i$. The action on the $i$-th
tensor is $T_i\mapsto l_iT_i\rho_i(h_1)^{-1}$. Suppose $Y_\Gamma$
is spherical with connected open Borel stabilizer and has a
specified inverse-right eigenvolume of character $\eta$, viewed
on $F_1$. Then $X_\Gamma$ is spherical with connected open Borel
stabilizer and has an inverse-right eigenvolume of character
$\eta\prod_i\mathrm{sim}_i^{-2r_i}$. A marking of $Y_\Gamma$
induces a marking of $X_\Gamma$ for these characters.
\end{corollary}

Here a single element of $Z_f$ can change signs on several planes.
This is the simultaneous attachment in
Proposition~\ref{prop:mixed-reduction}\textup{(ii)}.

\begin{proof}
We extend the plane frames by scalars, apply
Proposition~\ref{prop:columns} on the resulting products, and
descend through the scalar actions.

\smallskip\noindent\emph{Extension of the old frames.}
Put $T_s=\Gm^m$ and write $\mathbf{s}=(s_1,\ldots,s_m)$ for its
points. Set $G_e=(F_1\times\prod_i\mathrm{GL}(B_i))/\Gamma_o$. The determinants
give $G_e/G_o=T_s$. The bundle $Y_e=G_e\times^{H_o}U_0$ fibers
over $T_s$ with fiber $Y_\Gamma$ over $1$. Compatible Borels in
$G_e,G_o$ have the same stabilizer at this fiber and the larger
Borel acts transitively on the base.

The marking extends from $Y_\Gamma$ to $Y_e$ by inflation along
$\check G_e\to\check G_o$. To see this on the vacuum, an arc of
$Y_e$ projects to a unit in each torus coordinate. A modification
between two such arcs must have valuation zero in every determinant.
On precisely these components the reduced Grassmannian is the one
for $G_o$, since a determinant unit can be removed by an integral frame.
On the arc tests, $G_e(\cO)$ is transitive on the base arcs and the
stabilizer at the identity arc is $G_o(\cO)$. Fixing these base arcs
therefore recovers the old tests on each modification string, with
the relative logarithmic volume. Their products and spatial
operators agree, with the extra determinant Chern classes zero on
the fixed fiber. The surviving labels are exactly the
$\check G_o$-representations inflated to $\check G_e$.

For the independent induction, a Borel character on $G_e$ occurs
if and only if its restriction occurs on $G_o$, by the equality of
open stabilizers. Pulling the torus base back by $s_i\mapsto s_i^2$
trivializes the family as $Y_\Gamma\times T_s$ by scalar frames.
The finite changes of frame here are central elements of $G_o$ and
preserve each old prime. Thus root directions, adjoint parabolic
localizations and orders of primes are the old ones, also on a
pulled-back separating cover. The determinant coordinates are
units. It follows that the adapted group is the full inverse image
of the old one and the coefficient is inflated. The added central
torus in this inverse image has zero body moment and is divided
out of the spatial frame. This recovers the old neutral induction
and its moment inflated to $\check G_e$. Multiplying the relative
logarithmic volume by a Laurent unit on the base does not change
the shifts on the surviving labels.

\smallskip\noindent\emph{The connected scalar quotients.}
Let
\[
 Z_*=\{(z,(\varepsilon_i(z)^{-1})_i):z\in Z_f\},\qquad
 F_*=(F_1\times T_s)/Z_*,\qquad H_*=(H_1\times T_s)/Z_* .
\]
There are honest plane representations
$\rho_i^*([h_1,\mathbf{s}])=s_i\rho_i(h_1)$ of $H_*$, and their
determinants $s_i^2$ extend to $F_*$. Use
$F_*\times\prod_i\mathrm{GL}(B_i)$ with the graph of $H_*$ for
the old product, and $F_*\times\prod_i L_i$ with
$H_*\times\prod_i L_i$ for the new product. The maps to $G_e$ and
$G_n$ both have the form
\[
 ([f_1,\mathbf{s}],(l_i)_i)\longmapsto[f_1,(s_i^{-1}l_i)_i].
\]
Each kernel is the connected central torus
$\mathbf{s}\mapsto([1,\mathbf{s}],(s_i I)_i)$. It lies in the stabilizer and acts
trivially on every fiber summand. Setting $\mathbf{s}=1$ leaves exactly
the indicated finite graph of signs. Thus the product and quotient
have the same variety at each end, and the open Borel stabilizers
on the product are the full preimages of those on the quotient.

We spell out the descent of a marking on these two products.
Denote either group map by $q_c\colon J_c\to J_b$, and denote the
actual spectrum and the independent induction for $J_b$ by
$Z_b$ and $M_b$. Take as characters $\delta_i$ of $J_c$ the
determinants of its external defining spaces. On the central kernel
they are the powers $s_i^2$ at the old end and $s_i^{2r_i}$ at the
new one. Thus $(q_c,(\delta_i)_i)\colon J_c\to J_b\times T_s$
is a finite central isogeny. Write $S=\check T_s$ and let $\Delta$
be the kernel of the dual isogeny $\check J_b\times S\to\check J_c$.
Its projection to $S$ is injective because $\check J_b\to\check J_c$
is injective. For volumes pulled back from $J_b$ the two spaces
for $J_c$ are
\begin{equation}\label{eq:columns-central-quotient}
 (Z_b\times T^*S)/\Delta,\qquad (M_b\times T^*S)/\Delta ,
\end{equation}
with the central group translating the $S$-frame.

Indeed $T_s$ acts trivially in the $J_b\times T_s$ presentation.
Its regular vacuum has one group-algebra basis element for each
torus modification and the disk-frame polynomial parameters, giving
$\mathbb C[T^*S]$. Passage through the isogeny keeps exactly the
Schubert components with cocharacters in the image lattice.
On those components the root groups map isomorphically, and a disk
frame lifts up to a finite central gerbe with trivial positive
cohomology over $\mathbb C$. This identifies the Schubert varieties
and the section tests, including strings of modifications and their
unit, trace and polynomial maps. The retained regular summands
are exactly the $\Delta$-invariants. On the independent side the
ineffective connected kernel of $q_c$ fixes the variety, so all
eigencharacters pull back from $J_b$. The colors, their separating
covers and the stable primes give the same orders. The adapted
group and Arthur lie in $\check J_b\subset\check J_c$. Taking the
spatial frame in the indicated dual isogeny leaves a free torus
covector and divides the product of the frames by $\Delta$. This
gives the second formula in \eqref{eq:columns-central-quotient}
with its full Lie moment.

A marking for $J_b$ passes to these quotients. For the converse,
both quotients map equivariantly by the torus frame to
$S/\operatorname{pr}_S\Delta$. Under any marking their two maps
differ by a constant translation. In fact their ratio is invariant.
Every invariant unit on the independent induction restricts on the
identity frame fiber to a unit on an affine space, by the
equivariant linear splitting of the slice restriction used in
\eqref{eq:columns-flat}. Transitivity on the frames gives the same
constant everywhere. Applying this to each torus character proves
the assertion about the maps. A central frame translation aligns
them and preserves the grading and the Lie moment. Take the fiber
of the aligned maps at $1$ and set the $S$-covector to zero.
Each class has a unique representative with $S$-frame $1$ since
$\Delta\to S$ is injective. This recovers a $\check J_b$-equivariant
marking of $Z_b$ by $M_b$ over the entire remaining Lie moment.

\smallskip\noindent\emph{Attachment and the volume characters.}
Write $d_i=2r_i$. On the old product use the character
\[
 \eta(f_1)\prod_i(\det(l_i)/s_i^2)^{-d_i}.
\]
It comes from $G_e$ and restricts to the given character on $G_o$.
The exterior plane groups act freely since $H_*\hookrightarrow F_*$.
Apply Proposition~\ref{prop:columns} successively. After any
attachments the stabilizer with the remaining plane frames
suppressed is $H_*$ times the completed $L_i$, still embedded
in the spectator $F_*$ times those same $L_i$. Each remaining
determinant $s_i^2$ still extends. The proposition gives
connected open stabilizers at each stage and yields the product
marking with character
\[
 \eta(f_1)\prod_i s_i^{2d_i}\mathrm{sim}(l_i)^{-d_i}
   =\eta(f_1)\prod_i\mathrm{sim}(s_i^{-1}l_i)^{-d_i}.
\]
The last expression is the specified character on $G_n$. The
connected scalar quotient carries the open orbit onto an open
orbit with connected stabilizer, and
\eqref{eq:columns-central-quotient} descends the marking to $G_n$.
\end{proof}

\section{The full spatial moment on the original group}\label{sec:10-marking}

We retain the ordinary polarization and the moment convention of
Section~\ref{sec:02-notation}. We first compare the vacuum and the
induced space under the changes of group in
Proposition~\ref{prop:integral-references}. We then recover the Arthur
grading from the spatial moment and the grading of the arc vacuum.
Throughout, an ungraded comparison means a unital equivariant
isomorphism of the underlying ordinary algebras over the full spatial
moment. Write $\mu_{A_X}^*$ for the structural Lie map of the vacuum.
We use the invariant form of Theorem~\ref{thm:coefficient} on each
prescribed coefficient. Conjugating the inducing data by $c\in P$
changes the slice representative to
$[gc^{-1},s,\operatorname{Ad}_c^*\xi]$ with the transported
coefficient action. Its spatial moment is still $\operatorname{Ad}_g^*\xi$.

\paragraph{Modifications of a bundle.}
Write $\iota\colon H\hookrightarrow G$ for the inclusion in a presentation
$X=G\times^H W$ and put $L=W(\cO)$. A section of the associated
$X$-bundle is an $H$-reduction together with a section of its
$W$-bundle. Consequently
a modification between two integral sections, in a frame for the first
reduction, consists of
\[
 hH(\cO)\in\operatorname{Gr}_H=H(\cK)/H(\cO),
 \qquad w\in L\cap hL.
\]
The spatial Satake test is taken at $\iota(h)G(\cO)$. In right-action
coordinates $(x,g)$ write $y=xg=g^{-1}x$. Proper adjunction for a
bounded test in the first slot of
$\operatorname{RHom}(T_V\star_\eta\arcobj,\arcobj)$ truncates the
fixed arc $x$. It gives the dualizing coefficient of this incidence
with twice the dimension of the fixed jet space subtracted
\cite[Prop.~8.3.1]{bzsv}. At level $n$ the smooth changes of
reduction frame contribute twice the dimension of the $n$-jets of
$G/H$. This cancels the same term in the $X$-jet dimension, leaving
the subtraction $2n\dim W$.

\smallskip\noindent\emph{Composition at finite precision.}
For first-slot morphisms $\alpha_i:T_i\star_\eta\arcobj\to\arcobj$,
the product tests $T_1\star T_2$ by
$\alpha_1\circ(T_1\star_\eta\alpha_2)$. Choose a middle frame on
the two bounded modifications. The lattices at the outer fixed,
middle and outer moving endpoints in this frame are
$h_1^{-1}L,L,h_2L$. Take $L_m=t^mL$
inside all three and denote their dimensions modulo $L_m$ by
$r_0,r_1,r_2$, respectively. Put $M=L/L_m$. The first and second
pair incidences at this precision, denoted by $U_1,U_2$, have maps
$s_i\colon U_i\to M$ recording the middle section. For
$j\colon U_1\times_M U_2\hookrightarrow U_1\times U_2$, the
composition of the two adjunctions uses the supported map
\[
 \omega_{U_1}\boxtimes\omega_{U_2}
       \longrightarrow j_*\omega_{U_1\times_M U_2}[2r_1].
\]
Indeed proper base change for the second test first imposes integrality
in the middle. Write $e_i$ for the projections from $U_1\times_M U_2$.
The exchange $e_2^*s_2^!\mathbb C_M\to e_1^!s_1^*\mathbb C_M$
is adjoint to the pullback along $s_1$ of the counit
$s_{2!}s_2^!\mathbb C_M\to\mathbb C_M$. Composing with the first
coefficient by the projection formula computes the two successive
adjunctions on the tests.
Factor $s_2$ as its graph in $M\times U_2$ followed by projection.
Translation by $-s_2$ identifies the graph counit with the Thom
class of the zero section. Pullback along $s_1\times 1$ gives the
class with support of $s_1-s_2=0$. Its Verdier dual is the displayed
map. Thus even at excess intersection composition uses the pullback
of the Thom class of the diagonal of $M$.

For fixed endpoint jets the surviving shift is
$-2r_0-2r_1+2r_1=-2r_0$. For moving endpoint jets it is
$-2r_1-2r_2+2r_1=-2r_2$. To return to a fixed outer cutoff
$t^nL$ inside the three lattices in the outer frame, take
$h_1L_m\subset t^nL$ uniformly on the bounded flags.
On both incidences with flags this change of precision is an affine
bundle with fiber $h_1^{-1}t^nL/L_m$, and smooth purity cancels its
dimension shift. Forgetting the middle modification is now proper,
since middle integrality is closed in the base change of the bounded
Schubert convolution projection. The final adjunction is its
dualizing trace, with the two Satake tests in convolution order.
These pullbacks, orientations and traces are equivariant for changes
of the finite middle frame and hence descend. This gives precisely
the Borel--Moore convolution of the space of triples
\cite[Prop.~2.1]{bfn-ring}. The identity modification gives its
oriented unit. The construction is natural in morphisms of the tests.

The components of $\operatorname{Gr}_H$ give an additive grading by
$\pi_1(H)=X_*(T_H)/\mathbb Z\Phi_H^\vee$, where $T_H$ is a maximal
torus and $\Phi_H^\vee$ is the set of coroots. If the component of a
modification of coweight $\nu$ occurs in the test of highest weight
$\lambda$, then $\lambda\equiv \iota_*\nu\bmod\mathbb Z\Phi_G^\vee$.
In particular $\langle\eta,\lambda\rangle=\langle \iota^*\eta,\nu\rangle$.
Two genuine volumes whose characters agree on $H$ give the same degree
and parity shifts on every occupied test.

\smallskip\noindent\emph{The endpoint and the regular Satake test.}
Write $d(g)=\val\eta(g)$. On a component of spatial label $\lambda$
this is $d_\lambda=\langle\eta,\lambda\rangle$. Let $E^x,E^y$ be
the dualizing pushforwards of the incidence to the modification
stack, renormalized by the jets of $x,y$, respectively. In the
$x$-frame the two lattices are $L,hL$. Modulo a common deep sublattice
their dimensions differ, moving minus fixed, by
$-\val\det_W(h)=d(\iota(h))$, by Proposition~\ref{prop:integral-references}.
Thus $E^y=E^x\langle-2d\rangle$ on that component.
The normalized translate shifts by $\langle d\rangle$, so the first
Hom uses $E^\eta=E^x\langle-d\rangle$. The endpoint involution
$\tau(x,g)=(xg,g^{-1})$ gives
$\tau^*E^\eta=E^y\langle+d\rangle$ since $d(g^{-1})=-d(g)$.
At a fixed charge $E^y\langle+d\rangle=E^x\langle-d\rangle$.
The shifts are additive on the flags just considered.

For an irreducible $V_\lambda$, rigid adjunction identifies the first
Hom with $\operatorname{RHom}(\arcobj,T_{V_\lambda^\vee}\star_\eta\arcobj)$.
Verdier duality fixes the perverse Schubert sheaf, and inversion sends
its support to $\lambda^*=-w_{0,G}\lambda$, where $w_{0,G}$ is the
longest Weyl element. In the regular sheaf
$R_G=\bigoplus_\gamma T_{V_\gamma}\otimes V_\gamma^\vee$ the
coefficient on this reversed support is $V_{\lambda^*}^\vee\simeq
V_\lambda$. To retain the action on operators, write the two
adjunctions on the equivariant modification stack as
\[
 \begin{aligned}
 R\Gamma_{G(\cO)}(R_G\otimes^!\tau^*E^\eta)
   &\simeq R\Gamma_{G(\cO)}(\tau^*R_G\otimes^!E^\eta)\\
   &\simeq \operatorname{RHom}(\mathbf1,R_G\star E^\eta).
 \end{aligned}
\]
Here $\otimes^!$ is extraordinary pullback of the exterior product
along the diagonal, and $\mathbf1$ is the convolution unit. The first
map changes variables by $\tau$. For the second, Verdier adjunction
gives $\operatorname{RHom}(\mathbb D F,E^\eta)$ with $F=\tau^*R_G$,
and the convolution dual of $\mathbb D F$ is $\tau^*F$. Both
comparisons are covariantly natural in $R_G$. A degree-two
endomorphism $m$ therefore goes first to $\tau^*m$ and then to
$\tau^*\tau^*m=m$. Reversing a flag
interchanges the order of the two arrows and preserves the supported
class and trace. The compensated ordinary product is commutative.

\smallskip\noindent\emph{Functions in a spatial frame.}
Choose compatible maximal tori $T_H\subset T_G$. For $K=H,G$, put
$\mathfrak t_K=\operatorname{Lie}(T_K)$ and $W_K=N_K(T_K)/T_K$.
Under Satake, the equality $X_*(T_K)=X^*(\check T_K)$ identifies
$\mathfrak t_K$ with $\operatorname{Lie}(\check T_K)^*$ equivariantly
for $W_K$. Thus
\[
 \operatorname{Spec}H^\bullet_{K(\cO)}(\mathrm{pt},\mathbb C)
 \simeq \mathfrak t_K/W_K
 =\mathfrak c_{\check K}
 =\operatorname{Lie}(\check K)^*/\!/\check K .
\]
The inclusion $\mathfrak t_H\hookrightarrow\mathfrak t_G$ induces
the base map $\bar\iota\colon\mathfrak c_{\check H}\to\mathfrak c_{\check G}$.
Write $\kappa_{\check K}\colon\mathfrak c_{\check K}\to
\operatorname{Lie}(\check K)^*_{\mathrm{reg}}$ for the pinned Kostant
section. Its universal centralizer $J_{\check K}$ has full group-scheme fiber
$J_{\check K}(u)=Z_{\check K}(\kappa_{\check K}(u))$.
In particular $J_{\check G}$ is a group scheme in
$P\times\mathfrak c_{\check G}$, where $P=\check G$.

Let $C_{H,W}$ be the spectrum of the ordinary equivariant Borel--Moore
convolution algebra of these modifications of $W$, using the moving
lattice normalization and omitting the spatial test. Its equivariant
parameter is $a_W\colon C_{H,W}\to\mathfrak c_{\check H}$. Over this
gauge base the homomorphism $\bar\iota^*J_{\check G}\to J_{\check H}$
gives an action of $\bar\iota^*J_{\check G}$ on $C_{H,W}$. Pulling
back once more along $a_W$ gives the group of frame changes at each
point of the branch. In the spatial frame the algebra and its moment are
\begin{equation}\label{eq:marking-frames}
\begin{gathered}
 A_X=\{F\in\mathbb C[P\times C_{H,W}]\mid
    F(gj,z)=F(g,jz),\ j\in(a_W^*\bar\iota^*J_{\check G})_z\},\\
 (g,z)\longmapsto\operatorname{Ad}_g^*\kappa_{\check G}(\bar\iota(a_W(z))).
\end{gathered}
\end{equation}
The equality of functions holds on $P\times(a_W^*\bar\iota^*J_{\check G})$.
For example, when $H=G=\SL_2$, $\bar\iota$ is the identity. Represent
the regular nilpotent covector by a matrix $N$ using the trace pairing.
The matrices in $\SL_2$ commuting with
$N$ are $\pm(I+sN)$, $s\in\mathbb C$. Their projective classes form
the connected fiber $J_{\check G}(0)\simeq\mathbb G_a$ in
$P=\mathrm{PGL}_2$.

With the reversed endpoint, the modification calculation pairs $R_G$ on
$\operatorname{Gr}_G$ with the dualizing pushforward of the $W$-lattices
on $\operatorname{Gr}_H$. Over each Iwahori cell the finite lattice
intersection is an affine bundle, whose orientation gives a pure
costalk after the jet subtraction.
On the larger Grassmannian one can apply graph adjunction first to the
direct image from a Bott--Samelson resolution of a Schubert variety.
Its fibers have affine pavings. At the last simple reflection the
preceding flag runs over a point and an affine root-group orbit in a
projective line. Root-group translation trivializes the preceding
gallery over each cell. The Bruhat cells of the terminal flag variety
have root-group lifts in the Iwahori \cite[Prop.~11.6, Cor.~11.7]{haines-pavings}.
Filtering these cells in Bruhat order gives the paving after projection
to the Grassmannian. The shifted direct image has pure stalks by this
paving and pure costalks
by proper duality. The decomposition theorem on each finite torus
quotient approximation splits off the Satake intersection complex,
since the resolution is an isomorphism on the dense cell
\cite[Thm.~2.1.2]{dc-semisimples}. Graph adjunction restricts to this
summand by naturality. It identifies the cohomology of the pairing
with the subspace where the two cup actions agree, with classes on
the smaller Grassmannian pulled back
from the larger one
\cite[Cor.~4.3.7, Lemmas~5.2.6, 6.3.1 and (6.3.2)]{ginzburg-purity}.
On a finite Schubert union choose a cohomology
basis and its dual Borel--Moore basis. Equality for each cup operator
is exactly equality of the coefficients of the two centralizer
coactions in this dual basis. Pushforward on Borel--Moore homology
for the inclusion induces the homomorphism of centralizers
\cite[Prop.~5.4.1]{ginzburg-purity}. Passing to the union and taking
$W_H$-invariants gives the equalizer in \eqref{eq:marking-frames}.
The graph counit commutes with the exterior product and the supported
composition above, so the equalizer has the product of functions.
It is a domain since $C_{H,W}$ is integral
\cite[Cor.~5.22]{bfn-coulomb}.

To identify the Lie map, fix $v\in\pLie$. In the regular-sheaf
realization on $T^*P$, write $(q,\xi)$ for the group and covector
coordinates. The residual polynomial operator $m_v$ multiplies by
$\langle\xi,v\rangle$. The polynomial action on the other side uses
$\operatorname{Ad}_q^*\xi$, by the change between the two cotangent
frames. The inverse of the regular matrix-coefficient identification
is evaluation at $q=1$, since an equivariant coefficient is obtained
from its value there by translation. At $1$ the two evaluations agree
on $v$. Thus $m_v$ in the double endpoint change acts by the pinned
generator $v$ on the vacuum unit, with its given sign and scalar
\cite[Lem.~5.13(c), Prop.~5.15(b)]{bfn-ring}. Equivariant cohomology
restricts the other covector to the Kostant section
\cite[Thm.~2.1.2(ii), (2.1.4)]{ginzburg-purity}. Setting
$\operatorname{Ad}_q^*\xi=\kappa_{\check G}(\bar\iota(a_W(z)))$ gives, in
the spatial frame $g=q^{-1}$,
\[
 \mu_{A_X}^*(v)(g,z)
    =\big\langle\operatorname{Ad}_g^*\kappa_{\check G}(\bar\iota(a_W(z))),v\big\rangle .
\]
Naturality of graph adjunction in $m_v$ gives this equality in the
equalizer, for central and semisimple generators alike.

\smallskip\noindent\emph{The ordered regular fiber.}
When $X$ is spherical, its projection makes $G/H$ spherical. The
image of $H$ in the adjoint group is again reductive and spherical,
since the flag varieties and the $H$-orbits on them agree. Brion's
regularity lemma gives a maximal torus as the centralizer of the
image of $T_H$ in the adjoint group \cite[\S2.3, Lemma]{brion-regular-torus}.
Every ambient root factors through that group, so its restriction to
$\mathfrak t_H$ is nonzero.

Let $U\subset\mathfrak t_H$ be the complement of the root hyperplanes
of $G$ and $H$ and the hyperplanes of nonzero $W$-weights. Over
$U/W_H\subset\mathfrak c_{\check H}$ the ordered cover is $U$.
For $x\in U$ its class $[x]$ satisfies
$\bar\iota([x])=[\iota_*x]\in\mathfrak c_{\check G}$.
We identify the centralizer action on the resulting
torus chart \cite[Thm.~4.1, Cor.~5.21]{bfn-coulomb}.
At finite precision the comparison with zero matter pushes the
incidence into the ambient lattice bundle on $\operatorname{Gr}_H$
and inverts smooth pullback for that bundle. On the torus modification
$t^\nu$ the image of its generator is the zero-matter monomial times
the Euler class of $t^\nu L/(L\cap t^\nu L)$, namely
$\prod_{\chi\ne0}\chi^{\max(0,-\langle\chi,\nu\rangle)}$, counting
the weights of $W$ with multiplicity. The difference of these exponents
under addition of two charges is the exponent in the torus convolution
product. All the multipliers are units on the chosen open, so Cartan
localization gives an isomorphism of algebras there.

Both operations in this comparison commute with cap product by a
class from $\operatorname{Gr}_H$, by the projection formula and
naturality of smooth pullback. In dual cohomology and homology bases
$a_i,b_i$ on each finite support the coaction sends $v$ to
$\sum_i b_i\otimes(a_i\cap v)$. It follows term by term that the
localized comparison intertwines the two coactions. For zero matter
this formula is the regular coproduct on the Borel--Moore Hopf
algebra $\mathbb C[J_{\check H}]$, dual to cup product. Hence
$J_{\check H}$ acts by translations. On pullback to $U$, the gauge
centralizer $J_{\check H}$ and the spatial centralizer
$\bar\iota^*J_{\check G}$ identify with the constant tori
$\check T_H$ and $\check T_G$, respectively. Under the inclusion of
Grassmannians the torus-fixed class at $t^\nu$ pushes forward to the
class at $t^{\iota_*\nu}$.
These classes are the character monomials of the localized
zero-matter tori. Thus the homomorphism from the ambient centralizer
is the integral dual map $p_H\colon\check T_G\to\check T_H$.
At the generic ordered parameter $x$, choose a frame taking
$\kappa_{\check G}(\bar\iota([x]))$
to the Cartan covector $\iota_*x\in\operatorname{Lie}(\check T_G)^*$.
The choices form a torsor under the split torus $\check T_G$, so a
frame exists over the ordered function field. In this frame
\eqref{eq:marking-frames} gives the affine homogeneous $P$-space and
its spatial moment
\begin{equation}\label{eq:marking-ordered}
 P\times^{\check T_G}\check T_H\simeq P/\ker p_H,\qquad
 [g,u]\longmapsto\operatorname{Ad}_g^*(\iota_*x).
\end{equation}
Here the Cartan covector vanishes on the root spaces of $\pLie$.
Localization in the gauge base and the flat ordered
base change both commute with the equalizer in \eqref{eq:marking-frames}.
Transitivity on the ordered fibers and Weyl descent give
$\mathbb C(\mathfrak c_{\check H})$ as the field of $P$-invariant rational
functions on the vacuum spectrum.

\begin{lemma}\label{lem:marking-finite}
Let $G_1\to G_0$ be a finite central isogeny of connected complex
reductive groups with kernel $Z$. Let
$H_0\subset G_0$ be connected reductive, $H_1$ the identity component
of its inverse image, and $W_1$ the pullback of an $H_0$-module $W_0$.
Suppose both $X_i=G_i\times^{H_i}W_i$ are spherical with connected
open Borel stabilizers. Use their ordinary cotangent polarizations, a
genuine inverse-right eigenvolume on $X_0$ and its pullback on $X_1$.
Write $p\colon P_0\to P_1$ for the
dual isogeny, $K=\ker p$, and $D_i\subset P_i$ for the adapted groups.
Then $p(D_0)=D_1$ for compatible choices, and
\[
 A_{X_1}=A_{X_0}^{K},\qquad
 M_{X_0}\simeq (P_0/D_0)\times_{P_1/D_1} M_{X_1}.
\]
The actions of $K$ on $A_{X_0}$ and on $M_{X_0}$ have kernel
$K\cap D_0$, and $P_0/D_0\to P_1/D_1$ is a torsor under
$K/(K\cap D_0)$. The comparisons identify the full moments via $dp$.
\end{lemma}

\begin{proof}
We compare the components of modifications, the integral adapted
Cartans and the coefficients in the slice.

\smallskip\noindent\emph{The invariant algebra.}
Put $L_i=X_*(T_{G_i})$ and $N_i=X_*(T_{H_i})$ for compatible tori.
View these lattices inside $L_0$. Then $N_1=N_0\cap L_1$, and the
coroot lattices on either side of each isogeny agree. A spatial test
for $P_0$ is trivial on $K$ precisely when its label belongs to
$L_1$. The reduced Grassmannians of the covering groups are the unions
of the corresponding components downstairs. Indeed each component is
a translate of the neutral Grassmannian of the simply connected
derived cover. For a label in $L_1$ the modifications in the test have
gauge component in the image of $N_1$. The Satake sheaf, the two
integral $W$-lattices and the convolution flags on these components
therefore agree. The finite kernels of the disk frame groups act
trivially, and taking their invariants is exact over $\mathbb C$.
This gives the first formula with its unit. The same identification
on Hecke morphisms identifies every linear moment generator via $dp$.

\smallskip\noindent\emph{The deck group.}
The map $X_1\to X_0$ is the translation torsor under $Z/(Z\cap H_1)$.
It is pulled back from the closed orbit. The translations belong to
the Borel, so the open cells and the orbits of their standard
parabolics are inverse images. Restricting invariant valuations and
extending them through the finite extension of function fields
identifies the rational valuation cones. Indeed the connected group
preserves each of the finitely many extensions of an invariant
valuation. The normalized wall roots are primitive in the common
ambient root lattice. The isogeny identifies each pinned root group
in the two duals. On a single-root localization it thus takes the
associated root vectors, and their diagonal sums for paired coroots,
to the corresponding vectors upstairs. These rank-one images determine
the adapted map by Proposition~\ref{prop:input-rank-one-rules}.
The parabolics preserving the open cells have the same simple Levi
roots. With compatible pinnings, $dp$ identifies their simple root
vectors, hence their sum, the principal raising element. It also
identifies the sum of their positive coroots, the principal
semisimple element, and the lowering element determined by the
triple relations. Since $\SL_2$ is connected, the resulting Arthur
homomorphisms agree under $p$.
The open Cartan uses the characters annihilating the open Borel
stabilizer. This lattice is saturated because that stabilizer is
connected. Together with the root subgroups it gives $p(D_0)=D_1$.

The restriction homomorphism
\[
 K=\operatorname{Hom}(L_0/L_1,\mathbb C^\times)
   \longrightarrow \operatorname{Hom}(N_0/N_1,\mathbb C^\times)
\]
is onto. To compute its kernel, lift a circle in $T_{G_0}$ through
the isogeny and take its endpoint in $Z$. For the maximal torus of
$H_0$ the set of endpoints is $Z\cap H_1$. It is the same for the
torus of the open Borel stabilizer, since a stabilizing element lifts
after correction by a deck translation and the connected open stabilizers
map onto one another with kernel $Z\cap H_1$. Projection to the
Borel torus leaves this endpoint calculation unchanged. Thus the
images of these two cocharacter lattices in $L_0/L_1$ coincide. Their
annihilator in $K$ is $K\cap D_0$, by the open Cartan description.
This proves the torsor assertion. On the vacuum, the congruence
$\lambda\equiv \iota_*\nu$ shows that the same annihilator acts trivially.
On the generic fiber \eqref{eq:marking-ordered} the displayed
restriction homomorphism gives the action of $K$ by translations of
$\check T_{H_0}$. Its image acts faithfully.

\smallskip\noindent\emph{The pullback of the slice.}
Each Borel prime has one prime over it, with ramification index one.
Indeed the deck translations act transitively on its inverse-image
components and belong to the connected Borel, which fixes each
component. For a standard parabolic $Q$ the localization uses its
adjoint semisimple Levi quotient. The isogeny identifies these
quotients. A lift of a stabilizer element in $Q$ can again be
corrected by $Z$, so the localized stabilizers have identical images.
By Proposition~\ref{prop:input-rank-one-rules} this identifies the
rank-one two-color localizations and the higher
even spheres, including $\mathrm{SO}_{2n+1}/\mathrm{SO}_{2n}$ and
$G_2/\SL_3$, with the same incident colors.
Pull back a separating homogeneous torus cover along $X_1\to X_0$ on
the open orbits. The eigenfunctions separating its colors still have
the same order matrix. On these covers the Weyl actions and the
positive root monoids correspond, so the dominant color weights
inflate with their multiplicities. Orders at stable divisors restrict
in the same way and give the same lowest-weight modules and their
duals. Hence $S_{X_0}=(p|_{D_0})^*S_{X_1}$ up to equivariant
symplectic isometry. In Notation~\ref{not:slice} the body, its quadratic
equation and its Arthur action now agree via $dp$. Only the homogeneous
base changes. This gives the asserted fiber product, including the
coadjoint translate of each body covector.
\end{proof}

\begin{lemma}\label{lem:marking-torsor}
Let $G'\to G$ be a central extension of connected complex reductive
groups by a torus $R$, and let
$X'\to X$ be a $G'$-equivariant principal $R$-bundle on which $R$
acts by translations. Suppose both spaces are smooth irreducible
affine spherical and the open Borel stabilizer on $X$ is connected.
Use the ordinary cotangent polarizations. Give $X$ a genuine
inverse-right eigenvolume, and give $X'$ its
pullback times relative logarithmic volume. For $P=\check G\subset
P'=\check G'$ there are identifications
\[
 A_X\simeq\operatorname{Res}^{P'}_P A_{X'},\qquad
 M_X\simeq\operatorname{Res}^{P'}_P M_{X'}
\]
of ordinary algebras and Hamiltonian spaces, respectively, with the
spatial covector restricted to $\pLie$.
\end{lemma}

\begin{proof}
We identify the two modification algebras by restricting their frames
to $P$, and then make the same restriction in the Whittaker induction.

\smallskip\noindent\emph{Restriction of the spatial frame.}
Write $X=G\times^H W$. Over the affine space $W$ the $R$-torsor is
trivial because $\operatorname{Pic}(W)=0$. The action of the inverse
image of $H$ on a trivialization differs from the given action on
$W$ by an $R$-valued multiplier. Each of its characters is an
invertible polynomial on $W$ and hence is constant in $w$. The
multiplier is therefore a group homomorphism, equal to the identity
on $R$. Its kernel identifies with $H$ and lifts $H$ into $G'$.
This gives $X'=G'\times^H W$, with the same $C_{H,W}$ and disk
volume character on $H$. Write $\bar\iota'\colon\mathfrak c_{\check H}
\to\mathfrak c_{P'}$ for the base map of the lifted inclusion.
With compatible Kostant sections, restriction of covectors sends
$\kappa_{P'}(\bar\iota'(u))$ to $\kappa_P(\bar\iota(u))$ for each
$u\in\mathfrak c_{\check H}$. The derived Lie algebras agree, and
the central covector coordinates are fixed by $P'$. Thus over
$\mathfrak c_{\check H}$ the full centralizers satisfy
\[
 \bar\iota^*J_P=(\bar\iota')^*J_{P'}\cap(P\times\mathfrak c_{\check H}).
\]
The projection $(\bar\iota')^*J_{P'}\to\check R\times\mathfrak c_{\check H}$
is surjective since $Z(P')^\circ$ maps onto $P'/P=\check R$. For the two
inclusions $H\hookrightarrow G'$ and $H\hookrightarrow G$, consider
their centralizer homomorphisms to $J_{\check H}$
\cite[Prop.~5.4.1]{ginzburg-purity}. On the common ordered regular
open, the computation preceding \eqref{eq:marking-ordered} identifies
them with the duals of the torus inclusions. Compatible maximal tori
give $T_H\hookrightarrow T_{G'}\to T_G$ with composite the given
inclusion. Thus the two maps agree on $\check T_G\subset\check T_{G'}$
over that open. The ambient roots correspond under the central
extension, so the common open descends to a dense open of
$\mathfrak c_{\check H}$. The map $\bar\iota^*J_P\to\mathfrak c_{\check H}$
is a base change of the smooth regular centralizer. It is therefore flat and
the inverse image of this open is schematically dense. Separatedness
of $J_{\check H}$ extends the equality to all of $\bar\iota^*J_P$, so
the two actions on $C_{H,W}$ agree there. Faithfully flat locally
write $g'=gj'$ with $g\in P$ and $j'\in J_{P'}(\bar\iota'(a_W(z)))$.
A lower invariant function $F$ extends to $F(g,j'z)$ at $(g',z)$.
Any two choices differ by $J_P(\bar\iota(a_W(z)))$, so these
values descend to a regular function. This inverts restriction and
projects the entire coadjoint moment in \eqref{eq:marking-frames}.

\smallskip\noindent\emph{Restriction of the inducing group.}
The open Borel stabilizers are isomorphic by unique correction of a
lift with a fiber translation. For their eigencharacter lattices we
obtain
\[
 0\longrightarrow\Lambda(X)\longrightarrow\Lambda(X')
    \longrightarrow X^*(R)\longrightarrow0 .
\]
Indeed a character of $R$ extends to the upper Borel torus, and its
restriction to the open stabilizer can be canceled by a lower Borel
character since that stabilizer is connected and solvable. Invariant
valuations extend with arbitrary rational values on eigenfunctions
lifting a basis of $X^*(R)$. To see this, use these eigenfunctions as
Laurent coordinates on the generic torsor and extend by the minimum
of the values of the monomials. Translation by $g'\in G'$ multiplies
each coordinate by an element of $\mathbb C(X)^\times$. Its value
under the original invariant discrete valuation is a homomorphism
of $G'(\mathbb C)$ to the value group and is zero, since the torus
and root subgroups are divisible. This proves that the upper cone is
the full inverse image of the lower one. The normalized wall roots
pull back, the parabolics preserving the open cell correspond, and
their associated dual root groups lie in $P$. The lattice sequence
therefore gives $D=D'\cap P$, $D'/D=\check R$, and the same commuting
Arthur group, by the adapted root construction used in
Lemma~\ref{lem:marking-finite}. The intersection is connected since
the map of adapted tori is onto on cocharacters.

Choose a homogeneous separating torus cover for each open orbit by
\cite[Lem.~4.4.1]{bzsv}. In the upper covering group the inverse
image of $R$ is again a central torus, since it is an extension of
tori and the acting group is connected. Thus the composite of the
upper cover with the given torsor is a torus torsor. Take its
fiber product there with the lower separating cover, using the
fiber product of the acting groups. This is homogeneous, since a
lift of a translation on the lower orbit can be corrected separately
in each torus fiber. Each projection is a torus torsor. A color lifts
to one prime with multiplicity one, by local triviality and the
irreducibility of the torus fiber. The separating eigenfunctions
from either cover therefore still have the identity order matrix on
the common cover. The color contributions restrict from the same
representation there. The stable primes are
inverse images with multiplicity one, as seen in a local
trivialization of the torsor. Since $D$ contains the derived group of
$D'$, each upper irreducible boundary module restricts irreducibly
with the restricted lowest weight. Thus $S_X=S_{X'}|_D$, with
isometric alternating forms.

Now $P'=PD'$ and $\operatorname{Lie}(P')=\pLie+\operatorname{Lie}(D')$.
In the upper induction choose a frame in $P$. Its covector is uniquely
determined by its restriction to $\pLie$ and the quadratic moment on
$\operatorname{Lie}(D')$, which agree on $\mathfrak d$.
The extension is linear in these covector data, and
the extra directions have Arthur weight zero. The remaining changes
of frame are exactly $D$. This identifies the two slice schemes.
Before Hamiltonian reduction the tautological one-form at a frame in
$P$ pairs only with tangents to $P$, and the positive Arthur weight
spaces are the same. Thus the reduced symplectic forms and the
neutral actions agree as well.
\end{proof}

\begin{lemma}\label{lem:marking-commuting-torus}
Let $G$ be a connected complex reductive group. Let $X$ be a smooth
irreducible affine spherical $G$-variety with connected open Borel
stabilizer, a genuine inverse-right eigenvolume and the ordinary
polarization. Let a torus
$T$ act on $X$ commuting with $G$, put $G^+=G\times T$ and use the
same volume. Write $A^+,M^+,D^+$ for the data of this action,
$\mu^+$ for the spatial moment of $M^+$ and $\mu_{A^+}^*$ for the
structural Lie map of $A^+$. Put
$\check{\mathfrak t}=\operatorname{Lie}(\check T)$.
Then $D^+\to D$ is an isomorphism, and the vacuum and the induced
space satisfy
\[
 A_X\simeq (A^+)^{\check T}/
       \bigl(\mu_{A^+}^*(\check{\mathfrak t})\bigr),\qquad
 M_X\simeq (\mu^+_{\check T})^{-1}(0)/\check T .
\]
The action on the indicated zero scheme is free, and the remaining
moment in both formulas is the spatial $P$-moment.
\end{lemma}

\begin{proof}
We first compare the inducing data and their moment equations. On the
vacuum the two operations are selection of components and a change of
disk equivariance.

\smallskip\noindent\emph{The same open cell.}
The torus preserves the open $B_G$-orbit. Its stabilizer in $B_G\times T$
at a point of that orbit projects onto $T$ with connected kernel.
The given volume is a $G^+$-eigenvolume since the ratio to any
$T$-translate is $G$-invariant, hence constant. Each rational Borel
eigenline acquires a unique $T$-character. Projection thus identifies
the two eigenlattices. Every $G$-invariant valuation is $G^+$-invariant
because its filtration on $\mathbb C[X]$ is a sum of simple summands
in this multiplicity-free algebra and $T$ preserves each summand.
This also determines the filtration on fractions. Thus the wall rays
correspond. Their primitive normals in the root lattice have zero
added torus coordinate since every root of $G^+$ does. Projection
identifies the integral adapted Cartans and their associated root
groups. The open-cell parabolics have the same derived Levi, so the
Arthur homomorphism lies in $P$ and is the old one.

The torus $T$ preserves the open cell and fixes every member of its
finite set of boundary divisors. Thus both actions have the same
colors and stable primes, and minimal parabolics move the same colors.
For a standard parabolic $Q$, let $K_Q$ and $K_Q^+$ be the images
of the two point
stabilizers in the common adjoint semisimple Levi. Then
$K_Q\triangleleft K_Q^+$, with quotient a quotient torus of $T$,
since $Tx\subset B_Gx$. If $K_Q^+$ is a higher even-sphere
stabilizer, it is connected semisimple and this quotient is trivial.
If $K_Q$ is such a stabilizer, its normalizer modulo $K_Q$ is
finite. Indeed the quotient Lie module for $\mathrm{SO}_{2n}$ inside
$\mathrm{SO}_{2n+1}$ is the standard $2n$-space for $n\geq2$.
For $\SL_3$ inside $G_2$ it consists of the six short root spaces,
with nonzero weights on the common maximal torus. In each case the
quotient Lie module has zero invariants, so the normalizer quotient
has zero Lie algebra. Hence $K_Q^+=K_Q$ here too. Since
$(Q\times T)x=Qx$, this identifies the primes participating in each
localization.

Use a separating torus cover for the upper open orbit. The inverse
image of $1\times T$ in its acting group is a central torus whose
projection onto $T$ splits, by the exact sequence of character
lattices. The same cover with the inverse image of $G\times1$ as
acting group is a separating cover for the lower action. Indeed the
preceding open-cell and localization comparisons apply there too,
and the same prime equations have the same orders. This identifies
the color modules with all restricted multiplicities. Adding the
stable-prime terms identifies the entire coefficient via $D^+\simeq D$.
In the upper slice the $\operatorname{Lie}(\check T)^*$ component of
the body covector equals its spatial component, since $\check T$ is
central. Setting it equal to zero leaves exactly the lower quadratic
and Slodowy equations. Dividing the $P\times\check T$ frame by
$\check T$ gives $P$. The action is free already on the homogeneous
base because $D^+\cap\check T=1$. The tautological form of the
$T^*\check T$ factor vanishes on its zero section, so reduction gives
the lower form and neutral grading.

\smallskip\noindent\emph{The zero component and its Euler classes.}
Write $H^+$ for the stabilizer of a point of the closed orbit for
$G^+$ and $H=H^+\cap G$. This orbit is the closed $G$-orbit
since $T$ preserves it. Thus $H^+\to T$ is onto, $H$ is connected by
Proposition~\ref{prop:integral-references}, and the normal module $W$
is the same for the two stabilizers. In the fixed ambient group $G^+$
the bundle induced from $H$ is $X\times T$, with $T$ acting by
translation on its last factor. In the modification description the
relative component of $h\in H^+(\cK)$ is precisely the valuation of
its spatial $T$-coordinate. Its zero sector gives $(A^+)^{\check T}$.
On this sector the $T$-loop is integral and can be removed using a
lift to $H^+(\cO)$, since the map of compatible maximal tori onto
$T$ has connected kernel and splits. Choices differ by $H(\cO)$,
so the reduced
modification space is $\operatorname{Gr}_H$. This identifies the matter
lattices and all composition diagrams.

For one primitive quotient character $\chi$, changing disk equivariance
to its kernel gives the Gysin sequence of the line of the
constant-term character. The kernel of evaluation on disk loops of
$\Gm$ has contractible positive jets. Inserting the class at the
identity modification makes the Euler map multiplication by
$c_1(\chi)\cdot1$. Put $v_\chi=\chi\otimes1\in\operatorname{Lie}(\check T)$
using $X^*(T)=X_*(\check T)$. For $H^+\hookrightarrow G\times T$
the base map is
\[
 \bar\iota_+\colon\mathfrak c_{\check{H^+}}\longrightarrow
 \mathfrak c_{\check G\times\check T}
   =\mathfrak c_{\check G}\times\operatorname{Lie}(\check T)^* .
\]
Let $\ell_\chi$ be evaluation on $v_\chi$ in the second factor.
Since that factor map is induced by $H^+\to T$, $\bar\iota_+^*\ell_\chi$
is the differential of $H^+\to T\xrightarrow{\chi}\Gm$ on the
original Cartan. The Kostant section on the dual torus is the identity.
Hence for the branch map $a_W^+\colon C_{H^+,W}\to\mathfrak c_{\check{H^+}}$,
\eqref{eq:marking-frames} gives
\[
 \mu_{A^+}^*(v_\chi)=(a_W^+)^*\bar\iota_+^*\ell_\chi=c_1(\chi)\cdot1 .
\]
The class is nonzero since the branch map is dominant by
\cite[Cor.~5.21]{bfn-coulomb}. It is therefore a nonzerodivisor
in the neutral subalgebra of the domain \eqref{eq:marking-frames}.
The Gysin sequence gives exactly the quotient by this generator.
For a basis of $X^*(T)$ repeat this argument on successive connected
kernels. Each remaining character is nonzero on its new quotient,
and taking the other weight-zero parts is exact. The resulting
algebra is that of $X\times T$ for $G^+$. Lemma~\ref{lem:marking-torsor}
restricts it to the asserted algebra for $G$. The relative logarithmic
volume and the given one agree in character on $H$, which suffices
by the modification calculation. The surviving spatial generators
act on the very same Satake tests. This proves the formula over
$\momalg$.
\end{proof}

\begin{lemma}\label{lem:marking-slice-symmetry}
Let $P$ be a connected complex reductive group, $D\subset P$ connected
reductive, $\varphi\colon\SL_2\to P$ a homomorphism centralizing $D$,
and $U$ a finite-dimensional symplectic $D$-module. Suppose the
neutral induction $M$ of these data has coisotropic general
$P$-orbit. Let $\Gm$ act on $M$
commuting with $P$ and neutral dilation and fixing the spatial moment.
For every irreducible $P$-module $V$ and integers $j,k$, the
multiplicities of $V$ in torus weight $k$ and of $V^*$ in torus
weight $-k$ in $\mathbb C[M]$ are equal in neutral degree $j$.
\end{lemma}

\begin{proof}
We compute the joint weights on the normal bundle of the zero section
and pass to functions by the filtration by order of vanishing there.

\smallskip\noindent\emph{The torus on the zero section.}
Write $\delta_t$ for neutral dilation, $S$ for the given torus and
$\varphi_t=\varphi(\operatorname{diag}(t,t^{-1}))$. A
$D\times\SL_2$-equivariant splitting of
$\pLie^*\to\mathfrak d^*$ lifts the quadratic moment of $U$ to
the Arthur-trivial summand. Translation by this lift identifies the
fiber in Notation~\ref{not:slice} with
\[
 U\oplus V_c,\qquad V_c=\mathfrak d^\perp\cap\pLie^{*,e}.
\]
Put $o=[1,0,f]$. The dilation translates the frame on the right by
$\varphi_t^{-1}$. Hence $\beta_t=\varphi_t\delta_t$ fixes $o$ and
contracts the identity fiber with weights $1$ on $U$ and $2+d$ on
the vectors of $V_c$ coming from strings of highest weight $d$.
It follows that $O=Po=P/D$ is the unique closed
$P\times\delta(\Gm)$-orbit. In particular $S$ preserves $O$.

Let $\omega$ be the induction form. Its weight-zero projection
$\omega_0$ under $S$ is a regular closed two-form of neutral weight
two. Projection is defined on the finite-dimensional span of the
torus translates. Both forms have the same contractions with orbit
vectors by the moment identity. Write $B=\omega_0-\omega$. At a
general point let $L$ be the orbit tangent. A kernel vector of
$\omega+cB$ pairs to zero with $L$, hence belongs to
$L^\omega\subset L$. There $B$ vanishes in either variable, so the
vector is zero. The ratio of the top wedge to that of $\omega$ is
thus a polynomial in $c$ with no root and value one at $c=0$. Its
value at $c=1$ is one on a dense open, hence everywhere. This gives
an $S$-invariant symplectic form with the same moment.

The actions of $S$ and $\delta$ on $O$ give a torus in $N_P(D)/D$.
Its inverse image is connected reductive, being an extension of a
torus by connected reductive $D$. Its connected center surjects
onto the quotient torus. After a power cover $s\mapsto s^m$ we can
therefore choose a central cocharacter $n$ of this inverse image
with $s^m o=n(s)o$. It commutes with $D$ and $\varphi_t$ and fixes
$f$ by the moment identity at $o$. Using an invariant pairing, the
difference between its translate of $e$ and $e$ has weight two and
is killed by the lowering operator. Lowest vectors have nonpositive
weight, so $n$ centralizes the whole triple. The torus action
$\widetilde s=n(s)^{-1}s^m$ fixes $o$, commutes with $D$ and $\beta$,
and preserves $\omega_0$.

\smallskip\noindent\emph{Dual weights in the normal fiber.}
On $N_o=T_oM/T_oO$ the moment derivative induces a map to
$\pLie^*/(\pLie\cdot f)$ with image $V_c$. This follows by varying
the frame and differentiating the quadratic equation at $0$.
Its kernel is
\[
 (T_oO)^{\omega_0}/\bigl((T_oO)^{\omega_0}\cap T_oO\bigr).
\]
Indeed the orbit derivative surjects onto $\pLie\cdot f$ and
$\ker d\mu_o=(T_oO)^{\omega_0}$. The induced alternating form on the
kernel is nondegenerate, so this part is self-dual under $D$ and
$\widetilde s$. Its sole $\beta$-weight is one. On the image the
action of $\widetilde s$ is coadjoint action by $n(s)^{-1}$.
The kernel $\mathfrak d^\perp$ of $\pLie^*\to\mathfrak d^*$ is
self-dual under $D$, $n$ and Arthur $\SL_2$. Indeed the sequence
splits for these commuting reductive groups and both Lie duals
are self-dual by invariant forms. Every irreducible $\SL_2$-module
is self-dual, so the multiplicity space of each such module in
$\mathfrak d^\perp$ is self-dual under $D$ and $n$. Its highest
vectors give the $\beta$-weight $2+d$ of the image. Thus each
$\beta$-weight space of the normal fiber is self-dual for $D$ and
$\widetilde s$. The same holds in each fiber degree of each symmetric
power of its dual, using forward pullback to measure degree.

\smallskip\noindent\emph{Dual weights in functions.}
Let $I$ be the ideal of $O$. The quotient $I^h/I^{h+1}$ is the
space of sections of $P\times^D\Sym^h N_o^*$ because $O$ is the
regular zero section of a vector bundle over the affine $P/D$.
This identification is natural for $S$ even if it acts nonlinearly
in the fibers. Evaluation at the identity coset identifies the
$V$-multiplicity with $\operatorname{Hom}_D(V,\Sym^h N_o^*)$.
For $s^m$ the change of frame acts on the input by $n(s)^{-1}$ and
the fiber action is $\widetilde s$. For $\delta_t$ the change on the
input is $\varphi_t$ and the fiber action is $\beta_t$. Decompose the
input under $D,n$ and Arthur $\SL_2$. On passage to $V^*$ the
$D,n$ multiplicity spaces dualize, and a string of highest weight
$d$ has the identical list $-d,-d+2,\ldots,d$ of degree shifts.
Together with the self-duality in each fixed fiber degree, this
reverses the total $S$-weight and preserves the neutral degree in
the $D$-invariant pairing.

For fixed $V,j$ the filtration is finite. A function in $I^h$ has
fiber degree at least $h$, while its frame shifts have absolute
value bounded by the largest Arthur weight of $V$. Taking the
indicated multiplicities is exact by reductivity. Summing over $h$
therefore proves the equality for $\mathbb C[M]$. The power cover
multiplies both torus weights by $m$, giving the assertion for $S$.
\end{proof}

\begin{theorem}\label{thm:marking}
Let $X$ be smooth, irreducible, affine and spherical over $\mathbb C$,
with connected open Borel stabilizer, under a connected reductive
group $G$. Give $X$ its ordinary cotangent polarization and a specified
genuine inverse-right eigenvolume. Then its vacuum admits a marking
\[
 A_X\simeq\mathbb C[M_X]^{\sh}
 \quad\text{over }\Sym_{\mathbb C}(\operatorname{Lie}(\check G)[-2]).
\]
Here $M_X$ is the independently prescribed forward neutral induction on
the original dual group, with the Arthur homomorphism of the given
open orbit. The isomorphism preserves the compensated grading, parity
and the spatial Lie moment at every value.
\end{theorem}

In particular the scalar generators belonging to different primitive
factors may satisfy relations on the original group. The theorem
identifies the functions of these generators with their prescribed
moments after imposing the relations.

\begin{proof}
We verify the two substitutions for the primitive bundles, carry their
product comparison through the four changes of group, and compare the
two dilations on the resulting Hamiltonian space.

\smallskip\noindent\emph{Markings on the primitive bundles.}
For the first hypothesis of Proposition~\ref{prop:mixed-reduction},
apply Proposition~\ref{prop:enlargement} with the given central signs.
It pulls back the whole old coefficient and extends each plane sign
to the enlarged symplectic block. In its similitude coordinates the
old plane is $cb$ with determinant $N=c^2$. For the old plane moment
$\nu_{\rm pl}$ the scalar equation is $2y=\operatorname{tr}\nu_{\rm pl}$.
In dimension four the added string has
length one and hence trivial Arthur action. The incoming end of the
two-ended period is $(cb)^{-t}$ up to based conjugation. This gives
both endpoint conventions required in the first hypothesis.

For the second hypothesis take the honest $\mathrm{GL}_2$ frame of
Proposition~\ref{prop:columns}, with $K=\mathrm{GL}(B)$ and graph
map $\rho\colon H\to K$. Write the old eigencharacter as
$\eta_F\det_K^a$. By the determinant hypothesis we may choose
$d\in X^*(F_0)$ extending $\det\rho$. Put $\chi=\eta_F d^{a+2r}$.
On the graph one has
\[
 (\chi\det_K^{-2r})(h,\rho(h))
   =\eta_F(h)(\det\rho(h))^a=(\det W_0(h))^{-1}.
\]
The ratio $\gamma$ of the new character on $F_0\times K$ to the old
one is trivial on the graph. The function $s\mapsto\gamma(s)^{-1}$
therefore descends to a unit on the homogeneous base with
inverse-right character $\gamma$. Multiplying the old volume by
this unit gives the required character. The component congruence
above gives the same normalized tests and hence the same marking
of $Y$. On the new stabilizer $H\times L$ the
inverse determinant of $W_0\oplus\operatorname{Hom}(B,W)$ is
\[
 (\det W_0(h))^{-1}(\det\rho(h))^{2r}\mathrm{sim}(l)^{-2r}
       =\chi(h)\mathrm{sim}(l)^{-2r},
\]
since $\det_W(l)=\mathrm{sim}(l)^r$. This character extends to
$F_0\times L$. The determinant of the tangent to the homogeneous
base is trivial on the stabilizer, so homogeneous translation of a
canonical-line generator gives the new nowhere vanishing eigenvolume.
Proposition~\ref{prop:columns} now applies with these two volumes.

On the dual block the old plane map is $(a,j)\mapsto Nj$ with
determinant $N$. The prime divisor of vanishing Gram pairing on $X$
contributes $T^*A$ to the coefficient. On the dual induction the
scalar moment satisfies $2y=\operatorname{tr}\nu_{\rm pl}+u(v)$
everywhere. The old Arthur action and the length $2r-3$ string use
the same $\SL_2$, so the implication applies again when another
plane has already been replaced. This proves the second hypothesis
for every required $r\geq3$.

To see which signs these honest frames retain, let $H_0\subset F_0$
be the spectator stabilizer with exposed plane maps
$\rho_i\colon H_0\to\SL_2$. Let $Z_0\subset H_0\cap Z(F_0)$ be finite
and act trivially on the old matter and by signs $\epsilon_i(z)$ in
these planes. If there are $b_0$ planes, use the spectator
\[
 (F_0\times\Gm^{b_0})/
       \{(z,(\epsilon_i(z)^{-1})_i)\mid z\in Z_0\}.
\]
The plane representations $t_i\rho_i$ on the corresponding stabilizer
have determinants $t_i^2$ on this group. On a new tensor the simultaneous
scalars $t_i$ on its source and target cancel. Dividing by these
diagonal tori sets $t_i=1$ and leaves exactly the original $z$ and
its signs on the entire new target spaces. A tensor shared by two
signed planes has one scalar corrected by $\epsilon_1(z)\epsilon_2(z)$.
Thus the two
hypotheses just verified apply in the integral forms specified by
Proposition~\ref{prop:mixed-reduction}. That proposition now gives
markings on all the occurring primitive references.

\smallskip\noindent\emph{The product and the common central quotient.}
The point and torus periods are covered by Theorem~\ref{thm:homogeneous}
and a scalar line by Theorem~\ref{thm:linear}. A different genuine
volume on such a factor gives the same shifts on occupied labels, by
the determinant restriction in Proposition~\ref{prop:integral-references}.
On a product each finite Satake test, its modification correspondence
and convolution are external products. K\"unneth followed by the
direct sum over tests gives the tensor product of the vacuum algebras
and all their Lie maps. On the independent side use the product of
the separating covers. Each color or stable divisor comes from one
factor. An even sphere has its active simple Levi in one factor.
For the two rank-one colors moved by $\alpha$, each order satisfies
$b_C(\alpha)=1$ by Proposition~\ref{prop:color-movers}. In the higher
cases the order is half the associated spherical coroot by
Proposition~\ref{prop:input-rank-one-rules}. Thus the order has
nonzero derived projection in its factor. Dominant translates from
different factors are incomparable, since their difference has a negative nonzero
dominant projection in one factor. Hence the coefficient is the
direct sum of the individual coefficients. The slice equations split,
and the Arthur homomorphism acts diagonally through all the prescribed
ones. This marks the product.

To keep track of the common finite subgroup, let
$\pi\colon\widetilde G=(\prod_iG_{s,i})\times Z(G)^\circ\to G$ be
the isogeny from the simply connected derived factors and the central
torus. With the groups $L_i$ of Proposition~\ref{prop:integral-references}
put $\widetilde L=(\prod_i L_i)\times Z(G)^\circ$ and
$L=\pi(\widetilde L)$. They give abelian quotients
$\widetilde F=\widetilde L/[\widetilde L,\widetilde L]$ and
$F=L/[H,H]$, with induced isogeny $\bar\pi\colon\widetilde F\to F$.
Here $H\subset L$ and $[L,L]=[H,H]$. Each irreducible $H$-summand
extends to $L$ by extending its central character from
$H\cap Z(L)^\circ$ to $Z(L)^\circ$. Its pullback differs from the
chosen block extension by a character $\chi_j$ of $\widetilde F$,
since the derived actions agree. Choose the sign so the pullback
is the block extension times $\chi_j$. If $T_{\rm sc}$ is the
product of the individual fiber scalars, the isogeny from the
product graph group $\widetilde G_{\rm gr}=\widetilde G\times
\widetilde F\times T_{\rm sc}$ to $G\times F\times T_{\rm sc}$ is
\[
 (g,v_F,(t_j)_j)\longmapsto
 \bigl(\pi(g),\bar\pi(v_F),(t_j\chi_j(v_F)^{-1})_j\bigr).
\]
Let $\Gamma$ be its kernel and let
$\Gamma_0=\Gamma\cap\widetilde H_{\rm gr}$, where
$\widetilde H_{\rm gr}$ is the product graph stabilizer. Let $\Delta$
be the product of the ineffective finite centers displayed in that
proposition, including the diagonal projection of $\Gamma_0$ on
the torus period. Each element of $\Gamma_0$ fixes the whole fiber
by pullback of the graph representation. Its block projections
therefore lie in $\Delta$, and $\Delta\subset\widetilde H_{\rm gr}$
gives $\Gamma\cap\Delta=\Gamma_0$. The first two arrows use
\[
 \widetilde G_{\rm gr}/\Delta
   \longrightarrow \widetilde G_{\rm gr}/(\Gamma\Delta)
   \longleftarrow \widetilde G_{\rm gr}/\Gamma .
\]
On the first arrow the primal kernel $\Gamma/\Gamma_0$ acts freely
on the closed orbit. In Lemma~\ref{lem:marking-finite} this says
$Z\cap H_1=1$, hence $N_0=N_1$. The effective dual deck group is
trivial, and inflation of the product comparison gives the one on
the common quotient. On the second arrow the primal kernel
$\Delta/\Gamma_0$ is ineffective. Starting at the common quotient,
we take invariants of its dual kernel on the vacuum. On the prescribed
space this divides the homogeneous frame by that very kernel, by
Lemma~\ref{lem:marking-finite}. This gives the comparison for
$\widetilde G_{\rm gr}/\Gamma$. In particular a diagonal subgroup of
several block centers is divided out with its actual embedding.

The third arrow removes the freely translating torus
$R=H/[H,H]\subset F$ of the graph bundle. Lemma~\ref{lem:marking-torsor}
restricts both the action and the covector to the dual of
$G\times(F/R)\times T_{\rm sc}$. On the fourth arrow
Lemma~\ref{lem:marking-commuting-torus} takes invariants and sets
the $(F/R)^\vee\times\check T_{\rm sc}$ moment equal to zero on
both sides.
The character on the principal bundle is given by relative
logarithmic volume, and the final restriction uses the specified
volume on $X$. These are the compatible volumes in
Proposition~\ref{prop:integral-references}. Thus we have constructed
on the original $P$ an ungraded comparison
\begin{equation}\label{eq:marking-original}
 \Psi\colon A_X\xrightarrow{\ \sim\ }\mathbb C[M_X],
 \qquad \Psi\circ\mu_{A_X}^*=\mu^* .
\end{equation}
Each operation used the slice equations of the open orbit in its
own integral lattice. In particular the equality in
\eqref{eq:marking-original} holds on every moment fiber.

\smallskip\noindent\emph{The general orbit of the marked space.}
The isomorphism \eqref{eq:marking-original} now identifies the general
$P$-orbit of $M_X$ with the orbit \eqref{eq:marking-ordered} of the
vacuum. Its stabilizer $\ker p_H$ is connected because the cocharacters
of the closed subtorus $T_H$ form a saturated sublattice. At the
ordered spatial value $\iota_*x$, the full centralizer in $P$ is
$\check T_G$, so Weyl descent preserves the stabilizer. Put $r_H=\operatorname{rank}H$ and
$r_G=\operatorname{rank}G$. The orbit has codimension $r_H$, the
dimension of $\mathfrak c_{\check H}$. The radical of its orbit form for
the prescribed Hamiltonian structure has dimension
$r_G-\dim\ker p_H=r_H$. Indeed on two orbit vectors the form is the
pairing of the moment with their Lie bracket, up to the common sign.
The symplectic orthogonal of the orbit tangent has the same dimension
as this radical, so the orbit is coisotropic. The slice is a vector
bundle over the smooth affine $P/D$, with nilpotent moment $f$ on
its identity zero vector. The prescribed dilation has the neutral
fiber weights of Notation~\ref{not:slice}. This verifies the
hyperspherical conditions of \cite[\S3.5.1]{bzsv} on the space
already identified in \eqref{eq:marking-original}.

\smallskip\noindent\emph{The discrepancy of the dilations is a gauge character.}
The grading argument applies to any ungraded comparison satisfying
\eqref{eq:marking-original}. Transport the analytic dilation through $\Psi$ and call it
$\delta_A$. Write $\delta$ for neutral dilation. Both commute with
$P$ and scale the spatial covector by $t^2$. Their pointwise ratio
$r_t=\delta_t\delta_{A,t}^{-1}$ fixes the moment. It also fixes the
invariant parameter. Indeed $\bar\iota\colon\mathfrak c_{\check H}\to
\mathfrak c_{\check G}$ is finite onto its image, by restricting the finite
map $\mathfrak t_G\to\mathfrak c_{\check G}$ to $\mathfrak t_H$ and
taking $W_H$-invariants. For $v\in\mathbb C(\mathfrak c_{\check H})$ the
pullback $r_t^*v$ lies in $\mathbb C(\mathfrak c_{\check H})(t)$ and is
algebraic over the spatial invariant field $\mathbb C(\operatorname{im}\bar\iota)$.
It is therefore independent of $t$ and equals $v$ at $t=1$.

Fix both the generic gauge parameter and its ordered spatial value.
On the resulting $\check T_H$-torsor the family $r_t$ commutes with
all translations, since $p_H$ is onto. For each torus character its
translation factor is a unit of $\mathbb C(\mathfrak t_H)[t,t^{-1}]$.
Such a unit is a constant times $t^d$, and its value at $1$ is one. Thus the factors
give a single integral cocharacter $\zeta$ of $\check T_H$. Under
Weyl descent the exponents stay constant, so $\zeta$ is $W_H$-fixed,
that is, $\zeta\in X^*(H)$. The corresponding torus acts on a
modification component $[\nu]$ by weight $\langle\zeta,\nu\rangle$,
with the charge sign chosen for the fixed endpoint. This is a global
algebra action since modifications add components. On the ordered
torus its character monomials have labels $\nu$ and all their
localizing Euler factors depend only on the gauge parameter. Thus
this action is translation by $\zeta(t)$ there. By density and
$P$-equivariance it equals $r_t$ everywhere. In particular the ratio
is a torus action, say $S$, commuting with $\delta_A$ by the
component grading, and hence with $\delta$. This argument uses every
gauge character, including those which do not extend to $G$.

\smallskip\noindent\emph{Opposition fixes the least degree.}
For a dominant spatial test $\lambda$ read the $S$-weights on its
$V_\lambda$-multiplicity in the first Hom
$\operatorname{RHom}(T_{V_\lambda}\star_\eta\arcobj,\arcobj)$.
We use the fixed $x$-jets at $\lambda$ as above. The contributing dominant
$H$-coweights $\nu$ satisfy $\theta=(\iota_*\nu)^{G,+}\leq\lambda$ in
Schubert order. There are finitely many, since the Weyl orbits are
finite, there are finitely many dominant weights below $\lambda$ in
its Schubert closure, and $\iota_*$ is injective.
Write $d_K(\gamma)=\langle 2\rho_K,\gamma\rangle$ for $K=G,H$,
where $2\rho_K$ is the sum of the positive roots. By the
Lusztig--Kato stalk formula, the perverse Satake sheaf at $t^\theta$
has cohomology only in degrees $-d_G(\theta)-2l$, $l\geq0$, with
dimensions the coefficients of $q^l$ in $K_{\lambda\theta}(q)$
\cite[\S\S2.4--2.6, Thms.~2.5 and~2.7]{bf-stalks}. Extension of
coefficients from $\mathbb Q$ to $\mathbb C$ preserves these dimensions.
The contribution from $\nu$ to the graded multiplicity has series
\[
 z^{\,d_G(\theta)-2d_H(\nu)+
            \sum_{\chi\in{\rm wt}(W)}|\langle\chi,\nu\rangle|}
 K_{\lambda\theta}(z^2)
 \sum_{q\geq0}\dim H^q(BZ_H(\nu),\mathbb C)\,z^q .
\]
Here $Z_H(\nu)$ centralizes the cocharacter $\nu\colon\Gm\to H$ in
the original group $H$, and the weights of $W$ are counted with multiplicity.

Indeed put $L_W=W(\cO)$, $I_\nu=L_W\cap t^\nu L_W$,
$a_\nu=\dim L_W/I_\nu$ and $b_\nu=\dim t^\nu L_W/I_\nu$. At truncation
by $t^nL_W$ the incidence over the $\nu$-orbit is a vector bundle of
rank $n\dim W-a_\nu$ over an orbit of dimension $d_H(\nu)$.
The inverse-right determinant gives
$\langle\eta,\iota_*\nu\rangle=b_\nu-a_\nu$. Thus dualizing the
stalk, subtracting the jet dimension and shifting the Hecke kernel
in the first Hom argument contributes the displayed exponent, since
$2a_\nu+(b_\nu-a_\nu)=a_\nu+b_\nu
=\sum_\chi|\langle\chi,\nu\rangle|$.
The disk stabilizer retracts in classifying cohomology to the Levi
$Z_H(\nu)$ by removing its unipotent jets and parabolic radical. It
is connected, so there is no local-system multiplicity, and its
cohomology is even. The orbit contributions all have parity
$\langle 2\rho_G+\eta,\lambda\rangle$ since $\lambda-\theta$ is a
sum of coroots. Hence the long exact sequences of the finite orbit
filtration have zero connecting maps. This proves the series
calculation and gives a finite least degree on each occupied label.

Opposition takes $(\lambda,\nu)$ to
$(-w_{0,G}\lambda,-w_{0,H}\nu)$, where $w_0$ denotes the longest
Weyl element. It preserves the root dimensions, the absolute weight
sum and the stabilizer cohomology. Based opposition carries the
ambient Schubert sheaf and its stalk to those for the opposite pair,
so it preserves $K_{\lambda\theta}$. It changes $[\nu]$ to
$-[\nu]$. The analytic series is consequently the same for joint
labels $(V,k)$ and $(V^*,-k)$, where $k$ is the $S$-weight.

Let $m$ be their common analytic minimum for an occupied pair.
Since $\delta_t=r_t\delta_{A,t}$, the two neutral minima are
$m+k$ and $m-k$. Lemma~\ref{lem:marking-slice-symmetry} applies
by the coisotropy proved using \eqref{eq:marking-original}. It
equates these minima, so $k=0$. Every function is a sum of rational
$P\times S$-types, whence $S$ acts trivially and $\delta_A=\delta$.
The parity on each test just computed is the action of
$(2\rho_G+\eta)(-1)$ in $P$. Thus the graded equivariant
isomorphism also identifies the compensating parity. Shearing
\eqref{eq:marking-original} gives the marking of
Definition~\ref{def:marking}.
\end{proof}

\section{Generation by translates of the arc}\label{sec:11-generation}

We work over \(\mathbb C\), with the right action \(xg=g^{-1}x\) and the
eigenvolume \(\alpha\) of Set-up~\ref{setup:ordinary}. Write \(X_{\le h}\)
for the reduced pole stage of Definition~\ref{def:bounded}, and \(X^\bullet\)
for the open \(G\)-orbit in \(X\). We prove generation in the category of
finite-precision complexes on these stages. The geometric issue is that a
stage can contain infinitely many \(J\)-orbits. We first identify the
orbits that occur densely in supports. Two Hecke modifications will then
put a given simple object and the arc over the same dense orbit.

\paragraph{The perversity on a pole stage.}
The volume supplies a section \(s_\alpha\) of the dimension torsor on the reduced
stages, compatible with their closed inclusions. Indeed, a pole bound
inside a larger bound is given by finitely many negative coefficients.
The loop space of a smooth affine variety is Tate-smooth, and the
reductions of its intersections with bounded polydiscs have Nisnevich
charts \(T\times\mathbb A^I\) with \(T\) of finite type. Trivializing the
canonical line by \(\alpha\) gives the determinant-lattice section on
these charts \cite[\S\S3.9, 6.3.8, 6.6, 6.10 and Thms.~6.3--6.4]{drinfeld-tate}.
For a projection \(\pi:T\times\mathbb A^I\to T\), let \(s_\pi\) be the
section defined by the cutoff \(\pi^*\Omega_T^1\). Set \(m_\pi=s_\pi-s_\alpha\),
a locally constant integer. For a shriek complex represented by \(K_T\)
we impose the ordinary middle perverse bounds on \(K_T[m_\pi]\). In fact,
if \(a:T'\to T\) is a smooth refinement of relative dimension \(d_a\),
then
\[
 m_{\pi'}=m_\pi-d_a,\qquad
 (a^!K_T)[m_{\pi'}]\simeq a^*(K_T[m_\pi])[d_a].
\]
This is perverse-exact smooth pullback. The offset uses the dimension
section also when \(T\) is singular or has components of unequal
dimensions \cite[\S6.8, (6.2)--(6.4)]{drinfeld-tate}.

Finite presentations have smooth common refinements. In particular an
étale chart of finite presentation descends after including finitely many
tail coordinates in the base. The formula therefore glues perverse
truncations on overlaps. For a closed condition given by finitely many
equations one can include its equations in the same cutoff. The cutoff
section restricts to that of the closed finite base. Closed pushforward
is consequently perverse exact, and the stalk and costalk tests for
intermediate extension can be made on these bases.

Write \(Y_n\) for the jet scheme \(R\mapsto Y(R[t]/(t^n))\) of a
complex variety \(Y\), and put \(J_n=G_n\). On the action groupoid
\(J^q\times X_{\le h}\), using \(J_n\) for each group variable, the offset is
\(m_\pi-q\dim J_n\). With this offset extraordinary pullback along a group
projection becomes smooth pullback shifted by its relative dimension in
the perverse test. The change of coordinates \((g,x)\mapsto(g,xg)\)
preserves the product dimension section. Wedging with the group volume
kills the differentials in the \(g\)-directions from the second factor,
and \(\val\eta(g)=0\) on \(J\). Invariance of the group volume gives the
same assertion for multiplication faces. Thus truncations preserve
cartesian equivariance, and the atlas detects bounds and isomorphisms.

These truncations give a bounded \(t\)-structure with a finite-length
heart on \(\cC_b(X)\). On a product chart, any finite chain of subobjects
can be tested after adjoining finitely many affine coordinates. Such an
enlargement preserves length. A simple finite-type perverse sheaf pulls
back, with the smooth shift, to the intermediate extension of its dense
irreducible local system times an affine space. The fundamental group of
the smooth locus is unchanged and both strict boundary bounds persist.
Thus the finite-type length bounds the length of every chain on the
chart. A stage has a finite chart cover. The sum of the chart lengths
bounds the equivariant length since every nonzero subquotient is detected
on some chart. The same cover bounds perverse amplitude. Closed
pushforward identifies the heart on a stage with objects supported there
in a larger stage. These finite bounds apply to extensions and direct
summands as well.

\begin{lemma}\label{lem:generation-orbits}
Let \(X\) satisfy the hypotheses of Theorem~\ref{thm:marking}.
The stabilizer in \(J\) of each \(x\in X^\bullet(\cK)\) is connected.
Every simple object of the volume perverse heart on \(\cC_b(X)\) is
the intermediate extension of a constant perverse line on the
\(J\)-orbit of such a point, up to coefficient parity.
\end{lemma}
In particular, conditions on jets in the algebraic boundary are covered
by the description of simples.

\begin{proof}
We locate the generic point of a finite support by varying its Laurent
tail, then compute the stabilizer at its Cartan representative.

\emph{Finite supports meet the open algebraic orbit.}
The reduced support on a product chart is the product of a finite-type
closed support and the full remaining affine space. Its irreducible
components have the same property. Finitely many quasi-compact Nisnevich
charts cover the stage. The support thus has finitely many components, each
locally a union of chart components. Here the charts are étale of finite
presentation, and flat going-down shows that the components over a given
component dominate it. Each support component is \(J\)-stable since \(J\)
is geometrically irreducible, as seen from the connected jet groups and
their vector congruence kernels.

The image of a finite constructible chart condition is again detectable
by finitely many Laurent coefficients on the stage. On affine pieces
the étale algebra, the equations and the open conditions descend to a
finitely generated subalgebra of the stage algebra. The constructible
image at this finite level pulls back to the image on geometric points,
by nonemptiness of the corresponding geometric fibers. In particular,
at a point over an algebraically closed extension \(L/\mathbb C\), a
nonempty such condition contains an entire sufficiently small
\(t\)-adic neighborhood in \(X(L((t)))\). This includes the pole bound.
In étale parameters on the smooth \(X_{L((t))}\), Hensel's lemma
identifies a neighborhood inside it with a parameter polydisc.
The image of the algebraic boundary in this parameter chart has
dimension less than \(\dim X\). The polydisc is Zariski dense, by varying
its coordinates successively in infinite balls. It therefore contains a
point lifting to \(X^\bullet(L((t)))\). Apply this to the locus of each
component away from the others. The open complement of
\(L(X\setminus X^\bullet)\) contains its geometric generic point.
For example, on \(L^+\mathbb A^1\) the condition \(v=0\bmod t^n\)
allows the whole \(t^n\)-tail.

\emph{The generic point belongs to an actual orbit.}
Choose an adapted point \(x_*\) of the open \(B_G\)-orbit. Write
\(B_*=\operatorname{Stab}_{B_G}(x_*)\), \(N=\operatorname{rad}_u(B_G)\),
and \(T_X=B_G/(B_*N)\), with the torus slice through \(x_*\).
Spherical Cartan decomposition, over every such
\(L\), gives the \(G(L[[t]])\)-orbits in \(X^\bullet(L((t)))\) with
representatives \(x_\theta=x_*t^\theta\). Here \(\theta\) runs through the
cocharacters of \(T_X\) in the invariant valuation cone, and the
representatives are defined over \(\mathbb C((t))\)
\cite[Thms.~2.2.5, 2.3.5 and Prop.~2.3.7]{sakellaridis-wang}.
Write \(U_\theta=x_\theta J\) for the formally smooth orbit scheme. To
see its precision, use the affine spherical degeneration
\(\mathfrak X\to A\) with toric parameter base \(A\). Its open part
\(\mathfrak X^\bullet\) is the union of the open \(G\)-orbits in its
fibers. After multiplication by the degeneration parameter \(t^{-\theta}\),
membership in \(U_\theta\) means that the transformed loop is integral
and its value at zero lies in \(\mathfrak X^\bullet\)
\cite[Lemmas~2.3.9--2.3.10]{sakellaridis-wang}. On a fixed bound the
transformed affine generators have uniformly bounded poles. Integrality
and the test at zero thus give finitely many closed and open conditions.
Passing to a finite chart base and taking closure there shows that the
orbit closure and its boundary are closed of finite presentation
\cite[Thms.~35--36 and Rem.~37]{chen-yi}. For a support component,
apply Cartan decomposition to its geometric generic
point. Invariance puts the corresponding \(x_\theta\) in the component
after field extension and hence over \(\mathbb C\). Its locally closed
orbit is dense open in that component.

\emph{The disk stabilizer is connected.}
The open Borel chart of the degeneration is \(B_G\)-equivariantly the
product of \(x_*B_G\) and \(A\). Inducing it to \(G\) gives the
incidence of points and flags in open Borel position. This incidence
is \((B_*\backslash G)\times A\) and projects
smoothly onto \(\mathfrak X^\bullet\), being open in the product with the
flag variety \cite[Prop.~2.2.4 and proof of Lemma~2.3.10]{sakellaridis-wang}.
Thus the orbit map \(G\times A\to\mathfrak X^\bullet\) of the section
\(s_*(a)\) through the chosen points is smooth. Its pullback along
\(s_*\) is a smooth stabilizer group scheme \(\mathcal S\to A\).
In each geometric fiber \(\mathcal S_a\) is transitive on the open set
of flags through which \(s_*(a)\) is in open Borel position, with flag
stabilizer \(B_*\). Each \(\mathcal S_a^\circ\)-orbit there has the same
dimension as the open set, so is open. The open set is irreducible.
Consequently \(\mathcal S_a=\mathcal S_a^\circ B_*=\mathcal S_a^\circ\),
using connectedness of \(B_*\).

Pull \(\mathcal S\) back to \(\operatorname{Spec}\cO\) along the parameter
\(t^{-\theta}\). Its positive sections are exactly \(J_{x_\theta}\).
Indeed, the transformed representative is the section \(s_*(t^{-\theta})\)
and the transformation is equivariant and injective on the punctured
disk. Equality of the two disk sections can be tested there by
separatedness and \(R[[t]]\hookrightarrow R((t))\) for every test ring
\(R\). At depth one the group of sections is the connected special
fiber. Smoothness gives surjections from depth \(n+1\) to depth \(n\)
with vector kernel \(\operatorname{Lie}(\mathcal S_{0,\theta})
\otimes(t^n)/(t^{n+1})\), where \(\mathcal S_{0,\theta}\) is this
special fiber. The inverse limit and its images in the ambient jet
groups are connected. This proves the stabilizer assertion on the full
Laurent point.

On the orbit quotient \(BJ_{x_\theta}\), a cartesian equivariant local
system is a vector space with a locally constant cocycle on
\(J_{x_\theta}\). Connectedness and the unit condition make the cocycle
trivial. Equivariance makes the restriction of a perverse sheaf to a
dense smooth orbit a shifted local system when the orbit is open in its
support. The dense orbits of distinct components are disjoint from the
other components by \(J\)-invariance. Their union is open in the support.
A simple has no subobject or quotient on its complement, so is the
intermediate extension of its restriction. Additivity of intermediate
extension selects one orbit and one copy of its perverse line.
\end{proof}

The finite jets of \(L^+X\) are smooth and irreducible, with successive
affine-space fibers over \(X\). The arcs whose value at zero belongs to
\(X^\bullet\) form the dense orbit of \(x_*\), by smooth lifting of the
orbit map on the disk. The arc dualizing sheaf is accordingly a shift of
the intermediate extension of this line.

We first use ordinary Betti coefficient lines. Write \(V\triangleright K\)
for bare convolution by \(T_V\), using
\(r_g^*\) in the ordinary pullback presentation. The volume identifies
this presentation of our category with the shriek presentation. On a
chart it sends the shriek representative \(K_T\) to \(K_T[2m_\pi]\),
which is compatible with ordinary pullback under refinement. In this
presentation the dualizing arc is the constant arc up to one shift,
since \(\dim T+m_\pi\) is constant on the smooth connected arc when
tested on its smooth jet bases. We retain \(\arcobj\) for the pointed
object throughout.

\begin{lemma}\label{lem:generation-ic-occurrence}
Let \(X\) satisfy the hypotheses of Theorem~\ref{thm:marking}, let \(K\)
be a shifted simple of its volume perverse heart with ordinary coefficient
line and support \(Y\), and
let \(\Sigma\subset LG/J\) be a Schubert variety with Satake
representation \(V_\Sigma\). Then \(V_\Sigma\triangleright K\) belongs
to \(\cC_b(X)\). If the image of the incidence
\[
 \{(gJ,z)\mid gJ\in\Sigma,\ zg\in Y\}\longrightarrow LX,\qquad
 (gJ,z)\longmapsto z
\]
has a dense orbit \(\mathcal U=xJ\) for \(x\in X^\bullet(\cK)\), then
\(V_\Sigma\triangleright K\) contains a shift of the intermediate
extension of the constant perverse line of \(\mathcal U\) as an equivariant
direct summand.
\end{lemma}
We take the precision on the output of the modification so that a finite
model retains its entire proper fiber.

\begin{proof}
We descend the incidence and its intersection complex to the same
finite output chart. Relative hard Lefschetz will split the perverse
degrees, and a boundary restriction will isolate the summand on \(\mathcal U\).

\emph{The incidence has a projective finite model.}
Take \(h\) with \(Y\subset X_{\le h}\). Lattices for \(g\) and \(g^{-1}\)
on the embedding representation of \(X\) have uniform pole bounds for
\(gJ\in\Sigma\). Hence all outputs lie in some \(X_{\le h'}\), and \(zg\)
for \((gJ,z)\in\Sigma\times X_{\le h'}\) lies in a further fixed stage.
The condition \(zg\in Y\) is closed of finite presentation there, by
Lemma~\ref{lem:generation-orbits} and its orbit description. Local disk
frames for \(gJ\) exist on affine étale charts of \(\Sigma\). Trivialize
the disk torsor modulo \(t\) étale locally, then lift the section
successively by smoothness on the affine chart. A change of frame
acts on \(zg\) by \(J\), so the condition descends. Write
\[
 Z\ \lhook\joinrel\longrightarrow\ \Sigma\times X_{\le h'},
 \qquad p_Z:Z\longrightarrow X_{\le h'}
\]
for the resulting reduced incidence and projection. In input frames
\(Z\) is locally the product \(\Sigma\times Y\). Its projection to
\(\Sigma\) is open with geometrically irreducible fibers, hence \(Z\)
is irreducible. The open Schubert orbit and the dense orbit of \(Y\)
give a dense formally smooth open \(Z^\circ\) in this product.

On an output chart \(T\times\mathbb A^I\), include the finitely many
coordinates in the equations of \(Z\) and in the open condition for
\(Z^\circ\). This can be done on all of \(\Sigma\) at once by using its
finite affine cover and overlaps. We obtain
\[
 p_0: Z_0\ \lhook\joinrel\longrightarrow\ \Sigma\times T
       \longrightarrow T,\qquad
 p_Z|_{T\times\mathbb A^I}=p_0\times 1_{\mathbb A^I}.
\]
The descended open \(Z_0^\circ\) is dense in every component of \(Z_0\)
by étale localization. It is smooth since its product with the affine
tail is formally smooth. A lifting problem on the finite factor can be
included by the zero section and projected back after lifting.

\emph{The coefficient on the finite model is an intersection complex.}
In input frames the twisted external product of \(T_{V_\Sigma}\) and
\(K\) is, up to shift, the middle extension of the constant line on
\(Z^\circ\). This follows from the external product formula for
intersection complexes on finite presentations. The dense line descends
with its constant equivariance. To compare perverse degrees, give the
input model \(\Sigma'\times Y_0\) the offset of the presentation \(Y_0\)
of \(Y\), putting the whole finite parameter \(\Sigma'\) in the cutoff.
This dimension section is invariant under a change of disk frame. Its
locally constant discrepancy can be tested on each fiber of \(\Sigma'\),
where the change is a positive loop and the eigenvolume has valuation
change zero. These tests suffice since complex points meet every
nonempty open of a product chart of this kind. In the output model give
\(Z_0\) the offset of \(T\). A smooth refinement of \(T\) induces one
of the same relative dimension on \(Z_0\), so this also defines a
dimension section on \(Z\). The difference of the two sections is one
integer on irreducible \(Z\). The ordinary and shriek translations in
these frames likewise differ by a fixed shift on the Schubert component,
since \(\val\eta(g)\) is constant there.

After one shift of the convolution coefficient, its normalized
representative on \(Z_0\) is therefore perverse. It restricts to the
constant perverse lines on \(Z_0^\circ\), and its strict stalk and
costalk bounds on the boundary can be tested after pullback to the
product chart. Uniqueness of intermediate extension identifies it with
the sum of the ordinary intersection complexes of the components of
\(Z_0\). This centers even components of different dimensions in the same
perverse degree. Proper base change now computes the shifted convolution
on \(T\) by \((p_0)_*\) of precisely this coefficient. In particular it
is a bounded finite-precision object. Denote the shifted pushforward by
\(\mathcal F\).

\emph{Relative hard Lefschetz splits the equivariant pushforward.}
There is a \(J\)-linearized ample line on \(\Sigma\). Indeed a faithful
closed representation of \(G\) sends its bounded lattices into a finite
Grassmannian. The map from \(\Sigma\) is injective on geometric points
since integrality in the general linear group tests integrality in the
closed subgroup. It is proper and quasi-finite, hence finite onto its
image. The pullback of the Plücker line is ample and linearized through
a finite jet group. Write \(\mathcal L_\Sigma\) for its pullback to
\(Z\). The finite-dimensional decomposition theorem gives semisimplicity
of the perverse cohomology on \(T\), and projective relative hard
Lefschetz gives isomorphisms
\[
 c_1(\mathcal L_\Sigma)^j:{}^p H^{-j}\mathcal F\longrightarrow{}^p H^j\mathcal F
 \qquad (j\geq 0)
\]
on every finite output chart
\cite[Thm.~2.1.2 and Cor.~2.2.1]{dc-semisimples}.
These maps exist equivariantly by the linearization. The atlas is
conservative, so Deligne's Lefschetz splitting criterion applies to
\(\mathcal F\) in the equivariant \(t\)-structure. Each
\({}^p H^j\mathcal F[-j]\) is a direct summand of \(\mathcal F\)
\cite[\S2.2, (10)--(11)]{dcm-lefschetz}.

\emph{The dense orbit contributes a summand.}
The restriction of \(\mathcal F\) to \(\mathcal U\) is nonzero. On a finite model
choose a component \(Z_1\) meeting a fiber over \(\mathcal U\), and put
\(d=\dim Z_1\). The bottom ordinary sheaf of its constant intersection complex
in degree \(-d\) contains the section \(1\) from the dense smooth locus,
with nonzero germ at every point. Indeed, it is the ordinary direct
image of the constant line from that locus, as the truncations defining
the intersection complex preserve its bottom degree. On the nonempty
proper fiber the section survives in hypercohomology of degree \(-d\),
the bottom corner of the cohomology spectral sequence. Proper base
change gives the assertion.

Choose \(Q={}^p H^j\mathcal F\) nonzero on \(\mathcal U\). The proper image is
\(\overline{\mathcal U}\), and its boundary inclusion
\(k:\overline{\mathcal U}\setminus\mathcal U
\hookrightarrow\overline{\mathcal U}\) is of finite presentation. Perverse
recollement gives the boundary subobject and quotient
\[
 {}^p H^0(k_*k^!Q)\ \hookrightarrow Q
 \twoheadrightarrow {}^p H^0(k_*k^*Q).
\]
Their composite is an isomorphism. On each finite chart \(Q\) is
semisimple, and the composite is the identity on its boundary simples.
Every simple meeting the open has zero boundary subobject and quotient.
Conservativity gives the isomorphism equivariantly, so its inverse
splits off the boundary part of \(Q\). The complement is the intermediate
extension of \(Q|_{\mathcal U}\). This is a nonzero sum of the constant perverse
line by Lemma~\ref{lem:generation-orbits}. A projection to one copy,
together with the Lefschetz splitting, gives the claimed equivariant
summand.
\end{proof}

\begin{lemma}\label{lem:generation-common-translate}
Let \(X\) satisfy the hypotheses of Theorem~\ref{thm:marking} and let
\(K\) be a simple of the volume perverse heart, with the ordinary
coefficient line. There exist irreducible \(P\)-modules \(V_1,V_2\), a
simple orbit intersection complex \(\mathcal I\), and integers \(a,b\) such that
\(\mathcal I[a]\) is a direct summand of \(V_1\triangleright K\) and \(\mathcal I[b]\) is
a direct summand of \(V_2\triangleright\arcobj\).
\end{lemma}
The shifts record the perverse degrees in the two proper pushforwards
and may differ.

\begin{proof}
We find one output orbit by contracting the unipotent coordinate of a
generic representative of each input. By Lemma~\ref{lem:generation-orbits}
choose \(x\in X^\bullet(\cK)\) on the dense orbit of the support of
\(K\). Fix the maximal torus \(T_G\) in \(B_G\) and put
\(N=\operatorname{rad}_u(B_G)\).

\emph{A deep modification of \(x\) has fixed output orbit.}
The map \(B_G\to x_*B_G\) has a rational section. Its generic fiber is
a torsor for \(B_*\), a connected split solvable group with a split
torus quotient and a split unipotent radical. Hilbert 90 and a filtration
of the radical by additive groups give trivial first cohomology over the
function field. On a dense finite-jet open in \(j\in J\) we may write
\[
 xj=x_*d(j)v(j),\qquad d(j)\in T_G(\cK),\quad v(j)\in N(\cK).
\]
Indeed the \(\cK\)-orbit map onto the homogeneous space is dominant,
and \(G(\mathbb C)\) is Zariski dense in \(G_{\cK}\), so some constant
\(j\) reaches a principal open in the regular domain of the section.
Its defining function and the numerators and denominators of the torus
and root coordinates can all be evaluated on \(xj\). On this bounded
stage each numerator and denominator has Laurent coefficients uniformly
bounded below in exponent. For each nonzero series require its first
generically nonzero coefficient to be nonzero. These are finitely many
open jet conditions on the irreducible \(J\). There the valuation
\(\nu=\val d(j)\in X_*(T_G)\) is fixed, and the positive-root
coordinates of \(v(j)\) have uniformly bounded poles.

Take an integral antidominant \(\lambda\) so deep that
\(t^{-\lambda}v(j)t^\lambda\in J\) on this open and
\(\lambda'=\nu+\lambda\) is antidominant. Conjugation multiplies the
coordinate of the root \(\beta>0\) by \(t^{-\langle\beta,\lambda\rangle}\),
so a sufficiently large multiple of a strictly antidominant integral
cocharacter suffices. Moving the torus unit past \(t^\lambda\) gives
\[
 xj t^\lambda J=x_*t^{\lambda'}J .
\]
For \(x_*\), use the nonempty open cylinder on which the reduction of
\(x_*j'\) lies in the regular domain of the same section. All its Borel
coordinates are then integral, with invertible torus coordinate.
Antidominance gives \(x_*j't^{\lambda'}J=x_*t^{\lambda'}J\).

\emph{The two proper images have this dense orbit.}
Choose the Schubert variety for which the inverse of an output frame
lies generically in \(Jt^\lambda J\). On the dense input orbit and open
Schubert orbit the outputs have the form
\(xj_0j_1t^\lambda j_2\), with \(j_0,j_1,j_2\in J\). These parameters
cover the open incidence on geometric points after extension of the
residue field. The preimage of the chosen open under
\((j_0,j_1,j_2)\mapsto j_0j_1\) is dense, since multiplication becomes
a projection after a change of coordinates. Its image is thus dense and
lies over \(x_*t^{\lambda'}J\). The proper \(J\)-stable image is exactly
the closure of this orbit. For the arc, the same argument uses its dense
input orbit \(x_*J\) and the inverse-frame double coset \(Jt^{\lambda'}J\).
The common output belongs to \(X^\bullet(\cK)\). Apply
Lemma~\ref{lem:generation-ic-occurrence} to both modifications.
\end{proof}

\paragraph{The degree-zero regular end.}
Let \(V_\gamma\) represent each irreducible class \(\gamma\) of finite
\(P\)-modules. For \(L\in\cC_b(X)\), form the rational \(P\)-module
\[
 \Phi(L)=\bigoplus_{\gamma\in\operatorname{Irr}(P)}
       V_\gamma\otimes_E\operatorname{Hom}^0_{\cC_b(X)}
                         (V_\gamma\triangleright\arcobj,L),
 \qquad C=\Phi(\arcobj).
\]
A map \(V\to\Phi(L)\) of \(P\)-modules, for \(V\) finite,
is the same as a map \(V\triangleright\arcobj\to L\). Precomposition
gives \(\Phi(L)\) a right \(C\)-module structure. On tests \(u:
V\triangleright\arcobj\to L\) and \(v:V'\triangleright\arcobj\to\arcobj\)
the product is \(u\circ(V\triangleright v)\). This also gives \(C\) its
unital multiplication.

\begin{lemma}\label{lem:generation-regular-domain}
Let \(G\) be a connected complex reductive group, \(H\subset G\) a
closed connected reductive subgroup and \(W\) a finite-dimensional
\(H\)-module. Give \(X=G\times^H W\) a genuine inverse-right
eigenvolume. Then its degree-zero regular end \(C\) for the bare
Satake action is a commutative domain.
\end{lemma}
We need the domain to measure the rank of a summand of a vacuum
translate. This requires only the cohomology of integral modifications
of the arc.

\begin{proof}
We compute a single multiplicity on the fixed arc, identify composition
on a common quotient of the middle lattice, and embed the resulting
algebra in functions on an irreducible variety. We use the ordinary
Satake symmetry with its parity correction.

\emph{Integral endpoints compute a single multiplicity.}
For a reductive group \(K_0\), write
\(\operatorname{Gr}_{K_0}=LK_0/L^+K_0\). In a fixed Schubert bound a
modification with both endpoints integral is given in right coordinates
by \(x,y=xg\in L^+X\), with modification \(g\) modulo disk frames. Fix
the \(x\)-frame and divide out the other frame. At sufficiently large
jet depth \(n\) the integrality condition on \(y\) depends only on the
\(n\)-jet of \(x\). Write \(\mathcal R_n\) for this incidence and \(q_n\)
for its projection to the bounded Grassmannian. In the ordinary arc presentation,
closed adjunction restricts a map from \(V\triangleright\arcobj\)
to \(\arcobj\) to the fixed arc. Proper base change restricts the
Schubert correspondence to \(\mathcal R_n\). Adjunction for the projection to
\(X_n\) gives the coefficient on \(\mathcal R_n\) as the extraordinary pullback
of \(E_{X_n}=\omega_{X_n}[-2\dim X_n]\). The test on the Grassmannian
is therefore against
\[
 (q_n)_*\omega_{\mathcal R_n}[-2\dim X_n].
\]
The common shift of the arc cancels between the two Hom slots. Raising
the jet depth increases the dualizing shift and the subtracted shift by
twice the relative dimension of the refinement
\cite[(8.1), \S\S8.2.1--8.2.4]{bzsv}.

An integral \(X\)-section of a disk \(G\)-bundle gives an \(H\)-reduction
and a \(W\)-section. A punctured-disk identification preserving the
sections preserves these reductions. Extension of structure group gives
the inverse construction on any number of endpoints. Thus in a fixed
frame the incidence for \(X\) at depth \(n\) is induced from that for
\(W\) by \(G_n\times^{H_n}(-)\).
The dualizing shift gained in the frame directions is
\(2(\dim G_n-\dim H_n)=2(\dim X_n-\dim W_n)\), exactly the
difference of the two arc subtractions. The reduction identifies the
three-endpoint diagrams of full disk sections, including evaluation
at the middle section and composition of punctured-disk identifications.
In a chart of \(X_k=G_k\times^{H_k}W_k\) at the middle endpoint,
the diagonal class in the smooth \(G_k/H_k\) directions has degree
\(2(\dim G_k-\dim H_k)\), canceling that part of the middle arc
subtraction. We can thus compute the supported product on the
\(W\)-sections, retaining the tests pulled back from the \(G\)-flags.

\emph{The two adjacent incidences have a common middle quotient.}
For \(u_j:V_j\triangleright\arcobj\to\arcobj\), \(j=1,2\), choose
Schubert bounds for the two tests. In disk frames let \(h_1,h_2\)
represent the successive \(H\)-modifications. Write \(L_W=W(\cO)\)
and use \(h w\) for the given linear \(H\)-action. For the composite
\(u_1\circ(V_1\triangleright u_2)\), the target, middle and source
lattices in the target frame are \(L_W,h_1L_W,h_1h_2L_W\).
In a middle disk frame they become
\[
 L_0=h_1^{-1}L_W,\qquad L_1=L_W,\qquad L_2=h_2L_W .
\]
Enlarge \(n\) so that \(t^nL_W\subset L_W\cap h_1L_W\cap h_1h_2L_W\)
for every such pair, and then choose \(m\) so that
\[
 t^mL_W\subset h_1^{-1}t^nL_W\subset L_0\cap L_1\cap L_2 .
\]
Such powers are uniform because each bounded modification and its
inverse change exponents in \(W(\cK)\) by a bounded amount. Put
\(\bar L_j=L_j/t^mL_W\), \(r_j=\dim\bar L_j\), and \(M_m=\bar L_1\).
Choose \(b_0\geq0\) so that all three quotients lie in
\(t^{-b_0}L_W/t^mL_W\).
Choose the frame depth \(s\) so that the action on these quotients and
the second Schubert bound factors through \(H_s\). Indeed a congruence
subgroup of depth \(s\geq b_0+m\) acts trivially on this window,
and a faithful representation gives the same
test for the bounded flags. We can thus use \(h_1\) modulo this
congruence subgroup for the framed first parameter, and
\([h_2]=h_2L^+H\) for the second.

On these parameters the two incidences and their maps to \(M_m\) are
\[
 \begin{aligned}
 Z_{01}&=\{(h_1,w)\mid w\in\bar L_0\cap M_m\},
     & a(h_1,w)&=w,\\
 Z_{12}&=\{([h_2],w')\mid w'\in M_m\cap\bar L_2\},
     & b([h_2],w')&=w'.
 \end{aligned}
\]
Their fiber product \(Z_{012}=Z_{01}\times_{M_m}Z_{12}\) imposes
\(w=w'\). It parametrizes the flag and one section of
\((L_0\cap L_1\cap L_2)/t^mL_W\). Put \(Y=L_W/t^nL_W\).
The comparison with the framed first incidence at target cutoff
\(t^nL_W\) sends \((h_1,w)\) to \((h_1,h_1w\bmod t^nL_W)\).
Its fibers are affine spaces under \(h_1^{-1}t^nL_W/t^mL_W\).
Write \(d=\dim(h_1^{-1}t^nL_W/t^mL_W)\) on each component.
Then \(r_0=\dim Y+d\). Ordinary pullback along this affine bundle
and the frame torsor of dimension \(d_{\rm fr}=\dim H_s\) gives the
first coefficient \(\omega_{Z_{01}}[-2r_0-2d_{\rm fr}]\), by smooth
purity. The second fixed endpoint is \(M_m\), so its coefficient is
\(b^!E_{M_m}=\omega_{Z_{12}}[-2r_1]\).

\emph{Composition is supported restriction followed by proper trace.}
Let \(p_{01},p_{12}\) be the two projections from \(Z_{012}\).
In the bounded middle window the second morphism factors through
restriction to the closed integral locus \(M_m\), followed by the
adjoint of its coefficient into \(b^!E_{M_m}\). When we apply the
first modification, proper base change restricts the exterior test
on the flagged outer-endpoint incidence to \(Z_{012}\). The map for the
second coefficient there is the exchange
\[
 p_{12}^*b^!E_{M_m}\longrightarrow p_{01}^!a^*E_{M_m}.
\]
Its adjoint is base change followed by
\(a^*(b_!b^!E_{M_m}\to E_{M_m})\). Pairing with the first coefficient
therefore computes \(u_1\circ(V_1\triangleright u_2)\) with the two
Hecke tests in their given order. In dualizing complexes the pairing is
\[
 (\omega_{Z_{01}}\boxtimes\omega_{Z_{12}})|_{Z_{012}}
       \longrightarrow \omega_{Z_{012}}[2r_1].
\]
Indeed, factor \(b\) through its graph in \(M_m\times Z_{12}\).
Translation by \(-b\) takes the graph to the zero section. Pulling its
Thom class back along \(a-b\), with support in \(Z_{012}\), gives the
displayed pairing by Verdier duality. This is the supported restriction
in the convolution of triples
\cite[(3.2)--(3.3), Lemma~3.5 and (3.7)]{bfn-coulomb}.
Its shift \(2r_1\) cancels the middle subtraction. The fixed-endpoint
product thus has shift \(-2r_0-2d_{\rm fr}\). For the moving-endpoint
convention the subtracted lattice dimensions are \(r_1,r_2\), so the
same pairing leaves \(-2r_2-2d_{\rm fr}\).

With only the two outer endpoints integral, the section in the middle
frame ranges over \(\bar L_0\cap\bar L_2\). The condition \(w\in M_m\)
cuts out the closed triple incidence there. On both flagged incidences
the comparison to the target cutoff has the same affine fibers of
dimension \(d\), since \(h_1^{-1}t^nL_W\) lies in all three lattices.
On refinement each adjacent section gains a lift in a space of
dimension \(d\). Equality of the lifts supplies the diagonal
orientation of degree \(2d\), leaving one free lift on the triple.
Smooth purity identifies the coefficient in shift \(-2r_0-2d_{\rm fr}\)
with ordinary pullback of the framed target coefficient in shift
\(-2\dim Y-2d_{\rm fr}\), since \(r_0=\dim Y+d\).
The projection formula along the affine fibers identifies the tests at
the two cutoffs. The exchange and the orientation commute with changes
of middle frame on the frame torsor nerve, so they descend, removing
the frame shift \(-2d_{\rm fr}\).

At this fixed target cutoff, forgetting the intermediate flag on the
closed triple incidence is proper. It is the restriction of a base
change of bounded Schubert convolution to the closed locus of middle
integrality. Proper base change for the twisted exterior test and the
dualizing trace give the product on the composite modification.
Inserting the identity modification gives the unit
\cite[Prop.~2.1, (2.2)--(2.3)]{bfn-ring}.

Let \(\mathcal A\) be the resulting renormalized dualizing pushforward
for the two \(W\)-lattices on \(\operatorname{Gr}_H\). Let
\(\iota:\operatorname{Gr}_H\hookrightarrow\operatorname{Gr}_G\) be
the inclusion and write \(\iota^\dagger\) for restriction of
equivariance followed by \(\iota^!\). In summing the tests, rigidity
identifies \(\operatorname{Hom}(\arcobj,V\triangleright\arcobj)\) with
\(\operatorname{Hom}(V^\vee\triangleright\arcobj,\arcobj)\).
Thus when the arrows are reversed the summand with test \(T_V\)
has residual factor \(V^\vee\). Inversion also exchanges the two
endpoints used for the jet cutoff. For \(h\in H(\cK)\), choose a common sublattice
\(L'_W\subset L_W\cap hL_W\). The difference
\[
 \dim(hL_W/L'_W)-\dim(L_W/L'_W)
      =-\val\det\nolimits_W(h)=\val\eta(h)
\]
follows from elementary divisors. Indeed, at the zero section the
determinant on \(\operatorname{Lie}(G)/\operatorname{Lie}(H)\) is one
and the right tangent determinant on \(W\) is \((\det W)^{-1}\).
Passing from the fixed to the moving subtraction gives the additive
component shift \([-2\val\eta(h)]\). Either cutoff thus gives the same
underlying ungraded multiplication. With matched endpoints, summing the
self-dual Satake tests just computed gives \(C\) as a degree-zero
subalgebra of the regular cohomology algebra (up to opposite for
reversed composition)
\[
 H^\bullet_{L^+H}\bigl(\operatorname{Gr}_H,\,
        \mathcal A\otimes^!\iota^\dagger R_G\bigr),\qquad
 R_G=\bigoplus_{\gamma\in\operatorname{Irr}(P)}
       T_{V_\gamma}\otimes V_\gamma^\vee .
\]
Here \(\otimes^!\) denotes extraordinary restriction of an external
product to the diagonal.

\emph{The regular cohomology embeds in a domain.}
Choose maximal tori \(T_H\subset T_G\). For \(K_0=H,G\), let
\(W_{K_0}\) be the Weyl group of \(T_{K_0}\) in \(K_0\).
The evaluation \(L^+K_0\to K_0\) at \(t=0\) has prounipotent kernel.
Restriction to \(T_{K_0}\) thus identifies the equivariant cohomology of
a point with the \(W_{K_0}\)-invariant polynomials on
\(\operatorname{Lie}(T_{K_0})\). In particular
\[
 \operatorname{Spec}H^\bullet_{L^+K_0}(\mathrm{pt})
 \simeq \bigl(X_*(T_{K_0})\otimes_{\mathbb Z}E\bigr)/W_{K_0}
 \simeq \mathfrak c_{\check K_0}.
\]
Here \(X_*(T_{K_0})\otimes_{\mathbb Z}E=\operatorname{Lie}(\check T_{K_0})^*\)
for the dual torus, so its Weyl quotient is the coadjoint quotient of
\(\check K_0\). The inclusion \(H\hookrightarrow G\)
induces \(r\colon\mathfrak c_{\check H}\to\mathfrak c_{\check G}\)
by restriction of invariant polynomials from \(\operatorname{Lie}(T_G)\)
to \(\operatorname{Lie}(T_H)\).

The representation Coulomb branch \(\mathfrak M\) has function algebra
\(H^\bullet_{L^+H}(\operatorname{Gr}_H,\mathcal A)\) with the convolution
product. Its equivariant parameters give
\(a_W\colon\mathfrak M\to\mathfrak c_{\check H}\).
We use the graph map into the tensor of this cohomology and the
regular-sheaf cohomology. At \(T_H\), Ginzburg's graph adjunction identifies
the source with the submodule of this tensor on which the two actions of
equivariant Grassmannian cohomology agree. On the smaller factor the
action is by restriction along \(\iota\). The comparison applies to a
costalk-pure sheaf on \(\operatorname{Gr}_H\) and a stalk- and
costalk-pure sheaf on \(\operatorname{Gr}_G\). Here at a torus
modification the intersection of the two \(W\)-lattices at a finite
cutoff is an affine space, giving the pure oriented costalk of
\(\mathcal A\). The summands of \(R_G\) are pure Satake intersection
complexes \cite[Cor.~4.3.7, Lemma~6.3.1, (6.3.2) and \S6.4]{ginzburg-purity}.

More explicitly, on finite Schubert bounds the graph counit maps
cohomology with support on the graph into the external tensor. It
intertwines convolution since applying the graph to two composable
modifications and forgetting their middle endpoint is the graph of
their composite. The supported restrictions are the same on both
sides. The finite costalk-pure stages have free equivariant cohomology
and inject into the filtered union. Change of group to the maximal
torus thus extends scalars on both factors. Taking invariants of the
Weyl group of \(H\) recovers an algebra injection into
\[
 H^\bullet_{L^+H}(\operatorname{Gr}_H,\mathcal A)
 \otimes_{E[\mathfrak c_{\check G}]} H^\bullet_J(\operatorname{Gr}_G,R_G).
\]
The coefficient ring acts on the first factor by \((r\circ a_W)^*\).
The torus tensor is the scalar extension of the displayed tensor
from \(E[\mathfrak c_{\check H}]\) to \(H^\bullet_{T_H}(\mathrm{pt})\),
whose \(W_H\)-invariants are \(E[\mathfrak c_{\check H}]\)
\cite[(5.2.1), Lemma~5.2.6 and proof of Cor.~6.3.3]{ginzburg-purity}.

The second factor is the function algebra of the Whittaker space
\(\mathrm{Wh}_{\check G}\). The pinned Kostant section \(\kappa_{\check G}\)
identifies this space with \(P\times\mathfrak c_{\check G}\) over
\(\mathfrak c_{\check G}\)
\cite[\S1.2 and proof of Thm.~2.1.2 in \S6.3]{ginzburg-purity}.
For \(K_0=H,G\), let \(J_{\check K_0}\to\mathfrak c_{\check K_0}\) be
the centralizer in \(\check K_0\) of its pinned Kostant section
\(\kappa_{\check K_0}\). On a finite Schubert union the coefficients of
the centralizer coaction in a Borel--Moore basis are the cup operators
of the dual cohomology basis. The pushforward dual to restriction of
these operators gives \(r^*J_{\check G}\to J_{\check H}\)
over \(\mathfrak c_{\check H}\)
\cite[Prop.~5.4.1, second proof]{ginzburg-purity}. Its pullback along
\(a_W\) is \((r\circ a_W)^*J_{\check G}\to a_W^*J_{\check H}\).
At \(z\in\mathfrak M\) an element of its source lies in
\(Z_P(\kappa_{\check G}(r(a_W(z))))\). It acts on the Whittaker frame by
right multiplication and on the Coulomb fiber through its image in
\(Z_{\check H}(\kappa_{\check H}(a_W(z)))\).
The ambient tensor is the function algebra of
\(\mathfrak M\times_{\mathfrak c_{\check G}}\mathrm{Wh}_{\check G}
\simeq P\times\mathfrak M\). The group
\(P\) is smooth connected and the representation Coulomb branch is
integral \cite[Cor.~5.22]{bfn-coulomb}. This proves the assertion
for the degree-zero composition algebra.
\end{proof}

\begin{theorem}\label{thm:generation}
For $X$ as in Theorem~\ref{thm:marking}, its finite-precision Betti
category satisfies
\[
 \cC_b(X)=\operatorname{thick}
 \{T_V\star_\eta\arcobj\mid V\in\operatorname{Rep}_{\mathrm{fd}}(P)\},
\]
with the parity copies in the compensated convention.
\end{theorem}
In fact every perverse simple is, up to shift and coefficient parity,
a retract of a single translate.

\begin{proof}
We take the partial trace of the common summand's projector, compute
its scalar by the ordinary representation trace, and restore the
eigenvolume normalization.

\emph{The partial trace factors through a vacuum translate.}
Theorem~\ref{thm:bundle-presentation} and
Proposition~\ref{prop:integral-references} give \(X=G\times^H W\) with
\(H\) connected and \(\eta|_H=(\det W)^{-1}\).
The presentation preserves finite precision. In affine embeddings its
coordinate maps in either direction are polynomials in finitely many
generators, hence take bounded poles to bounded poles and a fixed range
of output coefficients depends on only finitely many input coefficients.
Let \(K\) be a simple with ordinary coefficient line, and use
\(\mathcal I,V_1,V_2,a,b\) from Lemma~\ref{lem:generation-common-translate}.
Put \(L=K[b-a]\) and \(Y'=\mathcal I[b]\). Choose a split pair
\[
 Y'\xrightarrow{u}V_1\triangleright L\xrightarrow{v}Y',
 \qquad vu=1_{Y'},\qquad \epsilon=uv.
\]
With the ordinary pivotal duality of \(\operatorname{Rep}(P)\), the
partial trace of \(\epsilon\) on \(L\) is the composite
\[
 L\longrightarrow (V_1^\vee\otimes V_1)\triangleright L
 \xrightarrow{\,1\triangleright\epsilon\,}
 (V_1^\vee\otimes V_1)\triangleright L\longrightarrow L
\]
of coevaluation, the displayed map, and evaluation. It factors through
\(V_1^\vee\triangleright Y'\). By full faithfulness of intermediate
extension on the dense line, \(\operatorname{End}^0(L)=E\). Write the
composite as \(c\,1_L\).

\emph{The scalar is a ratio of positive ranks.}
Rigidity gives \(C\)-linear isomorphisms
\(\Phi(V\triangleright L')\simeq V\otimes\Phi(L')\) for every finite
\(V\) and every \(L'\in\cC_b(X)\). Indeed, on a finite test move
\(V^\vee\) across the Hom on both sides of the representing identity
for \(\Phi\). This commutes with precomposition by coefficients in
\(C\), and carries the two Satake duality maps to ordinary evaluation
and coevaluation. In particular \(\Phi(V_2\triangleright\arcobj)
\simeq V_2\otimes C\). The split projection
\(V_2\triangleright\arcobj\to Y'\) gives a nonzero element of
\(\operatorname{Hom}_P(V_2,\Phi(Y'))\). Thus \(\Phi(Y')\) is a
nonzero direct summand of the finite free \(C\)-module \(V_2\otimes C\).
By Lemma~\ref{lem:generation-regular-domain} it has finite positive
rank \(r\) over \(Q_C=\operatorname{Frac}(C)\).

Put \(M=\Phi(L)\otimes_C Q_C\) and forget the \(P\)-action. The
ordinary matrix of \(\Phi(\epsilon)\) over \(Q_C\) on
\((V_1\otimes_E Q_C)\otimes_{Q_C}M\) is an idempotent of rank \(r\).
Its entries \(\epsilon_{kl}\) have finite rank, and the partial trace identity
is \(\sum_k\epsilon_{kk}=c\,1_M\).
Take \(M_0=\sum_{k,l}\operatorname{im}\epsilon_{kl}\).
On \(V_1\otimes_E M_0\) the idempotent still has its entire image, hence
trace \(r\). Summing the diagonal block traces gives
\[
 r=\operatorname{Tr}_{M_0}\Bigl(\sum_k\epsilon_{kk}\Bigr)=c\dim_{Q_C}M_0 .
\]
Characteristic zero gives \(c\ne0\). The scalar identity then implies
\(M=M_0\), so \(c=r/\dim_{Q_C}M\). Dividing one arrow of the geometric
factorization by \(c\) splits \(L\) off \(V_1^\vee\triangleright Y'\).
Since \(Y'\) is already a retract of \(V_2\triangleright\arcobj\),
this exhibits \(K[b-a]\) as a retract of
\((V_1^\vee\otimes V_2)\triangleright\arcobj\).

\emph{Normalization and bounded generation.}
In the ordinary pullback presentation the specified action on translation
by \(g\) is \(r_g^*\langle\val\eta(g)\rangle\)
\cite[(7.12)--(7.13)]{bzsv}. Write \(d_i\) for this valuation on the
Schubert component of \(V_i\). It is constant there since \(\eta\) is a
character and has unit values on \(J\). Every constituent of
\(V_1^\vee\otimes V_2\) has component degree \(d_2-d_1\). Applying
\(\langle d_2-d_1\rangle\) to the last retract puts its target in the
normalized action and puts exactly the same shift and coefficient line
on its source. Thus all simples, including their parity copies, belong
to the indicated thick subcategory. Perverse length and bounded
truncation give every finite object by successive extensions and shifts.
Conversely the finite output models of
Lemma~\ref{lem:generation-ic-occurrence} give bounded finite-precision
translates of the arc for every Schubert kernel, and hence for every
finite \(V\) by additivity. Taking their thick closure proves the
equality in Definition~\ref{def:bounded}. Ind-completion then gives
generation under stable colimits in \(\cC(X)\).
\end{proof}

\section{Pointed reconstruction and loop rotation}\label{sec:12-comparison}

We retain the pinned group $P$, the algebra $\momalg$, and the normalized
convolution of Notation~\ref{not:hecke}. Write
$p_V=T_V\star_\eta\arcobj$ for the translate indexed by a finite
$P$-representation $V$. By Theorem~\ref{thm:generation} these
translates generate the bounded category. We lift the vacuum marking
to them and their derived morphisms. Keeping the forgetful map from
rotation-equivariant morphisms in this construction will identify the
first-order deformation under the same marking.

Let $\mathcal V$ be the derived category of rational $P$-representations
over $E$, with the prescribed parity. Analytic derived Satake identifies
the large spherical category with $\operatorname{Mod}_{\momalg}(\mathcal V)$,
and $T_V$ with $\momalg\otimes V$
\cite[Thms.~6.6.1, 6.7.5]{bzsv}. Write $\mathcal A$ for the internal
end of $\arcobj$ relative to this action. Its cohomology is $A_X$.
Write $\mathcal E_0$ for its underlying algebra in $\mathcal V$.
For the rotation $t\mapsto zt$, put $R=E[u]$ and $S=R/(u^2)$, with
$u$ the degree-two rotation Chern class. We orient $u$ so that on the
modification of cocharacter $\lambda$ an input Cartan parameter $v$
becomes $v+u\lambda$ in the modified frame. Lift each simple Satake
kernel by extending the identity linearization on its open Schubert
orbit, and lift the arc by its equivariant dualizing complex. Write
$\widetilde T_V$, $\widetilde{\arcobj}$ and $\widetilde p_V$ for the
resulting kernel, arc and translate. Let $\mathcal E_u$ be the internal
end of $\widetilde{\arcobj}$ for the $R$-linear action of the lifted
representation kernels.
Thus its multiplicity at $V$ is the $R$-complex
$\operatorname{RHom}(\widetilde p_V,\widetilde{\arcobj})$ in the
$J\rtimes\Gm$-equivariant category. Put $A_u=H^\bullet\mathcal E_u$.
All these ends have the product given by composition.

\begin{lemma}\label{lem:comparison-simultaneous-formality}
Let $G$ be a connected complex reductive group and $X$ a smooth
irreducible affine spherical $G$-variety with connected open Borel
stabilizer. Give $X$ its ordinary cotangent polarization and a genuine
inverse-right eigenvolume. In the pinned Betti theory the forgetful
map $\mathcal E_u\to\mathcal E_0$ fits into a commutative square of
unital $P$-equivariant algebras
\[
\begin{array}{ccc}
 \mathcal E_u &\longrightarrow& \mathcal E_0\\
 \big\downarrow{\scriptstyle\simeq} && \big\downarrow{\scriptstyle\simeq}\\
 A_u &\longrightarrow& A_X .
\end{array}
\]
The bottom algebras have zero differential. The left equivalence is
over $R$, $A_u$ is graded free over $R$, and the bottom arrow
identifies $A_u/(u)$ with $A_X$. The right equivalence underlies an
equivalence $\mathcal A\simeq A_X$ of associative algebras in
$\operatorname{Mod}_{\momalg}(\mathcal V)$ inducing the identity on
cohomology.
\end{lemma}

Thus a graded marking over $\momalg$ identifies the special fiber
of the rotating end while retaining the action of every linear
moment function.

\begin{proof}
We compare the bounded correspondences over one trait, identify their
degree-two Satake arrows, and use Frobenius on the geometric closed
fiber to make the diagram formal.

\smallskip\noindent\emph{A common model for the translates.}
By Theorem~\ref{thm:bundle-presentation} and
Proposition~\ref{prop:integral-references}, we may write
$X=G\times^H W$ with $H$ connected reductive and
$\eta|_H=(\det W)^{-1}$. Choose compatible Borel pairs in $H,G$.
For split forms of the groups over $\overline{\mathbb Q}$ the single
map $H\to G\times\mathrm{GL}(W)$ given by the inclusion and the
representation has a conjugate over $\overline{\mathbb Q}$
\cite[Thm.~6.3, Rem.~6.4 and (6.4)]{brion-rigidity}.
Conjugation by $(g_0,b_0)$ gives the $G$-equivariant change of bundle
coordinates $[g,w]\mapsto[gg_0^{-1},b_0w]$. The prescribed integral
torus map and the inclusion of Borels impose algebraic conditions on
the conjugator. Since they have a complex solution, they have one
over $\overline{\mathbb Q}$. The character identity gives
the volume from the determinant of the tangent sequence of the bundle.
Two volumes with this character have constant ratio on the open Borel
orbit. Thus the split groups, their inclusion, the module and the
eigenvolume up to scalar descend to a number field. Spread their
finite presentations, including the smooth affine quotient $G/H$, its
torsor and the associated bundle, over a localization of its integers.

Choose an unramified place of odd residue characteristic different
from $\ell$ in this open set, before choosing any Schubert bound.
Let $\mathcal T$ be the strict henselization there. The place is
unramified, so $\mathcal T$ is also the strict local trait of the
rational prime with the chosen geometric closed point. Embed a
geometric generic field in $\mathbb C$ and write $\mathbb F_q$ for a
residue field of definition of the split data. Identify the Betti
coefficient field with $\overline{\mathbb Q}_\ell$. Fix a geometric Tate orientation on
$\mathcal T$ and a compatible half-Tate line, with geometric
Frobenius acting by $s^{-1}$ on $E(1/2)$ for $s^2=q$. The relative
intersection complexes on Schubert closures and their tensor
intertwiners specialize to the indicated kernels on both fibers.
Their stalks at coweight sections are built from Tate lines
\cite[Lem.~2.18, Cor.~2.20, Lem.~3.15, Cor.~6.6 and Thm.~6.8]{motivic-satake}.
On a Schubert closure of dimension $d_Q$ the kernel restricts to
$E\langle d_Q\rangle$ on the smooth open orbit. The identity there
extends by intermediate extension to the rotation linearization.
Tensor intertwiners lift with their
relations, since negative Homs between perverse objects vanish and
degree-zero maps of their constant pullbacks to a power of the
connected rotation torus are determined at the identity. The arc
has the linearization of its dualizing complex. On a component with
$n=\val\eta(g)$ the ordinary translation has shift $\langle n\rangle$,
and the corresponding extraordinary input test has shift
$\langle-n\rangle$. These shifts agree over the trait and add on
successive modifications.

Write $\operatorname{Gr}_H=LH/L^+H$ and let
$r\colon\operatorname{Gr}_H\to\operatorname{Gr}_G$ be induced by the inclusion.
For a Schubert bound $Q\subset\operatorname{Gr}_G$ put
$\Lambda=W[[t]]$. Trivialize the base $H$-reduction of the first
arc. The modified base point extends over the disc precisely when the
modification lies in $r(\operatorname{Gr}_H)$. Indeed an integral
point of $G/H$ has a disc frame locally, by smooth lifting through
its jets, unique up to $H(\cO)$. The remaining condition is that the
two lattices contain the same vector. At precision $N$ the incidence
and its label map are
\begin{equation}\label{eq:comparison-incidence}
 Z=\bigl\{(hH(\cO),w)\mid r(hH(\cO))\in Q,\
       w\in(\Lambda\cap h\Lambda)/t^N\Lambda\bigr\},
 \qquad b\colon Z\longrightarrow Q .
\end{equation}
Only finitely many $H$-coweights occur, since their images belong to
the finitely many Weyl orbits in the bound. The weights of $W$ on
these coweights give a common $N$ with $t^N\Lambda\subset h\Lambda$.
Before fixing the frame, the incidence is induced from $H_N$ to $G_N$,
where subscripts denote jets modulo $t^N$, enlarged if necessary for
equivariance. Its quotient therefore gives $H$-jet equivariance on $Z$,
also with the semidirect rotation. The smooth shift of the base
$G_N/H_N$ cancels its contribution to the dimension of the target
arc jet \cite[Prop.~8.3.1 and (8.10)--(8.11)]{bzsv}.

Here is the comparison on mapping complexes. For the maximal torus of
$H$, with the rotation torus included when required, use the finite
frames $(\mathbb A^{m+1}-0)^a\to(\mathbb P^m)^a$, where $a$ is the
rank of this product torus. Write $Z_m$ for the associated incidence,
$b_m$ for its label map to the associated Schubert bound, and
$f_m\colon Z_m\to\mathcal T$ for its structure map. If $K_m$ denotes the
descended kernel and $d_m=N\dim W+am$, the relative Hom from the
translated arc to the arc is given, up to its balanced component shift, by
\[
 \mathrm R\mathcal H\!om_{\mathcal T}
   \bigl(Rf_{m,!}b_m^*K_m,E_{\mathcal T}\bigr)\langle-2d_m\rangle .
\]
Indeed closed arc adjunction restricts the translated kernel to the
intersection in \eqref{eq:comparison-incidence} by proper base change.
The target integral vector jet with its frame is smooth of relative
dimension $d_m$, so its constant sheaf is its relative dualizing
complex shifted by $\langle-2d_m\rangle$.

On the $H$-Iwahori cell through $t^\nu$, an integral root-group
section transports the fixed intersection
$(\Lambda\cap t^\nu\Lambda)/t^N\Lambda$ to the moving intersection
\cite[Prop.~11.6, Cor.~11.7 and Cor.~11.15]{haines-pavings}.
The fixed intersection is free on the trait by torus weight
decomposition. The same section lies in the $G$-Iwahori, so the
kernel on the cell is pulled back from its Tate stalk. The finite
torus frame is trivial over each product of affine cells of its base.
Compact integration on these cells and localization put
$Rf_{m,!}b_m^*K_m$ in the thick category of Tate lines. Its dual
commutes with both geometric pullbacks. Sections of a Tate line on
the strict trait restrict isomorphically to either geometric stalk,
first with finite coefficients by strict henselianity and then by
the $\ell$-adic limit. This gives the comparison for the displayed
Hom. The frames exhaust each fixed cohomological degree. To recover
jet equivariance, pull back to the Borel flag bundle, multiply by
the top Chern class of its relative tangent bundle and integrate.
Division by the Euler number $|W_H|$ of the flag splits pullback,
where $W_H$ is the Weyl group of $H$. The congruence and Borel
unipotent directions have affine fibers. These operations commute
with restriction, also in the presence of rotation.

For the acting category, the same argument tests a kernel against the
unit by its stalk at the base point of $\operatorname{Gr}_G$. Duality
then tests Homs between any two kernels, or any two translates, by
the tensor label $V_2^\vee\otimes V_1$. The ordinary pullback of a
relative $G$-kernel along $r$ lies in the relative $H$-kernel
envelope. On each spherical $H$-stratum its cohomology sheaves
descend from the Tate stalk at the coweight section with constant
descent, since the jet stabilizer is a connected parabolic extended
by congruence root groups. The rotation torus fixes the section.
Truncation on the stratum and localization over the finite bound
give the assertion, using the $H$-intersection complexes to extend
the constant coefficients from the strata. Thus the relative linear
Hom for $W$, evaluated on these pulled-back labels, computes the
nonlinear test on both fibers by \eqref{eq:comparison-incidence}.
In a chain of bounded modifications
integrality of the base at an intermediate vertex is the vanishing
of finitely many negative coefficients in affine coordinates of
$G/H$. Inserting that vertex uses the unit $1\to\iota_*\iota^*$ for its
closed inclusion $\iota$, followed by the bounded proper flag projection.
The vector part imposes the corresponding intermediate lattice
condition. The units for nested closed conditions compose, and proper
base change commutes with each flag projection. Thus the two fiber
restrictions compare the ordered products, their units and all the
maps of tests. They are enhanced monoidal functors on the kernel
envelopes and module functors on the translate envelopes. They are
fully faithful there by the Hom calculation and essentially
surjective by the choice of generators. Artin comparison for the
finite-type frames and bounded constructible kernels gives the Betti
restriction on the generic side.

\smallskip\noindent\emph{The pinned linear arrows.}
On the point period $X=\mathrm{pt}$, convolution with the arc is
equivariant cohomology on the bounded Grassmannian. The preceding
comparison therefore identifies this functor on kernels and arrows.
Its base $H^\bullet(BG)$ is identified in Cartan coordinates by
restriction to the torus and the Chern classes of its character
lines. Relative pullback realizes this identification on commutative
cochains of $BG$. Indeed a map out of the polynomial ring on its
even-degree generators is given by choices of cycles, and two choices
representing the same classes give homotopic maps.

In pinned Satake the equivariant cohomology functor on a free module
is restriction to the Kostant section
$\kappa\colon\mathfrak c=\pLie^*/\!/P\to\pLie^*$. The highest-weight
labels and this identification of functors specify the derived
normalization \cite[Thm.~6.7.5, properties (1)--(2) and p.~143]{bzsv}.
To see the effect on each simple Lie ideal $\pLie_i$, consider the
free arrow $m_i\colon T_{\pLie_i}\to\mathbf1[2]$ given by its inclusion in
$\momalg^2$. On both fibers the attracting constant term is restriction
to the same pinned maximal torus $T_P\subset P$. Its compactly supported
pushforward commutes with base change, and the simple Levi pinning
uses the Tate class of the relative rank-one projective line
\cite[Cor.~5.30, Thm.~6.18 and Props.~6.22, 6.25--6.26]{integral-satake}.
Thus the two weight functors on the adjoint label give the same
$T_P$-representation with its Lie bracket. The comparison fixes the
pinned simple root vectors $e_\alpha$ and their opposite root vectors
$e_{-\alpha}$. Their iterated brackets span the other nonzero root
spaces. The zero-weight space is $\operatorname{Lie}(T_P)\cap\pLie_i$.
For each simple root $\alpha$ of this factor the rank-one pinning identifies
$[e_\alpha,e_{-\alpha}]=d\alpha^\vee(1)$ on the two fibers, where
$1\in\operatorname{Lie}(\Gm)=E$. These simple coroot vectors form
a basis of the zero-weight space. On the unit label the comparison
fixes its unit vector. This identifies each entire weight space
before introducing the endpoint parameters.

In torus and rotation equivariant cohomology the layer of weight
$\lambda$ has endpoint parameters $v,v+u\lambda$, since rotation of
$t^\lambda$ contributes $\lambda(z)$ at the modified endpoint.
These layers identify the normalized comparison with Kostant--Whittaker
reduction on free kernels \cite[Lems.~1, 6, 9 and Thm.~6(a)]{bf-satake}.
In detail, over the fraction field in $v,u$ the modified endpoint
invariants distinguish two weights. An equality
$v+u\lambda'=\gamma(v+u\lambda)$ there forces the Weyl element $\gamma=1$
and then $\lambda'=\lambda$. Thus the identity on the weight gradeds
determines the comparison on the generic joint eigenspaces and,
by freeness of the layers over the first Cartan and $u$, before
localization. The unit and adjoint labels have neutral supports.
On these supports the simply connected derived cover times the
central torus gives the same reduced neutral root cells. The finite
central kernel on Betti jets has trivial higher cohomology with
these coefficients. This reduces the calculation to the semisimple
free-kernel comparison and the central factor, which contributes
its character classes. Specializing $u,v$ to zero computes ordinary
cohomology, where $m_i$ is evaluation at $\kappa(0)|_{\pLie_i}$.
The comparison of the moment algebras is $P$-equivariant, so it
sends $m_i$ to a scalar multiple of $m_i$. The ordinary cohomology
comparison preserves the value of this covector on a pinned simple
root vector where the Whittaker character is nonzero. Hence the
scalar is one on every simple factor.
The relative character lines of $G$ span and fix the central part of
$\momalg^2$. These arrows generate $\momalg$ and their actions on
the arc are carried by the module functors just constructed.

\smallskip\noindent\emph{Scalar Frobenius and the forgetful map.}
Work on the geometric closed fiber. For a simple kernel on $Q$ take a
proper Demazure map $\widetilde Q\to Q$ from a smooth iterated
parahoric flag variety, with split affine pavings of the fibers at
coweight points \cite[Thm.~2.5.2(2) and Lem.~6.2.3]{dchl}.
Rotation preserves its defining parahorics. Over each cell used in
\eqref{eq:comparison-incidence}, the resolved incidence is the
product of the cell, the fixed vector intersection, and the
Demazure fiber over its label. Refining the Bruhat filtration by
these fiber pavings, and the finite frame by its affine base cells,
gives a split affine paving of the resolved incidence at every frame.
The degree-zero-normalized intersection complex of the framed $Q$ is
an arithmetic direct summand of the pushforward from its smooth
resolution \cite[Thm.~2.1.2]{dchl}. Proper base change to the incidence
and Verdier duality make the dual of the pulled-back coefficient a
Weil summand of the pushforward of the resolved dualizing complex.
The split cell closures span Borel--Moore homology in each even degree
and the odd groups vanish \cite[proof of Lem.~6.2.1]{dchl}. Thus
geometric Frobenius acts on degree $j$ of dualizing cohomology by the
scalar $s^j$, including on the summand. Every shift $\langle c\rangle$
multiplies the operator in degree $j+c$ by $s^{-c}$. The flag
retraction consequently gives the same scalar on the actual Hom in
degree $j$, with a single parity for each simple label. This works
with either choice of rotation equivariance.

For a simple label $V$ the Borel spectral sequence for rotation
has terms $H^i(B\Gm)\otimes\operatorname{Ext}^j(p_V,\arcobj)$
because connectedness of $\Gm$ makes the coefficient systems
constant. The first degree is
even and the second has fixed parity, so the sequence degenerates.
The filtration is finite in each degree for this label. The edge map
forgets rotation, and lifts of a homogeneous basis at the edge give
an $R$-basis by comparison on this filtration. Summing over simple
isotypics proves freeness of $A_u$. At the level of complexes,
forgetting rotation is pullback by the complement of zero in the
rotation line. For a coefficient $C$ on its base and this projection
$a_0$, the Euler triangle is
\begin{equation}\label{eq:comparison-euler}
 C[-2](-1)\xrightarrow{\,u\,}C\longrightarrow
 Ra_{0,*}a_0^*C .
\end{equation}
It follows by localization at the zero section and homotopy
invariance on the line. Applied to Homs out of a lifted test, it
identifies derived reduction with forgetting rotation. Pullback
preserves composition. Testing at each $V$ therefore identifies the
algebra $\mathcal E_u\otimes_R^{\mathbf L}E$ with $\mathcal E_0$.

\smallskip\noindent\emph{Formality of the diagram.}
In the split analytic normalization the operator on each constant
representation is the identity, on $\momalg^j$ it is $s^j$, and on
$u$ it is $q$ \cite[Prop.~6.7.2 and Thm.~6.7.5]{bzsv}. Call a
complex with Weil operator \emph{diagonal} if the operator on its
degree-$j$ cohomology is $s^j$ times the identity. On a simple
$P$-isotypic multiplicity, complexes with this automorphism are
complexes of modules over $E[\phi,\phi^{-1}]$. A scalar piece in degree
$j$ is a sum of lines with two-term free resolution given by
$\phi-s^j$, where $\phi$ acts as geometric Frobenius. Its Ext to a scalar
piece in another degree vanishes since the powers of $s$ are
distinct. Lifting each such resolution to cycles and then to
primitives for its relations splits a diagonal complex as the direct
sum of its cohomologies in their degrees. In equal degrees the only
maps on $\pi_0$ are ordinary linear maps, and $\operatorname{Ext}^1$
has positive cochain degree. Thus the mapping space between diagonal
complexes is discrete. Mapping out of the direct sum gives the
same conclusion without a common bound on all labels.

Tensor over $E$ preserves diagonality by K\"unneth. For operations
over $\momalg$ or $R$, resolve each input by the simplicial free
module resolution. After free-module adjunction, every term tests a
tensor over $E$ of the inputs and copies of the base against the
output. The resulting mapping spaces are discrete. Their limit
imposes precisely the balancing equations on graded multilinear maps.
This includes nullary operations and maps of algebras. Apply it to
$\mathcal A$ in $\operatorname{Mod}_{\momalg}(\mathcal V)$, to
$\mathcal E_u$ over $R$, and to the map
$\mathcal E_u\to\mathcal E_0$ with $R$ acting on the target by
augmentation. The scalar calculation on the multiplicities makes
all their underlying complexes diagonal. Passing to cohomology thus
identifies the entire diagram with its zero-differential model and
preserves the pinned $\momalg$-structure. Freeness makes derived
reduction of this model the ordinary quotient. Transport through the
two geometric restrictions gives the assertion over $\mathbb C$.
We forget the auxiliary Weil operator on returning to Betti sheaves.
\end{proof}

\begin{lemma}\label{lem:comparison-lie-crossing}
Let $G$ be a connected complex reductive group with the pinned analytic
Satake equivalence, and let $u$ be the class of the rotation $t\mapsto zt$,
oriented so that an input Cartan parameter $v$ becomes $v+u\lambda$
at a modification of cocharacter $\lambda$. Write $\widetilde T_V$ for
the lift of a Satake kernel with its standard rotation linearization.
The free arrow $m_0\colon T_{\pLie}\to\mathbf1[2]$ given by
$\pLie\hookrightarrow\momalg^2$ has a rotating lift. For every such
lift $m$ and finite-dimensional $P$-module $V$, let $\tau$ be the
switch of $\pLie$ and $V$ and let $d\rho_V\colon\pLie\otimes V\to V$
be the infinitesimal action. Then
\[
 (m\star 1_V)-(1_V\star m)\,\widetilde T_\tau
   =u\,\widetilde T_{d\rho_V}
   \quad\text{in }\operatorname{Ext}^2
       (\widetilde T_{\pLie\otimes V},\widetilde T_V).
\]
\end{lemma}

This identity determines what happens when a linear moment arrow
passes a representation label in a rotating convolution.

\begin{proof}
We divide the difference on kernels and evaluate the resulting
intertwiner on the point period.

\smallskip\noindent\emph{Division on kernels.}
Between finite kernels the unrotated degree-$j$ maps are
$\operatorname{Hom}_P(V_1,V_2\otimes\momalg^j)$. They vanish in odd
and negative degrees. The rotation Borel spectral sequence therefore
gives surjectivity in degree two, with kernel $u$ times degree zero,
and identifies degree zero with the tensor intertwiners. This gives
a lift $m$. At $u=0$ the two orders in the formula are multiplication
by the same linear coefficient in $\momalg$. Their difference is
therefore $u\,\widetilde T_{D_V}$ for a unique
$D_V\colon\pLie\otimes V\to V$. Changing $m$ by $u$ times an intertwiner
$\pLie\to E$ gives the same change in both orders.

For a point $d$ with a rotating lift, let $\mathcal E_u(d)$ denote
its internal end for the lifted representation labels and $j(x)$
the coefficient of the action of $m$ on the lift, for $x\in\pLie$.
If $a\colon V\to H^\bullet\mathcal E_u(d)$ is a homogeneous coefficient,
last-arrow-first composition gives
\begin{equation}\label{eq:comparison-crossing-test}
 [j(x),a(v_0)]=u\,a(D_V(x,v_0))\qquad(v_0\in V).
\end{equation}
Indeed $j$ after $\widetilde T_{\pLie}\star a$ equals $a[2]$ after
the action of $m\star1_V$, by naturality in the target of $a$.
The other order is $a[2]$ after the action of
$(1_V\star m)\widetilde T_\tau$. The adjoint arrow is even.

\smallskip\noindent\emph{The point period detects the intertwiner.}
For $X=\mathrm{pt}$ the action on the arc $d$ of $BJ$ is equivariant
cohomology of the kernel, hence restriction to the pinned Kostant
section $\kappa$. The right adjoint to pullback along
$\mathfrak c\to[\pLie^*/P]$ sends the unit to the pushforward of
$\cO_{\mathfrak c}$. On the atlas its spectrum is the Whittaker
torsor in its Kostant trivialization $P\times\mathfrak c$, mapping
to $\pLie^*$ by $(g,\zeta)\mapsto\operatorname{Ad}_g^*\kappa(\zeta)$
\cite[\S7.6.3]{bzsv}.

Let $\mathcal R_G$ be the Satake kernel of the left regular
representation $E[P]$. By tensor duality and the matrix coefficients
of the adjoint label, the coefficient of $m_0$ at $x\in\pLie$ is
an arrow $\mathbf1\to\mathcal R_G[2]$. Acting on $d$ with arrows
out of the unit gives the structural algebra map
\[
 \momalg=\operatorname{Ext}^\bullet(\mathbf1,\mathcal R_G)
 \longrightarrow H^\bullet_J(\operatorname{Gr}_G,\mathcal R_G).
\]
In free Satake coordinates the source is
$(\momalg\otimes E[P])^P$, identified with $\momalg$ by evaluation
at the identity frame \cite[Lem.~5.13(a) and (5.14)]{bfn-ring}.
Write $g^{-1}$ for the argument in $E[P]$, so the residual $P$ acts
on the spatial frame $g$ by left translation. At the identity the
coefficient of $m_0$ evaluates a covector
$\xi\in\pLie^*$ on $x$. Diagonal invariance therefore gives the
function $(g,\xi)\mapsto\langle\xi,\operatorname{Ad}_{g^{-1}}x\rangle$.
Acting on $d$ restricts $\xi$ to $\kappa(\zeta)$ in this formula.
This restriction on the regular kernel is natural for the unit
\cite[\S\S5.3, 6.1 and (6.3.4)]{ginzburg-purity}.

The regular-sheaf realization composes the inverse free Satake
functor with the Chevalley involution $\vartheta$ of $P$. The
comparison respects multiplication and the action of $\momalg$
with this change of labels
\cite[Lem.~5.13(c) and Prop.~5.15(b)]{bfn-ring}.
Write $\vartheta_*\xi=(d\vartheta^{-1})^*\xi$. In the regular
labels the frame is $\vartheta(g)$, the covector is $\vartheta_*\xi$
and the Lie element is $d\vartheta(x)$. Thus
\[
 \big\langle\vartheta_*\xi,
   \operatorname{Ad}_{\vartheta(g)^{-1}}d\vartheta(x)\big\rangle
 =\langle\xi,\operatorname{Ad}_{g^{-1}}x\rangle .
\]
The action on $V$ becomes $\rho_V\circ\vartheta^{-1}$, so
$d(\rho_V\circ\vartheta^{-1})(d\vartheta(x))=d\rho_V(x)$.
Consequently $j(x)\bmod u$, the coefficient of $m_0\star d$,
maps in the regular-kernel algebra to the Hamiltonian
$(g,\zeta)\mapsto\langle\operatorname{Ad}_g^*\kappa(\zeta),x\rangle$
for the same $x$ acting on the coefficient.

For the identity inclusion $G\to G$ this identification of the
regular-kernel algebra with the Hamiltonian torsor carries the
loop-rotation bracket to its Poisson bracket
\cite[Rem.~1.3.3(ii), Thm.~2.1.2(ii), (2.1.4) and (3.1.5)]{ginzburg-purity}.
Composition on the pointed end applies the two kernels on the
two-step Grassmannian and then multiplies their regular coefficients.
The projections and the multiplication are rotation-equivariant,
so the products agree before reduction modulo $u^2$
\cite[(8.15), (8.17) and \S8.5]{bzsv}. With the stated order and
orientation the divided commutator with $j(x)$ acts on functions on
the torsor by the infinitesimal action of $x$.

By Lemma~\ref{lem:comparison-simultaneous-formality} for the point,
every homogeneous coefficient of the torsor lifts and can be tested
in \eqref{eq:comparison-crossing-test} by division and reduction.
It follows that
$a_0(D_V(x,v_0))=a_0(d\rho_V(x)v_0)$ for all equivariant homogeneous
coefficients $a_0$ at $u=0$. They separate vectors of $V$. Indeed
restriction to a closed fiber of the torsor surjects onto $E[P]$.
The matrix coefficients $v_0\mapsto(g\mapsto l(g^{-1}v_0))$,
$l\in V^*$, separate at $g=1$. They lift through that surjection
by linear reductivity of $P$, and each lift from the finite $V$ is
a finite sum of homogeneous components, with the allowed parity
copies. This gives $D_V=d\rho_V$ on all of $\pLie$.
\end{proof}

We take absolute Hochschild cochains over the coefficient field $E$.
For a deformation over $S$ with identified zero fiber, the coefficient
of $u$ in the deformed structure maps represents its first-order
class. The total Hochschild degree of this class is $2-|u|=0$.

\begin{theorem}\label{thm:complex}
Let $T^*X$ be the ordinary distinguished cotangent member of a split
neutral hyperspherical pair over $\mathbb C$. Suppose that $G$ and $X$
satisfy Theorem~\ref{thm:marking}, with the given eigenvolume, and
that the specified spectral partner is the forward $M_X$ on $P$.
There is an equivalence
\[
 \cC_b(X)\simeq\Perf_P(\mathbb C[M_X]^{\sh})
\]
and its colimit-preserving extension is an equivalence of the
Ind-completions. It sends $\arcobj$ to the free module and intertwines
the entire normalized derived spherical Hecke action through $\mu^*$.
Under the same equivalence the absolute first-order loop-rotation
class corresponds to the Hochschild class induced by
$\tfrac12\omega_{M_X}^{-1}$ in the right-module convention.
\end{theorem}

The construction realizes any marking supplied by
Theorem~\ref{thm:marking}. On the auxiliary good fiber we use the
category generated by the automorphic translates. Full generation is
used on the Betti side, and the partner and its marking are taken
over the characteristic-zero coefficient field.

\begin{proof}
We reconstruct the functor from the internal end, compute its lifted
generator category over $S$, and identify the multiplication cocycle
there by the spatial moment and the neutral grading.

\smallskip\noindent\emph{The pointed Hecke-linear functor.}
Write $A=E[M_X]^{\sh}$ and choose a marking
$\varphi\colon A_X\xrightarrow{\sim} A$ by Theorem~\ref{thm:marking}.
Lemma~\ref{lem:comparison-simultaneous-formality} gives the composite
\[
 \mathcal A\xrightarrow{\sim} A_X\xrightarrow{\varphi} A
 \quad\text{in }
 \operatorname{Alg}\bigl(\operatorname{Mod}_{\momalg}(\mathcal V)\bigr).
\]
The structural map on $A$ is $\mu^*$. Let $L(h)=h\star_\eta\arcobj$
on the large spherical category, and let $L^R$ be its right adjoint.
For $h=\momalg\otimes V$ we have
\[
 \operatorname{RHom}_{\momalg,P}(h,L^R y)
     =\operatorname{RHom}_{\cC(X)}(p_V,y).
\]
The $h$ are compact dualizable generators by exactness of finite
representation multiplicities. The $p_V$ are compact, so $L^R$
preserves colimits by this test and exactness. It detects zero by
Theorem~\ref{thm:generation}. For dualizable $h$, moving $h^\vee$
across the adjunction identifies the projection map
\[
 h\otimes_{\momalg}^{\mathbf L}L^R y
    \longrightarrow L^R(h\star_\eta y)
\]
as an equivalence. Both sides preserve colimits in $h$, so it is an
equivalence for every $h$. It is adjoint to action on the evaluation
counit and hence respects iterated actions and their maps.

In particular $L^R L$ is tensoring with $L^R\arcobj=\mathcal A$.
Its multiplication is successive evaluation. Thus $L^R y$ is a
right $\mathcal A$-module by precomposition. The inverse comparison
takes the two-sided bar construction with $\arcobj$. On a free
module $h\otimes_{\momalg}^{\mathbf L}\mathcal A$ the unit contracts
the bar construction to $L(h)$. The free module resolution and
continuity give the adjunction isomorphism on every module, and
conservativity of $L^R$ gives it on every $y$. Extension along
$\varphi$ and the displayed algebra equivalence therefore give a
functor $\Phi$ to equivariant right $A$-modules. It takes $\arcobj$
to $A$ and $p_V$ to $V\otimes A$. For every spherical complex $h$
its action is tensor over $A$ with $A\otimes_{\momalg}^{\mathbf L}h$,
functorially on all derived arrows. The free $V\otimes A$ are
compact generators since their mapping complexes read off the
multiplicities of the underlying rational module. Their thick
idempotent-complete envelope is $\Perf_P(A)$. Taking compacts
therefore gives the stated bounded equivalence, whose continuous
extension is $\Phi$.

\smallskip\noindent\emph{The full first-order deformation.}
Form the large rotation-equivariant category by the same finite-stage
and Ind constructions with $J\rtimes\Gm$ in place of $J$. Under
derived scalar extension its compact presentation has the
scalar-extended Hom complexes, as one sees by extending the
representable bar resolution. By \eqref{eq:comparison-euler} the
zero fiber embeds fully faithfully into the unrotated category on
these compacts. The forgetful images contain all $p_V$, so
Theorem~\ref{thm:generation} identifies that fiber with $\cC(X)$
after Ind. The compact lifts $\widetilde p_V$ generate after
extension to $S$ as well. Indeed, if all maps from their shifts to
$y$ vanish, the same holds on reduction to $E$. Mapping from a
compact lift commutes with tensoring by any scalar module, by
continuity and the identity for the scalar unit. Thus $E\otimes_S^{\mathbf L}y=0$.
Tensoring the filtration $uS\subset S$, with factors $E[-2],E$,
with $y$ gives $y=0$.

On these lifts the full complexes of arrows have the simultaneous model
\[
 \operatorname{Hom}_P\bigl(V_1,V_2\otimes (A_u/u^2A_u)\bigr).
\]
Indeed duality moves $V_2^\vee$ to the input of the internal end
$\mathcal E_u$. Inserting evaluation for the common middle label
gives matrix composition with its internal product. The tensor
intertwiners lift, and Lemma~\ref{lem:comparison-simultaneous-formality}
identifies this product and the reduction map at the level of
algebras. After reduction, evaluation against the arc gives exactly
the underlying representation multiplicities of $L^R y$ above.
Thus identifying $A_u/(u)$ with $A$ by $\varphi$ gives the
restriction of $\Phi$ on the full category of free objects.

\smallskip\noindent\emph{The divided bracket on the marked algebra.}
Choose a graded $P$-equivariant linear section of
$A_u/u^2A_u\to A$ preserving the unit. It exists by linear
reductivity. Freeness identifies the source with $S\otimes_E A$ as
a graded module, with product
\[
 a*b=ab+u\,c(a,b).
\]
Associativity makes $c$ a normalized Hochschild cocycle of internal
degree $-2$. Its antisymmetrization $\sigma(a,b)=c(a,b)-c(b,a)$
is the commutator of lifts divided by $u$ and reduced modulo $u$.
The paired cohomological and extra parity signs cancel on functions.
The commutator identity gives the Leibniz rule in each variable, so
$\sigma$ is a $P$-invariant bivector of weight $-2$. By
Lemma~\ref{lem:comparison-lie-crossing} and
\eqref{eq:comparison-crossing-test}, the coefficient $j(x)$ of $m$
on $\widetilde{\arcobj}$ satisfies $[j(x),a_u]=u\,d\rho(x)a_u$ for
every coefficient $a_u$. Its reduction under $\varphi$ is $\mu_x$
because $\Phi$ is over the pinned $\momalg$. Consequently
$\sigma(\mu_x,a)=d\rho(x)a$ for every $x\in\pLie$ and $a\in A$.

The neutral hyperspherical space $M_X$ is smooth affine and
$\omega_{M_X}$ has weight two. Put $\pi=\omega_{M_X}^{-1}$.
The difference $\sigma-\pi$ annihilates
each $d\mu_x$. Lowering both indices with $\omega_{M_X}$ gives a
$P$-invariant regular two-form $\beta$ of weight two that annihilates
all tangent vectors to $P$-orbits in either slot. We show that
$\beta$ vanishes. In Notation~\ref{not:slice} split
$\pLie^*\to\mathfrak d^*$ equivariantly for $D$ and the Arthur
$\SL_2$. This writes the fiber over $1D$ as
$S_X\oplus V_{\geq2}$, with weight one on $S_X$ and weights $j+2$,
$j\geq0$, on the complement. The Arthur translation of the frame
drops out on a $P$-invariant form. In the fiber restriction of
$\beta$ the two differentials have weight at least one each, and
the polynomial coefficient has nonnegative weight. Thus this
restriction is a constant alternating form on $S_X$.

The span of $\mathfrak d S_X$ is $S_X$. Indeed the inducing
symplectic space in Whittaker induction is coisotropic under $D$
and is a symplectic product with $S_X$ as one factor
\cite[(3.11), Thm.~3.6.1 and Rem.~3.6.2]{bzsv}. Hence rational
$D$-invariants on $S_X$ Poisson commute by pullback. The
$D^\circ$-fixed space in $S_X$ is a symplectic direct summand,
orthogonal to the nontrivial isotypics. If it were nonzero, its
invariants under the finite component group would have differentials
generically spanning its cotangent space, by separability of the
finite field extension. Two of them would have nonzero bracket.
Projection onto the summand would contradict Poisson commutativity
on $S_X$. Complete reducibility now gives the spanning assertion.
At every $(w,0)$ in the fiber the horizontal form annihilates
$\mathfrak d w$. Since its restriction is constant, it vanishes on
the fiber. Orbit and fiber tangent vectors together span along the
fiber, and its $P$-translates cover $M_X$. This proves $\beta=0$,
and thus $\sigma=\pi$.

\smallskip\noindent\emph{The absolute cocycle on right modules.}
In the smooth affine Hochschild--Kostant--Rosenberg identification,
antisymmetrization sends a binary cocycle to its bivector
\cite[(2.9)--(2.10)]{dolgushev2007}. Here the alternating cochain
$\pi/2$ has antisymmetrization $\pi$. We check the equality of
classes with the grading and $P$-action retained.
The symmetric cocycle $c-\pi/2$ gives a commutative square-zero
deformation of the ordinary algebra of functions, after undoing
the compensated grading. Smoothness gives an algebra section of
the quotient to $E[M_X]$. The coefficient of $u$ in the section
expresses $c-\pi/2$ as a Hochschild coboundary. Project its
primitive to internal degree $-2$ and average over $P$. For the
averaging one restricts to each finite-dimensional subrepresentation
of the input, places its image in a finite-dimensional
subrepresentation of the output, and applies the Reynolds projection.
Naturality makes these projections compatible. This proves
$[c]=[\pi/2]$ in equivariant algebra cochains.

For free \emph{right} modules let the entries of a first arrow be
$a_{ni}$ and those of the next arrow be $b_{kn}$. The $(k,i)$ entry
of their lifted composite is $\sum_n b_{kn}*a_{ni}$, with the tensor
interchange signs for homogeneous representation factors. Hence its
first-order coefficient is $\sum_n c(b_{kn},a_{ni})$. Applying an
algebra cochain to matrix entries in this order commutes with the
Hochschild differential, since each face composes adjacent arrows.
In the simultaneous model the differential is zero and composition
is strictly associative. Its entire first-order cocycle on generators
is therefore the matrix cochain just computed, represented by
$\sum_n\pi(b_{kn},a_{ni})/2$ in last-arrow-first order.
The diagonal bimodule on these generators extends by the two-sided
representable bar resolution to the identity on their perfect
envelope and to the continuous identity on its Ind-completion.
Its endomorphisms compute the same absolute Hochschild cochains in
all three presentations \cite[\S\S4.2 and 4.6(b)]{keller2018}.
Since the lifts generate the actual $S$-linear deformation, this is the
loop-rotation class on the entire category. Its binary arity and
internal degree $-2$ give the asserted class in total $HH^0$ under
the pointed functor $\Phi$.
\end{proof}

\section{A prescribed odd geometric fiber}\label{sec:13-primes}

We retain the arc, the right action and the grading of
Section~\ref{sec:02-notation}. There are two choices of field in the
prime comparison. The disc has residue field $k=\overline{\mathbb F}_p$.
The Hamiltonian space on the spectral side is defined over
$E=\overline{\mathbb Q}_\ell$, with $\ell\ne p$.

Write $\mathcal D_{\mathbb C}$ for the ordinary doubled datum. It consists of the
groups, the inclusion of the stabilizer, its representation on the symplectic
normal space, and the trivial source $\mathfrak{sl}_2$-pair. Put
$R_0=\mathbb Z[1/N_G]$. In \cite[(3.41)]{bzsv}, $N_G$ is the squarefree
product of $2$, the prime divisors of $n+1$ for each component of type
$A_n$, the prime $3$ in the presence of an exceptional component, and
the prime $5$ in the presence of $E_8$.
A distinguished split form has two properties. There is a diagram of
hyperspherical data
\[
                    \mathcal D_k\ \longleftarrow\ \mathcal D_{R_0}\ \longrightarrow\
                    \mathcal D_{\mathbb C}
\]
given by base change, with split groups on the specified split fiber.
Moreover, up to isomorphism, $\mathcal D_k$ is the unique datum over $k$ that
occurs in such a diagram for $\mathcal D_{\mathbb C}$. Uniqueness concerns the
doubled datum. An actual ordinary polarization over $k$ gives an
$H$-equivariant decomposition of its symplectic normal space into
complementary Lagrangians $W,W^*$, with the given pairing. Its base
is $G\times^H W$. The two polarizations, complex and geometric, each
come with a nowhere vanishing top form transforming by its specified
inverse-right character. On the other side an identification
$E\simeq\mathbb C$ transports the complex partner, its action, moment,
form and grading to $N$ on the pinned group $P$. These are the
conventions of \cite[Defs.~3.9.3, 3.9.5, 3.9.9 and \S5.3.6]{bzsv}.
We identify the based weight functors and choose a geometric
$E(1/2)$ with $E(1/2)^{\otimes2}\simeq E(1)$ compatibly in both
sheaf theories. Thus the shift $\langle n\rangle$ in
Notation~\ref{not:hecke} carries $[n]$, parity $n\bmod 2$, and
$E(1/2)^{\otimes n}$.

\subsection{The half and the open orbit}

\begin{lemma}\label{lem:primes-half}
Let $R$ be a complete discrete valuation ring of mixed characteristic
with algebraically closed residue field $k$ of odd characteristic.
Let $H_R$ be split connected reductive, and let $S_R$ be a finite free
symplectic $H_R$-module. Suppose its geometric generic fiber is
$V\oplus V^*$ for a spherical $H_{\overline{\operatorname{Frac}(R)}}$-module
$V$. Given an $H_k$-equivariant polarized isometry
$W\oplus W^*\simeq S_k$, there is a
sum $V'_R$ of Weyl lattices and an isometry
$V'_R\oplus(V'_R)^*\simeq S_R$ inducing the given isometry after
identifying $(V'_R)_k$ with $W$. Its generic half is obtained from $V$
by dualizing individual irreducible summands.
\end{lemma}

\begin{proof}
We first check simplicity of the lattices in this double, then lift the
isometry on their multiplicity spaces.

\emph{Simple reductions.}
By the pure-module list of Theorem~\ref{thm:primitive-list}
\cite[Table~1]{kvs}, a simple constituent, up to a central character
and duality, is minuscule on each active factor, a short-root module
of type $B_n,C_2,G_2$, or the symmetric square of the defining module
in type $A$. This includes character lines. In the tensor entries
the minuscule weights belong to distinct simple factors. Take the
Weyl lattice for each highest weight in $X^*(T_H)$, including its
central character. Its torus weight ranks are its Weyl character in
both fibers \cite[\S\S2.2--2.4, 3.4]{andersen-kulkarni}.
In the minuscule case the Weyl group permutes all the weight lines
transitively. In the three short-root cases there are the short roots
and one zero weight, all simple weight spaces before central twisting.
For a short root $\gamma$ and a vector $v$ of weight $\gamma$ one has
$e_\gamma e_{-\gamma}v=2v$. Thus the root operators connect its
line and the zero-weight line in both directions. In the symmetric
square the same calculation with $\gamma=\epsilon_i-\epsilon_j$
connects the lines of weights $2\epsilon_i$ and
$\epsilon_i+\epsilon_j$. In each case a nonzero submodule contains
all weight lines since $2$ is a unit. Thus all these reductions are
absolutely simple, and distinct highest characters remain distinct.

\emph{The integral isometry.}
Let $L_\lambda$ be the Weyl lattices for the distinct highest weights
in the double. The $R$-algebra generated by the simultaneous $H_R(R)$
matrices in $\prod_\lambda\operatorname{End}_R(L_\lambda)$ is the
whole product. Indeed, smooth lifting supplies all $H_k(k)$ matrices
after reduction. Their algebra acts faithfully on the sum of pairwise
nonisomorphic simples. Its radical is zero, and its matrix factors
are exactly the full endomorphism rings of those simples. Nakayama's
lemma gives the asserted equality over $R$. In a split generic
isotypic decomposition, $S_R$ is stable under these matrix units.
The diagonal units split it and the off-diagonal units identify the
coordinate lattices. Consequently
$S_R=\bigoplus_\lambda L_\lambda\otimes_R U_\lambda$ with $U_\lambda$
free, and all residue intertwiners between such sums lift. The same
argument on a simple dual identifies $L_\lambda^*$ with the Weyl
lattice of its dual highest weight.

The given $W$ is now a direct summand of a semisimple module. Comparing
multiplicities in its double fixes the multiplicity of each self-dual
simple and the total on each dual pair. Exchanging the requisite
copies in $V$ gives $V'_R$. Lift the specified isometry on the doubles
to a module map $F$. Its determinant is a unit. If $b$ is the
hyperbolic form on the source, write $F^*b_{S_R}=b(C\,\cdot,\cdot)$.
The equivariant operator $C$ is $b$-self-adjoint and congruent to $1$
in the residue field. The binomial series for $C^{-1/2}$ converges
over $R$, since its coefficients are
$(-1)^n\binom{2n}{n}/4^n$. Then $FC^{-1/2}$ is the required lift.
\end{proof}

An embedding of a homogeneous spherical space is toroidal if the
closure of each color contains no group orbit. Separability of an orbit
means that its orbit map is separable, or equivalently that its scheme
stabilizer is smooth.

\begin{proposition}\label{prop:primes-orbit}
Let $\mathcal X$ be smooth affine over an excellent mixed-characteristic
discrete valuation ring, with nonempty geometrically integral fibers and
an action of a split connected reductive group $\mathcal G$. Write $k$
for the geometric residue field and $G=\mathcal G_k$. Fix a split Borel
and maximal torus. Suppose the geometric generic fiber is spherical
with connected open Borel stabilizer and $k$ has odd characteristic
$p\nmid N_G$. Then the geometric special
fiber is spherical with smooth connected open Borel scheme stabilizer
and has the same integral lattice of rational Borel eigencharacters.
Its open $G$-orbit admits a smooth proper toroidal embedding
with separable closed orbits.
\end{proposition}

\begin{proof}
We construct a product chart using color sections, determine the
integral stabilizer on its special fiber, and use the color sections
of that fiber to construct a toroidal embedding.

\emph{The chart from color sections.}
Work first on a smooth quasi-affine homogeneous orbit $Y$ over an
algebraically closed field with separable open Borel orbit $D_0$.
Write $B=TU$. The colors cover $Y\setminus D_0$. Indeed the top
wedges of infinitesimal Borel fields give a nonzero $B$-submodule of
$\Gamma(Y,\det T_Y)$. An eigenvector in it is nonvanishing on $D_0$
and vanishes wherever the orbit dimension drops. Let $m$ be the
product of the absolute Cartan determinants of the simple factors.
It kills $\operatorname{Pic}(G)$ by the presentation from $G/B$,
since the root characters have Cartan degree matrix on the simple
flag curves. Thus each color divisor $C_j$ has a $G$-linearized
line bundle $\cO(mC_j)$, also for its closure in a smooth ambient
$G$-variety \cite[Prop.~2.5, Lem.~2.13 and Thm.~2.14]{brion-linearization}.
Its canonical section $s_j$ is a $B$-eigenvector. Evaluating its
translates at a point off the divisor gives a nowhere-zero polynomial
on each positive root group, hence a constant. For the torus, evaluate
at a point where all its nonzero weight components survive. The
resulting invertible Laurent polynomial is a monomial. Denote the
weight by $\lambda_j$.

For a minimal parabolic $Q_\alpha$ and $y\in D_0$, the orbit map
$g\mapsto g^{-1}y$ on $Q_\alpha$ is smooth because the Borel
differential already surjects. The inverse image of the reduced color
descends by the right $B$-torsor to a reduced finite set in
$Q_\alpha/B=\mathbb P^1$. The stabilizer $(Q_\alpha)_y$ has an open
orbit on this line, since $B(Q_\alpha)_y$ is open in $Q_\alpha$.
Its image has positive-dimensional identity component in
$\mathrm{PGL}_2$. Such a component fixes at most two points, so the
set has size $d_{j\alpha}\in\{0,1,2\}$. Evaluating $g s_j$ at $y$
on the root $\SL_2$ gives a homogeneous polynomial in the first
column, of degree $\langle\lambda_j,\alpha^\vee\rangle$. Its divisor
on the line is $m$ times the preceding set. In particular
\[
                \langle\lambda_j,\alpha^\vee\rangle=m d_{j\alpha}.
\]
The nonzero degrees are units in both fields under consideration.

Let $I$ consist of the simples of degree zero for all $j$, put
$Q=Q_I=L U_Q$, and let $Q^-$ be its opposite. In the finite cyclic
module $M_j=\langle Gs_j\rangle$, the line of $s_j$ is $Q$-stable
by the degree-zero rank-one calculation. There is a unique
$U^-$-invariant functional $w_j$ with $w_j(s_j)=1$. Unipotent
triangularization gives existence of a fixed vector and any fixed
functional killing $s_j$ kills the span of the big cell $U^-Bs_j$.
The tuple $b=([w_j])_j$ is the unique $B^-$-fixed point in
$\prod_j\mathbb P(M_j^*)$, and $Q^-$ fixes it. For every simple
$\alpha\notin I$ the root bracket on some $w_j$ is a nonzero
multiple of $w_j$ of scalar $\pm m d_{j\alpha}$. Thus $e_\alpha$
moves its line. An additional positive root direction outside $I$
in the Lie stabilizer would give such a simple direction. Indeed
write its root as $\beta=\delta+(\beta-\delta)$ with $\delta$ simple
and $\beta-\delta$ positive. Bracket with the negative root vector
for whichever summand leaves a root outside the Levi. The
root-string constants are units, since their absolute values are
$1,2,3$ and $3$ occurs only in type $G_2$. Descending on height gives
the contradiction. The reduced stabilizer, containing $B^-$, is a
parabolic. Its tangent dimension now gives $G_b=Q^-$ as schemes.

In the chart $\mathcal U=\prod_j\{[v]:v(s_j)\ne0\}$ normalize
$v(s_j)=1$. A cocharacter central in $L$ and positive on $U_Q$ gives
strictly positive weights on the affine directions based at $b$.
Indeed $U_Q^-s_j$ spans $M_j$ and its constant term spans the top
weight. Choose a $T$-stable linear complement $C$ to the orbit
tangent of $U_Q$ at $b$. The action map
\[
                  U_Q\times(b+C)\longrightarrow\mathcal U
\]
is an isomorphism. In ordered root coordinates it is equivariant
for these positive weights, with invertible differential at the
origin. Each weight block has invertible linear part and lower-weight
polynomial terms, so it has a polynomial inverse by induction. Removing
this unique $U_Q$ coordinate in the evaluation map gives a product
$U_Q\times Z$ on the common nonzero locus of the sections. Its
projection is the quotient by $U_Q$ and carries the induced $L$-action.
The calculation of this product used only the weights and the cyclic
sections. It also applies to their restrictions on another fiber when
the sections remain nonzero.

\emph{The special Borel stabilizer.}
On the generic $Y$ the product locus is $D_0$.
Its slice is quasi-affine and $B\cap L$ is transitive on it. Every
nonzero regular $(B\cap L)$-eigenfunction is invertible there.
Evaluation along each root group of $L$ is again a polynomial without
zeros. All these eigenfunctions are therefore fixed by $[L,L]$.
If a finite $L$-span of regular functions had a nontrivial derived
weight, a highest weight of positive pairing with a strictly dominant
derived cocharacter would provide a contrary eigenfunction.
Quasi-affineness now gives triviality of $[L,L]$ on the slice. It is
one torus orbit. Let $\bar K$ denote the geometric generic field. The character
lattice $\Lambda$ of this torus orbit is the rational Borel
eigenlattice, and
\[
         \operatorname{rk}\Lambda=\dim\mathcal X_{\bar K}-\dim U_Q.
\]
The characters in $\Lambda$ are exactly those trivial on the open
Borel stabilizer, so $\Lambda\subset X^*(T)$ is saturated by generic
connectedness.

After finite extension at the chosen valuation the generic colors,
linearizations and a basis of rational eigenfunctions are defined.
Take the closures of the colors in the total regular scheme. They
are Cartier and have no vertical component. Their canonical sections
for the $m$th powers consequently reduce to nonzero sections. The
generic linearizations extend. On $\mathcal G\times\mathcal X$ the
divisor of the rational linearization is a multiple of the single
reduced special fiber. Scaling by a uniformizer power makes it an
isomorphism everywhere, and restriction to the identity forces this
power to be zero. The cocycle and the weights extend by density.
For each basis eigenfunction scale to vertical order zero. Reduction
then gives a nonzero rational eigenfunction of the same character,
since the action and projection on $\mathcal G\times\mathcal X$
are dominant on the special fiber.

The special product chart has slice of dimension
$r=\operatorname{rk}\Lambda$ by smoothness. The reduced functions
descend to this slice. Where all are invertible, the $T$-scheme
stabilizer lies in the intersection $T_0$ of their character kernels.
This is a torus of dimension $\dim T-r$ by saturation. The orbit
dimension bound gives equality of dimensions and hence equality of
subgroup schemes inside the reduced irreducible $T_0$. The open
$T/T_0$-orbit is coordinatized by the basis eigenfunctions, up to
constants. Thus the unipotent radical of $B\cap L$ acts trivially on
the slice, since it fixes its function field. Its open stabilizer is
$R_u(B\cap L)\rtimes T_0$. In $U_Q\times Z$ a stabilizer element on
the slice lifts uniquely by correcting its $U_Q$ coordinate, also on
test rings. This proves smoothness and connectedness and identifies
the special eigenlattice with $\Lambda$.

\emph{A smooth toroidal embedding on the residue field.}
Let $Y$ now be the actual open geometric $G$-orbit. Its open Borel
orbit is separable by what we have proved. Apply the color-section
construction to its own reduced colors. The parabolic $Q_I$ obtained
this way preserves its open Borel orbit, since a simple has degree
zero precisely when $Q_\alpha y$ meets no color.
Start with a proper normal toroidal embedding and normalize the
closure of the graph of the evaluations $Y\to\prod_j\mathbb P(M_j^*)$
over it. This remains toroidal, since color closures and orbits map
into color closures and orbits downstairs. Subdivide its fan regularly
in $\operatorname{Hom}(\Lambda,\mathbb Z)$, preserving its full support
in the invariant valuation cone. The fan correspondence gives a proper
normal embedding with a morphism to the graph
\cite[Thms.~4.3, 5.1, 5.2]{knop-embeddings}.
At a $B^-$-fixed point of each closed orbit the reduced stabilizer
is $Q^-$ \cite[proof of Prop.~6.1]{knop-localization}. Its image is
$b$, whose scheme stabilizer is $Q^-$. The two inclusions give
equality schematically, proving separability.

Over $\mathcal U$ the embedding has product chart $U_Q\times Z$
as above, with $Z$ normal and with dense torus orbit of character
lattice $\Lambda$. The quotient torus acts on all of $Z$ by density.
At a point of $Z$, each toric ray divisor through it times $U_Q$
extends to a boundary prime of the embedding, stable under the connected
group $G$. Conversely every boundary prime through that group orbit
cuts the chart in such a product. Its order on any Borel eigenfunction
is the toric order of the corresponding character. Thus the toric
cones are the very cones of the regular subdivision in the same
integral lattice. Their charts are smooth. Each closed orbit meets
this product chart at its $B^-$-fixed point. Its $G$-translates cover,
since a nonempty closed invariant complement would contain a closed
orbit. This proves smoothness of the proper embedding.
\end{proof}

\subsection{Finite Schubert tests on the trait}

\begin{lemma}\label{lem:primes-tests}
Let $R$ be the strict henselization of $\mathbb Z_{(p)}$, with odd $p$,
and choose a geometric generic point in $\mathbb C$. Let
$H_R\hookrightarrow G_R$ be a closed inclusion of split connected
reductive groups with compatible split tori and Borels. Suppose that
$G_R/H_R$ is smooth affine. Give the bundle associated to a finite
free $H_R$-module $L_R$ its ordinary polarization and a relative
inverse-right eigenvolume. Use geometric coefficients
$E=\overline{\mathbb Q}_\ell$, $\ell\ne p$, with compatible based
Satake and half-Tate choices. Then restriction from the trait
identifies the pointed Hecke-generated categories on the Betti and
geometric special fibers, linearly for the full derived Hecke action.
It identifies their cohomological vacuum algebras over the identity
of $\momalg$. It also identifies the categories generated by the
canonical rotating lifts, over $E[u]$ and after derived reduction
modulo $u^2$, where $u$ is the common degree-two rotation class.
\end{lemma}

\begin{proof}
We compare the module tests by lattice intersections and the acting
kernels by their unit stalks. Conditions at the vertices of convolution
then identify the products, and the based weight functors fix their
normalization.

\emph{Linear lattice intersections.}
The integral spherical kernels and their tensor intertwiners are defined
over $\mathbb Z[1/\ell]$. They restrict to the perverse Satake kernels
on both fibers, and their stalks at coweight sections are complexes
built from Tate lines \cite[Lems.~2.18, 3.15, Cors.~2.20, 6.6 and Thm.~6.8]{motivic-satake}.
Use the half-Tate normalization on each intersection complex. In the
ordinary finite-window presentation the arc is the constant complex
on the integral lattice extended by zero. The conversion to the
dualizing arc uses the relative ranks of smooth window projections.
Consider a finite Schubert bound for $H$ and put $L=L_R[[t]]$.
Choose $a,v\geq0$ with $t^vL\subset gL\subset t^{-a}L$ on the
bound, using the universal modification and quasi-compactness.
In the upper window modulo $t^vL$ the return correspondence for
the arc is
\[
        \{(gL^+H,x):x\in(gL\cap L)/t^vL\}.
\]
Here $gL^+H$ is the modification in an output frame. Inversion gives
its position in an input frame.
Proper projection of the transported lattice followed by restriction
to the arc window gives this intersection by proper base change.
Adjunction then computes the Hom from the translated arc to the arc
as the relative dual of the compactly supported pushforward of the
position kernel on the intersection, with shift $[-2e](-e)$ for an
arc window of rank $e$. Indeed the constant target on that window is
the extraordinary pullback of the constant base shifted by
$[-2e](-e)$. The analytic component shift is constant on each
component.

On an Iwahori cell use an integral root-coordinate representative
$j(c)t^\nu$, with $j(c)\in L^+H$
\cite[\S11, Cors.~11.7, 11.15]{haines-pavings}. Removing $j(c)$
identifies the intersection with a vector space over the cell. On
weight $\chi$ its powers of $t$ run from
$\max(0,\langle\chi,\nu\rangle)$ to $v-1$, with multiplicity the
rank of $(L_R)_\chi$. The kernel pulls back from its Tate stalk
there. For torus equivariance take products of projective spaces
approximating the classifying space, filter their bases by affine
cells and trivialize the frames on each cell. The preimage of a
Borel in a finite jet group adds unipotent directions with
contractible fibers. Restriction to this preimage splits on the full
jet-equivariant Homs by cupping with a top power of a relative
ample flag class and taking its trace, divided by its nonzero degree.
The same constructions include a further projective-space frame for
the one torus rotating $t$ at all the vertices. Localization triangles
on these finite filtrations give pushforwards built from Tate lines
on the strict trait. Their duals commute with both restrictions.
Cohomology of a geometric Tate line on the strict trait equals that
of either geometric stalk, with the chosen orientation. Increasing
the frame dimensions computes any fixed cohomological range since
the omitted loci have increasing codimension. This compares the
actual generator Hom complexes. Rigidity gives Homs between any
two translates by moving one of the labels to the other side.

\emph{The unit stalk for the acting category.}
Let $G'$ be either $H_R$ or $G_R$. The neutral section
$i_e:\operatorname{Spec}R\hookrightarrow\operatorname{Gr}_{G'}$ is
fixed by $L^+G'$ and by rotation. The convolution unit is $i_{e,*}E$.
For $\mathcal J=L^+G'$ or $L^+G'\rtimes\Gm$, closed adjunction gives
\[
 \operatorname{RHom}_{\mathcal J}(\mathcal T,\mathbf1)
    \simeq \operatorname{RHom}_{\mathcal J}(i_e^*\mathcal T,E).
\]
For a relative Satake kernel $\mathcal T$, the stalk at coweight zero
is built from Tate lines on the trait. On each affine cell of a finite
torus frame the coefficient computing Hom is the pullback of the
dual of this stalk.
Filtering the frame by these cells compares its cohomology and both
geometric restrictions. The same flag pullback and normalized trace
as above exhibit the finite jet group calculation as a retract, and
the extra projective-space frame computes rotation equivariance.
Increasing the precision and the frame dimensions gives the comparison
in every degree. For labels $U_1,U_2$ rigidity takes
$\operatorname{RHom}(T_{U_1},T_{U_2})$ to
$\operatorname{RHom}(T_{U_2^\vee}\star T_{U_1},\mathbf1)$.
Thus both restrictions are fully faithful on the kernels and on their
thick envelopes. The relative kernels give all the fiber labels. A
coweight stabilizer in $L^+G'$ is a connected parabolic extended by
congruence groups. Rotation fixes the coweight point, so the rotating
stabilizer is its extension by $\Gm$ and is connected as well.
The equivariant simple perverse
sheaves are the constant-line Schubert ICs, which generate the bounded
spherical category by perverse truncation and finite length.
Proper base change on convolution flags preserves their products,
evaluations and units. In degree zero the tensor intertwiners, including
the switch, have unique rotating lifts since perverse labels have
no negative Ext. The restrictions preserve these lifts and the first
Chern class of the rotation line. Artin comparison on the geometric
generic fiber gives the Betti realization.

\emph{Integrality at vertices.}
For a bounded $G$-test $K$ in input frames let $rK$ denote ordinary
restriction of its Grassmannian coefficient to the Grassmannian of
$H$, with the restricted input equivariance. Indeed the base of a
loop in $G/H$ is integral exactly when its negative affine
coordinates vanish. Finitely many occur on a bounded flag. An integral
base lifts locally to a disc frame under the smooth $H$-torsor
$G\to G/H$, by lifting successively through the jets. The frame is
unique up to $L^+H$. Thus on a geometric fiber with field $F$ the
part of the loop quotient with integral base is $[L_F((t))/L^+H_F]$,
where $L_F=L_R\otimes_R F$.
Write $\star_{\rm bare}$ for convolution before the eigenvolume shift.
Closed arc adjunction on the integrality locus and proper base change
on the flag give
\[
 \operatorname{RHom}(K\star_{\rm bare}\delta_{G_F\times^{H_F} L_F},
                                    \delta_{G_F\times^{H_F} L_F})
   \simeq
 \operatorname{RHom}((rK)\star_{\rm bare}\delta_{L_F},\delta_{L_F}).
\]
On the frame the closed restriction acts on the label in the exterior
product with the linear coefficient. This also gives the formula
in the extraordinary presentation. The restricted support has
finitely many $H$-positions, since their cocharacters inject into
the finitely many ambient Weyl orbits of the bound. A relative
spherical IC restricts on each of these strata to a complex built
from constants. Its stalk is the preceding integral Tate stalk and
the jet stabilizer is a connected parabolic extended by congruence
root groups. Equivariant truncation followed by induction over the
strata, using the open--closed triangles for their ICs, puts $rK$
in the relative spherical category tested above.

For a word of tests, restricting its convolution imposes integrality
only at the endpoint. At each intermediate vertex impose the additional
closed condition by the adjunction map to its closed restriction.
Pushing along the proper flag gives the maps
\[
           r(K_1\star\cdots\star K_d)\ \longrightarrow\
           rK_1\star\cdots\star rK_d .
\]
Inserting nested sets of vertices composes these maps. Precomposing
with them and composing in the linear model is the actual product
on the tested internal end, with its unit. These operations commute
with both fiber functors on complexes and on arrows. The restriction
of the volume character to $H$ is $(\det L_R)^{-1}$, by evaluating
the tangent determinant at the zero section. The base tangent has
determinant one since both adjoint determinants are trivial. The
normalizing shifts therefore agree on $rK$ and add on flags. This
proves comparison of the normalized products. On free labels the
Hom from the translate for $U$ to that for $V$ is the internal end
tested on $T_{V^\vee}\star T_U$, with composition given by the
middle evaluation. Passing to finite cones and retracts consequently
gives a pointed module equivalence on the generated categories,
including the action on derived arrows.

\emph{The pin and the rotation parameter.}
On the regular algebra of the Hecke unit the comparison is graded
and $P$-equivariant. In degree two the relative Chern classes of
characters of $G$ span and fix the central summand. On each simple adjoint
summand $\mathfrak p_i$ the remaining ambiguity is a scalar. Its
linear generator is the arrow $T_{\mathfrak p_i}\to\mathbf1[2]$.
On ordinary cohomology this arrow evaluates at the regular
nilpotent covector of the pinned Kostant section, nonzero on a simple
root line \cite[(6.18), (6.21) and Thm.~6.7.5]{bzsv}.

We recall why the evaluation has the same normalized coordinates on
the two fibers. On a bounded kernel the semi-infinite weight filtration
of torus- and rotation-equivariant cohomology has layers
$E[\mathfrak t,u]\otimes V_\lambda$, with their weight shifts, for
$\mathfrak t=X_*(T_G)\otimes E$. The input and modified endpoint
actions evaluate invariant polynomials at $v_{\mathrm{in}}$ and
$v_{\mathrm{in}}+u\lambda$, respectively
\cite[\S3.2, Lems.~1, 6, 9 and Thm.~6(a)]{bf-satake}.
The weight functors on the trait commute with restriction by the
attracting compact-support formula for the constant term. The unit
and the fundamental class on each rank-one flag fix their pinning
\cite[Props.~5.7, 5.25, Cor.~5.30, Thm.~6.18 and Props.~6.22, 6.25--6.26]{integral-satake}.
Finite torus frames and the closed-support filtration therefore compare
the labeled layers and both endpoints. Over the fraction field of
$E[\mathfrak t,u]$ the modified endpoint characters distinguish the
weights. Indeed $v_{\mathrm{in}}+u\lambda'=w(v_{\mathrm{in}}+u\lambda)$
identically forces $w=1$ and $\lambda'=\lambda$. Hence identity on the weight gradeds
determines the filtered free-kernel identification over the fraction
field, and over the polynomial ring by freeness of the layers.
For the neutral adjoint and unit tests the simply connected derived
cover on the Betti side has the same root cells and rational
equivariant cohomology, since its finite central kernel has trivial
higher rational cohomology. The central torus supplies its polynomial
factor. This gives the pinned Kostant identification on these tests
also for the actual reductive group. Forgetting equivariance
specializes the free layers at the origin. Ordinary cohomology,
computed on the proper support, commutes with trait restriction also
on the unrotated arrow. Its nonzero nilpotent evaluation forces the
scalar on $\mathfrak p_i$ to be one. These degree-two classes generate
$\momalg$.

Finally the relative rotating correspondence uses the same Euler
class $u$ of the rotation line. The Gysin triangle of its zero
section identifies the Hom between two canonical lifts after derived
tensor with $E[u]/(u)$ with the Hom after forgetting rotation.
The relative equivalences are $E[u]$-linear and compatible with this
identification, so their reductions modulo $u^2$ compare the marked
deformations of the generated categories.
\end{proof}

\begin{lemma}\label{lem:primes-fourier}
Over $k=\overline{\mathbb F}_p$, let $H\subset G$ be a closed inclusion
of split connected reductive groups with smooth affine quotient.
Let $W_1=L_0\oplus U$ and
$W_2=L_0\oplus U^*$ be $H$-modules, and give $G\times^H W_i$ genuine
inverse-right eigenvolumes of characters $\eta_i$. Use the ordinary
polarizations, geometric $E$-coefficients with $\ell\ne p$, and the
same based Satake and half-Tate choices. Their normalized cohomological
vacua are isomorphic as unital $P$-equivariant compensated graded
algebras over $\momalg$.
\end{lemma}

\begin{proof}
We normalize the Fourier integral on the arc and then compare the
two determinant shifts on a modification.

\emph{The arc.}
Apply Fourier--Deligne integration in $U(\cK)$, keeping $L_0(\cK)$
fixed. Pair $U(\cK)$ with $U^*(\cK)$ by the residue of the evaluation
times $dt$, and choose a nontrivial Artin--Schreier character.
Put $L=U(\cO)$ and
\[
 d(D')=\dim D'/(D'\cap L)-\dim L/(D'\cap L)
\]
for a lattice $D'$. For $D'\subset C'$ the dual window is
$(D')^\perp/(C')^\perp$. On the ordinary window $C'/D'$ take the
unshifted compact Fourier integral followed by $\langle-2d(D')\rangle$.
The unshifted integral of a constant on an $a$-dimensional subspace
is the constant on its annihilator with shift $[-2a](-a)$
\cite[Def.~1.2.1.1, Thms.~1.2.2.1, 1.2.2.4 and Prop.~1.2.3.1]{laumon-fourier}.
This cancels the change of cutoff on lowering $D'$. Raising $C'$
exchanges closed extension with pullback on the dual window. The
opposite phase gives the inverse, since
$d(C')-d(D')=\dim C'/D'$ and $d((C')^\perp)=-d(C')$ on the dual
space. In particular $L^\perp=U^*(\cO)$, and the normalization sends
the integral arc to the integral arc, also in the dualizing presentation.

\emph{The normalized action.}
For $h\in H(\cK)$ write $n_i=\val\eta_i(h)$. The determinant identity
on $H$ gives $2\val\det(r_h|_U)=n_1-n_2$. Pullback by $r_h$ changes
the lower cutoff to $r_h^{-1}D'$, whose index is
$d(D')+(n_1-n_2)/2$. Thus the Fourier shift takes the normalized
pullback with $\langle n_1\rangle$ to that with $\langle n_2\rangle$.
On a bounded modification the transports and their inverses have
common cutoffs. Simultaneous frame changes preserve evaluation, and
Fourier integration commutes with the position coefficient and the
proper flag pushforward by the projection formula. On composed flags
the indices add and the affine traces compose. This compares the
linear tests, their arrows and their units. For $G$ the vertex
restrictions in the proof of Lemma~\ref{lem:primes-tests} are
unchanged, since they concern the fixed quotient $G/H$. Applying these
maps gives the asserted multiplicative comparison, including the
action of the unit algebra $\momalg$.
\end{proof}

\subsection{Generation on the geometric fiber}

\begin{theorem}[Beilinson--Bernstein--Deligne {\cite[Thms.~5.3.8, 5.4.5 and 5.4.10]{beilinson1982}}]\label{thm:input-geometric-lefschetz}
Let $f:Z\to Y$ be a projective morphism of schemes of finite type
over a finite field, let $K$ be a pure perverse
$\overline{\mathbb Q}_\ell$-sheaf on $Z$ with $\ell$ invertible in the
field, and let $L$ be an $f$-ample line bundle. The complex $Rf_*K$
is pure. After passage to the algebraic closure it splits as the
direct sum of its shifted perverse cohomology sheaves, which are
semisimple. For each $i\geq0$, cup product gives an isomorphism
\[
 c_1(L)^i:{}^pH^{-i}(Rf_*K)\xrightarrow{\sim}{}^pH^i(Rf_*K)(i).
\]
\end{theorem}

In a Schubert convolution the fibers parametrize modifications of a
fixed output. Applying the theorem requires a finite presentation
that retains these fibers and a common perverse shift for the
coefficient on the source.

\begin{proposition}\label{prop:primes-generation}
Let $X=G\times^H W$ be a smooth affine spherical bundle for split
connected reductive $H\subset G$ over $k=\overline{\mathbb F}_p$,
with $p$ odd. Give it the ordinary polarization and a genuine
inverse-right eigenvolume. Suppose its open Borel scheme stabilizer
is smooth connected and its open $G$-orbit has a smooth proper
toroidal embedding with separable closed orbits. Use the finite-precision
geometric category and the based, compensated Satake convention over
$E=\overline{\mathbb Q}_\ell$, $\ell\ne p$. If the normalized vacuum
is marked by the sheared functions of a smooth affine neutral partner
over $\momalg$, then the translates $T_V\star_\eta\arcobj$ thickly
generate $\cC_b(X)$, including the parity copies.
\end{proposition}

\begin{proof}
The toroidal charts give the actual arc-group orbits and their local
systems. We realize two Schubert modifications on finite projective
models, isolate their common summand by relative hard Lefschetz, and
recover the input simple by a partial trace.

\emph{Orbits and their stabilizers.}
Write $Y$ for the open $G$-orbit, and fix a point $y$ in its open
Borel orbit. Its $G$-stabilizer is smooth since the Borel differential
surjects. It is connected as well. Its orbit of the reference flag in
$G/B$ is open with connected stabilizer. Its identity component has
an open orbit there by the dimension formula. This orbit is unique,
so every component preserves it and meets the connected flag stabilizer.

Apply the toroidal local structure theorem to the simple open of
each closed orbit \cite[Thm.~1.4]{huruguen}. It gives a chart
$U_Q\times Z_\sigma$ for a parabolic $Q=L U_Q$. The Levi acts on the
smooth toric $Z_\sigma$ through a quotient torus $A$, and each $G$-orbit
meets it in one torus orbit. Here $\sigma$ is the corresponding cone
in the cocharacter lattice of $A$. For $T\subset L$ the kernel of
$T\to A$ is smooth connected, since the stabilizer of a point of the
open chart orbit in $B\cap L$ is the semidirect product of the Levi maximal
unipotent with that kernel. Thus units of $A(\cO)$ and its
integral cocharacters lift to $T$. A Laurent point of $Y$ extends to
the proper embedding. A constant group element moves its center into
one of the charts, where one removes an integral $U_Q$ coordinate
and a torus unit. It follows that the $J=L^+G$ orbits in $Y(\cK)$
have representatives $x_\theta$ given, in these charts, by
$t^\theta$ for lattice points $\theta$ of the fan. The face of its
center and the orders of its invariant boundary divisors recover
$\theta$. The same description holds after any algebraically closed
residue extension, using representatives defined over $k$.

We need the scheme stabilizer for arbitrary contact orders. Let
$\rho_1,\ldots,\rho_d$ be the primitive rays of a simple cone and
$h_i$ local equations of its invariant boundary divisors. Introduce
independent parameters $s_i$ and invertible normal coordinates $v_i$
by $h_i=s_iv_i$. These equations glue, with $v_i$ changing by the
unit changing $h_i$. Equivalently one adjoins $h_i/s_i$ in the
localization at $\prod_i s_i$, then inverts each $h_i/s_i$. The
boundary has normal crossings, so the family is smooth over
$\mathbb A^d$. The $G$-action lifts by invariance of the divisors.
In the toroidal chart the family is $U_Q\times A\times\mathbb A^d$.
The section with identity unipotent and all torus coordinates one
has an open Borel orbit in every fiber, with the same smooth
connected stabilizer. Each fiber projects to the stratum specified
by the zero parameters. Moving a point of that stratum into the chart
brings all its nonzero normal frames into the open Borel orbit.
Thus the fiber is a single $G$-orbit. The relative orbit map at the section is
smooth surjective by the fiber criterion. The flag argument above
gives connected stabilizers in all fibers.

For $\theta=\sum a_i\rho_i$ pull this smooth stabilizer family back
by $s_i=t^{a_i}$. It is a smooth closed group in $G_{\cO}$, with
connected special fiber and generic fiber the stabilizer of
$x_\theta$. Flatness identifies it with the schematic closure of its
generic fiber. Its arc group is the whole $J$-stabilizer, since
$A'[[t]]\to A'((t))$ is injective for every test ring $A'$. Its
intrinsic jet kernels are vector groups. This construction retains
the primitive normal-frame action also when $p$ divides $a_i$.

\emph{The simple sheaves.}
Write $x_\theta=y g$ in the right action. This is possible in the
charts by a constant change of the open Borel point and the lift of
$\theta$. In a fixed equivariant embedding of $X$ and a faithful
matrix embedding of $G$, bound the poles of $g,g^{-1}$ by $b$.
A point $z$ congruent to $x_\theta$ to order $n>3b+1$ has
$zg^{-1}$ congruent to $y$ to order $n-b$. Smooth lifting in the
orbit of $y$ writes $zg^{-1}=y h$ with $h\equiv1\bmod t^{n-b}$.
Hence $z=x_\theta(g^{-1}hg)$ with $g^{-1}hg\equiv1\bmod t^{n-3b}$.
Thus the orbit on a reduced bounded stage is the inverse image of a
locally closed finite jet orbit. Moreover the stabilizer at a sufficiently
deep finite level maps at any fixed earlier level into the image of
the actual arc stabilizer, by applying the same calculation to
$z=x_\theta j$. This image is connected. Equivariant irreducible
local systems on a finite homogeneous orbit are representations of
the stabilizer component group. Passing to deeper precision leaves
only the constant line on the actual orbit.

The volume dimension theory gives perverse truncations of finite length
on bounded finite-precision supports. In the smooth Laurent charts
of \cite[\S\S6.3--6.4, 6.8, 6.10]{drinfeld-tate}, each such support
is defined on a finite-type factor with a free affine tail. A generic
point of each irreducible component has Laurent value in $Y$.
Indeed a sufficiently small $t$-adic ball preserves its finite
coordinates, and in smooth étale parameters such a ball is Zariski
dense in the algebraic variety over the Laurent field. It meets $Y$,
and nonvanishing of a Laurent coefficient of a boundary equation
gives an open condition. This argument may be applied off the other
components. Since $J$ is irreducible, each component is invariant.
Its geometric generic point now belongs to the orbit of a
$k$-representative $x_\theta$. That orbit is dense in the component
and open there by the finite jet test. Middle extension identifies
the simple objects with the constant-line intersection complexes
$I_\theta$ of these orbit closures, up to the volume normalization.
The dense orbit of the arc consists generically of arcs reducing
into $Y$, by smooth orbit lifting.

\emph{A common summand of two modifications.}
Use the bare action temporarily. The quotient of the Borel by the
smooth connected stabilizer of $y$ has a rational section, since over
$k$ this stabilizer is split solvable and its field torsors are trivial
by additive and multiplicative Hilbert 90. In torus and ordered positive
root coordinates this section writes
$x_\theta j=y d(j)n(j)$ on a dense finite-jet open of $j\in J$.
Indeed the rational section is defined on a dense open of the open
orbit. The elements $x_\theta j$ meet that domain since $G(k)$ is
Zariski dense in $G_{\cK}$ and $x_\theta G_{\cK}=Y_{\cK}$. For the
finitely many coordinate
numerators and denominators the lowest nonvanishing Laurent
coefficients give finite open conditions. The pole bound and the fixed
degrees of these expressions give lower bounds on their orders.
Thus on a dense open the torus valuation is a fixed $m_\theta$ and
the root coordinates of $n(j)$ have bounded poles. Choose an integral
antidominant $\lambda$ deep enough that
$t^{-\lambda}n(j)t^\lambda$ is integral there and
$\nu=m_\theta+\lambda$ is antidominant. Then generically
\[
               x_\theta j t^\lambda J=y t^\nu J,
               \qquad yj' t^\nu J=y t^\nu J .
\]
For the second equality take $j'$ with $y j'(0)$ in the section
domain, so its torus part is a unit and its unipotent part
is integral. The Schubert tests for these two modifications, in
inverse output frames, have labels $V_1,V_2$. The projective images
from the closures of their open incidences are both the closure of
the orbit of $y t^\nu$. Indeed the open modification and input orbits
give a dense part of each irreducible incidence, and their common
generic output fills this orbit by $J$-invariance.

\emph{Projective models in output frames.}
For either modification let $\Sigma$ be its Schubert variety and $C$
its input support, respectively $\overline{x_\theta J}$ or $L^+X$.
Write $C^\circ$ for its dense orbit and $\Sigma^\circ$ for the open
Schubert orbit. In the chosen embedding of $X$ write $X_{\le h}$ for
the reduced pole stage of order $h$. The lattices of $g$ and $g^{-1}$
have uniformly bounded poles for $gJ\in\Sigma$. Choose $h$ so that
$X_{\le h}$ contains all outputs from $C$. Then $zg$ for $z\in X_{\le h}$
also varies in a fixed bounded stage. The incidence and its dense open are
\[
 \begin{split}
 Z_\Sigma&=\{(gJ,z)\in\Sigma\times X_{\le h}:zg\in C\},\\
 Z_\Sigma^\circ&=\{(gJ,z)\in Z_\Sigma:gJ\in\Sigma^\circ,\ zg\in C^\circ\}.
 \end{split}
\]
On the bounded input stage the orbit condition is a locally closed
finite jet test. On a local product chart absorb its coordinates in
the finite factor. Projection with affine-space tail is open, so the
reduced closure is the pullback of the reduced closure on this factor.
This gives finite closed equations for $C$ and finite open conditions
for $C^\circ$ in $C$.

Choose disk frames over affine \'etale charts of $\Sigma$ by lifting
frames at $t=0$ successively through smooth jets. In such a frame
each required coefficient of $zg$ depends on finitely many coefficients
of $z$ by the pole bounds. The conditions descend under frame changes
by $J$-stability. On an affine output chart $T_0\times\mathbb A^I$
the equations and open conditions use only finitely many tail coordinates
over each affine Schubert chart. Let $I_0$ be their union over a finite
cover of $\Sigma$ and its overlaps. Put $T_1=T_0\times\mathbb A^{I_0}$
and $I'=I\setminus I_0$. The incidence and its open are now pullbacks
from a pair $Z_1^\circ\subset Z_1$, with projective map
\[
           f_1:Z_1\ \lhook\joinrel\longrightarrow\ \Sigma\times T_1
                         \longrightarrow T_1 .
\]
The actual projection on the output chart is
$f_1\times 1_{\mathbb A^{I'}}$. In input frames $Z_\Sigma$ is locally
the product with $C$ over $\Sigma$. Its projection to $\Sigma$ is open
with geometrically irreducible fibers, so $Z_\Sigma$ is irreducible.
The dense input orbit meets the smooth locus on a reduced finite
factor, and translates of this locus cover the orbit. Thus
$Z_\Sigma^\circ$ is formally smooth. Its pullback to the \'etale chart
is dense in every component, so $Z_1^\circ$ is dense in every
component of $Z_1$. It is also smooth. A lifting problem for this
finite-type open embeds by the zero section into one for its product
with the tail, and projection gives the required lift.

\emph{The coefficient and its perverse degree.}
In input frames the coefficient is the external product of the two
constant-line ICs, up to the prescribed shift. For the arc this uses
smoothness and the volume shift of its dualizing sheaf. The product
is the middle extension from $Z_\Sigma^\circ$, with the constant
line descending by its equivariance. Give a finite input presentation
of the incidence the dimension offset of its presentation of $C$,
keeping the entire finite Schubert parameter in the presentation.
On an overlap the change at a fixed Schubert parameter is
multiplication by a positive loop $j$, with $\val\eta(j)=0$.
It preserves the volume offset there. The discrepancy is locally
constant and every geometric parameter fiber gives zero, so the input
offsets agree. In output frames give $Z_1$ the offset of $T_1$.
A smooth refinement of $T_1$ of relative dimension $d_{\mathrm{rel}}$
induces one of the same relative dimension on $Z_1$. Both offsets
decrease by $d_{\mathrm{rel}}$, so normalized extraordinary pullback is
smooth pullback with the perverse shift $[d_{\mathrm{rel}}]$ and its
Tate line. These rules give dimension sections on $Z_\Sigma$.
Their difference is one integer on this
irreducible incidence. The conversion between ordinary and extraordinary
translation likewise has constant shift on the Schubert component.

Consequently a single shift of the coefficient for this modification
is perverse in all its output presentations. Smooth pullback with
the relative dimension shift preserves and detects both the constant
perverse lines on $Z_1^\circ$ and the strict stalk and costalk bounds
on its complement. By uniqueness of middle extension the finite
coefficient is the direct sum of the ordinary ICs of the components
of $Z_1$, all in that perverse degree even if their dimensions
differ. Proper base change now identifies the actual shifted convolution
on this chart with $Rf_{1,*}$ of this sum, in the output dimension
convention.

\emph{The equivariant summand over the dense orbit.}
A faithful closed matrix representation gives a map from $\Sigma$ to
a bounded lattice Grassmannian. Two lattices there coincide only if
the two modifications differ by an integral group element, since
integrality can be checked in the closed subgroup. The map is proper
and quasi-finite, hence finite onto its image. Its Pl\"ucker line
pulls back to a $J$-linearized ample line on $\Sigma$. Denote its
pullback to the incidence by $\mathcal L$. Each $f_1$, the smooth
opens of its source components, and this relatively ample line
descend to a finite subfield of $k$, after a finite extension to
define the components. The constant line on each smooth open has
pure IC extension. Apply Theorem~\ref{thm:input-geometric-lefschetz}
to each of these pure perverse sheaves. On every geometric chart
the direct image has semisimple perverse cohomology. For the globally
shifted convolution $\mathcal F$ the same class induces isomorphisms
\[
 c_1(\mathcal L)^i:{}^pH^{-i}\mathcal F
                \xrightarrow{\ \sim\ }{}^pH^i\mathcal F(i)
                \qquad(i\geq0).
\]
Indeed these maps exist equivariantly by the linearization, and the
normalized chart restrictions are perverse-exact and conservative.
With the geometric Tate identification the Lefschetz splitting
criterion now exhibits each \({}^pH^j\mathcal F[-j]\) as an equivariant
summand of $\mathcal F$ \cite[\S2.2, (10)--(11)]{dcm-lefschetz}.

Let $\mathcal U=y t^\nu J$ be the dense output orbit. On a finite
chart take a component of $Z_1$ meeting a fiber above $\mathcal U$.
The bottom ordinary sheaf of its IC contains the section $1$ with
nonzero germ everywhere, since the truncations defining IC preserve
the bottom direct image of the dense constant line. Its restriction
to the nonempty proper fiber survives in bottom hypercohomology.
Thus some $\mathcal P_j={}^pH^j\mathcal F$ is nonzero on $\mathcal U$.
For the boundary inclusion $i:\overline{\mathcal U}\setminus\mathcal U
\hookrightarrow\overline{\mathcal U}$, the composite
\[
       {}^pH^0(i_*i^!\mathcal P_j)\ \lhook\joinrel\longrightarrow\
       \mathcal P_j\ \longrightarrow\ {}^pH^0(i_*i^*\mathcal P_j)
\]
is an isomorphism from the largest boundary subobject to the largest
boundary quotient. On the semisimple finite charts it is the identity
on the boundary summands, and the charts detect the isomorphism.
Its inverse splits off the boundary equivariantly. The complement
is the middle extension of $\mathcal P_j|_{\mathcal U}$, a nonzero sum of the
constant perverse line by connectedness of the orbit stabilizer.
Consequently some shift $Z$ of $I_\theta$ and some shifted output
IC $Q'$ have $Q'$ as a summand both of $T_{V_1}\star_{\rm bare}Z$
and of $T_{V_2}\star_{\rm bare}\arcobj$.

\emph{The return projector.}
For an object $K$ put
\[
 F(K)=\bigoplus_{D'} D'\otimes
          \operatorname{Hom}^0(T_{D'}\star_{\rm bare}\arcobj,K),
 \qquad C_0=F(\arcobj),
\]
where $D'$ ranges over the simple $P$-modules. This is a right
$C_0$-module by composition, and rigidity identifies
$F(T_V\star_{\rm bare}K)=V\otimes F(K)$, respecting the ordinary
pivotal evaluations with the matching parity. The ring $C_0$ is
commutative. Indeed undoing the component shift of the normalized
marking in the incoming Hom and its opposite in the outgoing Hom
only regrades internal composition. The shifts add under convolution,
and their parity lines cancel the Koszul signs. The bare degree-zero
part is therefore a subalgebra of the ordinary commutative function
algebra with its grading forgotten.

Let $e$ project $T_{V_1}\star_{\rm bare}Z$ onto $Q'$. Its partial
trace over $V_1$ is $c\,1_Z$ since $\operatorname{End}^0(Z)=E$.
The split projection from the second translate is a nonzero test
for $F(Q')$. Hence $F(Q')$ is a nonzero finite projective summand
of $V_2\otimes C_0$. Choose a residue field of $C_0$ on which its
rank is $r>0$. After this scalar extension the matrix of $F(e)$
is an idempotent of rank $r$ on $V_1\otimes M$, with $M$ the
extension of $F(Z)$. The sum $M_0$ of the images of its matrix
entries is finite dimensional. Its restriction to $V_1\otimes M_0$
has the same image and trace $r$. Tracing first on $V_1$ gives
$c\dim M_0=r$, so $c\ne0$. The coevaluation and evaluation defining
this partial trace factor $c\,1_Z$ through
$T_{V_1^\vee}\star_{\rm bare}Q'$. Thus $Z$ is a retract of the
translate for $V_1^\vee\otimes V_2$. Restoring the component shifts
and their parity lines gives every simple in the normalized thick
envelope. Perverse truncation and finite length give the conclusion.
\end{proof}

\subsection{The comparison}

\begin{theorem}\label{thm:prime}
Fix a complex split neutral hyperspherical pair with ordinary
distinguished source $T^*X_0$, $X_0=G_0\times^{H_0}V$ smooth affine,
$H_0$ closed connected reductive, a genuine inverse-right eigenvolume
and the specified forward partner. Let $k=\overline{\mathbb F}_p$ for
an odd prime $p\nmid N_G$ in \cite[(3.41)]{bzsv}. Take a distinguished
split form of this doubled datum and an actual ordinary distinguished
polarization $X=G\times^H W$ over $k$ in the sense of
\cite[Defs.~3.9.3, 3.9.9 and \S5.3.6]{bzsv}. Assume $X$ has its own
genuine inverse-right eigenvolume. Use $E=\overline{\mathbb Q}_\ell$
with $\ell\ne p$, the coefficient identification for the transported
smooth affine neutral partner $N$, the actual based dual $P=\check G_E$,
and compatible based Satake and geometric half-Tate choices.

On this geometric fiber the bounded finite-precision category is
equivalent to $\Perf_P(E[N]^{\sh})$, with the induced equivalence
on Ind-completions. The same equivalence sends the dualizing basic arc
to the free module, intertwines the full normalized derived Hecke
action through the spatial moment, and sends the absolute first-order
rotation class to the class induced by $\tfrac12\omega_N^{-1}$ in the
right-module convention. These equivalences are geometric, with
Frobenius forgotten.
\end{theorem}

The prime is fixed before the polarizing half or a Schubert bound is
chosen. The half enters the normalization through its own determinant
character, while the partner is the coefficient transport of the given
complex partner.

\begin{proof}
We use the lifted half to control the special orbit. We transport the
complex algebra marking on finite tests, apply generation on the
special fiber, and compute the first-order class on its rotating arc.

\emph{The chosen polarization.}
Work over the strict henselization $R$ at $p$ of the integral diagram
above. Its groups split there and the subgroup inclusion is closed.
One can choose $T_H$ first, then a maximal torus $T_G$ of its ambient
centralizer. A cocharacter regular for $H$ avoiding the nonzero
restrictions of the ambient root hyperplanes, followed by a choice of
Borel in its ambient centralizer, gives compatible Borels
\cite[Lem.~2.2.4, Thms.~3.2.6, 5.3.5 and \S4]{conrad2014}.
The quotient $G_R/H_R$ is affine by reductivity
\cite[Cor.~9.7.7]{alper}, and smooth by the smooth frame torsor. These
choices and the finite presentations descend to an étale neighborhood
of the given place.

On the complex side a distinguished half of a hyperspherical space
gives a spherical base with connected open Borel stabilizer
\cite[Def.~3.7.1 and Prop.~3.7.4]{bzsv}. The open Borel orbit in
$X_0$ projects to an open orbit in $G_0/H_0$. Its intersection
with a fiber over that orbit is open and transitive under the Borel
point stabilizer on the base. The connected solvable identity
component still has a full-dimensional orbit, so $V$ is spherical
as an $H_0$-module. Lemma~\ref{lem:primes-half} over the completion
of $R$ identifies the actual $W$ with the reduction of a sum of Weyl
lattices for a partial dual $V'$. The hyperbolic exchange
$(v,\xi)\mapsto(\xi,-v)$ on each exchanged pair gives the same
doubled symplectic datum in characteristic zero. Thus the generic
bundle for $V'$ also has connected open Borel stabilizer.
The Weyl sum itself is defined over $R$ with the chosen highest
characters. Its associated vector bundle over $G_R/H_R$ is smooth
affine with geometrically integral fibers. Its special fiber is
$X$. Proposition~\ref{prop:primes-orbit} gives the smooth connected
open stabilizer, the full eigenlattice for this half, and the smooth
proper toroidal embedding on $k$.

\emph{The marked vacuum on this fiber.}
Let $\alpha_0,\alpha$ be the two given eigenvolumes and
$\eta_0,\eta$ their characters. In the actual based lattices
$\eta_0|_{H_0}=(\det V)^{-1}$ and $\eta|_H=(\det W)^{-1}$ by the
tangent determinant at the zero section. For the sum of the integral
Weyl lattices of $V$ the first equality holds over $R$. The determinant
sequence of the vector bundle and the character line on $G_R/H_R$
therefore give a relative nowhere-vanishing eigenvolume of character
$\eta_0$. The same construction for $V'$ gives a relative volume of
character $\eta$. With a given character two choices differ only by
a constant on the open orbit. Denote the reduction of the first Weyl
sum by $\widetilde V_k$. The torus weight spaces of the witnessed
symplectic lattice have constant ranks, so
\[
 \operatorname{ch}_{T_H}(\widetilde V_k)+\operatorname{ch}_{T_H}(\widetilde V_k^*)
       =\operatorname{ch}_{T_H}(W)+\operatorname{ch}_{T_H}(W^*).
\]
Both sides use actual torus characters. By Lemma~\ref{lem:primes-half}
both modules are semisimple and, after removal of the common simples,
the remaining summands are exchanged with their duals.

Theorem~\ref{thm:marking}, with $\alpha_0$, gives the marking by the
independently prescribed complex forward partner, with its given
Arthur homomorphism. Change coefficients using the chosen
$E\simeq\mathbb C$. Lemma~\ref{lem:primes-tests} for the Weyl sum
of $V$ transports this marking to the vacuum for $\widetilde V_k$
at the chosen place. Lemma~\ref{lem:primes-fourier} then gives
\[
       \varphi\colon A_X\xrightarrow{\ \sim\ }E[N]^{\sh}
                 \quad\text{over }\momalg
\]
for the actual half and $\alpha$. This comparison is unital, graded
and $P$-equivariant with its compensated parity. It keeps the embedded
root datum, the central characters, and the whole map to $\pLie^*$.
Proposition~\ref{prop:primes-generation} applies to this marking
and the toroidal embedding already constructed.

\emph{Reconstruction on the actual arc.}
Write $A=E[N]^{\sh}$. For the $J\rtimes\Gm$-equivariant lifts of
the translates on $X$ let $\mathcal E_u$ be the internal end of the
lifted arc tested against the lifted representation labels. Denote
by $\mathcal E_0$ the underlying unrotated representation-tested
end and by $\mathcal A_X$ the unrotated end in the derived Hecke
category, so $H^\bullet\mathcal A_X=A_X$. The forgetful map has a
simultaneous formal model
\[
   \bigl(\mathcal E_u\longrightarrow\mathcal E_0\bigr)
       \ \simeq\ \bigl(A_u\longrightarrow A_X\bigr),
       \qquad A_u=H^\bullet\mathcal E_u,\qquad A_u/uA_u=A_X .
\]
Here $A_u$ is free over $E[u]$, and on the right the unrotated
identification lifts to $\mathcal A_X\simeq A_X$ as algebras over
$\momalg$ in rational $P$-complexes. To see this, apply the purity
calculation in the proof of Theorem~\ref{thm:complex} to the actual
module $W$ with character $\eta$. Its finite Schubert tests, the
volume and the compatible split group data descend to a finite
field. In the model of Lemma~\ref{lem:primes-tests} both the
unrotated and the rotating resolved tests over an Iwahori cell are
products with the fixed lattice intersection and the Demazure fiber
at its coweight section. The affine pavings of those fibers and of
the torus frames give split cell filtrations. The IC test is
an arithmetic summand of the resolved test
\cite[Thms.~2.1.2, 2.5.2(2) and proof of Lem.~6.2.1]{dchl}.
The affine cell closures generate the even Borel--Moore groups.
With the balanced shifts the Frobenius on each degree $j$ of the
resulting Hom is the scalar $s^j$, $s^2=q$, for the field of
definition $\mathbb F_q$. A simple label has just one parity.
Thus the rotation spectral sequence with even $H^\bullet(B\Gm)$
degenerates and lifts of an edge basis give freeness. In the
simultaneous formality argument, a negative-degree map between
cohomological summands has unequal source and target scalars.
This makes the spaces of Weil-equivariant multilinear operations
on these complexes discrete. Applying this observation also to the
bar terms balancing over $\momalg$ or $E[u]$ retains the units, the
structural map, and the forgetful map in the same diagram. We use its
geometric realization.

Compose $\mathcal A_X\simeq A_X$ with $\varphi$. The internal Hom from
$\arcobj$ takes values in equivariant right $A$-modules by
precomposition. On the translates its Hom formula is the
free-module formula
$\operatorname{Hom}_P(U,V\otimes A)$ for labels $U,V$, with matrix
composition from the actual internal end. The free modules $V\otimes A$
generate the equivariant perfect category. Generation on $X$ proves
that this functor is an equivalence on the bounded categories and
hence on their Ind-completions. Its value on $\arcobj$ is $A$.
For a derived Hecke input $h$ the action is tensor over $A$ with
$A\otimes_{\momalg}^{\mathbf L}h$. This follows from the projection
formula on dualizable tests, then from colimits, as in the proof of
Theorem~\ref{thm:complex}. It includes the action on morphisms.

\emph{The absolute first-order class.}
The residue pairing used for the unrotated marking satisfies
\[
 \operatorname{Res}\langle x(zt),\xi(zt)\rangle\,dt
       =z^{-1}\operatorname{Res}\langle x(t),\xi(t)\rangle\,dt .
\]
We compute rotation in $\mathcal E_u$ for $X$ itself. On the Betti
fiber Lemma~\ref{lem:comparison-lie-crossing} gives a lift $m$ of the
spatial arrow $m_0:T_{\pLie}\to\mathbf1[2]$ for the inclusion
$\pLie\hookrightarrow\momalg^2$. For every finite-dimensional
$P$-module $U$ it gives the identity
\[
    (m\star1_U)-(1_U\star m)\,\widetilde T_\tau
                   =u\,\widetilde T_{d\rho_U},
\]
where $\tau$ switches $\pLie$ and $U$ and $d\rho_U$ is the
infinitesimal action on $U$. By full faithfulness on the rotating
kernels in Lemma~\ref{lem:primes-tests} for $G_R$, the Betti lift
comes from a relative degree-two arrow. Convolution commutes with
both restrictions, which preserve $\widetilde T_\tau$ and
$\widetilde T_{d\rho_U}$.
The pin identifies $m_0$ on reduction. On both fibers a modification
of cocharacter $\lambda$ takes the input Cartan parameter
$v_{\mathrm{in}}$ to $v_{\mathrm{mod}}=v_{\mathrm{in}}+u\lambda$,
since $(zt)^\lambda=\lambda(z)t^\lambda$. In an output frame the
inverse representative $t^{-\lambda}$ has cocharacter $-\lambda$ and
takes $v_{\mathrm{mod}}$ back to $v_{\mathrm{mod}}-u\lambda=v_{\mathrm{in}}$.
With this orientation of the Euler class, the $E[u]$-linear comparison
transports the crossing identity to $k$ with coefficient $+u$.

Act by this lift on the actual rotating arc $\widetilde{\arcobj}$ and
write $j(x)\in A_u$ for its coefficient at $x\in\pLie$. Let
$b:\widetilde T_U\star_\eta\widetilde{\arcobj}\to\widetilde{\arcobj}[d]$
correspond to a $P$-map $a:U\to A_u^d$. By naturality, acting by
$m$ after $\widetilde T_{\pLie}\star_\eta b$ gives $b[2]$ after the
action of $m\star1_U$ on the arc. The reverse product gives $b[2]$
after the action of $(1_U\star m)\widetilde T_\tau$. Since $m$ is
even, evaluating at $x\otimes w$, $w\in U$, gives
\[
 [j(x),a(w)]=u\,a(d\rho_U(x)w)=u\,d\rho(x)a(w).
\]
Such coefficients span $A_u$. Since $\varphi$ respects $\momalg$,
it sends $j(x)\bmod u$ to $\mu_x$.

The divided commutator on $A$ is a $P$-invariant biderivation
$\sigma$ of weight $-2$. It agrees with $\omega_N^{-1}$ on
$d\mu_x$ for every $x$. Lower both indices of the difference with
$\omega_N$. The result is an invariant horizontal two-form of
weight two. In the slice of Notation~\ref{not:slice}, the corrected
fiber weights are one on the symplectic coefficient and at least
two on the remaining directions. The restriction of this two-form
is therefore constant on the weight-one part and involves only its
differentials. Coisotropy makes the rational invariants of the
inducing symplectic representation Poisson commute
\cite[(3.11), Thm.~3.6.1 and Rem.~3.6.2]{bzsv}. A nonzero fixed
space of the identity component would be a symplectic summand on
which the finite component group has invariants with generically
spanning differentials. Two such invariants would have nonzero
bracket. Thus the infinitesimal stabilizer action spans the
coefficient as its point varies. Horizontality kills this span, so
the restriction is zero. The orbit and fiber tangents span on the
associated bundle, giving $\sigma=\omega_N^{-1}$.

Put $S=E[u]/(u^2)$. In the simultaneous formal model a graded
$P$-equivariant linear splitting gives the multiplication on $A_u/u^2A_u$
as $a*b=ab+u\,c(a,b)$. Its antisymmetrization is $\sigma$.
The Hochschild--Kostant--Rosenberg isomorphism for smooth affine
$N$ identifies the binary cocycle $c$ with $\sigma/2$ up to a
coboundary, equivariantly by linear reductivity. On free right
modules the first-order change of composition has entries
$c(b,a)$ in last-arrow-first order. These are the actual arrow
complexes and products of the formal diagram, so this matrix cochain
represents the absolute Hochschild class on the same functor that
realizes $\varphi$. Finally the rotation Euler triangle identifies
the zero fiber of the full rotating category on compact Homs. It
contains the translates and hence generates the whole unrotated
category. Modulo $u^2$ the quotient by the localizing span of the
compact lifts has zero fiber modulo $u$, so vanishes by the two-step
filtration $uS\subset S$. The computed class thus applies to the
whole bounded category and, continuously, to its Ind-completion.
\end{proof}

\begin{proposition}\label{prop:primes-common-open}
Let $Z=G\times^H W$ be a split ordinary input of \cite[\S7.0.1]{bzsv}
over a localization of the integers of a number field. Assume that
$H\subset G$ is a closed inclusion of split connected reductive
groups with compatible based tori and Borels, that $W$ is finite
free, and that $G/H$ and $Z$ are smooth affine. Give $Z$ a relative
nowhere-vanishing inverse-right eigenvolume of fixed character.
Suppose the geometric generic fiber is spherical with connected open
Borel stabilizer and has a smooth affine neutral forward partner with
the prescribed parity. After a finite number-field extension and one
localization, the following hold.
\begin{enumerate}[label=(\roman*)]
\item The independent forward prescription on each geometric residue
fiber, formed from its integral eigenlattice and normalized spherical
datum in characteristic-zero coefficients, gives the same graded
Hamiltonian partner as on the complex fiber. This includes the
multiplicities in the color module and the contributions of the
$G$-stable boundary divisors.
\item With common based and geometric half-Tate identifications and
$\ell$ invertible in the residue field, existence of the pointed
bounded and Ind comparisons, with the full normalized action and
absolute first-order class, is equivalent on the Betti fiber, on any
one geometric residue fiber of this open, and on every such fiber.
\end{enumerate}
\end{proposition}

This assertion concerns the integral model of a specified half. Its
arithmetic open also identifies the independent forward prescriptions
computed on the residue fibers. In Theorem~\ref{thm:prime} the partner
at the prescribed place is specified by coefficient transport.

\begin{proof}
We spread a finite set of data detecting the forward prescription
and then apply the finite tests to the given integral half.

\emph{The coefficient on a common open.}
Over the geometric generic field take the open homogeneous orbit and
a homogeneous central torus cover separating all its colors.
Concretely, pass to a central torus extension with simply connected
derived group. For the inverse image of the point stabilizer take
the kernel of its largest torus quotient. Quotienting the auxiliary
group by this kernel gives the required torus torsor
\cite[\S5.3.2, (5.5) and Lem.~5.3.3]{sakellaridis-wang}.
The point stabilizer is connected by the open-flag argument of
Proposition~\ref{prop:primes-generation}. In the factorial auxiliary
group the inverse image of a color is prime by smoothness and
connected fibers. Its equation is semi-invariant under the stabilizer
and the Borel. Indeed the translates differ by units, hence by
scalars times group characters, and in a finite-dimensional span
a connected group preserves one such character line. These equations
descend to eigenfunctions on the cover with orders the separate
coordinate vectors. In particular evaluation on all colors maps the
eigenlattice onto the free color-divisor lattice.

The same cover suffices in any fiber where this surjection and the
torus-times-affine open Borel cell persist. Each color there is
principal and the cell is factorial, so the smooth covered orbit
has trivial Picard group. A further split central torus torsor over
it is a product. In a trivialization the factor by which a lifted
group element translates the torus over a point is a morphism into
the torus. In each torus coordinate its dependence on the group
element is an invertible regular function equal to one at the identity,
hence a character. On a dense affine open of the point variable these
characters belong to one finite-dimensional span. Independence of
characters and irreducibility force that character to be constant in
the point variable. The resulting homomorphism to the kernel torus
restricts there to the identity and splits the acting group as well.
Thus an extra cover adds a torus on which all the old color orders
are zero. For any other cover take its fiber product with the chosen
one. Restriction along a central quotient commutes with the Weyl
reflections and maps positive-root differences to positive-root
differences \cite[Lem.~3.2]{knop-localization}
\cite[\S\S6--7]{knop-schalke}. Hence any pair separated by the other
cover was already separated by the chosen one.

On the homogeneous orbit and its cover choose smooth proper toroidal
embeddings with their toric charts and finitely many group translates
covering them \cite[Thm.~2.2.5]{sakellaridis-wang}. Spread these
charts, the open points and torus maps, the finitely many color and
boundary components, and the principal divisor identities for a basis
of rational eigenfunctions. After one localization the components
remain geometrically integral and distinct and those identities
restrict with their multiplicities. The charts give the same
eigenlattices. The center of an invariant valuation on the proper
embedding meets a translated
toric chart, whose regular monomials put the valuation in a cone of
the fan. Conversely the invariant boundary primes give all the
primitive rays. Convexity of the valuation cone then identifies it
with the generic one. The finitely many
incidences of colors with standard parabolic orbits are constructible.
For each standard parabolic also spread the image of the point
stabilizer intersected with that parabolic in its adjoint Levi,
and the smooth surjection onto this image. In a given based type,
agreement with one of the even-sphere stabilizers of
\cite[\S4.3.3]{bzsv} is constructible by testing conjugacy, allowing
the finitely many diagram automorphisms. These tests are constant
on a common open. The common cone and saturated eigenlattice give the
same primitive spherical root normals. With the stabilizing parabolic,
the associated ambient roots and the based torus map, these determine
the adapted group and the commuting Arthur homomorphism in
characteristic-zero coefficients. The incidence tests identify the
even-sphere color orders.
On the cover the all-color surjection persists by the divisor
identities. Taking dominant translates there and restricting on the
fixed based tori gives the same module with each multiplicity. The
orders along the stable prime divisors of $Z$ give the same additional
modules and their duals. In characteristic-zero coefficients an
invariant symplectic form on a fixed reductive module is unique up
to isometry, by the dual isotypic pairings and the forms on self-dual
multiplicity spaces. Such an isometry preserves the quadratic moment
and induces a graded Hamiltonian isomorphism in
Notation~\ref{not:slice}.

\emph{The categories on that open.}
Discard also the ramified places and primes dividing $N_G$. At every
remaining place the strict trait, the given free module and its relative
eigenvolume satisfy Lemma~\ref{lem:primes-tests}. Theorem~\ref{thm:marking}
supplies the generic algebra marking, so its transport gives the
commutative vacuum required for
Proposition~\ref{prop:primes-generation}. Proposition~\ref{prop:primes-orbit}
supplies the toroidal geometry at each of these places. The translates
generate in the Betti fiber by Theorem~\ref{thm:generation} and in
the residue fiber by Proposition~\ref{prop:primes-generation}.
The pointed comparisons of the generated categories and their marked
first-order reductions therefore compare the entire categories, by
the Euler triangle and the filtration of $E[u]/(u^2)$ used above.
Composing in either direction with the Hamiltonian isomorphism of (i)
transports a given equivalence, with its moment action and its
absolute class. The localization used only the integral group data
and the finite geometric tests for the prescription. It applies to
all Schubert bounds and coefficient primes $\ell\ne p$.
\end{proof}

\section{Results from the literature}\label{sec:14-references}

We collect the results from the literature used in the preceding proofs.
We begin with descriptions of the cohomological dual by Whittaker spaces
and Hamiltonian reduction, then turn to Satake kernels, loop orbits, and
specialization.

\subsection{Spherical spaces and Hamiltonian reduction}

\begin{theorem}[Ben-Zvi--Sakellaridis--Venkatesh {\cite{bzsv}}]\label{thm:input-plancherel-multiplicity}
Let $G$ be connected reductive over $\mathbb C$ and $X$ a smooth affine
$G$-variety with an eigenvolume. Use the analytically normalized Hecke
action. For an irreducible $\check G$-module $V$, let $T_V$ be its Satake
sheaf and $d_V$ the weight on $V$ of the cocharacter of the eigenmeasure.
Choose a closed Schubert bound containing the support of $T_V$ and a jet
order $N$ through which the bounded relative Grassmannian is defined.
Write $p:Z\to X_N$ and $q:Z\to\operatorname{Gr}_{\le n}$ for the projections
of this finite model, and $\langle\cdot\rangle$ for the normalized shift.
Then the $V$-multiplicity complex of the Plancherel algebra satisfies
\[
  \mathrm{PL}_X^{(V)}\langle-d_V\rangle
  \simeq \operatorname{RHom}_G(q^*T_V,p^!\mathbb C_{X_N})
  \simeq R\Gamma_G(Z,\mathbb D(q^*T_V))\langle-2\dim X_N\rangle ,
\]
with ordinary Verdier duality on $Z$.
\end{theorem}

The finite model and its multiplicity formula are given in
\cite[(8.10)--(8.11), Prop.~8.3.1]{bzsv}.

\begin{theorem}[Ginzburg, homogeneous spaces {\cite{ginzburg-purity}}]\label{thm:input-homogeneous-whittaker}
Let $\rho:H\hookrightarrow G$ be a closed inclusion of connected complex
reductive groups. For $K=H,G$ let $\mathfrak c_{\check K}$ and $J_{\check K}$
be the coadjoint quotient and universal centralizer of $\check K$.
Write $r:\mathfrak c_{\check H}\to\mathfrak c_{\check G}$ for the map on bases
and $\mathrm{Wh}_{\check G}$ for the principal Whittaker space.
There is a natural homomorphism $r^*J_{\check G}\to J_{\check H}$.
For its translation action on $J_{\check H}$ the cohomological dual is
\[
 (T^*(G/H))^!_G \simeq
 \operatorname{Spec}\Gamma\!\left(
 J_{\check H}\mathbin{\times^{r^*J_{\check G}}_{\mathfrak c_{\check H}}}
 r^*\mathrm{Wh}_{\check G},\mathcal O\right)
\]
as a $\check G$-scheme. It is irreducible and normal.
\end{theorem}

For the homomorphism of universal centralizers see
\cite[Prop.~5.4.1]{ginzburg-purity}. The contracted product and its
affinization occur in \cite[(2.1.4), (3.1.5), Cor.~3.1.6]{ginzburg-purity}.

\begin{theorem}[Ginzburg, cotangent representations {\cite{ginzburg-purity}}]\label{thm:input-whittaker-charts}
Let $N$ be a finite-dimensional representation of a connected complex
reductive group $G$. Suppose no two nonzero weights of $N$ are negative
rational multiples of one another. Let $U=\mathrm{Wh}_{\check G}$ and let
$\tau_N$ act birationally on $U$ by the Teleman section of $N$ pulled back
along the moment map to the regular coadjoint locus. Then
\[
 (T^*N)^!_G\simeq
 \operatorname{Spec}\{f\in\mathbb C[U]\mid \tau_N^*f\in\mathbb C[U]\}
\]
as a $\check G$-scheme over $\check{\mathfrak g}^{*}$.
\end{theorem}

The condition on the weights is the gluability criterion of
\cite[Def.~2.6 and Rem.~2.7]{gannon2025}. It is the hypothesis for
the two-chart description in
\cite[(3.2.2)--(3.2.3), Thm.~3.2.4(3)]{ginzburg-purity}.

\begin{theorem}[Da Silveira Dias, rectangular matrices {\cite{dias-gluing}}]\label{thm:input-matrix-triangle}
Let $V=\mathbb C^m$, $W=\mathbb C^n$ with $m,n\ge1$, and let
$G=\mathrm{GL}(W)\times\mathrm{GL}(V)$ act on $N=\operatorname{Hom}(V,W)$
by $(g,h)x=gxh^{-1}$. The cohomological dual of $T^*N$ is the variety of
tuples $(x,B,C,v,u)\in N\times\operatorname{End}(W)\times
\operatorname{End}(V)\times W\times V^*$ satisfying
$Bx-xC+vu=0$ and the two stability conditions
\[
 \mathbb C[B](\operatorname{im}x+\mathbb Cv)=W,\qquad
 \ker x\cap\ker u\text{ contains no nonzero $C$-stable subspace}.
\]
In the standard bases the dual action is
$(gxh^t,gBg^{-1},h^{-t}Ch^t,gv,uh^t)$.
The open sets where $v$ is cyclic for $B$ and where $u$ is cyclic for
right multiplication by $C$ are Whittaker charts. Their parametrizations
$\Phi_1,\Phi_2$ in this order satisfy $\Phi_2=\Phi_1\circ\tau_N$
as rational maps, with $\tau_N$ the Teleman translation.
\end{theorem}

The transpose in the dual action is fixed in \cite[(1), Thm.~1.1]{dias-gluing}.
The cyclicity loci and the order of chart composition are given in
\cite[(19)--(22), Prop.~4.1 and Lem.~4.2]{dias-gluing}.

\begin{theorem}[Braverman--Finkelberg--Nakajima, Cartan localization {\cite{bfn-coulomb}}]\label{thm:input-coulomb-localization}
Let $G$ be connected complex reductive, $T$ a maximal torus with Lie
algebra $\mathfrak t$ and Weyl group $W$, and $N$ a finite-dimensional
$G$-module. Write $\mathcal M_C(G,N)$ for the Coulomb branch.
\begin{enumerate}
\item For $G=T$, its ring is free over $\mathbb C[\mathfrak t]$ on
$r_\lambda$ for $\lambda\in X_*(T)$, with $r_0=1$ and
\[
 r_\lambda r_\nu=r_{\lambda+\nu}
 \prod_{\chi\ne0}\chi^{
 (|\chi(\lambda)|+|\chi(\nu)|-|\chi(\lambda+\nu)|)/2}.
\]
The product counts the weights of $N$ with multiplicities.
\item Let $U$ be the complement in $\mathfrak t$ of the root and nonzero
weight hyperplanes. The branch is integral and over $U/W$ it is Poisson
isomorphic to $(U\times\check T)/W$ with the cotangent Poisson structure.
\item Let $V\subset\mathfrak t$ be the complement of the pairwise
intersections of distinct such hyperplanes, and $j:V/W\hookrightarrow
\mathfrak t/W$. Let $\Pi:Y\to\mathfrak t/W$ be affine with
$\Pi_*\mathcal O_Y=j_*j^*\Pi_*\mathcal O_Y$.
An identification over $U/W$ with the branch extends over
$\mathfrak t/W$ if, for every $a\in V\setminus U$, its pullback to the
ordered Cartan agrees on the common open with an isomorphism over
$\mathcal O_{\mathfrak t,a}$ to the pullback of
$\mathcal M_C(Z_G(a),\ker(a|_N))$ under
$\mathfrak t\to\mathfrak t/W_{Z_G(a)}$, using the localization
identifications of the two branches.
\end{enumerate}
\end{theorem}

The torus multiplication law is \cite[Thm.~4.1, (4.2)]{bfn-coulomb}.
For the open Poisson chart, integrality, and extension across the
hyperplanes, see \cite[Cors.~5.21--5.22 and Thm.~5.26]{bfn-coulomb}.

\begin{theorem}[Losev, invariant moment fibers {\cite{losev-fibers}}]\label{thm:input-invariant-fibers}
Let $G$ be connected complex reductive and $X$ a smooth irreducible affine
symplectic Hamiltonian $G$-variety. Write $\psi:X\to\mathfrak g^*/\!/G$
for the invariant moment map and $C_{G,X}$ for the spectrum of the
integral closure of $\psi^*\mathbb C[\mathfrak g^*]^G$ in
$\mathbb C[X]^G$. Then $\psi$ and its lift $\widetilde\psi:X\to C_{G,X}$
are equidimensional onto their images. Suppose in addition that $X$
has a commuting dilation which extends to $\mathbb A^1$ on $X/\!/G$,
with the moment map and the pullback of the symplectic form homogeneous
of the same positive degree. Then $C_{G,X}$ is the quotient of Losev's
Cartan space by its Weyl group. If moreover $X$ is algebraically
simply connected and its generic $G$-orbit is coisotropic, then
$C_{G,X}$ is smooth and the nonsmooth locus of $\widetilde\psi$ has
codimension at least two in $X$.
\end{theorem}

Equidimensionality holds under the initial hypotheses
\cite[Thms.~1.1 and 3.1]{losev-fibers}. The dilation gives the Cartan
quotient. Simple connectivity and coisotropy then give untwistedness of $X$
\cite[Defs.~1.2--1.3, Props.~2.32 and 5.7]{losev-fibers}.

\begin{theorem}[Braverman--Finkelberg--Nakajima, regular sheaf {\cite{bfn-ring}}]\label{thm:input-regular-sheaf}
Let $G$ be connected complex reductive, $R_G$ the Satake regular sheaf,
$\Psi$ the derived Satake equivalence from the spectral side and
$\Phi=C_{\check G}\circ\Psi^{-1}$ its Chevalley-twisted inverse.
For $F$ in the $G(\mathcal O)$-equivariant derived Satake category,
the enhanced functors
\[
 \Phi(F)\simeq\operatorname{RHom}(\mathbb D R_G,F)
 \simeq \operatorname{RHom}(\mathbb C_{\operatorname{Gr}_G},
                                      R_G\otimes^!F)
\]
are naturally isomorphic as $\check G$-equivariant dg modules over
$S=\operatorname{Sym}(\check{\mathfrak g}[-2])$.
For a ring object the isomorphisms preserve multiplication.
For two ring objects $A_1,A_2$, the equivariant cohomology algebra of
$A_1\otimes^! A_2$ is the cohomology of
\[
 \bigl(\Phi(A_1)\otimes^{\mathbf L}_{S}
                 C_{\check G}\Phi(A_2)\bigr)^{\check G}.
\]
Here the Chevalley involution twists the action on the second factor,
including its $S$-action.
\end{theorem}

The enhanced functors and their multiplications are compared in
\cite[Lem.~5.13(c) and Prop.~5.15(b)]{bfn-ring}. For the Chevalley
twist in the product formula, see \cite[Rem.~5.21 and erratum, p.~66]{bfn-ring}.

\begin{theorem}[Nakajima, composition on affine Grassmannians {\cite{nakajima-gluing}}]\label{thm:input-grassmannian-gluing}
Let $G_1,G_2,G_3$ be connected complex reductive groups. For $ij=12,23$,
let $N_{ij}$ be a smooth affine $G_i\times G_j$-variety, $M_{ij}=T^*N_{ij}$,
and $A_{ij}$ its ring object on $\operatorname{Gr}_{G_i}\times
\operatorname{Gr}_{G_j}$. Write $p_{ij}$ for the pair projections
from the triple product of Grassmannians, and set
\[
 B=p_{13*}(p_{12}^! A_{12}\otimes^!p_{23}^! A_{23}).
\]
For a ring object $A$ on $\operatorname{Gr}_K$, write $D_K(A)$ for
$\operatorname{Spec}H^*_{K(\mathcal O)}(\operatorname{Gr}_K,R_K\otimes^!A)$,
with $R_K$ the regular sheaf. Suppose the two endpoint algebras
are Tor-independent over $\operatorname{Sym}(\check{\mathfrak g}_2)$
for the two middle moment maps with the endpoint twist below. Then
there is a $\check G_1\times\check G_3$-equivariant isomorphism
\[
 D_{G_1\times G_3}(B)\simeq
 \bigl(D_{G_1\times G_2}(A_{12})\times
       D_{G_2\times G_3}(A_{23})\bigr)\mathbin{/\!/\!/}_0\check G_2 .
\]
The right side is the affine zero-level Hamiltonian reduction, with
the right endpoint action on the first space composed with the
Chevalley involution. If $G_2$ acts freely on $N_{12}\times N_{23}$
with smooth affine geometric quotient $Q$, then $B$ is the ring
object of $T^*Q$.
\end{theorem}

The endpoint algebras are the coordinate rings of the two factors on
the right. Their Tor-independence identifies the cohomology of the
derived tensor product over the middle moment algebra with their ordinary
tensor product \cite[\S5(viii), Rem.~5.21]{bfn-ring}. For the endpoint
action, the free quotient, and the comparison, see
\cite[\S\S4.1--4.3, Thm.~4.2]{nakajima-gluing}.

\begin{theorem}[Nakajima--Takayama, adjacent bow pieces {\cite{nakajima-takayama}}]\label{thm:input-bow-transition}
Let $\ell,m,m',n$ be nonnegative integers with $m+m'=\ell+n+1$.
In a type $A$ bow with zero parameters, the two-way piece followed by
the triangle of ranks $(\ell,m,n)$, reduced at the middle frame,
is $\mathrm{GL}_\ell\times\mathrm{GL}_n$-equivariantly
holomorphically symplectomorphic to the triangle followed by the
two-way piece of ranks $(\ell,m',n)$, reduced at the new middle frame.
The isomorphism preserves the endpoint operators.

For two nilpotent orbits $O_i\subset\mathfrak{gl}_{v_i}$, let
$Z_{\triangle}$ be the locus in a single triangle with endpoint
operators in $O_1,O_2$. Then
\[
  2\dim Z_{\triangle}\le
  \dim O_1+\dim O_2+v_1^2+v_2^2+v_1+v_2 .
\]
If $v_1=v_2=v$, the locus of pairs of opposite arrows $(C,D)$
with $(DC,CD)\in O_1\times O_2$ has dimension at most
$v^2+(\dim O_1+\dim O_2)/2$.
\end{theorem}

The change of middle rank is the Hanany--Witten transition
\cite[Prop.~7.1, (7.2)]{nakajima-takayama}. The two dimension bounds
come from \cite[Erratum~E.3, (E.1)--(E.2)]{nakajima-takayama}.

\subsection{Satake kernels and loop spaces}

\begin{theorem}[Drinfeld {\cite[Prop.~3.12, Thms.~6.3--6.4]{drinfeld-tate}}]\label{thm:input-loop-charts}
For a smooth affine variety $X$ over a field $k$, $LX$ is Tate-smooth.
For a closed affine embedding $X\subset\mathbb A^n$, the reduction of
$LX\cap t^{-h}L^+\mathbb A^n$ is Nisnevich locally a product
of an affine scheme of finite type with an affine space, possibly of
infinite dimension. A trivialization of the canonical bundle of $X$
determines a section of the dimension torsor on $LX$, compatible
with restriction to the bounded stages.
\end{theorem}

For the pole bounds, restriction of the dimension torsor, and the
dualizing complex normalized by a volume form, see
\cite[\S\S6.3.8, 6.6, 6.8 and 6.10]{drinfeld-tate}.

\begin{theorem}[Sakellaridis--Wang {\cite[Prop.~2.2.4, Thms.~2.2.5, 2.3.5, Prop.~2.3.7, Lemmas~2.3.9--10]{sakellaridis-wang}}]\label{thm:input-spherical-orbits}
Let $X$ be an affine spherical variety over an algebraically closed
field of characteristic zero, with open $G$-orbit $X^\bullet$ and
adapted base point $x_*$ in the open Borel orbit $X^\circ$.
The $G(k[[t]])$-orbits in $X^\bullet(k((t)))$ have representatives
$x_*t^\theta$, one for each cocharacter of the universal Cartan $T_X$
in the invariant valuation cone. Each orbit scheme is formally smooth
and open in its closure. In the affine spherical degeneration
$\mathfrak X\to A$, the open Borel chart is $B$-equivariantly
isomorphic over $A$ to $X^\circ\times A$. If
$i_\theta:LX\to L\mathfrak X$ is the map with parameter $t^{-\theta}$,
the orbit scheme of $x_*t^\theta$ is
$i_\theta^{-1}(L^+\mathfrak X^\bullet)$, where
$\mathfrak X^\bullet$ is the union of the open orbits of the fibers.
\end{theorem}

The stabilizer treated in \cite[Cor.~2.3.13]{sakellaridis-wang} is that
of $t^\theta$ under $LH$ on $\operatorname{Gr}_G$, for
$X^\bullet=H\backslash G$ with a simply transitive open Borel orbit.

\begin{theorem}[Chen--Yi {\cite[Thms.~35--36, Rem.~37]{chen-yi}}]\label{thm:input-placid-orbit-closures}
For smooth affine $X$ of finite type the pole stages of an affine
embedding give an ind-placid presentation of $LX$. For spherical $X$
as above the closure of a spherical loop orbit through
$x_*t^\theta$ is an irreducible placid scheme. Its inclusion in $LX$,
the open inclusion of the orbit in its closure, and the inclusions
between nested orbit closures are of finite presentation.
\end{theorem}

\begin{theorem}[Decomposition and Lefschetz splitting {\cite[Thm.~2.1.2, Cor.~2.2.1]{dc-semisimples}, \cite[\S2.2, (10)--(11)]{dcm-lefschetz}}]\label{thm:input-chart-decomposition}
For a proper map $f:Z\to T$ of complex algebraic varieties and a
semisimple perverse sheaf $K$ with rational or complex coefficients,
$Rf_*K$ splits into shifts of its semisimple perverse cohomology
sheaves. For $f$ projective, the class $\ell$ of a relatively ample
line bundle induces isomorphisms
$\ell^j:{}^pH^{-j}(Rf_*K)\simeq{}^pH^j(Rf_*K)$ for $j\geq0$.
More generally, in a triangulated category with a bounded
$t$-structure, a degree-two endomorphism of $F$ inducing these
isomorphisms on its cohomology objects gives a splitting
$F\simeq\bigoplus_i H^i(F)[-i]$.
\end{theorem}

\begin{theorem}[Derived Satake {\cite[Thms.~5, 6(a)]{bf-satake}, \cite[Thms.~6.6.1, 6.7.5]{bzsv}}]\label{thm:input-ambient-derived-satake}
For a connected complex reductive $G$ with pinned dual $P$, put
$B=\operatorname{Sym}(\operatorname{Lie}(P)[-2])$.
In the analytic normalization, derived Satake identifies the small
spherical convolution category with $\operatorname{Perf}_P(B)$ and
its Ind-completion with equivariant $B$-modules. A finite
representation $V$ corresponds to the free module $B\otimes V$,
and equivariant cohomology corresponds to restriction to a Kostant
section. With loop rotation the monoidal triangulated equivalence
uses perfect equivariant modules for the asymptotic enveloping
algebra. On free objects rotating equivariant cohomology identifies
with Kostant--Whittaker reduction by the filtered isomorphism
inducing the identity on the weight-graded pieces. In the
arithmetic shear the unrotated Satake equivalence over a finite
field intertwines Frobenius with the arithmetic action on the
sheared spectral category.
\end{theorem}

The filtrations on the two sides and their specialization at zero are
described in \cite[Lemmas~1, 6 and 9]{bf-satake}. The Frobenius actions
on representation labels are specified in \cite[Prop.~6.7.2]{bzsv}.

\begin{theorem}[Richarz--Scholbach {\cite[Cor.~2.20, Lemma~3.15, Cor.~6.6, Thm.~6.8]{motivic-satake}}]\label{thm:input-motivic-kernels}
Let $G$ be split reductive over a base as in
\cite[Notation~2.1]{motivic-satake}, in particular over a localized
ring of integers of a number field. The compact rational motivic
Satake category is tensor equivalent to finite representations of
Deligne's modified dual group $\widehat G_1$ over $\mathbb Q$,
with $\mathrm{IC}_\lambda(n)$ corresponding to $V_\lambda(n)$.
Pullback between connected bases satisfying those hypotheses gives
a tensor equivalence carrying each such intersection motive to the
one with the same label and twist. Pullback commutes with convolution.
Geometric $\ell$-adic realization of compact mixed Tate motives in
the perverse heart is exact, faithful and conservative.
\end{theorem}

Pullback on equivariant Tate motives is constructed in
\cite[Lem.~2.18]{motivic-satake}.

\begin{theorem}[Cass--van den Hove--Scholbach {\cite[Cor.~5.30, Thm.~6.18, Props.~6.22, 6.25--6.26]{integral-satake}}]\label{thm:input-integral-pinning}
For pinned split reductive $G$, motivic constant term for a
parabolic with Levi $M$ takes the integral Satake category of $G$
to that of $M$. The reconstructed integral Satake group is
canonically isomorphic, with its grading action, to the split
pinned dual group. For $G=\mathrm{PGL}_2$ the minuscule Schubert
variety is the relative projective line. Its two cohomology classes
give the weight lines of the standard dual representation. The
rank-one identifications and the identification on the torus
determine the graded isomorphism over $\mathbb Q$.
\end{theorem}

\begin{theorem}[Brion {\cite[Thm.~6.3, Rem.~6.4, (6.4)]{brion-rigidity}}]\label{thm:input-conjugacy-descent}
For connected reductive groups $H,K$ over an algebraically closed
field $k$ of characteristic zero, the scheme of group homomorphisms
$H\to K$ is locally of finite type and each connected component is
a single conjugacy orbit under $K$. For an algebraically closed
extension $k'/k$, extension of scalars gives a bijection on the
sets of conjugacy classes of homomorphisms.
\end{theorem}

\begin{theorem}[Haines {\cite[Prop.~11.6, Cors.~11.7, 11.15]{haines-pavings}}]\label{thm:input-integral-schubert-cells}
In the split partial affine flag variety over $\mathbb Z$, the
Iwahori cell of a minimal right coset representative has coordinates
given by an ordered product of affine root groups. These coordinates
lift the cell to the loop group. For every field $k$, the reduction
of the $k$-fiber of the integral Schubert scheme is the corresponding
Schubert variety over $k$.
\end{theorem}

\begin{theorem}[De Cataldo--Haines--Li {\cite[Thms.~2.1.2, 2.5.2(2), Lemmas~6.2.1, 6.2.3]{dchl}}]\label{thm:input-arithmetic-ic}
Let $f:Z\to Y$ be a proper map of varieties over a finite field
$k$, with $Z$ integral and $\ell$ invertible in $k$. Normalize
intersection complexes to be in degree zero on their smooth open
strata. Then $\mathrm{IC}_{f(Z)}$ is a direct summand of
$Rf_*\mathrm{IC}_Z$ in the mixed derived category over $k$.
For a split affine flag variety the fibers of the Demazure maps
to parahoric Schubert varieties formed from reduced expressions for
the parahoric-maximal representatives admit affine pavings over $k$
at the rational torus-fixed points. For a scheme with a split
affine paving over $k$, odd Borel--Moore homology vanishes and
the degree-$2i$ group is a sum of $\overline{\mathbb Q}_\ell(i)$.
\end{theorem}

\begin{theorem}[Braverman--Finkelberg--Nakajima {\cite[Prop.~2.1]{bfn-ring}, \cite[Cor.~5.22]{bfn-coulomb}}]\label{thm:input-coulomb-domain}
Let $H$ be a connected complex reductive group and $W$ a finite
dimensional representation. For the projection
$\pi:\mathcal R_{H,W}\to\mathrm{Gr}_H$ from the space of triples,
the renormalized direct image of the dualizing complex has a unital
associative convolution multiplication. Its equivariant cohomology
with this multiplication is the coordinate ring of the Coulomb
branch $\mathcal M_C(H,W)$, an integral scheme.
\end{theorem}

The maps that define the multiplication on the direct image are given
in \cite[(2.2)--(2.3)]{bfn-ring}.

\begin{theorem}[Ginzburg's graph restriction {\cite[Cor.~4.3.7, Lemmas~5.2.6, 6.3.1, (6.3.2)]{ginzburg-purity}}]\label{thm:input-pure-graph}
Let $i:\mathrm{Gr}_H\hookrightarrow\mathrm{Gr}_G$ come from an
inclusion of connected reductive groups with compatible maximal
tori, and write $T$ for the torus of $H$. For mixed Iwahori-equivariant
complexes $F$ on $\mathrm{Gr}_H$ and $D$ on $\mathrm{Gr}_G$,
suppose that $F$ is pointwise costalk-pure and $D$ pointwise
stalk- and costalk-pure in the sense of the source. Graph adjunction
identifies $H_T^\bullet(F\otimes^!i^!D)$ with the submodule of
\[
 H_T^\bullet(F)\otimes_{H_T^\bullet(\mathrm{pt})}H_T^\bullet(D)
\]
on which the two actions of $H_T^\bullet(\mathrm{Gr}_G)$ agree,
the first acting through restriction. For a costalk-pure spherical
Ind-object, spherical equivariant cohomology is a filtered union of
finite free modules over the equivariant cohomology of a point.
\end{theorem}

For the corresponding restriction formula in spherical equivariant
cohomology see \cite[Cor.~6.3.3]{ginzburg-purity}.

\begin{theorem}[The regular Satake object at the point {\cite[Rem.~1.3.3(ii), Thm.~2.1.2(ii), (2.1.4)]{ginzburg-purity}}]\label{thm:input-whittaker-point}
Let $G$ be connected reductive over $\mathbb C$, $P$ its dual and
$R_G$ the regular Satake ring object. The spectrum of
$H^\bullet_{L^+G}(\mathrm{Gr}_G,R_G)$ is the Whittaker space of
$P$ as a Hamiltonian Poisson $P$-variety, with the cohomological
bracket induced by loop rotation. In a Kostant trivialization it is
$P\times\mathfrak c$, where
$\mathfrak c=\operatorname{Lie}(P)^*/\!/P$. The spatial moment is
$(g,z)\mapsto\operatorname{Ad}_g^*\kappa(z)$ for the chosen
Kostant section $\kappa$.
\end{theorem}

The point is the case $H=G$ of \cite[(3.1.5)]{ginzburg-purity}.
The Hecke action and multiplication for the point period are described in
\cite[\S7.6.3, (8.15) and (8.17)]{bzsv}.

\begin{theorem}[The inducing symplectic space {\cite[(3.11), Thm.~3.6.1, Rem.~3.6.2]{bzsv}}]\label{thm:input-coisotropic-induction}
For a Hamiltonian space satisfying \cite[\S3.5.1]{bzsv} over
$\mathbb C$, fix a point in its closed orbit for the group and
grading action. Write $D$ for its stabilizer in the acting group
and $S$ for the symplectic normal fiber. The space is equivariantly
isomorphic, with its grading and Hamiltonian structure, to the
Whittaker induction of $S$ for the associated $(D,\mathfrak{sl}_2)$.
The inducing symplectic representation
$\widetilde S=(\mathfrak u/\mathfrak u^+)_f\oplus S$ of (3.11)
in the source is coisotropic for $D$.
\end{theorem}

\begin{theorem}[Hochschild cochains {\cite[(2.9)--(2.10)]{dolgushev2007}, \cite[Thm.~4.6(b)]{keller2018}}]\label{thm:input-hochschild-cochains}
For a smooth affine algebra $A$ in characteristic zero the
Hochschild--Kostant--Rosenberg map from polyvectors with zero
differential to Hochschild cochains is a quasi-isomorphism. In
degree two the inverse on cohomology takes a cocycle $c$ to the
biderivation $(a,b)\mapsto c(a,b)-c(b,a)$. For small dg categories
over a field, a dg bimodule inducing a derived Morita equivalence
induces an isomorphism of their Hochschild cochain complexes in the
homotopy category of $B_\infty$-algebras.
\end{theorem}

Keller realizes the Hochschild cochain complex using the diagonal
bimodule in \cite[\S4.2]{keller2018}.

\begin{theorem}[Satake duality on representation labels {\cite[(6.15)--(6.16), Prop.~6.7.2(a)]{bzsv}, \cite[Thm.~6.8]{motivic-satake}}]\label{thm:input-satake-trace}
On finite ordinary representation labels the parity-corrected
symmetric tensor Satake equivalence carries duals, evaluation and
coevaluation to those of the corresponding representations. In
particular closing the $V$-factor of an endomorphism $a$ of
$V\otimes W$, for finite ordinary representations $V,W$, has
underlying endomorphism of $W$
\[
 w\longmapsto\sum_i(e_i^\vee\otimes1)\,a(e_i\otimes w),
\]
where $(e_i)$ and $(e_i^\vee)$ are dual bases.
\end{theorem}

\subsection{Integral forms and specialization}

\begin{definition}[Distinguished split form at a chosen prime {\cite[Defs.~3.9.3, 3.9.5, 3.9.9(a)--(b), (3.41) and \S5.3.6]{bzsv}}]\label{def:input-bzsv-chosen-form}
Let $\mathcal D_{\mathbb C}$ be the datum of a complex hyperspherical
variety. Let $N_G$ be the product, without repetition, of $2$ and the
primes that are not very good for a simple factor of $G$. Set
$R_0=\mathbb Z[1/N_G]$ and $k=\overline{\mathbb F}_p$ with $p\nmid N_G$.
A distinguished split form arises by Whittaker induction from a split
datum $\mathcal D_k$ obtained by base change from an $R_0$-form of
$\mathcal D_{\mathbb C}$. Among all data over $k$ arising in such a
diagram, $\mathcal D_k$ must be unique up to isomorphism. Splitness
means that the acting group and the inducing subgroup are split.
A distinguished split polarization over $k$ is given by a polarized
datum over $k$ whose underlying datum satisfies these two conditions.
In the ordinary case its symplectic coefficient has a specified splitting
into two equivariant complementary Lagrangians.
\end{definition}

\begin{proposition}[Open Borel orbit of a distinguished polarization {\cite[Def.~3.7.1 and Prop.~3.7.4(a)--(b)]{bzsv}}]\label{prop:input-bzsv-polarized-orbit}
Let $G$ be complex connected reductive and let $T^*(X,\Psi)$ be a
distinguished polarization of a hyperspherical Hamiltonian $G$-variety.
Then $X$ is spherical and the stabilizer of a point of its open Borel
orbit in that Borel subgroup is connected.
\end{proposition}

\begin{proposition}[Weyl lattices and their characters {\cite[\S2.4, Thm.~3.4 and (3.2)]{andersen-kulkarni}}]\label{prop:input-integral-weyl-character}
Let $H_{\mathbb Z}$ be a split connected reductive group with a split
maximal torus and a choice of positive roots. For every dominant
character $\lambda$ of this torus there is a finite free integral
Weyl module $\Delta_{\mathbb Z}(\lambda)$. For each commutative ring
$R$ its scalar extension is the Weyl module $\Delta_R(\lambda)$.
In particular, on a trait each torus weight has the same multiplicity
in the geometric generic and special fibers, given by the coefficient
of that weight in the Weyl character of $\lambda$.
\end{proposition}

\begin{proposition}[Subgroups and maximal tori over a base {\cite[Lem.~2.2.4, Thm.~3.2.6, Prop.~4.1.10(1) and Thm.~5.3.5]{conrad2014}}]\label{prop:input-conrad-relative-subgroups}
Let $G$ be a reductive group scheme over a scheme $S$.
A monomorphism from a reductive $S$-group $H$ to $G$ is a closed
immersion. For a subtorus $T\subset G$, its scheme centralizer is
smooth, closed and finitely presented over $S$, with Lie algebra
$\operatorname{Lie}(G)^T$. The functor of maximal tori of a reductive
$S$-group is represented by a smooth surjective quasi-affine $S$-scheme.
If $S$ is affine and $\lambda$ is a cocharacter of $H$, then
$H\cap P_G(\lambda)=P_H(\lambda)$ scheme-theoretically, where
$P(\lambda)$ is defined by existence of the conjugation limit at zero.
\end{proposition}

\begin{proposition}[Affineness of the relative homogeneous quotient {\cite[Cor.~9.7.7]{alper}}]\label{prop:input-alper-affine-quotient}
Let $G\to S$ be a reductive group scheme and $H\subset G$ a smooth
closed subgroup scheme with geometrically connected fibers. Then the
fppf quotient $G/H$ is affine over $S$ if and only if $H$ is reductive
over $S$.
\end{proposition}

\begin{proposition}[Linearization of powers of color line bundles {\cite[Prop.~2.5, Lem.~2.13 and Thm.~2.14]{brion-linearization}}]\label{prop:input-brion-linearization}
Let $G$ be a connected linear algebraic group over an algebraically closed
field and $X$ a normal $G$-variety. If $n$ annihilates
$\operatorname{Pic}(G)$, then $\mathcal L^{\otimes n}$ admits a
$G$-linearization for every line bundle $\mathcal L$ on $X$.
\end{proposition}

\begin{theorem}[Toroidal embeddings and subdivisions {\cite[Thms.~4.3, 5.1, 5.2]{knop-embeddings}}]\label{thm:input-knop-toroidal-fan}
Let $Y$ be a spherical homogeneous space for a connected reductive group
over an algebraically closed field. Its normal toroidal embeddings are
classified, with the open orbit identified with $Y$, by finite rational
polyhedral fans of strictly convex cones in its invariant valuation cone.
The identity on $Y$ extends to a morphism of embeddings exactly when
each source cone is contained in a target cone. Such a morphism is
proper exactly when the two supports agree. An embedding is complete
exactly when its fan covers the valuation cone.
\end{theorem}

\begin{proposition}[Reduced stabilizer on a closed orbit {\cite[proof of Prop.~6.1(c)]{knop-localization}}]\label{prop:input-knop-closed-orbit}
Let $Y$ be spherical homogeneous over an algebraically closed field,
let $B$ have open orbit $Y^\circ$, and put
$P=\operatorname{Stab}_G(Y^\circ)_{\rm red}$. Choose a maximal torus
in $B$ and let $P^-$ be the corresponding opposite parabolic.
In a complete toroidal embedding of $Y$, each closed $G$-orbit is
$G/Q$ with $Q_{\rm red}=P^-$ after choosing the opposite Borel fixed
point as base point.
\end{proposition}

\begin{theorem}[Product chart at a separable closed orbit {\cite[Thms.~1.4 and 1.8]{huruguen}}]\label{thm:input-huruguen-product-chart}
Let $G$ be connected reductive over an algebraically closed field.
Let $X$ be a smooth simple toroidal embedding of a spherical homogeneous
$G$-space. Suppose its closed orbit is complete and separable. For a
point $x$ on this orbit choose a Borel $B$ with $Bx$ open in the orbit,
a maximal torus $T\subset B\cap G_x$, and the parabolic $P$ opposite to
$G_x$ containing $B$. Write $L$ for its Levi containing $T$.
Then $X_0=\{y\mid x\in\overline{By}\}$ is affine and $P$-stable.
It contains a smooth closed $L$-stable subvariety $Z$ on which $[L,L]$
acts trivially and $L/[L,L]$ has an open orbit. The action induces
$R_u(P)\times Z\simeq X_0$. Each $G$-orbit meets $Z$ in one $T$-orbit.
\end{theorem}

\begin{theorem}[Fourier--Deligne transform on finite vector bundles {\cite[Def.~1.2.1.1, Thms.~1.2.2.1, 1.2.2.4 and Prop.~1.2.3.1]{laumon-fourier}}]\label{thm:input-laumon-fourier-windows}
Let $S$ be separated of finite type over a perfect field of characteristic
$p>0$, let $\ell\ne p$, let $E=\overline{\mathbb Q}_\ell$, and fix a
nontrivial additive character $\psi\colon\mathbb F_p\to E^\times$.
For a vector bundle $V/S$ of constant rank $r$, write
$\mathcal F_V(K)=R\mathrm{pr}_{2!}
(\mathrm{pr}_1^*K\otimes\langle\ ,\ \rangle^*\mathcal L_\psi)[r]$
on $D_c^b(V,E)$, with target $D_c^b(V^\vee,E)$. Identifying
$V^{\vee\vee}$ with $V$, one has
$\mathcal F_{V^\vee}\mathcal F_V(K)\simeq(-1_V)^*K(-r)$.
For a linear map $f\colon V_1\to V_2$ of bundles of constant ranks
$r_1,r_2$, there is a functorial isomorphism
\[
 \mathcal F_{V_2}(Rf_!K)\simeq(f^\vee)^*\mathcal F_{V_1}(K)[r_2-r_1].
\]
For a subbundle $i\colon U\hookrightarrow V$ of rank $s$, with
annihilator $j\colon U^\perp\hookrightarrow V^\vee$, one has
$\mathcal F_V(i_*E_U[s])\simeq j_*E_{U^\perp}[r-s](-s)$.
Equivalently, the unshifted Fourier integral of $i_*E_U$ is
$j_*E_{U^\perp}[-2s](-s)$.
\end{theorem}

\begin{proposition}[A central cover separating the colors {\cite[Lem.~4.4.1]{bzsv}}]\label{prop:input-sw-colors-cover}
Let $O$ be the open orbit of a smooth affine spherical $G$-variety
over $\mathbb C$, with $G$ connected reductive. There exist a central
extension $G'\to G$ by a torus $Z'$ and a homogeneous $G'$-variety
$Y$ with an equivariant $Z'$-torsor $Y\to O$. The variety $Y$ has a
$G'$-eigenvolume. If $\mathcal D(Y)$ is its set of colors and
$\Lambda_Y$ its eigencharacter lattice, their orders freely generate
a direct summand of $\operatorname{Hom}(\Lambda_Y,\mathbb Z)$.
\end{proposition}

In the preliminary central extension $\pi:\widetilde G\to G$ with
simply connected derived group, the $\widetilde G$-stabilizer of a point
$x\in O$ is the full preimage $\pi^{-1}(G_x)$
\cite[\S5.3.2]{sakellaridis-wang}.

\begin{theorem}[Smooth toroidal compactification on the generic fiber {\cite[Thm.~2.2.5]{sakellaridis-wang}}]\label{thm:input-sw-generic-compactification}
Let $Y$ be the open $G$-orbit in an affine spherical variety over an
algebraically closed field of characteristic zero. Let $P$ preserve
its open Borel orbit. There exist a smooth proper toroidal embedding
$\overline Y$, a Levi $L\subset P$, a base point of the open Borel
orbit, and a smooth toric embedding $\overline A$ of the corresponding
quotient torus of $L$, such that the action on the open Borel orbit
extends to an open chart $\overline A\times R_u(P)\hookrightarrow
\overline Y$ for the right action. This chart meets each $G$-orbit in
its open Borel orbit. The support of the toric fan is the invariant
valuation cone of $Y$.
\end{theorem}

\begin{proposition}[Spherical roots under a central quotient {\cite[Def.~3.1 and Lem.~3.2]{knop-localization}}]\label{prop:input-knop-central-quotient}
Let $X_1\to X_2$ be a quotient of spherical $G$-varieties over an
algebraically closed field by a central subgroup scheme of $G$. Then
the sets of spherical roots in Knop's convention agree under pullback
of characters, $\Sigma(X_2)=\Sigma(X_1)$.
\end{proposition}

\begin{proposition}[Restrictions of associated coroots {\cite[Lems.~6.1, 6.4 and Def.~6.3]{knop-schalke}}]\label{prop:input-ks-associated-coroots}
Let $(\Xi,\Sigma,S^p)$ be a weak spherical datum for a based root
system $\Phi$. If $\sigma\in\Sigma\setminus\Phi$, there is a unique
unordered pair of strongly orthogonal positive roots $\gamma_1,\gamma_2$
with $\sigma=\gamma_1+\gamma_2$ for which
$\gamma_1^\vee-\gamma_2^\vee=\delta_1^\vee-\delta_2^\vee$
for some simple roots $\delta_1,\delta_2$, after ordering the pair.
Both $\gamma_i^\vee$ restrict to the same functional on $\Xi$, namely
$\chi\mapsto 2(\chi,\sigma)/(\sigma,\sigma)$ for a Weyl-invariant
inner product. For $\sigma\in\Sigma\cap\Phi$ the sole associated
coroot is $\sigma^\vee$.
\end{proposition}

\section{Local models and criteria for the primitive cases}\label{sec:15-primitive-inputs}

We retain the ordinary cotangent polarization and the inverse-right action.
The classification of primitive triples gives a Lie algebra inclusion and a
module. To recover the coefficient and its spatial moment we also need the
characters of the stabilizer, the orders of the colors, and the action of
the center on the Hamiltonian model.

\subsection{Spherical subgroups, weights and valuations}

For a spherical homogeneous space $G/H$, the colors are its Borel-stable
prime divisors. The weight monoid of an affine spherical variety records
the highest weights occurring in its coordinate ring. The extended weight
monoid of $G/H$ also records the right $H$-character of a semi-invariant
on $G$.

\begin{proposition}[Wonderful normalizers and their spherical systems
{\cite[Prop.~2.3 and \S\S2--3]{bravi2015}}]\label{prop:input-hom-wonderful-normalizer}
Let $H$ be a spherical subgroup of a complex semisimple group $G$.
Then $N_G(H)$ is wonderful and spherically closed. For reductive
wonderful subgroups of adjoint semisimple groups, the spherical systems
are the direct products of the systems listed in \cite[\S3]{bravi2015}.
\end{proposition}

The spherical system here belongs to the normalizer. Passing to the
original stabilizer also requires the lattice of eigencharacters of
$G/H$.

\begin{proposition}[Strictly irreducible homogeneous spaces
{\cite[\S1.4, Table~1]{avdeev2010}}]\label{prop:input-hom-strictly-irreducible}
Let $G$ be a simply connected nonsimple complex semisimple group
and $H$ a connected reductive spherical subgroup. Suppose
$G/N_G(H)^\circ$ is irreducible in the sense of local products.
If $G/H$ is symmetric, it is a simple diagonal space
$(L\times L)/\operatorname{diag}L$. Otherwise $(G,H)$ is one of the
eight pairs in Avdeev's Table~1, with extended weight monoid freely
generated by the weight--character pairs in its row.
\end{proposition}

For a character graph, the right character in each generator specifies
the action of the abelian quotient of $H$ on its semi-invariant.

\begin{proposition}[Knop--Van Steirteghem {\cite[Lemmas~7.1--7.2]{kvs}}]\label{prop:input-mixed-substitutions}
Fix an inclusion $\mathfrak h_0\subseteq\mathfrak g_0$ of complex
semisimple Lie algebras. Adjoin it as a direct summand to each inclusion
below and retain the same module $V$ throughout each equivalence.
For $m\ge1$ and an $(\mathfrak{sl}_2\oplus\mathfrak h_0)$-module $V$,
the identity inclusion on $\mathfrak{sl}_2$ gives a primitive spherical
triple if and only if
$\mathfrak{sp}_{2m}\oplus\mathfrak{sl}_2\subset\mathfrak{sp}_{2m+2}$
does, with $\mathfrak{sp}_{2m}$ acting trivially.
For an $(\mathfrak{so}_6\oplus\mathfrak h_0)$-module $V$, the inclusion
$\mathfrak{so}_6\subset\mathfrak{so}_7$ gives a primitive spherical
triple if and only if the identity inclusion on $\mathfrak{so}_5$ does
after restriction and the only $\mathfrak{so}_5$-constituents are
trivial or spin. In this case the $\mathfrak{so}_6$-constituents are
trivial or half-spin.
\end{proposition}

The substitutions preserve the indicated action on the fiber at the
Lie algebra level. On a central quotient the tensor factors of each
fiber summand must have trivial combined character on the kernel.

\begin{proposition}[Regularity of a spherical subgroup's maximal torus
{\cite[\S2.3, Lemma]{brion-regular-torus}}]\label{prop:input-brion-regular-torus}
Let $G$ be a connected complex semisimple group, $H\subset G$ a
reductive spherical subgroup, and $T_H$ a maximal torus of $H$.
Then $Z_G(T_H)$ is a maximal torus of $G$. For every subtorus
$S\subset T_H$, the group $Z_H(S)$ is reductive and spherical in $Z_G(S)$.
\end{proposition}

For a connected reductive ambient group we apply Brion's lemma to the
image of $H$ in the adjoint group. Both groups have the same flag
variety, and every ambient root factors through the adjoint quotient.
Thus no ambient root vanishes identically on $\operatorname{Lie}(T_H)$.

\begin{proposition}[Benoist--Kobayashi {\cite[Prop.~2.10 and Thms.~3.4, 5.1, 1.6]{benoist-kobayashi-iv}}]\label{prop:input-mixed-temperedness}
Let $G$ be a real algebraic Lie group, $H$ an algebraic subgroup and
$W$ a finite-dimensional algebraic real $H$-module. Choose maximal
reductive subgroups $S\subset H$, $L\subset G$ with $S\subset L$.
For a real module $E$ let $\rho_E(Y)$ be half the sum of the absolute
values of the real parts of the eigenvalues of $Y$ on $E$, counted with
multiplicity. Then the restriction to $L$ of
$\operatorname{Ind}_H^G L^2(W)$ is tempered exactly when
\[
 \rho_{\mathfrak l}(Y)\le
 2\rho_{\mathfrak g/\mathfrak h}(Y)+2\rho_W(Y)
 \qquad(Y\in\mathfrak s).
\]
For complex algebraic $G,H$ and $W=0$, this temperedness is equivalent
to the closure of the adjoint orbit of $\mathfrak h$ in the Grassmannian
containing a solvable Lie algebra. For complex semisimple $G$ it is
also equivalent to $\mathfrak h\cap\mathfrak n=0$ for some maximal
unipotent Lie algebra $\mathfrak n\subset\mathfrak g$.
When $G$ is complex semisimple and $H$ is reductive, this transversality
condition is equivalently $\rho_{\mathfrak h}\leq\rho_{\mathfrak g/\mathfrak h}$
on the real cocharacter space of a maximal torus of $H^\circ$, using
complex weight multiplicities on both sides.
\end{proposition}

In a complex spherical bundle the open homogeneous orbit has full measure for a
smooth eigenmeasure. We may compute the $L^2$-representation on that
orbit with the induced measure class. On the real cocharacter space of
a complex torus, passage to the underlying real module doubles each
complex weight multiplicity.

\begin{proposition}[Uniqueness from the weight monoid
{\cite[Thm.~1.3]{losev-uniqueness}}]\label{prop:input-hom-weight-monoid}
Two smooth affine spherical varieties for the same connected complex
reductive group are equivariantly isomorphic if their weight monoids
for the same Borel subgroup coincide.
\end{proposition}

For a central form of the group this comparison takes place in its
character lattice. A rational cone alone leaves the index of the
lattice generated by the monoid undetermined.

\begin{proposition}[Pezzini--van Pruijssen {\cite[Prop.~5.2]{pezzini2023}}]\label{prop:input-mixed-extended-weights}
Let $G$ be a simply connected semisimple complex group, $B$ a Borel,
and $K$ a spherical subgroup. For each color $D$ of $G/K$ take a
defining equation of its pullback to $G$, and let
$(\omega_D,\chi_D)$ be its left $B$-weight and right $K$-character
in the conventions of \cite[\S5]{pezzini2023}. These pairs freely
generate the monoid of weights of left $B$- and right $K$-semi-invariant
functions on $G$.
\end{proposition}

For example, fix $q\geq1$ and in the block subgroup
$\mathrm{Sp}_2\times\mathrm{Sp}_{2q}\subset\mathrm{Sp}_{2q+2}$ take
the stabilizer of a line in each block. The resulting homogeneous space
has five colors for $q>1$ and four for $q=1$. Its right characters
belong to the line parabolics. Recovering the two affine fiber degrees
requires lifting those characters to the two scalar factors with the
specified right action \cite[Appendix~B.7.6]{pezzini2023}.

\begin{proposition}[The parabolic preserving the open Borel orbit {\cite[Def.~1.5, Prop.~2.20(1)]{pezzini2019}}]\label{prop:input-linear-preserving-roots}
Let $X$ be an affine spherical variety for a connected complex reductive
group, and let $\Gamma$ be its weight monoid. The simple roots of the
standard Levi preserving its open Borel orbit are precisely the $\alpha$
such that $\langle\alpha^\vee,\lambda\rangle=0$ for every $\lambda\in\Gamma$.
\end{proposition}

It suffices to pair each simple coroot with the monoid generators.
The roots for which all pairings vanish are the passive nodes of
the spherical system.

\begin{proposition}[Arzhantsev--Avdeev {\cite[Props.~4.2, 4.10 and Cor.~4.11]{arzhantsev-avdeev}}]\label{prop:input-mixed-tail-cone}
Let $X$ be a normal affine spherical variety for a connected complex
reductive group. Write $A_\lambda\subset\mathbb C[X]$ for the simple
summand of highest weight $\lambda$. Let $C$ be the rational cone
generated by $\lambda+\mu-\nu$ with
$A_\nu\subseteq A_\lambda A_\mu$, the latter denoting the span of products.
Then $C$ is the negative dual of the invariant valuation cone. Its
primitive extremal generators in the eigencharacter lattice are the
spherical roots. A simple root moves two colors exactly when it is
one of these spherical roots.
\end{proposition}

The occurrence of $A_\nu$ in a product supplies a vector in the tail
cone. A wall normal is the primitive generator of an extremal ray in
the eigencharacter lattice. The support table below uses the ambient
root lattice to normalize the same ray.

\begin{proposition}[Knop--Schalke {\cite[Def.~5.1, Table~1, Prop.~5.4 and Lemma~5.5]{knop-schalke}}]\label{prop:input-mixed-root-support}
For a complex spherical $G$-variety let $S^p$ be the simple roots
whose minimal parabolics preserve the open Borel orbit. Normalize
each spherical root to be primitive in the ambient root lattice.
For each normalized root, its support, its coefficients there and
the passive nodes in its support form a row of
\cite[Table~1]{knop-schalke}. Distinct normalized roots have
nonpositive inner product for a Weyl-invariant scalar product.
\end{proposition}

The table restricts the possible support and passive nodes of a new
ray. Its occurrence still requires a tail or a calculation of the
valuation cone.

\begin{proposition}[The Levi at a higher even-sphere wall {\cite[Rem.~4.3.6]{bzsv}}]\label{prop:input-linear-sphere-levi}
Let $\gamma$ be the spherical root of a parabolic localization of even
sphere type $\mathrm{SO}_{2n}\backslash\mathrm{SO}_{2n+1}$, $n\ge2$,
or $\mathrm{SL}_3\backslash G_2$. Every simple root in its support
orthogonal to $\gamma$ belongs to the Levi preserving the open Borel orbit.
\end{proposition}

A nonzero pairing between a monoid generator and one of these
orthogonal simple coroots therefore rules out the proposed sphere
localization.

\begin{proposition}[Knop's little Weyl group {\cite[\S4.2]{bzsv}}]\label{prop:input-mixed-cotangent-weyl}
Let $X$ be a smooth affine spherical variety for a connected complex
reductive group $G$. Let $\Lambda_X$ be its lattice of rational Borel
eigencharacters and put $\mathfrak a_X^*=\Lambda_X\otimes\mathbb C$.
The normalized invariant moment base of $T^*X$ is
$\mathfrak a_X^*/W_X$, with $W_X$ acting as a finite reflection group.
Its dual action on $\operatorname{Hom}(\Lambda_X,\mathbb Q)$ has
the cone of invariant valuations as a fundamental chamber.
\end{proposition}

Knop identifies the reflection group in \emph{Weylgruppe und
Momentabbildung}, \S6, S\"atze~6.4 and~6.6, and the valuation chamber in
\emph{The asymptotic behavior of invariant collective motion},
Theorem~7.4. To read the group in ordered moment coordinates, one
identifies its fixed field inside $\mathbb C(\mathfrak a_X^*)$.

\subsection{Representations and branching rules}

In Knop's tables each irreducible summand has an independent scalar.
We write $s_\beta$ for reflection in a root $\beta$ and $s'_{12}$ for
the transposition of the two coordinates in the $\mathrm{GL}_2$ factor.

\begin{proposition}[Basic weights and little reflections {\cite[Thm.~5.2]{knop1998}}]\label{prop:input-linear-basic-weights}
For an indecomposable saturated multiplicity-free complex representation,
the tables of \cite[pp.~312--316]{knop1998} give, up to geometric
equivalence, the indecomposable generators of the weight monoid and
the simple reflections of the little Weyl group. In particular, for
$\mathrm{Sp}_{2r}\times\mathrm{GL}_2$ on
$\mathbb C^{2r}\otimes\mathbb C^2$, $r\ge2$, the basic weights in
Knop's convention are $\omega_1+\omega'_1,\omega_2+\omega'_2,\omega'_2$,
with $\omega'_j$ the highest weight of $\bigwedge^j\mathbb C^2$.
The simple reflections are $s_{x_1-x_2}s'_{12}$ and $s_{x_1+x_2}$,
where $x_i$ are the symplectic torus coordinates.
\end{proposition}

Here the two weights containing $\omega'_2$ have scalar degree two.
To use the table on a given central form, we pull its characters back
along the specified action of the scalar tori.

\begin{proposition}[Prime weights for the four-space tensor {\cite[Ex.~2.1, Table~2]{gagliardi-smooth}}]\label{prop:input-linear-four-space-primes}
For $\mathrm{SL}_n\times\mathrm{Sp}_4\times\mathbb G_m$ on
$\mathbb C^n\otimes\mathbb C^4$, $n\ge4$, write $\omega_i,\omega'_j$
for the respective fundamental weights and $\varepsilon$ for the scalar
character in the convention of \cite[Table~2]{gagliardi-smooth}.
Put $\omega_4=0$ for $n=4$. The six Borel prime divisors have weights
\[
 \omega_1+\omega'_1+\varepsilon,\quad
 \omega_2+\omega'_2+2\varepsilon,\quad \omega_2+2\varepsilon,\quad
 \omega_3+\omega'_1+3\varepsilon,\quad
 \omega_1+\omega_3+\omega'_2+4\varepsilon,\quad \omega_4+4\varepsilon .
\]
The spherical roots are the first three linear and the two symplectic
simple roots. The last divisor is group-stable precisely for $n=4$.
\end{proposition}

At $n=4$ the determinant has only a scalar character, and its divisor
contributes a boundary valuation. For $n>4$ the same generator carries
the nonzero $\mathrm{SL}_n$-weight $\omega_4$ and gives a color.

\begin{proposition}[Molev {\cite[Thm.~2.1 and (2.2)]{molev2006}}]\label{prop:input-mixed-linear-branching}
For $n\ge2$, let $L(\lambda)$ be a finite-dimensional irreducible
$\mathfrak{gl}_n(\mathbb C)$-module of highest weight
$(\lambda_1,\ldots,\lambda_n)$. Its restriction to the upper left
$\mathfrak{gl}_{n-1}$ contains $L(\mu)$ once for each $\mu$ with
$\lambda_i-\mu_i,\mu_i-\lambda_{i+1}\in\mathbb Z_{\ge0}$
for $1\le i<n$, and has no other constituents.
\end{proposition}

Adding the same complex number to every entry of $\lambda$ and $\mu$
preserves the interlacing differences. For an algebraic
$\mathrm{GL}_n$-module, tensoring with $\det^k$ for $k\in\mathbb Z$
shifts every entry of both weights by $k$, since $\det^k$ restricts
to $\det^k$ on the upper-left block. This character descends to a
central quotient precisely when it is trivial on the kernel.

\begin{proposition}[Avdeev {\cite[Thm.~4(a)]{avdeev2010}}]\label{prop:input-mixed-spin-branching}
Let $x=(x_1,x_2,x_3)$ be a dominant highest weight of
$\mathrm{Spin}_7$ in orthogonal coordinates. The restriction to
$\mathrm{Spin}_6$ is multiplicity free. Its highest weights are
precisely the triples $u$ satisfying
\[
 x_1\ge u_1\ge x_2\ge u_2\ge x_3\ge |u_3|,
 \qquad u_i-x_i\in\mathbb Z\quad(1\le i\le3).
\]
\end{proposition}

The inequalities allow either sign of the last coordinate. The
integrality condition keeps each constituent in the same integral or
half-integral weight class as $x$.

\subsection{Satake polynomials, colors and unramified densities}

The same weight polynomial occurs in the cohomology of a Schubert stalk
and in the coefficient of a spherical Hecke function. We give both
normalizations so that the powers of the residue cardinality can be
compared with cohomological degrees.

\begin{proposition}[Lusztig--Kato stalk formula
{\cite[\S\S2.4--2.6, Thms.~2.5, 2.7]{bf-stalks}}]\label{prop:input-hom-schubert-stalk}
Let $\mu\leq\lambda$ be dominant coweights of a connected complex
reductive group. Let $i_\mu$ be the inclusion of $t^\mu$ in its affine
Grassmannian and let $\mathrm{IC}_\lambda$ have perverse normalization and rational coefficients.
Put $d_\mu=\langle 2\rho,\mu\rangle$. Then
$H^j(i_\mu^*\mathrm{IC}_\lambda)$ vanishes unless
$j=-d_\mu-2i$ for some $i\geq0$, and
\[
 \sum_{i\geq0}\dim H^{-d_\mu-2i}(i_\mu^*\mathrm{IC}_\lambda)q^i
   = K_{\lambda,\mu}(q).
\]
Here $K_{\lambda,\mu}$ is Lusztig's weight multiplicity polynomial
for the dual root datum.
In particular the stalks on the Schubert variety have parity
$\dim\operatorname{Gr}^{\lambda}$.
\end{proposition}

Braverman and Finkelberg shift the stalk by $-d_\mu$ to remove the
dimension of the stratum through $t^\mu$. They attribute the
stalk-polynomial identity in this normalization to Lusztig
\cite[\S2.4 and the note after Thm.~2.7]{bf-stalks}.

\begin{proposition}[Casselman--Cely--Hales {\cite[Thm.~1.9.1]{casselman-cely-hales}}]\label{prop:input-mixed-inverse-satake}
Let $G$ be split connected reductive over a nonarchimedean local field
with residue cardinality $q$, and normalize a hyperspecial subgroup
$K$ to have volume one. For dominant cocharacters $\lambda,\mu$, the
coefficient of $1_{K\mu(\varpi)K}$ in the inverse normalized Satake
transform of the irreducible dual character of highest weight $\lambda$
is $q^{-\langle\rho_G,\mu\rangle}K_{\lambda,\mu}(q^{-1})$.
Here $\varpi$ is a uniformizer, $\rho_G$ is the half-sum of positive
roots of $G$, and $K_{\lambda,\mu}$ is Lusztig's weight polynomial
for the dual root system.
\end{proposition}

Thus a term of degree $i$ in the stalk polynomial contributes a power
$q^{-i-\langle\rho_G,\mu\rangle}$ to the normalized Hecke coefficient.

\begin{proposition}[Weights of the color crystal
{\cite[Thm.~7.1.9, Cors.~7.1.12, 7.3.4]{sakellaridis-wang}}]\label{prop:input-hom-color-crystal}
Let $X^\bullet=H\backslash G$ be an affine spherical homogeneous space
over $\mathbb C$ whose open Borel orbit is simply transitive and whose
simple roots are all spherical of type~$T$. Write $\mathcal D$ for
its colors and $\nu_D$ for their valuations. For each distinct dominant
Weyl translate $\lambda$ of a $\nu_D$, let $V_\lambda$ be the simple
dual-group representation of highest weight $\lambda$. Then each
$\lambda$ is minuscule, and the weights of the crystal
$B_{X^\bullet}$ are exactly the union of the weights of these
$V_\lambda$. The crystal has one element of weight $\lambda$, or two
if $2\lambda$ is a coroot.
\end{proposition}

The weight support comes from Theorem~7.1.9(i), and the multiplicity
on a Weyl translate of a color comes from part~(iii). In the affine
homogeneous case Corollary~7.3.4 gives minusculeness, so every weight
of an indicated irreducible is on its highest-weight orbit
\cite[Thm.~7.1.9, Cors.~7.1.12, 7.3.4]{sakellaridis-wang}.

For the rank-one horocycle calculation in the proof over $\mathbb C$,
we choose an auxiliary finite-field model. Over the algebraic closure
we require the open Borel orbits of its affine degeneration to form a
$B$-equivariant product over the base. We also require a smooth
toroidal compactification of the open $G$-orbit with a chart given by
the product of a smooth toric variety and the unipotent radical of the
parabolic preserving the open Borel orbit
\cite[Prop.~2.2.4, Thm.~2.2.5 and \S9.1]{sakellaridis-wang}.
For a boundary generator $\theta$, we use the irreducible dual-group
module of lowest weight $\theta$.

\begin{proposition}[Sakellaridis--Wang {\cite[Thms.~1.1.2 and 1.1.4]{sakellaridis-wang}}]\label{prop:input-mixed-horocycle}
Let $X$ be affine spherical over a finite field of order $q$, with
split connected reductive group $G$, universal Cartan $T_X=T$,
$\check G_X=\check G$, and open orbit $X^\bullet=H\backslash G$.
Assume that over the algebraic closure the affine degeneration and
the toroidal local structure of $X^\bullet$ satisfy the
positive-characteristic hypotheses of \cite[\S2.2]{sakellaridis-wang}.
Take a $G$-eigenvolume of eigenmeasure character $\eta=|e^h|$ for
an algebraic character $h$ of $G$. On the color-separating cover assume
the valuation monoid of the affine closure $Y$ of the open orbit is
freely generated by its color valuations. Write $\delta$ for the Borel
modulus, $\pi:X\to X/\!/N$ for the quotient by the maximal unipotent,
and $\Phi_0$ for the arc IC function, with $N(\mathcal O)$ of volume one.
There is a Frobenius-equivariant positive weight space $V_Y^+$ for the
dual torus. It is a direct sum of lines
$\overline{\mathbb Q}_{\ell}(\tfrac12)$ indexed by its multiset
of weights. Frobenius permutes the indices compatibly with its action
on the dual torus and acts on the common half-Tate line by $q^{-1/2}$.
Its basis-color weights have multiplicity one, its other
weights lie in the nonzero valuation monoid, and the multiplicities
in $V_Y^+\oplus(V_Y^+)^*$ are Weyl invariant.
For the additional minimal antidominant generators
$\theta\in D^G_{\rm sat}(X)$ of the valuation monoid of $X$, put
\[
 V_X^+=V_Y^+\oplus\bigoplus_{\theta}
 V_{\theta}\bigl(\langle h+2\rho_G,\theta\rangle/2\bigr),
\]
where $V_\theta$ has lowest weight $\theta$ and parentheses denote
Tate twist. With $\operatorname{tr}_{\check T}$ the Frobenius trace
taken on each weight space and $\check{\mathfrak n}$ the positive
nilpotent Lie algebra of the dual group, one has
\[
 (\eta\delta)^{1/2}\pi_!\Phi_0=
 \frac{\operatorname{tr}_{\check T}(\mathrm{Fr},\operatorname{Sym} V_X^+)}
      {\operatorname{tr}_{\check T}(\mathrm{Fr},
                    \operatorname{Sym}(\check{\mathfrak n}(1)))} .
\]
\end{proposition}

On the separating cover the homogeneous summands carry the half-Tate
twist. Frobenius permutes their lines and may exchange the two colors
at a nonsplit wall. In the formula on $X$ one pushes the weights forward
along the map of cocharacter lattices with this permutation action
\cite[(1.5), Rem.~2.1.2 and \S5.3]{sakellaridis-wang}.

For the homogeneous Plancherel formula let $L(X)$ be the standard
Levi of the parabolic preserving the open Borel orbit. Write
$\delta_{(X)}$ for the modulus of $B\cap L(X)$. The base point is an
integral point of the open Borel orbit. The standard Iwahori subgroup
is the inverse image of the residue-field Borel in $G(\mathcal O)$
\cite[\S\S1.7, 3.4 and \S9, before (9.1)]{sakellaridis-spherical-functions}.

\begin{proposition}[Unramified spherical Plancherel measure
{\cite[Thms.~6.3.2, 7.2.1, 9.0.1]{sakellaridis-spherical-functions}}]\label{prop:input-hom-unramified-density}
Let $X=H\backslash G$ be affine spherical over an unramified
extension of $\mathbb Q_p$, with $G$ split reductive and $G_{\rm der}$
simply connected. Suppose the integral models and measures satisfy
\cite[\S1.7, Axioms~2.2.1, 2.4.1--2.4.2]{sakellaridis-spherical-functions},
the open Borel orbit is a single rational orbit, there are no type-$N$
roots, and the support Levi of each simple spherical root is classical.
Suppose the virtual weighted colors satisfy
\cite[Statement~7.1.5]{sakellaridis-spherical-functions}.
Use Sakellaridis's positive virtual colors $\Theta^+$,
positive spherical coroots $\check\Phi_X^+$ and normalizations
$c,Q_{P(X)}$ of (7.3) and (9.2). Put
\[
 \beta(\chi)=
 \frac{\prod_{\gamma\in\check\Phi_X^+}(1-e^\gamma(\chi))}
      {\prod_{(\theta,\epsilon,r)\in\Theta^+}
           (1-\epsilon q^{-r}e^\theta(\chi))}.
\]
Here $q$ is the residue cardinality. Normalize the invariant measure
on $X$ to give volume one to the orbit of the integral base point
under the standard Iwahori subgroup.
For spherical functions normalized to equal one at the base point,
the unramified Plancherel measure is the pushforward of
\[
 \frac{c^2\beta(\chi)\beta(\chi^{-1})}{Q_{P(X)}|W_X|}\,d\chi
\]
from the compact torus of unitary unramified characters, under
$\chi\mapsto[\delta_{(X)}^{1/2}\chi]$. Here $d\chi$ is probability
Haar measure.
\end{proposition}

To identify a leading coefficient of this density with a Betti Schubert
sum, one must compare the orbit volumes in this normalization, the
inverse Satake factor $q^{-\langle\rho_G,\mu\rangle}$ and the shift
$\langle\val\eta(g)\rangle$ for the algebraic eigenvolume character in
Notation~\ref{not:hecke}. The character sum and the integral must
use the same integral lattice and account for any ineffective central
torus parameters.

\begin{proposition}[Ben-Zvi--Sakellaridis--Venkatesh {\cite[(9.7), Prop.~9.3.3 and \S9.3.9]{bzsv}}]\label{prop:input-mixed-plancherel}
In the split unramified setting of \cite[\S9.3]{bzsv}, let $X$ be
smooth affine spherical with hyperspherical cotangent bundle and
$\check G_X=\check G$. On the compact dual Cartan, with Haar probability
measure $dt$ and Weyl group $W$, the unramified density for the basic
function is the pushforward to the Weyl quotient of
\[
 \frac{1}{|W|}\,
 \frac{\det(1-t\mid\check{\mathfrak g}/\check{\mathfrak t})}
      {\det(1-(t,q^{-1/2})\mid S'_X)}\,dt .
\]
Here $S'_X$ has grading one. For the affine closure $Y$ of the open
orbit, the weight support of $S'_Y$ equals that of the prescribed
coefficient $S_Y$, with the prescribed multiplicities on the Weyl
translates of the type~$T$ color valuations. If these weights are
minuscule, $S'_Y=S_Y$ as torus representations. Equality on $Y$
implies equality on $X$ by the boundary-divisor rule.
\end{proposition}

In the minuscule case the multiplicities on the color orbits account
for every factor of the homogeneous determinant. An interior weight
in a nonminuscule representation requires its own multiplicity before
one can identify the two determinants.

\subsection{Hamiltonian induction and period models}

We use the coadjoint conventions of Notation~\ref{not:slice}.
The associated vector bundle describes the underlying variety of a
linear Whittaker induction. Its Hamiltonian moment is read in the
spatial frame.

\begin{proposition}[Affineness of linear Whittaker induction {\cite[(3.16), Lem.~3.4.9]{bzsv}}]\label{prop:input-linear-affine-induction}
Let $P$ be connected complex reductive, let $D\subset P$ be reductive, let $(e,h,f)$ be an Arthur triple commuting
with $D$, and let $S$ be a symplectic $D$-module over $\mathbb C$.
As a $P$-variety the neutral Whittaker induction is isomorphic to
\[
 P\times^D\bigl(S\oplus(\mathfrak d^\perp\cap\pLie^{*,e})\bigr).
\]
In particular it is smooth and affine.
\end{proposition}

The vector bundle identification uses a splitting of the covector
coordinates. The spatial moment is canonical in the coadjoint slice
description. For a homogeneous space, write $\kappa_{\check G}$ for the
pinned coadjoint Kostant section. A representative in the homogeneous
Whittaker presentation consists of a spatial frame $g\in\check G$, a
point $b\in\mathfrak c_{\check H}$ and an element $h\in(J_{\check H})_b$.

\begin{proposition}[The moment in the homogeneous Whittaker presentation
{\cite[Thm.~2.1.2(ii), (2.1.4), (3.1.5)]{ginzburg-purity}}]\label{prop:input-hom-whittaker-moment}
For a closed inclusion of connected complex reductive groups $H\subset G$,
the comparison in Theorem~\ref{thm:input-homogeneous-whittaker}
is Hamiltonian Poisson. In the pinned Kostant frame its
$\check G$-moment map is induced by
$(g,b,h)\mapsto\operatorname{Ad}_g^*\kappa_{\check G}(r(b))$,
where $r:\mathfrak c_{\check H}\to\mathfrak c_{\check G}$ is the map
on bases.
\end{proposition}

For $x\in\check{\mathfrak g}$ the corresponding linear moment function
has value $\langle\kappa_{\check G}(r(b)),\operatorname{Ad}_{g^{-1}}x\rangle$.
The invariant moment value is $r(b)$.

\begin{proposition}[The quotient of a coisotropic Hamiltonian variety
{\cite[\S3.5.2, Prop.~3.5.3]{bzsv}}]\label{prop:input-hom-coisotropic-quotient}
Let $M$ be a smooth irreducible affine Hamiltonian variety for a
connected complex reductive group $G$. Assume its moment map is
homogeneous of positive degree for a commuting dilation scaling the
symplectic form, its image meets the nilcone, and its generic
$G$-orbit is coisotropic. Then $M/\!/G$ is the base of the normalized
invariant moment map, finite over the image in
$\mathfrak g^*/\!/G$. The generic fiber of the normalized map
contains an open $G$-orbit.
\end{proposition}

The open-orbit conclusion concerns the generic fiber. Determining the
sheets and their inertia along a particular ambient root hyperplane
requires the local moment model on that hyperplane.

\begin{proposition}[The group period]\label{prop:input-group-period}
Let $J$ be a connected complex reductive group, let $J\times J$ act on
$J$ by $(a,b)x=axb^{-1}$, and fix a pinning of its dual $\check J$.
Let $d$ denote the duality involution of $\check J$ in
\cite[\S2.3.2]{bzsv}. Then the prescribed Hamiltonian dual is
$T^*\check J$ with the cotangent lift of $(a,b)y=ay\,d(b)^{-1}$
\cite[\S7.6.2]{bzsv}. Its adapted subgroup is
$\{(a,d(a)):a\in\check J\}$, its Arthur homomorphism is trivial,
and its symplectic coefficient is zero.
\end{proposition}

Indeed, the zero section is a Lagrangian orbit. At the identity its
stabilizer is the displayed graph, its moment is zero, and its symplectic
normal space is zero. These are the inducing data of
\cite[Thm.~3.6.1]{bzsv}. The cotangent fiber
$\operatorname{Lie}(\check J)^*$ has dilation weight two.
The involution $d$ acts on the pinned maximal torus by $t\mapsto w_0(t^{-1})$
and differs from pinned opposition by an inner automorphism. In
particular it inverts the center.

\begin{proposition}[The triple product period]\label{prop:input-triple-period}
Let $G=(\mathrm{PGL}_2)^3$ over $\mathbb C$ and
$X=G/\operatorname{diag}\mathrm{PGL}_2$. For $1\leq i\leq 3$, let
$B_i$ be the defining symplectic plane of the $i$th factor of
$\check G=(\mathrm{SL}_2)^3$. Then the prescribed Hamiltonian dual
of $T^*X$ is $B_1\otimes B_2\otimes B_3$ with its tensor product
action \cite[Ex.~8.4.1]{bzsv}. The adapted subgroup is $\check G$,
the Arthur homomorphism is trivial, and the coefficient is one copy
of this tensor product.
\end{proposition}

The closed orbit is the origin, with stabilizer $\check G$, moment
zero, and symplectic normal space the whole tensor product
\cite[Thm.~3.6.1]{bzsv}. The product of the three alternating forms
gives its invariant alternating form. A central tuple
$(\epsilon_1 I,\epsilon_2 I,\epsilon_3 I)$ acts by
$\epsilon_1\epsilon_2\epsilon_3$. Thus descent of this coefficient
through a finite central quotient requires this
scalar to equal one on the kernel.

\begin{proposition}[The regular algebra of a linear period
{\cite[Prop.~3.5.1, Thms.~3.6.1, 4.1.1(2)]{chen-devalapurkar-macerato-nadler}}]\label{prop:input-hom-linear-period}
Let $1\le p\le q$, $G=\mathrm{GL}_{p+q}$ and
$X=G/(\mathrm{GL}_p\times\mathrm{GL}_q)$ over $\mathbb C$, with
invariant volume. For the two-block Hamiltonian dual $M_X$ of
\cite[\S3.1]{chen-devalapurkar-macerato-nadler}, the cohomology of
the ordinary regular Satake algebra is
$\mathbb C[M_X]$ as a $\check G\times\mathbb G_m$-equivariant
$\mathbb C[\check{\mathfrak g}^*]$-algebra, with structure map
given by the moment map.
\end{proposition}

The structure over the full coadjoint algebra identifies the matrix
entries of the moment for the two-block symmetric space. A primitive
character graph also carries the moment coordinates of its character
torus.

\begin{proposition}[The quaternionic moment map
{\cite[Thm.~1.3, Lem.~3.2 and Thm.~5.7]{chen-macerato-nadler-obrien},
 \cite[Thms.~11.1, 13.4]{chen-nadler-real}}]\label{prop:input-hom-quaternionic}
For $X=\mathrm{GL}_{2a}/\mathrm{Sp}_{2a}$ over $\mathbb C$ with
invariant volume, the spectrum of the ordinary regular Satake algebra
is $\mathrm{GL}_{2a}\times^{\mathrm{GL}_a}\mathfrak{gl}_a$,
where $\mathrm{GL}_a$ is embedded by $h\mapsto\operatorname{diag}(h,h)$
and acts on $\mathfrak{gl}_a$ by conjugation. Under the trace pairing,
the spatial moment map is
\[
 [g,C]\longmapsto\operatorname{Ad}_g
 \begin{pmatrix}0&I_a\\ C&0\end{pmatrix}.
\]
\end{proposition}

The comparison of the real and symmetric regular algebras is
\cite[Thm.~13.4(1)]{chen-nadler-real}, and the displayed block matrix
is the left moment in \cite[Lem.~3.2]{chen-macerato-nadler-obrien}.
For either symmetric-space model, passage to a central quotient requires
descent of the character lattice and the moment.

\begin{proposition}[Normal form of a single triangle {\cite[Prop.~3.2, Cor.~3.3, Rem.~3.4]{nakajima-takayama}}]\label{prop:input-linear-triangle-slice}
For a stable complex bow triangle with endpoint dimensions $m<n$, put
$d=n-m$. Its Hurtubise normal form consists of a frame in
$\mathrm{GL}_n$ and a matrix
\[
 \begin{pmatrix} A & b e_d^* \\ e_1 c & C\end{pmatrix},
 \qquad A\in\mathfrak{gl}_m,\quad b\in\mathbb C^m,\quad
 c\in(\mathbb C^m)^*,
\]
where $e_1,\ldots,e_d$ is the standard basis of $\mathbb C^d$ and $C$
is a companion matrix with unit subdiagonal and arbitrary last column.
For equal ranks $n$ the triangle is holomorphically symplectomorphic to
$T^*\mathrm{GL}_n\times T^*\mathbb C^n$. In its normal form
$(u,h,I,J)$ the two endpoint operators are $u^{-1}hu$ and $h-IJ$.
\end{proposition}

In equal ranks the difference of the endpoint operators, after
transport by the frame, has rank at most one. In unequal ranks the
free last column gives the companion coefficients.

\subsection{Cameral covers and Coulomb algebras}

The ordered Cartan cover records a lift of an invariant moment value
from $\mathfrak t/W$ to $\mathfrak t$. On the regular locus one obtains
the same cover by choosing a Borel subalgebra containing the moment value,
after identifying adjoint and coadjoint coordinates by an invariant
nondegenerate form.

\begin{proposition}[Riche {\cite[Lemma~3.5.3]{riche-kostant}}]\label{prop:input-mixed-cameral}
Let $G$ be connected reductive over an algebraically closed field of
characteristic zero, or of good characteristic $p$ such that both the
character lattice modulo the root lattice and the cocharacter lattice
modulo the coroot lattice have no $p$-torsion. Write $\mathfrak t,W,\mathfrak g,\widetilde{\mathfrak g}$ for its Cartan algebra,
Weyl group, Lie algebra and Grothendieck resolution. Over the regular locus the map induced by
the resolution and the ordered eigenvalue map is an isomorphism
\[
 \widetilde{\mathfrak g}^{\rm reg}\ \simeq \mathfrak g^{\rm reg}\times_{\mathfrak t/W}\mathfrak t .
\]
\end{proposition}

Regular values on a root hyperplane are included in this identification.
Extension over a nonregular moment value requires further information
about the space on which the cover is pulled back.

\begin{proposition}[Cameral description of the regular centralizer {\cite[\S5.4]{ginzburg-purity}}]\label{prop:input-linear-cameral-extension}
Let $T$ be a maximal torus of a connected complex reductive group,
$W$ its Weyl group and $\mathfrak c=\mathfrak t/W$.
Sections of the
regular centralizer over a $\mathfrak c$-scheme $S$ are the
$W$-equivariant maps $v:S\times_{\mathfrak c}\mathfrak t\to T$
satisfying $\alpha(v(z))=1$ at every geometric point $z$ fixed by
$s_\alpha$, for each root $\alpha$.
\end{proposition}

The condition at a fixed point is the one in Donagi--Gaitsgory,
\emph{The gerbe of Higgs bundles}, Theorem~11.6, and in Ng\^o,
\emph{Le lemme fondamental pour les alg\`ebres de Lie},
Definition~2.4.5 and Proposition~2.4.7. Consider Ginzburg's Euler
product on the ordered coadjoint Cartan, away from the hyperplanes of
the nonzero matter weights. Its factors are regular there. Regard such
a weight $\nu$ as a cocharacter of the dual torus. At a point $z$ of
the $\alpha$-wall the arguments of the factors for $\nu$ and
$s_\alpha\nu$ agree, since
$\langle z,\nu\rangle=\langle z,s_\alpha\nu\rangle$. They have equal
multiplicity and opposite exponents under $\alpha$. A fixed weight has
$\langle\alpha,\nu\rangle=0$, so the root evaluates to one on the
product \cite[\S\S3.2, 5.4]{ginzburg-purity}.

\begin{proposition}[A finite cover of the gauge group {\cite[\S3(vii)(c)]{bfn-coulomb}}]\label{prop:input-linear-cover}
Let $G'\to G$ be a finite central isogeny of connected complex reductive
groups, let $N$ be a $G$-module, and put
$\Gamma=\operatorname{Hom}(\pi_1(G)/\pi_1(G'),\mathbb C^\times)$.
For the action of $\Gamma$ through the component grading, the quantized
Coulomb algebra satisfies
$\mathcal A_\hbar(G',N)=\mathcal A_\hbar(G,N)^\Gamma$,
and the classical Coulomb branch for $G'$ is the affine quotient of
the branch for $G$ by $\Gamma$.
\end{proposition}

The invariant algebra selects components whose degrees lie in
$\pi_1(G')$. This accounts for the direction of the quotient on the
classical branches.

\begin{proposition}[Braverman--Finkelberg--Nakajima {\cite[Lemmas~5.10, 5.17, 6.9 and proof of Prop.~6.15]{bfn-coulomb}}]\label{prop:input-mixed-abelianization}
Let $G$ be connected complex reductive, $T$ a maximal torus, $W$ its
Weyl group and $N$ a finite-dimensional $G$-module. The pushforward
from torus triples induces a Poisson homomorphism
$\mathbb C[\mathcal M_C(T,N|_T)]^W\to\mathbb C[\mathcal M_C(G,N)]$.
On the ordered Cartan the corresponding homomorphism from the torus
algebra to the base-changed $G$-algebra is injective and becomes an
isomorphism off the generalized root hyperplanes.
For $(G,N)=(\mathrm{SL}_2,\mathbb C^2)$ or
$(\mathrm{PGL}_2,0)$, in the zero-section coordinates $t,a$ of the
rank-one Cartan and dual torus the image of the branch algebra in the
rational function field is
\[
 \mathbb C[t^2,\ a+a^{-1},\ (a-a^{-1})/t].
\]
\end{proposition}

On spectra the Poisson morphism goes from the nonabelian branch to the
Weyl quotient of the torus branch. In the rank-one formula the functions
$u=a+a^{-1}$ and $v=(a-a^{-1})/t$ satisfy $u^2-4=t^2v^2$.
For the vacuum with a regular Satake sheaf inserted, one also needs a
map on the full algebra extending the regular-frame comparison.
Theorem~\ref{thm:input-whittaker-charts} gives the two-chart isomorphism
of $\check G$-schemes over $\check{\mathfrak g}^*$
\cite[Thm.~3.2.4(3)]{ginzburg-purity}. Poisson compatibility requires
a separate check that its pullback preserves the bracket of each pair
of algebra generators.

\begin{proposition}[Purity of the branch locus {\cite[Tag~0BMB]{stacks}}]\label{prop:input-mixed-branch-purity}
Let $f:X\to Y$ be a morphism of locally Noetherian schemes and put
$y=f(x)$. Suppose $f$ is quasi-finite at $x$, the local rings at
$x$ and $y$ have the same positive dimension, the former is normal,
and the latter is regular. If $f$ is unramified at each height-one
point of $X$ specializing to $x$, then $f$ is \'etale at $x$.
\end{proposition}

To use purity along an intersection of walls one must account for
each height-one point specializing to that intersection.

\subsection{Symplectic singularities and minimizing valuations}

For a residual Hamiltonian space, rational singularities, extension of the
symplectic form, and smoothness at the vertex require different geometric
hypotheses. We start with the scheme cut out by a torus moment map.

\begin{proposition}[Herbig--Schwarz--Seaton {\cite[Remark~1.1 and Lemma~2.2]{herbig-schwarz-seaton-torus}}]\label{prop:input-mixed-shell}
Let $T$ be a complex reductive group whose identity component is a torus and $V$ a faithful finite-dimensional
$T$-module. Suppose the locus of points of $V$ whose stabilizer has
dimension $r$ has codimension at least $r+1$ for each $r>0$.
Then the scheme-theoretic zero fiber of the cotangent moment map
$V\oplus V^*\to\mathfrak t^*$ is a complete intersection with rational
singularities.
\end{proposition}

For a torus the stabilizer dimension is the rank of the torus minus
the rank of the weights of the nonzero coordinates. This expresses
the codimension hypothesis in terms of coordinate subspaces.

\begin{proposition}[Braun--Moraga {\cite[Thm.~1.4]{braun-moraga-cox}}]\label{prop:input-mixed-cox}
Let $X$ be a normal complex variety of klt type and let
$N\subset\operatorname{WDiv}(X)$ be a finitely generated subgroup.
The relative spectrum of the $N$-graded multisection algebra
$\mathcal R_N=\bigoplus_{D\in N}\mathcal O_X(D)$ is of klt type.
If $X$ is affine, $\Gamma(X,\mathcal R_N)$ is finitely generated and
its spectrum is this relative Cox space.
\end{proposition}

The grading here includes the Cartier directions in $N$. Identifying a
residual algebra with this multisection algebra requires all its graded
pieces and their multiplication. The local Cox ring also imposes
character relations for locally trivial classes
\cite[Def.~2.12, Lem.~2.15 and Rem.~2.16]{braun-moraga-cox}.

\begin{proposition}[Greb {\cite[Thm.~1.1(1)]{greb-rational-quotients}}]\label{prop:input-mixed-rational-quotient}
Let a complex reductive Lie group act holomorphically on a complex
space $X$ with rational singularities. If the analytic Hilbert quotient
exists, it has rational singularities. In particular this holds for
the affine quotient of a complex affine variety by a reductive
algebraic group.
\end{proposition}

This gives the rationality condition on an affine reductive quotient
of a shell. The extension criterion also requires the Gorenstein
property and a symplectic form on the smooth locus.

\begin{proposition}[Namikawa {\cite[Thms.~4 and 6]{namikawa-extension}}]\label{prop:input-mixed-symplectic-extension}
Let $X$ be a Stein open subset of a complex algebraic variety and
$j:U=X_{\rm sm}\hookrightarrow X$. If $X$ is rational Gorenstein,
then for a resolution $f:Y\to X$ which is an isomorphism over $U$,
restriction identifies $f_*\Omega_Y^2$ with $j_*\Omega_U^2$.
The space $X$ has symplectic singularities exactly when it is rational
Gorenstein and $U$ admits a closed holomorphic nondegenerate two-form.
\end{proposition}

Once the closed two-form is nondegenerate throughout the smooth locus,
the sheaf identity gives its extension to the resolution.

\begin{proposition}[Finite symplectic quotients
{(Beauville, Prop.~2.4, cited in \cite[proof of Thm.~1.1]{bellamy-coulomb})}]\label{prop:input-mixed-finite-quotient}
Let a finite group act on a complex variety with symplectic
singularities, preserving its symplectic form on the regular locus.
Then the finite quotient has symplectic singularities.
\end{proposition}

For a toral model with a Weyl action, one therefore checks that the
action preserves its symplectic form on the regular locus before using
the quotient as a Poisson target.

\begin{proposition}[Poisson pullback of symplectic singularities
{\cite[Lem.~2.1]{bellamy-coulomb}}]\label{prop:input-hom-poisson-pullback}
Let $f:X\to Y$ be a generically \'etale Poisson morphism of normal
complex Poisson varieties. Assume that $Y$ has symplectic singularities
and that the Poisson structure on $X_{\rm sm}$ is nondegenerate.
Then $X$ has symplectic singularities.
\end{proposition}

A calculation on regular frames tests the Poisson identity on a dense
open set. Bellamy's lemma requires a morphism on the entire normal
source. Once the morphism extends, the identity of regular brackets
extends by density. Nondegeneracy must hold at every smooth point of
the source, including those over the walls. An application requiring
crepancy after ordered base change must also check the relative
canonical divisor there.

Let $x\in(X,\Delta)$ be a klt singularity of dimension $n>0$. For
a valuation $v$ centered at $x$ let $A_{X,\Delta}(v)$ denote its log
discrepancy. The normalized volume of the singularity is the infimum of
$A_{X,\Delta}(v)^n\operatorname{vol}(v)$ over such $v$ of finite log
discrepancy. On an affine cone a good torus action is effective and has
the vertex in every orbit closure. A Reeb vector pairs positively with
each nonzero weight occurring in the coordinate ring
\cite[Def.~2.12]{xu-zhuang-forms}.

\begin{proposition}[Xu--Zhuang {\cite[Thms.~2.1, 6.2 and Lemma~7.1]{xu-zhuang-forms}}]\label{prop:input-mixed-minimizing-torus}
Let $x\in(X,\Delta)$ be a complex klt singularity. The normalized-volume
minimizer is unique up to positive scaling. If $x\in(X,\sigma)$ is
symplectic and carries a good torus action dilating $\sigma$, there
is an algebraic symplectic identification with its K-semistable Fano
cone under which the given torus and the minimizing Reeb torus lie
in a common torus. For a log Fano cone with Reeb vector $\xi$, let
$H$ be a reductive group of automorphisms of the pointed pair
containing $T=\overline{\langle\xi\rangle}$ and preserving its weight
valuation. Then $T\subseteq Z(H)$.
\end{proposition}

Suppose the prescribed reductive group preserves the line of the form
and commutes with the good dilation. Among the graded automorphisms
preserving that line, choose a maximal reductive subgroup containing
the prescribed group and the dilation. The minimizing torus supplied
by Theorem~6.2 commutes with the dilation. Conjugacy of maximal tori
in the graded group places a conjugate of the minimizing torus in
the chosen reductive subgroup. Uniqueness at fixed log discrepancy
makes its valuation invariant, and Lemma~7.1 then gives centrality in
that subgroup. To identify the prescribed dilation directly by
Lemma~7.3, the connected center of the prescribed group must be
one-dimensional, act well, and be a maximal torus of the equivariant
automorphisms preserving the form line
\cite[Lemmas~7.1--7.3 and proof of Lemma~7.2]{xu-zhuang-forms}.

\begin{proposition}[Rigidity at maximal normalized volume {\cite[Thms.~1.6, A.4]{liu-xu-cubics}}]\label{prop:input-linear-volume-rigidity}
Let $x\in(X,\Delta)$ be an $n$-dimensional complex klt pair, $n>0$.
Then $\widehat{\operatorname{vol}}(x,X,\Delta)\le n^n$, with equality
precisely when $X$ is smooth at $x$ and $x\notin\operatorname{Supp}\Delta$.
\end{proposition}

The Hilbert series and log discrepancy give the normalized volume of
the grading valuation. To deduce smoothness from the computed value
$n^n$, one must show that this valuation attains the infimum.

For the pointwise spherical function, let $F$ be the local field,
$\mathfrak o$ its ring of integers, and $T_X$ the universal Cartan of
$X$. Write $A_X^+$ for the points of $T_X(F)$ whose valuations lie in
the invariant valuation cone. The complex torus $A_X^*$ consists of
the unramified characters of $T_X(F)$, those trivial on
$T_X(\mathfrak o)$. A Brion path for a simple reflection of the little
Weyl group $W_X$ follows type-$U$ edges from the open Borel orbit in
the weak order graph and retraces them after the middle step. In type $T$ the middle
step traverses one edge twice. In type $G$ the two middle edges have
orthogonal labels and lower to the same orbit. The associated Weyl
word, counting the doubled type-$T$ label once, is reduced
\cite[\S\S2.1, 6.2]{sakellaridis-spherical-functions}.

Sakellaridis derives the pointwise formula over an unramified
extension of $\mathbb Q_p$, the case used in the homogeneous
calculation. His rank-one Fourier transform uses an additive character
of conductor $\mathfrak o$ and gives $\mathfrak o^2$ volume one. He
specifies that the Fourier normalization requires adjustment over a
ramified ground field
\cite[\S\S1.1, 3.8, 5.3]{sakellaridis-spherical-functions}.

\begin{proposition}[Pointwise spherical functions
{\cite[Thms.~4.2.2 and 6.3.2, (6.1)--(6.5)]{sakellaridis-spherical-functions}}]
\label{prop:input-pointwise-weyl}
Let $X=H\backslash G$ be quasi-affine spherical over a finite
unramified extension of $\mathbb Q_p$, with $G$ split reductive and
$G^{\rm der}$ simply connected. Use the integral models, measures and
base point $x_0$ of \cite[\S1.7]{sakellaridis-spherical-functions},
with residue cardinality $q$, hyperspecial $K=G(\mathfrak o)$ and
$I\subset K$ the inverse image of the chosen Borel under reduction.
Assume the integral rank-one and Cartan axioms (2.2.1 and 2.4.1)
and the Iwahori axiom (2.4.2),
\[
                      xI\subset xB(\mathfrak o)\qquad(x\in A_X^+).
\]
Assume a single rational open Borel orbit, no type-$N$ roots,
and a classical support Levi $L_{\operatorname{supp}(\gamma)}$ for
each simple normalized spherical root $\gamma$.

For generic unramified $\widetilde\chi\in A_X^*$, put
$\xi=\delta_{(X)}^{1/2}\widetilde\chi$, with $\delta_{(X)}$ the
modulus of $B\cap L(X)$, and let $\Omega_\xi$ be the spherical
Hecke eigenfunction in the normalization of Theorem~4.2.2. Then on
every Cartan representative $x\in A_X^+$ its value is
\[
 \delta_{P(X)}^{1/2}(x)\Omega_\xi(x)
    =\sum_{w\in W_X} B_w(\widetilde\chi)\,(w\widetilde\chi)(x).
\]
In particular, dividing by $\Omega_\xi(x_0)$ divides the right side by
$\sum_w B_w(\widetilde\chi)$.

The $B_w$ form a Weyl cocycle. For $s=w_\gamma$, put
$\beta=\check\gamma$, let $v$ be the valuation of the codimension-one
orbit on a Brion path for $s$, and write $v'=-sv$. Let $\rho_P$ be
the half-sum of roots of the unipotent radical of $P(X)$ and
$\check\rho$ the half-sum of positive coroots. In type $G$,
\[
 B_s=-e^\beta
  \frac{1-q^{-\langle\beta,\rho_P\rangle}e^{-\beta}}
       {1-q^{-\langle\beta,\rho_P\rangle}e^\beta}.
\]
In type $T$, set $a=\langle v,\rho_P\rangle$,
$b=\langle\check\rho,\gamma\rangle-a$, and take $\epsilon=1$
in the split case and $\epsilon=-1$ in the nonsplit case. Then
$a,b$ are positive half-integers and
\[
 B_s=-e^\beta
   \frac{(1-q^{-a}e^{-v})(1-\epsilon q^{-b}e^{-v'})}
        {(1-\epsilon q^{-b}e^v)(1-q^{-a}e^{v'})}.
\]
Here $\langle v,\gamma\rangle=1$ in the split case and
$v=v'=\beta/2$ in the nonsplit case. Monomials are evaluated at
$\widetilde\chi$, or at its restriction for ambient coroots.
When $P(X)=B$ and $\gamma$ is of split type $T$ and is not an
ambient simple root, the two exponents in the factor at the first
descent are $1$ and $\langle\check\rho,\gamma\rangle-1$
\cite[Props.~6.4.2, 6.5.1 and (6.8)]{sakellaridis-spherical-functions}.
\end{proposition}

For a split type-$T$ root $\gamma$ that is simple in $G$, the sum
$a+b=\langle\check\rho,\gamma\rangle$ is one. The two positive
half-integers are therefore both $1/2$. At a fixed generic character,
putting $z=q^{-1/2}$ and expanding the displayed factor gives
\[
 \frac{B_s}{-e^\beta}
 =1+z\bigl(e^v+e^{v'}-e^{-v}-e^{-v'}\bigr)+O(z^2).
\]

\begin{proposition}[Ginzburg, finite generation of the pure transfer
{\cite[Thm.~2.1.2(ii), (2.1.4)]{ginzburg-purity}}]\label{prop:input-hom-transfer-finite-generation}
Let $\rho:H\to G$ be a homomorphism of connected complex reductive
groups. Write $r:\mathfrak c_{\check H}\to\mathfrak c_{\check G}$
for the induced map of adjoint quotients and let $r^*J_{\check G}$
act by translation on $J_{\check H}$ through the induced homomorphism
of regular centralizers. Let $R_G$ be the regular Satake sheaf and
let $\rho^\dagger$ denote restriction of equivariance followed by
extraordinary pullback on affine Grassmannians. Then the algebra
\[
 H^*_{H(\mathcal O)}(\mathrm{Gr}_H,\rho^\dagger R_G)
 \simeq
 \Gamma\!\left(J_{\check H}
 \mathbin{\times^{r^*J_{\check G}}_{\mathfrak c_{\check H}}}
 r^*\mathrm{Wh}_{\check G},\mathcal O\right)
\]
is a finitely generated integrally closed domain over $\mathbb C$.
In particular this holds for both a closed inclusion $H\hookrightarrow G$
and its restriction to a maximal torus $T_H\subset H$, including when
the image of $T_H$ lies in a root wall of $G$.
\end{proposition}

For a closed inclusion $H\hookrightarrow G$, this transfer is the
coordinate ring of the homogeneous Whittaker presentation in
Theorem~\ref{thm:input-homogeneous-whittaker}
\cite[(3.1.5), Cor.~3.1.6]{ginzburg-purity}. For $T_H\subset H$ one
applies the transfer formula to the composite $T_H\to H\to G$.

For a torus $T$, a charge is the cocharacter indexing a component of
$\mathrm{Gr}_T$. Under convolution the charges add, so those in a
closed Weyl chamber define a subalgebra.

\begin{proposition}[Ginzburg, dominant-charge criterion
{\cite[(1.3.1), Prop.~6.2.1]{ginzburg-purity}}]\label{prop:input-mixed-dominant-generation}
Let $H$ be connected complex reductive, choose a maximal torus $T$
and a Borel containing it, and write $L^+\subset X_*(T)$ for the
dominant cocharacters and $W_H$ for the Weyl group. Let $F$ be a
commutative ind-ring object for convolution in
$\operatorname{Ind}D_{H(\mathcal O)}(\mathrm{Gr}_H)$ admitting a
$!$-pure lift. Thus on each Schubert orbit its extraordinary
restriction has geometrically constant cohomology of weight $j$
in degree $j$. For $\epsilon:T\hookrightarrow H$ put
$B_\lambda=H_T^*(\{t^\lambda\},(\epsilon^\dagger F)_\lambda)$,
the cohomology on the component $t^\lambda$ of $\mathrm{Gr}_T$, and
$B=\bigoplus_{\lambda\in X_*(T)} B_\lambda$ with its convolution product.
If $\bigoplus_{\lambda\in L^+}B_\lambda$ is finitely generated as
a $\mathbb C$-algebra, then both $B^{W_H}$ and
$H^*_{H(\mathcal O)}(\mathrm{Gr}_H,F)$ are finitely generated.
\end{proposition}

For a ring object involving both the regular Satake sheaf and a matter
representation, one must check $!$-purity on the Schubert orbits and
identify multiplication on the torus restriction. The generators in
the hypothesis must generate the entire dominant subalgebra, including
the components on chamber walls.

\begin{proposition}[Symplecticity on the smooth gauge locus
{\cite[Prop.~6.15]{bfn-coulomb}}]\label{prop:input-mixed-gauge-smooth-locus}
Let $K$ be a connected complex reductive group and $N$ a
finite-dimensional complex algebraic $K$-module. Let
$C_K=\mathcal M_C(K,N)$ be the BFN Coulomb branch for the cotangent
representation $N\oplus N^*$ with its loop-rotation Poisson bracket.
Then the Poisson bivector is nondegenerate at every smooth point of
$C_K$. Its inverse defines an algebraic symplectic form on
$(C_K)_{\mathrm{sm}}$, including at smooth points over the root and
matter hyperplanes in the Cartan quotient.
\end{proposition}

On a local product chart this proposition gives nondegeneracy on the
Coulomb branch factor. Applying it to a vacuum with a regular Satake
sheaf inserted requires identifying the bracket on the chart with the
product bracket and checking nondegeneracy on the other factors.

\begin{proposition}[Line-parabolic colors, Pezzini--van Pruijssen
 {\cite[Prop.~5.2, Table~2 and App.~B.2]{pezzini2023}}]
\label{prop:mixed-line-parabolic-movers}
Let $G=\mathrm{SL}_{N}(\mathbb C)$ and
$H=\mathrm{S}(\mathrm{GL}_{u}\times\mathrm{GL}_{v})\subset G$,
where $N=u+v$, $u\ge1$, $v\ge2$, and either $u-v\ge2$ or $v-u\ge3$.
Let $P\subset H$ stabilize the last coordinate line in the $v$-block.
Number the simple roots $\alpha_j$ and integral fundamental weights
$\omega_j$ of $G$ for the upper triangular Borel in the usual order.
Put $k=\min(u,v)$ and put $\delta=0$ for $u>v$ and $\delta=1$ for $v>u$.

Then the colors of $G/P$, their left highest weights, and the indices
of all their simple movers are as follows. Each label denotes a distinct
color, including labels with equal left weight.
\[
\begin{array}{c|c|c|c}
 \text{color}&\text{range}&\text{left weight}&\text{mover indices}\\ \hline
 H_i&1\le i<k&\omega_i+\omega_{N-i}&\{i,N-i\}\\
 C_1&&\omega_{N-1}&\{N-1\}\\
 C_i&2\le i\le k-1+\delta&\omega_{i-1}+\omega_{N-i}&\{i-1,N-i\}\\
 A&&\omega_u&\{u\}\\
 B&&\omega_v&\{v\}\\
 Z&&\omega_{v-1}&\{v-1\}
\end{array}
\]
Join two colors when a simple root moves both. For $u>v$ the unique
nontrivial component is the path of successive pairs $(C_i,H_i)$,
$i=1,\ldots,k-1$, followed by $Z$.
For $v>u$ the path consists of the same successive pairs followed by
$C_k,B$. In particular, for $u=1$ the path is $C_1,B$.
\end{proposition}

Proposition~\ref{prop:input-mixed-extended-weights} identifies each
color with a generator of the extended weight monoid. In Table~2 of
Pezzini--van Pruijssen the blocks have sizes $p+1\le q+1$ and
$n=N-1$. Conjugating the stabilizer by a block permutation gives a
$G$-equivariant isomorphism of homogeneous spaces by right
translation, so interchanging the blocks preserves the left highest
weights. The mover indices in Appendix~B.2 are the indices of the
fundamental weights in the left weight of each color
\cite[Table~2 and App.~B.2]{pezzini2023}.

If $u>v$, the marked line lies in the smaller block. Set
$(p,q)=(v-1,u-1)$ and take the row with omitted root $\beta_p$ in
B.2.2, or B.2.1 for $p=1$. If $v>u\ge2$, set
$(p,q)=(u-1,v-1)$ and take the row with omitted root
$\beta_{p+q}=\beta'_q$ in B.2.3. In both orders
$\omega_i+\omega_{n+1-i}$ gives $H_i$ and $\omega_n$ gives $C_1$.
The term $\omega_j+\omega_{n-j}$ gives $C_{j+1}$, with
$1\le j\le p-1$ for the smaller marked block and $1\le j\le p$ for
the larger. The three remaining entries have left weights
$\omega_u,\omega_v,\omega_{v-1}$.

For $u=1$ we have $p=0$ and $n=v$. With omitted-root set
$\{\beta_{n-1}\}$, the last paragraph of B.2.5 gives
$D_1^+,D_n^+,D_n^-,D_{n-1}^-$, respectively $A,C_1,B,Z$.
The equations for $D_n^+$ and $D_n^-$ on $G$ are the last-row
entries in the last and first columns, respectively. Both have left
weight $\omega_n$ and define distinct colors
\cite[App.~B.2.5]{pezzini2023}.

Whenever the indicated colors occur, $C_i,H_i$ share the mover
$\alpha_{N-i}$ and $H_i,C_{i+1}$ share $\alpha_i$. For $u>v$ the
last edge joins $H_{k-1}$ to $Z$ at $\alpha_{k-1}$. For $v>u$ it
joins $C_k$ to $B$ at $\alpha_{N-k}=\alpha_v$, which is the sole edge
when $u=1$. By the bounds on the block sizes, every other mover index
occurs at most once.

\appendix
\section{Use of generative AI}\label{app:ai}

\subsection{How the system was run}\label{app:ai-run}
The predecessor project, \texttt{relative-satake-geometric}, supplied
the verifier-accepted proofs of the following results.
\begin{center}
\begin{tabular}{ll}
Ordinary forward comparison & Theorem~\ref{thm:complex} \\
Alternating coefficient & Theorem~\ref{thm:coefficient} \\
Individual geometric prime & Theorem~\ref{thm:prime}
\end{tabular}
\end{center}
The writing project received those records and their transitive
predecessors, 465 records in total, with their original identifiers.
The TeX outline pairs statements with these identifiers. The proof
sections give the arguments in mathematical notation.

The writing project began on 3 December 2026. Its configured model
was \texttt{gpt-6.2-astra}. The main session used the
\texttt{ultra} reasoning setting. Seven general research workers
were initially launched, three at \texttt{xhigh} and four at
\texttt{max}. The operator clarified the status of the supplied
proofs, and all seven loops stopped. Section writers drafted the proofs from the predecessor
records. Separate paper reviewers checked the individual sections.
An assembled-manuscript reviewer checked the arguments across sections,
including the dual-group centralizers and the passage to the adjoint group
in the mixed classification.

\subsection{History of the predecessor project}\label{app:ai-history}

The predecessor project began from a broader question about
Conjecture~7.5.1 of \cite{bzsv}. It asked for the small and large
geometric equivalences for distinguished polarizations of split
hyperspherical pairs, with the pointing, normalized Hecke action and
first-order Poisson structure. The finite-field question used
geometric categories with Frobenius forgotten. The ordinary forward
comparison emerged as a separately established part of that inquiry.

\paragraph{The starting examples and the normalization.}
The inherited work included a proof of bounded generation for homogeneous
spaces and an odd orthogonal matrix example. The dilation line detected
a sign error in an early multiplicity formula. On 30 November 2026
the verification record withdrew the formula and its dependents.
Translation by $g$ uses the shift associated to
$\operatorname{val}\eta(g)$. Placing the translated object in the
first argument of $\operatorname{Hom}$ reverses that shift. At 19:18 UTC on 1 December the operator asked
that the established examples be reused to pursue the general case. At 20:08 UTC, after a counterexample on an unframed quotient,
the operator specified that the original
base must carry a nowhere-vanishing eigenvolume for the given action.
A volume on a central cover need not descend to that base.

\paragraph{From examples to all ordinary bundles.}
The homogeneous argument supplied a way to reach an orbit intersection
complex by a projective modification of the arc. For a spherical
bundle the project also had to identify the product on the endomorphisms
of the arc and split off the desired summand on a bounded support.
Even after generation, identifying the graded algebra required tracking
the map from the spatial Lie algebra. Two groups related by a central
isogeny can have the same Lie algebra and different allowed characters.
The project therefore kept the integral acting groups in the reduction to
homogeneous spaces, spherical modules and mixed bundles.

By 22:52 UTC on 1 December the project had the homogeneous comparison
with trivial Arthur homomorphism. The 23:57 UTC entry reduced the case
of arbitrary Arthur homomorphism to primitive graphs. On 2 December
the route board recorded the pure-module comparison
with arbitrary Arthur homomorphism at 05:23 UTC and the homogeneous
comparison at 06:23 UTC. The mixed cases required two further operations.
Enlarging a signed plane carries the old coefficient through the physical
plane projection. Attaching two symplectic columns introduces a Gram
divisor whose valuation contributes a cotangent plane. Recovering the
scalar moment as well as the derived-group coordinates made it possible
to assemble these cases on the original dual group.

\paragraph{The three records used in this paper.}
The verifier accepted the complex ordinary forward comparison at
10:52 UTC on 2 December. The 10:53 route entry recorded its remaining
condition, symplecticity of the prescribed coefficient. By the 14:36 UTC review it had established the
alternating form on every ordinary input with connected open Borel
stabilizer, closing that condition. This explains why the coefficient
appears first in the present proof although its general verification came
later. At 15:16 UTC the verifier accepted the individual-prime theorem.
The earlier common-open result permitted exclusion of finitely many
primes for a fixed integral model. The new step kept the chosen eligible
prime fixed, lifted the actual polarizing half over its trait and compared
the arc algebra and the bounded category on that geometric fiber.

The predecessor continued to study character polarizations, reverse
partners and other arithmetic fibers. By 17:16 UTC it had established
the comparison in both orientations for the primitive graphs with an
exceptional spatial factor in the realizations covered by that report.
Its 18:21 UTC checkpoint records
both orientations for the ten nonprincipal type~$A$ primitive
configurations, with recognition of ordinary reverse spectators still
open in the general assembly. It also records a positive-characteristic
counterexample with a genuine volume on a smooth nonaffine actual
Hamiltonian fiber. The forward prime theorem here concerns the affine
ordinary bundles and the distinguished split data of
Theorem~\ref{thm:prime}.

The chronology follows the supplied predecessor report based on the
17:16 UTC checkpoint of 2 December and the subsequent 18:21 UTC
checkpoint, together with the inherited revocation log of 30 November.
The 465 records copied for this manuscript trace the dependencies of
the three ordinary results listed above.

\subsection{The problem as posed}\label{app:ai-problem}
\begin{quote}
\textbf{The ordinary forward theorem of geometric relative Satake}

\emph{Start a fresh main agent to write this result into a paper.}

\textquotedblleft{}This result\textquotedblright{} is the ordinary forward case of the geometric BZSV
comparison established in \texttt{relative-satake-geometric}.
Write a standalone research paper giving the statement and proof over
the complex numbers, with the individually eligible odd geometric
prime extension stated under its own hypotheses. The deliverables
are the manuscript's TeX sources and compiled PDF in this project's
paper workspace.

The source statements and proofs are the ordinary forward comparison,
symplecticity of the prescribed coefficient, and the individual-prime
theorem. The source records retain their original identifiers and
predecessor links. The local archive contains the transitive predecessor
records. [\ldots]

Preserve the scope of the original results, including the genuine
eigenvolume, the specified forward partner on the original dual group,
the bounded and Ind categories, the pointing, the full normalized Hecke
action, and the absolute first-order Poisson normalization. Use the
project's paper workflow for drafting, review, and build. Record any
proof gap that affects the manuscript's claims.
\end{quote}

\subsection{Guidance during preparation}\label{app:ai-guidance}
On 3 December 2026 the operator assigned the ordinary forward result
for paper preparation, directed the main session to follow the project
contract, and clarified that the 465 transferred records were the
accepted evidence for the result. The operator requested preservation of
the records, completed reports, outline and active section work,
termination of the general research loops, and completion of drafting,
paper verification and build. The instructions also required disclosure
of the effect of any substantive gap. During review on the same day,
the operator asked for the predecessor project's history to be included
in the appendix.

\clearpage
\phantomsection

\end{document}